\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,multirow,needspace}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Truly Subcubic Submodular Minimization},
  pdfauthor={MohammadTaghi Hajiaghayi and Danny Mittal}
}
\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\EO}{\mathsf{EO}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\tO}{\widetilde{O}}

\newcommand{\Nav}[1]{\mathcal{N}(#1)}
\newcommand{\1}{\mathbf{1}}
\newcommand{\T}{^{\mathsf{T}}}

\title{\vspace{-1.0em}Truly Subcubic Submodular Minimization}
\author{MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park. Email: \texttt{hajiaghayi@gmail.com}.}
\and Danny Mittal\thanks{University of Maryland, College Park. Email: \texttt{dannymittal@gmail.com}.}}
\date{}

\begin{document}
\pagenumbering{roman}
\maketitle

\begin{abstract}
We study the exact minimization of a real-valued submodular function $f\colon 2^{[n]}\to\R$
accessed through an evaluation oracle. Submodular function minimization is a central problem
in combinatorial optimization, encompassing graph and hypergraph cuts, matroid rank
functions, and entropy. Our main result is the first truly subcubic strongly polynomial
algorithm for exact submodular function minimization: we give a uniform Las Vegas algorithm
that returns an exact minimizer and its value on every execution, using $n^{5/2+o(1)}$ value
queries in the worst case and $n^{5/2+o(1)}$ additional time both in expectation and with
probability at least $1-(2n)^{-10}$ (thus $n^{5/2+o(1)}(1+\EO)$ total time for evaluation
cost $\EO$, and polynomial additional time in the worst case), on $O(\log n)$-bit words with
unit-cost additions, subtractions, and comparisons of oracle values, independently of the
range and precision of $f$. No truly subcubic algorithm (even in expectation over internal randomness) was previously known even
in the easier weakly polynomial setting (for integer values in $[-M,M]$), where Lee,
Sidford, and Wong (FOCS 2015) achieved $O(n^2\log(n(M+2)))$ queries and
$O(n^3\polylog(n(M+2)))$ additional time; our result thus gives the first improvement in the
running-time exponent in over a decade. In the strongly polynomial setting, following the
first polynomial-time algorithm of Gr\"otschel, Lov\'asz, and Schrijver (Combinatorica 1981),
combinatorial methods by Iwata, Fleischer, and Fujishige (STOC 2000, JACM 2001), Schrijver
(JCTB 2000), Iwata (FOCS 2002, SICOMP 2003), and Orlin (STOC 2007) reached $O(n^5)$ queries
and $O(n^6)$ time; cutting-plane and lattice methods by Lee, Sidford, and Wong (FOCS 2015)
and Dadush, V\'egh, and Zambelli (SODA 2018) reached $\tO(n^3)$ queries and $\tO(n^4)$ time,
Jiang (SODA 2021, JACM 2023) lowered the polynomial-time query bound to
$O(n^3\log\log n/\log n)$, Jiang, Lee, Song, and Zhang (SODA 2024) achieved $O(n^3\log n)$
queries and $O(n^4\log^3 n)$ randomized time, and recently Ene and Nguy\^en (2026) achieved
$O(n^2\log n)$ queries and $O(n^3\polylog(n))$ randomized additional time. On the lower-bound
side, $\Omega(n\log n)$ queries are necessary by Chakrabarty, Graur, Jiang, and Sidford
(FOCS 2022) deterministically and Fox (2026) for randomized algorithms.

We also study the pure query complexity of exact submodular function minimization when
computation between queries is unrestricted. A recent breakthrough paper of Zhu (2026)
achieves truly subquadratic query complexity in this model, giving a Monte Carlo algorithm
using $\lceil n^{2-10^{-6}}\rceil$ value queries for sufficiently large $n$ (with
$2^{2^{O(n)}}$ size-only preprocessing and polynomial online exact-arithmetic time using a
$2^{n^{O(1)}}$-bit library). Building on Zhu's finite-prior framework, we improve the bound
to $n^{5/3+o(1)}$ worst-case value queries for arbitrary real-valued submodular functions,
returning the inclusion-least minimizer with failure probability at most
$2^{-2^{4\sqrt{\log_2(2n)}}}$ (with $2^{2^{O(n)}}$ size-only preprocessing time and
$2^{n^{O(\log(2n))}}$ library size and online additional time). Our proof introduces
Gaussian cutting planes on greedy orders, endpoint-factored star sampling, recentered
discrepancy boxes, and adaptive history-dependent Laplace translations that control online
learning updates uniformly against unknown corrupted examples.

\end{abstract}

\thispagestyle{empty}
\newpage
\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

A function $f\colon 2^{[n]}\to\R$ on the subsets of $[n]=\{1,\dots,n\}$ is \emph{submodular}
if
\[
  f(A)+f(B)\ge f(A\cup B)+f(A\cap B)
\]
for all $A,B\subseteq[n]$. Submodular functions arise across combinatorial optimization,
economics, and information theory, including cut functions of directed graphs and
hypergraphs, rank functions of matroids, coverage functions, and entropy functions. In
\emph{submodular function minimization} (SFM), we are given access to $f$ through an
\emph{evaluation oracle} that returns the exact value $f(S)$ when queried on a set
$S\subseteq[n]$, and we seek a set $S^*\in\arg\min_{S\subseteq[n]} f(S)$. Writing $\EO$ for
the time of a single oracle evaluation, two fundamental measures govern the complexity of
exact SFM: the number of value queries to the oracle and the additional running time spent
between queries. We focus on the \emph{range-independent} setting, in which $f$ takes
arbitrary real values and both complexity bounds depend only on $n$, independently of the
magnitude or precision of the function values; when the additional running time is also
polynomial in $n$, the algorithm is \emph{strongly polynomial}.

Gr\"otschel, Lov\'asz, and Schrijver~\cite{GLS81,GLS88} proved that exact SFM is solvable in
strongly polynomial time via the ellipsoid method applied to the Lov\'asz
extension~\cite{Lovasz83}, while Cunningham~\cite{Cunningham85} gave the first combinatorial
pseudo-polynomial algorithm for integer-valued functions in $[-M,M]$. Finding a
combinatorial strongly polynomial algorithm remained open for nearly two decades until the
independent results of Iwata, Fleischer, and Fujishige~\cite{IwataFF01} and
Schrijver~\cite{Schrijver00}, which ran in $O(n^7\log n\cdot\EO+n^8\log n)$ and
$O(n^8\cdot\EO+n^9)$ time, respectively; Iwata, Fleischer, and Fujishige~\cite{IwataFF01}
also obtained a \emph{weakly polynomial} algorithm (for integer-valued
$f\colon 2^{[n]}\to[-M,M]$, allowing polylogarithmic dependence on $M+2$) running in
$O((n^5\cdot\EO+n^6)\log(M+2))$ time. Subsequent combinatorial improvements by Fleischer and
Iwata~\cite{FleischerI03}, Iwata~\cite{Iwata03}, Orlin~\cite{Orlin09}, and Iwata and
Orlin~\cite{IwataO09} reduced these bounds to $O((n^4\cdot\EO+n^5)\log(M+2))$ weakly
polynomially~\cite{Iwata03} (and $O((n^4\cdot\EO+n^5)\log(n(M+2)))$ via a simpler algorithm
in~\cite{IwataO09}) and to $O(n^5\cdot\EO+n^6)$ strongly polynomially~\cite{Orlin09}.

A second wave of progress returned to continuous optimization, combining fast cutting-plane
methods with the ring-family contraction framework. Lee, Sidford, and Wong~\cite{LeeSW15}
achieved $O(n^2\log(n(M+2)))$ queries and $O(n^3\polylog(n(M+2)))$ randomized additional
time in the weakly polynomial regime, and $O(n^3\log^2 n)$ queries and $O(n^4\polylog(n))$
randomized additional time in the strongly polynomial regime. Dadush, V\'egh, and
Zambelli~\cite{DadushVZ21} obtained an $\tO(n^3\cdot\EO+n^4)$ strongly polynomial bound via
a sliding-cut variant and gave a geometric rescaling algorithm in $\tO(n^5\cdot\EO+n^6)$
time. Using lattice basis reduction, Jiang~\cite{Jiang23} lowered the polynomial-time
strongly polynomial query count to $O(n^3\log\log n/\log n)$ (using a randomized
cutting-plane engine) and obtained $O(n^2\log n)$ queries in exponential arithmetic time.
Jiang, Lee, Song, and Zhang~\cite{JiangLSZ24} combined fast lattice reduction with Vaidya's
volumetric center method~\cite{Vaidya96} to achieve $O(n^3\log n)$ queries and
$O(n^4\log^3 n)$ randomized additional time (in the revised full version~\cite{JiangLSZ24}).
Recently, Ene and Nguy\^en~\cite{EneN26} brought strongly polynomial SFM down to the same
$\tO(n^2\cdot\EO+n^3)$ level as the weakly polynomial bound of~\cite{LeeSW15} by maintaining
a two-center cutting-plane state across contractions without restarting, obtaining
$O(n^2\log n)$ queries and $O(n^3\polylog(n))$ additional time via a Monte Carlo algorithm
succeeding with high probability, together with a deterministic variant running in
$\tO(n^{\omega+1})$ additional time, where $\omega$ is the matrix multiplication exponent.

For integer-valued functions with very small range $[-M,M]$, faster pseudo-polynomial
algorithms are known: Chakrabarty, Lee, Sidford, and Wong~\cite{ChakrabartyLSW17} achieved
$O(nM^3\log n)$ queries and time, and Axelrod, Liu, and Sidford~\cite{AxelrodLS20} achieved
$\tO(nM^2)$ queries and time. However, these upper bounds depend polynomially on $M$ and
already reach $\Omega(n^3)$ as soon as $M=\Omega(n)$. Consequently, prior to this work, no
weakly polynomial algorithm (with polylogarithmic dependence on $M+2$) and no strongly
polynomial algorithm was known to achieve a truly subcubic worst-case running time.

On the query-complexity front, determining the minimum number of value queries needed for
exact SFM even with unbounded computation is a longstanding open problem. After early linear
lower bounds of $n$ by Harvey~\cite{Harvey08} and $2n$ by Graur, Pollner, Ramaswamy, and
Weinberg~\cite{GraurPRW20}, Chakrabarty, Graur, Jiang, and Sidford~\cite{ChakrabartyGJS22}
proved the first superlinear lower bound, showing that every deterministic algorithm needs
$\Omega(n\log n)$ queries; Fox~\cite{Fox26} recently extended this $\Omega(n\log n)$ lower
bound to randomized algorithms (in an unpublished manuscript). On the upper-bound side,
Jiang's~\cite{Jiang23} $O(n^2\log n)$ bound stood until a recent breakthrough paper of
Zhu~\cite{Zhu26}, which achieves truly subquadratic query complexity when computation
between queries is unrestricted, giving a Monte Carlo algorithm using at most
$\lceil n^{2-10^{-6}}\rceil$ value queries for sufficiently large $n$ on arbitrary
real-valued submodular functions.

\Needspace{8\baselineskip}
\subsection{Our results}

Table~\ref{tab:results} summarizes prior weakly and strongly polynomial algorithms alongside
our results.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.26}
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}l l l l l@{}}
\toprule
Reference & Model & Guarantee & Value queries & Additional time \\
\midrule
Iwata--Fleischer--Fujishige~\cite{IwataFF01} & Weakly & Deterministic & $O(n^5\log(M+2))$ & $O(n^6\log(M+2))$ \\
Iwata~\cite{Iwata03} & Weakly & Deterministic & $O(n^4\log(M+2))$ & $O(n^5\log(M+2))$ \\
Lee--Sidford--Wong~\cite{LeeSW15} & Weakly & Randomized & $O(n^2\log(n(M+2)))$ & $O(n^3\polylog(n(M+2)))$ \\
\midrule
Iwata--Fleischer--Fujishige~\cite{IwataFF01} & Strongly & Deterministic & $O(n^7\log n)$ & $O(n^8\log n)$ \\
Orlin~\cite{Orlin09} & Strongly & Deterministic & $O(n^5)$ & $O(n^6)$ \\
Lee--Sidford--Wong~\cite{LeeSW15} & Strongly & Randomized & $O(n^3\log^2 n)$ & $\tO(n^4)$ \\
Jiang~\cite{Jiang23} & Strongly & Randomized & $O(n^3\log\log n/\log n)$ & $\poly(n)$ \\
Jiang--Lee--Song--Zhang~\cite{JiangLSZ24} & Strongly & Randomized & $O(n^3\log n)$ & $O(n^4\log^3 n)$ \\
Ene--Nguy\^en~\cite{EneN26} & Strongly & Monte Carlo & $O(n^2\log n)$ & $\tO(n^3)$ \\
\textbf{Theorem~\ref{thm:subcubic}} & \textbf{Strongly} & \textbf{Las Vegas} &
  \boldmath$n^{5/2+o(1)}$ & \boldmath$n^{5/2+o(1)}$ \\
\midrule
Jiang~\cite{Jiang23} & Range-indep. & Randomized & $O(n^2\log n)$ & $\exp(O(n))$ \\
Zhu~\cite{Zhu26} & Range-indep. & Monte Carlo & $\lceil n^{2-10^{-6}}\rceil$ & $2^{2^{O(n)}}$ \\
\textbf{Theorem~\ref{thm:unbounded}} & \textbf{Range-indep.} & \textbf{Monte Carlo} &
  \boldmath$n^{5/3+o(1)}$ & \boldmath$2^{2^{O(n)}}$ \\
\bottomrule
\end{tabular}
\caption{Exact algorithms for unconstrained submodular function minimization on $n$ elements
(our results in bold). In the Model column, \emph{Weakly} denotes weakly polynomial
algorithms (assuming integer values in $[-M,M]$, $M\ge 0$), \emph{Strongly} denotes strongly
polynomial (range-independent, polynomial-time) algorithms handling arbitrary real values,
and \emph{Range-indep.} denotes range-independent value-query algorithms with unrestricted
(exponential or super-exponential) auxiliary computation. Entries marked \emph{Randomized}
rely on randomized cutting-plane or sketching subroutines: Lee, Sidford, and
Wong~\cite{LeeSW15} obtain expected-time/expected-query bounds in the weakly and strongly
polynomial rows, Jiang~\cite{Jiang23} obtains high-probability guarantees in both listed
rows, and Jiang, Lee, Song, and Zhang~\cite{JiangLSZ24} obtain high-probability guarantees;
the $O(n^4\log^3 n)$ bound for~\cite{JiangLSZ24} is from its revised full version. Ene and
Nguy\^en~\cite{EneN26} also obtain a deterministic strongly polynomial variant with
$O(n^2\log n)$ queries and $\tO(n^{\omega+1})$ additional time. In
Theorem~\ref{thm:subcubic}, the $n^{5/2+o(1)}$ query bound holds in the worst case, the
$n^{5/2+o(1)}$ additional-time bound holds both in expectation and with probability at least
$1-(2n)^{-10}$, and worst-case additional time is polynomial. In Zhu~\cite{Zhu26} (for
sufficiently large $n$, with success probability at least $2/3$ and random-access exact
arithmetic) and Theorem~\ref{thm:unbounded}, the $2^{2^{O(n)}}$ running time is size-only
preprocessing building a lookup library of $2^{n^{O(1)}}$ and $2^{n^{O(\log(2n))}}$ bits,
with online additional time $\poly(n)$ and $2^{n^{O(\log(2n))}}$, respectively.}
\label{tab:results}
\end{table}

Our main result breaks the cubic running-time barrier for exact submodular function
minimization all the way down to $n^{5/2+o(1)}$: on every input it makes $n^{5/2+o(1)}$
evaluations in the worst case and uses $n^{5/2+o(1)}$ additional time both in expectation
and with probability at least $1-(2n)^{-10}$ (with polynomial worst-case additional time),
giving the first truly subcubic running-time bound even compared to weakly polynomial
algorithms while remaining fully strongly polynomial. We work in the standard evaluation-oracle model where queries are
specified by modifying an $n$-bit membership array, and all preprocessing and edits to
oracle inputs are counted in the additional running time. Additions, subtractions, and
comparisons of oracle values have unit cost; all auxiliary discrete computations use
$O(\log(2n))$-bit words, with operations on a $B$-bit auxiliary integer charged
$\lceil B/\log_2(2n)\rceil$ units.

\begin{theorem}\label{thm:subcubic}
Let $f\colon 2^{[n]}\to\R$ be a submodular function given by an evaluation oracle on
membership arrays. There is a uniform strongly polynomial Las Vegas algorithm that returns an
exact minimizer of $f$ and its value on every execution. It makes $n^{5/2+o(1)}$ oracle
evaluations in the worst case, runs in $n^{5/2+o(1)}$ additional time both in expectation
and with probability at least $1-(2n)^{-10}$, and runs in polynomial additional time in the
worst case. All bounds are independent of the range and precision of $f$.
\end{theorem}

Theorem~\ref{thm:subcubic} gives the first truly subcubic overall running time for exact
SFM (with total running time $n^{5/2+o(1)}(1+\EO)$ in expectation and with probability at
least $1-(2n)^{-10}$, hence $n^{5/2+o(1)}$ for unit-cost evaluations), providing the first
improvement in the running-time exponent in over a decade even in the weakly polynomial
setting (improving on both the $O(n^3\polylog(n(M+2)))$ weakly polynomial bound of Lee,
Sidford, and Wong~\cite{LeeSW15} and the $\tO(n^3)$ strongly polynomial bound of Ene and
Nguy\^en~\cite{EneN26}). Although its evaluation count $n^{5/2+o(1)}$ is larger than the
$O(n^2\log n)$ query bound of Ene and Nguy\^en~\cite{EneN26} (which can remain faster when
$\EO$ is very large), it trades additional evaluations for a nearly $\sqrt{n}$ polynomial
speedup in additional time from $\tO(n^3)$ to $n^{5/2+o(1)}$. The algorithm is Las Vegas: it
never outputs an incorrect set. Section~\ref{sec:overview-time} outlines the proof of
Theorem~\ref{thm:subcubic}, and Sections~\ref{sec:t01}--\ref{sec:t22} give the complete,
self-contained proof.

Our second result concerns the pure query complexity of exact SFM when auxiliary computation
between queries is unrestricted. Recently, Zhu~\cite{Zhu26} achieved truly subquadratic
query complexity in this model, obtaining $\lceil n^{2-10^{-6}}\rceil$ value queries for
sufficiently large $n$. Building on Zhu's finite-prior framework, we push the exponent down
to $5/3+o(1)$. Because the minimizers of a submodular function are closed under
intersection, every submodular function has a unique \emph{inclusion-least minimizer}
$X^*=\bigcap\arg\min_{S\subseteq[n]}f(S)$. As in~\cite{Zhu26}, we also track the auxiliary
computation required to compile and run the query strategy: a \emph{size-only preprocessing}
stage (depending only on $n$, independent of $f$) builds a finite \emph{library} of
deterministic query trees, after which an online execution samples a tree from the library
and follows it using the oracle answers.

\begin{theorem}\label{thm:unbounded}
There is a randomized (Monte Carlo) algorithm that, given value-oracle access to an arbitrary
real-valued submodular function $f\colon 2^{[n]}\to\R$, makes at most $n^{5/3+o(1)}$ value
queries in the worst case and returns the inclusion-least minimizer of $f$ with failure
probability at most $2^{-2^{4\sqrt{\log_2(2n)}}}$ on every input. Size-only preprocessing
takes $2^{2^{O(n)}}$ time and produces a library of at most $2^{n^{O(\log(2n))}}$ bits, and
the online additional time (including library access, with $B$-bit auxiliary operations
charged $\lceil B/\log_2(2n)\rceil$ units) is at most $2^{n^{O(\log(2n))}}$.
\end{theorem}

The query bound of Theorem~\ref{thm:unbounded} is achieved uniformly by a single search
algorithm (taking the first successful query depth) as $n\to\infty$, with no assumption on
the range or precision of $f$. Sections~\ref{sec:framework}--\ref{sec:closing} prove
Theorem~\ref{thm:unbounded}, building only on the specific foundational primitives of
Zhu~\cite{Zhu26} listed explicitly in Section~\ref{sec:zhu-imports}.

\subsection{Overview of the \texorpdfstring{$n^{5/2+o(1)}$}{n\string^(5/2+o(1))}-time algorithm}\label{sec:overview-time}

We outline the main ingredients behind Theorem~\ref{thm:subcubic}. For a small rational
discretization parameter $u = 10^{-j}$ ($j \ge 6$), we construct a uniform family of
Las Vegas algorithms such that for each eligible $j$ and $n\ge N_j$ (a computable cutoff),
the worst-case evaluation count and the additional time in expectation and with probability
at least $1-(2n)^{-10}$ are bounded by $n^{5/2 + O(u)}$ (with polynomial worst-case
additional time); we then deterministically select the latest completed eligible record with
$N_j\le n$ from scratch by simulating record generation for $h=\lceil\log_2(2n)\rceil$ bit
steps (with polynomial-in-$h$ selection and interpretation cost) to obtain $n^{5/2+o(1)}$. At fixed $j$,
ordinary separation slots number $\tO(n)$ (with amortized per-slot cost exponent
$3/2+O(u)$), while descent iterations are capped separately at
$T_* = \lceil n^{1+W_d+40t}\rceil = n^{3/2+O(u)}$ with amortized near-linear further work
per iteration (charging full inspections and proposal steps by portions).

\paragraph{Two-center cutting planes, moving quadratic patches, and dense clocks.}
Following the ring-family contraction framework~\cite{IwataFF01,DadushVZ21} and the
two-center cutting-plane method of Ene and Nguy\^en~\cite{EneN26}, the algorithm maintains
an incumbent set of value $\nu$, a partition $V$ of $[n]$ into $N$ blocks, and a directed
implication graph on $V$ whose arcs $u\to v$ hold for every \emph{protected} set (every set
with $f(S)\le\nu$). On the subspace of block-constant vectors in $[-1,1]^n$, we maintain two
analytic centers~\cite{AtkinsonV95}: the first accumulates greedy lower-support rows of the
shifted quotient function $G$ (with $G(\emptyset)=G(V)=0$ and $G(X)=f([X])-\nu$ for proper
nonempty $X\subsetneq V$) together with implication rows, while the second holds only
implication rows. Small local width at the first center produces a balanced combination of
live rows that extracts a new crossing implication from the second center's ordering in
$\tO(n)$ evaluations (unless the balance certificate triggers an immediate merger or
certifies an optimal endpoint); small width at the second center forces a directed
implication cycle,
whose blocks are merged via a smooth quadratic-penalty homotopy without discarding
historical rows.

To break the $\Theta(n^2)$ per-slot matrix-vector barrier without losing centering accuracy,
we replace the pure logarithmic barrier on each row anchored at slack $r$ by a $C^2$
\emph{moving quadratic-patch barrier}
\[
  -\log s + \chi\!\left(\frac{s/r-1}{\xi}\right)\!\left(\log(s/r)-(s/r-1)+\frac{(s/r-1)^2}{2}+\tau(s/r-1)\right),
\]
where $\chi$ is a $C^2$ cutoff equal to $1$ on $[-1,1]$ and $0$ outside $[-2,2]$, and
$\xi \asymp n^{-t/100}$ (with $t = 10^{-30}u$). Inside the core $|s/r-1|\le\xi$, the
barrier is exactly quadratic, so surviving core rows have affine gradients and constant
curvature. When a row leaves its core (detected near relative excursion $\xi/2$), it is
reanchored at reset with a matching tilt $|\tau|\le 20\xi^2$ that is ramped linearly back to
$0$. We organize updates along a dense hierarchy of clocks descending from $1-O(u)$ down to
$1/2 - O(u)$, handling entering batches through a thin signed-Woodbury regime up to size
$n^{0.85}$ and rebuilding full inverses every $\lceil n^{0.36}\rceil$ steps above $n^{0.85}$.
Charging births separately and core excursions to detected departures (each spending
$\Omega(\xi^2)$ Bregman motion while reanchoring perturbs the potential by $O(\xi^3)$), the
cumulative motion counter $N_* = nh + D_* + V_*$ (incorporating departures $D_*$ and the
total uniform absolute barrier variation $V_*$ from resets and tilts) bounds total entering
ramp steps by $O(N_* n^{-0.22})$ and keeps the sum of
truncated squared log-slack changes across disjoint intervals at $\tO(n)$.

\paragraph{Interactive display, multiscale spectral filters, and persistent guards.}
Between full refreshes, we split the whitened displacement into an explicit low-rank part
and an implicit subspace of dimension approaching $n^{1/2-O(u)}$. Using a multiscale
spectral filter governed by Gaussian mutual information (which telescopes across right
contractions with explicit substeps of width at most $10^{-6}u$), we decompose the
block-coordinate map across levels $s\in[0, [.497]]$ (in the bracketed notation
$[x]=x_0+(x-x_0)u$ of Section~\ref{sec:t01}) as
\[
  JA = C + \sum_s \beta_s R_s\T E_s^o,
\]
where $C$ is a directly maintained correction, each $E_s^o$ is a filtered edge library of
controlled operator norm, and each $R_s$ is a sparse flow matrix built from randomly shifted
padded grids (in the spirit of metric decompositions~\cite{FakcharoenpholRT04}) satisfying
$\|R_s(e_i-e_j)\|_1 \le \polylog(n) D'_{ij}$. Instead of materializing $e_s = E_s^o z$, we
maintain persistent descent variables $g_s$ inside narrow boxes around $e_s$, displaying an
approximate center $x$ in $\tO(n)$ time with display error decomposing into the point-learner
error plus $\sum_s \beta_s R_s\T(g_s - e_s + \epsilon_s)$, where $\epsilon_s$ is the
derivative discrepancy.

Sorting $x$ yields a greedy vector $b$ whose display error drives either a projected
gradient step on a weighted dyadic error potential in $g_s - e_s$ (for well-spread loads) or
a witness-probe round (for concentrated loads). On concentrated loads, we build a short list
of $\polylog(n)$ witness probe directions $B_{:,1},\dots,B_{:,r}$ dominating the pairwise
block gaps of a direction $\phi$ aligned with $R_s b$. Whenever an inspection certifies a
lower support $b_g\T x_* \ge -D_g$ at the true center without accepting or cutting, we
install $(b_g, D_g, \phi, \{B_{:,j}\})$ as a \emph{persistent guard}. On subsequent
iterations, if $b_g\T x < -3D_g$ we negate $b_g$ for immediate feedback; otherwise we query
the prefixes of $x, x\pm B_{:,j}, x-\delta_*\phi$ and update the incumbent on all of them.
Combining the wave-operator cone inequality
$\frac12(F(x+\delta_*\phi)+F(x-\delta_*\phi)) \le \max_{j,\pm} F(x\pm B_{:,j})$ with the
stored support on $x+\delta_*\phi$, nonnegativity on the auxiliary order $x-\delta_*\phi$,
and the large pairing $b_g\T\phi$ forces the raw scale to more than double
($M_0 \ge (\delta_* b_g\T\phi - 3D_g)/2 > 2D_g$) upon every replacement. Hence each state
builds and installs at most $O(\log n)$ new probe lists (though an installed guard may be
reused across many descent iterations, bounded separately by the stopped potential
argument).

\paragraph{Rational rectangular products, coordinate ladders, and short-library exits.}
Reaching exponent $5/2+o(1)$ relies on rectangular matrix products at the limiting flatness
threshold. Adapting Uzna\'nski's polynomial-product bound~\cite{Uznanski26} together with
rational tensor rank separation and binary-form splittings~\cite{Strassen88,OpenAI26rect,OpenAI26}
gives a uniform rational fixed-point implementation with exponent
\[
  \mathcal{U}(x,y,z) = x + y + \frac{((x+y)z - xy)_+^2}{4xyz} \qquad (x\ge y\ge z > 0),
\]
including the square exponent $9/4$ and flatness $\mathcal{U}(1,r,k) = 1+r$ whenever
$k(1+r)\le r$. At the limiting level dimensions $r = 1-s$ and $k = 1/2 - s$, the non-strict
inequality $(1/2-s)(2-s) \le 1-s$ holds across $[0,1/2]$ (with equality at $s=0$, and
finite-$u$ side displacements handled by tensor slicing). We pair this with tensorized pilot
trees, pre-allocated refresh and library sign blocks, nested coordinate ladders (in gaps
$\le O(u)$ down to $O(u)$) for both fits and inspections, multisource Dijkstra
exponential-shift common linear fits, and birth-coordinate caching for short-library exits
(tiling exit aggregations at each library clock $n^{q_s}$ of Section~\ref{sec:t03}).

\paragraph{Adaptive internal privacy via the Private Gram lemma.}
Because new implicit columns and retained point-learner rows depend adaptively on earlier
sketched estimates, standard non-adaptive sketching bounds fail. For scalar measurements we
use a hidden signed Walsh rotation with zero-third-cumulant signed Poisson jumps and
likelihood-score supermartingales (in the spirit of adaptive data
analysis~\cite{DworkFHPRR15,BassilyNSSSU16}). For bilinear matrix queries at the $n^{5/2}$
limit, we prove a new \emph{Private Gram lemma} (Section~\ref{sec:t07}) using a private Haar
rotation partitioned into $m$ blocks of width $n^z$ (with secret random block assignment for
capacity $q\le 1/6$ and balanced assignment for $q>1/6$). Its proof combines four analytic
ingredients proved self-containedly in Part~I: a Brascamp--Lieb midpoint variance inequality
for log-concave potentials (cf.~\cite{Prekopa73,CarlenCEL11}), tangent-extended scalar
log-likelihood tilts, a single-assignment switch in prior standard-normal coordinates with
common-score subtraction and normalized trace H\"older bounds, and plane-rotation integration
by parts against a Lipschitz cutoff on the Haar group. Together with multi-period historical
point learners and Schur-complement retention (akin to~\cite{CohenMP16}), this controls
adaptive bilinear errors up to capacity $q\le 1/2+u$ within the $n^{3/2+O(u)}$ per-slot
budget.

\paragraph{Two-copy variable dictionaries, primal-dual strips, and uniform Las Vegas certification.}
In the middle filtering levels $[[.252],[.495025]]$ (with gap $\Delta = (S-s)/2$ and center
sampling rate $n^{-T}$, $T = 2\Delta + [.008]$), we construct complete physical probes
directly using four mechanisms:
\begin{enumerate}
\item \emph{Middle-cell sampling and two-copy variable dictionaries (Sections~\ref{sec:t14}--\ref{sec:t15}).}
  We pin cell deviations and averages to dictionary vectors with error $n^{-\Delta-O(u)}$
  and stop root-Gram caching at a variable cutoff $P_* = 0.27$ ($s<0.365$) or
  $P_* = 0.5 - 1.6(0.5-s)$ ($s\ge 0.365$). For $s\ge 0.365$, a single late jump classifies
  large changes into a second orthogonal dictionary copy of size $n^{b_*}$ with
  $b_* = S + P_* + [.0006] < 1-T$, avoiding any dense Gram on the second copy while controlling all pairwise
  gaps.
\item \emph{Two-sided sparse hashing and smooth ridge signing (Sections~\ref{sec:t13} and~\ref{sec:t16}).}
  Signed two-sided hash tables with $n^{0.75+u}$ buckets (for $s\le 0.43$) and cached
  $n^{0.79}$/$n^{0.59}$ bucket tables (above $0.43$) decode heavy dictionary entries without
  dense products. On sparse price sums, replacing any gapless spectral projector by the
  smooth ridge operator $B = A'(A'+HI)^{-1}$ keeps operator and Frobenius budgets controlled
  directly on fixed-point grids.
\item \emph{Primal-dual strip separation and regularized leverage paths (Sections~\ref{sec:t17}--\ref{sec:t19}).}
  A Frank--Wolfe dual solver decomposes normalized middle loads against dictionary strips in
  $\lceil n^{1/2-O(u)}\rceil$ steps using randomized reverse-incidence rebuilds, dyadic
  magnitude sampling for central outputs, and second-copy priority repairs. Probe path
  histories use a regularized leverage-weight iteration (in the spirit
  of~\cite{CohenCLY19}, proved internally via concavity of reciprocal leverage and hence
  log-convexity of leverage on nonzero rows) to keep internal path steps quadratic without
  spending screening coins.
\item \emph{Fast offline witness reconstruction, deterministic certification, and uniform diagonalization (Sections~\ref{sec:t21}--\ref{sec:t22}).}
  Once a randomized trial finishes, an offline pass reconstructs approximate represented
  centers and rounded pause balance weights using a two-level outer/sub-batch master proxy
  ($n^{0.750}$ and $n^{0.655}$, so each $9/4$-exponent solve fits within $n^{5/2}$), and a
  deterministic exact verifier checks all submitted greedy witnesses, balance certificates,
  and implication cycles in $\tO(n^2)$ evaluations and $O(n^{2.251})$ time. Deterministically
  selecting the latest completed eligible program record with $N_j\le n$ over $u=10^{-j}$
  (within $h$ bit steps of record generation) and running $O(\log n)$ independent capped
  trials (with an unpatched
  deterministic two-center fallback if all trials fail) yields exact Las Vegas correctness
  with $n^{5/2+o(1)}$ worst-case evaluations and $n^{5/2+o(1)}$ additional time in
  expectation and with probability at least $1-(2n)^{-10}$ (and polynomial worst-case
  additional time).
\end{enumerate}

\subsection{Overview of the \texorpdfstring{$n^{5/3+o(1)}$}{n\string^(5/3+o(1))}-query algorithm}\label{sec:overview-queries}

We now outline the proof of Theorem~\ref{thm:unbounded}, which builds directly on
Zhu's~\cite{Zhu26} finite-prior framework for subquadratic query complexity.

\paragraph{Single-family direct bootstrap from Zhu's solver.}
Our fixed-step bootstrap theorem (Theorem~\ref{thm:p2-step}) takes as input any family of
finite randomized query trees with homogeneous polynomial-bit rational affine-sign
comparisons, per-input minimizer success probability at least $2/3$, and query bound
$O(m^{a_0})$ for $a_0 = 5/3 + s$ with $s \in (0, 1/3 - 10^{-6}]$ (upgraded to return the
inclusion-least minimizer via an infinitesimal cardinality perturbation and finite-prior
minimax transfer~\cite{Zhu26}). Starting directly from Zhu's~\cite{Zhu26} base solver at
$s_0 = 1/3 - 10^{-6}$, we set $\delta_0 = 0.997s$, $C = 3 + 0.01527s + \delta_0 =
3 + 1.01227s$, $C' = C + 0.00001s$, and $k = n^{1/C}$, separating global recursive solver
costs from local geometric margins so that local margins remain small even on the very first
step. One step yields a new rational-tree family of query complexity $O_s(n^{2-1/C'})$,
contracting the excess $s$ to $s_{\mathrm{next}} = \frac{1.01228s}{3(3+1.01228s)} < s/8$.

Within each epoch of a fixed bootstrap step, we maintain the ordinary posterior $\mu$ on
public query answers (fixed affine signs, ratio coins, and public randomness, without
conditioning on exact real query values), a decreasing hidden retention flag $G$ excluding
atypical worlds (with live posterior loss at most $D = k^{x+10t}/n$, so $nD = k^{x+10t}$
is compared against the $k^{C-2}$ scale), and an information potential combining entropy, negated
convex Huber terms (whose Bregman divergences contribute positively to the potential drop),
and positive log-determinants of ridge-regularized residual covariance matrices. At each live decision we run a profitable experiment if one exists. Each started batch is
charged at least one query (repeating the empty-set reading if necessary), and with records
frozen profitability requires an expected potential drop at least $k/n$ times this same
expected charge. We account separately for maintenance and sampling, and stop at the global
query horizon $H_{\mathrm{hor}} = \lceil n^2\rho^{16}/k\rceil$; the stopped estimates make
cutoff failure negligible. At a no-gain decision we apply pending exclusions and test for
return; if the test fails and a required pass is unfinished, we perform it and reenter the
checks. With no work pending, failure of the incumbent return test gives
$\Prb(\Theta>0\mid G)\ge 1/20$, whereas the closing comparisons force the normalized
retained expectation $\Nav{\Theta} = \E[\1_{\Theta>0}\mid G]$ to be $o(1)$ (by bounding
the normalized expectation of every summand of $\Theta$ by $o(1)$), yielding a
contradiction. The horizon and amplification fit $O_s(n^{2-1/C'})$ queries.

\paragraph{Four mechanisms reaching the $5/3$ exponent.}
As $s\to 0$ ($C\to 3$, $n=k^3$), several structural constraints tighten simultaneously: the
nominal epoch query scale $k^{C-1}\to k^2$ (with expected birth allowance $Lk^{C-1+5t}$ at
fixed $s>0$), the rejection budget $nD = k^{x+10t}$ versus
$k^{C-2}$, and the boundary between online learning and tuple contraction across moving
slabs. We overcome these barriers with four components:

\begin{enumerate}
\item \emph{Gaussian cutting planes on greedy orders (Section~\ref{sec:cuts}).}
  Working in the direct sum of original atom minors with immutable original coordinates, we
  run an $O(k)$-query cutting plane at each step: choose a deep point of the restricted
  log-concave measure (via a Pr\'ekopa--Gr\"unbaum centroid
  contraction~\cite{Prekopa73,Grunbaum60} and $2^{-\poly(n)}$ grid integration), read
  whole-block greedy vectors, and on each positive-score step cut through the deep point
  using the rounded normalized greedy read as normal, while an immutable Kantorovich
  relaxation supplies a common separating dual field $w$ used to translate the comparison
  law. Intra-atom pairs are merged only when their representative gap is
  tiny and every separating union in either orientation exceeds $M$ times the current LP
  value, preserving first-split feasibility on every subset. Above the high-threshold regime
  $\eta R_0 \gg k^{c_0} P A_s^\circ U_{\mathrm{box}}$ (for a fixed positive power $c_0$), a
  Hamming-penalized submodular residual guarantees that, under the hypotheses of
  Theorem~\ref{thm:p2-cuts-mass} on the comparison vector and noise (half-box concentration,
  deterministic noise-ball containment, block constancy, and the extension/penalty bounds),
  every target measure $\mathsf{Q}$ retains mass at least $\exp(-2D'-2)$ (including a
  post-cut cube check), where $D' = \DKL(\mathcal{L}(z-\eta w+e')\|\mathsf{Q})$. Applying this lower bound to the
  cutting law $\mathsf{Q}=\mathsf{P}$ forces the entropy inequality
  $2D'+2 \ge T\log(1/0.92)$ against the $0.92^T$ cut decay, which is contradicted for
  growing $T$ by the separately constructed comparison with $D'=o(T)$ in
  Section~\ref{sec:closing}.

\item \emph{Endpoint-factored star sampling and recentered discrepancy boxes
  (Sections~\ref{sec:geometry} and~\ref{sec:prices}).}
  We organize birth partitions, reservations ($H_0, H_1$), a two-phase off-diagonal
  crossing density calendar, ramps, and passage installations whose successive slacks $S,S'$
  satisfy $|S-S'| \le o(1) + O(k^{-0.01})(S+S')$ (so undoing the installations costs
  $o(1)(1+\Lambda)$ in normalized expectation). Using modified-clock center lists, we split each difference into two legs through a
  common center, sample independently across endpoints, and group all legs at each endpoint
  before squaring, yielding a single inverse inclusion-rate factor in the variance bound for
  each bin, and calibrate aligned Gaussian targets via a whole-forest lower bound. For
  exchange pricing, consecutive conditional variances and minimax discrepancy boxes are
  paired with recentered continuations that redistribute clipped child mass down the record
  tree and charge only incremental divergence.

\item \emph{Adaptive Laplace translations and all-rank trained tuples
  (Section~\ref{sec:learning}).}
  Separating stationary, mild transient, moving, and discarded exposure populations, we
  handle moving exposures (on $h+b\le 2+0.00003s$ and $u\le 1+0.00001s$) across the
  installed regimes $f_0 = 1/3+0.012s$, $U = 0.70055$, $1-0.01s$, and $1+0.00001s$: after the
  finish and pass-all checks, trained ranks through $u=1-0.01s$ examine a fresh permutation
  prefix of length $\lceil N k^{-j}\rceil$ (passing all frozen qualifiers if fewer than
  $\lceil k^u\rceil$ qualify), whereas the untrained upper range uses independent dyadic
  inclusion at rate $\pi\in[k^{-j},\min(1,2k^{-j})]$ and the $\lceil 2\pi k^h\rceil$-th
  largest qualifying sampled score, zero if absent (and discarding moving exposures above
  $h+b > 2+0.00003s$ or $u > 1+0.00001s$, with unconditional entrance at $j=1$ passing all
  at $u=C-2+5t$). (In the limit $s\to 0$, standard
  Gaussian online learning stalls near $2/3$, while tuple contraction enters near $7/10$;
  the adaptive Laplace tradeoff reaches a limiting diagnostic near $19/27$ under retuning,
  and our installed tournament stops at $U = 0.70055$.) For $f_0 \le u \le U = 0.70055$, we
  run a batch tournament adding history-dependent Laplace translations
  $k^{-0.075}V_1 Y + k^4 U_1 Y'$ built by greedily extracting unit directions $V$ aligned
  with earlier residuals and appending $z_i/\|z_i\|$ (when $z_i\ne 0$). Because Laplace
  shifts bound directional log-density derivatives uniformly on any realized cut region
  $K_i$ (yielding a bound along $z_i/\|z_i\|$, multiplied by $\|z_i\|$ in the original
  pairing), online updates stay nearly orthogonal to earlier updates, controlling the
  probabilistic corruption count uniformly in hindsight. Representing Laplace variables as
  Gaussian scale mixtures $\mathcal{N}(0,2E)$ preserves the comparison entropy bound at
  $z_*$. Across every rank in $0.70055 < u \le 1-0.01s$, a trained 13-step
  tuple-contraction ladder with rejected-record hitting lists, double-weight updates, and
  saved policies carries moving exposures to $1-0.01s$, followed by a short upper tuple
  range $1-0.01s < u \le 1+0.00001s$ retaining both solver arms.

\item \emph{Four-range grouped recovery, banded replay, and uniform limit search
  (Sections~\ref{sec:framework} and~\ref{sec:closing}).}
  Grouped recovery handles incoming counts across four regimes: low
  ($m_0 \le m \le 2/3-0.005s$) via grounded Gaussian cuts and recorded-inequality search;
  intermediate ($2/3-0.005s < m \le 1-0.014s$) via balanced Lipschitz/incident-norm flows
  and joint two-witness halving; short ($1-0.014s < m \le 1+0.00002s$) via graded supports
  and integer hypothesis elimination; and above $1+0.00002s$ via undeleted candidate
  iteration. Combined with a preliminary large-group pass ($H = 4/3+0.020s+\delta_0$) and
  publicly banded replay descending the global normalized slack $\Lambda$ to the terminal
  previous-miss rule, this forces $\Nav{\Theta}=o(1)$, contradicting $\Nav{\Theta}\ge 1/20$.
  Finally, a single uniform algorithm searches increasing query depths $q=1,2,\dots,n^2$
  with coefficient bit budget $b' = n^{\lceil\log_2(2n)\rceil}$, scanning all
  $2^{O((j+1)(b'+1))}$ linear forms at depth $j$ (bounding the total number of realizable
  sign patterns across all faces by $2^{O((j+1)^2(b'+1))}$ via hyperplane-arrangement region
  counting), yielding $n^{5/3+o(1)}$ worst-case queries and failure probability at most
  $2^{-2^{4\sqrt{\log_2(2n)}}}$.
\end{enumerate}

\paragraph{Organization.}
Section~\ref{sec:prelim} establishes notation, computational models, basic properties of
submodular functions, metric quadratic majorants, and the exact primitives imported from
Zhu~\cite{Zhu26}.

Part~I (Sections~\ref{sec:t01}--\ref{sec:t22}) proves Theorem~\ref{thm:subcubic} in
self-contained modular units: Sections~\ref{sec:t01}--\ref{sec:t03} establish the arithmetic
model, rational rectangular products $\mathcal{U}(x,y,z)$, analytic variance/spectral tools,
two-center moving quadratic-patch dynamics, and the level schedule;
Sections~\ref{sec:t04}--\ref{sec:t06} construct multiscale spectral filters, tensor pilots,
coordinate ladders, common linear fits, and short-library exit caches;
Sections~\ref{sec:t07}--\ref{sec:t09} prove the adaptive scalar tape and Private Gram lemma,
nested point reconstruction, and multi-period historical learners;
Sections~\ref{sec:t10}--\ref{sec:t13} develop the display, persistent guard, ordinary
descent, preliminary rectangles, successive prices, and free coordinates;
Sections~\ref{sec:t14}--\ref{sec:t16} build middle-cell sampling, two-copy variable
dictionaries, and two-sided sparse hashing; Sections~\ref{sec:t17}--\ref{sec:t19} develop
primal-dual strip separation, complete probe signing, and regularized leverage path
corrections; and Sections~\ref{sec:t20}--\ref{sec:t22} discharge the separation contract,
prove deterministic verification with fast offline recovery and bounded fallback, and
complete finite precision and uniform Las Vegas program selection.

Part~II (Sections~\ref{sec:framework}--\ref{sec:closing}) proves Theorem~\ref{thm:unbounded}:
Section~\ref{sec:framework} sets up the direct-from-Zhu parametric bootstrap, chronological
epoch process, positive-log-det potentials, stop ledger, and uniform limit compilation;
Section~\ref{sec:geometry} develops birth partitions, reservations, center updates, density
calendar, ramps, and passage comparisons; Section~\ref{sec:prices} handles sign-chain
solves, base samplers, endpoint-factored stars, aligned calibration, recentered exchange
pricing, and rank pruning; Section~\ref{sec:cuts} proves the Gaussian cutting-plane
conditional mass theorem; Section~\ref{sec:learning} presents adaptive Laplace-translation
learning and the trained tuple contraction ladder; and Section~\ref{sec:closing} proves the
two closing comparisons, four-range grouped recovery, preliminary pass, banded replay, and
the closing contradiction.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Submodular functions, minors, and the inclusion-least minimizer.}
Let $n\ge 1$ and write $[n]=\{1,\dots,n\}$. A function $f\colon 2^{[n]}\to\R$ is
\emph{submodular} if
\[
  f(A)+f(B)\ge f(A\cup B)+f(A\cap B) \qquad\text{for all } A,B\subseteq[n].
\]
Equivalently, $f$ satisfies \emph{diminishing returns}: for all $A\subseteq B\subseteq[n]$
and $i\in[n]\setminus B$, $f(A\cup\{i\})-f(A) \ge f(B\cup\{i\})-f(B)$. Subtracting the
constant $f(\emptyset)$ leaves all minimizers and all marginal differences unchanged;
whenever convenient (in particular throughout Part~II), we work with the normalized function
$f(\emptyset)=0$. If $A$ and $B$ both minimize $f$, then
$f(A\cup B)+f(A\cap B)\le f(A)+f(B)=2\min f$, so both $A\cup B$ and $A\cap B$ are also
minimizers. Hence the family of minimizers is a lattice under union and intersection and has
a unique \emph{inclusion-least minimizer}
\[
  X^*(f) = \bigcap\arg\min_{S\subseteq[n]} f(S),
\]
which we identify with its indicator vector $X^*\in\{0,1\}^n$.

For disjoint sets $P,C\subseteq[n]$, the \emph{normalized minor} of $f$ on $C$ in the
context of $P$ is the submodular function $f^P\colon 2^C\to\R$ defined by
\[
  f^P(U) = f(P\cup U) - f(P) \qquad (U\subseteq C),
\]
which satisfies $f^P(\emptyset)=0$. For a partition $\mathcal{P}$ of $[n]$ into \emph{blocks}
(or \emph{atoms}), the \emph{quotient} function $f/\mathcal{P}\colon 2^{\mathcal{P}}\to\R$
evaluates $f$ on unions of blocks and is again submodular. Whenever a quoted atom is expanded
into its constituent elements, it is evaluated in the actual preceding context of earlier
atoms in the ambient order. We fix an immutable global tie-breaking order on $[n]$ (say
$1<2<\dots<n$) for all remaining coordinate ties. Every prefix and auxiliary set used as a
candidate solution is evaluated directly in the original table $f$.

\paragraph{Oracle and computational models.}
An algorithm accesses $f$ solely through an \emph{evaluation oracle} returning the exact
real number $f(S)$ on any queried set $S\subseteq[n]$, with no assumption on the range,
sign, or bit precision of $f$. Additions, subtractions, and comparisons of oracle values
have unit cost; operations on a $B$-bit auxiliary integer cost $\lceil B/\log_2(2n)\rceil$
units. In Part~I (Theorem~\ref{thm:subcubic}), each query is specified by modifying an
explicit $n$-bit membership array, and all array edits, random bits, and preprocessing are
counted in the additional running time. In Part~II (Theorem~\ref{thm:unbounded}), we study
the range-independent value-query model with unrestricted auxiliary computation, while also
recording explicit bounds on size-only preprocessing time, compiled library size, and online
additional time.

\paragraph{Greedy bases, Lov\'asz extension, and widths.}
Given a bijection (ordering) $\pi\colon[n]\to[n]$ of the ground set, write
$S^\pi_j = \{\pi(1),\dots,\pi(j)\}$ for the $j$-th prefix ($S^\pi_0=\emptyset$). Edmonds'
\emph{greedy marginal vector} $g^\pi\in\R^n$ is defined coordinatewise by
\[
  g^\pi_{\pi(j)} = f(S^\pi_j) - f(S^\pi_{j-1}) \qquad (1\le j\le n),
\]
requiring $n+1$ value queries to compute in full. By diminishing returns, for every
$S\subseteq[n]$ we can enumerate $S = \{\pi(j_1),\dots,\pi(j_r)\}$ with
$j_1<\dots<j_r$ and telescope
\begin{align*}
  g^\pi(S) &= \sum_{a=1}^r \bigl(f(S^\pi_{j_a})-f(S^\pi_{j_a-1})\bigr) \\
  &\le \sum_{a=1}^r \bigl(f(\{\pi(j_1),\dots,\pi(j_a)\})-f(\{\pi(j_1),\dots,\pi(j_{a-1})\})\bigr)
  = f(S)-f(\emptyset),
\end{align*}
with equality when $S$ is a prefix $S^\pi_j$ (and in particular $g^\pi([n])=f([n])-f(\emptyset)$).
Thus $g^\pi$ belongs to the \emph{base polytope}~\cite{Edmonds70}
\[
  B(f) = \bigl\{y\in\R^n : y(S)\le f(S)-f(\emptyset)\text{ for all }S\subseteq[n],\;
  y([n])=f([n])-f(\emptyset)\bigr\},
\]
where $y(S)=\sum_{i\in S}y_i$. Given $x\in\R^n$, let $\pi$ be the \emph{stable decreasing
order} of $x$ (ordering $x_{\pi(1)}\ge\dots\ge x_{\pi(n)}$ and breaking ties by the fixed
ground-set order). Telescoping level sets gives, for every $y\in B(f)$,
\begin{align*}
  y\cdot x
  &= \sum_{j=1}^{n-1} (x_{\pi(j)}-x_{\pi(j+1)})\,y(S^\pi_j) + x_{\pi(n)}\,y([n]) \\
  &\le \sum_{j=1}^{n-1} (x_{\pi(j)}-x_{\pi(j+1)})\bigl(f(S^\pi_j)-f(\emptyset)\bigr)
      + x_{\pi(n)}\bigl(f([n])-f(\emptyset)\bigr)
  = g^\pi\cdot x,
\end{align*}
because $x_{\pi(j)}-x_{\pi(j+1)}\ge 0$ for $1\le j\le n-1$ and $y([n])=f([n])-f(\emptyset)$
(even when $x_{\pi(n)}<0$). This defines the \emph{Lov\'asz extension}~\cite{Lovasz83}
$F\colon\R^n\to\R$,
\[
  F(x) = g^\pi\cdot x = \max_{y\in B(f)} y\cdot x,
\]
which is convex, piecewise linear, and positively homogeneous, and satisfies
$F(\1_S)=f(S)-f(\emptyset)$ for every $S\subseteq[n]$. For $x\in[0,1]^n$, adding weight
$1-x_{\pi(1)}\ge 0$ on the empty set expresses $F(x)+f(\emptyset)$ as a convex combination
of values $f(S^\pi_j)$ ($0\le j\le n$), yielding
$\min_{x\in[0,1]^n} F(x) = \min_{S\subseteq[n]} f(S) - f(\emptyset)$. We write $F_h$ for the
Lov\'asz extension of a minor $h$.

For a point $q\in\R^n$ and an ordering $\pi$, the \emph{order slack} is
$\ell(q,\pi) = F(q) - g^\pi\cdot q \ge 0$, which vanishes whenever $\pi$ orders $q$
nonincreasingly. For a center $q\in\R^n$ and perturbation $v\in\R^n$, the \emph{symmetric
second difference} is $J_q(v) = F(q+v)+F(q-v)-2F(q)\ge 0$. For $S\subseteq[n]$, the
\emph{symmetric width} of $f$ across $S$ is
\[
  D_f(S) = f(S)+f([n]\setminus S)-f(\emptyset)-f([n]) \ge 0,
\]
and we write $D_f^{\max} = \max_{S\subseteq[n]} D_f(S)$.

\paragraph{Transport, endpoint-weight, and quadratic majorant norms.}
Let $d=(d_{ij})_{i,j\in[n]}$ be a finite nonnegative pseudometric on $[n]$. For a zero-sum
vector $y\in\R^n$ ($\sum_{i=1}^n y_i = 0$), the \emph{Kantorovich transport norm} is
\[
  \mathcal{W}_d(y) = \sup\bigl\{u\cdot y : u\in\R^n,\; |u_i-u_j|\le d_{ij}\text{ for all }i,j\bigr\},
\]
which by linear programming duality equals the minimum cost $\sum_{i,j} d_{ij} f_{ij}$ of a
nonnegative flow transporting the positive part of $y$ to its negative part. For a general
vector $y\in\R^n$ with arbitrary sum, we augment $[n]$ by a dummy vertex $\star$ with
nonnegative cap lengths $d_{i\star}$, form the shortest-path closure $\bar d$ on
$[n]\cup\{\star\}$ (so $\bar d$ is a pseudometric satisfying the triangle inequality on all
triples including $\star$), balance the vector by setting $\tilde y_\star = -\sum_{i=1}^n y_i$,
and define $\mathcal{W}_{\bar d}(\tilde y)$ via duality on $([n]\cup\{\star\},\bar d)$ with
$u_\star = 0$ (which enforces $|u_i|\le \bar d_{i\star}$ and $|u_i-u_j|\le \bar d_{ij}$).
When we work on the quotient by exact zero-distance classes $\{i,j:\bar d_{ij}=0\}$,
$\mathcal{W}_{\bar d}$ is a norm; on the original space it is a seminorm. We define
$\Lip_d(u) = \max_{i\ne j} |u_i-u_j|/d_{ij}$ when the ground set has at least two labels
(taking $0/0=0$ and $a/0=+\infty$ for $a>0$), and $\Lip_d(u)=0$ on a ground set with fewer
than two labels, and $\mathcal{W}_d(f) = \max_{\pi,\sigma} \mathcal{W}_d(g^\pi - g^\sigma)$. Note that
$\mathcal{W}_d$ is kept notationally distinct from the sampled scalar weight $W$ used in
Section~\ref{sec:prices}.

Given a finite pseudometric space $(I,d)$ ($|I|\le n$) partitioned into atoms $\mathcal{A}$,
let $\mathcal{V}_{d,\mathcal{A}}\subseteq\R^I$ be the subspace of \emph{class-constant}
vectors: those $u\in\R^I$ satisfying $u_i = u_j$ whenever $i,j$ lie in the same atom
$A\in\mathcal{A}$ and $d_{ij}=0$. (Equivalently, we identify exact zero-distance pairs inside
each atom into equivalence classes while retaining each original label with its own weight
slot in $\R^I$, or push demands forward by summation when working on class representatives.)
On $\mathcal{V}_{d,\mathcal{A}}$ (modulo additive constants on each atom $A\in\mathcal{A}$,
grounding each atom separately in internal comparisons), the \emph{endpoint-weight seminorm}
is
\[
  E_{2,d}(u) = \inf\Bigl\{\|w\|_2 : w\in\R_{\ge 0}^I,\;
  |u_i - u_j| \le (w_i+w_j)d_{ij}\text{ for all } A\in\mathcal{A}\text{ and }i,j\in A\Bigr\}.
\]
(Note that if $u\notin\mathcal{V}_{d,\mathcal{A}}$, no finite $w$ is feasible and
$E_{2,d}(u)=+\infty$; if an atom $A$ has no positive intra-atom distances, its contribution
is $0$ on $\mathcal{V}_{d,\mathcal{A}}$.) For any vector $g\in\R^I$ having zero total on
every atom ($\sum_{i\in A} g_i = 0$ for all $A\in\mathcal{A}$), the \emph{incident-flow
seminorm} $M_d(g)$ is the infimum of $\bigl(\sum_{i\in I} c_i^2\bigr)^{1/2}$ over
antisymmetric intra-atom flows ($f_{ji}=-f_{ij}$, $f_{ij}=0$ across distinct atoms,
$\sum_{j\in A} f_{ij}=g_i$), where $c_i = \sum_{j\in A} |f_{ij}| d_{ij}$ is the total flow
cost incident to $i$ (so $M_d(e_i-e_j)=0$ whenever $i,j\in A$ have $d_{ij}=0$, making $M_d$
a norm on the dual of $\mathcal{V}_{d,\mathcal{A}}$ modulo atom constants).

To verify that $M_d$ is indeed the exact dual norm of $E_{2,d}$ on $\mathcal{V}_{d,\mathcal{A}}$
modulo atom constants, let $g\in\R^I$ have zero total on each atom. For any feasible flow
$f$ with incident costs $c$ and any $u\in\mathcal{V}_{d,\mathcal{A}}$ with feasible weights
$w$, antisymmetry and Cauchy--Schwarz give
\[
  g\cdot u = \frac12\sum_{A\in\mathcal{A}}\sum_{i,j\in A} f_{ij}(u_i-u_j)
  \le \frac12\sum_{A\in\mathcal{A}}\sum_{i,j\in A} |f_{ij}|(w_i+w_j)d_{ij}
  = \sum_{i\in I} c_i w_i \le \|c\|_2 \|w\|_2,
\]
so $\sup\{g\cdot u : u\in\mathcal{V}_{d,\mathcal{A}},\, E_{2,d}(u)\le 1\} \le M_d(g)$.
Conversely, let $K\subseteq\R_{\ge 0}^I$ be the upward closure of the set of incident-cost
vectors $c$ arising from feasible intra-atom flows realizing $g$ (sending all excess flow
across zero-distance edges at cost $0$ and working on the finite positive-distance graph).
Then $K$ is nonempty, convex (by convex combinations of flows and the triangle inequality),
and closed (since bounded incident cost bounds every positive-edge flow). Let $c^*\in K$
minimize $\|c\|_2$ over $K$. If $c^*=0$, then $M_d(g)=0$ and duality holds trivially.
Otherwise set $w^* = c^*/\|c^*\|_2$, so $\|w^*\|_2=1$. By convexity of $K$, differentiating
$\|c^*+\tau(z-c^*)\|_2^2$ at $\tau=0^+$ gives $w^*\cdot z \ge w^*\cdot c^* = \|c^*\|_2$ for
every $z\in K$. Now apply Kantorovich transport duality (Proposition~\ref{prop:zhu-imports},
item~2) on each atom $A\in\mathcal{A}$ with edge lengths $\ell_{ij} = (w^*_i+w^*_j)d_{ij}$
(taking shortest-path closure inside $A$, which leaves linear minimum-cost flow unchanged):
the minimum transport cost of $g|_A$ under $\ell$ equals
$\inf_{z\in K} \sum_{i\in A} w^*_i z_i$, so summing over $A\in\mathcal{A}$ yields a potential
$u^*\in\mathcal{V}_{d,\mathcal{A}}$ satisfying $|u^*_i-u^*_j|\le (w^*_i+w^*_j)d_{ij}$ for
all $i,j\in A$ (hence $E_{2,d}(u^*)\le \|w^*\|_2=1$) and
$g\cdot u^* = \inf_{z\in K} w^*\cdot z = \|c^*\|_2 = M_d(g)$. This proves exact duality.

When a representative $r_A\in A$ and a dummy cap $d_{r_A,\star}>0$ are fixed for each atom
$A\in\mathcal{A}$, the \emph{grounded} endpoint-weight norm on $\mathcal{V}_{d,\mathcal{A}}$
is $E^{\mathrm{gr}}_{2,d}(u) = \bigl(E_{2,d}(u)^2 + \sum_{A\in\mathcal{A}} u_{r_A}^2/d_{r_A,\star}^2\bigr)^{1/2}$.

\begin{lemma}[Public quadratic majorant for $E_{2,d}$]\label{lem:e2-quad}
Let $(I,d)$ be a finite pseudometric space of size $|I|\le n$ together with a public atom
partition $\mathcal{A}$, and suppose all positive intra-atom distances lie in
$[d_{\min}, \mathrm{diam}_d(I)]$ with polynomial aspect ratio
$\mathrm{diam}_d(I)/d_{\min} \le n^{O(1)}$. There exists an explicit public positive
semidefinite quadratic form $B_d(u)^2$ (computed from $d$ and $\mathcal{A}$ alone, vanishing
on atom-constant vectors) such that for every class-constant vector
$u\in\mathcal{V}_{d,\mathcal{A}}$,
\[
  E_{2,d}(u) \le B_d(u) \le P\, E_{2,d}(u),
\]
where $P = O(\log^2(2n))$. Moreover, adding the representative squares
$\sum_{A\in\mathcal{A}} u_{r_A}^2/d_{r_A,\star}^2$ to both sides yields a public quadratic
norm $B^{\mathrm{gr}}_d(u)$ on $\mathcal{V}_{d,\mathcal{A}}$ (positive definite on the
within-atom zero-distance quotient) satisfying
$E^{\mathrm{gr}}_{2,d}(u) \le B^{\mathrm{gr}}_d(u) \le P\, E^{\mathrm{gr}}_{2,d}(u)$ for
all $u\in\mathcal{V}_{d,\mathcal{A}}$.
\end{lemma}

\begin{proof}
Work separately on each atom $A\in\mathcal{A}$ while keeping all original labels $i\in A$
(preserving label multiplicities inside zero-distance classes). If $A$ has no positive
intra-atom distances, assign $A$ zero contribution; then $E_{2,d}$ and $B_d$ both vanish on
$\mathcal{V}_{d,\mathcal{A}}$ restricted to $A$. Otherwise let $\mathcal{R}$ be the set of
powers of two $r = 2^q$ from the largest power strictly below $d_{\min}/2$ to the smallest
power strictly above $2\,\mathrm{diam}_d(I)$; since the aspect ratio is polynomial in $n$,
$|\mathcal{R}| = O(\log(2n))$. For each scale $r\in\mathcal{R}$, construct a padded random
partition~\cite{FakcharoenpholRT04} of $A$: draw a uniformly random permutation $\sigma$ of
the distinct zero-distance classes of $A$ and a radius $\beta$ uniformly from
$[4r\log(2n),\, 8r\log(2n)]$, and assign each $i\in A$ to the first center class $c$ in
$\sigma$ with $d_{ic}\le\beta$. Every zero-distance pair automatically falls in the same
cluster, and every cluster $C\subseteq A$ has diameter at most $16r\log(2n)$. For any pair
$i,j\in A$ with $0 < d_{ij} \le r$, let $c_1,c_2,\dots,c_m$ list all distinct zero-distance
classes of $A$ within distance $8r\log(2n) + r$ of $\{i,j\}$ in order of increasing
$\min(d_{ic},d_{jc})$. The pair $\{i,j\}$ is separated only if the first $c_t$ in $\sigma$
covering at least one of $i,j$ has $\beta$ falling in
$[\min(d_{ic_t},d_{jc_t}),\, \max(d_{ic_t},d_{jc_t}))$ (of length at most $d_{ij}\le r$).
Since $\beta$ is uniform on an interval of length $4r\log(2n)$ and $c_t$ precedes
$c_1,\dots,c_{t-1}$ with probability $1/t$, the separation probability is at most
\[
  \sum_{t=1}^{|A|} \frac{1}{t}\cdot\frac{d_{ij}}{4r\log(2n)}
  \le \frac{1 + \log|A|}{4\log(2n)} \le \frac{1}{2}.
\]
Repeating independently $T = \lceil 4\log_2(2n)\rceil$ times at each scale $r\in\mathcal{R}$,
a union bound over all positive-distance pairs in $A$ yields an explicit deterministic
collection $\{\mathcal{C}_{r,t} : r\in\mathcal{R},\, 1\le t\le T\}$ of partitions (computed
from $d$ and $\mathcal{A}$ alone) such that every pair $i,j\in A$ with $d_{ij}>0$ lies inside
a common cluster $C\in\mathcal{C}_{r,t}$ for at least one $(r,t)$ with $r/2 < d_{ij} \le r$.

For each cluster $C\subseteq A$ and $u\in\mathcal{V}_{d,\mathcal{A}}$, write
$\bar u_C = |C|^{-1}\sum_{i\in C} u_i$ for the cluster mean (weighted by original label
counts in $I$), and define
\[
  B_d(u)^2 = 4 \sum_{A\in\mathcal{A}} \sum_{r\in\mathcal{R}} \sum_{t=1}^T
             \sum_{C\in\mathcal{C}_{r,t}} \sum_{i\in C} \frac{(u_i - \bar u_C)^2}{r^2}.
\]
For the lower bound $E_{2,d}(u) \le B_d(u)$, define nonnegative vertex weights
\[
  w_i = \left(4 \sum_{r\in\mathcal{R}} \sum_{t=1}^T \frac{(u_i - \bar u_{C_{r,t}(i)})^2}{r^2}\right)^{1/2}
  \qquad (i\in I),
\]
where $C_{r,t}(i)$ is the cluster of $\mathcal{C}_{r,t}$ containing $i$. Then
$\|w\|_2 = B_d(u)$. For any $i,j\in A$ with $d_{ij}=0$, we have $|u_i-u_j|=0\le (w_i+w_j)d_{ij}$
because $u\in\mathcal{V}_{d,\mathcal{A}}$. For any $i,j\in A$ with $d_{ij}>0$, pick $(r,t)$
with $r/2 < d_{ij} \le r$ and $C_{r,t}(i)=C_{r,t}(j)=C$; then
\[
  |u_i - u_j| \le |u_i - \bar u_C| + |u_j - \bar u_C|
  \le \frac{r}{2}(w_i + w_j) \le (w_i + w_j)d_{ij},
\]
so $w$ is feasible for $E_{2,d}(u)$ and $E_{2,d}(u)\le B_d(u)$.

For the upper bound, let $w\in\R_{\ge 0}^I$ be any feasible weight vector for $E_{2,d}(u)$.
For every cluster $C\in\mathcal{C}_{r,t}$ and $i\in C$, every $j\in C$ has
$d_{ij}\le 16r\log(2n)$, so
\[
  |u_i - \bar u_C| \le \frac{1}{|C|}\sum_{j\in C} |u_i - u_j|
  \le 16r\log(2n)\left(w_i + \frac{1}{|C|}\sum_{j\in C} w_j\right).
\]
Squaring, using $(a+b)^2\le 2a^2+2b^2$ and Jensen's inequality on
$(|C|^{-1}\sum_{j\in C} w_j)^2 \le |C|^{-1}\sum_{j\in C} w_j^2$, and summing over $i\in C$
gives
\[
  \sum_{i\in C} \frac{(u_i - \bar u_C)^2}{r^2}
  \le 4\cdot (16\log(2n))^2 \sum_{i\in C} w_i^2.
\]
Summing over all clusters $C$, all $T = O(\log(2n))$ repetitions, and all
$|\mathcal{R}| = O(\log(2n))$ scales yields $B_d(u)^2 \le O(\log^4(2n))\|w\|_2^2$, hence
$B_d(u)\le O(\log^2(2n)) E_{2,d}(u)$. Adding $\sum_{A\in\mathcal{A}} u_{r_A}^2/d_{r_A,\star}^2$
to both $E_{2,d}(u)^2$ and $B_d(u)^2$ preserves both inequalities (since $P\ge 1$) and kills
every remaining per-atom constant on $\mathcal{V}_{d,\mathcal{A}}$.
\end{proof}

\paragraph{Probability, divergence, and asymptotic conventions.}
For a vector $v$, $\|v\|$ denotes Euclidean norm and $\|v\|_1$ denotes $\ell_1$ norm; for a
matrix $A$, $\|A\|_{\op}$ is spectral norm and $\|A\|_F$ is Frobenius norm. For a probability
measure $\nu$ and random variable $Z$, we write $\nu[Z]=\E_\nu[Z]$ and $\nu|Z|=\E_\nu[|Z|]$.
We write $\DKL(P\|Q)=\E_P[\log(dP/dQ)]$ for Kullback--Leibler divergence (natural logarithm).
A measure on $\R^m$ is \emph{log-concave} if its density has the form $e^{-\psi}$ for convex
$\psi\colon\R^m\to(-\infty,\infty]$. Throughout Part~II (Sections~\ref{sec:framework}--\ref{sec:closing}),
$P$ denotes a varying $\polylog(2n)$ factor and $L$ denotes a varying subpolynomial
$n^{o(1)}$ factor (absorbing per-label clock subpowers); exponents are written to base $k$,
where $n=k^C$.

\subsection{Part~II notation and primitives imported from \texorpdfstring{Zhu~\cite{Zhu26}}{Zhu (2026)}}\label{sec:zhu-imports}

Throughout Part~II (Sections~\ref{sec:framework}--\ref{sec:closing}), we work on an arbitrary
finite prior $\pi$ over normalized real submodular tables $f\colon 2^{[n]}\to\R$
($f(\emptyset)=0$), with hidden inclusion-least minimizer $X=X^*(f)\in\{0,1\}^n$, augmented
with fixed boundary coordinates $X_\bot=0$ and $X_\top=1$. To prevent any ambiguity between
probability units and scaled birth units, we keep distinct symbols for each probability and
metric quantity:
\begin{itemize}
\item \emph{Ordinary posterior $\mu$:} conditioned on the public transcript, with ordinary
  marginal means $p^\mu_i = \mu[X_i]$ and ordinary disagreement probabilities
  $d^\mu_{ij} = \mu[X_i\ne X_j]$.
\item \emph{Birth law $\mu_0$ and birth units:} at the start of an epoch we freeze the birth
  law $\mu_0$. \emph{Birth units} multiply probabilities by $n$: birth marginal means are
  $p^0_i = n\mu_0[X_i]$ and birth distances are $d^0_{ij} = n\mu_0[X_i\ne X_j]$ (so
  probability-unit birth distance is $d^0_{ij}/n$). Inside a slab with midpoint
  $\mathrm{mid}_s$, centered birth coordinates use $n(\mu_0[X_i]-\mathrm{mid}_s)$ with the
  corresponding subtraction on every comparator. Whenever converting between probability
  units and birth units, the factor $n$ is paid explicitly.
\item \emph{Retention flag $G$:} a decreasing analytical event within each epoch excluding
  atypical worlds. At every live visit before any observation we enforce the live posterior
  cap $1 - \Prb(G) = \Prb(G^c) \le D = k^{x+10t}/n$ (restarting the epoch if violated), while
  $\delta_e$ denotes the conditional-at-birth probability of eventual exclusion through the
  stopped end of epoch $e$ (which may exceed $D$ due to the final removing batch), with
  summed expected exclusion budget $\mathcal{B} = \E\sum_e \delta_e$. Conditional on $G$,
  the retained marginal means are $p^G_i = \E[X_i\mid G]$ (written $a_i = n p^G_i$ in birth
  units), the retained disagreement probabilities are $d^G_{ij} = \Prb(X_i\ne X_j\mid G)$
  (with birth-unit scale $n d^G_{ij}$), and the joint disagreement mass is
  $g^{\mathrm{joint}}_{ij} = \Prb(G,\, X_i\ne X_j) = \Prb(G)\,d^G_{ij}$. At any live check
  where $\Prb(G^c)\le D$, we have $n d^\mu_{ij} \le n d^G_{ij} + nD$.
\item \emph{Truncated metrics:} writing $n=k^C$ and fixing the step parameter $s = a_0 - 5/3$
  in Section~\ref{sec:framework}, the truncated birth metric used in transport and learning
  is $D_*(d) = \min(d, \sqrt{d}, k^{1-0.0002s})$, and the active tuple metric used in
  Section~\ref{sec:p2-tuples} is
  $D_a(d) = \min(k^{-0.00004s}d,\, k^{-\nu}\sqrt{d},\, k^{1-0.0001s})$ with $\nu = 0.0000001s$.
\end{itemize}

The only external lemmas relied upon as black boxes in Part~II are the exact modular
primitives of Zhu~\cite{Zhu26} (Hexagon 2612.03083v1, working-paper header title
\emph{Subquadratic value queries for exact submodular minimization}) collected in
Proposition~\ref{prop:zhu-imports} below. All tail parameters $C_{\mathrm{tail}}>0$ are
chosen freely (independently of bootstrap denominators) larger than the sum of all start
count and error-amplification exponents plus $100$. Whenever a fixed-table pilot calibration
is invoked at a fresh start, its failure probability $n^{-C_{\mathrm{tail}}}$ is charged
conditionally on the starting history, and its conditional $\ell_1$ bias is summed only on
successful calibrations; reusing a transport calibration across different orders never
licenses post-selection on a fresh sampled pair. Furthermore, the closing comparisons (I)
and (II) of Section~\ref{sec:closing} are proved locally with our own weights and rates and
are \emph{not} imported from~\cite{Zhu26}.

\begin{proposition}[Primitives imported from Zhu~\cite{Zhu26}]\label{prop:zhu-imports}
The following modular statements hold on normalized submodular functions $f\colon 2^{[n]}\to\R$
and finite priors $\pi$:
\begin{enumerate}
\item \emph{Four-corner rectangle queries and interleaving} (\cite[Lemma~2.1]{Zhu26}):
  For disjoint prefix $P$ and ordered sides $U=(u_1,\dots,u_a)$ and $V'=(v_1,\dots,v_b)$,
  define the set deficit
  $\Delta^P(A,B) = f(P\cup A) + f(P\cup B) - f(P) - f(P\cup A\cup B)$ for disjoint
  $A\subseteq U$, $B\subseteq V'$, which is nonnegative and separately nondecreasing in
  $A$ and $B$ at fixed $P$. Writing $U_{<i}=\{u_1,\dots,u_{i-1}\}$ and
  $V'_{<j}=\{v_1,\dots,v_{j-1}\}$, each cell $(i,j)$ has mass
  $c_{ij} = \Delta^{P\cup U_{<i}\cup V'_{<j}}(\{u_i\},\{v_j\}) \ge 0$, so splitting
  consecutive sides places earlier parts in the prefix. Any contiguous subrectangle mass
  $\sum_{i\in I, j\in J} c_{ij}$ is evaluated in $4$ value queries; proportional cell
  sampling takes $O(\log(2n))$ queries (returning zero when total mass is zero), with
  recursive atom splitting. Relative to the concatenation $(P,U,V')$, any interleaving
  preserving both internal orders of $U$ and $V'$ changes the greedy vector by exactly
  $\sum_{(i,j)\text{ inverted}} c_{ij}(e_{v_j}-e_{u_i})$. Stable promotion into $S$ on a
  normalized minor transports $f(S)-g^\pi(S) \le D_f(S)$. For disjoint intervals, one
  evaluates a single full grid and restricts.
\item \emph{Kantorovich transport duality with dummy closure} (\cite[Lemma~2.2]{Zhu26}):
  For a finite pseudometric $d$ and zero-sum vector $y$, $\mathcal{W}_d(y)$ equals the
  minimum transport cost. For arbitrary totals, balancing at a dummy $\star$ with
  nonnegative cap lengths, taking shortest-path closure $\bar d$, and grounding $u_\star=0$
  yields the dual characterization with coordinate caps $|u_i|\le\bar d_{i\star}$.
\item \emph{Finite-prior minimax transfer} (\cite[Lemma~3.1]{Zhu26}):
  Suppose a strategy template fixes common finite lists of rational affine-sign vectors and
  rational ratio pairs (supported only on readings so far) before the finite prior $\pi$ is
  chosen, uses at most $d$ value queries and $H$ ratio coins on every path with bounded
  discrete decisions (returning $0$ on invalid ratios and implementing uniform private
  thresholds), and achieves average success at least $4/5$ on every finite prior $\pi$.
  Then there exists a uniform distribution over a power-of-two list of deterministic rational
  affine-sign query trees of depth at most $d$ succeeding with probability at least $2/3$ on
  every real submodular input.
\item \emph{Width comparison} (\cite[Lemma~4.1]{Zhu26}):
  If a pseudometric $D$ on at most $n$ labels satisfies
  $D_{ij}\le C_v\max_{1\le a\le N}|v_i^a - v_j^a|$ with $C_v,N\ge 1$, then at any fixed
  center $q$ with maximizing greedy base $g$ and any $u$ with $\Lip_D(u)\le 1/(3C_v N)$,
  $(F-g)(q+u)\le J_q(u)\le N^{-1}\sum_{a=1}^N J_q(v^a)$. (Applying this to a minor requires
  that minor's own center and greedy base.)
\item \emph{Layered localization and stable sorting} (\cite[Lemma~4.2]{Zhu26}):
  Under the same domination with $C_v,N\le P$, let $B = \sum_{a=1}^N J_q(v^a)$. For any
  ordering $\pi$ and disjoint consecutive intervals $I$ of $\pi$ reordered internally into
  $\pi'$, the sum of local centered widths $B_I = \sum_{a=1}^N J^I_{q|_I}(v^a|_I)$
  (evaluated on each minor $f^{P_I}$ with its actual preceding prefix $P_I$ contracted)
  satisfies $\sum_I B_I \le B + 2N\ell(q,\pi)$, and the sum of local transports satisfies
  $\sum_I \mathcal{W}_D(g^{\pi'}_I - g^\pi_I) \le P(B + \ell(q,\pi) + \ell(q,\pi'))$. For
  stable classes moved from a starting ordering $\sigma$ into a target ordering $\tau$, if
  every actually changed pair $(i,j)$ with $i$ placed in a strictly earlier target class
  than $j$ satisfies $q_j - q_i \le \alpha D_{ij}$ for a sufficiently small inverse polylog
  $\alpha$, then the total layered-sort transport and all intermediate order losses are at
  most $P(B + \ell(q,\sigma))$.
\item \emph{Width and absolute-price pilot calibration} (\cite[Lemmas~5.1 and~5.2]{Zhu26}):
  On a normalized minor of size $N\le n$ with fixed public order having greedy vector $y$,
  $D=D_f^{\max}$, and $M_* = \|y\|_1 + 2D$, a $P$-query calibration produces $L_D$ with
  $0\le L_D\le 4D$ always and $D\le L_D$ except with probability $n^{-C_{\mathrm{tail}}}$,
  and separately produces $M$ with $M_*\le M\le P M_*$ except with probability
  $n^{-C_{\mathrm{tail}}}$. On every calibration (and in particular unconditionally on all
  paths), a fresh $P$-query sample $Z$ is supported on at most one coordinate with true sign
  and pathwise magnitude bound $PM$; on a valid calibration it satisfies
  $\|\E Z - y\|_1 \le n^{-C_{\mathrm{tail}}}M$.
\item \emph{Lipschitz metric separation} (\cite[Lemma~5.3]{Zhu26}):
  On at most $2n$ pseudometric points, there are $O(\log^2(2n))$ explicit $1$-Lipschitz
  distance-to-set functions separating every pair at distance $d$ by at least
  $d/O(\log(2n))$; separately, for any fixed clipping height $h>0$, there is an explicit
  list of $O(\log^2(2n))$ $1$-Lipschitz functions valued in $[0,h]$ separating every pair
  with $d\ge h/2$ by at least $h/O(\log(2n))$.
\item \emph{Simultaneous transport sampling on tile quotients} (\cite[Lemma~5.4]{Zhu26}):
  Given a tile partition of a normalized minor with quotient projection $Q$, quotient $f_Q$,
  and polynomial-aspect metric $D$ on representatives, a $P$-query calibration yields a
  scale $M_D$ satisfying $M_D\le P\max_{\pi,\sigma}\mathcal{W}_D(g^\pi_{f_Q}-g^\sigma_{f_Q})$
  except with probability $n^{-C_{\mathrm{tail}}}$. On \emph{every} calibration (even
  failed ones), for any specified actual orders $\pi,\sigma$ (including arbitrary
  interleavings, chosen before the fresh draw), a fresh $P$-query signed pair
  $\lambda(e_u-e_v)$ satisfies $|\lambda|D_{uv}\le M_D$ pathwise (returning zero on a
  single tile) and has projected expectation $\E[Q(\lambda(e_u-e_v))] = Q(g^\pi - g^\sigma)$;
  whenever $\pi$ and $\sigma$ agree internally within every tile, the pair uses actual
  endpoints with full expectation $\E[\lambda(e_u-e_v)] = g^\pi - g^\sigma$ and distance
  $D$ measured on tile representatives. The same calibration serves all order pairs.
\item \emph{Dynamic crossing-matching graphs} (\cite[Lemma~6.1]{Zhu26}):
  In a growing multigraph that inserts a current crossing matching whenever its size exceeds
  the stored crossing multiplicity on a cut, at most $4N\lfloor\log_2 N\rfloor$ edge
  insertions (counting multiplicity) occur for final vertex count $N\ge 1$.
\item \emph{Ordinary movement under the ordinary potential} (\cite[Lemma~6.2]{Zhu26}):
  With all scale insertions completed first and stored comparisons determining entropy
  records $Y_u$, fix a Huber radius $b>0$ and let $\phi_b(x)=x^2/(2b)$ for $|x|\le b$ and
  $\phi_b(x)=|x|-b/2$ for $|x|>b$, with Bregman divergence
  $D_{\phi_b}(x,y)=\phi_b(x)-\phi_b(y)-\phi'_b(y)(x-y)$. For a single observation
  (including a bounded stopped transcript) from ordinary posterior $\mu$ (with
  $b_{ij}=p^\mu_i-p^\mu_j$) to endpoint posterior $Q$ (with $b'_{ij}=p^Q_i-p^Q_j$), define
  the ordinary potential and nonnegative transcript gain (using the starting records) by
  \[
    V_0 = \sum_u \frac{H(Y_u)}{u} - \frac{1}{n}\sum_{i,j} \phi_b(b_{ij}),
    \qquad
    J = \sum_u \frac{\DKL(Q_{Y_u}\|\mu_{Y_u})}{u}
        + \frac{1}{n}\sum_{i,j} D_{\phi_b}(b'_{ij}, b_{ij}),
  \]
  so that $\E[J]$ equals the mean expected drop of $V_0$ (the minus sign on the convex
  function $\phi_b$ in $V_0$ yields the plus sign on $D_{\phi_b}$ in $J$). Pathwise on
  every transcript: for every pair with $d^\mu_{ij}\ge n^{-3}$, the simultaneous change in
  $d^\mu_{ij}$ plus absolute contrast change is $O(\sqrt{J}+J)d^\mu_{ij}$ (and likewise
  for each oriented mismatch separately, bounded by total $d^\mu_{ij}$ on the right); the
  all-pairs Huber Bregman sum satisfies $\sum_{i,j} D_{\phi_b}(b'_{ij},b_{ij}) \le nJ$; and
  for any $m'\ge 1$ distinct witness labels $w$ satisfying both starting contrast bounds
  $|b_{iw}|,|b_{jw}|\le b/2$, the contrast change of $(i,j)$ is
  $O(\sqrt{bnJ/m'}+nJ/m')$. (In Section~\ref{sec:p2-process} we separate these all-pairs
  terms from our registered multigraph arrays; changing the Huber radius $b$ requires
  recomputing the corresponding dense estimate.)
\item \emph{Per-label stopping-time clocks} (\cite[Lemma~6.3]{Zhu26}):
  For $n^{-3}\le D_c\le 2$ and $0<r\le 1$, per-label clocks incur at most $Ln/r^2$ expected
  ticks (with a logarithmic factor across dyadic scales), and whenever a pair is ever at
  distance $\le D_c$ on an interval $[u,v]$ with neither endpoint ticking in $(u,v]$, its
  contrast changes by at most $r D_c$ simultaneously pathwise. (Modified overlap clocks for
  endpoint stars are proved directly in Section~\ref{sec:p2-stars}.)
\item \emph{Simultaneous birth-matching disagreement bound} (\cite[Lemma~8.1]{Zhu26}):
  With total $o(1)$ failure in the stopped process, on every surviving world at each epoch
  birth and every dyadic $v\in[n^{-3},2]$, at most $Pnv$ mismatches occur on any matching of
  birth probability distances $d^0_{ij}/n \le v$, and separately at most $Pnv$ opposite bits
  occur among all labels within birth probability distance $v$ of either fixed bit
  $\bot,\top$.
\item \emph{Post-conditioning matching support} (\cite[Lemma~8.2]{Zhu26}):
  Given ordinary comparability $0.9 d^0_{ij}/n \le d^\mu_{ij} \le 1.1 d^0_{ij}/n$, birth
  support, a growing matching cover $A$ of pairs with $g^{\mathrm{joint}}_{ij} < d^0_{ij}/(2n)$
  satisfying $\E_e|A| \le P n \delta_e$, and conditional identifications, at extra exclusion
  $o(\delta_e)$ measured from birth (with a uniform vanishing multiple even at $\delta_e=0$),
  each live visit and retained world has at most $Pnu$ mismatches on every matching with
  $g^{\mathrm{joint}}_{ij}\le u$ across dyadics $u\in[n^{-3},2]$, and likewise for $d^G_{ij}$
  and all representative subsets.
\item \emph{Joint potential budget} (\cite[Lemma~8.3]{Zhu26}):
  Appending all flag versions at scales $u\ge \mathrm{rej}$, retaining earlier epochs, and
  freezing starting records, expected joint potential drops across disjoint stopped
  intervals total at most $P(n+\mathcal{B}/\mathrm{rej})$ (one flag loss per epoch on a
  bounded polynomial horizon). In Section~\ref{sec:p2-process} we set $\mathrm{rej}=D$ and
  reprove the conditional relative movement and refresh corollaries (adapting the proof
  templates of~\cite[Lemma~8.4 and Corollary~8.5]{Zhu26}) with our updated registration
  factor.
\item \emph{Monotone sign base} (\cite[Lemma~9.1]{Zhu26}):
  Every normalized submodular minor $h$ on $C$ with a fixed order admits a canonical
  coordinatewise-monotone sign base $b(h)$ with negative mass $-\min h$, positive mass
  $h(C)-\min h$, tightness at every minimizer, and coordinate monotonicity whenever $h'-h$
  is increasing. (Its improved $P(1+|C|^{a_0})$ query bound is proved in
  Lemma~\ref{lem:p2-sign-solve}.)
\item \emph{Partial-selection assembly} (\cite[Lemma~17.1]{Zhu26}):
  On a normalized minor $f$ with fixed ordered atoms $C$, actual preceding atom prefixes,
  and maximum quotient symmetric width $D$, every choice of subsets $Z_C\subseteq C$
  satisfies $0\le f(\bigcup_C Z_C) - \sum_C h^\pi_C(Z_C) \le \lceil\log_2(2n)\rceil D$.
  (Residuals are summed directly only across disjoint intervals.)
\item \emph{Base truly subquadratic solver} (\cite[Theorem~19.2 and Proposition~A.1]{Zhu26}):
  There is a single algorithm such that for every sufficiently large $n$ and every real
  submodular table $f\colon 2^{[n]}\to\R$, it makes at most $\lceil n^{2-10^{-6}}\rceil$
  value queries and returns a minimizer with probability at least $2/3$ on every input, with
  size-only preprocessing $2^{2^{O(n)}}$, library size at most $2^{n^{O(1)}}$ bits (with
  random access), and polynomial online random bits and exact arithmetic operations and
  comparisons using integer affine signs of polynomial coefficient bit size.
\end{enumerate}
\end{proposition}

\part{Strongly Polynomial Algorithm in \texorpdfstring{$n^{5/2+o(1)}$}{n\string^(5/2+o(1))} Time}
\section{Arithmetic, rectangular products and analytic tools}\label{sec:t01}

We give the ingredients of the algorithm for Theorem~\ref{thm:subcubic}.
The input is a value oracle for $f\colon 2^{[n]}\to\R$ satisfying
$f(X)+f(Y)\ge f(X\cap Y)+f(X\cup Y)$. We seek a minimizing set and
its value. Enumerate the sets for $n\le1$. Otherwise put
$Q=2n$ and $h=\lceil\log_2 Q\rceil$.
One evaluation reads the current membership array. Charge its initialization,
every edit and all preprocessing to additional time. An exact register holds
an oracle answer or a linear form obtained by additions and subtractions.
These operations and comparisons cost one each. In particular even an
integer multiple must be constructed, for example by doubling and addition.
All other work, including addressing and random bits, is charged on
$O(h)$-bit words, counting all limbs of longer numbers. No bound on the
magnitude or separation of oracle answers enters a word length.

\paragraph{Parameters.}
First fix a program index $j\ge6$ and put $u=10^{-j}$. All decimals are
rational. For a bracketed numerical exponent within $.02$ of a multiple
$x_0$ of $1/4$, or within $.02$ of $x_0=.125$, use
\[
 [x]=x_0+(x-x_0)u.
\]
Thus $[.244]/2=[.122]$ and $[.126]=.125+.001u$. Apply brackets to
individual operands before taking differences. Variables such as $s,q,l,x$
are actual exponents. Unbracketed numbers, including $.256,.32,.365,.375$,
$.43,.07,.16,.17,.655,.656,.85$, are literal, as are distortion factors,
probabilities, numerical tolerances and powers of $Q$ in precision bounds.
Our parameters, with $s$ denoting a level, are
\[
\begin{gathered}
 t=10^{-30}u,\qquad d=10^{-10}u,\qquad
 \eps=10^{-8}u,\qquad \eta=10^{-9}u,\qquad
 \gamma=n^{-10^{-7}u},\qquad K=2^{\lceil th/10000\rceil},\\
 W=[.503],\qquad W_d=[.504993],\qquad W_*=[.504999],\\
 a=[.49503],\qquad b=[.49495],\qquad c=[.25249],\\
 S=[.495029],\qquad C=[.252487],\qquad \Delta=(S-s)/2,\\
 A_0=[.504991],\qquad \rho_0=A_0-s,\qquad \rho=[.50483]-s.
\end{gathered}
\]
Here $W,W_d$ control sampling, $W_*$ occurs in screening, $a$ is a
refresh clock and $b,c$ control subdivisions and box radii. Local algebraic
variables are scoped to their constructions. Norms are Euclidean on vectors
and operator norms on matrices unless indicated otherwise. At fixed $j$,
$\tO$ suppresses only powers of $h$. An exponent $x$ denotes an upper
bound $\tO(n^x)$ and a saving $v$ denotes a factor $n^{-v}$. Round counts
up and use dyadic upper bounds where constant factors are harmless.
Repeated generators use literally common data, including stored numerical
values. For an inverse series with contraction $O(n^{-\delta})$, $\delta>0$,
take length $L\ge\lceil10^5/u\rceil$ with $L\delta$ strictly larger than
the desired accuracy exponent plus all norm losses. The geometric tail
then gives the required accuracy for large $n$.

The limiting work allowances for one separation state (a slot), a boundary
of clock $l$ and a group of width exponent $q$ are $1.5,1.5+l,1.5+q$,
respectively, each with an $O(u)$ allowance at positive $u$. In particular
$W_*$ does not bound every product. In cost estimates one may move to a
limiting endpoint at distance $O(u)$ by the slicing argument below.
Summing over a finite schedule at fixed $j$ takes the maximum exponent.
For accuracy inequalities affine on each branch, check both ends of the
branch, including both sides at switches. At an affine moving endpoint
the slack is $(1-u)$ times its value at zero plus $u$ times its value at
one whenever the substituted expression is affine in $u$. We use $u=0$
only to bound costs or evaluate limits. Every execution has $u>0$.

\subsection{Rational rectangular matrix multiplication}\label{sec:t01-products}

Given three nonnegative side exponents $x,y,z\ge 0$ sorted as $x\ge y\ge z$, define the
rectangular matrix multiplication exponent
\begin{equation}\label{eq:t01-U}
  \mathcal{U}(x,y,z) = x + y + \frac{(\max(0,(x+y)z - xy))^2}{4xyz},
\end{equation}
where the fraction is taken to be $0$ when $z=0$. For unsorted arguments, $\mathcal{U}(x,y,z)$
denotes the value obtained after sorting them in nonincreasing order. In particular,
$\mathcal{U}(1,1,1) = 9/4$ for square multiplication, and we call a product \emph{flat} when
$(x+y)z \le xy$ (so that $\mathcal{U}(x,y,z)=x+y$). We prove that an $n^x\times n^y$ by
$n^y\times n^z$ product over fixed-point grids can be computed uniformly on $O(\log n)$-bit
words with exponent $\mathcal{U}(x,y,z)$ plus any fixed positive overhead, adapting Strassen's
asymptotic spectrum~\cite{Strassen88} together with rational tensor rank separation,
binary-form splittings, and asymmetric convolution bounds~\cite{OpenAI26rect,OpenAI26,Uznanski26}.

\begin{theorem}[Rational rectangular products]\label{thm:t01-rect}
For polynomially bounded sides of exponents $x,y,z$ and fixed-point
inputs of $\poly(h)$ bits, the product is exact before output rounding
in time $\tO(n^{\mathcal U(x,y,z)+t/10})$. One may also use rational
convex combinations of proved costs at the corresponding combinations
of side vectors, or increase sides by $\delta_i$ at extra exponent
$\sum_i(\delta_i)_+$, where $v_+=\max(v,0)$.
\end{theorem}

\paragraph{Rank separation over the rationals.}
Consider finite trilinear forms (tensors) over $\Q$, equipped with the restriction preorder
$A \ge B$ meaning that $B$ is obtained from $A$ by independent $\Q$-linear substitutions on
the three legs, and identify mutually reducible forms. Addition is direct sum, multiplication
is tensor product, $1$ is the scalar triple $xyz$, and the \emph{tensor rank} $R(A)$ is the
least integer $m\ge 0$ such that $m\ge A$ (finite by monomial expansion). Every nonzero
tensor satisfies $A\ge 1$ by isolating a nonzero monomial
and rescaling. The flattening on a leg is the matrix of coefficients
with that leg indexing rows and the pair of other legs indexing columns.
Its rank is monotone under substitutions by matrix multiplication,
additive under direct sum and multiplicative under tensor product by
row and column reduction. In particular it lower-bounds tensor rank.
The zero tensor has value zero under any additive function. A \emph{state} is a real-valued function $\lambda$ on tensors that
is additive, monotone ($A\ge B\implies \lambda(A)\ge\lambda(B)$), and normalized
($\lambda(1)=1$). Note that $0\le\lambda(A)\le R(A)$. A \emph{character} is a multiplicative
state ($\lambda(AB)=\lambda(A)\lambda(B)$).

\begin{lemma}[Rational rank--character separation]\label{lem:t01-rank}
Let $T$ be a tensor over $\Q$ with at least one leg flattening of rank at least $2$, and set
$r = \inf_{j\ge 1} R(T^j)^{1/j}$. If every character $\lambda$ satisfies $\lambda(T)\le B$,
then $r\le B$.
\end{lemma}

\begin{proof}
Fix any integer $k$ with $0\le k < r$, and consider the closed family $\mathcal{F}$ of states
$\lambda$ satisfying $\lambda(Ts)\ge k\lambda(s)$ for every tensor $s$. We first show that
$\mathcal{F}$ is nonempty. Because the set of finite tensors over $\Q$ is countable and each
state lies in $\prod_A [0,R(A)]$, compactness (by a diagonal subsequence) implies that if
$\mathcal{F}=\emptyset$, then a finite subset of the defining inequalities (including the
coordinate bounds $0\le\lambda(A)\le R(A)$) is already inconsistent. Homogenize the bounds with
$\lambda(1)$ and quotient the finite rational coordinate space by the
listed additive relations $e_{A+B}-e_A-e_B$, where $e_A$ is the formal coordinate of $A$. Work in real coordinates
in a rational basis of this quotient. Include $e_1$ for nonnegativity. Together the inequality vectors generate
a cone of vectors on which the desired functional must be nonnegative.
This cone is closed. Indeed in any dependent positive representation,
orient a dependence to have a positive coefficient and subtract the
largest feasible multiple of it. This eliminates a term. Each cone on
independent vectors is closed by continuity of the coordinate inverse on
its span, and there are only finitely many such cones.

If $x_0=-e_1$ lies outside the cone, choose a nearest point $y_0$ in it,
restricting the search to a sufficiently large closed ball. Differentiating
squared distance along segments gives
$(x_0-y_0)\cdot(v-y_0)\le0$ for every cone point $v$. Taking $v=0,2y_0$
gives $(x_0-y_0)\cdot y_0=0$. Thus $y_0-x_0$ is nonnegative on the cone
and negative on $x_0$. Keep its tight equalities and approximate in their
rational nullspace, preserving all strict signs. Normalization at $e_1$
now contradicts finite inconsistency. Consequently $-e_1$ belongs to the
cone, with rational coefficients by elimination on independent vectors.
Clear denominators also in the additive relations. The ordinary order
inequalities sum to $e_y-e_x$ modulo additivity, with $y\ge x$ by direct
sum, and the special inequalities sum to $e_{Ts}-e_{ks}$.
Equality of formal differences gives equality after adding a common
summand $c$ (move each additive relation to opposite sides and append
its two equal tensor sums). Thus we have tensors $x,y,s,c$ and an integer $m>0$ such that
\[
  m + y + Ts + c = x + ks + c, \qquad y \ge x.
\]
Setting $D = y + c$, this gives $D + ks \ge D + m + Ts$. Since flattening rank is additive
and monotone, $m>0$ forces $s\ne 0$, whence $s\ge 1$ and $R(D)s\ge D$. Reusing $D$ across $M$
copies gives $D+Mks\ge D+Mm+MTs$ by induction, since
each substitution leaves one copy of $D$. Discarding surplus
summands and using $R(D)s\ge D$ yields $(Mk + R(D))s \ge MTs$ for every integer $M\ge1$. Iterating this inequality
inductively by multiplying by $Mk+R(D)$ and substituting $(Mk+R(D))s\ge MTs$ gives
$(Mk + R(D))^j s \ge M^j T^j s \ge M^j T^j$. For any $\eps>0$, pick $l\ge 1$ with
$R(T^l)\le (r+\eps)^l$. Then $M^j \ge T^{l\lfloor j\log M / (l\log(r+\eps))\rfloor}$ (using
that $T$ has flattening rank at least $2$, so $r\ge 2$), whence
$(Mk+R(D))^j R(s) \ge R\bigl(T^{j + l\lfloor j\log M / (l\log(r+\eps))\rfloor}\bigr)
\ge r^{j + l\lfloor j\log M / (l\log(r+\eps))\rfloor}$. Taking $j$-th roots and letting
$j\to\infty$ and then $\eps\downarrow 0$ yields $Mk + R(D)\ge Mr$, which is impossible for
large $M$ since $k<r$. Hence $\mathcal{F}\ne\emptyset$.

Next, for every nonzero tensor $z$, the map $\Phi_z(\lambda)(\cdot) = \lambda(z\,\cdot)/\lambda(z)$
preserves $\mathcal{F}$, and the maps $\{\Phi_z\}$ commute. Fix $z\ne 0$ and any
$\lambda\in\mathcal{F}$, and set $A_i=\lambda(z^i)$ and $b_* = \limsup_{i\to\infty} A_i^{1/i}$.
For each integer $j\ge 1$, pick $c_j\in(0,b_*)$ with $b_*/c_j < 1 + 1/j$. Then $A_i/c_j^i$ is
unbounded while its exponential growth rate is below $1+1/j$, so there exists a length $L$
with
\[
  S_L = \sum_{i=0}^{L-1} \frac{A_i}{c_j^i} > j \qquad\text{and}\qquad
  \frac{A_L}{c_j^L} \le \frac{S_L}{j}
\]
(otherwise $S_L$ would grow at rate at least $1+1/j$). The convex combination
$\lambda_j(\cdot) = S_L^{-1}\sum_{i=0}^{L-1} c_j^{-i}\lambda(z^i\,\cdot)$ belongs to
$\mathcal{F}$. By telescoping and the bound $\lambda(z^i x)\le R(x)A_i$, any subsequential
limit $\lambda'\in\mathcal{F}$ as $j\to\infty$ satisfies $\lambda'(zx) = b_*\lambda'(x)$ for
every tensor $x$. Freezing this scalar $b_*$ and imposing the linear constraints
$\lambda(zx) = b_*\lambda(x)$ for all $x$ preserves nonemptiness (witnessed by $\lambda'$),
compactness, convexity, and invariance under all maps $\Phi_w$ since
$\Phi_w(\lambda)(zx) = \lambda(wzx)/\lambda(w) = b_*\lambda(wx)/\lambda(w) = b_*\Phi_w(\lambda)(x)$.
Setting $x=1$ also forces $\lambda(z)=b_*$, so $\lambda(zx)=\lambda(z)\lambda(x)$. Iterating
this construction over any finite set of tensors $z$ and applying compactness produces a
character $\lambda\in\mathcal{F}$, which satisfies $\lambda(T)\ge k$. Applying this conclusion
to $T^j$ (whose asymptotic rank is $r^j$ since
$R(T^{ab+c})\le R(T^a)^b R(T^c)$ for $0\le c<a$ gives convergence
of the roots to their infimum) with $k=\lceil r^j\rceil-1$,
taking $j$-th roots, and letting $j\to\infty$ yields $r\le B$.
\end{proof}

A character $\lambda$ is also monotone under \emph{degeneration}, i.e., taking the leading
term of a Laurent polynomial substitution in a formal parameter $t$. Shift the lowest
degree to $0$. The constant coefficient of the $j$-th power is extracted by rational
interpolation at $O(j+1)$ nonzero rational points, expressing it as a restriction of $O(j+1)$
copies of the original power. The interpolation coefficients can be absorbed on one leg and the corresponding variables identified across copies. Taking $j$-th roots yields monotonicity. For the dot-product
tensor $B_X(m) = x\sum_{i=1}^m y_i z_i$, multiplicativity and comparison of powers of $m$ with
adjacent powers of $2$ imply $\lambda(B_X(m)) = m^{p_X}$ for a unique exponent
$p_X=\log_2\lambda(B_X(2))\in[0,1]$ (sandwich $m^a$ between
$2^{\lfloor a\log_2 m\rfloor}$ and twice this number and take $a$-th roots),
and similarly $p_Y,p_Z\in[0,1]$ on the other legs. Here $B_X(m)B_X(n)=B_X(mn)$ by pairing the indices, and restriction allows deleting indices. The matrix multiplication
tensor $\sum_{i,j,k} x_{ij}y_{jk}z_{ki}$ with $(m_X,m_Y,m_Z)$ the ranges of $(k,i,j)$ factors as
$B_X(m_X)B_Y(m_Y)B_Z(m_Z)$, so its character value is $m_X^{p_X}m_Y^{p_Y}m_Z^{p_Z}$.

We next derive the matched-sector entropy inequality. Write
$H(\pi)=-\sum_i\pi_i\log\pi_i$ with $0\log0=0$. Suppose $A = \sum_{i=1}^M A_i$ is a sum
of tensors with disjoint variable sectors on legs $Y$ and $Z$ (with matching sector index $i$
on both legs) and a shared leg $X$. Substituting $x \mapsto \sum_{g=1}^M t^{2g}x_g$ on leg $X$,
$y \mapsto \sum_{u=1}^M t^{u-i}y_u$ in sector $i$ on leg $Y$, and
$z \mapsto \sum_{v=1}^M t^{-v-i}z_v$ in sector $i$ on leg $Z$ (preserving original indices)
and extracting the constant term in $t$ by rational interpolation (using $O(M)$ copies) keeps
only terms with $u-v+2(g-i)=0$. Assigning secondary Laurent weights $g^2$, $iu-i^2$, and
$-iv$ to $x_g$, $y_u$, and $z_v$ gives total weight $(g-i)^2 \ge 0$, whose leading weight-$0$
terms satisfy $g=i$ and $u=v$, yielding exactly $\bigoplus_{i=1}^M A_i B_X(M)$. All interpolation points can be rational,
since multiplying by a Laurent monomial gives degree $O(M)$ and the
Vandermonde determinant on distinct points is nonzero. To pass to types,
restrict the two sector legs in $A^N$ to words with counts $N\pi_i$,
taking $N$ a multiple of the denominators. Each retained block is a
permutation of tensor factors of $W_\pi=\prod_i A_i^{N\pi_i}$.
The count $N!/\prod_i\bigl((N\pi_i)!\bigr)$ follows by arranging the sectors,
and integrating $\log x$ between consecutive integers gives
$\log(N!)=N\log N-N+O(\log(2N))$. Thus for rational
frequencies on the nonzero sectors there are
$M'=\exp(NH(\pi)+O(\log N))$ retained words. Applying the
two extractions to this list yields for an absolute constant $C$
\[
 CM'\lambda(A)^N\ge M'\lambda(W_\pi)(M')^{p_X}.
\]
Cancel the interpolation multiplicity $M'$, take logarithms, divide
by $N$ and let $N\to\infty$. Continuity in the frequencies gives
\begin{equation}\label{eq:t01-entropy}
  \log\lambda(A) \ge p_X H(\pi) + \sum_{i=1}^M \pi_i \log\lambda(A_i).
\end{equation}
When $p_X>0$, maximizing~\eqref{eq:t01-entropy} over $\pi_i \propto \lambda(A_i)^{1/p_X}$
yields the superadditivity inequality $\lambda(A)^{1/p_X} \ge \sum_i \lambda(A_i)^{1/p_X}$.

\paragraph{Asymmetric convolution and the exponent $\mathcal{U}(x,y,z)$.}
Fix a character $\lambda$ with dot exponents $(p_1,p_2,p_3)$ on the three legs, and assign
side exponents $(x_1,x_2,x_3)$ (a permutation of $x\ge y\ge z\ge 0$) to those legs.

\begin{lemma}[Character bound via asymmetric convolution]\label{lem:t01-convolution}
For every character $\lambda$ and every assignment $(x_1,x_2,x_3)$ of $(x,y,z)$ to the three
legs, we have $\sum_{i=1}^3 x_i p_i \le \mathcal{U}(x,y,z)$.
\end{lemma}

\begin{proof}
The bound is immediate if $z=0$ or if some $p_i=0$ (since $p_j\le 1$ and
$\mathcal{U}(x,y,z)\ge x+y$). Assume therefore that $z>0$ and $p_1,p_2,p_3>0$. For integers
$a,b\ge 1$, let $C(a,b) = \sum_{0\le u<a,\, 0\le v<b} x_u y_v z_{u+v}$ be the polynomial
multiplication (convolution) tensor, and for distinct legs $i,j,k$ let $f_{ij}(a,b)$ denote
$\lambda(C(a,b))$ with the two inputs on legs $i,j$ and the output on leg $k$.

We first establish two structural inequalities for fixed $a\ge 1$. The function
$b\mapsto f_{ij}(a,b)^{1/p_i}$ is concave on positive integers $b$, and
\begin{equation}\label{eq:t01-triple}
  f_{ij}(a,3b+a)^{1/p_i} \ge 2 f_{ij}(a,b)^{1/p_i} + f_{ik}(a,b)^{1/p_i}.
\end{equation}
For concavity ($b\ge 2$), interpret $C(a,b)$ as multiplying degree-$(a-1)$ binary forms in
$(u,v)$ (leg $i$) by degree-$(b-1)$ forms (leg $j$) into degree-$(a+b-2)$ forms (leg $k$).
Tensoring with $B_i(2)$ shares leg $i$ while tensoring legs $j$ and $k$ by $\langle s,w\rangle$.
For any degree $e$,
the diagonal substitution $(s,w)=(u,v)$ maps degree-$e$ forms tensored with $\langle s,w\rangle$
onto degree-$(e+1)$ forms with kernel $(uw-vs)$ times degree-$(e-1)$ forms by a dimension
count (the kernel has dimension $2(e+1)-(e+2)=e$, with the given
$e$ independent multiples), and multiplication by a degree-$(a-1)$ form preserves this filtration. Choosing bases
consisting of quotient lifts and kernel elements, and weighting the input kernel by $-1$ and
the dual output kernel by $+1$, degenerates $C(a,b)B_i(2)$ to two diagonal blocks
$C(a,b+1)$ and $C(a,b-1)$ sharing leg $i$. Applying the superadditivity consequence
of~\eqref{eq:t01-entropy} gives
$2 f_{ij}(a,b)^{1/p_i} \ge f_{ij}(a,b+1)^{1/p_i} + f_{ij}(a,b-1)^{1/p_i}$.
For~\eqref{eq:t01-triple}, partition the second input of $C(a,3b+a-1)$ into consecutive
blocks of lengths $b, b+a-1, b$ and the output into blocks of lengths $b+a-1, b, b+a-1$.
Assigning weights $1$ and $-1$ to the middle input and dual output blocks isolates the outer
blocks and leaves three leading blocks sharing leg $i$, namely two copies of $C(a,b)$ and one copy
of $C(a,b)$ with legs $j$ and $k$ exchanged and the first index reversed.
Indeed the outer inputs cannot reach the middle output, and in middle
block coordinates the input index equals the output index plus $a-1$
minus the first index. Applying
superadditivity and monotonicity ($3b+a-1 < 3b+a$) yields~\eqref{eq:t01-triple}.

Next, we prove the replication inequality $f_{ij}(mr,ms)\ge m f_{ij}(r,s)$ for every positive
integer $m$. Choose a monic polynomial $P$ of degree $m$ with $m$ distinct rational roots.
Expand each input uniquely in base $P$ as $\sum_u a_u P^u$ with $\deg a_u < m$, and likewise
expand the output (padding its top digit by one zero coordinate). Weighting input block $u$
by $-u$ and dual output block $v$ by $v$ eliminates carry terms into higher powers of $P$,
leaving convolution of base-$P$ digits modulo $P$. Evaluation at the $m$ rational roots of $P$
decomposes this into $m$ independent copies of $C(r,s)$, proving $f_{ij}(mr,ms)\ge mf_{ij}(r,s)$.

For rational $r,s>0$, define
\[
  g_{ij}(r,s) = \lim_{m\to\infty} \frac{f_{ij}(m!\,r, m!\,s)}{m!},
\]
starting once $m!r,m!s\in\Z$. By replication, this sequence is nondecreasing. By rational
interpolation of degree-$m!(r+s)$ products it is bounded above by $r+s$. Restriction
to equal lengths and replication from $(1,1)$ give the lower bound $\min(r,s)$. Scaling the
factorials by any positive rational yields a cofinal sequence under divisibility, so
$g_{ij}$ is positively homogeneous of degree $1$. Together with monotonicity in both
arguments, $g_{ij}$ extends continuously to $\R_{>0}^2$, satisfies $g_{ij}(r,s)=g_{ji}(s,r)$,
and inherits both concavity of $s\mapsto g_{ij}(1,s)^{1/p_i}$ and the tripling
inequality~\eqref{eq:t01-triple}. Indeed, nearby pairs of positive
arguments lie between simultaneous scalings by $1\pm o(1)$.
For rational points and rational interpolation weights, use common
factorial denominators in the integer chord inequality, then take
limits to obtain concavity.

Set $P_{ij}(s) = g_{ij}(1,s)^{1/p_i}$. For fixed $i$, the nondecreasing concave functions
$P_{ij}$ and $P_{ik}$ have finite limiting slopes as $s\to\infty$, and the two tripling
inequalities force both slopes to agree at a common value $L_i$.
Indeed the limiting secant slopes $L_{ij},L_{ik}$ equal the limits
of $P_{ij}(s)/s,P_{ik}(s)/s$ by concavity. Dividing the first
inequality by $s$ gives $3L_{ij}\ge2L_{ij}+L_{ik}$, and the other
gives the reverse comparison. The sum $R=P_{ij}+P_{ik}$
satisfies $R(3s+1)\ge 3R(s)$. After $b$ iterations,
$R(s)\le3^{-b}R(3^b(s+1/2)-1/2)$. Passing to the limit gives
$R(s)\le L_i(2s+1)$, so
$L_i>0$. Each secant slope is at least $L_i$. Comparing with
a positive argument tending to zero shows that the quantity $P_{ij}(s)/L_i - s$ is
nondecreasing and nonnegative, so it increases to a finite limit $c_{ij}\ge 0$ with
$c_{ij}+c_{ik}\le 1$. In particular
$P_{ij}(s/r)\le L_i(s/r+c_{ij})$. Applying these bounds to the
increment and the denominator, respectively, gives for every $t>0$
\[
  \frac{g_{ij}(r,s+t)}{g_{ij}(r,s)} \ge \left(1 + \frac{t}{s + c_{ij} r}\right)^{p_i}.
\]
Increasing $s$ by a factor $1+v$ and then $r$ by $1+v$ multiplies $g_{ij}(r,s)$ by
$1+v$ by homogeneity. Comparing first-order terms as $v\downarrow 0$ yields
$1 \ge \frac{p_i s}{s+c_{ij}r} + \frac{p_j r}{r+c_{ji}s}$. After clearing denominators and dividing by
$rs$, the variable terms are $(1-p_j)c_{ij}r/s+
(1-p_i)c_{ji}s/r$. Their infimum is twice the geometric mean
of the two coefficients, including zero by a limit. This gives
\[
  \bigl(\sqrt{c_{ij}c_{ji}} + \sqrt{(1-p_i)(1-p_j)}\bigr)^2 \ge p_i p_j.
\]
Setting $\theta_i = \arccos\sqrt{p_i}\in[0,\pi/2)$, this rearranges to
$\sqrt{c_{ij}c_{ji}} \ge \cos(\theta_i+\theta_j)$.

We claim that $S = \theta_1+\theta_2+\theta_3 \ge \pi/2$. Suppose for contradiction that
$S < \pi/2$, and set $u_i = \cos\theta_i > 0$. For each permutation $(i,j,k)$, trigonometric
addition gives
\[
  \cos(\theta_i+\theta_j)u_j + \cos(\theta_i+\theta_k)u_k
  = u_i + \cos S \cos(\theta_j-\theta_k) > u_i.
\]
Multiplying by $u_i$ and summing over $i\in\{1,2,3\}$, the left-hand side is at most
$\sum_{\{i,j\}} 2\sqrt{c_{ij}c_{ji}}\, u_i u_j \le \sum_{\{i,j\}}(c_{ij}u_i^2 + c_{ji}u_j^2)
= \sum_i (c_{ij}+c_{ik})u_i^2 \le \sum_i u_i^2$, contradicting the strict inequality on the
right-hand side. Hence $S\ge \pi/2$.

Finally, shrink the angles $\theta_i$ (preserving $\theta_i\ge 0$, which only increases
$\cos^2\theta_i$) until $\theta_1+\theta_2+\theta_3 = \pi/2$. Place three planar vectors
$w_1,w_2,w_3\in\R^2$ of lengths $\|w_i\| = \sqrt{x_j x_k / x_i}$ with cyclic angle
$\pi - 2\theta_i \ge 0$ between $w_j$ and $w_k$ (these three angles sum to $2\pi$). Since
$\|w_1+w_2+w_3\|^2 \ge 0$ and $\cos(\pi-2\theta_i) = 1 - 2\cos^2\theta_i$, expanding the
squared norm gives
\[
 \begin{aligned}
  \sum_{i=1}^3 x_i p_i &\le \sum_{i=1}^3 x_i\cos^2\theta_i\\
  &\le \frac{x+y+z}{2} + \frac{xy/z + xz/y + yz/x}{4}\\
  &= x + y + \frac{((x+y)z - xy)^2}{4xyz}.
 \end{aligned}
\]
When $z < xy/(x+y)$, we first increase $z$ to $xy/(x+y)$ before applying the bound, obtaining
$\sum_i x_i p_i \le x+y = \mathcal{U}(x,y,z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:t01-rect}]
For a rational shape choose $b=2^D$ clearing the exponents in the sense
that $Dx,Dy,Dz$ are integers. The tensor of sides $b^x,b^y,b^z$ has
character values at most $b^{\mathcal U(x,y,z)}$ by
Lemma~\ref{lem:t01-convolution}. A nontrivial shape has a flattening of rank
at least two. Indeed, for each leg the slices have disjoint nonempty
supports, giving rank equal to the product of the corresponding two
sides. Lemma~\ref{lem:t01-rank} therefore gives a power with rank below
$b^{p(\mathcal U+t/40)}$, where $p$ is the power taken. The scalar
shape is immediate. Cyclically permuting the legs in the trilinear
identity or reversing their order and transposing the matrices gives
all permutations. Collecting coefficients on the output leg turns a
rank decomposition into a bilinear program.

For each required shape enumerate powers and finite rational coefficient
lists in order of total description length. Check the rank bound by
integer powering and check every coefficient of every triple of variables.
The preceding argument proves termination without a bound on the first
successful description. The search is charged in bit steps in the
program construction of Section~\ref{sec:t22}. In particular its
record-dependent cost cannot be charged as a word operation.

For a rational combination with weights $a_i/\sum a_i$, bring the
block bases of the programs to a common power of two by tensor powers.
Tensor $a_i$ copies of each resulting program. The logarithms of sides
add and the logarithm of the rank bound adds, giving exactly the stated
interpolation after dividing by the logarithm of the combined base.
For increased dimensions partition the index ranges into old-size
intervals, padding the last ones. Multiply on each triple of intervals
and sum over intervals of the contracted index. This gives the stated
slicing cost, with smaller sides handled by padding. These arguments
bound algorithms and require no convexity of the formula for $\mathcal U$.
For variable dimensions on bounded exponent ranges use a finite rational
mesh. For example approximate a given shape and interpolation weights
to within total side and cost error $t/40$ each, then slice. Such a mesh
is effective also at zero since the extra fraction in~\eqref{eq:t01-U}
is at most $z/4$ for sorted sides (the positive numerator before squaring
is at most $yz$). Away from zero use rational derivative bounds. Equivalently
tabulate the cheapest sliced bound at each upper mesh point, allowing
another $t/40$ for mesh rounding.

Recurse on blocks after padding $n$ to the next power of the fixed
program base. At each depth input and output sizes per node are bounded
by the remaining rank product by the flattenings, so linear combinations
cost at most a constant times the leaf count per depth. Clear common
denominators separately on input and output transforms. Along a path
there are $O(h)$ fixed linear combinations and a single multiplication
at a leaf, adding $O(h)$ bits to twice the input length by the triangle
inequality. Exact limb arithmetic and final rescaling thus cost only
powers of $h$, proving the claimed bound.
\end{proof}

\begin{lemma}[Positive definite arithmetic]\label{lem:t01-spd}
Let a symmetric positive definite matrix $M$ of order $m\le\poly(n)$
have spectrum in $[Q^{-B},Q^B]$ for fixed $B$. Inversion, Cholesky
factorization and the positive square root and inverse square root
to any prescribed error $Q^{-A}$ in operator norm take
$\tO(m^{9/4+t/10})$ work. Solves with a polynomially bounded inverse
and polynomial data admit residual certification, including nonsymmetric
and signed systems.
\end{lemma}

\begin{proof}
Use the square program with base variable $m$ and a grid with
$O(h^2)$ fractional bits, as in stable recursive multiplication
and inversion~\cite{DemmelDH07}. For
$M=\left(\begin{smallmatrix}D&E\\E\T&F\end{smallmatrix}\right)$
bisect the indices, invert $D$, form $T=F-E\T D^{-1}E$, and invert $T$.
With $Z=D^{-1}E$ the inverse is
\[
 \operatorname{diag}(D^{-1},0)+
 \begin{pmatrix}-Z\\I\end{pmatrix}T^{-1}\begin{pmatrix}-Z\T&I\end{pmatrix}.
\]
Both children inherit the spectral interval by restriction of $M$
and of $M^{-1}$, whose trailing block is $T^{-1}$. For Cholesky
write $D=LL\T$, put $Y=L^{-1}E$, and use diagonal factors $L$ and
the Cholesky factor of $F-Y\T Y$ with lower off-diagonal $Y\T$.
An inverse triangular factor is available from $L\T D^{-1}$.
At scalar leaves use bisection with the spectral bounds.

Here are explicit error controls for the recursion. Symmetrize rounded
symmetric data and write $\omega$ for the mesh. A leading inverse
error measured as a backward perturbation changes only $D$.
The Schur assembly error and trailing backward error can then be
inserted in $F$. Final inverse assembly error becomes backward error
by $X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}$. For Cholesky measure backward
error by the reconstructed product. The computed off-diagonal gives
a perturbation $L Y-E$ and the trailing error adds to $F$.
Even if the leading inverse and factor are computed separately,
their discrepancy in the triangular solve is bounded by the same
inverse identity applied to $LL\T$ and $D$. On the enlarged interval
$[Q^{-B}/2,2Q^B]$ all these local expressions have a fixed number of
products of polynomial norm, with $\|L^{\pm1}\|$ bounded by the
corresponding square-root bounds. Thus the error at depth $b$ above
the leaves is at most $Q^{C_1}(\omega+e_{b-1})$ if $e_{b-1}$ bounds
the child errors, with $e_0\le Q^{C_1}\omega$. The constant $C_1$
comes by bounding each product error by the sum of errors times the
other norm bounds and each rounding by $m\omega$. The same estimate
bounds errors in child inputs. With $O(h)$ levels choose the mesh so
$(2Q^{C_1})^{O(h)}\omega$ is smaller than both $Q^{-B}/4$ and the
requested error divided by all final norm losses. Induction along
the recursion then keeps all spectra in the enlarged interval.
Inversion uses two half-size calls. Cholesky can additionally call
inversion on each leading child, so both costs sum geometrically.

For the symmetric roots start with $(X,Y)=(M,I)$ and iterate
\[
 (X,Y)\longleftarrow ((X+Y^{-1})/2,(Y+X^{-1})/2).
\]
In an eigenmode of eigenvalue $\lambda$, the two scaled values
$X/\sqrt\lambda,Y\sqrt\lambda$ coincide, initially at $\sqrt\lambda$.
After one iteration their common value $v$ is at least one and
$(v+1/v)/2-1=(v-1)^2/(2v)\le(v-1)/2$. Hence $O(h)$ steps suffice.
All exact iterates and inverses have polynomial norm. By the inverse
identity one step amplifies error by at most a fixed polynomial,
so request $2^{-C_2 h^2}$ local error for sufficiently large $C_2$,
increasing the preceding mesh precision accordingly. This gives
the same work bound.

For an invertible $T$ with polynomial norms of $T,T^{-1}$ solve
$T\T T x=T\T b$. The spectral bounds square. Check the residual
$Tx-b$ by a fresh grid product, allowing the grid error, and multiply
its norm bound by the inverse bound to certify the solution. Likewise
check an inverse against $I$ or a factor by reconstruction. A positive
root residual controls the root error since for positive $X,Y$ the
inverse of $D\mapsto XD+DY$ sends $E$ to
$\int_0^\infty e^{-vX}Ee^{-vY}\,dv$ by differentiation, with norm at
most $1/(\lambda_{\min}(X)+\lambda_{\min}(Y))$. Apply this to
$D=X-Y$. Positivity follows from the iteration bounds or by a
Cholesky check with a spectral margin.
\end{proof}

\subsection{Concentration inequalities and fast sketching}\label{sec:t01-tails}

We summarize the scalar, matrix, and subspace-embedding concentration bounds used throughout
Part~I, following the moment method (see also~\cite{Tropp12,RudelsonV08}).
Whenever we state that an event holds \emph{with high probability}, it holds with failure
probability at most $Q^{-A}$ for any prescribed fixed constant $A>0$ by enlarging
polylogarithmic factors. Conditional estimates using fresh randomness are always applied up
to the first failure or polynomial cap.

In the next lemma $u$ denotes a local tail threshold.

\begin{lemma}[Scalar and matrix Bernstein inequalities]\label{lem:t01-bernstein}
\leavevmode
\begin{enumerate}
\item For independent Rademacher signs $\sigma_i\in\{\pm 1\}$ and real scalars $a_i$,
  $\Prb\bigl(|\sum_i \sigma_i a_i| > u\|a\|_2\bigr) \le 2e^{-u^2/2}$ for all $u\ge 0$.
\item For independent centered real random variables $X_i$ with $|X_i|\le R$ and
  $v = \sum_i \E[X_i^2]$,
  \[
    \Prb\Bigl(\Bigl|\sum_i X_i\Bigr| \ge u\Bigr) \le 2\exp\left(-\frac{u^2}{2v + 2Ru/3}\right)
    \qquad\text{for all } u > 0
  \]
  (with probability $0$ when $v=R=0$, and trivially at most $1$ when $u=0$).
  The same positive-threshold bound holds for centered conditional
  increments stopped before their predictable absolute bound exceeds
  $R$ or their cumulative conditional variance exceeds $v$, even for
  the largest absolute partial sum on a finite horizon.
\item For independent mean-zero self-adjoint matrices $X_i$ of dimension $D\le\poly(n)$ with
  $\|X_i\|\le R$ almost surely and $v = \|\sum_i \E[X_i^2]\|$, we have
  $\|\sum_i X_i\| = \tO(\sqrt{v}+R)$ with high probability. The same bound holds for
  rectangular matrices by symmetric dilation $\bigl(\begin{smallmatrix}0&X_i\\X_i\T&0\end{smallmatrix}\bigr)$,
  with $v=\max(\|\sum_i \E[X_i X_i\T]\|, \|\sum_i \E[X_i\T X_i]\|)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~1 follows from $\cosh x \le e^{x^2/2}$ and the exponential Markov inequality. For Part~2,
using $j!\ge 2\cdot 3^{j-2}$ for $j\ge 2$ gives
$\log\E[e^{\lambda X_i}] \le \E[X_i^2]\lambda^2 / (2(1-|\lambda|R/3))$ for $|\lambda|R<3$.
Summing over $i$ and choosing $\lambda = u/(v+Ru/3)$ (with either sign) yields the claimed
tail when $v>0$. If $v=0$, all summands vanish almost surely.
In Part~1 the strict event is empty for the zero vector.
For the conditional assertion replace all increments from the first
predictable violation onward by zeros. With partial sums $S_k$ and
conditional variance sums $V_k$, the conditional series bound makes
$\exp(\lambda S_k-\lambda^2 V_k/(2(1-|\lambda|R/3)))$ a nonnegative
supermartingale starting at one. Stop also just after the first
$S_k\ge u$. Iterating conditional expectations gives mean at most
one at the horizon, and on a crossing the exponent is at least
$\lambda u-\lambda^2v/(2(1-\lambda R/3))$ for $\lambda>0$.
Apply Markov with the same choice of $\lambda$ and repeat with
opposite signs. If $v=0$ or $R=0$ the stopped increments vanish.

For Part~3, let $A_i$ be deterministic self-adjoint matrices and form $G = \sum_i g_i A_i$ with
independent standard Gaussians $g_i\sim\mathcal{N}(0,1)$. For any integer $j\ge 1$, Gaussian
integration by parts and the product rule yield
\[
  \E[\tr(G^{2j})] = \sum_i \sum_{l=0}^{2j-2} \E[\tr(A_i G^l A_i G^{2j-2-l})]
  \le (2j-1)\Bigl\|\sum_i A_i^2\Bigr\|\,\E[\tr(G^{2j-2})].
\]
Indeed, the case $j=1$ is immediate, and for $j\ge 2$ expanding in an eigenbasis of $G$
bounds each product of eigenvalue powers $|\mu_a|^l |\mu_b|^{2j-2-l}$ by the weighted
arithmetic mean $\frac{l}{2j-2}|\mu_a|^{2j-2} + \frac{2j-2-l}{2j-2}|\mu_b|^{2j-2}$. Iterating
this recursion yields $(\E[\tr(G^{2j})])^{1/(2j)} \le D^{1/(2j)}\sqrt{2j}\|\sum_i A_i^2\|^{1/2}$.
Conditioning on the signs of $g_i$ and applying Jensen's inequality to $|g_i|$ shows that for
independent Rademacher signs $\sigma_i$ and even $q \asymp h^2$ (for which $D^{1/q}=O(1)$),
$\bigl\|\|\sum_i \sigma_i A_i\|\bigr\|_{L^q} \le C\sqrt{q}\,\|\sum_i A_i^2\|^{1/2}$ for an
absolute constant $C>0$. Now take independent copies $X_i'$ of $X_i$. Subtracting, applying
Jensen's inequality, symmetrizing with independent signs $\sigma_i$, and splitting the two
copies by the triangle inequality gives
\[
  \Bigl\|\Bigl\|\sum_i X_i\Bigr\|\Bigr\|_{L^q} \le 2C\sqrt{q Z},
  \qquad\text{where}\quad Z = \Bigl\|\Bigl\|\sum_i X_i^2\Bigr\|\Bigr\|_{L^q}.
\]
Applying the same symmetrization to $X_i^2 - \E[X_i^2]$ and using $X_i^4 \preceq R^2 X_i^2$
yields $Z \le v + 2CR\sqrt{q Z}$, so $\sqrt{Z} \le \sqrt{v} + 2CR\sqrt{q}$. Substituting back
and applying Markov's inequality on the $L^q$ norm with a constant factor enlargement yields
Part~3.
\end{proof}

\begin{lemma}[Walsh--Hadamard flattening and dense sign embeddings]\label{lem:t01-walsh}
\leavevmode
\begin{enumerate}
\item Padding dimension $D$ to a power of $2$, the normalized Walsh--Hadamard matrix
  $H_D = \bigl(2^{-1/2}\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)\bigr)^{\otimes\log_2 D}$
  is orthogonal and applies to any vector in $O(D\log(2D))$ time. With an independent random
  sign diagonal $S_{\pm}$, every entry of $H_D S_{\pm} v$ on a fixed vector $v\in\R^D$ has
  magnitude $\tO(\|v\|_2/\sqrt{D})$ with high probability.
\item Let $S\in\{\pm M^{-1/2}\}^{M\times D}$ have independent uniform Rademacher entries.
  For any fixed vector $v\in\R^D$ and $\eps\in(0,1)$,
  $\Prb\bigl(|\|Sv\|_2^2 - \|v\|_2^2| > \eps\|v\|_2^2\bigr) \le 2e^{-c_0 M\eps^2}$ for an
  absolute constant $c_0>0$. Consequently, $M = O((k+h)/\eps^2)$ rows preserve the squared
  Euclidean norm of every vector in a fixed $k$-dimensional subspace to relative error $\eps$
  with high probability, and preserve inner products of fixed unit vectors to additive error
  $\eps$.
\end{enumerate}
\end{lemma}

\begin{proof}
The two-point transform is orthogonal and each tensor
stage uses $D/2$ disjoint two-point transforms. The tail in Part~1 follows directly from Lemma~\ref{lem:t01-bernstein}(1) and a union bound over the $D$
coordinates. For Part~2, let $u$ be a unit vector. Integrating the sub-Gaussian tail of
$\langle \sigma_r, u\rangle$ shows that the centered squares $\langle \sigma_r, u\rangle^2 - 1$
have absolute moments bounded by $j! C^j$ for an absolute constant $C$
(use $\int_0^\infty 2j x^{j-1}e^{-x/2}\,dx=2^{j+1}(j!)$ before centering).
Thus their log moment generating function is bounded by
$\sum_{j\ge2}(C|\lambda|)^j\le2C^2\lambda^2$ for $2C|\lambda|\le1$.
Taking $\lambda=\pm\eps/(4C^2)$ with $C\ge1$ yields the single-vector tail
$2e^{-c_0 M\eps^2}$. A $1/4$-net $\mathcal{N}$ of the unit sphere of a $k$-dimensional
subspace has size at most $9^k$ (by packing disjoint balls of radius $1/8$ inside the ball of
radius $9/8$). If a symmetric matrix $E$ satisfies $|v\T E v|\le \frac{\eps}{2}$ on
$\mathcal{N}$, then approximating an extreme unit eigenvector $x$ by $v\in\mathcal{N}$ with
$\|x-v\|\le 1/4$ gives $\|E\| = |x\T E x| \le |v\T E v| + \|x-v\|\|x+v\|\|E\|$, whence
$\|E\|\le \eps$. Taking a union bound over $\mathcal{N}$ gives the subspace embedding bound,
and polarizing $u\pm w$ gives inner-product preservation.
\end{proof}

\paragraph{Conditional tails and bounded differences.}
For an indicator with
conditional probability $p$, its centered log moment generating function
is at most $p(e^\lambda-1-\lambda)$ by $\log(1+y)\le y$.
For a Poisson count of mean $p$ this is equality by the exponential
series. A binomial count adds the corresponding indicator bounds.
Thus the same tail applies with $R=1$ and $v$ a bound on accumulated
means, using the series for $e^\lambda-1-\lambda$ also for unbounded
Poisson increments.

If a centered variable lies in $[a,b]$, convexity bounds its exponential
moment by that of the mean-zero distribution on the endpoints.
The latter log moment has zero value and slope at zero and second
derivative at most $(b-a)^2/4$, the variance bound for any tilted
two-point law. Its value is thus at most $\lambda^2(b-a)^2/8$.
Expose independent inputs of a function $Z$ successively. If changing
input $i$ alone changes $Z$ by at most $c_i$, the increment of the
conditional expectation lies conditionally in an interval of length
$c_i$, by averaging over the same remaining inputs. Iteration and
optimization at $4x/\sum c_i^2$ give
$\Prb(|Z-\E Z|\ge x)\le2\exp(-2x^2/\sum c_i^2)$ for $x>0$,
with the constant case immediate.

\paragraph{Nets and Gaussian tails.}
A maximal $\delta$-separated subset of the unit sphere in $\R^m$ is a
$\delta$-net. Disjoint open balls of radius $\delta/2$ in the ball of
radius $1+\delta/2$ bound its size by $(1+2/\delta)^m$, so a greedy
construction terminates. The quadratic-form argument in
Lemma~\ref{lem:t01-walsh} loses at most $(1-2\delta)^{-1}$ for
$\delta<1/2$. For a standard Gaussian $X$, completion of the square
and rescaling in the density give
$\E e^{vX}=e^{v^2/2}$ and $\E e^{vX^2}=(1-2v)^{-1/2}$ for $v<1/2$.
Thus for a standard Gaussian vector $g\in\R^m$ and $x>0$,
\[
 \Prb(|a\T g|>\sqrt{2x}\|a\|)\le2e^{-x},\qquad
 \Prb\bigl(|\|g\|^2-m|>2\sqrt{mx}+2x\bigr)\le2e^{-x}.
\]
Indeed the centered square log moment is bounded by $mv^2/(1-2|v|)$
by the logarithm series. Substitute $|v|=\sqrt{x}/(\sqrt m+2\sqrt x)$
for $m>0$. Choose failure powers before union bounds over polynomial
lists. Conditional uses require fresh draws on the actual inputs unless
a simultaneous or adaptive estimate is proved. Stop the analysis before
the first invalid input.

\subsection{Variance and spectral calculus for private measurements}

\begin{lemma}[Strongly log-concave variance bound]\label{lem:t01-variance}
Suppose $V(x)-\kappa\|x\|^2/2$ is convex and finite on $\R^m$,
$\kappa>0$, and $\mu$ has density proportional to $e^{-V}$.
For locally Lipschitz $\phi$ with square-integrable value and gradient,
\[
 \operatorname{Var}_\mu\phi\le\kappa^{-1}\E_\mu\|\nabla\phi\|^2.
\]
In particular this Brascamp--Lieb bound holds for a tilted potential
with its own positive lower curvature bound.
\end{lemma}

\begin{proof}
We prove the midpoint integral inequality underlying the
Pr\'ekopa argument~\cite{Prekopa73}. For variance bounds see
also~\cite{CarlenCEL11}. For positive continuous functions
$f_1,f_2,H$ with Gaussian envelopes, suppose
$H((x+y)/2)\ge\sqrt{f_1(x)f_2(y)}$. Then
$\int H\ge\sqrt{\int f_1\int f_2}$. In one dimension divide the
two functions by their masses and $H$ by the geometric mean of
these masses. Match cumulative distribution functions by the increasing
map $T$, so $f_2(T)T'=f_1$. Changing variables to $(x+T(x))/2$ gives
\[
 \int H\ge\int\sqrt{f_1(x)f_2(T(x))}\,\frac{1+T'(x)}2\,dx
 \ge\int f_1(x)\,dx=1.
\]
Integrate the last coordinate at fixed first coordinates of the two
arguments. The resulting three marginals satisfy the same hypothesis
and remain continuous with Gaussian envelopes by domination. Induction
proves the assertion.

First take smooth compactly supported $\phi$ and let
$L=\sup\|\nabla^2\phi\|$. For $f_\pm=e^{-V\pm v\phi}$ the log geometric
mean at $z+w,z-w$ is at most
\[
 -V(z)+v\nabla\phi(z)\cdot w-(\kappa-|v|L)\|w\|^2/2.
\]
This follows by the midpoint convexity assumption and Taylor's theorem
for the two values of $\phi$. Maximize over $w$ for $|v|L<\kappa$
and use the exponential of this upper bound as $H$. A supporting
affine function for the convex part of $V$ gives the Gaussian envelope.
Dividing out the mass and taking logs gives
\[
 \tfrac12\sum_{\pm}\log \E_\mu e^{\pm v\phi}
 \le\log \E_\mu\exp\left(\frac{v^2\|\nabla\phi\|^2}{2(\kappa-|v|L)}\right).
\]
The coefficients of $v^2$ are respectively $\operatorname{Var}_\mu\phi/2$
and $\E_\mu\|\nabla\phi\|^2/(2\kappa)$. Divide by $v^2$ and pass to zero.
Finally multiply by a smooth cutoff equal to one on the radius-$R$
ball and zero outside radius $2R$, with derivative $O(1/R)$.
The value and gradient converge in $L^2(\mu)$ by the assumed integrability,
automatic for polynomial growth by the quadratic tail. At fixed radius
mollification gives smooth approximants in both norms. Indeed translations
are continuous in ordinary $L^2$ by approximation by step functions,
the compactly supported weak gradient commutes with convolution by
integration on lines, and the density is bounded on the enlarged compact
set. This also handles Lipschitz joins. The proof uses only the stated
convexity, hence applies after a tilt under the same hypothesis.
\end{proof}

\begin{lemma}[Spectral differentiation and trace H\"older]\label{lem:t01-spectral}
For symmetric $A$ and $g$ continuously differentiable on an interval
containing its spectrum, the differential of $g(A)$ in an eigenbasis
with eigenvalues $\lambda_i$ is
\[
 (Dg(A)[E])_{ij}=g^{[1]}(\lambda_i,\lambda_j)E_{ij},\qquad
 g^{[1]}(x,y)=
 \begin{cases}(g(x)-g(y))/(x-y)&x\ne y,\\g'(x)&x=y.\end{cases}
\]
In particular the Frobenius Lipschitz bound is $\Lip(g)$, and
$A\mapsto\tr g(A)$ is convex for convex $g$. For real square matrices
$T_i$ of common order $m$ write $\tau=\tr/m$, $|T|=(T\T T)^{1/2}$.
If $p_i\in[1,\infty]$ and $\sum_i1/p_i=1$, then
\[
 |\tau(T_1\cdots T_b)|\le
 \prod_{i=1}^b\bigl(\tau(|T_i|^{p_i})\bigr)^{1/p_i},
\]
with operator norm for $p_i=\infty$.
\end{lemma}

\begin{proof}
For monomials the product rule inserts $E$ in every position, giving
the divided difference by geometric summation. Approximate $g'$ uniformly
on a compact spectral interval by polynomials and integrate, fixing
one value. For completeness on $[0,1]$ the expectation of $g'(X/N)$
for $X$ binomial with parameters $N,x$ is a polynomial in $x$.
Uniform continuity and $\E(X/N-x)^2\le1/(4N)$ give uniform convergence.
The divided differences converge uniformly by the mean value theorem,
so the polynomial differentials converge uniformly in Frobenius operator
norm. Integrating on segments gives the stated Daleckii--Krein formula
and Lipschitz estimate. The derivative of the trace is $\tr(g'(A)E)$.
For smooth convex $g$ the second variation is
$\sum_{ij}(g')^{[1]}(\lambda_i,\lambda_j)|E_{ij}|^2\ge0$.
Convolution on slightly smaller intervals and continuity give convexity
at nonsmooth joins and the Lipschitz estimate for Lipschitz functions.
In particular extending a smooth convex function by its two endpoint
tangents keeps its derivative monotone and preserves the derivative's
Lipschitz bound, including in the Frobenius estimate for the trace gradient.

Write $s_j(T)$ for singular values in decreasing order. The norm of the
$k$th exterior power is $\prod_{j\le k}s_j(T)$ by singular value
decomposition on wedge bases. Exterior powers preserve products, so
submultiplicativity gives prefix-sum domination of
$x_j=\log s_j(T_1\cdots T_b)$ by $y_j=\sum_i\log s_j(T_i)$
for invertible factors. Maximizing the prefix sums minus $kv$ over
$0\le k\le m$ gives $\sum_j(x_j-v)_+\le\sum_j(y_j-v)_+$.
Integrate against $e^v\,dv$ on the line to get
$\sum_j e^{x_j}\le\sum_j e^{y_j}$. The singular value decomposition
also gives $|\tr T|\le\sum_j s_j(T)$ since orthogonal matrix entries
have modulus at most one. Apply scalar H\"older with uniform mass
$1/m$ to the ordered lists on the right (normalize each list to unit
$p_i$-norm and apply weighted AM--GM, taking out maxima first).
Continuity gives the result for singular factors.
\end{proof}

\section{Two centers, implications and moving barriers}\label{sec:t02}

Following the ring-family contraction framework~\cite{IwataFF01,DadushVZ21} and the two-center
cutting-plane method of Ene and Nguy\^en~\cite{EneN26} (built on analytic-center cutting
planes~\cite{AtkinsonV95}), we reduce exact submodular minimization to maintaining two coupled
centers over a partition of $[n]$ into blocks. The first center requests greedy lower-support
vectors. When a proposed row has tiny local width, the live rows yield a balance certificate
that extracts a forced implication across a prefix of \emph{any} ordering of the blocks, unless a merger or termination already follows. The
second center supplies that ordering and accumulates the resulting implications. Tiny width at
the second center forces a directed cycle of implications, allowing us to merge two blocks in
both centers without discarding historical rows.

To decouple dense matrix factorizations from the explicit column budget, we replace the pure
logarithmic barrier by a \emph{moving quadratic-patch barrier} whose gradient is affine and
whose Hessian is constant inside a narrow core around each row's anchor slack. This section
develops the exact oracle primitives, the two-center interface, the motion and balance
lemmas, and the coordinate updates across nested epochs. All assertions about online decisions
are on a prefix satisfying the stated interfaces. The deterministic
verification in Section~\ref{sec:t21} checks the answer independently.

\subsection{Orders, lower supports, and single-slack implications}\label{sec:t02-orders}

We first evaluate $f(\emptyset)$ and $f([n])$ and always track the best set encountered so
far, denoting its value by $\nu$. A subset $X\subseteq[n]$ is \emph{protected} if
$f(X)\le\nu$. We maintain a partition $V$ of $[n]$ into $N=|V|$ blocks (initially singletons),
writing $[X]=\bigcup_{u\in X} u\subseteq[n]$ for $X\subseteq V$ and letting $J\colon\R^n\to\R^V$
be the block-averaging map $(Jy)_C = |C|^{-1}\sum_{i\in C} y_i$. Throughout the algorithm we
maintain the invariant that every protected set is a union of whole blocks in $V$ and respects
every proved implication (an arrow $u\to v$ means every protected set containing $u$ also
contains $v$). As $\nu$ decreases, the protected family can only shrink. If $N=1$, we return
the incumbent set and its value, since only the two endpoints
can be protected. We keep a witness $W_i$ for each historical incumbent,
so $\nu\le\nu_i=f(W_i)\le\min(f(\emptyset),f([n]))$. A path-copying
binary tree on the membership bits copies only the $O(h)$ ancestors of
each edit. Keeping the root at each improvement recovers any witness
in $O(n)$ work on the original ground set. An arrow $C\to D$ has
raw row $e_C-e_D$. Under contraction sum the entries of every historical
row in each new block. This preserves evaluations on unions of current
blocks and the zero sum, including for arrows that become loops.

At any incumbent value $\nu_i\ge\nu$, define the shifted quotient function
$G_i\colon 2^V\to\R$ by $G_i(\emptyset)=G_i(V)=0$ and $G_i(X)=f([X])-\nu_i$ for
$\emptyset\subsetneq X\subsetneq V$. Because lifting to unions of blocks commutes with union
and intersection, and lowering the nonnegative values at $\emptyset$ and $V$ to $0$ preserves
the submodular inequality (any endpoint appearing on the left also appears on the right),
$G_i$ is submodular. Given an ordering of $V$ with prefixes $P_1\subsetneq\dots\subsetneq P_N=V$,
put $P_0=\emptyset$ and $b_{C_k}=G_i(P_k)-G_i(P_{k-1})$ for
the $k$th block $C_k$. This greedy vector satisfies $b(V)=0$ and
$b(X)\le G_i(X)$ for all $X\subseteq V$ (by summing diminishing returns along the elements of
$X$). If $b=0$, then $G_i(X)\ge 0$ for all $X\subseteq V$, so the incumbent is optimal.
Moreover, if $\nu$ later decreases below $\nu_i$, the inequality $b(X)\le G_i(X)\le f([X])-\nu$
continues to hold on proper nonempty $X$, so a greedy vector remains a valid lower support
under incumbent improvements. At either endpoint the old and new
shifted quotients and the greedy sum all vanish. The Lov\'asz extension $F(x)$ of $G_i$ satisfies
$F(x)=\max_{\text{orders}} b\T x$, attained by any nonincreasing order of $x$.
Indeed, defining the extension by linear interpolation along sorted
prefixes gives
\[
 F(x)=\sum_{k<N}(x_{C_k}-x_{C_{k+1}})G_i(P_k).
\]
Summation by parts using zero total mass gives the same expression
with $b(P_k)$ for $b\T x$, bounded above termwise for every other
order and equal for this one. Ties can be broken by block indices.
For a fixed order evaluate all prefixes, update the incumbent and
then form differences using a single recorded incumbent. When comparing
several orders use the common updated incumbent.

The following comparison inequality is the analytic tool behind our perturbation probes. It
shows that if a short list of perturbation columns $B_{:,1},\dots,B_{:,k}$ dominates the
pairwise gaps of a direction $\phi$, then the average Lov\'asz score at $x\pm s_0\phi$ cannot
exceed the maximum score at $x\pm B_{:,j}$.

\begin{lemma}[Cone comparison of orders]\label{lem:t02-cone}
Let $F\colon\R^N\to\R$ be the Lov\'asz extension of a submodular function on $V$, let
$B\in\R^{N\times k}$ with $k\ge 2$, and let $\phi\in\R^N$ satisfy
$|\phi_i-\phi_j|\le \|B_{i,:}-B_{j,:}\|_2$ for all $i,j\in V$. Putting
$s_0 = \frac{1}{k(k+1)}$, we have for every $x\in\R^N$,
\[
  \tfrac12\bigl(F(x+s_0\phi)+F(x-s_0\phi)\bigr) \le \max_{1\le j\le k,\;\pm} F(x\pm B_{:,j}).
\]
\end{lemma}

\begin{proof}
Convolve $F$ with a smooth compactly supported probability density of shrinking support to
obtain $F_{\mathrm{sm}}$. On each open order chamber, $\nabla F$ is constant, and across any
shared facet between adjacent chambers where $x_i=x_j$, convexity and continuity imply that
$\nabla F$ jumps by a nonnegative multiple of the oriented unit normal proportional to
$e_i-e_j$. Integrating by parts chamber by chamber (lower-dimensional faces have zero
$(N-1)$-dimensional measure) shows that $\nabla^2 F_{\mathrm{sm}}$ is a nonnegative linear
combination of rank-one matrices $(e_i-e_j)(e_i-e_j)\T$. Writing
$u(t,g) = F_{\mathrm{sm}}(x + t\phi + Bg)$ for $(t,g)\in\R\times\R^k$, the gap hypothesis
$(\phi_i-\phi_j)^2 \le \|B_{i,:}-B_{j,:}\|_2^2$ gives the wave inequality
$u_{tt}\le\Delta_g u$ everywhere.

Set $c=1/k$, multiply $u_{tt}-\Delta_g u \le 0$ by the cone weight $(c-|t|-\|g\|)_+$, and
integrate by parts twice over $|t|+\|g\|<c$. On the outer boundary $|t|+\|g\|=c$, the time
and space components of the normal have equal norm, so the boundary terms cancel. The cusp
along $t=0$ contributes a factor $2$. Excising a ball of radius $\epsilon$ around $g=0$
incurs error $O(\epsilon^{k-1})\to 0$. Since $\Delta_g(-\|g\|) = -(k-1)/\|g\|$, we obtain
\[
  (k-1)\int_{|t|+\|g\|<c} u(t,g)\,\frac{dt\,dg}{\|g\|}
  \le 2\int_{\|g\|<c} u(0,g)\,dg.
\]
Testing $u\equiv 1$ verifies that both sides have equal total measure. On the half-cone
$t>0$, the mean of $g$ vanishes by symmetry and the marginal density of $t$ is proportional to
$(c-t)^{k-1}$, whose mean is $c/(k+1) = s_0$. Symmetrically, on $t<0$ the mean is $(-s_0,0)$.
Applying Jensen's inequality separately on $t>0$ and $t<0$ lower-bounds the left-hand side by
$\frac12(u(s_0,0)+u(-s_0,0))$ (normalized by total measure). On the right-hand side,
$\|g\|_2 < 1/k$ implies $\|g\|_1 \le \sqrt{k}\|g\|_2 \le 1$, so $x+Bg$ lies in the convex
hull of $\{x\pm B_{:,j}\}_{j=1}^k$. Convexity of $F_{\mathrm{sm}}$ therefore upper-bounds the
right-hand side by $\max_{j,\pm} F_{\mathrm{sm}}(x\pm B_{:,j})$. Letting the mollifier
shrink to a point yields the lemma.
\end{proof}

\paragraph{Exact value arithmetic.}
Evaluating an order takes $O(n)$ edits to the membership array (including clearing it). We
record the edit log and the evaluation index of the best set for replay. Computing raw greedy
coordinates and their $\ell_1$ mass $\sigma=\|b\|_1$ uses only additions, subtractions, and
comparisons of oracle values. To multiply an oracle linear form by a polynomially bounded
integer, we use $O(h)$ doublings and additions. Thus signs and comparisons of oracle forms
with short dyadic coefficients are exact after clearing common scales. To approximate a ratio
of two oracle forms with positive denominator on a grid $2^{-Ch}$ once a polynomial bound is
verified, we scale the absolute numerator by $2^{Ch}$ and subtract descending doubled
multiples of the denominator in $O(h)$ steps, yielding the exact integer quotient and a
nonzero-remainder flag. No multiplication or division of two oracle values is ever performed.
Quotients enter the auxiliary computation only as short dyadic numbers.
For sampling from nonnegative raw masses, compare a uniform dyadic
fraction of the total with exact cumulative sums, taking the first
strictly larger sum. At zero total use the declared zero contribution.
For $k$ masses and $B$ random bits this changes probabilities in total
variation by at most $k2^{-B}$, even for arbitrarily small positive totals.

\paragraph{Single-slack implication extraction and the large-prefix exit.}
\begin{lemma}[Single-slack implications]\label{lem:t02-implications}
Fix a historical greedy order at incumbent $\nu_i$ on its birth partition, with prefixes
$P_p$ and greedy vector $b$. The slack function $d = G_i - b$ is nonnegative, submodular, and
vanishes on every prefix $P_p$. Suppose $B_0>0$ satisfies $d(X)\le B_0$ for every protected
set $X$, and we hold a set $A$ of birth blocks with $d(A) > 4n^2 B_0$. If $A$ is a union of
current blocks, a valid implication from inside $A$ to outside $A$
can be extracted in $\tO(n)$ work and evaluations.
\end{lemma}

\begin{proof}
Number the birth blocks in their historical order. Scan the chain $A\cap P_p$ to find an index $p\in A$ whose marginal
increment $d(A\cap P_p) - d(A\cap P_{p-1})$ exceeds $4nB_0$. By diminishing returns and
nonnegativity, every subset $S\subseteq A\cap P_p$ containing $p$ satisfies $d(S)>4nB_0$.
The scan succeeds by telescoping from $d(\emptyset)=0$ in at most
$n$ increments.
Initialize $C=P_p$ and inspect $k=p-1,\dots,1$ in decreasing order, deleting $k$ from $C$
whenever $d(C\setminus\{k\}) - d(C) \le 2B_0$. We verify by induction on $k$ that every
retained $k$ is forced by $p$ in all protected sets $X$. If $p\in X$ and $k\notin X$, then by
induction $C = P_k\cup Y$ with $Y\subseteq X$, so $W = X\cup P_{k-1}$ satisfies
$d(W)\le d(X)\le B_0$ (as $d(P_{k-1})=0$) and $C\cap W = C\setminus\{k\}$, whence
submodularity gives $d(C\setminus\{k\})-d(C)\le d(W)\le B_0$, forcing $k$ to be deleted. At
termination, $d(C)\le 2nB_0 < 4nB_0$, so $C\not\subseteq A$, yielding a retained index outside
$A$. Whenever $A$ is a union of current blocks, this produces an implication from a current
block in $A$ to one outside $A$, in $\tO(n)$ work and evaluations (maintaining modular sums
and editing each vertex $O(1)$ times).
\end{proof}

As an immediate application, fix a reference greedy vector $b_0$ at incumbent $\nu_0$ on the
current partition with mass $\sigma_0=\|b_0\|_1 > 0$. Every proper nonempty union of blocks
has value at least $\nu_0-\sigma_0$, so for all tests on this partition, $\nu$ drops by at
most $\sigma_0$ and $d = G_0 - b_0 \le \sigma_0$ on protected sets. If any tested proper
prefix $T$ satisfies the \emph{large-prefix exit}
\[
  f([T]) - \nu_0 > Q^{10}\sigma_0,
\]
we invoke the single-slack search with $A=T$ and $B_0=\sigma_0$,
since $d(T)>(Q^{10}-1)\sigma_0>4n^2B_0$, to extract a valid implication
in $\tO(n)$ work and evaluations. Otherwise, every tested vector with coordinate range at most
$4$ has Lov\'asz extension score $|F(x)| \le Q^{14}\sigma_0$ by the prefix formula.

\subsection{The moving quadratic-patch barrier and center interface}\label{sec:t02-barrier}

We now specify the barrier maintained at each center. Let $S\subseteq\R^n$ be the subspace of
block-constant vectors, with orthonormal basis matrix $L$. For a positive definite matrix $D$,
write $\|u\|_D^2 = u\T Du$, $\mathcal{R}_S(D) = L(L\T D L)^{-1}L\T$, and
$\|g\|_{D,S,*}^2 = g\T\mathcal{R}_S(D)g$ for the squared dual norm on $S$. Note that
$\|\cdot\|_{D,S,*}$ decreases when $S$ shrinks or $D$ increases in the Loewner order.

For the $m\ge 2n\ge2$ live inequalities $v_i\T z\le \rho_i$ with slacks $s_i(z) = \rho_i - v_i\T z$,
write $w_i$ for the recorded birth scale of a noncube row.
The unpatched reference barrier and logarithmic Hessian are
\[
  \mathcal{B}_0(z) = \sum_{\text{cube}} \log\frac{1}{s_i(z)}
  + \sum_{\text{other}} \log\frac{2w_i}{s_i(z)},
  \qquad H = \sum_{i=1}^m \frac{v_i v_i\T}{s_i^2}.
\]
The list starts with the $2n$ permanent cube rows $\pm z_j\le 1$ at $z=0$ (so $H\succeq 2I$).
Every noncube inequality is inserted as two identical copies---one \emph{permanent} and one
\emph{active}---with recorded birth slack $w_i$. Only active copies may later be deleted.
During a merger, we temporarily add a quadratic penalty $\frac12\lambda (a\T z)^2$ for a unit
vector $a\in S$.

\paragraph{Quadratic patches.}
Replacing $H$ by a constant approximation alone does not control gradient drift. We keep $H$
and all widths defined by the logarithmic Hessian, while modifying the barrier $\mathcal{B}$
locally around each row's anchor slack $r$. Fix a dyadic width parameter $\xi$ within a factor
of $2$ of $n^{-t/100}$, so $\xi=o(K^{-80})$. A row anchored at slack $r$ replaces $-\log s$ (keeping the same
additive constant) by
\begin{equation}\label{eq:t02-patch}
  -\log s + \chi(x/\xi)\bigl(\log(1+x) - x + \tfrac12 x^2 + \tau x\bigr),
  \qquad x = \frac{s}{r} - 1,
\end{equation}
where $\chi\colon\R\to[0,1]$ is the $C^2$ transition function equal to $1$ on $[-1,1]$, $0$
outside $[-2,2]$, and $1 - 10v^3 + 15v^4 - 6v^5$ ($v=|w|-1$ for argument $w$) on $1\le |w|\le 2$ (satisfying
$|\chi'|\le 2$). The region $|x|\le\xi$ is the row's \emph{core}. The \emph{tilt} $\tau$
satisfies $|\tau|\le 20\xi^2$ and is $0$ outside reset paths. Cube rows start anchored at
$r=1$. Newly inserted rows use the pure logarithm until the next reset.

By Taylor's formula on the support $|x|\le 2\xi$, the patch perturbs the barrier value by
$O(\xi^3)$, its first derivative by $O(\xi^2/s)$, and its second derivative by $O(\xi/s^2)$.
Inside the core $|x|\le\xi$, the negative derivative in $s$ is the exact affine
function $l_i = (1-x-\tau)/r$ and the second derivative is the exact constant $1/r^2$.
Globally, writing $l_i$ for the negative derivative of the $i$-th summand in $s_i$, we have
$s_i l_i = 1+O(\xi^2)$, $g = \nabla\mathcal{B} = \sum_i l_i v_i$, and
$(1-O(\xi))H \preceq \nabla^2\mathcal{B} \preceq (1+O(\xi))H$ (preserved under restrictions
and penalties). Writing $\Psi$ for $\mathcal{B}$ plus any active penalty,
$K_z = H + \lambda aa\T$, $\Phi = \min_S \Psi$, and $d(z) = \|\nabla\Psi(z)\|_{K_z,S,*}$,
the minimizer of $\Psi$ on $S$ exists and is unique by the cube constraints. A point $z\in S$
is a \emph{center} if $\lambda=0$ and $d(z)\le 1/128$.

\begin{lemma}[Local Newton step]\label{lem:t02-local}
If $d(z)\le 1/32$, then $\Psi(z)-\Phi\le d(z)^2$. Moreover, if $\|\hat g - g\|_{H^{-1}}\le 10^{-6}$
and $0.999H \preceq \bar H \preceq 1.001H$, then any step $u\in S$ within $10^{-6}$ in
$K_z$-norm of $-\mathcal{R}_S(\bar H + \lambda aa\T)(\hat g + \lambda(a\T z)a)$ has
$\|u\|_{K_z}\le 0.032$, is strictly feasible, and satisfies $d(z+u)<1/512$.
\end{lemma}

\begin{proof}
Along any segment of $K_z$-length $q=\|u\|_{K_z}<1$, every relative slack change $|v_i\T u|/s_i$
is at most $q$, so the Hessian along the segment lies between
$(1-O(\xi))(1+q)^{-2}K_z$ and $(1+O(\xi))(1-q)^{-2}K_z$. For $q\le 1/8$, Taylor's theorem
gives $\Psi(z+u)-\Psi(z) \ge -d(z)q + \frac38 q^2$, which is positive on the boundary
$q=1/8$. Minimizing over $q$ shows the minimizer lies inside and $\Psi(z)-\Phi \le d(z)^2$.
For the specified step $u$, we have $q \le (1/32 + 10^{-6})/0.999 + 10^{-6} < 0.032$ and
$\|\nabla\Psi(z)+K_z u\|_{K_z,S,*} \le 3\cdot 10^{-6} + 0.001q$. For the logarithmic part of
the gradient, the nonlinear remainder has coefficients $b_i^2/(1-b_i)$ on $v_i/s_i$ where
$b_i = v_i\T u/s_i$ satisfies $\sum_i b_i^2 \le q^2$. Because the map
$c\mapsto \sum_i c_i (v_i/s_i)$ sends the Euclidean unit ball into the $K_z$-dual unit ball,
this remainder has $K_z$-dual norm at most $q^2/(1-q)$. Integrating the patch second-derivative
error along the segment contributes $O(\xi)q$ in dual norm. Rescaling the metric from $z$ to
$z+u$ multiplies dual norms by at most $1+q$, giving
\[
  d(z+u) \le (1+q)\bigl(3\cdot 10^{-6} + 0.001q + q^2/(1-q) + O(\xi)q\bigr) < 1/512. \qedhere
\]
\end{proof}

\paragraph{Births, cleaning, and polynomial bounds.}
When a separation step returns a raw greedy row or arrow $b$ with $\sigma=\|b\|_1 > 0$, we
round $J\T b/\sigma$ onto the grid $\epsilon_0 = 2^{-300h}$ to obtain a block-constant normal $v$
satisfying $\frac{1}{2\sqrt{n}}\le \|v\|_2\le 2$ with $\ell_1$ error at most $n\epsilon_0$. Round equally within each block. Let
$p = v\T z$ and $q = \|v\|_{H^{-1}}$, using the unrestricted logarithmic
metric without penalty. The separation procedure must supply $M\ge 0$ ($M=0$ for
arrows, otherwise the nonnegative winning score divided by $\sigma$) and estimates $\hat p,\hat q$ satisfying the \emph{birth interface}
\begin{equation}\tag{B}\label{eq:t02-birth}
  p \ge M - K^{-2}(q+M), \qquad
  |\hat p - p| \le K^{-80}(q+M), \qquad
  |\hat q - q| \le 0.002q + K^{-80}M.
\end{equation}
Choose $w$ within relative error $10^{-7}$ of $200\max(0,\hat q) + M/100$ (allowing negligible
error in $M$). Set $\delta = Q^{-100}$. If $w < 2\delta$, we \emph{pause} without inserting
the row. Otherwise we set $\rho = w + \hat p$ and insert both permanent and active copies with
$w_i=w$. Directly from~\eqref{eq:t02-birth} (using $M\le (|p|+K^{-2}q)/(1-K^{-2})$ and
the cube bound $H\succeq 2I$), we have
\[
  190q + 0.009M \le w \le 210q + 0.011M, \qquad
  \rho \ge 0.999w, \qquad |s_{\mathrm{birth}}/w - 1| \le 10^{-5},
\]
where the scale inequalities also hold in the pause case.
For an insertion we have $\rho\ge 3w$ whenever $M > 10^4 q$, and $\delta\le \rho \le 800 + 4\sqrt{n}$.

Before each separation, we \emph{clean} the center. Maintain references $u_i$ on cube rows
($u_i=1$) and active copies (initially $u_i=2w_i$). While the largest estimated ratio
$\hat s_i/u_i$ exceeds $3$ (with slack estimates of relative error $\le 10^{-6}$), select a
maximizing row (never a cube row since $s_i\le 2$ on the cube). Estimate its leverage
$\ell_i = v_i\T H^{-1}v_i / s_i^2$ so that $\sqrt{\hat\ell_i}$ has additive error at most
$0.001\sqrt{\ell_i} + o(1)$. If $\hat\ell_i \ge 2^{-13}$ (so $\ell_i > 2^{-14}$), double
$u_i$. Otherwise ($\ell_i < 2^{-12}$) delete the active copy. Recenter by one local step
(Lemma~\ref{lem:t02-local}) after every deletion or pair insertion. Inserting two copies
raises $d(z)$ by at most $2/(0.999\cdot 190)$, and deleting an active copy leaves $d(z)$ at
most $(1/128 + (1+O(\xi^2))\sqrt{\ell_i})/\sqrt{1-\ell_i}$ (since the remaining Hessian
dominates $(1-\ell_i)H$), both well inside $1/32$.

For initial accounting, impose preliminary caps of $n\log^3 Q$ rows and $n^3$ elementary
transitions (both will be ruled out by Lemma~\ref{lem:t02-motion}). Let $V_*$ denote the sum of
uniform absolute changes in barrier summands across all resets and tilt steps, $P_*$ the sum
of increases in $\Phi$ from penalties and restrictions, $I_+,I_-$ the counts of pair
insertions and deletions, and $r$ the count of currently active copies born with
$M\le 10^4 q$. Inserting a pair raises $\Phi$ by at least $2\log(2/1.00001) - 1/1024 \ge 1$
and deleting an active copy raises $\Phi$ by at least $\log 2 - O(\xi^3) - 1/1024 \ge 1/2$.
Indeed compare the two barriers at the unchanged point just after the
edit. The new minimum is at most $1/1024$ below the new value by
Lemma~\ref{lem:t02-local}, while the old minimum was at most the old
value. For deletion $s_i>2u_i\ge4w_i$ by the cleaning test.
Evaluating $\mathcal{B}$ at $z=0$ (where noncube terms with $\rho_i\ge 3w_i$ are nonpositive
and all other noncube terms are at most $\log(2/0.999) < 0.70$, plus $O(\xi^3)$ patch error)
yields, since the penalty vanishes there,
\[
  I_+ + \tfrac12 I_- + P_* - V_* \le \Phi \le 0.70(I_+ + r) + O(m\xi^3).
\]
To bound $r$, consider $D_0 = \sum_{\text{active,cube}} v_i v_i\T / u_i^2$ and
$\Lambda = \max_{\text{active,cube}} s_i/u_i$, so $H\succeq D_0/\Lambda^2$. Before a birth
$\Lambda\le 4$, and for each of the $r$ copies $w\le 320q$, so $v_i\T D_0^{-1}v_i/(2w)^2$
exceeds an absolute constant. Similarly, before a doubling at the maximizing row,
$v_i\T D_0^{-1}v_i/(2u_i)^2 \ge \ell_i/16 > 2^{-18}$. Ordering the active terms of $D_0$ by
last reference update, each partial matrix is dominated by the matrix present at that update
(earlier rows already held their final $u_j$, while later-deleted rows only enlarged $D_0$
then), so the rank-one determinant identity yields $\det D_0 \ge 2^n(1+c_1)^r$ for an
absolute $c_1>0$. Here the factor from adding $vv\T$ to $D$
is $1+v\T D^{-1}v$, by whitening and taking the eigenvalue
in the direction $D^{-1/2}v$. At a doubling the selected ratio
is at least $\Lambda/2$ by the slack accuracy, giving the factor
$1/16$ above.
Since $\tr D_0 \le 4(2n+2I_+)/\delta^2$, the AM--GM inequality gives $r=O(nh)$, whence
$I_+ + I_- + P_* = O(nh + V_*)$.

Moreover, at any point with $d(z)\le 1/32$, setting $X = \sum_i \rho_i/s_i + \lambda(a\T z)^2$
gives $\|z\|_{K_z} \le m+X+1$ by the triangle inequality
on the vector of ratios $v_i\T z/s_i=\rho_i/s_i-1$ and the
penalty coordinate (use $\sqrt x\le x+1$ for its square $x$).
Pair the gradient with $z\in S$ to get
\[
 X-m \le \nabla\Psi(z)\T z + O(\xi^2)(X+m)
 \le (m+X+1)/32 + O(\xi^2)(X+m),
\]
so $X\le 2m$. In particular $s_i\ge\rho_i/(2m)$.
The opposite bound follows from the cube and $\|v_i\|\le2$.
Bound $\|H\|$ by the sum of squared normalized row lengths
and use $q\ge\|v\|/\sqrt{\|H\|}$ for a candidate. With $m\le Q^{20}$ and $\lambda\le 2Q^{500}$, this yields the polynomial
regularity bounds
\begin{equation}\tag{G}\label{eq:t02-regularity}
  Q^{-122} \le s_i \le Q^{10}, \qquad
  2I \preceq H \preceq Q^{265}I, \qquad
  K_z \preceq Q^{502}I, \qquad
  q \ge Q^{-136}.
\end{equation}
Each reference doubles at most $O(h)$ times. Simulating up to $h$ consecutive doublings on
fixed estimates and requesting the leverage list in batch requires one list per deletion,
completed cleaning or group of $h$ doublings. Indeed simulate the
maximizers treating each as a doubling, then stop at the first deletion
and discard the unused suffix. No metric changes before that deletion.
Thus lists take $O(nh+V_*)$ slots, with $\tO(n^2)$ scan work once
$V_*=o(n)$, using a heap on the ratios.

\paragraph{Mergers via quadratic-penalty homotopy.}
To merge two blocks $C,D\in V$, we enforce $a\T z = 0$ where $a\in S$ is the unit vector
proportional to $\1_C/|C| - \1_D/|D|$. Initialize $\lambda = 2^{-7-h}$ (raising $d(z)$ by at
most $\lambda\sqrt{n/2}$, keeping $d(z)<1/32$). In each iteration take a local step
(Lemma~\ref{lem:t02-local}), let $\mu = \sqrt{\lambda}|a\T z|$, and if $\lambda < Q^{500}$
increase $\lambda$ to $(1+\theta)\lambda$ with
$\frac{1}{512\max(1,\mu)} \le \theta \le \frac{1}{64\max(1,\mu)}$ (obtained by rounding
$\lambda/(100\max(1,\hat\mu))$ down to a power of $2$ for $|\hat\mu-\mu|\le 0.01$, so all
increments $\theta\lambda$ lie on a short dyadic grid). The new gradient perturbation has dual norm at most
$\theta\mu \le 1/64$, keeping $d(z)\le 1/32$. At most $O(h)$ increases have $\mu<1$. Whenever
$\mu\ge 1$, letting $y$ minimize the current $\Psi$ on $S$, convexity gives
$\Psi(x)\ge\Psi(y)+\frac12\lambda(a\T(x-y))^2$ and Lemma~\ref{lem:t02-local} gives
$\sqrt{\lambda}|a\T y|\ge \mu/2$, so adding $\frac12\theta\lambda(a\T x)^2$ raises $\Phi$ by
at least $\frac{\theta\lambda(a\T y)^2}{2(1+\theta)} \ge 1/8192$ (charged to $P_*$). After the local step at the first
$\lambda\ge Q^{500}$, project orthogonally onto $S'=S\cap a^\perp$ and drop the penalty. The
projection has $H$-length at most $Q^{265/2}\sqrt{2m/\lambda} < 2^{-13}$ (allowing rounding to
$q'<2^{-12}$), and before projection the gradient on $S'$ has $H$-dual norm at most $1/256$,
so integrating the Hessian leaves $d(z)<1/128$ on $S'$.

Because all strict margins above leave constant slack, a fixed number of auxiliary
subspace-preserving perturbations of local norm $o(1)$ are legal at each row change, local
step, or merger boundary (none during scans or reference changes), restoring $d(z)\le 1/256$
after each local step. Calling a row change, restriction, or such movement (of $H$-length at
most $1/8$) a \emph{transition}, there are $O(nh+V_*)$ ordinary transitions outside reset
paths.

\subsection{Nested epochs, resets, and the motion bound}\label{sec:t02-motion}

Each center keeps its own active time. An ordinary slot is a center
operation, a cleaning list, or a complete separation state, including
its entire search for a row. Use the decreasing grid of epoch exponents
starting at $1-[.001]$, decreasing by $[.001]$ to $.580$, then by
$[.00005]$ to $[.497]$, with final exponent $[.4955]$. Shorten gaps
to hit endpoints exactly and insert $[.502]$ if needed. For each
exponent $l$ close the epoch at $\lceil n^l\rceil$ ordinary slots
or that many cumulative departures, anchor changes, row changes or
mergers. A coarser close closes all descendants. Test the counters
after each batch, without splitting an overshoot across subsequent
ordinary slots. Post the entering changes once, including them in the
new reference at a close. Finish a running tilt before processing
another boundary. Coalesce all then due closes.

Within an inner epoch, we mark a core row \emph{departed} as soon as its relative deviation
$|s_i/r_i - 1|$ exceeds $\xi/2$ (allowing tolerance $[\xi/3,2\xi/3]$, checked at entry and
after every movement). Departed rows, new insertions, and deletions are treated as
\emph{exceptional} for the remainder of the inner epoch. At an inner reset, we reanchor all
$m'$ live exceptional rows at their current slacks, choosing a tilt $|\tau|\le 20\xi^2$ so
that each row's new first derivative matches its previous one (sufficient because the
untilted derivative discrepancy in units of $1/s$ on the support is bounded by $|x|^2 + (1+|x|)|x|^3/\xi$). Indeed for $|x|\le2\xi$,
$|\log(1+x)-x+x^2/2|\le |x|^3/2$, and outside the support
the derivative is logarithmic. At the new anchor take
$\tau=1-s_i l_i$ with the old coefficient $l_i$, so the derivative
agrees. Skip the path for $m'=0$. Otherwise we reduce all tilts linearly to $0$ over $\lceil n^{[.001]}\sqrt{m'}\rceil$ equal steps,
recentering by Lemma~\ref{lem:t02-local} after each step. Each step perturbs the gradient in
local dual norm by $O(\sqrt{m'}\xi^2 / (n^{[.001]}\sqrt{m'})) = o(1)$.
Indeed differentiating the tilt term with respect to slack gives
$(\chi(x/\xi)+(x/\xi)\chi'(x/\xi))/r$, bounded by $O(1/s)$,
and the normalized live columns map Euclidean coefficients into
the dual unit ball. Any fresh departures
during this tilt path are carried into the next epoch.
If the carried batch reaches half the inner counter threshold,
reset again immediately before the next ordinary slot. A crossing
movement uses the preceding representation. Materialize it before
inserting an oversized batch, charging the latter at its actual width.
The explicit list during ordinary service has cap $n^{[.4957]}$,
including inactive occurrences, as counted in Section~\ref{sec:t03}.

\begin{lemma}[Motion and reset accounting]\label{lem:t02-motion}
In one run of a center, there are $O(nh)$ total transitions including tilt steps, at most
$\tO(n^{1-x+t/20})$ starts of any epoch of exponent $x$, and $\tO(n/\xi^2)$ total detected
departures. For a deleted copy use its
permanent twin's slack at later times. For any family of disjoint time intervals $(i,j]$ in the run,
\[
  \sum_{(i,j]} \sum_{k\,\mathrm{live\ at}\,i} \min\Bigl(1,\, \log^2\frac{s_k(j)}{s_k(i)}\Bigr)
  = \tO(n).
\]
More generally, if each row $k$ is assigned its own family of disjoint intervals while live,
the total number of intervals across all rows with $|\log(s_k(j)/s_k(i))|\ge\theta\in(0,1]$
is $\tO(n/\theta^2)$.
\end{lemma}

\begin{proof}
Let $D_*$ be the number of detected departures in a prefix and $R_*$ the number of reanchored
copies (with multiplicity), charging each reset when begun. Because each reanchoring follows
a birth or departure, $R_* = O(D_*+nh+V_*)$. Each reanchored row changes the barrier uniformly
by $O(\xi^3 + \xi|\tau|) = O(\xi^3)$, giving $V_* = O(\xi^3 R_*) = O(\xi^3(D_*+nh))$. The
cumulative counters give $O(1+N_* n^{-l})$ starts at exponent $l$,
where $N_*=nh+D_*+V_*$. Indeed each full counter consumes disjoint
increments at that scale. A carried batch forcing an immediate start
is charged at most twice, once on entry and once as carried mass.
Sum over the fixed number of coarser scales for inherited starts.
In particular $\sum m'=R_*=O(N_*)$. Cauchy--Schwarz over positive
paths, including the whole allowance of the last path of a prefix,
bounds the number of tilt steps by
\[
 O\left(n^{[.001]}\sqrt{N_*(1+N_*n^{-[.4955]})}\right)
 =O(N_* n^{-.22}),
\]
since $N_*\ge n$ and $[.001]-[.4955]/2<-.22$. The total number
of transitions is therefore $O(nh+V_*+N_*n^{-.22})$. Count a
simultaneous reanchoring as one transition, and omit scans at which
the point and barrier do not change.

By Lemma~\ref{lem:t02-local}, $\Phi\le\Psi\le\Phi+1$ at every state. On any interval $(i,j]$
with $b$ row changes and reset variation $V_{ij}$, permanence of earlier copies,
\eqref{eq:t02-regularity}, and nondecreasing penalties (a completed merger drops its penalty only after
projecting onto $a_i\T z = 0$, so the dropped term vanishes at $z_j$) yield
$\Psi_i(z_j)-\Psi_i(z_i) \le 1 + \Phi_j - \Phi_i + O(hb) + V_{ij}$. Integrating the Hessian
along $x=z_j-z_i$ gives $\Psi_i(z_j)-\Psi_i(z_i) - \nabla\Psi_i(z_i)\T x \ge (1-O(\xi))D$,
where $D = \sum_k b(r_k) + \frac12\lambda_i(a_i\T x)^2$, $r_k=s_k(j)/s_k(i)$, and
$b(r) = r-1-\log r$. Since $|r-1|\le 3\sqrt{b(r)} + 4b(r)$, we have
$\|x\|_{K_{z_i}} \le 5\sqrt{D} + 4D$, so $|\nabla\Psi_i(z_i)\T x|\le d(z_i)\|x\|_{K_{z_i}} \le 1 + D/2$.
Using $b(e^w)\ge \frac18\min(1,w^2)$ and summing over disjoint intervals bounds the sum of
truncated squared log-slack changes by $O(h(nh+V_*) + \#\text{intervals})$.
Here a removed row still has a polynomially bounded slack at $z_j$
by its twin, so its value costs $O(h)$ in the comparison. To see the
scalar estimates, integrate $b'(r)=1-1/r$ to get
$b(r)\ge(r-1)^2/(2\max(1,r))$, and use Taylor's theorem on $[-1,1]$
and monotonicity on the two tails for $b(e^w)$. In summing, the total
positive variation of $\Phi$ is at most its final upper bound plus
$V_*$, since only patch changes can lower it.

Now decompose any per-row interval with $|\log(s_k(j)/s_k(i))|\ge\theta$ into $O(h)$ maximal
dyadic subintervals of the padded time axis. By telescoping and Cauchy--Schwarz, these
subintervals contribute $\Omega(\theta^2/h)$ to the sum of truncated squared log-slack
changes. Applying the disjoint-interval bound at each of the $O(h)$ dyadic scales to the
departure intervals (each having $|\log(s_k(j)/s_k(i))|\ge\xi/4$) yields
\[
  \xi^2 D_* \le O(h^{C_2})\bigl(n + V_* + n^{-.22}N_*\bigr).
\]
Indeed a start-to-departure interval starts at the last anchoring,
and at a given dyadic scale each row contributes to a given dyadic
interval at most once. For a truncated term already equal to one
the lower bound is immediate. Otherwise use the ordinary squared sum.
Substitute $V_*=O(\xi^3(D_*+nh))$ and $N_*=nh+D_*+V_*$.
Both $h^{C_2}\xi^3$ and $h^{C_2}n^{-.22}$ are $o(\xi^2)$,
so absorption gives $D_*=\tO(n/\xi^2)$ and $V_*=o(n)$.
Using the entering estimate again gives $O(nh)$ transitions,
excluding either preliminary cap on every prefix. The counter bound
gives $\tO(n^{1-l+t/20})$ since $\xi^{-2}=O(n^{t/50})$.
Finally the same dyadic argument for arbitrary rowwise disjoint
intervals, with the now proved transition count, gives even the sum
of their truncated squares bounded by $\tO(n)$, hence the threshold
assertion.
\end{proof}

\subsection{Pause balance certificates and crossing implications}\label{sec:t02-pause}

The second center contains only implication rows, whereas the first contains both greedy and
implication rows. For each historical birth row $b_i$, let $a_i\in\R^V$ denote its
unnormalized aggregation onto the current blocks (summing coordinates upon merger). Then
$a_i(V)=0$, and $a_i(X)\le 0$ for every protected set $X$.

\begin{lemma}[Balance at small width]\label{lem:t02-balance}
At any pause ($w<2\delta$, hence $q<\delta/64$), there exist positive weights
$\alpha_i = \phi_i/\sigma_i$ on the live noncube copies satisfying
$Q^{-10}\le \phi_i \le Q^{125}$ such that
\[
  Y = \sum_i \alpha_i a_i, \qquad
  \|Y\|_1 \le 2m + 1, \qquad
  \sum_i \alpha_i \|a_i\|_1 > \frac{8}{n\delta},
\]
and in particular $\frac12\|Y\|_1 \le 4m$.
Here $\sigma_i=\|b_i\|_1>0$ is always the birth mass.
Furthermore, screening coefficients $\chi_i\in[0.95\phi_i,1.05\phi_i]$ are obtained by
rounding reciprocal slack estimates (accurate within relative error $2^{-13}$) to the
$\epsilon_0$-grid.
\end{lemma}

\begin{proof}
Let $\Pi$ be orthogonal projection onto $S$. At a pause, the candidate $v\in S$ satisfies
$q<\delta/64$, so
$\tr(\Pi H) = \sum_i \|\Pi v_i\|^2/s_i^2 \ge \|v\|^2/q^2 > 1024/(n\delta^2)$. Temporarily
including cube rows, set $d_0 = \mathcal{R}_S(H)g$ and $\phi_i = l_i - v_i\T d_0/s_i^2$. Since
$d(z)\le 1/128$ gives $|v_i\T d_0|/s_i\le1/128$ and $s_i l_i = 1+O(\xi^2)$, we have
$0.98\le s_i\phi_i\le 1.02$. For a noncube row the insertion bound
$\rho_i\le 800+4\sqrt n$ following~\eqref{eq:t02-birth} and the bounds
$\|z\|\le\sqrt n$ on the cube and $\|v_i\|\le 2$ used
in~\eqref{eq:t02-regularity} give, for the working sizes,
\[
 s_i=\rho_i-v_i\T z\le \rho_i+\|v_i\|\|z\|
 \le 800+6\sqrt n<0.98Q^{10}.
\]
Thus $\phi_i\ge Q^{-10}$, while $s_i\ge Q^{-122}$ gives
$\phi_i\le 1.02Q^{122}<Q^{125}$. The same product bounds give the
screening approximation, since grid rounding costs at most $\epsilon_0$.
Because $\sum_i \phi_i \Pi v_i = \Pi(g-Hd_0) = 0$, we have $\sum_i \rho_i\phi_i = \sum_i s_i\phi_i \le 2m$,
so the cube coefficients sum to at most $2m$ and all coefficients sum to at most $2m/\delta$.
The trace lower bound follows from Cauchy--Schwarz on
$H^{1/2}v,H^{-1/2}v$ and
$v\T H v\le\|v\|^2\tr(\Pi H)$, since $v\in S$.
Replacing each rounded normal $\Pi v_i$ by the exact block lift $(a_i)_C/(\sigma_i|C|)$
changes the weighted $\ell_1$ norm by at most $2mn\epsilon_0/\delta < 1$, and dropping the cube rows
changes it by at most $2m$. Thus $\|Y\|_1\le 2m+1$ and
$\sum_i \alpha_i\|a_i\|_1 \ge 0.98\sqrt{\tr(\Pi H)} - 2m - 1 > 8/(n\delta)$.
\end{proof}

For comparison with the certificate, denote its weights temporarily by
$w_i^{\rm cert}$ to distinguish them from birth slacks. Rounding the
$\phi_i$ to mesh $2^{-400h}$ keeps them in $[Q^{-11},Q^{126}]$,
keeps $0<\chi_i\le2w_i^{\rm cert}$ and changes $Y$ by at most
$m2^{-400h}$ in $\ell_1$. Each normalized birth lift has mass one.
Summing its rounded entries onto the \emph{current} blocks contracts
the rounding error, so the weighted total error is at most
$mnQ^{126}2^{-300h}<m/10$. Thus a $5m$ test on the rounded aggregate
accepts true norm at most $4m$ and implies true norm at most $6m$.
Every noncube summand is nonpositive on protected sets, including
at the endpoints. Hence even this weaker test bounds the absolute
contribution of any one summand there by $6m$.

At a second-center pause, the live nonloop implication graph must contain a directed cycle.
Otherwise ordering heads before tails with prefixes $T_p$ makes every $a_i(T_p)\le 0$.
Each nonloop contributes $-1$ on at least one prefix, giving
$\sum_i \alpha_i\|a_i\|_1 \le -2\sum_{p<N} Y(T_p) \le 8nm$, contradicting
Lemma~\ref{lem:t02-balance}. Peeling vertices of outdegree $0$ finds a cycle in $O(nh)$ time, and
we merge two distinct blocks on the cycle in both centers. Indeed a protected
set containing any cycle vertex contains all the others. Remove loops
only from the graph search. The barrier keeps historical copies.

At a first-center pause, if any live nonloop arrow satisfies $\chi_i > 40m$, we merge its
endpoints immediately in both centers (since $\sigma_i=2$ for an arrow and every other row is
nonpositive on protected sets, a protected set containing only its head would have
$Y(X)\le -\phi_i/2 < -4m$, contradicting $|Y(X)|\le 4m$). Otherwise we drop all
arrows from $Y$ (costing at most $50m^2$ in weighted $\ell_1$ norm), set $B'=100m^2$, and
obtain $|Y(X)|\le B'$ for all $X\subseteq V$ and $\sum_{\text{greedy}} \alpha_i\|a_i\|_1 > 7/(n\delta)$.

\paragraph{Extracting a crossing implication.}
Keeping the paused first center fixed, write $d_i(X) = \alpha_i(G_i(X)-b_i(X))$ (evaluated on
the birth blocks corresponding to $X$), $\Delta = \sum_i \alpha_i(\nu_i-\nu)$, and
$\Theta = \sum_i \alpha_i$, summing over live greedy copies. Every proper nonempty $X$ obeys
\[
  \sum_i d_i(X) = \Theta\bigl(f([X])-\nu\bigr) - \Delta - Y(X),
\]
so $d_i(X)\le B'$ on every protected set, and if $\Delta > B'$ only endpoints can minimize.
For the rest of the search $Y$ denotes the greedy sum.
Given any ordering from the second center, choose a greedy copy and block $(i,C)$ maximizing
$\chi_i|\sum_{u\in C} v_i(u)|$ and evaluate the prefixes immediately before and after $C$
(updating $\nu$). The true maximum of $|\alpha_i a_i(C)|$ exceeds $7/(mn^2\delta) > 10Q^{78}$, by the total mass bound and $m=O(nh)$. Each displayed
selection score is between $.95$ and $1.05$ times the true entry
up to $1.05Q^{125}n\epsilon_0<1$ additive error. Thus the selected
entry has magnitude above $6Q^{78}$. Since endpoint sums vanish,
one of these two
prefixes $T$ is proper nonempty and satisfies $|\alpha_i a_i(T)|\ge 3Q^{78}$. If $\Delta\le B'$
then $\sum_i d_i(T)\ge Q^{78}$. Indeed, if $\alpha_i a_i(T)\le -3Q^{78}$, then $f([T])\ge\nu$
gives $d_i(T) = \alpha_i(f([T])-\nu_i - a_i(T)) \ge 3Q^{78} - \Delta$. If instead
$\alpha_i a_i(T)\ge 3Q^{78}$, then the historical greedy inequality $b_i(T)\le G_i(T)$ implies
$\Theta(f([T])-\nu)\ge \alpha_i(f([T])-\nu_i) \ge 3Q^{78}$, so the displayed sum identity
again gives $\sum_j d_j(T) \ge 3Q^{78} - \Delta - B' \ge Q^{78}$.

To identify a large-$d_i(T)$ row without multiplying oracle values, let $s = \min_i\sigma_i$,
let $\nu_0$ be the incumbent at pause start, and set $Z_*=Q^{50}$. Approximate
$t_i=s/\sigma_i$ and $r_i=(\nu_i-\nu_0)/\sigma_i$ on the $\epsilon_0$-grid.
Test the bounds exactly before division. If any $r_i>Z_*$ then
$\Delta>B'$ and we return the best endpoint. For each proper nonempty tested prefix $T$, form
$g_T=(f([T])-\nu_0)/s$. If $g_T<-Z_*$ return the best endpoint. If $g_T>2Z_*$ use the row
attaining $s$ directly (it satisfies $d_i(T) > 32n^2 B'$). Otherwise round $g_T$ to the
$\epsilon_0$-grid and set
$\tilde d_i(T) = \chi_i\bigl(\tilde g_T\tilde t_i - \tilde r_i - \sum_{u\in[T]} v_i(u)\bigr)$.
The error from $(\chi_i/\phi_i)d_i(T)$ is at most $1.05 Q^{125}(2Z_*+n+4)\epsilon_0 \le 1$. If
neither prefix has mean estimate exceeding $40n^2 B'$, then $\Delta > B'$ and we return the
best endpoint. Otherwise any row attaining at least the mean satisfies $d_i(T) > 32n^2 B'$,
and applying the single-slack search of Section~\ref{sec:t02-orders} to the unscaled function
$G_i-b_i$ with $A$ the birth blocks in $[T]$ and $B_0 = 2B'\sigma_i/\chi_i$ (using exact
comparisons after clearing the dyadic scale of $\chi_i$) extracts a valid arrow from $T$ to its complement.

To verify these branch tests, use $m=O(nh)$. If $r_i>Z_*$
then $\phi_i r_i>Q^{40}>B'$. If $g_T<-Z_*$ the updated incumbent
gives the same conclusion for a row attaining $s$. If $g_T>2Z_*$
that row has $d_i(T)\ge Q^{-10}(Z_*-1)>32n^2B'$.
Otherwise $|t_i|\le1$, $|g_T|\le2Z_*$ and the product difference
bound gives the stated grid error. When $\Delta\le B'$ the large
prefix gives mean at least $.95Q^{78}/m-1>40n^2B'$.
Conversely an estimate at least this threshold $40n^2B'$ gives
$d_i(T)\ge(40n^2B'-1)/1.05>32n^2B'$.
On protected sets $G_i-b_i\le B'/\alpha_i\le B_0$, whereas
$(G_i-b_i)(T)>4n^2B_0$ since $\chi_i\ge.95\phi_i$.
The search never has to evaluate $\Delta$ itself. Whenever it infers
$\Delta>B'$, no proper nonempty protected set remains, so the best
endpoint is optimal. The sum identity was used only on proper nonempty
sets.

\paragraph{Two-center loop and combinatorial tree cost.}
For an arrow separation use the direction of the proved arrow.
In the corresponding decreasing order the prefix contains its tail and excludes
its head. Its row is therefore nonnegative on the ordering vector,
even at ties. The score error for the actual center is controlled
by Section~\ref{sec:t03}. Both centers start at $z=0$ with the cube and clean before each separation. The first center
runs until a pause, inserting accepted greedy rows or large-prefix arrows. On a pause (unless
an immediate merger or endpoint exit applies), the second center supplies orderings and
inserts the resulting crossing arrows until its own pause yields a cycle merger in both
centers. Every nonterminating second-center call inserts a pair or merges
two blocks. Each first-center call either makes such progress itself
or initiates that second-center loop. In particular the same bounds
hold on prefixes with at most one unfinished call per center. Thus provided
separation satisfies~\eqref{eq:t02-birth}, there are $O(nh)$ separations, cleanings,
and transitions in total.

To implement the pause searches rapidly, each historical greedy row maintains its current
block sums in a max-absolute-value tournament ($O(\log n)$ per merger per row), and at each
inner epoch start we build a balanced binary tree over greedy slots using anchor $\chi_i$ on
surviving rows (accurate within relative $2^{-13}$ by the departure test), updating only
exceptional leaves at each pause. Each node stores its count and $\sum_{i\in I}\chi_i v_i$
(plus pause-time sums of $\chi_i\tilde t_i$ and $\chi_i\tilde r_i$), so descending to a child
of largest mean finds the large-slack row in $\tO(n)$ time. Across at most $n$ first-center pauses (each terminates or triggers a merger),
$\tO(n^{1-[.4955]+t/20})$ inner epochs, and at most
$\tO(n^{[.4957]})$ exceptional leaves per epoch, rebuilding the
vector sums and changing leaves costs
\[
 \tO\left(n^{3-[.4955]+t/20}+n^{2+[.4957]}\right).
\]
Indeed a rebuild costs $\tO(n^2)$ and an update costs $\tO(n)$.
Compute scalar sums anew in one pass per pause, including the
minimum mass, and scan the tournament roots with the screening
coefficients to choose the pair. At a node, subtract the scalar
offset sum and the sum of the stored vector over $[T]$ from
$\tilde g_T$ times the stored slope sum, and divide by the nonzero
count. One child has at least this mean. The tree is unchanged
during the second center's search. The remaining combinatorial
work outside first-center separation costs $\tO(n^2)$ operations
and evaluations, including replay and the single-slack scans.

\subsection{Epoch-boundary coordinate updates and tilt paths}\label{sec:t02-updates}

We conclude this section by describing how the whitening coordinates and inverse tables are
maintained across adjacent epoch boundaries and along tilt paths.

\paragraph{Signed constrained linear systems.}
A recurring primitive here and in verification is solving $Px + Ey_2 = b$, $E\T x = 0$, where
$P = H_0 + CTC\T$ ($T$ diagonal of either sign, $C$ thin, $E$ orthonormal, all of polynomial norm) and $H_0, P$ are
positive definite with polynomially bounded norms and inverses. Setting $R=H_0^{-1}$,
$U=[C,E]$, and $B=\operatorname{diag}(I,0)$, we solve the small system
\begin{equation}\label{eq:t02-signed}
  \bigl(B + U\T R U\,\operatorname{diag}(T,I)\bigr) y = U\T R b,
  \qquad x = Rb - R U\,\operatorname{diag}(T,I) y.
\end{equation}
Here $y_1 = C\T x$ and $y_2$ is the constraint multiplier. Even when $C$ is rank-deficient,
the small matrix is polynomially conditioned. For arbitrary right-hand side $(r,s)$, setting
$x = -RU\operatorname{diag}(T,I)y$ yields $y_1 = C\T x+r$, $E\T x=-s$, and $Px+Ey_2=-CTr$,
which has a unique polynomially bounded solution by eliminating $x$ and using
$E\T P^{-1}E \succeq \|P\|^{-1}I$. Normal equations therefore suffice to invert the small
system stably.

\paragraph{Coordinate changes at epoch starts.}
At a start let $H_0=\sum_i v_i v_i\T/r_i^2$ be the unrestricted
anchor metric. Use current slacks on carried exceptions. Store a
whitener $A$ with $A\T H_0 A=I$, its inverse, the orthogonal projector
onto $A^{-1}S$, and images and pairings of the live rows. At the
coarsest start form these directly by Lemma~\ref{lem:t01-spd}.
For instance project onto the range of $A^{-1}L$ by its Gram.
A child uses its parent's starting data. Unchanged anchor contributions
cancel. Each removed, added or rescaled term contributes at most two
signed columns, so in parent coordinates the new metric is
$M=I+ZTZ\T$ with diagonal signed $T$. Use $A'=A R_0$,
$R_0=M^{-1/2}$, and $R=R_0^{-1}$. Both differences from identity
have rank at most the width of $Z$.

To compute the differences stably append a separate axis of length
$Q^{-B}$ to each column of $Z$, obtaining $\bar Z$, and extend
identity to these axes. Write $G=\bar Z\T\bar Z$,
$V=\bar ZG^{-1/2}$. For either sign the lifted power is
\[
 I+V\left((I+G^{1/2}TG^{1/2})^{\pm1/2}-I\right)V\T.
\]
Indeed $V$ is isometric and the complement is fixed. The Gram has
minimum eigenvalue at least $Q^{-2B}$. By~\eqref{eq:t02-regularity} both
metrics and inverses have polynomial norm. Choose $B$ so the
perturbation $(2\|Z\|Q^{-B}+Q^{-2B})\|T\|$ times the inverse and
square-root error bounds of Lemma~\ref{lem:t01-spd} is below the
desired tolerance. Restrict the answer to the original axes.
This auxiliary extension is local to the factorization.

Let $F_{\rm old}$ be the parent projector and let $E$ collect physical
unit merger directions since that start. They are orthonormal by
nesting. Put $Z_E=F_{\rm old}A\T E$. Subtract
$Z_E(Z_E\T Z_E)^{-1}Z_E\T$ from $F_{\rm old}$ to get $F_c$.
The Gram is well conditioned since testing $A\T E v$ against
$A^{-1}Ev$ gives $\|v\|^2$ on the old allowed space. In the new
coordinates the projector is
\[
 R F_c \bigl(I+F_c(R\T R-I)F_c\bigr)^{-1} F_c R\T.
\]
This is the Gram projector of $R$ applied to an orthonormal basis
of the cut space, with identity on its complement inside the inverse.
Compute it by~\eqref{eq:t02-signed} or the same thin factorization.
Every table uses the parent start, so recursion depth depends only on
the record. For a dense product $XY$ with changes $\Delta X,\Delta Y$,
use $(\Delta X)Y+(X+\Delta X)\Delta Y$, applying the inner thin
factor first. Append new row images and both cross pairings directly.

For a parent of exponent $l$ and child $l'$ the pre-crossing width
fits $l+[.0002]$, with a single incoming excess treated separately.
At the limit the product cost is at most
\[
 \mathcal U(1,1,l)=2+(2l-1)^2/(4l)\le1.5+l
 \qquad(1/2\le l\le1),
\]
since $2l-1\le2l$. This dominates the small square solves by padding.
The parent-child gap, padding and product overhead cost $O(u)$ by
slicing, including the last gap. The coarsest full cost $9/4+t/10$
also fits. At a jump of width exponent $y$ take the larger width,
so the allowance becomes $1.5+\max(l',y)+O(u)$. A batch exceeding
$n^{l'}$ pays from its own mass, since a change is posted once
per scale. The ordinary starts pay by Lemma~\ref{lem:t02-motion}.
Carried scales used only at a boundary are counted on entry and on
replacement, with at most two charges per occurrence.

\begin{lemma}[Tilt implementation]\label{lem:t02-tilt}
All reset paths, including their fixed products and any threshold
crossings, take total time $\tO(n^{5/2+O(u)})$.
\end{lemma}

\begin{proof}
Work in the allowed space at path start. During the path no row or
restriction changes. Let $D$ be the sum of the path-start core
curvatures and the fixed penalty. All rows start in their cores.
Write $p$ for displacement from path start and $g_0$ for the sum
of affine gradients there at the current tilt fraction, including
the penalty. Thus $g_0$ is a linear combination of two fixed
vectors, the untilted gradient and the tilt direction. For each
row leaving the departure tolerance retain its normal in $C$.
Subtract its affine coefficient from its actual patched coefficient
to obtain the corresponding entry of $z$. For those rows replace
core curvature by current logarithmic curvature, writing $T$ for
the diagonal differences. The gradient is $g_0+Dp+Cz$ and the
step matrix $D+CTC\T$ is within relative $O(\xi)$ of the logarithmic
metric plus penalty. Subtracting the Newton step from the current
displacement gives the next displacement
\[
 p'=(D+CTC\T)^{-1}(-g_0-Cz+CTC\T p).
\]
All inverses here act on the allowed space. A restricted inverse
stored in physical coordinates is extended by zero only for applying
it to vectors.

Count in $M_{\rm path}$ the entering reanchorings, the entering
jump, carried rows and departures along the path. Put
$y=\min(1,\log_n\max(1,M_{\rm path}))$, allowing logarithmic factors
at one. This final count is used only for analysis. Initialize
$D^{-1}$, its images on both fixed gradients and all live normals,
and their pairings by the adjacent reference update just proved.
The parent of the inner epoch has exponent $[.497]$. Thus the fixed
work fits
$\mathcal U(1,1,\max([.4972],y))+t/10$, including the penalty by
one extra column. For the small signed solve put
$b=-g_0+C(TC\T p-z)$. Equation~\eqref{eq:t02-signed} with no
additional constraints gives $p'=D^{-1}b-D^{-1}CTy_1$.
Store these coefficients. Multiplying them by the cached pairings
gives every slack and the next $C\T p'$, including on newly marked
rows. Materialization uses the same coefficients on the stored images.

While the running count is at most $n^{.85}$, each step thus costs
exponent $\max(2.25y,1+y)+O(u)$ for $y\le.85$. The number of steps
fits $[.001]+y/2$. At the limit
\[
 y/2+\max(2.25y,1+y)\le1.5+\max(.5,y)
 \qquad(0\le y\le.85).
\]
Both affine terms satisfy the inequality at $y=0$, $y=.5$ and $y=.85$, hence
throughout. Upon crossing, materialize the preceding coefficients
before processing the new batch. Through that step the bound is
$y/2+\max(2.25\cdot.85,1+.85)+O(u)\le1.5+y+O(u)$
by equality or slack at $.85$ and the smaller slope. If the entering
batch already exceeds the threshold, start directly in the following
regime with displacement zero.

Rebuild at the switch and every $\lceil n^{.36}\rceil$ steps thereafter.
At the interval origin use the path core curvatures on rows still
unmarked and the interval-start logarithmic curvatures on previously
departed rows. Include the fixed penalty. Form the full restricted
inverse and all images and pairings as above, now relative to the
interval origin. For the two fixed gradient columns use the affine
core sum at this origin and its tilt direction. With interval
displacement $p$, the discrepancy from the fixed affine model remains
supported on the path's departed rows. In particular on an old
departure subtract its interval linear coefficient, including its
interval curvature times the measured displacement. This computation
uses only scalar slack data. The right side can therefore have
$\tO(n^y)$ coefficients.

For curvature corrections retain only rows ever differing relatively
from their interval-start slack by more than $10^{-6}$, using constant
slack in this test. All other curvatures agree to relative
$O(\xi)+3\cdot10^{-6}$ with the desired logarithmic ones for large $n$.
On each step the sum of squared log changes is $O(1)$ by the local
norm bound. If the interval has $L$ steps, summing over rows the
squares of their largest partial log changes gives $O(L^2)$ by
Cauchy--Schwarz. Thus the retained curvature list has size
$\tO(n^{.72})$. Use the same displacement formula with separate
gradient and curvature lists, restricting the small system to the
latter and multiplying the whole right side by the cached pairings.
Small solves cost $2.25\cdot.72+O(u)$ per step, and the slack and
right-side applications fit $1+y+O(u)$ per step. This includes
materialization at interval ends.

There are $O(1+n^{[.001]+y/2-.36})$ rebuilds up to logarithms.
Their total exponent is at most $1.892+y/2+O(u)$, and the other
work fits $1+1.5y+O(u)$. Both are at most $1.5+y+O(u)$ on
$[.85,1]$. Use the residual checks of Lemma~\ref{lem:t01-spd}
on the solved systems. Evaluate patch derivatives on the transition
band by the series for $\log(1+x)$, whose tail after $L$ terms is
at most $2|x|^{L+1}$ for $|x|\le1/2$. Taking $O(h)$ terms supplies
any fixed polynomial precision. Round the stored coefficients with
enough guard bits for the polynomial image norms. The local step
lemma applies at the represented displacement each time.

Finally $\sum M_{\rm path}=\tO(n^{1+t/20})$ by the reanchoring
and departure charges, including each carried batch at most twice.
For paths of dyadic size comparable to $n^y$ use the smaller of
$\tO(n^{1-[.4955]+t/20})$ starts and $\tO(n^{1-y+t/20})$ paths
by mass. Multiplying this count by the cost at
$1.5+\max(.5,y)+O(u)$ and summing proves the lemma.
\end{proof}

\section{Whitened coordinates and the schedule of changes}\label{sec:t03}

We describe ordinary slots of one center. Time for this center stops
while it is paused, and reset paths use Lemma~\ref{lem:t02-tilt}.
Write $x$ for the physical point, $S$ for the current block-constant
space and $J$ for block averaging. A displacement will be represented
by its pairings with a growing list of columns. We first give the
algebra and the accuracy required of these pairings. The sampling
and reconstruction algorithms in Sections~\ref{sec:t05}--\ref{sec:t09}
supply these accuracies. All estimates refer to the currently represented
point up to the first invalid estimate or exceeded cap.

\subsection{Anchor coordinates and projected widths}

Let $S_0$ be the allowed space at the inner epoch start. For a starting
row let $r_i$ denote its anchor slack, using its starting slack instead
for a carried exception. Take $H_0=\sum_i v_i v_i\T/r_i^2$ and
the map $A$ constructed in Section~\ref{sec:t02}, so $A\T H_0 A=I$.
The starting row matrix $B_0$ has rows $b_i\T=v_i\T A/r_i$.
Write $F_0$ for orthogonal projection onto $A^{-1}S_0$. The map
from ordinary displacements to physical displacements is $A$, and
the current map to block coordinates is $JA$. In particular block
covectors pull back to $p_i=A\T J\T e_i$. Include the origin as
an additional endpoint with covector zero.

A \emph{survivor} is a starting row still live that has never
departed. Count carried exceptions as departed immediately. Let
$B_{\rm surv}$ and $B_{\rm dep}$ be the partition of $B_0$ into
survivors and all other starting rows, including deleted rows.
A live nonsurvivor is exceptional. The unrestricted proxy and its
dual width on block vectors $v$ are
\[
 P=B_{\rm surv}\T B_{\rm surv}+
       \sum_{i\ {\rm exceptional,\ live}} u_i u_i\T,\qquad
 u_i=A\T v_i/s_i(x),\qquad
 \widetilde w(v)=\|A\T J\T v\|_{P^{-1}}.
\]
Also write $\omega(v)=\widetilde w(v)$ and $D_{ij}=\|p_i-p_j\|_{P^{-1}}$. Penalties and restrictions
are used in the solve only. In particular the width of a lifted
current row uses the whole inverse even on a partition with mergers.

\begin{lemma}[Whitening and restriction]\label{lem:t03-whitening}
$B_0$ is isometric, also on the allowed side. We have
$\|A^{\pm1}\|\le Q^{200}$ and
\[
 (1-O(\xi))A\T H A\preceq P\preceq(1+O(\xi))A\T H A.
\]
The comparison persists under any restriction and addition of the
same positive semidefinite form. For distinct endpoints
$D_{ij}\ge Q^{-153}$, and for $\|v\|_1=1$,
$\widetilde w(v)\ge Q^{-153}$. For any subspace $\mathcal L$ with
orthonormal basis matrix $L$, the projected dual width of a covector
$p$ for a positive metric $M$ is
\[
 \sup_{w\in\mathcal L,\ w\T M w\le1}|p\T w|
 =\bigl(p\T L(L\T M L)^{-1}L\T p\bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
$B_0\T B_0=A\T H_0 A=I$. At the start, and on survivors thereafter,
the squared scale ratios are $1+O(\xi)$. Summing row forms gives
the comparison and~\eqref{eq:t02-regularity} gives the bounds on $A$
from $AA\T=H_0^{-1}$. Invert the comparison by diagonalizing in
the true metric. The physical lift $J\T v$ has mass $\|v\|_1$ by
disjoint averaging, hence Euclidean norm at least $\|v\|_1/\sqrt n$.
The upper bound on $H$ in~\eqref{eq:t02-regularity} now gives both
floors. For the last assertion put $w=L(L\T M L)^{-1/2}z$ and
maximize on the Euclidean unit ball. In particular a restricted
inverse extended by zero is used only as an action on right sides.
All further inversions on that side take place in its range.
\end{proof}

For explicit formulas collect the transposed departed rows and the
live exceptional columns in $C_0$, with signs $-1,+1$ in the diagonal
$T_0$. Since the starting Gram is identity,
\[
 P=I+C_0T_0C_0\T,\qquad
 P^{-1}=I-C_0T_0(I+C_0\T C_0 T_0)^{-1}C_0\T.
\]
Multiplication verifies the inverse. For the penalty append
$A\T a$ with coefficient $\lambda$. For homogeneous restrictions
use~\eqref{eq:t02-signed}, first working on the allowed side of
$F_0$ and then using the additional merger equations. One can
orthonormalize their projections by their Gram, or solve with the
unscaled equations using the singular value bound below.

\subsection{Original columns and displacement measurements}

A \emph{refresh} begins with a flush. Form the current point and
all pending births explicitly, average the physical point on current
blocks and take it as $x_{\rm ref}$. Until the next flush write
\[
 x=x_{\rm ref}+Ay,\qquad Jx=Jx_{\rm ref}+JAy.
\]
After adding private axes, $A$ in an application to $y$ reads only
the real part. The physical point is averaged on its current blocks
at use, with the negligible equality error estimated below.

Keep an ordered list of original generator occurrences until the
inner epoch ends. Its explicit sublist spans $D$ and has orthogonal
projector $\Pi$. It contains starting rows on departure or deletion,
carried rows, flushed births, stable gradient sums defined below,
and the two directions $A\T a,A^{-1}a$ for each merger before its
penalty is enabled. Include any initial penalty and still needed
equality directions. Cache the original columns and their images.
Unflushed births supply ordinary implicit columns $A\T v_i$ given
by the physical normals. A flush promotes them to the explicit list.
Deactivation does not remove a column from either span. Split each
column by $F_0,I-F_0$ and keep both parts, even if one vanishes.

Give each split occurrence a new private axis on its own side,
with entry $Q^{-10000}$. Extend $F_0$ accordingly and the underlying
metric by identity. Zero-extend the entire previous list and all
old displacements. Maintain the occurrence list for each repeated
generator, marking every occurrence, including inactive old ones,
when recording repetitions. This can be done with a shared mark on
a list and a link on each occurrence. Index equal raw grid columns
in a comparison tree using their stored entries, and keep their
common real values literally identical. References to the same
occurrence in a union use one column. Distinct occurrences have
distinct private entries, including the two copies of a birth.
Activity, departure and scale data belong to the individual row.
When changing coordinates transport every retained column and
every old pairing, including private entries. For example under
$A'=AR$ covectors transform by $R\T$ and vectors by $R^{-1}$ on
real axes. Within the epoch a basis change uses the whole augmented
list in its new basis. To transport a span with basis matrix $B$
under a map $T$, project by $(TB)((TB)\T TB)^{-1}(TB)\T$ on its
image when $TB$ has full column rank. Old private entries persist
through changes of the real maps. Thus a change of representation
alone preserves the represented point and its measurements.

In the augmented proxy use $I-B_{\rm dep}\T B_{\rm dep}$ with the
augmented departed columns and the same private entries in their
exceptional corrections, scaled by the appropriate slack ratios.
Use the augmented birth columns for the new rows. We use hats
only when a distinction from the real target is needed. Every
augmented original list has least singular value at least
$Q^{-10000}$ by its private diagonal. The same bound holds after
projecting off a disjoint sublist, by minimizing the joint norm
over coefficients on the latter. This also gives stable explicit
orthonormal coordinates via the Gram. Both $D$ and the full span
grow by inclusion on the common zero-extended axes.

Residualize the implicit list off $D$ and normalize it separately
on the two sides. Write $\Phi$ for the resulting frame. We need
only its change-of-basis coefficients and the guarantee
\[
 G=\Phi\T\Phi,\qquad \|G-I\|=O(n^{-[.00008]}).
\]
For instance whitening in a sketch with this relative squared-norm
error gives the assertion by comparing its Gram with the true Gram.
The efficient constructions are given in Section~\ref{sec:t05}.
The letter $U$ below denotes a radius exponent. With $y_D=\Pi y$,
$m_y=\Phi\T y$, exact measurements on the original list specify
\[
 y=y_D+\Phi G^{-1}m_y,\qquad z_*=(I-\Pi)y.
\]
These are identities defining the represented point in the span.
Computing $m_y$ from raw pairings requires the stored change of
basis only. A pairing with any original column is available even
without computing $G$.

In these coordinates the squared proxy norm of a displacement is
\[
 \|y_D\|^2-\|B_{\rm dep}y_D\|^2 +m_y\T G^{-1}m_y
       +\sum_{i\ {\rm exceptional,\ live}}(u_i\T y)^2.
\]
A penalty adds the square of its scaled pairing. The departed term
has no cross term since its columns are explicit. On $D$ the first
difference is nonnegative up to the private perturbation of the
real isometry. This error is absorbed by the polynomial lower
bound on the proxy, as quantified below. Consequently the form
dominates $\|m_y\|^2/2$. Replace $G^{-1}$ here by identity to obtain
the \emph{small metric}, denoted by $P_{\rm sm}$ without penalty.
This replacement has relative error $O(n^{-[.00008]})$, also after
restriction or adding the penalty. On the orthogonal complement
of all generators the proxy is identity and has no cross terms.

\paragraph{Width and score estimates.}
For an ordinary covector $p$ let $p_D=\Pi p$, $p_\perp=p-p_D$,
$\alpha_*=G^{-1}\Phi\T p_\perp$ and $r_*=p_\perp-\Phi\alpha_*$.
On the generator span its functional is
$p_D\T y_D+\alpha_*\T m_y$. Hence the exact squared dual norm is
the squared dual norm of $(p_D,\alpha_*)$ for the exact small form
plus $\|r_*\|^2$. Suppose a fit $\alpha$ has residual
$r_p=p_\perp-\Phi\alpha$ and
$\|\Phi\T r_p\|\le e\|r_p\|$ for $e=o(1)$.
This follows, for example, from sketched least squares on a
$(1\pm e)$ squared-norm embedding of the frame and this residual.
Sketched orthogonality and the operator bound on the restricted
Gram difference give the assertion up to $\|\Phi\|$. Since
$\alpha_*-\alpha=G^{-1}\Phi\T r_p$, both the coefficient error
and the change in residual are $O(e\|r_p\|)$. Thus
$\|r_p\|\le(1+O(e))\|r_*\|$. The small dual norm of a pure
coefficient error is at most twice its norm. It follows that
\[
 \left(\|(p_D,\alpha)\|_{P_{\rm sm}^{-1}}^2+\|r_p\|^2\right)^{1/2}
\]
has relative error $O(e+n^{-[.00008]})$ plus the relative errors
in the two lengths. This is a sum of squares even when the true
width is very small. For $p=A\T J\T v$ the corresponding score is
\[
 v\T Jx_{\rm ref}+p_D\T y_D+\alpha\T m_y+\langle r_p,z_*\rangle.
\]
This identity holds for every fit. Replacing $z_*$ by a reconstructed
$z$ within $O(n^{-[.002]})$ costs $O(n^{-[.002]}\|r_p\|)$.
Thus a final independent pairing with saving $[.24760]$ on the
product of norms suffices when $\|z\|=O(n^{a/2+t})$, since
$[.24760]-a/2-t>[.00008]$. For an individual inspection take
$e=O(n^{-[.00008]})$ and estimate the small length by fresh signs
of height exponent $[.00012]$. Lemma~\ref{lem:t01-walsh} gives
relative error $O(n^{-[.00005]})$. With the residual length measured
to the same accuracy, both errors are $O(n^{-[.00004]}\widetilde w(v))$.
These are the estimates used in the physical width and score test
\textnormal{(W)} of Section~\ref{sec:t05}. For cleaning, using the
physical row itself in place of $J\T v$ and dividing by its slack
gives the square root of its leverage up to relative $O(\xi)+o(1)$
and negligible additive error. Use anchor slacks on survivors.

For endpoint differences one must use a common linear fit or a fit
to the difference. Independent relative errors on two large endpoints
do not give relative error on their difference. For a transformed
library let $T$ map compressed coordinates to ordinary ones with
$\|T\|\le2$ and let $L$ project onto the span of $T\T$ applied to
all generators. Then $T(I-L)$ is orthogonal to the entire list, where
the proxy is identity. By duality
$\|(I-L)T\T p\|\le2\|p\|_{P^{-1}}$. Use the transformed distance
\[
 D'_{ij}=\max\{\|(I-L)T\T(p_i-p_j)\|,Q^{-300}\}\quad(i\ne j),
 \qquad D'_{ii}=0.
\]
This is at most $3D_{ij}$ including origin pairs. For sketches one
can use orthogonal endpoint axes of length $Q^{-300}/\sqrt2$ to
realize the quadratic version of this floor within $\sqrt2$, or
estimate the unfloored norm and take the maximum for small distortion.
An additive $Q^{-300}$ floor on physical distances is negligible
by Lemma~\ref{lem:t03-whitening}. A label perturbation of size
$Q^{-240}$ has gap at most $2Q^{-240}=o(K^{-100}D_{ij})$ and
pairing at most $Q^{-240}\|b\|_1$ on a raw load $b$. This is
$o(K^{-100})$ times the inspection floor $Q^{-200}\|b\|_1$.
These comparisons also cover coincident transformed endpoints.

\paragraph{Conversion to the birth interface.}
Let $\|v\|_1=1$ and round $J\T v$ as in Section~\ref{sec:t02}.
By the cube bound and $\|x\|_\infty\le1$, this changes physical
width and score by at most $n2^{-300h}$ each. Consequently the
true birth quantities $p_{\rm b},q_{\rm b}$ obey
\[
 |p_{\rm b}-v\T Jx|\le n2^{-300h},\qquad
 |q_{\rm b}-\widetilde w(v)|\le O(\xi)\widetilde w(v)+n2^{-300h}.
\]
Both right sides are $o(K^{-80}\widetilde w(v))$.
In particular the two inspection estimates give the last two
inequalities of~\eqref{eq:t02-birth}. A lower score bound
$v\T Jx\ge M-4K^{-4}(M+\widetilde w(v))$ gives the first, since
$K\to\infty$ and $M\ge0$. The same holds for acceptance using
$\hat p\ge M-K^{-4}(M+\hat q)$ by the estimation errors.
An arrow from an earlier to a later block in a decreasing order
with gap error $o(K^{-4})D_{ij}$ satisfies the lower bound with
$M=0$ after division by its mass two. A zero raw row exits before
normalization.

\subsection{Changing the span and taking a local step}

\paragraph{Preserving measurements.}
We require from point reconstruction in Section~\ref{sec:t08} a
combination $z$ of original columns with
$\|z-z_*\|=O(n^{-[.002]})$. The input to the solve remains the
stored measurements. When adjoining $b$ split generators, work on
each side separately and keep displacement zero on the forbidden
side. If $b>n^a$, flush the old point first, making the displacement
zero. Otherwise project the additions off the old $D$ and extend
$\Phi$ to a well-conditioned basis $[\Phi,V]$ of the joint residual
space. For example in a fresh constant-distortion embedding project
the additions off the old frame and whiten their residual Gram.
Keep just the new columns of this whitening. In the embedding the
two parts are orthogonal and have singular values bounded above
and below by constants, so the same joint bounds hold in truth.
The private diagonal guarantees full rank.

Keep each old measurement unchanged. For the new measurements
estimate $V\T z$ by a further independent draw at height $n^W b$.
For each column the required scalar error is
$\tO((n^W b)^{-1/2}\|z\|)$, hence the vector error is
$\tO(n^{(a-W)/2+t})=o(n^{-[.002]})$ by the refresh bound below.
For example, for a prescribed vector $z\ne0$ drawing a coordinate
with probability $z_i^2/\|z\|^2$ gives the unbiased product
$V_{ik}z_i$ divided by that probability, of second moment at most
$\|V_{:,k}\|^2\|z\|^2$. Average independent draws and take medians
of $O(h)$ repetitions, using Chebyshev and the indicator bound
of Section~\ref{sec:t01}. Zero inputs give zero. Sections~\ref{sec:t05}
and~\ref{sec:t20} implement the pairings without expanding the frame.
Replacing $z_*$ by $z$ costs $O(n^{-[.002]})$ jointly by the
operator bound on $V$. Since $V\T y=V\T z_*$, the inverse singular
value bound for the joint basis shows that the enlarged span
represents a point within $O(n^{-[.002]})$ of the old one.
Convert back by the known triangular basis change on raw columns.
This uses no unknown implicit Gram. A mere promotion of an existing
column preserves all its measurements exactly.

The change is orthogonal to every old generator. Thus it annihilates
the old exceptional and penalty pairings and has local length at most
a constant times its Euclidean length. A birth is added before its
incoming recentering. Its width divided by birth slack is bounded by
the birth rule, so the conversion changes even this normalized slack
by $o(\xi)$. Mark departures after a movement, using the preceding
span for the test, then convert the entire batch together. Insert
both merger directions before enabling the penalty. At the end of
the homotopy add $-(a\T x)A^{-1}a$ using the measured equality
error, so the physical projection is explicit. An imposed equation
in displacement coordinates is $(A\T a)\T y=-a\T x_{\rm ref}$
and subsequent steps obey the homogeneous equation. Old equations
are preserved in each conversion. Only constantly many conversions
are needed per movement or live update, and none on a mere scan.

\paragraph{Stable gradient.}
For survivors let $R_i(v)=s_i(x_v)/r_i$ at time $v$ and let $v_0$
be refresh time. The core coefficient in units of $b_i=A\T v_i/r_i$
is exactly
\[
 2-R_i(v)=2-R_i(v_0)+R_i(v_0)-R_i(v),\qquad
 R_i(v_0)-R_i(v)=b_i\T y.
\]
Store the starting sum $\sum_{i\ {\rm surviving\ at}\ v_0}
(2-R_i(v_0))b_i$ as one explicit generator and remove each departing
summand at its original coefficient. Denote the remainder by $c_v$.
In augmented coordinates the gradient including the private identity
and a possible penalty is, up to the private perturbations,
\[
 c_v+(I-B_{\rm dep}\T B_{\rm dep})y+
 \sum_{i\ {\rm exceptional,\ live}} l_i A\T v_i+
 \lambda(a\T x)A\T a.
\]
Here $l_i$ is the actual negative patched slack derivative, or
$1/s_i$ on an unanchored birth. Thus a departing survivor loses
both its original affine term and its contribution to the linear
map before the new coefficient is added. Deleted rows get no
replacement term. All exceptional and penalty terms are measured
on original generators. The identity derivative on the implicit
measurement block is $G^{-1}m_y$. Use the coefficients of
$(I-\Pi)z$ on $\Phi$, computed by changing basis on original
columns. Their error is $O(n^{-[.002]})$ by the least singular
value bound for $\Phi$, and the pure coefficient dual bound gives
the same order in the local dual norm. Replacing the entire
identity derivative by $m_y$ without reconstruction could incur
an error proportional to $\|m_y\|$.

To detect departures use the exact explicit pairings and estimate
all fixed survivor pairings with $z$ at height $n^W$ as above.
Each $b_i$ has norm at most one by isometry. The sampling error
$\tO(n^{(a-W)/2+t})$ and reconstruction error together are
$O(n^{-[.002]})=o(\xi)$ per ratio. Mark at $\xi/2$ before the
conversion, leaving the prescribed tolerance even after conversion.
A single movement may cross the core boundary. Perform this test
before using the affine formula at its new endpoint.

\paragraph{Restricted solve and error bounds.}
The gradient belongs to the full span, which is invariant under
$F_0$, and the metric has no coupling to its orthogonal complement.
On the allowed side form the small metric with the penalty. For
gradient $g$, matrix $M$ and additional constraint columns $E$
in these coordinates, put $R=M^{-1}$ and take the full step
\[
 -Rg+RE(E\T RE)^{-1}E\T Rg ,
\]
omitting the correction for an empty list. This follows by eliminating
the multipliers. The omitted complement has zero step. The same
calculation in original coordinates is the signed Woodbury system
of Section~\ref{sec:t02}. The gradient error is $o(1)$ in dual norm,
and after restriction and whitening by the exact proxy with penalty
the small matrix differs from identity by $O(n^{-[.00008]})$.
The inverse identity bounds the step error by this order times the
bounded decrement, plus the gradient error. The proxy itself is
within relative $O(\xi)$ of the logarithmic metric. These bounds
fit Lemma~\ref{lem:t02-local}. A conversion of length $\tau=o(\xi)$
changes the gradient in starting dual norm by at most
$(1+O(\xi))\tau/(1-\tau)$ by integrating the Hessian and changes
local lengths by a factor $1+O(\tau)$. Thus the slack between the
input and output decrements covers all conversions.

We detail why the augmented solve has the asserted physical meaning.
With the private entries of the columns set to zero, but with the
ambient private identity retained, the full ambient step cancels
the current private displacement. Its gradient there is exactly
that displacement and the equations have no private terms.
Compare the two ambient systems \emph{before} making any basis
change. With bounded private displacement, \eqref{eq:t02-regularity},
$\|A^{\pm1}\|\le Q^{200}$ and the cube bound imply errors below
$Q^{-8000}$ in their forms, gradients and equations. Indeed the
raw private entry is $Q^{-10000}$, slack inverses cost at most
$Q^{122}$, penalty coefficients at most $2Q^{500}$, and every
outer product difference contains a private error and at most
one physical column. There are at most $Q^{20}$ rows. This
also covers the original-scale subtractions and the gradient sum.
The ambient real proxy has inverse norm at most $Q^{500}$ by the
cube and whitening, with the same bound on the initial allowed
side. Its norm including the penalty is at most $Q^{904}$.
The physical equality columns $E_0$ are orthonormal in $S_0$,
and $F_0 A\T E_0$ has least singular value at least $Q^{-200}$
by testing against $A^{-1}E_0$. Thus a direct bound for the
inverse equality Gram is $Q^{1304}$.

For a sharper perturbation estimate whiten first on the initial
allowed side by the unperturbed penalized proxy. The transformed
equations have least singular value at least $Q^{-652}$.
A change below $Q^{-8000}$ becomes at most $Q^{-7499}$ in the
whitened form and at most $Q^{-7749}$ in the equations and
gradient. The projection onto the equation span changes by at
most twice the column change divided by the smaller least singular
value. Indeed a unit vector in either span uses coefficients of
norm at most this reciprocal, and projecting off the other span
kills its unchanged part. The two complementary cross terms
bound the projector difference. For a translated constraint,
correct the old feasible point's residual with the new right
inverse, of norm at most $2Q^{652}$, then solve on the homogeneous
space. The refresh translation and displacement have norm at most
$Q^{203}$ on real axes, and the whitened full gradient has norm
below $Q^{1500}$ by the same column bounds. The inverse identity
on the whitened form and undoing the whitening therefore leave
errors below $Q^{-3000}$ in the projected step and the equality
corrections. This comparison never inverts a singular zero extension.

It follows inductively from zero at a flush that the private
displacement has norm $O(n^{-[.00008]})$ after a full step, including
the small metric and reconstruction errors. Between steps the
bounded number of conversions and the final explicit projection
preserve this bound. Earlier physical equalities have at most
additive negligible errors, since successive averaging projections
are nested contractions. At a flush discard private displacement
and average on the current partition. All changes of basis and
measurement recovery in the augmented list are polynomially
conditioned by the private diagonal. Recompute tables from original
columns, round new measurements on a common grid and leave old
entries unchanged. A grid error is amplified locally by at most
the polynomial bound for that list and the physical metric.
Choose precision to make their sum over the capped run below
$Q^{-500}$ in local length, as in Section~\ref{sec:t22}.
This argument compares the step at the represented point, without
requiring future discrete decisions to agree with those on a
different trajectory.

\subsection{Surviving rows and displacement clocks}

For times $i\le j'$ within a refresh put $y_{ij'}=y(j')-y(i)$
and let $d_{ij'}$ be its private part. With the explicit projector
at the later time we have
\[
 \|(I-\Pi_{j'})y_{ij'}\|
 \le \|B_{{\rm surv},j'}y_{ij'}\|+\|d_{ij'}\|+O(Q^{-500}).
\]
Indeed pair $y_{ij'}$ with a unit vector perpendicular to the later
explicit span. On real axes insert the isometry $B_0$ on both
sides. The departed pairings of the unit vector vanish up to the
private entries, leaving only survivor and private terms. Survivor
pairings are changes of slack ratios. Both endpoint ratios are
within $O(\xi)$ of one, so their squared changes are bounded by
a constant times the capped squared log changes. This remains
true at a crossing for rows tested just before removal, by the
bounded single-step change.

Restart a refresh if the survivor norm from its start or $\|m_y\|$
reaches $n^{a/2+t}$. For any anchor clock of exponent $q$ inside a
refresh also test its own survivor norm at $n^{q/2+t}$. Use constant
slack, for example accept below half the threshold and restart above
twice it. A crossing movement increases either required norm by at
most a constant in the old frame, since the local metric dominates
the implicit square and the surviving logarithmic square. Removing
rows only decreases the latter and enlarging $D$ only decreases
the perpendicular norm apart from conversion error. Thus the
preceding bounds still hold to constant factors at the crossing,
including $q=0$. This gives the input bound for a provisional
reconstruction before testing the new endpoint. Restart before
further use on overflow.

To perform a survivor test take the difference $w$ of the two
reconstructions $y_D+z$ and project it by the later explicit
pairings. By the isometry the desired square on $w$ equals
\[
 \bigl(\|\Pi_{j'}w\|^2-\|B_{{\rm dep},j'}w\|^2\bigr)
       +\|(I-\Pi_{j'})w\|^2-\|w_{\rm priv}\|^2
\]
up to negligible private error. Compute the parenthesis on the
grid using cached pairings, and the private square by sparse
entries. Use fresh constant-distortion signs for the perpendicular
square. The parenthesis is nonnegative up to negligible error,
so the sampled square is bounded by the survivor square plus the
bounded private square and negligible error. Thus a sufficiently
small constant distortion suffices despite the subtraction.
The two reconstruction errors change the survivor norm by
$O(n^{-[.002]})$ by isometry. Test $m_y$ directly.

\begin{lemma}[Projected motion]\label{lem:t03-projected}
For two times within a refresh write
\[
 z(j')-z(i)=-\Pi_{j'}z(i)+v_{ij'},\qquad
 v_{ij'}=z(j')-(I-\Pi_{j'})z(i).
\]
The second term has norm $O(1)$ on one movement and
$O(n^{q/2+t})$ from an anchor of exponent $q$, including a
crossing. Its squared norm sums to $\tO(n)$ on disjoint intervals
over all refreshes. Each clock incurs $\tO(n^{1-q})$ survivor
restarts.
\end{lemma}

\begin{proof}
Nesting replaces $v_{ij'}$ by $(I-\Pi_{j'})y_{ij'}$ up to the
two endpoint errors. Apply the survivor inequality. For clarity,
partition each interval into maximal dyadic subintervals on the
padded time axis. There are $O(h)$ pieces and each final survivor
survives all pieces. Cauchy--Schwarz on its telescoping changes
costs $O(h)$. At each scale the pieces are disjoint, so
Lemma~\ref{lem:t02-motion} bounds the total by $\tO(n)$ after
summing scales. There are $O(nh)$ movement endpoints, so bounded
private squares and endpoint errors have the same total bound.
The individual and anchor bounds follow from the tests. At a
measurement crossing $\|m_y\|\le\|\Phi\|\|(I-\Pi)y\|$, so the
survivor test quantity from refresh start must also be of threshold
order by the private bound. Each forced restart thus consumes
$\Omega(n^{q+2t})$ square on disjoint intervals, proving the count.
\end{proof}

\subsection{Levels, clocks and materialized images}

Use the grid $s=0,d,2d,\ldots,[.497]$, shortening the last step.
Zero is the initial identity and the continuous endpoint of the first
level estimates. The positive levels perform the filtering reductions
of Section~\ref{sec:t04}. Their compressed width exponent, radius
exponent, squared stack exponent and stopping exponent at clock $q$
are respectively
\[
 r=1-(s-2d)_+,\qquad U=r/2,\qquad g=s,\qquad M(q)=s+q+[.00002].
\]
A reduction decreases the stopping exponent from its preceding value,
initially one. Split each positive drop into $\lceil10^6/u\rceil$
equal stages, so consecutive stops differ by at most $10^{-6}u$.
The cutoff exponents within the level increase from $s-d$ to $s$.
The rank estimate used for scheduling is the following one proved
in Section~\ref{sec:t04}. From preceding stop $f$ and cutoff at
least $s-d$, the tried width and the change rank have exponent at
most $f-s+d$ up to logarithms. In particular the residual from a
new level has width at most $1-s+d$, fitting the next $r$.
For a continuation at parent clock $l$ the corresponding bound
is $l+[.00002]+d$. We describe the schedule independently of the
choice of the filter on a particular list.

\paragraph{Long reductions.}
On passing from epoch $l$ to its child, freeze all constructed
terms through level $1-l-[.001]$, rounding the cutoff down on
the level grid. That is, keep their compressed factors and continue
them under the changes of coordinates, instead of constructing
their original lists again. At the parent, $M(l)\le
1-[.001]+[.00002]<1$ on these levels. For each branch continue
its residual separately. Start the correction for the difference
of the old and transported terms at $1-l-[.0005]$, rounded to
the next level. The rank bound $l+[.0002]$ including changes and
rounding fits the incoming width there since
$[.0002]+d<[.0005]$. Construct the further levels at the child
before its own freeze. The first level past the preceding freeze
has $r\le l+[.001]+2d\le l+[.0011]$, and subsequent widths only
decrease. All comparisons are on each branch separately. The
number of branches at most doubles per transition and is fixed
at fixed $j$.

At the child of $[.502]$ the freeze reaches
$1-[.502]-[.001]=[.497]$. Store the last correction directly
in width $[.5022]$. Carry the frozen arrays thereafter, using
the thin updates at subsequent boundaries. The last residual
has width $1-[.497]+d$, and the projection onto the starting
explicit columns has width at most $[.4957]$. Together with
the correction bound and the subsequent changes these are all
at most $[.5032]$. A direct term is retained as two factors.
Its width need not fit the explicit generator cap.

\paragraph{Short reductions.}
Reduce to $.50$ if shorter, then to $[.4952]$ if shorter.
A reduction never lengthens an interval. Flush at starts through
$[.4952]$ inclusive. At the last full updates subtract the product
of the two change factors explicitly, through width $[.5001]$
from the half clock or $[.4957]$ from the inner epoch, as applicable.
The stops give these bounds since $[.00002]+d<[.0001]$ and the
inner list fits its cap. Keep the preceding full table until the
new one is usable. Insert the library clock $q_s$ and the local
clock $k$ given by
\[
 q_s=\begin{cases}
 \min([.4952],[.4955]-s)&s<[.252],\\
 W-s&s\ge[.252],
 \end{cases}
 \qquad
 k=\begin{cases}
 \min(a,[.4952]-s)&s<1/6,\\
 q_s&s\ge1/6.
 \end{cases}
\]
Here $0<k\le q_s\le[.4952]$. In particular the cap on $q_s$
applies through $s=[.0003]$. Keep full tables there. Below
$[.4952]$ subdivide every remaining passage to $q_s$ and then to
$k$ in gaps at most $[.00005]$, including the step creating the
library. Insert the same intermediate materializations for later
reductions requiring these images. Shorter library starts need
not flush the ordinary system. At each local start retain the
span of all subsequent additions throughout its interval, even
after promotion to explicit status. The middle range is
$[.252]\le s\le[.495025]$. Above it only the absolute test of
Section~\ref{sec:t10} is required.

\begin{lemma}[Scheduling and growth]\label{lem:t03-schedule}
An ordinary clock of exponent $q$ has
$\tO(n^{1-q+t/20})$ starts, allowing inherited starts.
New columns used within an interval have width exponent at most
$q+2t$. In particular the union off the initial refresh space
fits $a+2t$, and the explicit list in ordinary service fits
$[.4957]$. A clock driven by extra requests has the additional
charge of the actual number of such requests divided by its
capacity, up to rounding at parent starts.
\end{lemma}

\begin{proof}
Use nominal length $\lceil n^q\rceil$ ordinary slots, or that
many actual uses for a clock serving a stream of requests.
Restart on reaching this count, on the applicable survivor
test, or when growth since start would exceed $n^{q+t}$.
Start descendants when an ancestor starts, ordering simultaneous
starts from coarse to fine and coalescing ties. A clock in this
hierarchy is forced only by clocks of at least its exponent.
A separate local data structure can also expire with its enclosing
interval. Count the last partial interval once there. Include
intermediate clocks needed for telescoping even if no filter changes.

Charge each new original occurrence once on entry and once more
if promoted. Include inactive occurrences and the prescribed
splits. By Lemma~\ref{lem:t02-motion} ordinary growth totals
$\tO(n^{1+t/20})$. A refresh adds constantly many gradient columns,
posted just after zeroing its own counters. For coarser counters
charge these by slots, coalescing simultaneous starts and allowing
constant slack. They cannot force their own refresh. Initial epoch
work is charged to its start. Inside an inner epoch the number
of slots, changes, mergers and departures before the crossing
batch is $O(n^{[.4955]})$, including the carried allowance.
Even retaining all inactive columns and a constant number of
columns per slot fits $[.4957]$ for large $n$.

For a growth jump of size $b$ test all affected scales before
its first use. Close the expired intervals on the old representation,
flush the old point if required and process the batch once in
the new starting data. If a width threshold is exceeded by the
jump alone, the batch belongs to the starting space, outside
the subsequent growth count. Do not charge it again to an empty
interval. If an incremental table is used, tile the actual batch,
including a final partial tile. Thus a closed interval of previous
rank $R$ uses at most $R+O(n^{q+t})+O(b)$ columns including the
single overshoot. The first two terms are covered by its regular
start and previous-rank allowances. An excess can be charged
to the arriving columns since $1+b/n^{q+t}$ bounds the tile
count up to a constant. In particular for a continuation with
preceding stop $M(q)$ the intervening rank before the jump fits
$q+2t<M(q)-s$. A jump violating this bound closes that ancestor
as well, so no continuation is applied with an invalid rank.
Store the pre-jump coefficients before adjoining the new columns.
This convention also covers a simultaneous merger and change
of the split maps.

Disjoint runs between growth restarts consume at least a threshold
of actual growth including their final batch. They contribute
$\tO(n^{1-q})$ starts. Lemma~\ref{lem:t03-projected} gives the
same count for survivor restarts. Slot or use counters give the
stated division by capacity. In particular if a short stream has
$B$ additions and $H$ uses within parent intervals, its own
count is $O(B/n^{q+t}+H/n^q)$ plus one per parent interval.
There is no growth allowance charged once per use. Add the
ancestor counts, using Lemma~\ref{lem:t02-motion} for epochs.
The schedule has finite depth at fixed $j$, and taking the
largest count exponent proves the lemma.
\end{proof}

\begin{lemma}[Intermediate materializations]\label{lem:t03-materialization}
At a child clock $l$ from $[.4952]$ down to $k$, the compressed
images of the current original generators, split maps, endpoints
and restriction data, and the factors for their changed pairings,
can be prepared at exponent $1.5+l+O(u)$ per regular start.
The same bound applies to the library representatives at $q_s$.
The long and full updates and the solves for these changes obey
the corresponding boundary allowances.
\end{lemma}

\begin{proof}
Maintain the maps $F_0 A\T,(I-F_0)A\T$, both splits of $A^{-1}$
for projection directions, and their compressed images, including
the corresponding images on all original generators and old rows.
Store endpoint columns before averaging. A current block is a
size-weighted average of its children. Update one index of a
pair table at a time, using linear work in the other dimension
per merge. New thin tables can also be aggregated by one disjoint
scan in each index. Preserve the old version when an older
measurement uses it. Equality cuts, changes of the whitener and
changes of the starting projection have the thin factors proved
in Section~\ref{sec:t02}. A span projection onto new images is
formed by their Gram after removal of the previous span. Keep
its private axes, including for inactive columns. The private
diagonal lower bound permits the same operation in compressed
coordinates by the additional injection of Section~\ref{sec:t04}.

At a long start every new table factors through $r$, so it costs
at most $\mathcal U(1,1,r)+t/10$, including its Gram and
orthonormalization. Use $r\le l_{\rm parent}+[.0011]$ for new
levels, and the preceding change width for frozen ones. At the
first start use full square products. The boundary calculation
in Section~\ref{sec:t02} gives the asserted costs. Full subtractions
use $\mathcal U(1,1,[.5001])$ or $\mathcal U(1,1,[.4957])$ up to
overhead, both $2+O(u)$ by slicing at $(1,1,.5)$. A flush can
also form all outstanding images through the inner cap, including
the current point by solving the original Gram and applying its
coefficients first. Even a dense matrix-vector application at
each refresh costs exponent $2-a=1.5+O(u)$ amortized.

For an intermediate start the parent clock is at most
$l+[.00005]$. Its preceding stop, cutoff gap $d$ and growth
allowance put the change width within $l+[.0001]$, since
$[.00005]+[.00002]+d+2t<[.0001]$. For a table $XY$ with
contracted dimension of exponent $r$, a change $I-U_1U_2\T$
gives the two factors $XU_1$ and $U_2\T Y$. Retain these with
the old table. For old images $Y$ apply $U_2\T$ first, then
$U_1$ to materialize the changed compressed images. If both
sides change use the already updated side for the second change,
including its cross term. Build images of new raw columns directly
by multiplying their batch by the current compressed map. In
particular a batch of unflushed births uses the split input
maps, with columns already present at the parent taken from
the parent's images. Each product fits
$\mathcal U(1,r,l+[.0001])+t/10$ by permutation and padding.
Only the factors of a changed full pairing table are required
at these short starts. A selected row or linear combination
uses the two factors in succession.

Here is the continuous cost comparison. At the limit
$k=.5-s$, $r=.5+k$ on both sides of every switch, with
$0\le k\le.5$. Since
\[
 r-k(1+r)=.5-.5k-k^2=(.5-k)(1+k)\ge0 ,
 \qquad \mathcal U(1,r,k)=1+r=1.5+k,
\]
the local endpoint is flat. Interpolate its product program
with the one at $(1,1,.5)$ of cost two. For $k<.5$ use weight
$(l-k)/(.5-k)$ on the latter. The interpolated middle side
dominates $r$ and the cost is $1.5+l$. At $k=.5$ only the full
endpoint is needed. At positive $u$ move $s,l$ to the nearest
limiting intervals and slice the sides back. All movements
are $O(u)$ uniformly, including at the cap and the two switches.
This proof never divides an exponent error by $.5-k$.

For a small Gram solve of width exponent $w\le r$ the square
cost is $2.25w+O(u)\le w+1.25r+O(u)$. For products through
that width on the compressed side one obtains a program of cost
$r+1.25w$ for shape $(r,w,w)$ by interpolating
the scalar-vector product at $(r,0,0)$ and the square product
at $(r,r,r)$, or by slicing the long side into squares.
On a fixed side $w$, interpolation between matrix-vector and
square products at $(w,w,0)$ and $(w,w,w)$ costs $2w+v/4$
for right sides of width exponent $0\le v\le w$. Applying a
cached inverse has this same cost, at most $w+1.25r$. For a collection of solves of orders $m_i$
with $\sum_i m_i$ of exponent at most $l+O(u)$ and maximum
exponent at most $r$, the square work satisfies
\[
 \sum_i m_i^{9/4+t/10}
 \le (\max_i m_i)^{5/4+t/10}\sum_i m_i.
\]
This gives $l+1.25r+O(u)$ for the changes at an intermediate
start by the preceding width bound, at most $1.5+l+O(u)$.
For a first long reduction use $1-s+d$ as the preceding width.
The same calculation divides a batch larger than the side
into full tiles and one last tile where separate changes are
needed. Ordinary small systems of width $[.4957]$ cost less
than $1.5$ per slot for sufficiently small $u$.

Finally take true cell means for the geometric tests by disjoint
sums of compressed rows in each copy. At the capped library use
the full tables, including sums in both indices. Otherwise a
cell of size $m_C$ uses $\lceil m_C/n^s\rceil$ sampled members
for its routing representative, as proved in Section~\ref{sec:t04}.
Single choices use indirection. For cells requiring more than
one choice the count is at most $2\sum_C m_C/n^s=\tO(n^{1-s})$.
Sum the corresponding rows on both sides of the earlier full
table and on the two thin factors. This costs exponent $2-s$,
which fits $1.5+q_s+O(u)$ on both uncapped branches. The
intermediate products also cover the actual compressed means
and endpoint images, since $1+r\le1.5+l+O(u)$. An oversized
arrival uses the preceding images and additional tiles as in
Lemma~\ref{lem:t03-schedule}. Multiplying costs by actual
start counts and summing over the fixed levels proves the
claimed accounting.
\end{proof}

\section{Filters and sparse representations}\label{sec:t04}
A filter acts on the right of a list of row vectors. It controls
the operator norm of a family of normalized differences, while
recording the part removed from the list in factored form.
We use the levels $s=d,2d,\ldots,[.497]$ of Section~\ref{sec:t03},
shortening the last step. Recall that $r=1-(s-2d)_+$ and
$M(l)=s+l+[.00002]$. A reduction at clock $l$ lowers the
stopping exponent to $M(l)$. From the previous stop (initially
one) use $\lceil10^6/u\rceil$ equal substeps for each positive
drop, omitting its left endpoint. Thus consecutive stops $f,m$
satisfy $0\le f-m\le10^{-6}u$. A repeated stop, if needed
after a change, takes one stage. Only clocks with $M(l)\le1$
are used for reductions, as ensured by the freeze offsets.

Fix the entire schedule of stages along a level before drawing
any filters. If it has $J_*$ stages, use at stage $j$ (a local
index here) the squared operator cutoff exponent $z'_j$,
floor parameter $\delta_j$ and logarithmic exponent $G_j$ given by
\[
 z'_j=s-d+jd/J_*,\qquad
 \delta_j=Q^{-450-40(J_*-j)/J_*},\qquad G_j=5\cdot4^{j-1}.
\]
One can reserve positions for both children of a scheduling
choice and skip unused positions, always using the last position
at library creation. Restarts reuse the parent's output and the
same ordered suffix of positions. The number of positions is
constant for the fixed program. In particular adjacent cutoffs
have a strictly positive exponent gap, including across reductions.

\subsection{One pass}
\begin{lemma}[Shifted grids and differences]\label{lem:t04-grids}
Let $X$ consist of $\tO(n)$ polynomially bounded rows including
a distinguished zero. In a pass at stage $j$ one can construct a
matrix $R_0$ with $h^{O(1)}$ entries per column and a matrix $E_0$
of bounded rows representing $X=R_0\T E_0$. With high probability
the column differences have $\ell_1$ norm at most $h^{O(1)}$
times the point distance floored at $\delta_j$. The construction
also gives a graph of $\tO(n)$ edges with logarithmic-power
stretch in the floored metric.
\end{lemma}
\begin{proof}
Write $X_i$ for row $i$, and let $e_i$ denote its coordinate
unit vector. At stage $j$ use a dyadic floor
$\delta_0\in[\delta_j/2,\delta_j]$. Take dyadic
radii $R$ from this floor to above twice a common upper bound
for the norms.
We use shifted partitions in the spirit of
\citet{FakcharoenpholRT04}. Take an independent
sign embedding in $k=O(h)$ coordinates, scaled so that on this
list all distances are contracted by factors between $1/2$ and
one. This follows by the fixed-vector
sign estimate of Section~\ref{sec:t01} and a union bound on the
list of pairs, with a constant rescaling.

At each radius use $O(h)$ independently shifted grids of side
$200kR$ in these coordinates. For each point and copy, take
the distance to the nearest cell face minus $R$, clipped to
$[0,R]$ as its
weight on that cell. With probability at least $.9$ it is $R$,
by a union bound over the $k$ coordinates. A binomial tail
and a union bound over points and scales give every point
padding to depth $2R$ in a constant fraction of copies and total weight
at least a constant times $Rh$ with high probability. Normalize
at each point to obtain a distribution. Its $\ell_1$ variation
between two points at distance $d_0$ is $O(\min(1,d_0/R))$,
since the weight of each cell extended by zero is Lipschitz
and at most two labels per copy enter the difference. Each cell
has original diameter $O(h^2R)$. Every pair at distance at most
$R$ shares a cell in some copy by the same padding. Use
independent shifts on a sufficiently fine grid. Sorting cell
keys takes $\tO(n)$ time after embedding.

In particular the positive supports in different cells of
one copy have separation at least $2R$ in the original metric.
By using copies padded to distance $2R$ to every face we
may assign each point a copy containing its entire $R$-ball.
Use the mean of the points in a cell as representative. Use
singletons at one smaller scale and terminate with a single
representative at the origin above all scales. Couple each
point's distributions on consecutive scales by their product.
For each label pair used, put the difference of representatives
(finer minus coarser), divided by a common dyadic upper bound
$\asymp h^2R$ at the lower radius, into an edge matrix $E_0$.
Explicitly, if $\mu_{i,R}$ is the distribution at $i$,
the coefficient for labels $a,b$ at $R,2R$ is the divisor
times $\mu_{i,R}(a)\mu_{i,2R}(b)$. A point in both cells
bounds the length of the representative difference by the
sum of the two diameter bounds. There are
$\tO(n)$ outputs, and polylogarithmically many incidences per
point. Differences of the products in $\ell_1$ are bounded by
the sum of the two marginal differences. Subtract the origin's
flow from every point. Telescoping gives
\[
 X=R_0\T E_0,\qquad
 \|R_0(e_i-e_j)\|_1\le h^{O(1)}
                  \max(\delta_0,\|X_i-X_j\|).
\]
The floor covers the singleton coupling. In particular the net coefficients after origin subtraction
at $i$ are bounded by $h^{O(1)}t_i$ for $t_i$ a dyadic upper
estimate within a factor two of $\max(\delta_0,\|X_i\|)$.
Stack into a matrix $Z_0$ the edges, every point's deviation from
its cell mean for every partition divided by the diameter bound
and the rows $X_i/t_i$. In this stack repeat each edge once for each
original incidence, counted before subtracting the origin.
Its rows have bounded norm.

For the graph join every member of each cell to one fixed member
by an edge of length their floored distance. For a pair choose the
first dyadic radius covering its floored distance. Padding gives
a path of at most two edges of total length $O(h^2)$ times that
distance. The triangle inequality gives the lower bound. All
diameter bounds may be rounded up with constant slack. With a
shift uniform on a grid of mesh $\tau$ the probability of any face
test changes by at most $2\tau/(200kR)$ per coordinate, so a
sufficiently fine polynomial mesh suffices.
\end{proof}

\begin{lemma}[Information loss and refinement]\label{lem:t04-info}
At a stage with cutoff $z'=z'_j$ and stop $m>z'$, suppose
the previous stage has cutoff $z<z'$ and stop $f\ge m$.
Allow an intervening right contraction $C$ with
$\operatorname{rank}(I-CC\T)=\tO(n^{f-z})$, zero extensions
and $\tO(n^f)$ deletions or introductions of block averages.
The following algorithm takes $\tO(n^{f-m})$ passes and tries
total width $\tO(n^{f-z'})$. At the first stage use $f=1$
without a previous filter. The final contracted stack has
squared norm $O(n^{z'})$ and at most $n^m$ marked points.
\end{lemma}
\begin{proof}
We first bound the total loss in the stacks $Z_0$ of
Lemma~\ref{lem:t04-grids} during a stage, with the list
updated after each pass by $X\gets XV$. For the contraction
$V$ of that pass write $H'=(I-VV\T)^{1/2}$. We claim
\[
                   \sum_{\rm passes}\|Z_0 H'\|_F^2=\tO(n).
\]
This permits changing all the partitions and edges between passes.
For a list of size $N$ and $\sigma>0$ consider the information
$I_{\sigma}(X)$ about a uniform index $J$ obtained from $X_J+\sigma G'$,
with $G'$ an independent standard Gaussian vector. Explicitly,
if $f_i$ is the density conditional on $J=i$ and
$f=N^{-1}\sum_i f_i$, the information is
$N^{-1}\sum_i\int f_i\log(f_i/f)$. It lies in $[0,\log N]$ by Jensen and
the pointwise ratio bound. Conditional information is defined
by averaging the same expression with the conditioning variables
fixed. Factoring densities in the logarithm gives the chain
rule, and nonnegativity again follows by Jensen.

Observing both $X_J V+\sigma G_1$ and $X_J H'+\sigma G_2$ with independent
standard Gaussian noises gives $I_{\sigma}(X)$ by orthogonal change of
coordinates, since $[V,H']$ is a row isometry. Thus
$I_{\sigma}(X)-I_{\sigma}(XV)$ is the conditional information from the second
observation given the first. It bounds below this same quantity
with a cluster label of $J$ also given, by the chain rule applied
to the index together with its deterministic label.
For a partition into clusters of diameter at most $\sigma$ and means
$\mu_C$, we have
\[
 I_{\sigma}(X)-I_{\sigma}(XV)\ \ge\
 \frac{c_1}{N\sigma^2}\sum_i\|(X_i-\mu_{C(i)})H'\|^2
\]
for an absolute $c_1>0$. Indeed, condition on the cluster
and the first observation, with posterior weights $p_i$. The
remaining information is the average relative entropy of the
second laws $P_i$ to their mixture. With $\mathrm{TV}$ denoting
half the $\ell_1$ distance of densities, it is at least
$\tfrac12\sum_{ij}p_i p_j\,{\rm TV}(P_i,P_j)^2$ by triangle
inequality and the fact that relative entropy bounds twice
squared total variation. For the latter fact, restrict to the
positive density difference event by Jensen and use the binary
divergence's second derivative at least four in its first
parameter. The midpoint hyperplane between means gives variation
at least a constant times $\|(X_i-X_j)H'\|/\sigma$, by integrating a
standard normal density within $[-1,1]$. In a cluster of size
$k'$ the expected $p_i p_j$ given the cluster is at least
$e^{-1/4}/(k')^2$. Indeed for first densities $f_i$ and their
cluster average $f$, the integral of $f_i f_j/f$ is at least
$(\int\sqrt{f_i f_j})^2\ge e^{-1/4}$ by Cauchy--Schwarz
and completing the square. Sum over pairs, using the identity
that the sum of squared differences is $2k'$ times the sum of
squared deviations, then weight clusters by $k'/N$.

Use $\sigma$ equal to the fixed diameter bound for each scale and
sum over passes by telescoping for each copy. For the normalized
points, put $x=\|X_i\|$, $y=\|X_i V\|$. Their squared
losses are controlled by the logarithmic potential since
\[
 \|X_iH'\|^2/t_i^2
 = (x^2-y^2)/t_i^2
 \le 4(x-y)/(\delta_0+x)
 \le 4\log((\delta_0+x)/(\delta_0+y)).
\]
The total available drop is $O(N\log Q)$.
For each copy of an edge insert its own incident point, common to both clusters,
to bound its normalized squared loss by a constant times the
two normalized deviation losses at that point. The terminal
case uses the normalized point instead, and each point occurs
only polylogarithmically often. This proves the claim.

\paragraph{Constructing the contraction.}
In this paragraph $W$ denotes a trial matrix and $l$ a power
index. Start with $B=Z_0$.
Maintain $\|B\|^2\le M$,
starting at a dyadic upper bound for $\|Z_0\|_F^2+1$. Halve $M$ until
$M\le n^{z'}$ (within factor two). At each level try widths
$k=1,2,4,\ldots$ up to the column dimension, capping the final
doubling there. On each trial start from the same $B$ and put
\[
 D=B\T B/M,\quad W=D^{l}\Omega,\quad
 P=W(W\T W+\delta I)^{-1}W\T,\quad
 l=1000h,\quad \delta=Q^{-10000}.
\]
Here $\Omega$ has $k$ columns of independent uniform entries on
a dyadic grid of mesh at most $Q^{-200}$ in $[-1,1]$.
Accept if the squared norm of $B(I-P)$ is small, using a test
guaranteed to accept below $.4M$ and reject above $.49M$.
On acceptance replace $B$ by that product and halve $M$.
The product of accepted $I-P$ in order is $V$.

For the test apply the $2000h$-th power of
$(I-P)D(I-P)$ to an independent random grid column of the same
kind and accept if its norm is at most $.45^{2000h}$. Indeed any fixed unit
direction has absolute inner product at least $Q^{-70}$ with
probability $1-O(Q^{-68})$ by conditioning on all but a largest
coordinate. The upper estimate uses column norm at most $Q$.
Both estimates have slack since
$(.49/.45)^{2000h}>Q^{100}$ and
$(.45/.4)^{2000h}>Q^{100}$. Either decision in the
intermediate band is valid.

Fix an orthonormal frame before drawing $\Omega$. Write $j$
locally for a prescribed row count in $[1,k]$. In this frame
the leading $j\times j$ submatrix of $\Omega$ has least
singular value at least $Q^{-72}$ except
with probability $O(jQ^{-68})$. Indeed, condition on all but one
of these columns and choose a unit normal to the others in
$\R^j$. Its lift to the original frame has unit length, so the
remaining column has distance at least $Q^{-70}$ from their span
except with probability $O(Q^{-68})$ by the grid estimate above.
Take a union bound over the $j$ columns. In any unit combination a coefficient
has magnitude at least $1/\sqrt j$, giving length at least
$Q^{-70}/\sqrt j\ge Q^{-72}$ since $j\le Q^2$. Appending the
remaining columns can only increase the row Gram. We use the
eigenframe of $D$ in decreasing order and count these exceptions
in the $Q^5$ union bound below.
If at most $k$ eigenvalues exceed $1/8$, every unit vector in
the space above $1/4$ can thus be fitted by $W$ with coefficient
norm at most $Q^{72}4^l$, matching all coordinates above $1/8$,
with error at most $Q^{74}2^{-l}$ on the rest. The ridge objective
(squared error plus $\delta$ times squared coefficient norm)
is then $o(1)$ uniformly. Thus $I-P$ has norm $o(1)$ on that
high space, and by symmetry $\|B(I-P)\|^2/M\le 1/4+o(1)$.
This proves termination and implies that a previous failure at
the same level certifies at least $k/2$ eigenvalues above $1/8$.

In the latter case the accepted $W$ has at least $\lceil k/2\rceil$
singular values at least $8^{-l}Q^{-72}$, by restricting to that
many top rows. Each corresponding unit left singular vector has
projection to eigenvalues below $1/16$ of norm at most
$Q^{74}2^{-l}$ by writing it as $W$ times a right vector divided
by its singular value. On these vectors $P$ has eigenvalues
$1-o(1)$. Consequently
\[
 \|B\|_F^2-\|B(I-P)\|_F^2
 =M\operatorname{tr}(D(2P-P^2))\ge Mk/100.
\]
The eigenvalue intervals used here only analyze the trial.
The algorithm makes no comparison of a singular value with
an exact cutoff. Failed doublings cost at most a constant
times the accepted width by geometric summation, including
a capped last doubling. When the first width succeeds,
charge one to that halving. Otherwise the displayed loss
pays for the width since $M>n^{z'}$. Summing over the
$O(h)$ halvings, total tried width over a pass is
$\tO(1+n^{-z'}(\|Z_0\|_F^2-\|Z_0V\|_F^2))$.
The loss in this expression is $\|Z_0 H'\|_F^2$ even though $V$
need not be symmetric.

\paragraph{Stopping.}
For each radius keep a counter at each point, initially zero,
throughout this stage. A value $p$ certifies that at least
$2^p$ points lie within $pR/(100h^2)$ of that point.
After each pass make fresh shifted grids on the contracted
points at radius $R/h^{G_j}$. All pairs at distance at
most this radius share some cell. Each cell has diameter
$O(h^{2-G_j}R)$, below $R/(100h^2)$.
In each copy, pair disjoint points in each cell as follows.
In a separate $k$-dimensional one-percent distance sketch of
the pre-pass points with $k=O(h)$, sort on each coordinate
in turn and pair and remove extremes while the range exceeds
$R/(4\sqrt k)$. Each pair has original separation at least
$R/(5\sqrt k)$ and the unpaired points in the cell have
old diameter less than $R/2$.

Mark both ends of each pair. On a pair increment the counter
of a smaller end, breaking ties arbitrarily. Use the old
counters and increment at most once per point and radius
per pass. The certified sets are disjoint by separation and
$p\le\log_2 N$ where $N$ is list size. Maintain the stronger property for
\emph{all} values up to the counter. At the larger end
take the certificate for the smaller value. Contraction
and the post-pass cell diameter then give the increment.
A pair at old distance in $[R,2R]$ shrinking below $R/h^{G_j}$
has a marked endpoint. Also mark points of pre-pass norm
at least $\delta_0$ shrinking by more than $h^{G_j}$,
allowing constant slack. Each such mark spends at least
one unit of the drop of $\log(Q^{-500}+\|X_i\|)$.

Stop the stage on a pass with at most $n^m$ marks for
the specified stop $m$, retaining just this last pass's
marks and its partitions. The first stage uses
$\tO(n^{1-m})$ passes by the counters and log potential.
A repeated pass has more than $n^m$ distinct marks.
At a given radius the number of pair marks is at most twice
the number of increments times the number of copies, even if
several pairs use the same smaller end.

\paragraph{Refining a previous filter.}
The first-stage width claim follows from the information
bound and the pass count. For a prefix in a later stage let
$l$ be its total tried width and $S$ the final filtered stack
of the previous stage. Thus $\|S\|^2=\tO(n^z)$. In this
proof write $C$ for the cumulative contraction from the
preceding output up to the current pass, $V$ for that
pass's contraction and $D_C=I-CC\T$. The losses $D_C$
are increasing with trace $\tO(n^{f-z}+l)$ since
$D_{CV}-D_C=C(H')^2 C\T$ is positive semidefinite,
has norm at most one and rank at most the tried width in
the pass. For analysis exclude the preceding final
marks, changed points and origin. Exclude a point permanently
at a pass if any of its preceding normalized or deviation rows
$w$ has $wD_{CV}w\T\ge h^{-20G_{J_*}}$. The final exclusion
count is
\[
                    m_*\le\tO(n^f+n^z l),
\]
by taking a trace against $S\T S$. Fix the whole prefix
before these analytical tests.

At both ends of each pass, for still included points,
the distance $d_0$ just before the preceding stage's final
pass is at most $O(h^{G_{j-1}})$ times the current
distance if above the preceding floor. Indeed it survived
that final pass to within a factor $2h^{G_{j-1}}$.
Insert the mean of a padded old cell of radius in
$[d_0,2d_0]$ to see that the lost length under $D_{CV}^{1/2}$
is at most $O(h^{2-10G_{J_*}}d_0)$. The same comparison
holds for norms by the normalized row. The preceding
floor is negligible even compared with the new floor
divided by any fixed logarithmic power.

Fix the final excluded set for counting matches. Two
included points cannot match each other, since
$h^{G_{j-1}}h^{2-G_j}=o(h^{-1/2})$. Pairs of two
exclusions charge the smaller end and cost only
polylogarithmically many per excluded point, even allowing
all copies and radii. An excluded point matched to an
included point cannot match another included point
later at this scale and copy. The first partner is still
within the new cell diameter by contraction. Thus the
two partners would contract from at least $R/(6\sqrt k)$
to at most twice that diameter, also impossible. Norm
marks occur only on exclusions by the norm comparison.
Hence this prefix has $\tO(1+m_*n^{-m})$ passes.

We bound the total loss on the fine stacks. Use the information
argument above at each of its fixed noise scales $\sigma$, with the
number $N$ of points multiplying all information quantities.
Split the uniform index by the binary label of exclusion at the
start of the pass. By the chain rule the drop splits into drops
for the two conditional lists weighted by their sizes, and $N$
times the drop for the label. The excluded list and label together
contribute $O((1+m_*)\log N)$ over all passes. Indeed their sum
as a potential is full weighted information minus the included
list's weighted information. Initially it is bounded by the binary
entropy times $N$ plus the excluded size times $\log N$.
Moving $j$ indices out of a list of size $N'$ increases this
difference by at most $j\log N+N'H_2(j/N')$, by the same
chain rule. Here $H_2(p)=-p\log p-(1-p)\log(1-p)$ with
$0\log0=0$, so the increase is $O(j\log(2N))$. All drops
are nonnegative by the independent-noise representation there.

Here the label for each pass is fixed before the Gaussian
experiment, even though we define it using the end of the pass.
We analyze a fixed realized sequence of matrices.
For the included list we need an \emph{upper} bound on information
drop. In the two observations used to split the information let $x_i$ be the current
points and $p_i$ the posterior given the first observation
$x_J V+\sigma G_1$. By convexity of relative entropy in its second
argument, conditional information from the second is at most
\[
 \sum_{ij}p_i p_j\|(x_i-x_j)H'\|^2/(2\sigma^2).
\]
Indeed Jensen replaces the mixture in the denominator of
each log ratio by its individual components, and integrating
the Gaussian log ratio leaves the squared mean difference
divided by $2\sigma^2$. Writing $N'$ for included size, the weights
$w_{ij}=N'\mathbb E[p_i p_j]$ have row and column sums one.
For $i\ne j$ they are at most $\exp(-\|(x_i-x_j)V\|^2/(8\sigma^2))$ by bounding
the product of the two densities divided by their sum by their
geometric mean and integrating. Thus pairs at post-distance above
$h\sigma$ cost negligibly, since all scales are polynomial. For every
other pair the coarse pre-final distance is $O(h^{G_{j-1}+1} \sigma)$ including
the floor. Insert a shared coarse cell mean at a dyadic radius
comparable to this upper bound (or use the terminal origin and
normalized rows above the top scale). Consequently its squared
loss divided by $\sigma^2$ is bounded by a polylogarithmic multiple
of the sum of $\|z C H'\|^2$ over the two points' coarse stack
rows. Summing by the marginals gives
$\tO(\|S C H'\|_F^2)$. Empty lists contribute zero.
The squared norm here is
$\operatorname{tr}(S\T S(D_{CV}-D_C))$. Summing over passes telescopes to at most
$\tO(n^{z}(n^{f-z}+l))$ by the trace bound.

The log-norm potential in the information bound costs
$O(m_*\log Q)$ on ever excluded indices by monotonicity.
On all other points the fine normalized losses are bounded
directly by the same coarse normalized row estimate, since
the divisor includes $\delta_0$. Thus by the lower information
estimate for the fine deviations and edges above,
\[
 \sum\|Z_0 H'\|_F^2\le\tO(n^f+n^z l).
\]
Including the additive term per pass gives
\[
 l\le\tO\big(1+(n^f+n^z l)(n^{-m}+n^{-z'})\big).
\]
The coefficient of $l$ is $o(1)$ since $m>z'>z$ with fixed
positive gaps. Absorb this term and substitute in the pass
bound, proving both assertions.
\end{proof}

Write $V_c$ for the product
of the contractions, including the last. The difference $I-V_c$
has a factorization of inner width at most the total tried width by telescoping the rank
updates. Both factors can be taken polynomially bounded by
factoring each accepted positive contraction $P$ into a product
of factors of norm at most one via its ridge Gram and using
preceding contractions on the left. Filter the last stack by
the last right contraction. In particular the filtered edge
library $E$, normalized point matrix $N$ (using the pre-final
$t_i$), and filtered deviations each have squared operator norm
$\tO(n^s)$ and bounded row norms. The last flow still represents
the filtered points through $E$.

The grid estimates have fixed failure powers. Each trial needs
one test column and the column distance bounds for at most two
square submatrices. Their orders are $\lceil k/2\rceil$ and
the number of eigenvalues above $1/8$ when that count lies in
$[1,k]$. Both are fixed before the draw. Over the fixed number of levels and stages,
at most $\tO(n)$ starts per level, $\tO(n)$ passes per stage per
start and $\tO(1)$ trials per pass, this gives fewer than $Q^5$
individual events since $k\le Q^2$. Summing the conditional
failure bounds up to the first failure gives $O(Q^{-63})$ in all.

All these arguments allow arbitrary sufficiently small inverse
polynomial arithmetic errors. In each trial the powers operate
on contractions, allowing norm $1+Q^{-1000}$ on stored inputs
by the slack in the halving test. Thus errors of the successive
power applications add up to a constant factor, and polynomial
precision beyond the ridge scale suffices for the inverse
and the test. Use exact contractions determined by the computed
trial matrices for comparison. Exact multiplication by these
contractions from the initial list gives a list within $Q^{-2000}$
of the stored one by the triangle inequality, with sufficiently
fine grids. The cluster diameters and norm tests above have
constant slack on this list. Changing a normalized deviation
to that on the exact list costs negligible additive error since
all divisors are at least a constant times $Q^{-490}$, so the
same information estimate holds with negligible total additive
error. The integer certificates likewise have diameter slack.
One may round distributions on a common grid, adjusting a largest
entry to conserve mass, and use their exact product couplings,
so telescoping is exact for the corresponding representatives.
If needed for the factor of two in $t_i$, take the norm estimate
to negligible error and allow a factor $2+o(1)$. All assertions
about sparse maps below tolerate errors smaller than any fixed
floor used there.

\subsection{Compression and changes of coordinates}
Recall that $A$ maps whitened displacements to physical space,
$J$ averages on current blocks and $F_0$ projects onto the
initially allowed directions in whitened coordinates. Extend $A$
by zero on private axes. All identities on ordinary inputs below
are restricted on the right to the original domain, with zero
extension on private inputs. Write $J_0$ for averaging at the
start of the list under consideration.

\begin{lemma}[Telescoping the filters]\label{lem:t04-telescope}
The ordinary identity can be expressed, to inverse polynomial
accuracy, as a constant sum of maps $T Z\T$ with constant
multipliers and direct factorizations of width exponent at most
$[.5032]$. At level $s$ the filter works in width exponent $r$.
The other direct terms introduced during a change of coordinates
can themselves be filtered in this width at their scheduled
starting levels. A stage from $f$ to $m$ costs, up to the
product overhead of Section~\ref{sec:t01}, exponents
\[
 \mathcal{U}(1,r,m-z')+f-m,\qquad
 f-z'+(1.25+t/10)r
\]
for applications and solves, respectively.
\end{lemma}
\begin{proof}
Start with $B=I$ on real axes. At a flushed start let $P_0$
project on all generators present, including inactive occurrences.
Before entering the inner epoch use real coordinates with $P_0=0$.
Save $P_0B$ and form
\[
 B'=(I-P_0)B=M_1G_1\T.
\]
Here the factorization is inherited, by applying $I-P_0$ to its
left factor. Initially use full width. For inner dimension $w$
append $Q^{-20000}I_w$ below $G_1$, extend $B'$ by zero input
columns, and let $Z$ be the extended matrix times its inverse
positive Gram square root. Thus $Z\T Z=I$ and
$\|B'(I-ZZ\T)\|\le Q^{-20000}\|M_1\|$, since the extended
right factor vanishes against $I-ZZ\T$. At full width take $Z=I$.
Filter the points $J_0AB'Z$ with the origin appended. If $V_c$
is the ordered product through the current reduction, set
\[
 T=B'ZV_c,\qquad B_{\rm next}=\tfrac12 B'Z(I-V_c)Z\T.
\]
Restrict the transposed factor to the real input. Both maps are
contractions since $\|I-V_c\|\le2$. The decomposition of $B$
is $P_0B+TZ\T+2B_{\rm next}$ up to the compression error.
Consequently, numbering the levels in this branch by $j$, after
$J_b$ levels the incoming map is
\[
 \sum_{j=1}^{J_b}2^{j-1}(P_{0,j}B_j+T_j Z_j\T)
       +2^{J_b}B_{\rm out}
\]
up to the sum of the correspondingly scaled errors.

To bound the factors, write the accepted subtractions as
$P_i=U_iU_i\T$, taking $U_i$ to be the trial matrix times its
inverse ridge Gram square root. With $V_{<i}$ the preceding
product, the exact telescoping formula is
\[
 I-V_c=\sum_i(V_{<i}U_i)U_i\T.
\]
All displayed factors in the sum are contractions. The two
concatenations have norms at most the square root of the number
of terms. Multiplying on the left by $B'Z$ and restricting
$Z$ on the other side preserves these bounds. By
Lemma~\ref{lem:t04-info} the total width exponent is at most
$1-s+d$ since $f\le1$ and $z'>s-d$. This fits the next $r$
even at a shortened step. Thus before any truncation the new
factor norms are polynomial (at most $Q^2$ for large $n$),
independently of previous inverse square roots. The final
residual fits $1-[.497]+d$. The multipliers are constants
at fixed $u$. Compression contributes only to the identity.
Every later projection uses the actual represented map, so
no inverse private scale multiplies this error.

\paragraph{Continuing a frozen term.}
At a reset write the new whitener as $A'=AR$ on the real
coordinates, using the thin factors of Section~\ref{sec:t03}.
Use common real axes and zero extensions. Collect in $G$ the
transposed right factors of $R-I$ and, at a flush, the current
augmented explicit generators in the new coordinates. For each
frozen $T$ form
\[
 D_T=T\T G,\qquad P=D_T(D_T\T D_T+\delta I)^{-1}D_T\T,
 \qquad T'=T(I-P).
\]
Then $\|D_T\T(I-P)\|\le\sqrt\delta$ by the scalar singular
value formula. Choose $\delta=Q^{-C_0}$ with $C_0$ large enough
to leave error below $Q^{-50000}$ after all polynomial factors,
including the inverse augmented generator Gram. Consequently
$A'T'=AT(I-P)$ to this accuracy. Project $T'$ on the left
exactly off the starting generators using that Gram. This last
change is negligible because $G\T T'$ is small. The new list
therefore evolves by right contraction and averaging on merged
blocks. This also removes forbidden generator directions when
the allowed space changes. New split inputs use the new $F_0$
and $A'$ on both sides of the split. The reset acts on physical
images by the new whitener, while the decomposition being
continued is the identity in ordinary axes.

Keep $Z$ fixed and continue the stages to produce $\widehat T$.
For a parent clock $l$ the intervening rank and merger counts
have exponent at most $l+2t$ by the growth tests. This fits
$f-z$ for $f=M(l)$. The total change rank including the stages
fits $l+[.00002]+d$ up to logarithms. A ridge subtraction again
factors through $D_T(D_T\T D_T+\delta I)^{-1/2}$ of norm at
most one. The exact left removal uses an orthonormal basis.
Thus sums of changes admit the same bounded product
factorizations as above.

Continue the old residual on its own branch. For the frozen
terms on each branch start a further branch with input
\[
 2^{-J_b-2}\sum_{j=1}^{J_b}2^{j-1}
            (T_j-\widehat T_j)Z_j\T.
\]
Its norm is at most one by summing the geometric series. Restore
$2^{J_b+2}$ and the incoming multiplier on its outputs. Keep
all peeled terms separately. Freeze through $1-l-[.001]$
on passing from $l$ to its child, starting this correction
at $1-l-[.0005]$ (rounded to the mesh). Its padded width
$l+[.0002]$ fits there. Newly needed levels have width at
most $l+[.0011]$ by the preceding freeze. At the child of
$[.502]$ the freeze covers the last level. Save the last
correction directly in width $[.5022]$, carrying the frozen
terms across subsequent changes in the same manner. The
number of branches is bounded by doubling at each of a fixed
number of transitions.

\paragraph{Shorter reductions.}
Reduce to $.50$ only when shorter, then to $[.4952]$ when
shorter. Flush through the latter clock. Continue to
\[
 q_s=\begin{cases}
 \min([.4952],[.4955]-s)&s<[.252],\\
 W-s&s\ge[.252].
 \end{cases}
\]
Subdivide below $[.4952]$ in gaps at most $[.00005]$.
At each start project away, on the right of $T$, the span
of $T\T$ applied to all additions since the previous start,
including unflushed births. If $P'$ is this projector, use
$T(I-P')V_c$ with fresh stages at the new averages and add
the difference times $Z\T$ to the direct terms. Old
annihilations persist. The same intervening rank proof applies.
The widths after the last freeze are bounded by the preceding
clock plus $[.00002]+d$, and peeling costs at most the
explicit cap $[.4957]$. Together with the last residual and
last correction these give $[.5032]$.

For these projections allocate, after each starting removal,
a separate block of columns of $T$ equal to $Q^{-20000}$
times the injection into unused ordinary private axes. Extend
$Z$ with zero columns there. The injection has zero physical
image. Reserve one axis per future split occurrence within
the growth cap, extending by zeros as needed. For occurrences
born after this start the private block of their images under
$T\T$ is diagonal with entries $Q^{-30000}$, since their
ordinary padding is $Q^{-10000}$ and their real entries do
not contribute there. Keep the used columns through subsequent
contractions and supply a fresh block for later births. The
old private part then participates in the next filtered list.
The accumulated increase in operator norm is negligible.
The minimum singular value on every residualized new list
is at least the private diagonal bound by minimizing over
the coefficients of removed columns.

\paragraph{Cost of a stage.}
Apply the stack and its transpose in succession for each
power. Tile the trial columns at $\lceil n^{m-z'}\rceil$.
The total tried width divided by this size costs
$\tO(n^{f-m})$ tiles. There is at most one partial tile
per doubling at each halving in each pass, hence the same
bound including partial tiles. Multiply the tiled transpose
into all columns of its trial for the Gram. Both this product
and application of the subtraction fit the application bound
of the lemma since trial width fits $r$. For trial width $v$
the square solve costs $\tO(v^{2.25+t/10})$. Bound all but
one power by the maximum width and sum the remaining power
to obtain the solve bound. To store a new left factor first
apply the preceding product to it using the cumulative two
factors, then concatenate. This realizes $V_{<i}U_i$ without
reapplying individual changes. The cumulative width here fits
$r$, and the same tiles suffice. The list, grids, marks and
sparse sums cost $\tO(n^{1+r})$ per pass.

For a reduction from clock $l_+$ to $l$, $m-z'$ is at most
$l_++[.00002]+d$. At intermediate starts this is at most
$l+[.0001]$. For a first reduction use $1-s+d$ and the
new long table bound instead. Thus the products fit the
materializations of Section~\ref{sec:t03}, with the extra
$f-m\le10^{-6}u$ per stage in the exponent. The solve cost
is at most the preceding width exponent plus $(1.25+t/10)r$.
The subdivisions change only the constant number of stages.
\end{proof}

\subsection{Libraries and projections}
The two input maps for physical columns are $F_0 A\T$ and
$(I-F_0)A\T$, with the separate private entries added for each
occurrence. In the transformed system apply $T\T$ to both.
Include old constraint rows, block covectors, merger normals
and the two split images under $A^{-1}$ for physical projections.
Prepare their Gram and endpoint pairings before choosing cells,
on original inputs. A long start uses products of shape
$(1,1,r)$ for these tables, including compression and peeling
(the explicit width is below $r$), and a Gram of width $r$ for
$Z$. At a change multiply out one changed factor at a time.
For instance a subtraction $I-U_1U_2\T$ between factors $D_1,D_2$
requires $D_1U_1$ and $U_2\T D_2$. Store those two factors or
subtract their product for a full table. Successive changes use
the already changed first side. Use the full subtractions
through $[.5001]$ or $[.4957]$ at the corresponding flushes,
and full tables for $q_s=[.4952]$. Later subtractions together
have width at most $[.4954]$ by the preceding stop. The
intermediate materializations apply both factors through
parent width at most $l+[.0001]$ at child $l$, as in
Section~\ref{sec:t03}. Updating a block average in each index
of a table costs linear time in the other dimension.

At library creation let $J_0$ now denote the current averaging
map. Let $L$ project onto the images by $T\T$ of all subsequent
generators, and $L_D$ onto those treated explicitly, including
all additions through the latest local start. These subspaces
are separately nested, and their ranks have exponent at most
$q_s+2t$. Let $H$ be a conditioned frame of $L_u=L-L_D$,
formed from the residual implicit columns. For a block $i$
write $p_i=A\T J\T e_i$, and, using column notation for points,
put
\[
 X_i=T\T p_i,\quad N_i=X_i/t_i,\quad
 Y_i=(I-L)X_i,\qquad
 D'_{ij}=\max(Q^{-300},\|Y_i-Y_j\|)\quad(i\ne j).
\]
Set $D'_{ii}=0$. The rows $N_i\T$ at creation use the pre-final
scales in Lemma~\ref{lem:t04-grids}. Extend the final edge
matrix $E$ by zeros on new private columns and set $E^o=EZ\T$
on real inputs. For a block covector $v$ let $\omega(v)$
be the unrestricted proxy width $\widetilde w(v)$ of Section~\ref{sec:t03}
and $D_{ij}=\omega(e_i-e_j)$. The range of $T(I-L)$ is
orthogonal to all ordinary generators. On this complement
the augmented proxy is identity, and $\|T(I-L)\|\le2$.
Taking the supremum over unit directions therefore gives
$\|(I-L)T\T A\T J\T v\|\le2\omega(v)$ up to negligible
private perturbation. In particular $D'_{ij}\le3D_{ij}$
by the physical floor $D_{ij}\ge Q^{-153}$.

\begin{lemma}[Representatives of short libraries]\label{lem:t04-short-rep}
Count each edge incidence before subtracting the origin.
For output $e$ let $d_e$ be this count rounded up to a power
of four and $\lambda^0_e=2\sqrt{d_e}$, omitting unused outputs.
With high probability
\[
 \|\operatorname{diag}(\lambda^0)E\|^2,\quad
 \|\operatorname{diag}(\lambda^0)E^o\|^2
       \ \le\ \tO(n^s).
\]
In an uncapped library the routing representatives can be
prepared in time $\tO(n^{2-s})$ from the intermediate tables.
\end{lemma}
\begin{proof}
At the cap retain the means, so the assertion follows directly
from the repeated edge stack and $\|Z\|\le1$. In every uncapped
library retain true means for geometry. For routing in each
nonempty cell $C$ of size $m_C$ take
\[
 k_C=\lceil m_C/n^s\rceil
\]
members independently and uniformly with replacement, and use
their arithmetic mean as representative. Make all these choices
independently conditional on filtration, once per library.
Keep the singleton and origin conventions of Lemma~\ref{lem:t04-grids}.
Both incident scales use this same choice for a given cell.
It is in the cell's convex hull, so telescoping, variation,
diameter and flow estimates are unchanged.

Write $D_i$ for the filtered normalized deviation of member
$i$ from its cell mean divided by the diameter bound,
written as a column. Thus $\|\sum_i D_iD_i\T\|=\tO(n^s)$
for a fixed radius and copy.
The sum of these vectors in a cell is zero. If $w_C$ is the
average of the $k_C$ sampled deviations in cell $C$, then
\[
 \E m_C w_Cw_C\T=k_C^{-1}\sum_{i\in C}D_iD_i\T.
\]
Thus the sum over cells in one copy has expected matrix
bounded above by $\tO(n^s) I$. Further,
$\E\|w_C\|^2=\tO(1/k_C)$ by independence and the individual
length bound. Changing one member changes the norm by
$\tO(1/k_C)$. Bounded differences gives
$m_C\|w_C\|^2=\tO(n^s)$ with arbitrary polynomial confidence.
Truncate each outer product to zero on exceeding this bound.
The sum of centered second moments of the truncated matrices
is bounded by the norm cutoff times the sum of expected matrices,
hence by $\tO(n^{2s}) I$. The matrix Bernstein estimate of Lemma~\ref{lem:t01-bernstein}
and the union bound on truncation now give
$\|\sum_C m_C w_Cw_C\T\|=\tO(n^s)$.
Each cell enters the original incidences at most
a logarithmic power times its size, with comparable divisors.
The squared norm inequality for a sum of three terms applied
in each direction therefore gives the original weighted
operator exponent $g=s$ on both libraries. This includes
representatives selected at a single member.

Here the number of selected terms counted with multiplicity
in cells with $k_C>1$ is $O(n^{1-s})$ per copy since
$k_C\le 2m_C/n^s$ there.
To access their pairings use the dense intermediate tables above. Sum their rows
with the selected coefficients, and then do the same on the
other side wherever both arguments can be representatives.
This takes $\tO(n^{2-s})$ including the corresponding sums in
the factors for the thin subtractions. Single selections use
indirection. The same operations on the intermediate endpoint
arrays prepare the geometric coordinates. Thus all restrictions
to a requested rectangle or selected collection of rows use
the same products as for individual endpoints. In particular
no product of dimensions $(1,r,1-s)$ is needed to form dense
pairings. Coefficients on arbitrary representatives can also
be distributed to their sampled members by a scan.
This charge fits $1.5+q_s+O(u)$ by substituting either
uncapped formula for $q_s$.
\end{proof}

\begin{lemma}[Extension and flow]\label{lem:t04-flow}
At each state there are sparse maps $R_s$ and corrections
$C_s,C$ satisfying
\begin{align}
 \|R_s(e_i-e_j)\|_1 &\le h^{O(1)}D'_{ij},\label{eq:t04-flow}\\
 JAT&=C_s+R_s\T E,\qquad
 JA=C+\sum_s\beta_s R_s\T E^o.\label{eq:t04-decomp}
\end{align}
The identities allow negligible arithmetic and compression
errors. The sum counts branches with their restored multipliers
$\beta_s$. The number of bad endpoints over a library has
exponent at most $M(q_s)$.
\end{lemma}
\begin{proof}
Mark the origin and all final contraction marks permanently.
A marked point is called bad. All others are good. Also mark permanently
each point whose filtered normalized row or any of its filtered
partition deviations has projection on $L$ of norm at least
$h^{-3G_{J_*}}$, allowing constant slack. Mark both inputs and the result of every merger, and mark
any changed or replaced point, retaining its old label as bad.
Only $\tO(n^{q_s+2t})$ such changes occur by growth.
The total bad count has exponent at most $m=M(q_s)$, since for any
of the filtered stacks $S$,
$\|SL\|_F^2\le\|S\|^2\operatorname{rank}(L)$,
$q_s+2t+s<m$, and projections grow. For an unmarked point of
pre-final norm at least $Q^{-400}$ we have
$\|X_i\|\ge t_i/(4h^{G_{J_*}})$ and $\|Y_i\|\ge t_i/(6h^{G_{J_*}})$.
For a good pair at pre-final distance $d_0\ge Q^{-450}$,
the filtered distance is at least $d_0/(2h^{G_{J_*}})$ by the stopping
test, up to negligible errors. Moreover
\[
             \|L(X_i-X_j)\|=O(h^{2-3G_{J_*}}d_0).
\]
Use a padded cell containing both at radius in $[d_0,2d_0]$
and insert its mean. Both projected deviations satisfy the
mark bound and their divisor is $O(h^2d_0)$. Hence on good pairs
the pre-final distance, including its floor, is at most
$O(h^{G_{J_*}})D'_{ij}$.

To extend to bad columns take a common embedding of the $Y_i$
giving one percent distances, with the same floor on distinct
blocks, as constructed in Lemma~\ref{lem:t05-common-fit}. Write $\tilde D$ for this metric,
$a_i$ for distance to the good set. If there are no good
points use all points directly and zero flow. Otherwise form a
sparse matrix $S$ from loads to good loads, identity on the good
ones. On the bad points use the shifted grids and weights above
at all relevant dyadic scales in the embedding, extending the
range below and above the range of $a_i$ by a factor four.
For each occupied cell choose one member and send its cell
mass to that member's nearest good point, allowing the choice within
factor four of Lemma~\ref{lem:t06-pool}. The distance to the
good set used for mixing is always the original minimum. At a bad $i$ with
$R\le a_i\le2R$ mix its distributions at $R,2R$ with weight
$(a_i-R)/R$ on the latter. This gives the probability column
$S e_i$. Its support is within $O(h^2 a_i)$ of $i$, also
with the metric floor, since the member is within $O(h^2a_i)$
and distance to a set is one-Lipschitz. For $\tilde D_{ij}\ge\max(a_i,a_j)/4$
couple the columns arbitrarily at cost $O(h^2\tilde D_{ij})$.
Otherwise both are bad and $|a_i-a_j|\le\tilde D_{ij}$.
The mixture weights differ in $\ell_1$ by
$O(\tilde D_{ij}/\max(a_i,a_j))$ by piecewise linearity.
At the common scales apply the weight variation bound. Couple
the common mass identically and the rest arbitrarily, again
at polylogarithmic times $\tilde D_{ij}$ cost. Rounding is
absorbed by the floor.

Start the routing from $R_0 S$, extending to the start list
by zeros outside good points. Transfer every output touched
by the origin, an original bad column or an extended bad column to the selected correction. Transfer always
means moving that whole output to the correction, leaving the
underlying libraries and prepared sums intact. With further
transfers below and remaining routing $R_s$, this proves
\[
 \|R_s(e_i-e_j)\|_1\le h^{O(1)}D'_{ij}.
\]
Indeed apply the good-pair flow bound to the coupling, then
delete output coordinates. Remaining incidences are original
ones at good endpoints, of size at most $h^{O(1)}t_i$.
The original pre-final bound still holds between good points.

Include a zero origin row in $J_0$ and use the final routing
representatives for $R_0$. Let $R_{\rm tr}=R_0 S-R_s$
be the deleted rows with zeros
elsewhere. Put
\[
 C_s=(JAT-S\T J_0AT)+R_{\rm tr}\T E.
\]
The first difference is supported on bad rows, with current
averages at merged blocks. The equality $J_0AT=R_0\T E$
follows by telescoping, since the origin row is zero. This
proves the first identity, also with $S=0$ when all points
are bad. Multiply the complete identity by $Z\T$, then sum
with the multipliers of Lemma~\ref{lem:t04-telescope} and
add $JA$ applied to its direct terms. This gives the second
identity and specifies $C$. All terms are thin products or
selected rows with sparse left coefficients. A bad point
touches only $h^{O(1)}$ outputs including extension supports.
The scans for distances cost $\tO(n)$ per bad endpoint and
the remaining construction takes $\tO(n)$ time in total.
\end{proof}

For very small transformed distances add $O(h^2)$ independent
sign columns on block labels, of entry magnitude $Q^{-240}$,
as displays of zero. Each distinct pair gets opposite signs
with probability $1/2$ in each column. With high probability
this covers every $D'_{ij}\le Q^{-250}$ since
$h^{O(1)}Q^{-250}=o(Q^{-240})$ in~\eqref{eq:t04-flow}.
Their score against a load $v$ is at most $Q^{-240}\|v\|_1$,
negligible at inspection scales at least $Q^{-200}\|v\|_1$.
Their gaps are negligible relative to the physical floor.

\section{Coordinate access and common fits}\label{sec:t05}
We first give a sampling primitive for a vector specified by
coefficients on stored inputs. The same primitive will be used
on a matrix with few columns. A sample of height exponent $H$
uses $\lceil n^H\rceil$ draws per repetition. All estimates are
conditional on the inputs fixed before the indicated draws.
We stop the analysis at the first failed estimate or exceeded
counter. Polynomially many prescribed tests are allowed by
increasing the constants in the logarithmic repetitions.

\begin{lemma}[Tensor pilots]\label{lem:t05-pilots}
On $N=\tO(n)$ coordinates one can prepare a fixed linear
transform with $\tO(N)$ rows in $\tO(Nn^{t/8})$ operations
per input column. Given access to its rows on a matrix $X$,
one can draw $M$ independent indices conditional on the pilots,
using $\tO(Mn^{t/4})$ requested rows. With high probability
the known probabilities dominate a constant times
\[
 N^{-1}+\|X_i\|^2/\|X\|_F^2
\]
for every row $X_i$ of a nonnegligible input. A known upper
bound on the total energy may replace the denominator.
For a nonzero vector $x$ sampled by its own energy with
uniform mass, these probabilities give scalar error
$\tO(M^{-1/2}\|x\|\|y\|)$ against a prescribed $y$ by
independent median repetitions.
\end{lemma}
\begin{proof}
In any of the spaces of dimension $\tO(n)$ take a tree on
coordinates of branching $\lceil n^{t/4}\rceil$ and constant
depth. We require fixed pilot rows supported on each node
of size $k$ with the following properties.
Their number is $\tO(k)$, and each vector on the node has
absolute pairing at least $c_0$ times its norm with at
least fraction $c_0$ of them, and greater than $1/c_0$
times its norm with at most fraction $c_0/4$. Here $c_0$
is a positive constant for the fixed program. The entire transformation must also
apply quickly to a column. We give the construction since
dense independent rows at all nodes would be too slow for
some of the shorter clocks.

Pad each node to a power of two and decompose its dimension
into a product of dimensions $D\le n^{t/8}$ by partitioning
the bits of an index into a fixed number of groups of at most $\lfloor(t/8)\log_2 n\rfloor$ bits. For
a factor $D$ use $Dh^4$ independent unscaled sign rows.
With high probability, simultaneously on every factor,
every vector has absolute pairing at least $.45$ times
its norm with at least $.14$ of the rows. Indeed for one
unit vector let $Z$ be its sign pairing. Then
$\E Z^2=1$ and $\E Z^4\le3$ by expanding in pairs.
Since $\E[Z^2\1_{\{|Z|>1/2\}}]\ge3/4$,
Cauchy--Schwarz gives $\Prb(|Z|>1/2)\ge3/16$.
Apply scalar Bernstein and a union bound at fraction $.15$
on a net of mesh $1/(100\sqrt D)$ of size $\exp(O(Dh))$,
then use the row norm. The mean square of the pairings is
also at most twice the squared norm universally, by
Section~\ref{sec:t01} on this subspace.

Take the tensor product of the row arrays. The mean square
upper bound iterates over the factors with a constant loss.
The lower fraction also iterates with constant losses.
Indeed the single-factor bound extends to vector-valued
entries. Expand in an orthonormal basis. The expected sum
of squared coordinate input norms for which the row succeeds
is at least $.14$ of the total, so with probability at
least $.07$ the row succeeds on at least $.07$ of the
energy. Successively apply this estimate to the factors
with independent uniform row indices. This gives a constant
lower threshold and fraction, and Markov gives the upper
tail after decreasing $c_0$. Applying the array by one
factor at a time costs $\tO(kn^{t/8})$. This works
also on signed Walsh coordinates, by composing on the
input side. In particular at refresh these pilot arrays
on dense maps fit exponent $2+t/8$.

After fixing each input, $h^3$ independent uniform row
indices per node therefore suffice to estimate squared
norms within constant factors via the squared upper $c_0/2$
quantile, with high probability. This applies to sums of
squares over several input columns as well.
To sample coordinates proportional within constant factors to a
sum of squared entries, use estimated subtree sums and descend
by their proportions. Include a uniform component, and normalize
component totals by root estimates when necessary. Use a tiny
positive floor, harmless with negligible additive errors.
Imagine the pilot indices fixed for all nodes after the inputs
are fixed. Conditional on good pilots the leaf probabilities
are correct within constant factors by telescoping along a path,
and independent paths may use these same probabilities. Compute
only visited nodes and their children, in one batch per depth,
with fresh indices on a new input. All used probabilities are
known. In particular for $M$ samples the number of requested
rows is $\tO(Mn^{t/4})$.

More explicitly, for total energy bound $B>0$ give a subtree
of size $m$ mass equal to its estimated squared Frobenius
norm plus $Bm/N$. With an estimated total use a constant upper
multiple of the root estimate. The exact masses add over
siblings, and every conditional probability is within constant
factors of the ratio of exact masses. Multiplying over constant
depth proves the bound. The quantile succeeds by a binomial
tail on both sides. To evaluate a row energy use common
independent sign combinations of the columns at all nodes.
For a fixed matrix $D$ and independent signs $\epsilon$,
$\E\|D\epsilon\|^2=\|D\|_F^2$ and expansion in pairs gives
$\E\|D\epsilon\|^4\le3\|D\|_F^4$. Medians of logarithmically
many averages of a sufficiently large constant number of
copies therefore suffice simultaneously for all pilot rows.
The tensor transform uses exactly these fixed factor arrays
at every application. Its degree in the independent arrays
is bounded by the number of bit groups, and all intermediate
lengths are $O(Nh^{O(1)})$ over nodes of one depth.

Use uniform probabilities for a zero component. A common
positive polynomial floor on total energy and sufficiently
finer rounding of node masses give the same estimates above
the floor. Below it one may return zero with negligible
absolute error, choosing the floor below all required accuracies
after polynomial norm losses. Round branching probabilities
on a finer common grid, adjusting a largest entry. The uniform
mass gives an inverse polynomial lower bound on nonempty
branches. Use the actual path probability in every reciprocal.
Restart the pilots on changing their input, retaining the
pilots of a fixed component until its expiry. In particular,
evaluation of another distribution on a visited path uses
its original pilots. Finally $x_i y_i/\pi_i$ has expectation
$x\T y$ and second moment $\sum_i x_i^2y_i^2/\pi_i
\le O(\|x\|^2\|y\|^2)$. Averaging $M$ draws and taking
the median of $O(h)$ independent averages proves the scalar
claim by Chebyshev's inequality and a binomial tail.
\end{proof}

\subsection{Errors of sampled products}
\paragraph{Frame and scalar estimates.}
For a frame $V_1$ of $k$ columns with singular values in
$[1/2,2]$ take probabilities
$\pi_i\gtrsim\|(V_1)_i\|^2/k$ by the preceding rule.
Use $M$ rows $e_i\T/\sqrt{M\pi_i}$, writing $S$ for the
map, and suppose $M/k$ grows as a positive power of $n$.
The sampled Gram has operator error $\tO(\sqrt{k/M})$
by matrix Bernstein. Indeed an unaveraged term has norm
$O(k)$ and its square is dominated by $O(k)$ times itself.
For a fixed vector $x$ the unaveraged cross term
$(V_1)_i\T x_i/\pi_i$ has expected squared norm $O(k)\|x\|^2$.
Hence the vector of pairings has error $O(\sqrt{k/M})\|x\|$
with probability at least $.99$. Repeat independently $h^2$
times and select the answer with smallest median distance to
the others. The triangle inequality costs only a constant
factor. For a least squares fit use the same map on both
terms of the normal equations in each repetition. Subtract
the exact fit first for analysis. Then the right side is
the sampled cross term on the true orthogonal residual, with
zero expectation. This gives the same error on the fitted
coefficients relative to residual norm by the condition
bound on the sampled Gram. The median rule works on the
coefficients. Norms of a fixed residual can in turn use
fresh sampling at probabilities dominating a constant
times its normalized squared entries. Unaveraged squared
estimates are bounded by a constant times its squared norm,
giving relative error $\tO(1/\sqrt M)$ by Bernstein. Zero
and negligible inputs throughout can use tiny common floors
and negligible absolute errors.

For a special $x$ include its energy as a further component
of the probabilities. For unit $x$ and unit coefficient vector $v$ the cross
summand paired with $v$ has absolute bound $O(\sqrt k)$
and second moment $O(1)$. Indeed the probability dominates both
$\|(V_1)_i\|^2/k$ and $x_i^2$ up to constants. Use their
geometric mean for the absolute bound and cancel $x_i^2$
against one denominator in the second moment, leaving
$O(\|V_1v\|^2)$. Thus Bernstein gives error
$\tO(1/\sqrt M)$ simultaneously for polynomially many
prescribed $v$. For individual scalar labels, using just
one vector's energy plus uniform mass gives the same order
of second moment against every fixed unit vector, and the
same accuracy by median amplification. These estimates
apply also at larger heights by exact access where cheaper.

\paragraph{Fixed left rows.}
For a fixed polynomial list of bounded left rows use
a fresh signed Walsh transform at list creation. After
square-root dimension scaling all their entries are $O(h)$
with high probability. With uniform sampling of coordinates
the unaveraged product with a similarly scaled unit vector
has second moment $O(h^2)$. Thus medians at height $M$
give simultaneous error $\tO(M^{-1/2})$ even if the right
vectors depend on the transform. Where a single linear
estimate is required, mix uniform sampling with row energies
of a transformed right frame of $k$ columns of bounded operator
norm, using $O(k)$ for an upper bound on total energy. For
a unit coefficient direction the summand against a flattened
row has second moment $O(h^2)$ and size $O(h\sqrt k)$,
by the uniform and energy parts together. Thus if $M\ge k$
scalar Bernstein gives error $\tO(M^{-1/2})$ on any prescribed
polynomial list of directions, and row norm error
$\tO(\sqrt{k/M})$ by including the coordinate directions.
All sampling uses fresh indices after fixing the arguments.

\paragraph{Matrix actions.}
Let $D,X$ have $k,w$ columns and operator norms at most a
constant. Mix uniform mass with row energies divided by
$k,w$ respectively, omitting empty components. For a draw
$i$ at probability $\pi_i$ put $Y=D_i\T X_i/\pi_i$.
Then $\E Y=D\T X$, $\|Y\|=O(\sqrt{kw})$ and
\[
 \E YY\T=\sum_i D_i\T D_i\|X_i\|^2/\pi_i\preceq O(w)I,
 \qquad \E Y\T Y\preceq O(k)I.
\]
For a prescribed unit coefficient row $v\T$,
$\E\|v\T Y\|^2=O(w)$. Thus matrix Bernstein on the
symmetric dilation (off-diagonal blocks $Y,Y\T$), also
applied to this single row, gives respective errors
\[
 \tO\left(\sqrt{\max(k,w)/M}+\sqrt{kw}/M\right),\qquad
 \tO\left(\sqrt{w/M}+\sqrt{kw}/M\right).
\]
Centering decreases the second moments and at most doubles
the size bound. For nonunit input norms rescale first. With
one right argument and only its energy, the second moment
against a unit left test is bounded even when that test is
unknown to the algorithm. In that case use medians.

\paragraph{Independent inverse series.}
Let $\Phi$ be a conditioned basis, $G=\Phi\T\Phi$ and
$B$ a fixed bounded approximate inverse with
$\|I-GB\|,\|I-BG\|\le O(n^{-\delta})$ for some $\delta>0$.
One may invert a preliminary sampled Gram with the preceding
operator accuracy. For example, improving $c'$ by
$B(m-\widehat Gc')$ leaves error
$(I-BG)(c'-G^{-1}m)+B(G-\widehat G)c'$.
For accuracy on a prescribed row through a solve use instead
\[
 G^{-1}m=\sum_{\nu=0}^{L-1}B(I-GB)^\nu m+
                   (I-BG)^L G^{-1}m.
\]
Choose $L\ge\lceil10^5/u\rceil$ so that $L\delta$ exceeds
the requested exponent plus all polynomial losses with slack.
Draw independent samples for every occurrence of $G$, even
across terms, from right to left, mixing the frame, current
right image and uniform mass. If $m=\Phi\T x$ use an
independent special sample for it as well. At a height
exceeding the frame exponent by a positive constant the
sampled factors are contractions for large $n$ by the Gram
bound. To compare a product of sampled factors $\widehat A_i$
with true factors $A_i$, expand the difference as
\[
 \sum_i A_1\cdots A_{i-1}(\widehat A_i-A_i)
                    \widehat A_{i+1}\cdots\widehat A_\nu.
\]
The row on the left is prescribed and the right argument is
fixed before its sample. Both norms are bounded by constant
multiples of their original bounds. Thus the row, scalar and
operator estimates above persist through the series, including
for a matrix of right sides. For a second moment guarantee
alone take medians of independent complete computations, with
constant individual failure probability reduced below $.01$
by increasing the constant sample size depending on $L$.
If cheaper, perform a full product in place of sampling.

\paragraph{Association with stored maps.}
For a fixed split input map $D$ and coefficient matrices
$V,X$ let $\Phi=DV$ and $Y=DX$, padding or concatenating
split lists as necessary. To compute $\Phi\T S\T SY$ use
\[
 (SD)X,\qquad (SD)\T((SD)X),\qquad
 V\T\big((SD)\T((SD)X)\big)
\]
in this order. With right width exponent $q+O(u)$ and height
$W+q$, the first two products have limiting shape
$(1,.5+q,q)$, the last costs at most $1+.5+q$ by direct
multiplication. For $0\le q\le.5$ the first shape costs
$1.5+q$ by $q(.5+q)\le.5$. Slicing accommodates the width
allowances and $t/4$ for pilot children. Thin subtractions
are composed on the right with the coefficients before using
their left factors, reversing the order for a transpose.
Keep the original inputs for this purpose. This calculation
does not require materializing $SDV$ at that height.

\subsection{Conditioning on nested intervals}
\begin{lemma}[Coordinate ladders]\label{lem:t05-ladder}
For the ordinary and transformed raw lists one can maintain
a nearly isometric basis and obtain independent fits on the
required subspaces. On a prescribed right the coefficient
error in conditioned coordinates is at most $n^{-[.00009]}$
times the true residual length with probability at least $.99$.
Fresh inspections achieve saving $[.00008]$ with high
probability. At clock $l$ preparation costs exponent
$1.5+l+O(u)$, with inspection access amortized at
$1+[.49531]$ before small solves.
\end{lemma}
\begin{proof}
Take clocks from $[.4952]$ to $[.001]$ with adjacent gaps
at most $[.00005]$ for both constructions. Cut at refresh
and local starts and begin with the actual smaller width
on a shorter interval. At each clock count uses, raw growth
and, in the inspection construction, inspections. Restart
on expiry of any count, an ancestor, the survivor test of
Section~\ref{sec:t03}, or the local interval. Use capacity
$\lceil n^l\rceil$ for uses and inspections and the growth
threshold $n^{l+t}$. Close before using an overshooting batch
and charge additional full tiles to its actual size. At a
survivor crossing allow the crossing test before restarting.
Thus the number of starts has exponent $1-l+O(u)$, by
charging disjoint exhausted capacities, disjoint squared
survivor motion and starts of ancestors. In particular for
$N_I$ inspections the additional charge at $l$ is at most
$O(1+N_I/n^l)$ per uninterrupted run, with first starts
charged to the enclosing clocks. At state start handle the
remaining columns, restarting within a state when the
$[.001]$ capacity is exhausted.

\paragraph{Regularization and complements.}
Keep the initial split maps of the interval. Include all
subsequent raw columns, even after deactivation or passage
to explicit status, with one copy of each occurrence.
Project off the initial explicit space by the stored Gram.
For this raw matrix $D$ consider
\[
 D_\lambda=\begin{pmatrix}D\\ \sqrt{\lambda}I\end{pmatrix}.
\]
Start at a dyadic $\lambda$ polynomially above a common
squared norm bound, so $D_\lambda/\sqrt{\lambda}$ has
Gram $I+o(1)$ with error below $n^{-[.00009]}$.
Halve through $O(h)$ rungs to below the private diagonal
squared by a polynomial factor, then drop the regularizer.
For instance $\lambda\le Q^{-61000}$ suffices by the
$Q^{-30000}$ private bound. Include the regularizer rows
exactly in all Grams. On a halving rescale every regularizer
axis by $1/\sqrt2$ together, before taking the new sample.
This changes singular values by factors in $[1/\sqrt2,1]$.
At the last step the lost relative Gram is $O(Q^{-1000})$.

For each rung separately retain components along the current
path of clock starts. At the first start take the basis
already conditioned in the preceding metric. At a child
let $D_\lambda B$ be the nearly isometric basis of the
current list in that metric, and let $I_p$ be the inclusion
of the parent column indices. Take orthonormal columns $K_p$
spanning the orthogonal complement of
$\operatorname{range}(B^{-1}I_p)$. Use $D_\lambda BK_p$
as the new component through this child interval. For example
if $I_n$ includes the new indices, orthonormalize $B\T I_n$
by its Gram. These columns are perpendicular to $B^{-1}I_p$
and have the requisite dimension. All these solves are on
original column coordinates and are polynomially conditioned
by the private lower bound and the ambient norm bounds.
The width added is at most the parent growth allowance.
Adding regularizer axes for later columns extends older
components by zero.

Before rescaling, each new component has singular values
$1+o(1)$ and cross norm $o(1)$ with any orthonormal basis
of the preceding span. Indeed the cross term of the identity
in coefficient coordinates is zero and the error is bounded
by the Gram error times the bounded coefficient norms.
There are a fixed number of ancestors. Bounding the block
Gram error by the maximum block row sum gives $o(1)$.
Hence the concatenation after rescaling is constant
conditioned. Keep the components for this sampling step
fixed, and use the resulting whitening to construct
complements on the next rung.

\paragraph{Summed intensities.}
Write $V_j$ for a component of width $k_j>0$, including
its exact rows, and $V$ for the concatenation. Use
$M_j=\lceil k_j n^\theta\rceil$ independent draws for it,
where $\theta=[.00021]$. On ambient row $i$ take
$\pi_{ji}\gtrsim 1/N+\|(V_j)_i\|^2/k_j$ by
Lemma~\ref{lem:t05-pilots}. Give every occurrence of $i$
the same weight $\Lambda_i^{-1/2}$ where
\[
 \Lambda_i=\sum_j M_j\pi_{ji}\gtrsim n^\theta\|V_i\|^2.
\]
For any orthonormal basis $U_0$ of a subspace of this span,
$\|(U_0)_i\|\le O(\|V_i\|)$ by conditioning. The expected
Gram contribution summed over all draws is the true ambient
Gram, and each positive summand has norm $O(n^{-\theta})$.
Squaring and summing expectations bounds the variance by
$O(n^{-\theta})I$. Matrix Bernstein gives Gram error
$\tO(n^{-\theta/2})=o(n^{-[.00009]})$. Adding the exact
rows and multiplying by the sampled inverse Gram square root
therefore proves the rung induction. For a prescribed
orthogonal residual $x$, the variance of the cross vector
is bounded by
\[
 \sum_{j,i} M_j\pi_{ji}\|(U_0)_i\|^2 x_i^2/\Lambda_i^2
       \le O(n^{-\theta})\|x\|^2.
\]
The exact rows have no variance. Cancellation in the normal
equations and Markov's inequality give the asserted fit
probability, also after restriction to an active subspace.
This final fit uses a separate tape from each conditioning
rung. An empty basis returns zero coefficients.

\paragraph{Inspections.}
Use the public nearly isometric basis on the nested total
spaces for the same coefficient complements, now in the
unregularized metric. Include explicit additions in the
total space. If the public basis includes the initial explicit
space, take the complement to that space first and project
each subsequent component exactly off it. Its projection
onto that space had norm $O(n^{-[.00009]})$ by the cross
estimate. Thus the projected components still have bounded
condition and span the projected total space. Obtain the
current implicit basis by restriction in these coordinates,
including removal of later explicit increments. Use fresh
draws with $\theta=[.00019]$ for each inspection. The same
variance calculation, now with $\theta/2>[.00008]$, and
the median-distance rule on independent copies give the
claimed saving. The inspected right may depend on all
previous replies. Draw its length and scalar samples
independently after this choice and fit.

\paragraph{Scheduling the rows.}
Fix each distribution and its pilot combinations at component
birth. Reserve independent ancestor draws for each prospective
descendant use, separately on every rung and for final fits.
Read the scheduled rows internally for preparation only.
Advance each cursor by actual uses, never revealing a future
sample to the algorithm choosing the next input. Thus the
conditional law used above persists on renewal. Compute
all cross probabilities on a sampled path by evaluating
the fixed pilot combinations of every component there.
These are a logarithmic number of original coefficient
combinations, so the cost per path is $\tO(n^{1+t/4})$.
The new component's pilots depend only on preceding rungs
and its input. In particular the sampled Gram that constructs
it uses a separate tape.

At a boundary of exponent $l$, apply scheduled ancestor rows
for the interval to the newly added raw columns. Apply the
new component rows for that interval to all raw columns.
The ancestor height exponent is $.5+l+O(u)$ and the new
height exponent is $2l+O(u)$, since the parent width fits
$l+[.00005]+2t$. The two limiting products satisfy
\[
 \mathcal{U}(1,.5+l,l)\le1.5+l,\qquad
 \mathcal{U}(1,2l,.5)\le1.5+l
 \quad(0\le l\le.5)
\]
by tensor interpolation of the programs at $0,.5$.
At the first boundary use just the second product.
At state start use $l=0$ with the $[.001]$ residual and
up to $n^{[.001]}$ inspections. Unused final component
samples expire with the state. Computations on sampled
rows, including the orthogonal coefficient changes, cost
at most cubic time in limiting width $.5$ per use.

For clarity, the following finer batching within the final
state allowance gives the inspection charge even on partial
batches. Continue the inspection subdivision from $[.001]$
to zero in the same gaps, reserving subintervals of the
state allowance. The raw width off the refresh space fits
$a+2t$ and the total inspection height fits $[.49524]$
since $a+2t+[.00019]<[.49524]$. The two shapes are bounded by
\[
 (1,l+[.49524],l+[.00008]),\qquad
 (1,\min(2l+[.00027],l+[.49524]),a+2t).
\]
For the first shape use flatness at $0,[.4952]$ and
interpolate. Indeed at the upper end, with
$y=[.4952]+[.49524]$ and $z=[.4952]+[.00008]$,
$y-z(1+y)>0$ by substitution. The second height is
capped by the total height for the scheduled inspections.
Its cost at zero is $1+a+2t$. At the switch
$l=[.49524]-[.00027]$ and the upper end $l=[.4952]$
put $y=l+[.49524]$. Then $y-(a+2t)(1+y)>0$ at both
ends by substitution. Interpolation on each side of the
switch thus gives at most $1+[.49531]+l$
including product overhead. Charge the complete intervals to
inspections and forced restarts to the growth and state
counts above. The pilot paths fit by $[.49524]+t/4<[.49531]$.
This proves the amortized bound, including the independent
final samples of height $[.49527]$.
\end{proof}

\subsection{Explicit updates and physical estimates}
In ordinary coordinates let $\Pi$ project onto the current
explicit space $D$, let $U$ denote the conditioned implicit
frame off $D$, and write $G=U\T U$. In transformed coordinates
use $L_D,H$ instead. At local starts of clock
\[
 k=\begin{cases}
 \min(a,[.4952]-s)&s<1/6,\\
 q_s&s\ge1/6
 \end{cases}
\]
make all transformed additions since library creation explicit
in this system, retaining their span independently of ordinary
status. Denote the total projector there by $L_0$. Use
$(I-L_0)X_i$ and the similarly projected deviations for local
Gram and distance calculations. Retain the original cells,
scales, marks and libraries. Contraction preserves the stack
bound, and the distance at the local start lies between the
current projected and pre-final distances. The new projection
$L-L_0$ has rank exponent at most $k+2t$. Test also the
original projection by combining its two orthogonal parts.

For either explicit projector $P$, on adding columns $D_1$
let $B_1=(I-P)D_1$. The exact update is
\[
 P_{\rm new}=P+B_1(B_1\T B_1)^{-1}B_1\T.
\]
Use a single occurrence on a status change. Keep images of
$B_1$ and pairings with it by subtracting the older projection.
All systems have the private lower bounds of
Sections~\ref{sec:t03} and~\ref{sec:t04}. At refresh form full
coordinate and pilot maps on endpoints off its initial explicit
space, subtracting the new projection by $(1,1,a+2t)$ tiles
on successive refreshes. Extra full tiles on a jump are charged
to the columns covered. Compute the measured displacement
from the full generator Gram, apply $A$ and average to store
the physical refresh point $x_{\rm ref}$. The starting slacks
of surviving rows follow by pairing the same displacement
with their cached columns. In a local transformed table
implement the same subtraction through the successive thin
changes of Section~\ref{sec:t04}, keeping the projected
endpoint and split images. Thus the frame $H$ of the remaining
implicit space has width exponent at most $k+2t$.

Within refresh retain the projection increments off its
initial space, with endpoint pairings and small Gram factors.
For a new right combine the endpoint weights against these
pairings first. Apply the resulting coordinates only on
requested rows of the increment images. For a sampled fit
on many endpoints multiply the sampled frame transpose into
the raw endpoints and, separately, into the explicit images.
Apply the small Gram inverse to the latter and subtract its
product with the explicit pairings. When only sign or scalar
tests of the fits are needed, apply their rows through the
small inverse first. For example, writing $P$ for the explicit
projection and $\Phi$ for the residual frame, the fit of $p$
with sample $S$ has the form
\[
 B_S p=(\Phi\T S\T S\Phi)^{-1}\Phi\T S\T S(I-P)p.
\]
A test $v\T B_S$ uses the transposed solve on $v$ followed by
the sampled rows and the projected endpoint table. Thus a
logarithmic number of tests uses only this many adjoint
applications to all endpoints. The small-side updates and
selected products are detailed in Section~\ref{sec:t06}.

\paragraph{Width and score.}
Write $\omega(v)=\widetilde w(v)$ for the proxy width.
For $p=A\T J\T v$ let $p_D$ be its orthonormal explicit
coordinates and $p_\perp=(I-\Pi)p$. Put
$\alpha_*=G^{-1}U\T p_\perp$, $r_*=p_\perp-U\alpha_*$.
Let $K_0$ be the exact small proxy matrix on displacement
coordinates $(y_D,m_y)$ with $m_y=U\T y$, and $K_1$ its
implemented approximation from Section~\ref{sec:t03}.
Use the unrestricted proxy here, before merger restrictions.
The small pairing is $p_D\T y_D+\alpha_*\T m_y$ and the
metric is identity off all generators. Thus, in augmented
coordinates, the squared width is
\[
 \|(p_D,\alpha_*)\|_{K_0^{-1}}^2+\|r_*\|^2.
\]
For a fit $\alpha$ use $r_p=p_\perp-U\alpha$ and replace
$K_0$ by $K_1$. The coefficient change costs at most
$2\|\alpha-\alpha_*\|$ in small dual norm, since the small
primal form dominates half the squared second coordinate.
The residual change is at most $\|U\|\|\alpha-\alpha_*\|$.
Hence the fitted length has relative error
$O(n^{-[.00008]})$ for the fits of Lemma~\ref{lem:t05-ladder},
before final length sampling, including the relative small
metric error. All statements allow negligible absolute errors
on dropping private axes.

Let $z_*=(I-\Pi)y$ and use the reconstruction $z$ with
$\|z-z_*\|=O(n^{-[.002]})$ and
$\|z\|=O(n^{a/2+t})$. The score to estimate is
\[
 v\T Jx_{\rm ref}+p_D\T y_D+\alpha\T m_y+\langle r_p,z\rangle.
\]
With $z_*$ this formula is exact for every fit, since the
two coefficient terms cancel under a change of fit. Precompose
$y_D$ with the endpoint pairings once per state. For the
small width term precompose independent sign rows of height
$[.00012]$ with $K_1^{-1/2}$ and the endpoint and implicit
coordinate maps separately, reserving fresh rows per
inspection. They give relative error $O(n^{-[.00005]})$
on the small length by the fixed-vector sign estimate.
After an adaptive fit, descend a fresh tree on $r_p$. Use
independent residual-energy samples of height $[.49527]$
for its length and for its scalar pairing with $z$, taking
medians. Their relative length and product-of-norm errors
save $[.24760]$ since $[.49527]/2>[.24760]$.
The fit itself required only frame energies. Consequently
for unit absolute block mass, writing $\widehat q,\widehat p$
for the resulting length and score, we have
\begin{equation}\tag{W}\label{eq:t05-width}
 \begin{split}
 |\widehat q-\omega(v)|&=O(n^{-[.00004]}\omega(v)),\\
 |\widehat p-v\T Jx|&=O(n^{-[.00004]}\omega(v)).
 \end{split}
\end{equation}
Indeed $[.24760]-a/2-t>[.00007]$ and
$\|r_p\|=O(\omega(v))$. Disjoint block averaging and the
polynomial bounds give an inverse polynomial floor on
unit-mass widths. Rounding a birth vector on a sufficiently
fine grid therefore changes its width and score negligibly.
The proxy contributes the additional relative $O(\xi)$
width error for the physical metric. These estimates apply
also to an individually chosen winner by inspecting it anew.

\subsection{A common choice on all endpoints}
\paragraph{Preparation of fresh sign sketches.}
We give the costs for constant-distortion tests on whole lists,
including the residual term of the width. Use independent blocks
of $O(h)$ normalized sign rows as in Lemma~\ref{lem:t01-walsh},
with the constant chosen for the required distortion and failure
power. At refresh reserve blocks for $\lceil n^a\rceil$ ordinary
slots. At each library creation reserve a separate stack for
$\lceil n^{q_s}\rceil$ slots in its transformed metric.

In each slot allow $O(h)$ fitted copies per list, blocks for all
pairs of copies in coefficient comparisons, and separate residual
and small-coordinate blocks for each copy. Reserve further blocks
for checks after selection, including the individual origin fits,
the common map, projection marks and cleaning. A block tests all
the prescribed columns and their pair differences simultaneously
by a union bound. Counting levels, scales and partition copies
gives $h^{O(1)}$ lists and hence $h^{O(1)}$ rows per slot.
One cleaning list occupies a slot by Section~\ref{sec:t02}. The
metric and common fits stay fixed throughout a separation state,
so repeated proposal checks use the same distance tables.
Individual adaptive inspections use the separate samples
of~\eqref{eq:t05-width}.

Reserve a fresh survivor block per clock and provisional attempt,
including abandoned attempts. At a movement endpoint restart
crossed clocks in order from coarse to fine. A restarted clock
now measures from that endpoint and cannot cross again before
another movement. Thus even allowing a new test of every clock
after each restart costs only a fixed number of blocks at fixed
program index. Count a slot's full allocation on entry and cut
the interval before the next slot on exhaustion. For clock
$l=a$ or $q_s$ this costs at most one extra start per
$\lceil n^l\rceil$ slots, hence $\tO(n^{1-l+t/20})$ starts
including inherited and early cuts by Lemma~\ref{lem:t03-schedule}.
The total reserved height per start is $\tO(n^l)$.

Keep the entries of unopened blocks and all their prepared
products hidden from the procedure choosing inputs. Use
independent tapes for pilots, fits, graph sketches
and final checks. Given the past just before a block is opened,
the vectors it will test are fixed and its signs still have
their original law. In particular the final checks use blocks
independent of the choices of copies, graph and common map.

Let $\Pi_0$ be the refresh explicit projector. At refresh
multiply the ordinary stack into the two split maps of
Section~\ref{sec:t03}, the original endpoint columns, old
constraints, merger maps and initial explicit columns. Include
their images under $I-\Pi_0$ and reserve sign entries for every
possible private axis under the growth cap. These fixed tables
have both dimensions $\tO(n)$, so by Theorem~\ref{thm:t01-rect}
the products cost exponent $\mathcal U(1,1,a)+O(u)=2+O(u)$.

At use let $S$ denote only the current sign block. Obtain current
averages by disjoint summation of the original columns with their
size weights. For a new raw column $P_1x+e$ on a fixed input
map $P_1$ with private part $e$, use $(SP_1)x+Se$ and likewise
for the initially projected map. Thus all new raw columns cost
exponent at most $1+a+2t$ up to logarithms. For a current list
$P$ of columns let $D_+$ consist of the later explicit additions
residualized against $\Pi_0$, counting each occurrence once.
Nesting gives
\[
 S(I-\Pi)P=S(I-\Pi_0)P
       -(SD_+)(D_+\T D_+)^{-1}D_+\T P.
\]
Use zero correction for an empty list. Apply the inverse on the
left before multiplying the cached pairings $D_+\T P$ of
Lemma~\ref{lem:t06-pairings}. Apply this formula also to the raw
implicit columns and then multiply by their small basis change
to obtain $SU$. For a fitted coefficient array $C_P$ the
residual sketch is
\[
                   S(I-\Pi)P-(SU)C_P.
\]
For a single fit $C_P=B_{S'}P$ with fitting sample $S'$, apply
each row of $SU$ by the fit adjoint above. For individual choices
compute these products for every copy and take the chosen entries.
For the common map combine the resulting endpoint differences
with the stored weights below, including the origin subtraction.
Likewise apply small dual signs first through $K_1^{-1/2}$,
then through the explicit coordinate pairings and fit adjoints.
For the perpendicular survivor test of Lemma~\ref{lem:t03-projected}
subtract the coefficients of the two reconstructions on their
union of original columns. Apply the projection formula to this
single combined argument with the later explicit list.

At library creation multiply the transformed stack into the
compressed endpoints, deviations and split input maps through
$T\T$, including the private injection of Section~\ref{sec:t04}.
These products cost exponent
$\mathcal U(1,r,q_s)+O(u)\le1.5+q_s+O(u)$ by
Lemma~\ref{lem:t03-materialization}. Keep these metric signs
independent of the direct probe signs below. Use the same
projection formula on the current sign block with $L_D,H$
in place of $\Pi,U$, counting all explicit additions since
creation, including those
absorbed at local starts. Equivalently subtract the local starting
projection first and residualize subsequent additions against it.

In either system the explicit width fits $[.4957]$, and the raw
width and fitting sample height fit it as well since
$\max(a,q_s)+2t+[.00021]<[.4957]$. Each logarithmic set of
rows therefore acts on the original coefficients, pairings or
sampled endpoint tables at exponent at most $1+[.4957]+O(u)$.
Even cubic work on the small systems fits this bound since
$2[.4957]<1$. No later column requires the entire stack.

\begin{lemma}[Common linear fits]\label{lem:t05-common-fit}
On the ordinary endpoints and on each transformed list one
can construct a linear map on formal endpoint weights with
coefficient error on every pair at most $O(n^{-[.00008]})$
times its distance, respectively $D_{ij}$ or $D'_{ij}$.
One can obtain one-percent distances and a single ordinary
reference vector with gap errors $O(n^{-[.00007]}D_{ij})$.
The construction uses only $\tO(n)$ pair queries.
\end{lemma}
\begin{proof}
Include the origin with the same floor convention on distinct
labels. For ordinary distances include the small dual
coordinates. For transformed distances fit off $L_D$ on $H$
and use just the residual with floor $Q^{-300}$. Use
$O(h)$ independent copies of the final fits so that with
high probability at least nine tenths succeed on every
pair, by a binomial tail and a union bound. For a requested
difference choose the copy of minimum median coefficient
distance to the others within factor two. Compute the
comparisons by fresh logarithmic sign sketches of coefficient
differences, applied by the adjoint rule. If the good fits
are within $e$ of the true coefficient, any good fit has
median at most $2e$ and the selected fit is within $4e$ of
some good one. Thus the error is at most $5e$, with
$e=n^{-[.00009]}$ times the true residual length. Break
ties consistently and negate a chosen difference on reversal.

Use the same individual rule on origin differences whenever
the residual alone sets the error scale. This includes
deviations in the projection tests and the individual
rows in cleaning. On bounded normalized rows the fit error
is $o(h^{-3G_{J_*}})$, so testing the explicit projection
by signs and the remaining projection by the fitted frame
and its Gram has the slack required in Section~\ref{sec:t04}.
For cleaning take fresh final signs with distortion below
$10^{-5}$ on old, departed and new rows. Divide the computed
width by the current slack for an exceptional row and by
the anchor slack for a survivor, and square for leverage.
The survivor ratio and proxy errors are $O(\xi)$, and
new-row measurements use their generating columns. These
arguments require a bound on each prescribed residual only.

\paragraph{A sparse graph.}
In each copy sketch its fitted residuals and, in ordinary
space, its whitened small dual vectors by fresh $O(h)$
signs with sufficiently small constant distortion. For any
fit the residual dominates the true orthogonal residual.
Moreover
$\|U(\alpha-\alpha_*)\|\le\|r_p\|$ by orthogonality,
so the fitted residual bounds the small dual error up to
a constant. Hence every sketched distance dominates a constant
times the true distance, including on an unsuccessful pair.
A successful copy approximates in both directions. In the
transformed case take the maximum with the floor.

At every dyadic side length in each embedding use $O(h)$
independent shifted cubical grids. Join every member of
a cell to a fixed member with weight a sufficiently large
constant times their embedded distance including the floor.
Use sides from below minimum separation through a logarithmic
factor above the largest distance. For a given pair in a
successful copy, a side between four and eight times the
dimension times the floored distance puts them together
with probability at least $1/2$ by a coordinate union bound.
The cell diameter then gives a two-edge path of length at
most $h^{O(1)}$ times the true distance. Thus simultaneously
the shortest path distance $d_G$ dominates the true distance
and has this stretch. Sorting cell keys constructs the graph
in $\tO(n)$ time.

\paragraph{Distributions on sources.}
At each dyadic radius $R$ from the floor through a diameter
bound, draw independent exponential shifts $b_v$ of mean $R$
at the vertices. Give a vertex $i$ to the source maximizing
$b_v-d_G(i,v)$ with weight the winning gap capped at $R$.
All shifts are $O(Rh)$ with high probability. The winner
is within this distance by comparison with $i$ itself.
Condition on all shifts except $b_v$. If the winning threshold
is $a_v$, the chances of winning and of winning by $R$ are
$\exp(-(a_v)_+/R)$ and $\exp(-(a_v+R)_+/R)$.
The latter is at least $1/e$ times the former. Summation
over winners proves probability at least $1/e$ of full
weight. Use $O(h)$ independent repetitions and normalize
the weights across them. With high probability every
normalizer is $\Omega(hR)$. Since each score is one-Lipschitz
in $d_G$, either the same winner's weight changes by at most
$2d_G(i,j)$ or both gaps are at most this quantity on a
winner change. The probability lists $\mu_{i,R}$ thus vary
in $\ell_1$ by $O(\min(1,d_G(i,j)/R))$.

Run multisource Dijkstra with starting keys $-b_v$,
or add a common constant to make them nonnegative.
Propagate only the first two distinct sources settled at
each vertex, breaking ties by index. If two sources beat
another on a shortest path from that source, both still
beat it at the end by the triangle inequality. This proves
the pruning rule. Each edge is scanned at most twice in
each direction. A single-vertex list uses weight $R$.
For finite precision generate $-R\log U'$ by inversion,
truncating a uniform $U'$ below $Q^{-B}$ and rounding on
a mesh $Q^{-3B}$. The omitted probability is $Q^{-B}$
and the shift error is $O(RQ^{-2B})$. Reduce logarithms
by powers of two to $[1,2]$ and integrate the geometric
series for the reciprocal about $3/2$, whose ratio is at
most $1/3$. Conditional on one shift the probability that
two scores differ by at most $\tau$ is at most $2\tau/R$
by the other density. The same estimate applies at the
cap threshold. Take $B$ sufficiently large for the union
bound, rounding edge lengths with enough extra digits for
a simple path. This also permits rounding the normalized
lists with mass conserved.

\paragraph{Telescoping.}
Append a singleton list at the fine end and the common
point mass at the origin at the coarse end. Number the
lists from fine to coarse by $j$. If $a_{vw}$ is the
selected fit of the difference $v-w$, form
\[
 b_i=\sum_j\sum_{v,w}\mu_{i,j}(v)\mu_{i,j+1}(w)a_{vw},
 \qquad \alpha_i=b_i-b_{\rm origin}.
\]
True coefficients telescope to the origin difference.
For a pair at true distance $D_0$, the error per included
increment at radius $R$ is $\tO(n^{-[.00009]}R)$ by
support diameter. The product probabilities differ in
$\ell_1$ by $O(\min(1,\tO(D_0/R)))$ by the two marginal
bounds. At the singleton step use $D_0$ at least the floor.
Summing the resulting errors gives
$\tO(n^{-[.00009]}D_0)$, as claimed. The columns $\alpha_i$
define one map by linear extension. Each uses logarithmically
many pairs up to powers of $h$. Subtract the origin also in
an adjoint by giving it minus the total input weight.
Gather all pair coefficients by copy and endpoint before
applying the adjoints. On lists of width exponent at most
$[.505]$ one can instead extract the sampled endpoint columns
and materialize the selected fits by a square product of
limiting width $.5$ after explicit subtractions. Fresh signs
on the common residuals and small dual coordinates give
the stated distance accuracy by the width calculation.

\paragraph{A scalar reference.}
For the last term of the ordinary score sample by the energy
of $z$ and uniform mass at height $[.49526]$, independently
of the common fits. For every fitted residual difference
$d'$ an unaveraged scalar has second moment at most
$O(\|z\|^2\|d'\|^2)$ by cancellation of the sampled energy.
Compute each copy on the endpoints by combining sampled
weights before applying the coefficient transpose. Use
medians of differences on the requested pairs. Since
$[.49526]/2>[.24760]$, each error is at most
$O(n^{-[.24760]}\|z\|\|d'\|)$ simultaneously. Apply the
same product-list formula to these scalar increments,
subtracting the origin estimate. The exact scalars telescope
and the error on a gap is
$\tO(n^{a/2+t-[.24760]}D_{ij})$ by the variation argument.
Add the refresh offset and both small score terms. The
substitution of $z$ for $z_*$ costs $O(n^{-[.002]}D_{ij})$
on a difference. This proves the reference bound, also
for ordering at the second center.
\end{proof}

\subsection{Joint normalization and raw observations}
\begin{lemma}[Joint normalization by thin actions]\label{lem:t05-joint-norm}
Let a piece of clock $q$ and width exponent at most $q+[.0012]$
extend an ordinary or probe frame, with joint width exponent
at most $[.496]$. Include $q=0$ for the final suffix. At
height $W+q$ the new piece can be normalized keeping preceding
columns fixed. The Gram error saves $[.003]$, and the cross
error on any prescribed bounded old coefficient row saves
$[.2506]$ in Euclidean norm. An isolated scalar through the
old inverse at height $W_d$ saves $c$. The action cost has
exponent $1.5+q+O(u)$.
\end{lemma}
\begin{proof}
Keep the old frame $D$ and write $G=D\T D$. Use the
preliminary ladder on the joint list. In its sampled inner
product project the new raw columns off $D$ and whiten the
remaining columns by their small Gram, obtaining $V$.
The sampled joint Gram is block diagonal, with the old
conditioned block and an identity. Relative accuracy of
the preliminary sample on the joint span gives bounded
condition in true coordinates. This also works for a batch
of new generators after exact explicit removal. The private
axes ensure full rank. If the old frame is empty omit the
projection and inverse actions.

The exact projection coefficient is $G^{-1}D\T V$. Estimate
the cross and apply the independent inverse series above,
using $B=I$ for the already normalized old frame. Mix old
and new frame energies, uniform mass and the energy of the
current thin right image at each action. Only sampled actions
on the new width are computed. For example an old Gram
action on coefficients $X$ first forms the sampled image of
$DX$ and then applies the sampled transpose of $D$ by the
association rule. There is no need to write the old sampled
Gram. Subtract $D$ times the estimated coefficient from $V$.
Independently sample the diagonal Gram of this difference
and multiply on the right by its inverse square root. The
true Schur complement is bounded below since the preliminary
joint frame is conditioned, and any projection error adds a
positive semidefinite term to this diagonal. The normalizer
is therefore bounded.

At each draw the frame energy controls the joint leverage.
The Gram error saves at least $[.003]$ because
$(W-[.496])/2=[.0035]$. Consequently the old iteration
factors contract by a positive power, inductively, and the
operator error of the projected and normalized piece has
the same saving by the product expansion. The fixed number
of pieces on a path costs only a constant by block Gram
summation. More precisely the cross with the old frame is
$G$ times the projection coefficient error followed by the
bounded normalizer. In each term a prescribed row through
the exact left factors is fixed before the draw. The
second moment exponent is at most $q+[.0012]$, and the
summand exponent at most $([.496]+q+[.0012])/2$ by the
matrix action calculation. Thus the square-root term saves
$(W-[.0012])/2=[.2509]$ and the bounded-summand term saves
at least as much, since $W+q>[.496]$. This proves the
row assertion, including through the random final normalizer
by its norm bound. On a single right the same series and
independent scalar repetitions give the last accuracy by
$W_d/2>c+d+t$. Use the thin products above in every term,
with separate randomness from preliminary fits and inspections.
A conversion of $j$ columns uses $q=\log_n j$ and is charged
to those additions. For a pairing with one fixed reconstructed
vector the special sample at height $n^W j$ has vector error
$\tO(n^{-W/2}\|z\|)$ after summing the squared coordinate
bounds. This is $o(n^{-[.002]})$ by the displacement bound.
\end{proof}

\paragraph{Signs and raw boxes.}
Flatten the fixed rows of $E$ once at library creation by
a fresh signed Walsh transform. For $E^o$ first apply $Z\T$
to the right with the private zero extension. This does not
increase its length. Transform the compressed split maps and
the transformed input maps as well, at exponent $1+r$ up to
logarithms. For direct probe directions reserve separate
independent sign rows in compressed coordinates scaled by
$n^{-U_{\rm rad}-t}$, $U_{\rm rad}=r/2$. With logarithmic
repetitions per slot their stacked height fits $q_s+2t$.
Pair these rows with endpoints, edges and split maps using
the materialization products through $r$. Reserve unread
rows until use. For metric signs on changed explicit lists
apply only the current block of tests to the new columns,
using the factored correction on the requested rows. In
particular a later addition need not be paired with every
future sign row.

Estimate the point target $e_s=E^o z$ within the intersection
of a library and a refresh. Initialize at the later start,
using zero at refresh. At a library start inside refresh
combine the cached compressed images of original generators
and apply the edge rows to this one vector. The procedure
of Lemma~\ref{lem:t06-short-exit} supplies the existing
images also at short starts. Take nested anchors from
$\min(a,q_s)$ to zero with gaps at most $d$, including
growth and survivor restarts. For consecutive anchors at
times $i,l$ with clock exponents $q'\ge q$ use
\[
 E^o(z(l)-z(i))=-E^o\Pi_l z(i)+E^o v_{il},
 \qquad v_{il}=z(l)-(I-\Pi_l)z(i).
\]
Compute the first image to grid accuracy by pairing the
stored coefficients of $z(i)$ with current explicit columns
and applying their cached images. The second argument has
norm $O(n^{q'/2+t})$ even at a crossing by the projected
motion bound of Section~\ref{sec:t03}. Use fresh uniform
Walsh-coordinate samples at height $W_d+q$ and medians of
independent averages for each row, using the fixed left
estimate. Store this increment until the finer anchor
changes. Each such single argument costs exponent at most
$1+W_d+q$ up to the pilot allowance by applying coefficients
to the requested rows first. The sum of increments estimates
every entry to error
$\tO(n^{-W_d/2+d+t})=o(n^{-c})$. For a single probe target
$E(w_0+H\bar y)$ with bounded right argument use the same
fixed left estimate at $W_d$ directly, where $w_0$ is its
fixed offset and $\bar y$ its coefficient vector. Boxes
of radius $n^{-c}$ around the raw estimates thus contain
the respective targets independently of the values of any
persistent variables. Where a common linear observation
is needed, use the linear fixed left sampler above on the
prescribed differences instead of coordinatewise medians.

\section{Selected rows and products at library boundaries}\label{sec:t06}
The direct terms of~\eqref{eq:t04-decomp} have two forms.
Some are given as products of two thin factors. Others
are obtained by selecting endpoints or edge outputs, then
applying sparse coefficients on the left. We describe how
to evaluate both forms on a changing family of columns and
how to retain a linear observation when the selection changes.
All exact products in this section are to working grid
accuracy. A retained entry, once fixed, uses its actual
stored value.

\subsection{Original columns and observations}
\begin{lemma}[Pairing tables]\label{lem:t06-pairings}
A factored direct term can be maintained at cost exponent
$1+[.5032]$ per new original generator and per retained
observation, besides its boundary products. The pairings of
explicit generators with raw columns can be updated at
exponent $1+[.49585]$ per addition or change of status.
Applying earlier subtractions to cached images of a new
piece of clock $p$ costs exponent at most
$1+[.49585]+p+d+2t$.
\end{lemma}
\begin{proof}
For a fixed factorization $D_1D_2$ of a direct term including
its physical map, store both $D_2g$ and $D_1(D_2g)$ for each
original augmented generator $g$, before averaging output
rows. Store the two split columns separately. On each original
input map $P_1$ store the precomposed right factor $D_2P_1$.
At a full boundary this uses $\mathcal U(1,1,[.5032])=2+O(u)$
by slicing. For a short change with right factor $V\T Z\T$,
form $V\T(Z\T P_1)$ from the compressed input table by
Lemma~\ref{lem:t03-materialization} at the change clock.
Thus for an implicit input $g=P_1x+e$ with private entry $e$,
compute $(D_2P_1)x+D_2e$ and then apply $D_1$, reading the
private column directly (zero for a real-domain restriction).
Both matrix-vector products use only the direct width of
Lemma~\ref{lem:t04-telescope}. A changed wide term is rebuilt
on the whole implicit frame at its own boundary. These terms
have clock at least $[.4952]$ and
\[
 1+[.5032]+a+2t<2.
\]
The explicit list also fits since $[.5032]+[.4957]<1$.
Later changes through $[.4954]$ use the intermediate
materializations of Section~\ref{sec:t04}. A single combined
input can always be applied by the same two factors.

Maintain the original input tables for old constraints,
physical covectors, both merger maps and the split maps
$F_0 A\T,(I-F_0)A\T$. For example if a physical column
has coefficient vector $x$ on a map $P_1$, and $D$ is the
explicit column matrix, its raw explicit pairing is
$(D\T P_1)x$, plus the known private coordinate contribution.
Keep $D\T P_1$ on original inputs. For a new explicit
column from a tabulated departure or merger, take the
appropriate row or block combination of the old pairing
tables. Pair this row with all original coefficient vectors.
For a new implicit column apply all stored explicit rows
to its coefficients. On becoming explicit install the
row even if the column already occurred as an implicit
one. Births made explicit in a flush use the full tiled
products of Section~\ref{sec:t05} to obtain their rows.
In particular the cost of a dense table update at a flush
is charged to the flush. No arbitrary new dense physical row
has to be multiplied through the whole ambient Gram per slot.

At a merger of blocks $B,C$ keep sums by addition, or replace
the two average rows $x_B,x_C$ by
$(|B|x_B+|C|x_C)/(|B|+|C|)$. In a pair table do this in
each index successively, including their intersection.
The same sums provide the merger differences with the
normalizing coefficients of the merger direction. At refresh
form the stable gradient sum of the surviving anchor rows
weighted by $2-r_i$ at their starting ratios $r_i$. Cache
that same sum in every image and pairing table. Subtract a
departing row with its stored coefficient once. This implements
the stable part even on repeated departures of identical
physical rows with different occurrence labels.

Keep projected images as raw images together with the small
Gram inverse and the orthogonal increment off the refresh
space. For example if $D_+$ is the matrix of later explicit
columns projected off the refresh space, subtract
\[
 (P_1\T D_+)(D_+\T D_+)^{-1}(D_+\T g)
\]
from the refresh pairing with $g$. The rightmost vector
is available from the raw pairings and the stored refresh
subtraction. Each extension uses at most the explicit or
raw width on one side and the original input dimension on
the other. The rank-one inverse update follows by first
residualizing the new column and dividing its outer product
by its squared residual length, as in Section~\ref{sec:t05}.
One may recompute the small Gram solve on the original
columns to avoid accumulating inverse errors. The explicit
cap $[.4957]$ and the raw width $a+2t$ fit $[.49585]$.
The local transformed projection uses the analogous stored
images at its starts and increments thereafter.

Let $G_{\rm raw}$ collect the original columns and let a
piece have coefficients $B_p$ on them. For every cached
image $D_0G_{\rm raw}$, multiply the subtractions and basis
coefficients into these columns at birth. The piece width
fits $p+d+2t$, giving the last cost of the lemma by direct
multiplication. For a proposed coefficient vector $x$ apply
the small basis change to $x$ first, then the stored images.
For a retained observation apply its left coefficients
first, then the small change. Thus the basis work on a
single argument fits $1+a+O(t)$ on the implicit frame.
The earlier columns need no simultaneous conversion.

More explicitly, let $D_{\rm sel}$ be the selected output
rows and $L_{\rm sel}$ their sparse left coefficients in
the current correction. For a retained normalized load
$v$ compute $w\T=v\T L_{\rm sel}$ by expanding its current
averages, extension and transferred outputs. Store
\[
                  w\T D_{\rm sel}P_1
\]
on each original input map, before any averaging on the
input side. Use the selection at retention, including
zeros on deleted outputs. Restrict the intermediate table
before applying a thin subtraction. For a subtraction $UV\T$
first form $w\T U$ and only then apply $V\T$. The two
products through a direct factor cost at most $1+[.5032]$
in exponent. Output averages used in this computation remain
fixed in the stored row even if the partition later changes.
At reuse stack retained aggregates and apply the coefficients
of each new piece once. For groups of width at most $[.4954]$
this costs $1+[.4954]+p+d+2t$, or $1+[.4954]$ on a single
combined argument. Larger lists split into such groups.
Explicit columns introduced in the meantime have the same
original inputs and may be paired first. This procedure
never takes a union of the historical selections. The total
charge for forming stored rows uses the retention count
of Lemma~\ref{lem:t09-retention}, of exponent $1+[.00021]$,
since each retained observation needs only a constant number
of these maps up to logarithms.
\end{proof}

\subsection{Which rows must be selected}
Use $A_{\rm sel}$ for the selection exponent, denoted locally
by $A$ in the following count, independently of the whitener.
The table gives the bounds before the logarithmic factors.
\[
\begin{array}{lcc}
\toprule
\text{Library}&A&\text{Bad count exponent}\\
\midrule
q_s=[.4952] &[.49585]&[.4956]\\
q_s<[.4952],\ s<[.252]&[.49585]&[.4956]\\
s\ge[.252]&[.5035]&[.5031]\\
\bottomrule
\end{array}
\]
Indeed $M(q_s)\le[.4955]+[.00002]$ on the first two
ranges and $M(q_s)=W+[.00002]$ on the third. These bounds
include permanent marks, the origin and new merger labels.

\paragraph{Weights and transfers.}
Let $d_i$ be the base incidence rounded up to a power of
four as in Lemma~\ref{lem:t04-short-rep}. For an ordinary
output use persistent squared weight $(\lambda_i^{\rm b})^2=4d_i$.
Write $\sigma_i\ge0$ for the sum of its squared surcharges
at this state, before any transfers. Accumulate increases
within a state, starting afresh at the next state. Keep the persistent
weight when $d_i+\sigma_i\le4d_i$. Otherwise call the output
raised and use the least power of four at least $d_i+\sigma_i$
as $\lambda_i^2$. In the latter case $3d_i<\sigma_i$, so
$\lambda_i^2\le4(d_i+\sigma_i)<8\sigma_i$.
The middle diagonal metric has its own normalization in
Section~\ref{sec:t17}. Transfer tests there use the
underlying incidence and surcharge before the common
diagonal scaling.

We record precisely the surcharge bounds used by this
implementation. The preliminary row estimates of
Section~\ref{sec:t12} charge a total at most
$\tO(n^{s+[.50490]})$, including all incident outputs at
their logarithmic multiplicities. The first discounted
charge of Section~\ref{sec:t13} has exponent at most
$s+[.5044]$, and each subsequent charge at most
$s+[.5041]$. The middle multiplier $n^{[.000002]}$ on
the discounted charges fits the same upper envelope
$[.50490]$. The number of thresholds is fixed at fixed $u$.
Thus, whenever these bounds hold,
\[
 \sum_{i\ {\rm raised}}\lambda_i^2
 \le 8\sum_i\sigma_i
 \le \tO(n^{s+[.50490]})
 = o(n^{s+2c}),\qquad 2c-[.50490]=[.00008]>0.
\]
In particular a power saving survives rounding. The weaker
exponent $[.50498]=2c$ alone would give no such saving.
These are bounds on the given prices, so the selection
algorithm can take the prices as input and does not use
any guarantee about a later selected product to set them.

Set $T_A=n^{1-A+[.00005]}$. Transfer the entire output if
either squared weight is at least $T_A/16$, using a dyadic
lower approximation within factor two to $T_A$ for the
comparison. Include permanently every base output within
this safety range. Since $\sum_i d_i=\tO(n)$ by the
incidence count, the permanent set has exponent at most
$A-[.00005]$. Raised transfers have count at most
$\tO(n^{s+[.50490]}/T_A)$, also within $A$, since
$s\le[.495025]$ on the price ranges and
$[.495025]+[.50490]<1$. Above these ranges only the
absolute test is used. Each transfer deletes a coordinate
of the flow, preserving~\eqref{eq:t04-flow}. Retain the full
prepared arrays. No extra transfer is required merely for
a projection test.

\begin{lemma}[Support and selected products]\label{lem:t06-pool}
For $s<1/6$ the union of bad rows, extension supports,
outputs touched by these rows or the origin, and permanent
base transfers has width exponent at most $A$ over a library
cut also at refresh. All other weight transfers can be
recomputed in width exponent $.17$ at a slot. On every
level the selected products fit amortized cost exponent
$1.5+O(u)$ per slot, in addition to boundary preparations.
\end{lemma}
\begin{proof}
First consider $s\ge1/6$. Store the compressed images of
old original generators at library creation by the successive
materializations below. Multiply the selected compressed rows
into those images. This has limiting shape
$(.5,5/6,.5)$ since $r\le5/6+2d$.
For later generators restrict the intermediate pairing table
to selected rows and apply it to their original coefficients.
For each thin correction apply the right factor to the
coefficients first and the selected left factor last. These
products fit $(1,0.5,1/3)$ at the limit because the number
of additions has exponent at most $q_s+2t\le1/3+O(u)$
and the correction width fits $[.4954]$. Probe columns fit
as well by $k\le q_s$. Direct substitution yields
$\mathcal{U}(.5,5/6,.5)<1.5$ and
$\mathcal{U}(1,0.5,1/3)=1.5$. All small basis changes can be
applied on the selected side in square width $.5+O(u)$.
Apply the sparse left coefficients after these products.

For $s<1/6$ start an empty pool of good points at library
creation and at each refresh. Keep the routing cell
representatives fixed throughout the library. In constructing
the extension of Lemma~\ref{lem:t04-flow}, whenever a bad
cell member needs a good point, compute its distance to the
good set in the current one-percent embedding. If a surviving
pool point is within four times this minimum use it. Otherwise
insert and use an actual minimizer. Use the original minimum
for the interpolation of scales. Delete a point from the pool
when marked or merged. If there is no good point the direct
case of the flow lemma applies. Scans of all points against
bad endpoints include the pool comparisons and cost at most
$1+[.4956]$ in exponent. The support radius changes by at
most a constant in the coupling proof.

Consider any prefix of the interval. Each deleted insertion
is charged to a distinct permanent mark or merger input.
Among the insertions still present, charge an insertion to
its requesting bad label and the dyadic bin of the estimated
minimum at that time. While both labels survive, their
true floored distance cannot increase, since the removed
span grows and the library points are fixed. If another
request from the same label has a minimum in the same bin,
with lower endpoint $R$ and upper endpoint $2R$ excluded,
the first point has estimated distance at most
$2R(1.01)/.99<4R$ at the new time. It would qualify.
Thus each requester and bin accounts for at most one
surviving insertion, even with repeated requests in one
state. A merger creates a new requester, charged to the
merger count. There are $O(h)$ bins by the floors and
polynomial norm bounds. All pool additions therefore fit
$[.4956]$ up to logarithms. The same bound applies to the
union of their incident outputs and those of all bad labels
and the origin by sparse incidence. Adding the permanent
base transfers proves the union bound. A changed block
average is one new row, obtainable from the preceding sums.

For nonpermanent transfers the coarser count exponent
\[
 s+[.50498]-(1-A)<1/6+[.00083]<.17
\]
suffices. Recompute them each state. For the union cache the
restricted original pairing rows, their thin factors and
their products on existing generators. A new generator
uses these rows directly, costing $1+A$ in exponent. Batch
all row additions of a slot. For a batch of size $n^z$,
multiplying the restricted table into the generator
coefficients and composing the thin corrections costs at most
\[
 \mathcal{U}(1,0.5,z)+O(u)\le1.5+(z-.17)_++O(u).
\]
Indeed the product is flat through $.17$ by
$.17(1+.5)<.5$, and slicing the last side suffices
thereafter. The same argument handles the nonpermanent
batch. Sum the base cost once per slot. For larger batches
sum their actual sizes divided by $n^{.17}$. The resulting
additional cost per cut interval has exponent at most
$1.5+.5-.17+O(u)$. Both $q_s$ and $a$ are at least
$1/3-O(u)$ and $.5-.17<1/3$. The number of intervals is
bounded by the sum of the library and refresh start counts,
so this charge fits even for intervals closed early.
Small-side products and sparse left applications finish as
in the first case.
\end{proof}

\subsection{Exact products for short libraries}
A common piece is a block of normalized generator columns
fixed at its birth until its clock expires. A retained row
is a linear observation kept for a later fit. A locked
block of that row must keep the entries actually used
at retention until the block or row expires. These are the
only properties of the history construction needed here.

\begin{lemma}[Creation and exit of a short library]\label{lem:t06-short-exit}
For a library born or expiring within a refresh, exact
products on surviving common columns can be supplied at
creation, and retained loads converted to original input
rows at exit. The limiting boundary cost is $1.5+q_s$
up to $O(u)$, plus full tiles charged to actual retentions.
Locked entries and their discrepancies can be preserved.
\end{lemma}
\begin{proof}
At a full flush form endpoint by original-input products,
including split maps, old rows, physical and merger inputs.
Retain original rows before block averaging and before cell
choices. For a given level write a typical pairing table
as $DF$, where the endpoint factor $D$ has compressed
width exponent $r$ and $F$ maps original inputs into these
coordinates. Here $F$ is local matrix notation. Store also
the compressed images $FG$ and paired columns $DFG$ for
the current matrix $G$ of original generator coefficients.
Use copies for the ordinary and transformed maps. The
initial dense products fit the full boundary, with
$\mathcal{U}(1,1,.5)=2$ on the generator columns.
Keep a dense original-input table at the last full
subtraction and a list of factored changes thereafter.

\paragraph{Updating both sides.}
At an intermediate boundary $l$, every change from its
parent is through width $l+O(u)$, including initial
projections and new raw columns. To spell out the update,
write $D'=D+U_1V_1\T$ and $F'=F+U_2V_2\T$.
For old columns successively compute
\begin{align*}
 D'FG&=DFG+U_1(V_1\T FG),\\
 F'G&=FG+U_2(V_2\T G),\\
 D'F'G&=D'FG+(D'U_2)(V_2\T G).
\end{align*}
In particular $D'U_2$ uses the changed first factor and
includes the mixed term. If a subtraction acts in the
middle, take $D'=D(I-U_1V_1\T)$ and form $DU_1$ first.
For the original-input table retain the same products
before applying $G$, in factors. The range images and
right pairings through the compressed dimension use
$\mathcal{U}(1,r,l+O(u))$. Products with the old coefficients
on the original input side and the outer products into
the cached columns cost at most $1+.5+l+O(u)$ by direct
multiplication. Apply the changed maps directly to columns
new since the parent, of width $l+O(u)$, first forming
their compressed images and then pairing with endpoints.
A batch crossing several capacities is split into full
tiles and one final partial tile, with the full tiles
charged to actual growth.

For these costs at the limiting lower clock $k=.5-s$ one
has $r=.5+k$ and $k(1+r)\le r$ because
$k^2+.5k\le.5$. Hence $\mathcal{U}(1,r,k)=1+r=1.5+k$.
At $.5$ pad to $(1,1,.5)$ and interpolate the endpoint
programs. Slicing covers all finite displacements of
the sides and the parent gaps. This proves the boundary
charge on the entire path, including $q_s$. Each parent
table persists for its descendants, so the update from
that parent is paid only at the corresponding child start.

\paragraph{Birth coordinates.}
In addition to the raw columns keep the paired column of
each fixed piece in its birth coordinates. If a piece
of clock $p$ is represented by $GB_p$, split its coefficients
according to the columns already present at each live
ancestor and those born since that start. Apply the old
coefficients and explicit subtractions to the cached columns
at birth. This costs $1+.5+p+O(u)$ by
Lemma~\ref{lem:t06-pairings}, including the compressed
columns. Thereafter the three update equations apply to
these fixed columns themselves. For the missing part keep
its original coefficients. At the child, after producing
$F'G_{\rm new}$ and $D'F'G_{\rm new}$ for the intervening
raw columns, multiply each by the missing coefficient rows
for all surviving pieces. This costs $1+l+.5+O(u)$ since
the missing width is at most the parent's growth allowance.
Thus arbitrary arrivals between starts need no immediate
product through the entire compressed dimension. Right pairings with their
original input coefficients can be computed directly in
$1+.5+l+O(u)$. One never changes the whole old frame to
the latest normalized basis at a short boundary. At
creation take the current restrictions and row sums for
block averages, cell representatives and normalized
differences. Lemma~\ref{lem:t04-short-rep} accounts for
the nonsingle sums. Thus a library born inside an anchor
already has exact products on the anchor and existing
increments before its first derivative draw. In particular
at $s=.25$ the limiting product
$\mathcal{U}(1,.75,.5)=1.75+1/96$ would exceed the
boundary allowance $1.75$ if repeated on the whole frame.

\paragraph{Exit tiles.}
Group the still relevant rows by the library in which
their loads were retained. Expand their original loads,
including all zeros from transfers, using their historical
block averages and representatives. Let $L$ stack just
these rows on the library's edge coordinates. For an
ordinary split input map $P_1$, the retained aggregate
on future inputs is
\[
                     (LE)(Z\T P_1).
\]
Use the corresponding compressed left and right factors
for every other map. Pair the intermediate rows $LE$ with
common columns whose compressed images are already cached.
For uncached columns arriving after creation, first finish
$(LE)(Z\T P_1)$. Apply these rows to the original generator
coefficients, including any separate private entries of the
map, then apply the birth coefficients and the stored explicit
subtractions in their original units. This order needs no new
compressed image of an arriving column. For a previously factored
change $UV\T$ the contribution is $(LU)V\T$, with the
same historical load expansion. If the change is inside
a compressed product, apply its two factors to the
intermediate rows in succession. All inner widths here
fit $r$ as the short changes fit $[.4954]$ and
$r\ge1-[.497]$. Keep the resulting rows on original
inputs for the selected-row procedure. Thus an exit
requires only the rows retained on that particular
library.

Tile the row dimension of $L$ at $\lceil n^{q_s}\rceil$.
By permutation of the sides each product costs at most
$\mathcal{U}(1,r,q_s)+O(u)\le1.5+q_s+O(u)$ by the same
interpolation. On original inputs a tile of $\lceil n^{q_s}\rceil$
rows acts on at most $\tO(n^{.5+O(u)})$ coefficient columns
of length $\tO(n)$, at cost exponent $1+q_s+.5+O(u)$ even
by direct multiplication. The birth and projection factors
have both dimensions of exponent at most $.5+O(u)$ and fit
the same bound. If $N_s$ rows were retained over all
libraries at this level and $B_s$ libraries started,
the number of tiles is at most
$B_s+N_s/\lceil n^{q_s}\rceil$. Indeed at most one partial
tile is needed per library, and each full tile consumes
that many distinct retentions. The two terms fit by
$B_s\le n^{1-q_s+O(u)}$ and the retention bound
$N_s\le n^{1+[.00021]+O(t)}$ up to logarithms.
At the common $b$ ticks a full product costs exponent
$2+O(u)=1.5+b+O(u)$, including the full surviving
prefix. This is the only additional full computation
needed for common columns.

Settle the routed observations through the last available
slot before releasing the library. Store the exact exit
aggregate separately from the derivative actually used
on every locked increment block. Keep the original
discrepancy, group and offset on that block until its own
expiry. Use the exact aggregate on future columns and on
surviving unlocked columns as soon as their entries may
change, retaining any fixed correction until that time.
Subsequent routed values use the stored original-input
row, so future motion needs no observation from the
expired library. The exact common anchor products have
zero derivative discrepancy there. This accounting
requires no anchor reset triggered solely by exit.
\end{proof}

\section{Adaptive scalar and matrix measurements}\label{sec:t07}

We use two kinds of private random tables. A scalar table stores a
functional of one input. A matrix table answers bilinear questions on
a growing subspace. Only rounded answers are public. In particular the
algorithm receives no information from the running time, storage,
indices, pilots, internal tests or sampling counts. We analyze uncapped
private computations up to the first overflow, charging its probability
to failure. For public bounds we can pad with zero questions after a
violation. Index independent external tapes by operation and call
number, including a separate tape for the release shifts.
Thus, fixing them and substituting a candidate string of replies
determines the unrotated public inputs, even for a string that would
never occur. We expose unrounded observations in the proofs only.

\subsection{A sparse scalar functional}

\begin{lemma}[Scalar tape]\label{lem:t07-scalar-tape}
At refresh use one private signed Walsh transform for these tables,
padding to a power of two of order $n$. Cap the total number of replies
at $n^{[.4957]}$. A table of clock $0\le l\le a$ takes an input of
public norm bound $H=O(n^{(l+d)/2+2t})$ and at most
$n^{l+[.0001]}$ bounded-norm questions in batches. Fix each batch
before giving any of its answers.

Every question sent to the table is the projected vector itself,
after orthogonal removal of the initial explicit space. Evaluate
the removed component separately by explicit pairings. Require
the unrotated questions and preceding spaces to be determined by
the public history and independent other tapes. The preceding
space and all prescribed tests must be predictable before the
fresh projection draws for the batch. For tests used only in
the analysis this history may include the rotation and earlier
private variables, independently of those new draws.

Suppose each projected batch is the sum of an exact residual
and a projection on a preceding space of dimension
$\tO(n^{a+2t})$ containing all preceding batches.
The residual matrices have bounded operator norm and mutually
orthogonal ranges. For each new column assume a pairing saving
$[.251]$ against the normalized preceding likelihood score defined
below and against each normalized restriction of a rotated coordinate
axis to the preceding space. Zero restrictions need no test.
These estimates may hold with arbitrary polynomial confidence under
fresh projection randomness. Then all scalar products are returned
with absolute error at most $n^{-[.2511]}$ with arbitrary polynomial
confidence. Precomposition has cost exponent $1+W+l$, apart from
the pilot overhead of Section~\ref{sec:t05}.
\end{lemma}

\begin{proof}
Write $v$ for the rotated input divided by $H$, using zero for a zero
bound. Put $m=\lceil n^{W+l}\rceil$, $B^2=n^{.5-l}$ and
$\tau=n^{[.00005]}$. Store $\sqrt m v+Z$ with independent centered
errors. On a rotated question $w$ return the rounded value of
\[
 \frac{H}{\sqrt m}\big(w\T(\sqrt m v+Z)+\xi\big),
 \qquad \xi\sim N(0,\tau^2)
\]
with independent noise at each use.

For mean $\mu=\sqrt m v_i$ evaluate $|\mu|\ge1$ exactly on the
represented input by clearing the common Walsh scale and squaring,
using a dyadic public norm bound. Thus internal rounding cannot
change the distribution at the threshold. If the test passes add
a fair sign.
Otherwise put $b_0=\min(B,1/|\mu|)/8$, omitting the second bound
at zero. For jumps of magnitudes $b_0,2b_0$ use independent positive
and negative Poisson counts. Their total rates and positive minus
negative rates, respectively, are
\[
 (1/(2b_0^2),1/(8b_0^2)),\qquad
 (4\mu/(3b_0),-\mu/(6b_0)).
\]
The resulting rates are nonnegative since $b_0|\mu|\le1/8$.
The log moment generating function is the sum of the rates times
$e^{tx}-1$ for signed jumps $x$. Its first three derivatives at zero
are $4\mu/3-\mu/3$, $1/2+1/2$, and
$4\mu b_0^2/3-8\mu b_0^2/6=0$. Thus $Z_i$ has variance one and
zero third moment. Truncating each light count at $O(h^2)$ changes
any fixed moment negligibly, since its mean is bounded. We have
$|Z_i|=O(Bh^2)$ and $\E Z_i^4=O(B^2h^4)$.

For sparse generation use Lemma~\ref{lem:t05-pilots} on the rotated
split maps, mixing in uniform mass. Up to negligible floors the
probabilities dominate a constant times $1/n+v_i^2$.
Use a Poisson number of draws of mean $Cmh^2$ for a large constant
$C$. Since $m/n\ge B^{-2}$ the intensity dominates all four light
rates together. Thin to the four required types, discarding the
remaining mass. The generating function of the marked counts is the
exponential of the sum of their individual rate polynomials, proving
independence. Visit each heavy coordinate once at its first hit and
give it an independent sign. Missing one or exceeding twice the total
mean costs negligible probability by the Poisson tails. Split large
means into means at most one and evaluate their probabilities by the
exponential series through $O(h^2)$ terms. The samples specify a
functional with $\tO(m)$ nonzeros. Fast transforms on the input
arrays at refresh cost $\tO(n^2)$ before pilot overhead. Sum the
sampled rows into a single functional on original inputs in
$\tO(nm)$ work, using transformed ordinary images and the stored
generator pairings on explicit changes. Subsequent questions apply
this composition to their coefficients.

\paragraph{Coordinate energy.}
For each formal rounded transcript and prefix take half-nets of the
unit spheres of the question spans, residual spans and preceding
spaces, removing the fixed initial explicit directions throughout.
The number of strings is at most $\exp(O(n^{[.4957]}h))$ on a
polynomial grid. A net in dimension $k$ has at most $5^k$ members.
By the sign tail of Lemma~\ref{lem:t01-walsh}, a union bound over
strings, nets and axes, and extension from the net at cost two, every
unit vector in these spaces has coordinate magnitudes at most
$n^{-[.2515]}$ after rotation. Indeed
$1-2[.2515]>[.4957]>a+2t$. This event depends only on the rotation
and external tapes. The concatenated exact residuals have bounded
operator norm by orthogonality, so their coordinate energies are
$O(n^{-W})$. The restricted axis has norm at most $n^{-[.2515]}$
by the same net. Testing its normalization gives total energy in
discarded projections of exponent at most
$a+[.0001]-[.501]-W$, weakening $2[.251]$ to $[.501]$.
Consequently for every axis $i$ the actual questions satisfy
\[
 \sum_j w_{ji}^2=O(n^{-W}).
 \label{eq:t07-energy}\tag{Scalar energy}
\]
This argument needs no operator estimate obtained from individual
entries of the discarded projections. For the likelihood calculation
stop before a batch violating this energy bound, a transcript test
given the rotation. Apply the fresh projection tails in the original
experiment, without conditioning them on success of the nets.

\paragraph{Likelihood on a coordinate slice.}
Fix the rotation, external tapes including the independent release
shifts, and the history at creation.
Use the unscaled observations. At a fixed earlier transcript the
likelihood $L$ in the stored errors is the product of their Gaussian
observation densities, by successive conditioning. Decisions and
questions are fixed in this differentiation. At the actual entries,
the score and negative second derivative in coordinate $i$ are
\[
 g_i=\partial_i\log L=\sum_j w_{ji}\xi_j/\tau^2,\qquad
 H_i=-\partial_i^2\log L=\sum_j w_{ji}^2/\tau^2.
\]
For each real $v_0$ the process
$\exp(v_0g_i-v_0^2H_i/2)$ is a nonnegative martingale by the
conditional Gaussian exponential identity, hence a supermartingale
also with killing at a stop. On dyadic ranges
$H_i+n^{-30}\in[R,2R]$ apply Markov with
$v_0=\pm c h/\sqrt R$ for a suitable constant $c$. A union over
ranges, prefixes and coordinates gives
$|g_i|\le O(h)\sqrt{H_i+n^{-30}}$ except with negligible probability.
Thus $\|g\|\le\tO(n^{(l+[.0001])/2}/\tau)$ by the summed question
lengths. The score is in the preceding span and is fixed before the
next projection. The assumed test and
$[.251]>[.496]/2>(l+[.0001])/2$ imply $|w\T g|\le1$ except with
arbitrarily small inverse polynomial probability.

Hold all entries but $Z_i$ fixed. If the score bound holds anywhere
on this slice of the support, it holds with twice the constant on
the convex hull together with zero. Indeed $\log L$ is quadratic and
$Bh^2\sqrt{H_i+n^{-30}}$ is polynomially small by~\eqref{eq:t07-energy}. The likelihood ratio there is at most two.
If no point satisfies the bound, the actual entry also fails it.
After integration over the transcript the contribution of such slices
to any fixed polynomial moment at the actual entries is negligible by
Cauchy--Schwarz. All required higher moments are polynomial by the
caps, the Gaussian moments and the bounded questions.

\paragraph{Cancellation of the first derivatives.}
For a question in the newly fixed batch put $X=w\T Z$ and fix an
even integer $p\ge6$. Expand $X^p$ by one factor. For a good
slice integrate against the original coordinate prior, denoted by
$\E_i$. Taylor expansion of $f=X^{p-1}L$ through order two and
of $f'$ through order one gives
\[
 \E_i Z_i f(Z_i)=\E_i f'(Z_i)+
 O(B^2h^4\sup |f^{(3)}|)
\]
up to negligible moment errors. The constant and quadratic terms
on the left vanish by centering and the third moment. Slice
comparison makes the truncation errors negligible after integration.
Restore the omitted bad slices in both main terms by the preceding
moment argument \emph{before} summing with signs $w_i$. After
integrating over transcripts the derivative terms sum to
\[
 (p-1)\E[\|w\|^2 X^{p-2}]+\E[X^{p-1}w\T g].
\]
Thus the score test is needed only at the actual entries. Choose
its exceptional power after $p$ to absorb the higher moments there.

Put $D_X=1+|X|$ and $\bar H_i=H_i+n^{-30}$. The change of $X$ on
the slice is $o(1)$ by the energy bound. Differentiating $L$ up to
three times costs at most $O(h^3)\bar H_i^{k/2}L$ at order
$1\le k\le3$ by the quadratic formula. The integrated remainders
are therefore at most
\[
 \tO_p\left(B^2\sum_{k=0}^3
 \E\left[D_X^{p-1-k}\sum_i |w_i|^{1+k}
                 \bar H_i^{(3-k)/2}\right]\right).
\]
For $k=0$ the energy bound and Cauchy--Schwarz give
\[
 \sum_i |w_i|\bar H_i^{3/2}
 \le (\max_i\bar H_i)\|w\|\left(\sum_i\bar H_i\right)^{1/2}
 =O(n^{(l+[.0001])/2-W}/\tau^3).
\]
For $k\ge1$ sum $w_i^2$ and use the maxima on the remaining factors
to get $O(n^{-W}\tau^{k-3})$. Both bounds absorb $B^2$ since
\[
 0.5-l+(l+[.0001])/2-W<0,\qquad 0.5-l-W<0.
\]
H\"older's inequality now bounds $\E |X|^p$ by a logarithmic
power times $1+\|X\|_{L^p}^{p-1}$. Taking $p$ sufficiently large
and adding the Gaussian noise proves the claim by Markov and a
union bound, since
$W/2-d/2-2t-[.00005]>[.2511]$ after restoring $H/\sqrt m$.
\end{proof}

\subsection{Noisy Gram measurements}

\begin{lemma}[Private Gram measurements]\label{lem:t07-private-gram}
Round a table capacity to a power of two $N\asymp n^q$,
$0\le q\le 0.5+u$. For one capacity class put
\[
 z=10u+\begin{cases}
 2q & q\le1/6,\\
 0.5-q & 1/6<q\le1/4,\\
 q & q>1/4,
 \end{cases}
 \qquad \lambda=\min(1-100u,\max(.75,.5+q)).
\]
One private Haar rotation in padded dimension $L\asymp n$ serves
tables of total reserved capacity $\tO(n^\lambda)$. Partition the
rotated axes into $m$ equal blocks of width $\asymp n^z$ by
power-of-two rounding. Each table uses
$h_G\asymp N n^{.5+100u}$ independent standard Gaussian rows on
assigned blocks, zero elsewhere, scaled by $\sqrt{m/h_G}$.
For $q\le1/6$ assign each row a secret independent uniform block.
For $q>1/6$ assign equal counts, rounding $h_G$ up to a multiple
of $m$ at constant cost since $q+z\ge 0.5$.

Let $M$ denote this sketch including the rotation. Return only
bilinear products with matrix
\[
 M\T(I+\sigma G/\sqrt{h_G})M,\qquad \sigma=n^u ,
\]
where $G$ is an independent symmetric Gaussian with independent
upper triangle of variance one off the diagonal and two on it.
Use independent assignments, rows and noise across tables.
With arbitrary polynomial confidence the restriction of every such
form to the span of its adaptive inputs differs from identity by
at most $n^{-.25-40u}$ in operator norm, through $N$ independent
directions per table, before release rounding.
\end{lemma}

\begin{proof}
Expose to the analysis the entire triangular array of inner products
on successive orthonormal innovations, skipping dependent inputs.
Earlier arrays suffice to compute the public answers. Condition on
external tapes and hold the transcript fixed whenever varying a
hidden variable in a likelihood. For a rotated orthonormal frame
$V$ write $V_i$ for its block rows. Define population matrices and
a stopping tolerance by
\[
 K_i=mV_i\T V_i,\qquad
 D=\begin{cases}
 n^{-q/2-2u} & q\le1/6,\\
 n^{-2u} & q>1/6.
 \end{cases}
\]
Then $\sum_i K_i=mI$. We prove the observation estimates while
$\max_i\|K_i-I\|\le D$ and the past observed deviations are at most
$1/8$. We will exclude the first population crossing of $D/2$,
using the intervening region for differentiation. Norms without
subscripts are Euclidean or operator norms.

\paragraph{Sequential densities.}
Write $i_a$ for the assignment of row $a$ and $Y$ for the sketch
images multiplied by $\sqrt{h_G}$, with transposed rows $y_a$.
Set $A=Y\T Y/h_G$ and let $Z$ be the noisy Gram. At fixed directions
the prior on the rows is the product of $\mathcal N(0,K_{i_a})$ laws.
Given the images, the observation density is the one given by
\[
 Z=A+\sigma A^{1/2}G'A^{1/2}/\sqrt{h_G},
\]
with $G'$ a symmetric Gaussian of the frame dimension. To see the
sequential version, orthogonalize the images in order and use the
resulting triangular root of $A$ and its transpose in place of the
two square roots. Conditional even on the sketch map, the next
orthogonal direction is predictable from the earlier observations.
The Gaussian density proportional to $\exp(-\tr G^2/4)$ is invariant
under orthogonal conjugation. Given its revealed principal block the
remaining rectangle and symmetric block have independent Gaussian
entries subject to symmetry. Thus the next row and diagonal entry
in the triangular exposure have fresh Gaussian laws. Likewise,
conditional on past image columns and noise, restriction of each
original Gaussian row to the orthogonal complement of its previous
block directions is fresh. Positive conditional variances on valid
populations give full column rank almost surely. Multiplying these
successive densities gives, at fixed transcript, precisely the
product prior times the observation likelihood, normalized for the
conditional law of $Y$. Include assignment priors when the indices
are random. Other tables contribute constant factors for this
calculation at fixed rotation. One may append a proposed column
using its conditional prior, with likelihood on the old prefix only.

A quarter net on the triangular noise and Gaussian tails give,
simultaneously on the actual prefixes through validity,
\begin{equation}\label{eq:t07-noise}
 \|Z-A\|\le n^{-.25-48.8u}\|A\|.
\end{equation}
Indeed the noise factor costs $O(\sigma\sqrt{(N+h^2)/h_G})$,
and one can complete stopped arrays with fresh entries.

\paragraph{An extended conditional law.}
Let $k$ be the number of observed columns. On $\|Z-I\|\le1/8$
the negative log likelihood divided by $h_G$, up to a constant,
is the trace of the following function on $Z^{-1/2}AZ^{-1/2}$
restricted to those columns, where the scalar function is
\[
 f(x)=\frac{k+1}{2h_G}\log x+\frac{(1/x-1)^2}{4\sigma^2}.
\]
Indeed congruence by $A^{1/2}$ on symmetric matrices has Jacobian
$(\det A)^{(k+1)/2}$ by multiplying diagonal and off-diagonal
scales in an eigenbasis. Cyclicity of trace gives the quadratic
term. Extend $f$ by its tangents at $.8$ and $1.3$ outside this
interval. Inside, the second derivative is
$(3-2x)/(2\sigma^2 x^4)-(k+1)/(2h_G x^2)>0$ for large $n$.
The extended derivative and its Lipschitz constant are
$O(\sigma^{-2})$. Denote the extended trace by $P(A)$ and set
$S=-2\nabla P(A)$, extending by zeros on an appended column.
By Lemma~\ref{lem:t01-spectral}, $P$ is convex,
$\|S\|=O(\sigma^{-2})$ and the Frobenius Lipschitz constant of $S$
is $O(\sigma^{-2})$, including the bounded congruence factors.

We claim that conditional on the rotation, assignments and
transcript, outside exceptions of arbitrarily small integrated
probability, one has for every row
\begin{equation}\label{eq:t07-score}
 \E\|S\|^2\le n^{-.5-100u},\qquad
 \E y_a y_a\T=K_{i_a}+K_{i_a}(\E S)K_{i_a}+O(N/h_G)
\end{equation}
in operator norm, and with arbitrary polynomial confidence
\begin{equation}\label{eq:t07-latent}
 \left\|A-h_G^{-1}\sum_a K_{i_a}\right\|\le n^{-.25-47u}.
\end{equation}
With an appended column require the population test on the enlarged
frame. All estimates also hold for the empty observation with $S=0$.

First use the extended posterior, whose negative log density is
$\sum_a y_a\T K_{i_a}^{-1}y_a/2+h_G P(A)$ up to a constant.
In a direction $B$ the only possibly negative contribution from
$h_G P$ is $-\tr(S B\T B)$, so the curvature is at least $I/2$.
The joins can be smoothed and the bounds passed to the limit.
Under a linear tilt this curvature persists. Lemma~\ref{lem:t01-variance}
bounds the second derivative of the log moment generating function
of a unit linear form by two. Integration twice gives subgaussian
tails centered at zero by symmetry. Under a tilt by
$\alpha\|Yv\|^2$ for unit $v$, $|\alpha|\le1/10$, curvature is
at least $.3I$. Symmetry and the variance lemma applied to the
coordinates give tilted expectation at most $4h_G$ for this square.
Its gradient has squared norm $4\|Yv\|^2$, giving variance at most
$60h_G$. Integrating twice and optimizing the tilt gives tail
$2\exp(-c_0 h_G t_0^2)$ at deviation $h_G t_0$ from the untilted
mean for $0<t_0<1$ and an absolute $c_0>0$. A quarter net yields
$\|A-\E A\|\le n^{-.25-49u}$ except with negligible probability
since $h_G n^{-.5-98u}\gtrsim N n^{2u}$.

Each independent Gaussian packet consists of one row. Write $y=y_a$,
$K=K_{i_a}$. Integration by parts in $y$ gives
\[
 \E yy\T=K+K\E[Syy\T].
\]
For a unit vector $v$ the scalar $v\T Sy$ is odd in the full array.
Its gradient from $y$ alone has norm at most $\|S\|$, and the
gradient through $S$ has norm $O(\|Y\|\|y\|/h_G)$ by the differential
of $A$. Linear tails on two sphere nets give $\E\|Y\|^4=O(h_G^2)$,
and summing coordinate fourth moments gives $\E\|y\|^4=O(N^2)$.
The variance lemma and Cauchy--Schwarz therefore give
\[
 \|\E[(Sy)(Sy)\T]\|=O(\E\|S\|^2+N/h_G),\qquad
 \|\E[Syy\T]\|=O((\E\|S\|^2)^{1/2}+\sqrt{N/h_G}).
\]
Even the crude bound on $S$ puts $\E A$ within $o(1)$ of identity.
The concentration just proved and the $1/8$ test put the extended
law inside the agreement interval except with negligible probability.

For the actual law the same agreement holds first in integrated
probability by~\eqref{eq:t07-noise} on the observed columns. By
Markov, except for conditioning data of arbitrarily small inverse
polynomial probability, the conditional exceptional mass is also
arbitrarily small. On restriction and renormalization the two
densities coincide, including the conditional appended column.
To transfer the probability estimates and all required moments,
observe that the extended moments are polynomial by linear tails, and actual
arrays are bounded by polynomial multiples of the original Gaussian
norms even on adaptive frames. Apply Cauchy--Schwarz on the
exceptional part and Markov again before conditioning. Now~\eqref{eq:t07-noise} and $f'(1)=(k+1)/(2h_G)$ give
$\|S\|=O(N/h_G+\sigma^{-2}n^{-.25-48.8u})$ off negligible events,
proving the first assertion of~\eqref{eq:t07-score}.

Integrate $\E[(Sy)y\T]$ by parts on the other factor. Differentiating
$y$ in $Sy$ gives $(\E S)K$, and differentiating the likelihood gives
$\E[(Sy)(Sy)\T]K$. On unit tests $v,w$ the remaining derivative is
$\E[v\T(dS[Kw])y]$ with the direction confined to this row, so it
costs $O(\E\|y\|^2/h_G)=O(N/h_G)$. The two-score term has this
bound as well. Substitution proves~\eqref{eq:t07-score} and averaging
over rows followed by concentration proves~\eqref{eq:t07-latent}.

\paragraph{One hidden assignment.}
Suppose $q\le1/6$. Fix the rotation, past transcript, all other
assignments and the prior standard-normal coordinates $g_a$ of all
observed rows, so $y_a=K_{i_a}^{1/2}g_a$. The Jacobian cancels the
covariance determinant separately for every choice. Consequently
the conditional probabilities of the remaining index $i_a$ are
proportional just to the likelihoods. The population and observed
tests, including a proposed population test, are constant in this
comparison.

Except on negligible environments at least one choice satisfies~\eqref{eq:t07-noise} and $\|g_a\|^2\le n^{q+.1u}$. Indeed the
actual choice suffices except with negligible probability. For the
length estimate, with assignments and rotation fixed expose successive
orthogonal restrictions of the original Gaussian rows in their
blocks. Even revealing previous row values and the whole noise
matrix leaves the next orthogonal restrictions predictable and
their new coordinates standard normal. Triangular and symmetric
whitening have the same squared length $y_a\T K_{i_a}^{-1}y_a$.
Gaussian tails through the population stop prove the assertion.

Changing this choice changes $y_a$ by $O(D\|g_a\|)$ since every
positive square root is within $O(D)$ of identity. Factoring the
difference of outer products gives a nuclear norm change of $A$
at most $O(n^{q+.1u}D/h_G)$. The whole segment remains inside the
agreement interval and has $\|S\|\le n^{-.25-50u}$ by the gradient
bound at the good choice and Frobenius Lipschitz continuity.
Integrating the derivative of the log likelihood gives variation
$O(n^{q+.1u-.25-50u}D)$. Hence writing
$\eta_{\rm sw}=n^{q-.25-49u}D=o(1)$, each probability is
$(1+O(\eta_{\rm sw}))/m$. The score itself varies by at most
$O(n^{q+.1u}D/h_G)$ in operator norm.

Let $\mathcal H$ consist of the rotation and the entire past
transcript. For each block $i$ we obtain
\begin{equation}\label{eq:t07-switch}
 \left\|\E[(\1_{\{i_a=i\}}-1/m)S\mid\mathcal H]\right\|
 \le O(m^{-1} n^{q-.5-98u}D).
\end{equation}
Indeed subtract one common score from every choice before averaging.
Its contribution is at most
$O(m^{-1}\eta_{\rm sw}n^{-.25-50u})$, and that of the differences
is $O(m^{-1}n^{q+.1u}D/h_G)$ since the expected absolute centered
indicator is $O(1/m)$. Integrate over the remaining environment,
using Markov and the bounded extended score for the exceptions.
The same probability comparison gives
$\Prb(i_a=i\mid\mathcal H)\le2/m$ outside negligible exceptions.

\paragraph{The assigned mean.}
For a proposed frame of dimension $k'\le N$ with valid populations,
the balanced mean is exactly identity. In the random case put
$E_a=K_{i_a}-I$, $R=h_G^{-1}\sum_a E_a$ on this frame, and
$r=(\tr R^{2p}/k')^{1/(2p)}$ for a positive integer $p$.
The switching environment uses only the old observations.
It fixes the proposed frame, so $\|\E[E_a\mid\text{environment}]\|
=O(D\eta_{\rm sw})$ by $\sum_i K_i=mI$. In the following expectations
include the indicators of the population and observed tests.

Expand the normalized trace by its first factor $E_a/h_G$ and
replace the other $2p-1$ copies of $R$ by $R_a=R-E_a/h_G$.
Each telescoping term has one more factor $E_a/h_G$.
Normalized trace H\"older from Lemma~\ref{lem:t01-spectral} bounds
the total error after summing over $a$ by
$C_pD^2(r+D/h_G)^{2p-2}/h_G$, since the normalized Schatten
$2p$-norm of $R_a$ is at most $r+D/h_G$. The remaining power of
$R_a$ is fixed under the switch, giving
\[
 \E r^{2p}\le C_p\E\left[
 D\eta_{\rm sw}(r+D/h_G)^{2p-1}
 +\frac{D^2}{h_G}(r+D/h_G)^{2p-2}\right]+O_p(n^{-20p}).
\]
The exceptional power can be chosen after $p$. By power means,
dividing when the moment root exceeds $D/h_G$, the root is
$O_p(D\eta_{\rm sw}+D/\sqrt{h_G}+n^{-10})$.
Here $D\eta_{\rm sw}=n^{-.25-53u}$ and
$D/\sqrt{h_G}=O(n^{-.25-q-52u})$. Markov gives saving $.25+45u$
for the assigned mean. Together with~\eqref{eq:t07-latent} and~\eqref{eq:t07-noise} this gives the required observation estimate
at the next step whenever the proposed populations are valid.

\paragraph{Rotation derivative.}
Differentiate the original past transcript likelihood in the
rotation, holding the proposed directions fixed. On the open
population region the covariances and inverses are bounded.
Differentiation of the product Gaussian prior under the integral
gives as coefficient against $dK_i$ in the log likelihood the
conditional expectation of
\[
 \frac12\sum_{a:i_a=i} K_i^{-1}(y_a y_a\T-K_i)K_i^{-1}.
\]
Indeed the observation kernel given $Y$ has no rotation parameter.
The derivatives of the prior are bounded by Gaussian envelopes
times polynomials locally, so one can also differentiate after
integration against bounded transcript tests. Use~\eqref{eq:t07-score} conditional on the assignments, then average.
The common coefficient $h_G\E[S\mid\mathcal H]/(2m)$ cancels
against $\sum_i dK_i=0$. Equal counts leave maximum coefficient
norm $O(N/m)$ in the balanced case. In the random case~\eqref{eq:t07-switch} and the conditional count bound give
\[
 O\left(N/m+(h_G/m)n^{q-.5-98u}D\right).
\]
The discarded parts have negligible integrated moments by conditional
Jensen and the polynomial moments of the original scores on bounded
population inverses. Multiply the sum of these maxima over past
tables by $m/L$. The first term costs $\tO(n^{\lambda-1})$ by
reserved capacity. In the random branch $\lambda=.75$ and the
second costs $\tO(n^{-.25+q+2u}D)$. In the balanced branch
$\lambda\le1-100u$. Thus the scaled sum is at most $n^{-5u}D$
in either branch.

\paragraph{Integration over plane rotations.}
For one proposed block let $P$ project onto its axes,
$K=mV\T PV$, $R=K-I$, $T=R^{2p-1}$ and
$r=(\tr R^{2p}/k')^{1/(2p)}$. Write $\partial$ for differentiation
by each left plane rotation generated by $E_{ab}-E_{ba}$, $a<b$,
where $E_{ab}$ is a matrix unit. Applying these generators twice gives
\[
 \sum_\partial\partial^2(V_{ai}V_{bj})
 =-2(L-1)V_{ai}V_{bj}
    +2(\delta_{ab}\delta_{ij}-V_{bi}V_{aj}).
\]
The first terms come from the two separate factors and the last
from the cross products of their derivatives. Summing on the
diagonal of $P$ gives $\sum_\partial\partial^2 R=-2LR$,
or $-2(L-1)R$ plus a remainder of norm
$O(1+k'\|K\|)$. For unit $x,y$,
$\sum_\partial|\partial(x\T K y)|^2=O(m\|K\|)$ by differentiating
the two factors and using $\|PV\|=\sqrt{\|K\|/m}$ and duality
with unit Frobenius skew matrices. Diagonalize $R$ and use the
power rule. Each pair of eigenvalues contributes products of
absolute powers of total degree $2p-2$ times the squared entry
derivative. Power means on each index give
\[
 \left|\sum_\partial\tr((\partial T)\partial R)\right|
 \le C_p m\|K\|(k')^2 r^{2p-2}.
\]

For the field $\mathcal X=\sum_\partial\tr(T\partial R)\partial$
we also need a bound on all blocks of an earlier frame $U$.
For a unit eigenvector $x$ of $T$ put $v=Vx$. The field of
$x\T Kx$ with $x$ held fixed is generated by
$2m(Pvv\T-vv\T P)$. For the first summand only the chosen
block changes, and $\|PU\|\le2/\sqrt m$ on past validity.
For the second use $\|v\T PU\|\le2\sqrt{\|K\|}/m$ and
$\sum_i\|U_i\|\|v_i\|\le2$, where $v_i$ are the block restrictions.
Factoring the rank-one changes in
$m((dU_i)\T U_i+U_i\T dU_i)$ thus bounds the sum of their
nuclear norms by $O(m\sqrt{\|K\|})$ for this field. Summing with
absolute eigenvalue weights gives
\[
 \sum_i\|\mathcal X(mU_i\T U_i)\|_*
 \le O(m(1+\|K\|)\|T\|_*),\qquad
 \|T\|_*\le k' r^{2p-1}.
\]
Here $\|\cdot\|_*$ denotes nuclear norm. No maximum over proposed
blocks was assumed.

Let $\chi$ equal one through maximum past deviation $D/2$, decrease
linearly to zero at $D$ and vanish thereafter. Use $\chi=1$ for
empty history. Choose an integer $p>100(C_{\rm union}+1)/u$
where $C_{\rm union}$ covers the polynomial number of tests and
desired failure power. Use an integer $b_\chi>100p/u$ as the cutoff
power, writing $b'=b_\chi$ locally. Choose all preceding exceptional
powers large enough to absorb polynomial moments and $20p$.
Integrate the divergence of $\mathcal X$ with weight $\chi^{b'}$
times the past transcript density, restricting to past observed
deviations at most $1/8$. More explicitly the integral of each
$\partial$ applied to its coefficient times this weight and density
is zero by differentiating the invariant Haar integral along that
plane rotation. At fixed transcript the observed tests and proposal
are constant. The Lipschitz cutoff is absolutely continuous on
each flow, vanishes on the population boundary, and the derivative
of the maximum costs only the largest active derivative. This
justifies the product rule also at the cutoff, by integration on
the flows.

Write $y=\E[\chi^{b'}r^{2p}]$ with the observed restriction.
Move the main Laplacian term to the left and divide by
$2(L-1)k'$. The differentiated power, Laplacian remainder together
with the score, and differentiated cutoff respectively bound $y$
by the expectation of a constant times the sum of
\[
 \begin{aligned}
 &\chi^{b'}(mN/L)(1+\|K\|)r^{2p-2},\\
 &\chi^{b'}(N/L+n^{-5u}D)(1+\|K\|)r^{2p-1},\\
 &\chi^{b'-1}(m/(LD))(1+\|K\|)r^{2p-1},
 \end{aligned}
\]
plus $O_{p,b'}(n^{-20p})$. The last two estimates use the nuclear
contraction above with the maximum coefficient norm per table and
cutoff slope $2/D$, respectively. In the random branch
$mN/L=O(n^{-q-10u})$ and in the balanced branch it is
$O(n^{-10u})$ since $z\ge q+10u$. Hence
$mN/L=O(n^{-5u}D^2)$ and $m/(LD)=O(n^{-5u}D)$.
Use $\|K\|\le1+n^{(q+u)/(2p)}r\le1+n^u r$.
In the last line on $\chi<n^{-u}$ use $\|R\|\le1+m$ and the
choice of $b'$ to bound the integral by $O(n^{-20p})$.
Elsewhere restoring the weight costs at most $n^u$. Thus for
$x=y^{1/(2p)}$ power means give
\[
 x^{2p}\le C_{p,b'}n^{-3u}
 \big(D^2(x^{2p-2}+x^{2p-1})+D(x^{2p-1}+x^{2p})\big)
 +O_{p,b'}(n^{-20p}).
\]
If $x>n^{-u}D$, division by $x^{2p}$ makes the right side $o(1)$
relative to the left. On a first crossing of $D/2$ the past
weight is one and $r\ge(D/2)(k')^{-1/(2p)}$. Markov and a union
over blocks and proposals exclude these crossings through the
observed stop. Conversely the next observation estimate proved
above excludes a first observed crossing on valid populations.
Starting from the empty prefix proves the simultaneous assertion.
\end{proof}

\subsection{Reserving and supplying measurements}

\begin{lemma}[Reservation]\label{lem:t07-reservation}
For each capacity class set $l=\min(\lambda,.5+q)$. If the total
capacity reserved has exponent at most $1+[.001]$, the numbers
of rotation and stream starts have exponents at most
$1-\lambda+O(u)$ and $1-l+O(u)$, respectively. Preparation costs
$1.5+l+O(u)$ per stream and $1.5+\lambda+O(u)$ per rotation.
Group compositions cost $1.5+q+O(u)$, and a subsequent vector
question costs $1+q$ up to padding.
\end{lemma}

\begin{proof}
At opening reserve for both the group directions and the full
question quota, rounding their sum before any reply. Use a new
rotation at its clock $\lambda$ or exhaustion of $n^\lambda$
reservations and a new stream at clock $l$ or exhaustion of $n^l$.
Allow a last group across a quota, at most a constant-factor
increase since $q\le l$. Keep open tables on their original
randomness until expiry. Charge starts within a clock to exhausted
capacity and scheduled starts to elapsed slots, including shorter
cuts at rotation boundaries. This proves the counts. The binary
lists and active pieces in Section~\ref{sec:t09} leave only
logarithmically many live groups per type at a boundary.

Generate the rotation by orthogonalizing a square standard Gaussian
matrix with positive triangular diagonal. The density is invariant
under fixed orthogonal left multiplication and the construction is
equivariant, giving Haar law. Conditional on the other columns, a
column's distance to their span dominates the absolute value of a
standard normal. A union bound and projection onto the complement
of all but a largest coefficient in a unit combination bound the
least singular value below by an inverse polynomial with arbitrary
polynomial confidence. Reject failures of the conditioning test,
using slack and charging their probability. A triangular Gram
factor and solve by Section~\ref{sec:t01} cost square work, which
fits since $9/4\le1.5+\lambda$.

Include the rotated identity and cached rotated versions of the active
ancestor inputs at rotation birth (paying the constant-at-fixed-index
many square products within $1.5+\lambda$), and carry these rotated
tables along the epoch grid of Sections~\ref{sec:t02}--\ref{sec:t04}:
for a thin change $AB$, update a frozen rotated map $R$ by $(RA)B$,
charging $\mathcal U(1,1,e+O(u))$ to each ancestor boundary of exponent
$e\ge l$ (with newly built compressed maps using the incoming width
bound at their creation, oversized arriving batches charged at their
own scale as in Section~\ref{sec:t02}, and descendant streams cut on
ancestor boundaries and growth overflow while open tables remain on
their old randomness). An unscheduled quota start within a parent
therefore reuses its cached rotated base together with the intervening
thin factors through width $l+O(u)$ (including split changes on both
sides), with extra ancestor starts fitting $1-l+O(u)$ by
Section~\ref{sec:t03}.
At limiting exponents $\mathcal U(1,1,l)\le1.5+l$ for
$.5\le l\le1$ by interpolation of the endpoint programs. For the
block products pad a stream to $\tO(n^l)$ reservations. Its total
height is of exponent $l+.5+O(u)$, so the mean per block fits
$q+z+O(u)$. In the random branch use a fixed padded binomial
upper bound, including logarithmic slack for small means. Couple
to unrestricted choices and fail privately on overflow. In the
balanced branch the counts are deterministic. At the limit
$q+z\le1$ and $z(q+z)\le q$ since the three products are respectively
$6q^2$, $(.5-q)/2$ and $2q^2$ on the specified ranges. Therefore
$z(1+q+z)\le q+z$ and Theorem~\ref{thm:t01-rect} gives
\[
 1-z+\mathcal U(1,z,q+z)=2+q\le1.5+l
\]
at the limit, including $q=0$. This charges every block.
For later changes in either system of split maps retain the original
input factors and cell averages. For a change $AB$ on a group $X$
form $BX$, then $A(BX)$, then act by the sketched identity. On the
other side combine the sketched group with the sketched identity
first, then apply the transposed factors in reverse order. Apply
the symmetric noise once on the group side before this combination.
New compressed systems use zero extension. Widths through the
stream start fit $.5+q+O(u)$. These products and the noise action
fit $\mathcal U(1,.5+q,q)\le1.5+q$ at the limit since
$q(.5+q)\le.5$. Slicing pays $O(u)$ for the increased sides,
including $q$ just above $.5$. The stored composition now acts
directly on a single coefficient vector.

\paragraph{Private precision.}
The implementation uses the original bilinear inputs throughout.
Draw block indices exactly by bits. Truncate normals at $h^2$,
using uniform fine-grid proposals on this interval with acceptance
probability $\exp(-x^2/2)$ evaluated by series to finer accuracy.
The acceptance probability is $\Omega(h^{-2})$ so $O(h^4)$ trials
suffice with negligible failure. Integrating the bounded density
derivative on grid cells and summing the probability evaluation
errors couples these draws to rounded continuous ones to any
required inverse polynomial accuracy. Use the same cumulative
probability coupling for the clipped Poisson and thinning choices.
On the conditioning events all map norms and inverse triangular
norms are polynomial. For example if $R\T R$ is the Gaussian Gram,
a perturbation conjugated by $R^{-\mathsf T},R^{-1}$ of Frobenius
norm $\delta_0$ changes the relative triangular factor by
$O(\delta_0)$. Indeed its change $E$ satisfies
$E+E\T+E\T E$ equal to that perturbation. Taking the upper triangle
with half diagonal and using continuity from zero proves the bound.
Thus internal accuracy can exceed release accuracy by any fixed
polynomial factor.

For both kinds of table compute batched grid products exactly on
the stored operands before rounding each new scalar separately.
Choose a dyadic release mesh $\Delta_0$ below the application
tolerance and put $\delta_s=2^{-b_s}\Delta_0$ for a positive
integer $b_s$. For each new scalar $z$ draw a fresh independent
uniform integer $J_s$ in $\{0,\ldots,2^{b_s}-1\}$. Use the same
hidden shift $s=J_s\delta_s$ in both experiments and release
\[
                 \Delta_0\lfloor(z+s)/\Delta_0\rfloor.
\]
The error is at most $\Delta_0$. Reuse a stored answer literally.
Until the first disagreement the public inputs coincide. Condition
on the coupled internal values and preceding transcript before
drawing the new shift. If the values differ by at most $\delta_1$,
disagreement requires a shift within $\delta_1$ of a rounding
boundary modulo $\Delta_0$. Splitting at zero gives at most two
intervals of total length at most $2\delta_1$, hence at most
$2\delta_1/\delta_s+2$ grid points. The conditional probability
is at most $2\delta_1/\Delta_0+2\delta_s/\Delta_0$. Choose the
internal precision and $b_s$ after $\Delta_0$ so this bound sums
to the required failure tolerance over the polynomial release cap.
No private failure test is used to select subsequent questions.
\end{proof}

\section{Point reconstruction on nested prefixes}\label{sec:t08}

Write $y(i)$ for the represented displacement from refresh at slot
$i$, $D_i$ for its explicit space, $\Pi_i$ for orthogonal projection
onto $D_i$, and $z_*(i)=(I-\Pi_i)y(i)$. All projections here use
the augmented coordinates of Section~\ref{sec:t03}. We retain exact
generator measurements of $y(i)$. The reconstruction $z_i$ is a
combination of stored columns used for evaluation. Its errors never
replace the defining measurements. We use $F_i$ locally for a frame
at a tick and $\Phi$ for the enlarged frame used in the display.

Use nested clocks from refresh at $a$ through $b$ to zero, inserting
the retention boundaries of Section~\ref{sec:t09} and subdividing
every gap to length at most $d$. A tick starts all finer clocks.
Each chain consists of the latest tick of each successive clock.
Process growth before preparing columns, and restart descendants on
a survivor crossing as described below. Simultaneous ticks use one
point estimate. Empty time intervals need no difference solve.

\begin{lemma}[Common prefix]\label{lem:t08-prefix}
On the chain down to the latest $b$ start $A$ one can keep common
columns spanning the union of the generators off the refresh explicit
space. At $A$ one can also keep a frame $U_A$ for their span off
$D_A$, with a fixed bounded coefficient map into the common prefix.
After $A$ append the same new pieces to these two frames. Both
resulting Grams and their inverses differ from identity by
$O(n^{-[.003]})$. Each new piece of clock $q$ has width
$\tO(n^{q+d+2t})$. Its cross with the preceding frame off $D_A$
saves $[.251]$ in Euclidean norm on every prescribed unit left row.
\end{lemma}

\begin{proof}
Begin with an empty prefix. At each extension use the original
generators added since the coarser tick, including inactive columns
and columns made explicit. Count each distinct augmented column
once. Keep the two sides of the starting restriction separate.
When the ambient list grows extend old vectors by zeros, and retain
the private axis of each old occurrence. A new occurrence has its
own axis. Thus neither a repeated physical generator nor a change
of status can create a spurious linear dependence in a list of
distinct columns. The width follows from the growth rule of
Lemma~\ref{lem:t03-schedule}, closing before a large arrival and
charging that arrival to its own size. The whole width since refresh
is $\tO(n^{a+2t})$.

Through $A$ remove the refresh explicit space. At $A$ remove $D_A$
instead for the shorter frame, discarding columns already in $D_A$.
Normalize the remaining residuals jointly. After $A$ remove only
$D_A$ in building the new pieces, even when $D_i$ subsequently
grows. All explicit subtractions use stored pairings. At clock
$q$ use the preliminary regularized ladder of
Lemma~\ref{lem:t05-ladder}. In its sampled inner product project
off the preceding frame $F_-$ and multiply the residuals by an
inverse triangular Gram factor to obtain a provisional piece $R$.
The resulting joint frame is conditioned by relative embedding.
For $U_A$ use the entire residual frame at $q=b$, with a fresh
fine normalization. At height exponent $W+q$ the relative
embedding error on the conditioned joint span is
\[
 \delta_q=\tO(n^{-(W+q-a-2t)/2})
\]
by the frame energy bound. We obtain this accuracy on the new
cross and diagonal blocks by the thin actions below. Basis conversions on
the original generators are polynomially conditioned by the private
axes. Since $D_A$ is spanned by explicit generators in the union
and the initial explicit space, the shorter frame is in the common
span. Its coefficient map is bounded by the lower singular value
of the common frame and the upper one of $U_A$.

For each extension use Lemma~\ref{lem:t05-joint-norm} with the
actual piece width. Before final diagonal normalization form
\[
 V_0=R-F_-\widehat B,\qquad
 B=(F_-\T F_-)^{-1}F_-\T R.
\]
When the preceding frame is empty set $V_0=R$.
Use an independent sampled cross for the right side and the
independent inverse series of Section~\ref{sec:t05} for $\widehat B$,
at height $W+q$. In each product draw from right to left, including
uniform mass and the energies of $F_-$, $R$ and the current right
image, divided by upper bounds on their total energies. At a
matrix action with bounded right image $Y$ of the piece width
and prescribed bounded left image $x$ in the preceding frame,
the row summand $x_iY_{i,:}/p_i$ at probability $p_i$ satisfies
\[
 \E\|x_iY_{i,:}/p_i\|^2=O(n^{q+d+2t}),\qquad
 \|x_iY_{i,:}/p_i\|=O(n^{(a+q+d+4t)/2}).
\]
Cancel the right energy in the second moment and use the geometric
mean of the two energy lower bounds for the size. Bernstein on the
symmetric dilation of this row gives saving $[.251]$ since
$(W-d-2t)/2>[.251]$ and the size term divided by the height
is smaller. For the full matrix the two variance bounds are of
orders $n^{a+2t}$ and $n^{q+d+2t}$ up to logarithms. This gives
operator error $O(\delta_q)$ with growth slack.

In the series telescope the errors with true factors on the left
and sampled factors on the right. Thus each left test is prescribed
and each right image is fixed before its draw. The sampled iteration
matrices are contractions by the preceding Gram estimates. Throughout
use at least $\lceil10^5/u\rceil$ terms, increasing the length until
the contraction exponent times the length exceeds all desired
accuracy and polynomial norm losses. Since $F_-\T(R-F_-B)=0$,
the row estimate gives the asserted cross bound on $V_0$ and
$\|\widehat B-B\|=O(\delta_q)$. The true diagonal Gram of $V_0$
is the Schur complement of the preceding Gram in the provisional
joint Gram plus $(\widehat B-B)\T(F_-\T F_-)(\widehat B-B)$.
It has eigenvalues bounded above and below. Draw a fresh diagonal
sample $\widehat H$ for $V_0\T V_0$ at height $W+q$ and set
$V=V_0\widehat H^{-1/2}$. Its bounded right factor preserves the
whole-row estimate, and
$\|F_-\T V\|+\|V\T V-I\|=O(\delta_q)$. In particular no test
direction on the left has to be chosen after this normalization.

There are constantly many pieces at fixed program index. Induction
using these block bounds and $(W-a)/2>[.003]$ proves the Gram
and inverse estimates. For the enlarged frame the part of the
common prefix off $D_A$ factors through $U_A$ with bounded norm,
and new pieces annihilate $D_A$. Hence the same cross argument
applies. This construction preserves all previously stored columns.
The small coefficient calculations fit cubic work on width
$\tO(n^{a+2t})$. The sampled products use the association of
Section~\ref{sec:t05}. For an old Gram action on coefficients $X$
and sampling operator $S_0$, compute $(S_0 F_-)X$ and then apply
$(S_0 F_-)\T$ through the original inputs. Both operations have
only the new width on the right. The full old sampled Gram is
never formed at a fine tick.
\end{proof}

\paragraph{Anchor measurements and derivatives.}
For each level $s$ let $E_s^o$ be the ordinary library of
Lemma~\ref{lem:t04-flow}. Store a derivative table $D_s$ estimating
$E_s^o\Phi$ piece by piece. At clock $q$ use height exponent
$[.5049]+q$ and the fixed left row procedure of Section~\ref{sec:t05}.
Keep the endpoint rows flattened in the library coordinates.
Mix uniform mass with piece energies, apply the generator
coefficients to the sampled split maps, then the sampled left
array. Include explicit removals in the coefficients or subtract
their images separately. At pilot depths use only visited nodes
and their children in the same order, with overhead $t/4$ in
the exponent. For a bounded prescribed unit argument the scalar
error is $\tO(n^{-([.5049]+q)/2})$ by scalar Bernstein. Testing
the coordinate directions gives row norm saving $[.2523]$ since
$([.5049]-d-2t)/2>[.2523]$. The limiting product is
$\mathcal U(1,.5+q,q)=1.5+q$ by $q(.5+q)\le.5$, including the
old width $a$ at $b$ by slicing. Exact products at a library change
are specified in Section~\ref{sec:t09}.

Use the latest $b$ start $A$ as anchor. Write
\[
 z_*(A)=U_Ac_A,\qquad z_A=U_A\bar c_A,\qquad
 z^\dagger(i)=z_*(i)+\Pi_i z_A .
\]
Here $c_A$ solves the Gram system of $U_A$ with right side
$U_A\T y(A)$, known by generator measurements. Its norm is
$O(n^{a/2+t})$ by the survivor bound from refresh. Obtain
$\bar c_A$ by the independent single-argument inverse series at
height $[.5049]+b$ after drawing the old derivatives. Prescribe
their normalized errors, including all retained block restrictions
pulled back by the coefficient map, and the coordinate rows.
On a unit argument the scalar second moment is bounded and the
vector second moment fits $a+2t$ by sampling the current image
and frame energies. Restoring the argument length gives prescribed
and norm savings $[.251]$ and $[.004]$ respectively since
\[
 ([.5049]+b-a)/2>[.251],\qquad
 ([.5049]+b-2a)/2>[.004]
\]
with room for growth. The vector $z^\dagger(i)$ is off $D_A$
by nesting and $\Pi_A z_A=0$. On every generator $v$ present
at $i$ its exact measurement is
$v\T y(i)-v\T\Pi_i(y(i)-z_A)$, available from the current
measurements and explicit pairings.

\paragraph{Tapes on the chain.}
For adjacent ticks $i,j$ from refresh through $A$, with child
clock $l$, store the scalar functional of
$z_j-(I-\Pi_j)z_i$ until the next $l$ tick, using the anchor
estimates at those ticks and zero at refresh. Its norm fits
$(l+d)/2+2t$ by the preceding survivor displacement and bounded
endpoint errors. On questions off $D_A$ the sum of the exact
answers equals the pairing with $z_A$, as all omitted shifts lie
in $D_A$. Below $A$ we also store separate functionals of the
reconstructed movements defined below. Use only strictly finer
piece questions on each table.

Separate copies by question clock $q$ and ordinal of its tick
since the preceding coarser tick. Restart that parent before more
than $n^{2d}$ such ticks. A child count of order $n^{1-q}$
therefore forces at most order $n^{1-q-2d}$ parent restarts,
smaller by $n^{-d}$ than the parent budget since the gap is at
most $d$. Sum this geometric bound up the path. The copy factor
$O(n^{2d})$ at a fixed clock pair fits the composition budget.
Restart a table's clock before a batch would exceed
$n^{l+[.0001]}$ questions, and refresh before the combined
$n^{[.4957]}$ cap. A single finer batch fits half the table
allowance. Per type the prospective number of questions fits
$\tO(n^{1+d+3t})$ by the tick count times piece width, including
attempts abandoned at a restart. A forced simultaneous finer
tick has no nonempty piece. More explicitly, with counts divided
by their $n^{1-q}$ budgets, a maximum normalized count $M_0$
bounds the extra normalized counts by a constant times
\[
 M_0\big(n^{-d}+n^{d+3t-[.0001]}
                +n^{a+d+3t-[.4957]}\big).
\]
Here we sum descendant restarts over the fixed chain, charging
a skipped batch against the preceding filled half quota. All
three factors tend to zero, so the restart bounds absorb these
terms, also on any stopped prefix.

On a given copy two nonempty batches come from distinct parent
intervals. All columns in the earlier batch belong to the later
preceding generator span, including intervening explicit additions.
Remove the initial explicit space throughout. Decompose each batch
by exact orthogonal projection on the preceding span, using its
explicit directions and the old frame off them. The residuals have
mutually orthogonal ranges and bounded norm. The new questions
annihilate the anchor explicit directions. Before improving the
projection prescribe the normalized previous score projected into
the old frame, the anchor error, all preceding solve errors, old
derivative rows with their block restrictions, the coordinate axes
and their normalized restrictions to the preceding span, including
the privately rotated axes. Bounded basis changes convert these
tests to the rows of Lemma~\ref{lem:t08-prefix}. The tests may
depend on all earlier private entries since the projection coins
are fresh. They need only be specified in the analysis.
Thus Lemma~\ref{lem:t07-scalar-tape} applies to these residuals
and discarded parts, giving energy exponents $-W$ and
$a+[.0001]-[.501]-W$ respectively. The anchor answers on a new
piece $V$ estimate $V\T z_*(A)$ since substituting $z_A$ costs
at most $O(n^{-[.251]-[.004]})$ per entry by the anchor test.
Freeze these answers for the piece lifetime.

\begin{lemma}[Reconstruction]\label{lem:t08-recon}
At each slot, including a provisional endpoint, the reconstructed
point satisfies $\|z_i-z_*(i)\|\le n^{-[.002]}$ with arbitrary
polynomial confidence. Write $\Phi X_*=z_*(i)-z_i$ in the enlarged
frame. The variable error apart from the anchor saves $[.0029]$
in norm, also on the increments after separating their own
right-side errors. On prescribed old rows it saves $[.2506]$.
For each library the routed bias satisfies
\[
 \|(D_s-E_s^o\Phi)X_*\|_\infty\le n^{-[.5021]} .
\]
The same scalar bounds hold on the individual retained blocks
and error contributions with the sampling order below.
\end{lemma}

\begin{proof}
For adjacent ticks $i,l$ below the anchor let $q_-,q$ denote their
clocks and set $F_A=U_A$, $F_l=[F_i,V]$. Define the known shift
$L=(\Pi_l-\Pi_i)(z_A-z_i)$. Starting with
$\widehat z^\dagger(A)=z_A$, use the recursions
\begin{align*}
 z^\dagger(l)&=z^\dagger(i)+L+F_l r_l,\\
 \widehat z^\dagger(l)&=\widehat z^\dagger(i)+L+F_l\widehat r_l,
 &z_l&=\widehat z^\dagger(l)-\Pi_l z_A .
\end{align*}
Indeed the exact remaining difference is
\[
 F_l r_l=z_*(l)-(I-\Pi_l)z_*(i)
             +(\Pi_l-\Pi_i)(z_i-z_*(i)).
\]
It belongs to the growing span off $D_A$. The first difference
is $(I-\Pi_l)(y(l)-y(i))$ by nesting. Its norm is
$O(n^{q_-/2+t})$ by the preceding survivor test, so by induction
and conditioning of $F_l$ the same bound holds for $r_l$.

Put $G_l=F_l\T F_l$ and
$b_l=F_l\T(z^\dagger(l)-L-z^\dagger(i))$. In this local notation
$b_l$ is a vector. The first term is measured at $l$, the shift
uses explicit pairings, and the old prefix of the last term is
measured at $i$. For the new suffix use the frozen anchor answers
and estimate $V\T(\widehat z^\dagger(i)-z_A)$ by summing the
preceding shifts and movements. The shifts are explicit. At each
preceding solve of clock $p$ cache the functional of
$F\widehat r$ for its own frame $F$ and computed coefficients
$\widehat r$, with norm bound $O(n^{(p+d)/2+2t})$ by induction.
Apply the separate copies described above. The scalar errors save
$[.2511]$ per entry. Replacing the preceding nonanchor error
costs its norm times $O(n^{-[.251]})$ by the prescribed projection
test, since this error belongs to the preceding span.

Freeze the resulting $\widehat b_l=b_l+e_l$ before drawing the
derivative on $V$. The perturbation $e_l$ is supported on the
new suffix. Its entries save $[.251]$, and
\[
 \|e_l\|=O(n^{-[.251]+(q+d)/2+2t})\le n^{-[.003]}
\]
since $[.251]-b/2>[.003]$. For the inverse change use
$(G_l^{-1}-I)e_l=G_l^{-1}(I-G_l)e_l$. Only the birth cross
and new diagonal blocks act on $e_l$. Their saving is
$(W+q-a)/2-O(t)$ by Lemma~\ref{lem:t08-prefix}, including the
independent improvement. Thus the inverse change saves $[.254]$
by
\[
 (W-a)/2+[.251]-[.0001]>[.254].
\]
This estimate holds also on any restriction to earlier pieces.

Next draw the new derivative, including as a prescribed test the
entire true restriction of $G_l^{-1}e_l$ to $V$. The Gram, true
measurements and actual tape errors already determine it, whether
or not it can be computed. The fixed left scalar estimate on this
restriction saves
\[
 ([.5049]+q)/2+[.251]-(q+d)/2-2t>[.5021].
\]
On preceding pieces only the inverse change contributes, and on
future pieces this vector has zero coefficients. Draw also the
historical derivative estimates of Section~\ref{sec:t09} requiring
this order. Finally draw a fresh independent inverse series for
$\widehat r_l$ on the single argument $\widehat b_l$ at height
$W+q$. Prescribe the normalized derivative errors now present,
including the historical rows, coefficient conversions and
restrictions to each retained block.

To verify the induction write
\[
 \widehat r_l-r_l=e_l+(G_l^{-1}-I)e_l+\xi_l,\qquad
 \xi_l=\widehat r_l-G_l^{-1}\widehat b_l .
\]
The argument length has exponent at most $(q+d)/2+2t$.
The prescribed scalar second moment per draw therefore fits
$q+d+4t$ by the single-argument mixture. For a vector test sum
over at most $\tO(n^{a+2t})$ coordinates, or
$\tO(n^{b+2t})$ on increments. The size bounds and independent
telescoping of Section~\ref{sec:t05} give savings
$(W-d)/2-O(t)$, $(W-d-a)/2-O(t)$ and
$(W-d-b)/2-O(t)$ respectively. These exceed $[.251]$,
$[.003]$ and $[.003]$. In particular the asserted movement
bound used for caching follows. The shifts cancel when subtracting
the two recursions. Earlier errors are extended by zeros on new
coordinates. Thus adding the constantly many variable errors
gives both $[.0029]$ norm bounds and $[.2506]$ on old prescribed
rows, where the leading $e_l$ vanishes on the old prefix. The
anchor error contributes norm saving $[.004]$, giving the total
$[.002]$ after conversion to the enlarged frame.

On each derivative row the anchor part saves
$[.2523]+[.251]$ by the prescribed anchor solve. The old-row
variable contribution saves $[.2523]+[.2506]$, and the new-piece
perturbation was tested before the final series. These exceed
$[.5021]$, including the stated restrictions. Summing over the
chain proves the routed estimate.

\paragraph{Provisional endpoints.}
Before accepting the endpoint run the same recursion provisionally
through the crossing step. On the preceding survivors one step
changes the measured ratios in bounded norm. Survivors only
disappear, and enlarging the explicit space only decreases the
perpendicular norm up to the bounded conversion error. Hence the
preceding displacement bounds used above hold with constant slack
even at clock zero. To test a clock of exponent $p$ difference
the two reconstructed displacements $\Pi y+z$, project onto the
current explicit space by pairings and subtract the departed
squared measurements from its squared length. Add an independent
constant-distortion sign estimate of the squared perpendicular
length and subtract the known squared private coordinates.
By the isometry of Section~\ref{sec:t03} the perpendicular square
is bounded by the survivor square plus bounded private square and
negligible error. Thus constant slack suffices at $n^{p/2+t}$,
also allowing the two reconstruction errors. Test the refresh
measurement bound directly on the original measurements.
On crossing, restart affected clocks from coarse to fine before
further use and repeat with fresh samples for replaced pieces.
The provisional computation obeys all tape quotas and the same
conditional induction. The disjoint survivor motion bound of
Section~\ref{sec:t03} charges the restarts, so no assumption on
the success of the untested endpoint was used.
\end{proof}

\section{Rejected proposals and point histories}\label{sec:t09}

A point state uses one least-squares system. Each kind and position
of a signed probe uses a separate system initialized at installation.
We call a single use of a system with a fixed target a learner.
Retained observations will be evaluated again on later inputs.
Their errors can be shared over many uses, so we keep the offsets
of these errors even when the observation matrix changes.

\begin{lemma}[Correction by offsets]\label{lem:t09-learner}
Let $x_*$ be a polynomially bounded target in the coordinates of
one learner. Stack the observation rows into $D$, with labels
\[
 y=Dx_*+\sum_j B_j e_j.
\]
Here $B_j$ are known, $\sum_j\|B_j\|^2\le h^{O(1)}$ after grouping
disjoint blocks, and each unknown $e_j$ is fixed for its stated
lifetime. Include ridge rows $\sqrt\delta I$ of label zero, where
$\delta$ is a dyadic square of inverse polynomial size with
$\delta\|x_*\|^2\le1$. Given a rejected row $l$, the sign of
$l(x-x_*)$ and margin $|l(x-x_*)|\ge\gamma=n^{-10^{-7}u}$,
one can either insert the observation with leverage at least $3/2$
or decrease a nonnegative potential by $\Omega(\gamma^2/h^{O(1)})$.
The total credit required is the sum of squared error norms at
creation, including ridge and insertion errors.
\end{lemma}

\begin{proof}
Create $h_j=0$ with each error and propose
\[
 M=D\T D,\qquad x=M^{-1}D\T\left(y-\sum_j B_jh_j\right).
\]
Insert when $lM^{-1}l\T>2$, allowing either choice in
$[3/2,5/2]$. Keep the row to learner end, extend every old
$B_j$ by zero on that row and charge the entire label error to
a fresh identity block. On the other branch set $w=DM^{-1}l\T$.
Then $\|w\|^2=lM^{-1}l\T\le5/2$ and
\[
 l(x-x_*)=\sum_j w\T B_j(e_j-h_j).
\]
For the given sign $\sigma$ add $\sigma\gamma B_j\T w/C_*$
to each $h_j$, with $C_*$ a logarithmic power large enough that
$\sum_j\|B_j\T w\|^2\le C_*$. Expanding the change of
$\sum_j\|e_j-h_j\|^2$ gives at most
$-2\gamma^2/C_*+\gamma^2/C_*$. This proof also works with a smaller
specified margin for a test that only updates offsets when its
dual vector has the stated norm bound.

Within the learner leave the initial rows and their error maps
fixed. At startup one may change target, rows, labels and maps
while retaining both $e_j$ and $h_j$ of every continuing error.
Discarding a pair on expiry decreases the potential. The ridge
is a fresh error $-\sqrt\delta x_*$ of squared norm at most one.
No unknown error is needed in the computation. Recompute the
small systems from stored data, even cubically. The ridge and
polynomial count cap bound inverse norms and all offset magnitudes
polynomially. With the grids of Section~\ref{sec:t22} take the
leverage error below $1/2$ and the accumulated additive error in
the potential below one, using $2\|e_j-h_j\|\epsilon+\epsilon^2$
for an update perturbation of norm $\epsilon$.
\end{proof}

\paragraph{Observation units.}
In each case use the derivative of the affine scalar being checked,
divided by the same denominator as its label. Write $x(0)$ for
the point display at zero correction and current descent entries.
For an edge with difference vector $v$, common reference gap
$Z_{\rm ref}$ and tolerance $\tau$ equal to
$n^{-[5\cdot10^{-7}]}$ times the estimated distance, the label is
\[
 (Z_{\rm ref}-v\T x(0))/\tau.
\]
For inspections $D$ now denotes the positive inspection scale,
$v$ the inspected row of unit absolute mass, $\widehat Z$ the
estimated true pairing and $\widehat q$ the estimated proxy width.
Write $\widehat\ell_x,\widehat\ell_B$ for the separate estimated
point and signed probe losses in units of $D$, and $A_b(0)$ for
the signed perturbation pairing at zero correction with the same
entries. The respective labels are
\[
 \frac{\widehat Z+D\widehat\ell_x-v\T x(0)}{D+\widehat q},
 \qquad
 \frac{D\widehat\ell_B-A_b(0)}{D+\widehat q}.
\]
Indeed the zero-correction term moves to the other side of the
affine identity. At truth the point pairing is the physical
pairing plus the point loss times $D$ up to the routed bias, and
the probe pairing is its loss times $D$ up to its approximation
error. Sections~\ref{sec:t10} and~\ref{sec:t20} verify the bounded
label errors, signs and margins in these units. Section~\ref{sec:t19}
treats probe histories and internal path tests.

For reuse preserve the original denominator, the lift through the
block averages at birth, the selected terms, loads and all persistent
derivative entries. Evaluate the physical pairing on the new point
with this lift and subtract the old output map at the new
reconstruction, zero correction and true routed values. For a probe
subtract its corresponding zero-correction pairing from zero.
These are the ideal historical labels. For example, let $p$ be
the pulled-back point covector in its birth units, $P_{\rm ref}$
its scalar at refresh, $C_p$ its direct row and $\alpha_s$ its
routed loads, including the level multipliers. For an inspection
these loads are $\beta_s R_sv/(D+\widehat q)$, and for an edge
they are $\beta_s R_sv/\tau$, with all maps taken at birth.
For a current displacement $y$ let $y_D=\Pi y$. The scalar to
be supplied is
\[
 Y_p=P_{\rm ref}+p\T y-
 \left(P_{\rm ref}+p\T y_D+C_p z+
                     \sum_s\alpha_s\T E_s^o z\right).
\]
Thus the refresh reference cancels. If the physical estimate
has error $\epsilon_p$ and the routed scalars have errors
$\epsilon_s$, their net contribution to the label is
$\epsilon_p-\sum_s\epsilon_s$. This evaluation removes the
birth losses without requiring the old order to hold.

\subsection{Prefix tests and their determinant cost}

\begin{lemma}[Retention]\label{lem:t09-retention}
Use nested retention periods with exponents
$l_0=a>l_1>\cdots>l_J=[.008]$, including $b$, with gaps at most
$[.0002]$. The prefix rule below gives at most $\tO(n^{a+2t})$
simultaneous retained rows per level, total retention count of
exponent at most $1+[.00021]$ and insertion count of exponent
at most $1+[.0081]$. It allows the additional columns constructed
below with rank $O(Nn^{-[.00019]})$ per group of $N$ rows.
\end{lemma}

\begin{proof}
Use the common prefix through each period start from
Lemma~\ref{lem:t08-prefix}, including columns subsequently made
explicit. After the $b$ start use the actual appended pieces.
Include the duplicate columns described below in the corresponding
pieces. For an insertion try the prefixes in order. On prefix $j$
test leverage against the ridge and rows retained at levels
$1,\ldots,j$ only, all restricted to that prefix. Use threshold
$\theta_j=.01\cdot100^{j-J}$, passing above it with slack between
$\theta_j/2$ and $2\theta_j$. Assign to the first passing level
through the end of its current period. Count immediately every
previous such assignment in the learner. If none passes, drop the
row at learner end. In all cases keep the original insertion
unchanged throughout the learner.

Partition the columns into disjoint blocks between successive
retention boundaries, starting with the first prefix. Lock
\emph{every} such block present when a row is retained, until the
earlier of row and block expiry. Locking means preserving the exact
stored entries used for the test. Only the suffix below the last
boundary is initially free to change at the next startup.
Fill replacement pieces at birth for inherited rows and keep
their entries fixed during the piece lifetime. At each block
maintain separate lists by block period and retention level.
Append in order and merge two equal-size groups by binary carries,
leaving at most one of each size. Value groups require only the
row's own retention period and level. Process carries after the
learner's tests. Extra columns of a group are supported on that
group alone, enter at the corresponding block boundary at the
next startup, have zeros on subsequent additions and may be
removed at a merge. They are invisible to earlier prefixes.
At a coarser reset the affected finer blocks expire. Thus no
relabeling changes an entry used by a continuing prefix test.

For a row addition the determinant ratio is $1+lM^{-1}l\T$ by
factoring out $M^{1/2}$. At full insertion this is at least $5/2$.
Use the log determinant normalized by the determinant of the ridge.
On fixed columns its range is $O(h)$ times the width by polynomial
data and ridge bounds. Adding or deleting one column changes it
by $O(h)$, since the Schur complement is between the ridge and
a polynomial by minimizing the quadratic form over the retained
coordinates. The same bounds apply to either principal block and
to differences of the log determinants. Each row participates in
$O(h)$ carries per block, so all column changes due to groups
cost $O(n^{-[.00018]}h^2)$ per retention, allowing slack on
$[.00019]$ for rounding. At a period start columns already present
belong to its initial determinant. For the simultaneous bound,
induct on the levels. Earlier-level groups crossing the start
and their additions within this period have total size
$\tO(n^{a+2t})$ by the earlier simultaneous bounds and nesting.
The remaining column changes cost $o(1)$ per addition of this
level. Each such addition gains at least
$\log(1+\theta_j/2)>0$, a constant for the fixed program.
Absorbing the change cost gives the asserted simultaneous bound,
first up to a polynomial count cap. The same reasoning bounds the
live insertion width by a logarithmic factor times the full width.

For the total count let $N_j$ count rows assigned to level $j$,
and $G_j$ sum the log determinant gains from additions at levels
through $j$ on prefix $j$, starting each period with its inherited
rows. Use $G_0=0$. At level $J+1$ count all full insertions and
use the full learner determinant. For $j\le J$ the Schur complement
over the preceding prefix has ordinary width
$\tO(n^{l_{j-1}+2t})$ including duplicates, by growth since the
preceding start. At the full learner use $l_J$ for this bound.
The sum of its gains telescopes between column changes and costs
$O(h)$ times this width per period, plus the column change charges.
For the preceding principal block put additions assigned to earlier
levels first. Their gains sum to at most $G_{j-1}$ by persistence
and inverse monotonicity. Each other row failed the preceding
test when tried, and reordering only adds preceding-level rows
to its comparison matrix. Its gain there is at most
$2\theta_{j-1}$. This argument applies within each interval of
unchanged columns, paying for each change on both determinants.
At the full learner one can use all insertions for the last
upper bound. Thus, with $\theta_0=0$, for $j\le J$,
\[
 \log(1+\theta_j/2)N_j\le G_j\le
 G_{j-1}+2\theta_{j-1}N_j+
 \tO(n^{1+l_{j-1}-l_j+2t})+
 \tO\left(n^{-[.00018]}\sum_{i\le j}N_i\right).
\]
Here the periods include the growth and survivor restarts of
Section~\ref{sec:t08}. At $J+1$ replace the left coefficient by
$\log(5/2)$, use $l_{J+1}=0$ and charge changes only to retained
rows. Since $2\theta_{j-1}=.02\theta_j$ for $2\le j\le J$,
the threshold terms absorb, as does $2\theta_J$ at insertion.
The column change coefficient is $o(1)$ even with an exponent
allowance $10^{-7}u$. Induction through the fixed levels gives
the two claimed counts from gaps $[.0002]$ and the last width
$[.008]$.
\end{proof}

\subsection{Physical pairings and duplicate columns}

At retention apply the residual fit of Section~\ref{sec:t05}
after explicit removal to the lifted covector in its old units.
Write the result as $g+r$, with $g$ a stored generator combination
and $r$ the remaining covector. On the orthogonal complement of
all generators the proxy is identity, so the best residual is
bounded by the birth width before normalization. The constant
factor fit therefore gives bounded norm for $r$ in inspection
units, with an additional $O(n^{[5\cdot10^{-7}]})$ allowed for
an edge. Keep the original coefficients, including those of the
subtracted fit. Add the physical pairing at refresh separately.
The displacement pairing at slot $i$ equals
\[
 g\T y(i)+r\T\Pi_i(y(i)-z_A)+r\T z^\dagger(i).
\]
The first two terms use persistent generator measurements and
explicit pairings. Use the stored selected products of
Section~\ref{sec:t06} in the original averages throughout.

For the last term freeze the scalar pairing against $z_*(A)$
at retention or anchor renewal, pairing against $z_A$ by a fresh
energy sample of height exponent $W$. The anchor norm error and
the sampling error are bounded since the argument length fits
$a/2+t$ and $W>a$. For subsequent differences add the explicit
shifts exactly. On a solve of clock $l$ with frame $F_l$ and
Gram $G_l$, estimate $r\T F_lG_l^{-1}\widehat b_l$ at birth for
all inherited rows and at retention for an existing solve.
Use an independent single-argument series of height $W$, then
an independent sample of the image at height $[.502]$, increased
to $W$ for the single new residual at retention. Indeed for a
unit image $x$ and probabilities dominating a constant times
$x_i^2$, the second moment of $r_i x_i/p_i$ is $O(\|r\|^2)$.
Use scalar medians of independent repetitions. Apply the sampled
input map transposed to the single sampled argument first and
then pair with all original coefficient lists. This costs
$1+[.4954]$ for the latter operation and $1+[.50201]$ for the
$[.502]$ sample including pilots. The single argument at height
$W$ fits $1+W+O(t)$ by the same association.

The scalar error saves $.25-(l+d)/2$ by the length bound of
Lemma~\ref{lem:t08-recon}, with slack for the edge factor. Freeze
it through solve or row expiry. Thus besides a bounded charge per
retention the squared charge has exponent at most
\[
 1-l+a-.5+l+[.0001]=1+a-.5+[.0001],
\]
using the simultaneous bound and growth slack. The fixed anchor
scalar costs at most $1+a-b+O(t)$ in this accounting.

There remains the difference between the computed and true right
sides. Let $e_l=\widehat b_l-b_l$ as in Section~\ref{sec:t08}.
The measured scalar contains the extra term
$r\T F_lG_l^{-1}e_l$. The inverse-minus-identity part saves
$[.254]$ before the edge factor. For the leading term introduce
duplicate columns of the suffix piece $V$ with target the suffix
of $e_l$ and entries estimating $r\T V$. The sign is positive
because the measured physical scalar includes the computed right
side. Put zeros on live insertions. For all pieces already present
keep these zeros until replacement and assign the missing scalar
to a fixed error through the shorter lifetime. In particular
no tested prefix changes. Compute an independent estimate $a_l$
of $r\T V$ at retention on the single residual at height $W$.
Writing $e_{l,V}$ for the suffix of $e_l$, account for a zero
entry by the two fixed terms $a_l e_{l,V}$ and
$(r\T V-a_l)e_{l,V}$. Their unknown sum is exactly the missing
term. Neither requires access to $e_{l,V}$ in the algorithm.

At later births fill inherited duplicate entries at height
$[.502]+q$ for a piece of clock $q$. Sampling by piece energies
gives vector second moment $O(\|r\|^2 n^{q+d+2t})$ by canceling
the squared row length against its probability. Use independent
repetitions and select a vector within twice the error radius
of a majority. With a majority within the radius its error is at
most three times that radius, and constant success above $3/4$
per repetition suffices by the binomial tail. Thus the row savings
at birth and on the single existing piece are respectively $.25$
and $[.251]-(q+d)/2$, the latter exceeding $2t$. Compose the
thin sampled piece back through the input maps before applying
historical coefficients. The limiting product has sides
$(1,.5+q,q)$ and the final direct work fits $1+[.4954]+q$.
At retention the fixed scalar charge is bounded. At later births
the product with $e_l$ saves at least
$.25+[.251]-(q+d)/2-2t>.25$. The duplicate widths only double
the ordinary increment widths in Lemma~\ref{lem:t09-retention}.

\subsection{Routed values on aligned intervals}

\begin{lemma}[Routed histories]\label{lem:t09-routed}
For each level the historical routed value can be supplied with
a bounded frozen scalar error per retention and interval errors
of total squared norm of exponent at most $1+[.0093]$. The
reservations, including those for transpose actions below, have
total capacity exponent at most $1+[.001]$.
\end{lemma}

\begin{proof}
Write $E=E_s^o$ in the library coordinates and $U=U_{\rm rad}=
(1-(s-2d)_+)/2$. Let $\alpha$ denote one signed load in its
original units, incorporating the known level factors. The absolute
tests in inspection units give $M=\|\alpha\|_1\le\tO(n^{U+4t})$.
For physical edges flow gives the smaller bound
$\tO(n^{[5\cdot10^{-7}]})$. These bounds are hypotheses on
accepted inputs to the procedure, verified by
Lemma~\ref{lem:t04-flow} and Section~\ref{sec:t10}. Library rows
have bounded length up to logarithms and $\|E\|^2\le\tO(n^s)$.
For a compressed library first apply $Z\T$ to its inputs and
work with the corresponding edge rows in compressed coordinates.
At library creation round the active and ambient dimensions up
to powers of two $D\le L$, with $D=\tO(n^r)$ and $L\asymp n$,
allowing for the reserved axes. Place the active coordinates first
and pad by zeros. Draw independent coordinate signs, independently
of the private measurements. For the normalized Walsh matrices
in tensor order, $H_L=H_{L/D}\otimes H_D$. Thus for an active
column $x$ padded to $D$ and active sign diagonal $\Sigma$,
\[
 H_L(e_1\otimes\Sigma x)
   =\sqrt{D/L}\,\mathbf 1_{L/D}\otimes(H_D\Sigma x),
\]
where $e_1$ is the first coordinate vector of $\R^{L/D}$ and
$\mathbf 1_{L/D}$ is the all-ones vector. Store one scaled copy
per edge and read coordinate $j$ at index $1+((j-1)\bmod D)$.
The bank costs $\tO(nD)$ by the fast Walsh transform.

Put $H=[.50474]$, $k=\lceil n^H\rceil$. Use two independent
experiments at retention. First let $a_0$ be the raw approximation
to $Ez$ from Section~\ref{sec:t05}. Draw indices $I$ independently
with probability $|\alpha_I|/M$ and return
\[
 \alpha\T a_0+\frac1k\sum_{\nu=1}^k
 M\operatorname{sign}(\alpha_{I_\nu})
              ((Ez)_{I_\nu}-(a_0)_{I_\nu}).
\]
Zero mass always gives zero. This estimate is unbiased conditionally,
and the summands are bounded by $O(Mn^{-c})$ by the raw boxes.
The error is bounded with arbitrary polynomial confidence since
$c+[.2523]>.5$ and $H/2>[.2523]$. Freeze this error at the
retention slot. Sum the selected coefficients first and evaluate
on the single current input using stored split products, in work
of exponent $1+H$ up to logarithms.

Independently retain all entries exceeding $n^{U-H+5t}$ in
absolute value exactly. Their count fits $H$. For the remaining
mass $M'$ take the average of $k$ independent vectors
$M'\operatorname{sign}(\alpha_I)e_I$ drawn proportionally to
the remaining absolute entries. Add the heavy part and denote
the result by $\widetilde\alpha$. Store this row for all subsequent
changes. Let $R_i=(\alpha-\widetilde\alpha)\T E$ for retention
$i$. Conditional on the entire past its mean is zero and
\[
 \E R_i\T R_i\preceq
 \frac{M'}k\sum_{\text{light }j}|\alpha_j|E_{j,:}\T E_{j,:}.
\]
The trace and operator norm on the right have exponents at most
\[
 2U-[.50474]+O(t),\qquad
 2U-(1+.0094u)+s+O(t)<-[.009],
\]
respectively. The first bound sums row lengths, and the second
uses the light threshold, $2H=1+.00948u$ and $2U+s\le1+2d$.

One draw changes $\|R_i\|$ by at most
$\tO(n^{U-H+4t})$. The mean norm is bounded by the square root
of the trace. Expose successive draws and take the increments
of the conditional expectation of the norm. Each has conditional
mean zero and range at most the one-draw change, so its conditional
exponential moment at parameter $\theta$ is at most the exponential
of $\theta^2$ times the squared range divided by eight. Multiplying
and optimizing gives the root sum of squared ranges times $O(h)$
as a simultaneous deviation bound. Thus $\|R_i\|\le n^{[.24769]}$
since $.5-H/2<[.24769]$. By Lemma~\ref{lem:t01-walsh} each
fixed library row has maximum active transform entry
$\tO(D^{-1/2})$ before scaling, hence maximum ambient entry
$\tO(L^{-1/2})=\tO(n^{-1/2})$. The same conditional argument on
each coordinate, now centered at zero, gives maximum residual
entry $\tO(n^{[.24769]-1/2})$. This uses flattening of the library
before the load is selected, so the load may be adaptive.

\paragraph{Stack bound.}
Replace a row exceeding the norm bound by zero and pad by zeros
after an invalid input or the period end. Normalize the remaining
transposed rows by $n^{[.24769]}$ and denote a new one by $v$.
Then $\|v\|\le1$ and $\|\E[vv\T\mid\text{past}]\|\le n^{-[.504]}$
by the preceding operator estimate, since deletion only decreases
the second moment. For the preceding sum $B$ of outer products,
expand $\tr(B+vv\T)^p$ for a fixed positive integer $p$. A mixed
word containing $j$ old factors has trace a product of moments
$v\T B^{j_i}v$ with $\sum j_i=j$. It is at most $v\T B^j v$
by power means on the spectral measure of $v$ completed by mass
at zero, with the all-new word bounded by $\|v\|^2$. Thus the
conditional expected increment is at most
\[
 2^p n^{-[.504]}\sum_{j=0}^{p-1}\tr B^j.
\]
Induction from $\tr I=O(n)$ gives $\E\tr B^p=O_p(n)$ uniformly
through $n^{[.4952]}$ rows since $[.4952]<[.504]$. Markov with
$p$ large compared with the reciprocal of
$[.24777]-[.24769]$ bounds the unnormalized stack norm by
$n^{[.24777]}$ simultaneously on all periods and prefixes.
Subgroups satisfy the same bound by positive semidefinite order.
Restore the deleted rows on the high probability norm event.

\paragraph{Reservations.}
For a group of size $N_0$ reserve directions for its rows and a
quota of at least $N_0$ vector questions, renewing before overflow.
Use the same rule for the transpose of each piece of width $N_0$
below. Round exponents upward in steps $[.00001]$ through
$[.4952]$, padding for growth, rounding and both sides by at most
$[.00004]$ in the exponent. This fits since
$a+[.00004]+O(t)<[.4952]$. Use the actual row count in rank
bounds. At group formation apply Lemma~\ref{lem:t07-private-gram}
to the stack divided by its norm bound, using the reserved original
rows and subsequent vector inputs. The uniform Gram guarantee
implies vector error at most $n^{-.25-40u}$ on a unit argument
by duality against all unit combinations of normalized rows.
In particular we may use saving $[.2432]$. Form the sketch images
from the library coefficients and compose the noisy result with
the input maps as in Lemma~\ref{lem:t07-reservation}. This includes
the compressed systems. Each question then takes work exponent
$1+q$ up to padding on a group of exponent $q$.

Initial group reservations cost at most the retention count times
a logarithmic number of carries and the padding factor. Transpose
pieces at clock $p$ have total birth width
$\tO(n^{1-p+p+d+2t})$. Each renewal is paid by the preceding
quota of questions. There are logarithmically many active groups
and closing intervals per type per slot and constantly many
inverse terms at fixed program index. At ordinary map changes
keep the old randomness for open groups and update the compositions
on the changed factors. New groups use the then-current stream.
Thus the total reserved capacity, counting unused final quotas,
has exponent at most
$1+[.00021]+[.00004]+d+O(t)<1+[.001]$.
This gives the $1-l+O(u)$ stream and $1-\lambda+O(u)$ rotation
start counts of Lemma~\ref{lem:t07-reservation} before any
future answers are known.

\paragraph{Closing and reusing intervals.}
Reset the slot origin at each refresh or library start. At the
close of every nonempty aligned dyadic interval $[k,l)$ contained
in this lifetime use the current groups with still relevant rows
retained by $k$. Reserve before observing the answer and ignore
ineligible rows in a mixed group. For the known reconstruction
change use
\[
 z(l)-z(k)=-\Pi_l z(k)+v_{kl},\qquad
 v_{kl}=z(l)-(I-\Pi_l)z(k).
\]
Apply the explicit part using the stored split pairings and
the sparse part $\widetilde\alpha\T E$ on the remaining combined
input by its stored composition. These terms are exact up to
grid accuracy. Normalize $v_{kl}$ with independent constant-factor
norm pilots, allowing a negligible floor at zero, and query the
private residual stack on this input. Store a distinct error and
offset for this interval and group. On reuse restrict to the
surviving entries with their original identities, even after a
carry. These restrictions and permutations have norm at most one.

At time $i$ partition the interval $[j,i)$ since retention $j$
into maximal closed aligned intervals. It is empty for $j=i$.
There are at most two intervals per length since adjacent siblings
merge whenever their parent is contained. Add their answers to
the frozen estimate at $j$. Settle through the last available slot
at exit before releasing the library data. At a given length the
intervals are disjoint. By nesting, $v_{kl}$ differs from
$(I-\Pi_l)(y(l)-y(k))$ by two bounded endpoint errors.
The survivor inequality of Section~\ref{sec:t03} and
Lemma~\ref{lem:t02-motion} give total squared norm $\tO(n)$ at
this length, including private coordinates and endpoints. Only
logarithmically many stacks are used per type. Their errors have
norm at most $O(n^{[.24777]-[.2432]}\|v_{kl}\|)$ plus negligible
floors. Summing squares over lengths gives the assertion since
$2([.24777]-[.2432])<[.0093]$.
\end{proof}

\subsection{Historical derivatives and exits}

\begin{lemma}[Derivative discrepancies]\label{lem:t09-deriv}
The point labels admit the decomposition of
Lemma~\ref{lem:t09-learner} with the retention rule of
Lemma~\ref{lem:t09-retention}. The original display bias
$(D_s-E_s^o\Phi)X_*$ saves $[.5021]$ per coordinate.
Fresh historical derivative errors outside the separately
estimated locked actions save $[.245]$ per row. The squared
charge of the estimated actions has exponent at most
$1+[.00952]$. Including insertions, the point correction count
has exponent strictly below $1+[.00965]$.
\end{lemma}

\begin{proof}
In the common coordinates write $X_*=X_A+X'$ for the true minus
reconstructed correction, separating the anchor part by the
fixed map from $U_A$. For the original derivative table $D_s$
and library $E=E_s^o$, the display bias assertion is
Lemma~\ref{lem:t08-recon}. Indeed the ideal physical pairing minus
the old zero-correction display at true routed entries equals
the old derivative prediction plus
\[
 \Delta_\alpha X_*,\qquad
 \Delta_\alpha=\alpha\T(E\Phi-D_s)
\]
on this level, since direct terms are exact. We treat each of
the disjoint prefix blocks separately. The known level and
normalization factors are included in $\alpha$.

\paragraph{Estimation at retention.}
For $M=\|\alpha\|_1>0$ take $k=\lceil n^{[.502]}\rceil$
independent draws with probabilities $|\alpha_i|/M$. On the
specified block use the average
\[
 J_\alpha=\frac{M}{k}\sum_{\nu=1}^k
 \operatorname{sign}(\alpha_{I_\nu})
       (E_{I_\nu,:}\Phi-(D_s)_{I_\nu,:}).
\]
Use zero for $M=0$. Sum the sampled endpoint rows with their
signed weights first, and the approximate derivative rows with
exactly the same weights. For the exact sum use the table of
endpoint pairings against original inputs from Section~\ref{sec:t06}
before thin changes. Apply changes through their two factors
to this one row, then apply the generators and the basis
coefficients. Thus the sampled sum costs $1+[.502]$ for the
initial aggregation and at most $1+[.5032]$ for wider thin
changes. The correlation of the two occurrences of $I_\nu$
is what makes each summand a derivative error.

The mean is $\Delta_\alpha$. Its mean squared estimation error
is at most $M^2/k$ times the maximum squared derivative row
error. By $M\le\tO(n^{.5+4t})$ the norm saving is $[.003]$
on the old derivative, since
$[.2523]+[.251]-.5>[.003]$. Even with row saving $[.2506]$
it exceeds $[.001]$. Use the majority-in-norm rule above with
independent repetitions. On an existing variable error contribution,
each row of the derivative discrepancy $E\Phi-D_s$ restricted to
the specified block saves $[.5021]$ by Lemma~\ref{lem:t08-recon}.
Scalar Bernstein on the bounded summands therefore gives saving
$.25$ on the centered average, since
$[.5021]+[.251]-.5-4t>.25$. Require these scalar bounds on
every repetition before choosing by the norm rule.

On a locked block retain the original derivative and store
$J_\alpha$ separately. On an existing unlocked piece use the
corrected derivative $\alpha\T D_s+J_\alpha$ at the next
startup. The anchor discrepancy on a locked block is bounded
and fixed until anchor, block or row expiry by the prescribed
anchor estimate on each normalized original derivative row,
since $[.2523]+[.251]>.5+4t$. On corrected blocks use the
norm savings $[.004]$ and $[.001]$. Assign these scalars to
fixed offsets. For subsequent variable errors prescribe the
normalized historical estimation errors on all block restrictions
before each special series. Their scalar action saves at least
$[.2506]+[.001]$. On earlier pieces the inverse change from a
later right-side perturbation saves $[.254]$ even in norm.
The leading perturbation has no earlier coordinates.

\paragraph{Subsequent births.}
For an inherited row on a new piece $V$ of clock $q$ use the
sparse product $\widetilde\alpha\T EV$ plus a fresh estimate of
$R_iV$ in the coordinates of Lemma~\ref{lem:t09-routed}.
Fix the piece perturbation before this estimate and draw the
special solution series afterwards. Use the same compression,
padding and signed Walsh map on the piece, accessing sampled
rows through the transformed split maps of Section~\ref{sec:t05}.
The $L/D$ copies with scale $\sqrt{D/L}$ preserve the
compressed pairing.
Mix uniform coordinates and piece energies at height $W+q$.
For either distribution sample within one copy and choose the
copy uniformly, dividing the within-copy probability by $L/D$
for the ambient probability $p_j$. For a unit coefficient test $v$
the summand $(R_i)_j(Vv)_j/p_j$ has second moment
$\tO(n^{2[.24769]})$ by the Walsh entry bound and uniform mass.
Its magnitude is at most
$\tO(n^{[.24769]+(q+d)/2+O(t)})$ by the geometric mean of
the uniform and energy bounds. The row norm
saving exceeds $[.003]$ by summing over the coordinate directions
and using $2[.24769]+d+O(t)<[.4954]$ and
$(W-[.4954])/2>[.003]$.

For the suffix restriction of the true inverse image of the
perturbation the length fits $-[.251]+(q+d)/2+2t$. Scalar
Bernstein on this prescribed argument saves at least
\[
 W/2-[.24769]+[.251]-d-2t>[.2506]
\]
with room for pilot and growth losses. The magnitude term divided
by the sample size is smaller by the same estimates. This applies
on every repetition. Retain the result through piece expiry and
use the prescribed estimate for all later series errors. Combining
these cases with the physical remainders gives saving $[.245]$
per fresh row, including edge tolerance factors. In particular
a new piece never requires a scalar tail on an argument chosen
after its derivative sample.

\paragraph{Large locked groups.}
For an actual group of $N$ rows with $N\ge n^{[.008]}$, stack
the estimates $J_\alpha$ for this locked block into $J_0$.
The row norm is at most $\tO(n^{.5+4t-[.2523]})$ plus the
estimation error. Hence
\[
 \|J_0\|_F^2=O(N n^{[.49542]}).
\]
Put $T=n^{[.24781]}$. Split $J_0=J_{\rm bd}+Q_0 H_0$ with
$\|J_{\rm bd}\|\le2T$ and $Q_0$ having orthonormal columns.
Each extracted left direction with row norm at least a constant
times $T$ removes $\Omega(T^2)$ squared Frobenius mass. Thus
the rank is $O(N n^{-.00020u})$ since
\[
 2[.24781]-[.49542]=.00020u>[.00019].
\]
This proves the allowance used in Lemma~\ref{lem:t09-retention}.
Put $Q_0$ in the extra columns of the block, with target
$H_0 X'$ restricted to that block. This accounts for the
positive term in $\Delta_\alpha X'$ without estimating the
large singular values' action. New observations have zeros
on these columns.

Here is an implementation with slack. Form the left Gram of the
remaining matrix by projecting the initial left Gram off the
selected directions. For this positive semidefinite matrix $B$,
$(\tr B^k)^{1/k}$ lies between $\|B\|$ and $N^{1/k}\|B\|$.
Take $k$ a power of two of order $h^2$ and use repeated squaring.
Stop when the resulting upper estimate of the remaining singular
norm is at most $7T/4$, allowing additive error $T/8$ in this
test. Otherwise the norm exceeds a constant times $T$.
Scale $B$ by its trace-root bound and take $C h$ powers from
every coordinate axis by a matrix power. Some start has overlap
at least $1/\sqrt N$ with a top eigenvector. Its top component
after powering remains inverse polynomial since
$N^{1/k}=1+O(1/h)$. Components on eigenvalues below half the
top eigenvalue shrink relative to this component by at most
$\sqrt N\,2^{-Ch}$. Select a surviving normalized column with
largest measured Rayleigh quotient, discarding columns below an
inverse polynomial floor smaller than the guaranteed overlap.
It captures a constant fraction of the top squared singular
value. Reorthogonalize twice before appending. Indeed applying
$I-Q_0Q_0\T$ twice multiplies the old cross error by
$(I-Q_0\T Q_0)^2$ on the old coordinates. Rebuild from the
original Gram, so polynomially small local errors suffice even
after polynomially many steps. For trace-root scaling one can
first double a trial scale until the powered trace straddles one,
clipping above a polynomial threshold, then bisect on that range.
Monotonicity of the trace in the reciprocal scale gives the
stated slack. All powers at the final scale have polynomial norm.
Formation costs $O(N^2)$ times the block width and the iterations
cost $\tO(N^4)$ per group. Charging per member at each carry
costs at most $3[.4952]$ in the latter exponent, with
$3[.4952]+[.00021]<1.5$.

\paragraph{The bounded action.}
It remains to estimate $X'$ once per difference solve for use
with all bounded parts. For clock $l$ form an estimate of
\[
 d_l=F_l\T(F_l\widehat r_l)-\widehat b_l.
\]
On each piece apply the private transpose measurement of
Section~\ref{sec:t07} to the single combined image
$F_l\widehat r_l$. For $U_A$ apply the transposes of the
common pieces through $A$ first, then the transpose of the
fixed coefficient map. This avoids opening a width $a$ table
at each $b$ start. On the suffix use the actual pieces. Reserve
by piece width as in Lemma~\ref{lem:t09-routed}. The group
composition uses the split maps and the coefficients on the
piece side before acting on the single question. Each stack
of piece columns has bounded operator norm. The private Gram
bound on its span with the question therefore gives norm error
at most $O(n^{-.25-40u})$ times the image length by duality.
Including all pieces, padding and length normalization gives
saving $[.24318]-(l+d)/2-O(t)$ since the length fits
$(l+d)/2+2t$.

To recover the negative inverse action start at the estimated
$d_l$ and sum successive iterates of $I-G_l$, negating the sum.
For a current argument $v$ estimate $G_lv$ by the same transpose
procedure on $F_lv$, using separately reserved independent series
samples, allowing adaptive questions within a table. Each action
has error $O(n^{-[.24318]})\|v\|$ up to negligible floors.
By Lemma~\ref{lem:t08-prefix} the true contraction saves $[.003]$,
so the sampled iterates also contract. Use the series length of
Section~\ref{sec:t08}. Telescoping with the true powers on the
left bounds the propagated errors by the initial error times
a geometric sum plus the action error factor times
$O(\|d_l\|)\sum_{k\ge1}k\,O(n^{-[.003]})^{k-1}$.
Consequently the saving is $[.24315]-(l+d)/2-O(t)$.
Indeed
\[
 r_l-\widehat r_l=-G_l^{-1}d_l-G_l^{-1}e_l,
\]
and the second term, omitted in this estimate, saves
$[.2506]-(l+d)/2-O(t)$ by the private scalar estimate and
bounded inverse. Freeze the estimate and its unknown error
until this solve expires. Their signed sum with the fixed
basis conversions estimates $X'$.

Subtract the computed bounded action from the historical label.
Use the error of each solve estimate multiplied by $n^{[.24786]}$
as one error variable. Its map is the bounded part restricted
to the relevant block, composed with the known coefficient maps
and divided by $n^{[.24786]}$, with sign chosen for the residual.
The stack of these maps has bounded norm up to logarithms by
the split and the binary lists. A carry changes the maps at
startup without changing the solve error. Counting $1-l$ for
solve births and restoring the squared length gives total
squared charge of exponent at most
\[
 1+2([.24786]-[.24315])+[.0001]=1+[.00952].
\]

\paragraph{Small groups.}
Below $n^{[.008]}$ rows keep the original discrepancy on locked
blocks. The anchor term is fixed as above. On an earlier block
the variable error saves $[.2506]$ on prescribed unit rows, so
after the derivative norm and mass the saving is at least
$[.2523]+[.2506]-.5-4t>[.002]$. For an inverse change on
preceding pieces use $[.254]$ instead. On the perturbation's
own locked piece its scalar contribution was fixed before
retention by the derivative order of Section~\ref{sec:t08}.
Assign that bounded scalar once through the shorter lifetime,
using a zero multiplier when the group becomes large. Later
pieces have zero entries for this contribution. The remaining
fresh squared charge fits $1+[.008]-2[.002]$ since per type
only a logarithmic number of small groups are active.

\paragraph{Exits and total count.}
When a library expires within refresh, settle its interval data
and form exact old aggregates by Lemma~\ref{lem:t06-short-exit}.
Use the historical averages and selected products of
Lemma~\ref{lem:t06-pairings}. For the common columns use exact
products on these expiring levels, whose $s$ is at least
$[.0003]$. The product through width $a+2t$ has limiting bound
$\mathcal U(1,1,.5)=2$ at the $b$ clock, with the shorter
library charges of Section~\ref{sec:t06}. At creation within
an anchor compute exact products also on existing increments
before using new derivatives. At exit form the exact aggregate
on every locked increment while keeping its original derivative,
discrepancy estimates, groups and offsets until expiry. Use exact
historical products for subsequent values and new pieces, and
for surviving unlocked pieces as soon as they are mutable.
Retain any fixed correction until then. Settled motion errors
can be dropped when their answers are replaced by exact products.
The exact common products have zero anchor discrepancy. No exit
alone restarts an anchor.

All errors just constructed are fixed for their charged lifetimes.
At each startup restrictions, signed sums over the fixed levels
and the binary interval lists give the maps of
Lemma~\ref{lem:t09-learner}. Disjoint errors of one type can be
stacked, so the squared map norms sum to at most a logarithmic
power. Besides the insertion and retention counts, fixed charges
fit $1+a-b$ and fresh row errors fit $1+a-[.490]$ up to growth
slack, since $2[.245]=[.490]$. The other excesses over one are
at most
\[
 a-.5+[.0001],\quad [.0093],\quad [.00952],\quad
 [.008]-2[.002],\quad [.0081].
\]
Here $a-b=.00008u$ and $a-[.490]=.00503u$. The largest excess
$[.00952]$ leaves $.00013u$ before $[.00965]$, more than the
remaining growth terms and $2\cdot10^{-7}u$ for $\gamma^{-2}$.
Logarithmic amplification and the fixed number of levels fit
the strict gap. This proves the correction bound.
\end{proof}

\section{Orders, load tests and persistent lower supports}\label{sec:t10}

Fix one separation state. The partition, the metric and the true
block point $x_*$ stay fixed, although prefix queries can lower the
incumbent $\nu$. Write $F_{\mathrm{Lov}}$ for the Lov\'asz extension
of the shifted quotient at the current incumbent. Write
$\widetilde w=\omega$ for proxy width and put
$D_{il}=\widetilde w(e_i-e_l)$ for block
unit vectors $e_i,e_l$. We use the parameters of
Section~\ref{sec:t01}, in particular $Q=2n$, $h=\lceil\log_2 Q\rceil$,
$u=10^{-j}$ for the program index $j\ge6$, and $t=10^{-30}u$.
For each exact positive denominator $b_0$ in~\eqref{eq:t10-tests},
round its reciprocal upward to the least power of two $\gamma$
with $\gamma\ge 1/b_0$. Thus $1\le b_0\gamma<2$. Fix this
dyadic before comparing scores and use it both in the test and
in its attaining vector. Thus a raw score is
an exact linear form in oracle values once signs and the order have
been fixed. Comparisons clear the common denominators. Ratios with
positive mass are computed by the grid division of
Section~\ref{sec:t02} only after normalization is justified.

\subsection{The point used for ordering}

Let $J$ average over blocks, $A$ map the refresh coordinates to
physical displacements, $x_{\rm ref}$ be the refresh point, and $y$
the displacement in those coordinates. Write $\Pi$ for the explicit
projection, $y_D=\Pi y$, $z_*=(I-\Pi)y$, and $z$ for the reconstruction
of Section~\ref{sec:t08}. Let $\Phi$ be its correction frame, with
$\Phi X_*=z_*-z$. The routing identity of Lemma~\ref{lem:t04-flow}
is $JA=C+\sum_s\beta_s R_s\T E_s^o$, with level multiplier $\beta_s$,
ordinary library $E_s^o$, routing $R_s$, and direct map $C$. The sum
includes the branches of each level. Transfer an entire output by
zeroing its routing row and adding its exact contribution to $C$.
Use the selections at creation on historical arrays. We write the
identities for the represented maps, suppressing the inverse-polynomial
compression and grid errors as in Section~\ref{sec:t04}.

Let $e_s=E_s^o z$ and let $D_s$ be the derivative table for $E_s^o\Phi$.
The point variables $g_s$ lie in coordinate boxes of radius $n^{-c}$
about the raw estimates of $e_s$. These boxes contain $e_s$.
For a proposed coefficient vector $X$ define
\[
 x=Jx_{\rm ref}+JAy_D+C(z+\Phi X)
       +\sum_s\beta_s R_s\T(g_s+D_sX),\qquad
 \mathcal P=C\Phi+\sum_s\beta_s R_s\T D_s.
\]

\begin{lemma}[Display and order checks]\label{lem:t10-display}
With $\epsilon_s=(D_s-E_s^o\Phi)X_*$ one has
\begin{equation}\tag{D}\label{eq:t10-display}
 x-x_*=\mathcal P(X-X_*)+
        \sum_s\beta_s R_s\T(g_s-e_s+\epsilon_s).
\end{equation}
For $U_s=(1-(s-2d)_+)/2$, the errors satisfy
$\|\epsilon_s\|_\infty=o(n^{-U_s-10t})$. A list of $\tO(n)$
comparisons either gives a signed error of a proposed linear
functional or certifies
$|(x_i-x_l)-(x_{*i}-x_{*l})|=o(K^{-5})D_{il}$ on every pair,
uniformly over subsequent box choices at this proposal.
\end{lemma}

\begin{proof}
Substitute $y=y_D+z+\Phi X_*$ in the physical point and expand
$JA$ on its ordinary part. Adding and subtracting $D_sX_*$
gives~\eqref{eq:t10-display}. Lemma~\ref{lem:t09-deriv} gives
the routed bias saving $[.5021]>U_s+10t$. The floor in physical
width dominates the omitted grid errors.

Use the common linear reference of Lemma~\ref{lem:t05-common-fit}
and a common constant-distortion Euclidean sketch of $D$ of
dimension $k'=h^{O(1)}$. At each dyadic radius $b'$ from the
distance floor through the polynomial upper bound, use $h^2$
independent uniform grid shifts of side $4k'b'$. Sort by cell
and join every member to one representative. A pair of sketched
distance at most $b'$ is separated with probability at most
$\sum_a |\Delta_a|/(4k'b')\le1/4$, where $\Delta_a$ are its
coordinate differences. In a common cell both star edges have
length at most $4(k')^{3/2}b'$ in the sketch. Using the next
larger radius and a union bound gives simultaneous two-edge
paths of polylogarithmic stretch. Use the same construction
separately for the transformed distances $D'_{il}$, with their
private axes, when testing probes.

Put $\zeta=[5\cdot10^{-7}]$. On every changed proposal set the
boxes to their raw centers and compare each physical edge gap
with its reference, at tolerance $n^{-\zeta}$ times estimated
length. Reject above three quarters of tolerance. At $X_*$ the
discrepancy is less than one quarter by the reference saving
$[.00007]$, the bias bound, and
$\|R_s(e_i-e_l)\|_1\le h^{O(1)}D'_{il}\le h^{O(1)}D_{il}$
from flow. Thus the sign of a rejection gives a signed error
of at least half tolerance on the linear part, with the known
offset removed. Correct the corresponding learner and restart
the checks. After passage telescope the two edge errors and
add at most $2n^{-c}\sum_s|\beta_s|\|R_s(e_i-e_l)\|_1$
for arbitrary box motion. Since $\zeta>5t/10000$, this proves
the assertion. At the second center order by the reference alone.
\end{proof}

\subsection{Tests and their attaining directions}

For a nonzero raw greedy row $b$, write $V(b)$ for the maximum
of the following tests. Take the first on every level. For the
second partition the outputs by their dyadic weight $\lambda$,
order each class by decreasing $|(R_sb)_i|$ with fixed ties, and
let $I_m$ be its first $m$ indices. Use powers of two $m$ through
the class size and the applicable budget on $m\lambda^2$, taking
both tests where ranges overlap. The tests are
\begin{equation}\label{eq:t10-tests}
 \frac{\|R_sb\|_1}{n^{U_s+3t}},\qquad
 \frac{\sum_{i\in I_m}|(R_sb)_i|}
      {\lambda\sqrt m\,n^{p+3t}}.
\end{equation}
Each fraction denotes multiplication of the numerator by the
rounded reciprocal of the entire displayed denominator. This
increases the required response by at most a factor of two.
Section~\ref{sec:t11} specifies $p$ and the budgets. There are
no prefix tests in the middle. Let $a$ be the coefficient vector
of a maximizing test, namely the signs of its entries times
that same $\gamma$, zero elsewhere. With a common dyadic
$G_*\asymp n^t$, take $\phi=G_* R_s\T a$. Then
$b\T\phi=G_*V(b)$. Its gaps are $o(K^{-5})D_{il}$ by flow
and the $3t$ slack.

For a new winner of mass $\sigma=\|b\|_1>0$ and score $M_0$
defined below, start with
\begin{equation}\label{eq:t10-scale}
 D_0=\max\{M_0,Q^{-200}\sigma,V(b)\}.
\end{equation}
In particular the signed perturbation pairing is excluded.
At this raw scale test all middle levels by
Section~\ref{sec:t17}. In the diagonal metric there, of dual
norm $\|\cdot\|_*$, the required certificate for the extended
load $u_L$ (primary part $R_sb/D_0$, other entries zero) is
\[
 u_L=r'+\delta y',\quad \|r'\|_*\le2\delta,\quad
 y'\in\operatorname{conv}\{0,\pm a'/\theta_{a'}\},\qquad
 \delta=n^{-\eps},
\]
where $a'$ ranges over the homogeneous strip rows with tolerances
$\theta_{a'}$. Form the tested ratios directly against the
positive trial scale, clearing denominators in comparisons.
On failure double $D_0$ and repeat on all levels.
The mass floor and polynomial routing and metric bounds make
$y'=0$ sufficient after $O(h)$ doublings. If there was a doubling,
take the primary part $v'$ of the last separating label, zero on
transferred outputs in the pullback, and set
$\phi=n^{5\eps}R_s\T v'$. Its pairing is at least
$n^{5\eps}\delta D_0/16$ up to dyadic rounding, since separation
at half the final scale gives pairing at least $\delta/8$.
The label boxes and flow give the same physical gap bound.
Without doubling a guard can be installed only on an attaining
test with $V(b)=D_0$. Thus in either case $b\T\phi\gtrsim n^tD_0$.

The installation obligation, proved in Sections~\ref{sec:t11}--\ref{sec:t18},
is a polylogarithmic list of probe displays $B'$ such that every
checked proposal has $|B'_i-B'_l|=o(K^{-5})D_{il}$ and
\begin{equation}\label{eq:t10-coverage}
 |\phi_i-\phi_l|^2\le\sum_{B'}(B'_i-B'_l)^2.
\end{equation}
Count one column per sign pair. Pad by zeros to a common
$k_*\ge2$ and set $\delta_*=1/(k_*(k_*+1))$.

\begin{lemma}[Persistent guard]\label{lem:t10-guard}
Keep only the newest guard $(b_g,D_g,\phi,\{B'\})$, where
$b_g$ is a greedy row at installation and $D_g$ its final raw
scale. Require $b_g\T x_*\ge-D_g$ and $D_g\ge Q^{-200}\|b_g\|_1$.
There are $O(h)$ installations per state.
\end{lemma}

\begin{proof}
Initially there is no guard. Section~\ref{sec:t20} certifies
the lower bound at installation. It persists because $x_*$
is fixed. A guard remains a lower support
when $\nu$ falls. Indeed $b_g$ has zero sum and the upper bounds
on its subset sums only increase on proper nonempty subsets.
Multiply those bounds along any order by the nonnegative
successive gaps to get $F_{\mathrm{Lov}}(y)\ge b_g\T y$.

After all checks and strip repairs, if $b_g\T x<-3D_g$, use
$b=-b_g$, $D_0=D_g$ for feedback alone. Negate the stored
certificates and keep the original test data. This row can
neither be accepted nor install a guard. Otherwise query every
prefix of $x$ and, if guarded, of all $x\pm B'$ and of
$x-\delta_*\phi$. Update the incumbent on \emph{all} these
orders before computing any score. Maximize the extension at
$x$ and $x\pm B'$ only, excluding the auxiliary order. Write
$M_0$ for the maximum, $b$ for a maximizing greedy row and
$A_0^{\rm pert}=b\T B_{\rm win}$ for the pairing with the
signed winning perturbation, zero at $x$. Every queried
order has nonnegative score by the prefix formula. Also
$M_0=b\T x+A_0^{\rm pert}\ge b\T x-A_0^{\rm pert}$ by
comparison with the opposite order and the support inequality.

When guarded, Lemma~\ref{lem:t02-cone} and~\eqref{eq:t10-coverage}
give
\[
 M_0\ge\frac{F_{\mathrm{Lov}}(x+\delta_*\phi)+
                   F_{\mathrm{Lov}}(x-\delta_*\phi)}2
 \ge\frac{\delta_* b_g\T\phi-3D_g}{2}>2D_g.
\]
The first score in the numerator uses the stored support, the
second the auxiliary queries. The strict inequality holds since
$n^t$ dominates every fixed power of $h$. Consequently every
replacement more than doubles the scale by~\eqref{eq:t10-scale}.

Retain separately the first guard's row, mass $\sigma_1$, order
and incumbent $\nu_1$. Check every later queried proper prefix
$T$ for $f([T])-\nu_1>Q^{10}\sigma_1$. On success the slack
against the first row exceeds $4n^2\sigma_1$, whereas protected
sets have slack at most $\sigma_1$. Lemma~\ref{lem:t02-implications}
gives an arrow from inside $T$ to outside. In the absence of this
exit the incumbent falls by at most $\sigma_1$ by the first
support. All ordered vectors have range at most four by the
physical gap bounds and the cube constraint. Summing the
prefix values against successive gaps bounds every later score
by $Q^{14}\sigma_1$. Every guard followed by another winner
therefore has scale below this bound, and the first scale is at
least $Q^{-200}\sigma_1$. Geometric growth allows $O(h)$ such
guards and one last installation without a following winner.
\end{proof}

For an arrow $i\to l$ obtained across either order, the earlier
endpoint has no smaller displayed coordinate. Hence the true gap
is at least $-o(K^{-4})D_{il}$, also on auxiliary and signed
orders. Inspect the normalized arrow $(e_i-e_l)/2$ once afresh
by the width and score procedure of Section~\ref{sec:t05}.
Width scales by the same factor, so the proxy conversion gives
\textnormal{(B)} with $M=0$. There is at most one such additional
inspection per separation.

\begin{lemma}[Inspection units]\label{lem:t10-norm}
If a greedy row is zero, return the incumbent before normalization.
Otherwise, after all scale doublings put
\[
 v=b/\sigma,\quad D=D_0/\sigma,\quad u_s=R_sv/D,\quad
 Z=v\T x_*,\qquad P_v=v\T\mathcal P(X-X_*).
\]
For a new winner also put $M=M_0/\sigma$ and
$A_b=A_0^{\rm pert}/\sigma$. With
$\ell_x=\sum_s\beta_s u_s\T(g_s-e_s)$ one has
\begin{equation}\label{eq:t10-feedback}
 v\T x-Z=P_v+D\ell_x+o(K^{-10})D.
\end{equation}
Every quantity in this identity and the feedback tests uses the
same pre-update values.
\end{lemma}
\begin{proof}
A zero row bounds every shifted subset value below by zero, proving
optimality. For the absolute test $D_0\ge\gamma\|R_sb\|_1$
at every trial scale. Thus $\|u_s\|_1\le1/\gamma\le n^{U_s+3t}$,
as used in Section~\ref{sec:t17}. This holds also on negation
since routing is fixed. Middle certificates persist by symmetry
and ordinary prefix bounds persist on the stored classes. Pair
\eqref{eq:t10-display} with $v$. The remaining error divided by
$D$ is bounded by $\sum_s|\beta_s|\|u_s\|_1
\|\epsilon_s\|_\infty=o(K^{-10})$. Here the number of levels and
branches is fixed for the program and the mass floor absorbs
grid errors. This proves~\eqref{eq:t10-feedback}.
\end{proof}

\section{Ordinary descent and signed probes}\label{sec:t11}

Fix a level $s$ and suppress its subscript when unambiguous.
Write $r=1-(s-2d)_+$, $U=r/2$ and $\Delta=(S-s)/2$.
The middle consists of $[.252]\le s\le[.495025]$. Recall
the library and local clocks
\[
 q_s=\begin{cases}
 \min([.4952],[.4955]-s)&s<[.252],\\
 W-s&s\ge[.252],
 \end{cases}\qquad
 k=\begin{cases}
 \min(a,[.4952]-s)&s<1/6,\\
 q_s&s\ge1/6.
 \end{cases}
\]
Below it let $A=[.49585]$ denote the incidence budget exponent.
In formulas involving displacements we continue to denote the
physical map by $A$, distinguishing it by its argument.
Use
\[
 P_s=([.504990]-s)/2,\qquad
 \rho_0=[.504991]-s,\qquad s_0=[.00993].
\]
An output is one row of the edge library. Count its original
incidences before origin subtraction, with minimum one, and round
up to a power of four $d_i$. Thus $\sum_i d_i=\tO(n)$. Put
$\lambda_i^{\rm b}=2\sqrt{d_i}$ and
$\Lambda^{\rm b}=\operatorname{diag}(\lambda_i^{\rm b})$. By
Section~\ref{sec:t04}, on the full libraries
\[
 \|\Lambda^{\rm b} E^o\|_{\op}^2+
 \|\Lambda^{\rm b} E\|_{\op}^2=\tO(n^s).
\]
For a nonnegative squared surcharge $a_i$ retain weight
$\lambda_i^{\rm b}$ if $d_i+a_i\le4d_i$, and otherwise round
$d_i+a_i$ up to a power of four for $\lambda_i^2$. Thus on a
raise $\lambda_i^2=O(a_i)$. Within a state retain increases.
Apply the conservative transfer of Section~\ref{sec:t06} to the
resulting squares at exponent $1-A+[.00005]$, with the corresponding
budget $[.5035]$ in and above the middle. Compute the surcharges of
Sections~\ref{sec:t12} and~\ref{sec:t13} before this transfer.
The middle uses the separate diagonal normalization of
Section~\ref{sec:t17}.

\subsection{Displacements and weighted updates}

On every level retain the absolute test of~\eqref{eq:t10-tests}.
Below the middle use the prefix test through $m\lambda^2\le n^A$
with exponent
\[
 I=\begin{cases}P_s&s<[.0098],\\
                 {[.247515]}&s\ge[.0098].\end{cases}
\]
Here and below a scalar $I$ in an exponent denotes this test
parameter, whereas $I$ in an operator denotes the identity.
From $[.0098]$ up to the middle take also the prefix test at
\[
 s_0\le x=\log_n(m\lambda^2)\le S,\qquad
 p(x)=\max\{P_s,C-x/2\},\quad C=[.252487].
\]
Use both tests on the overlap. In this subsection $x$ denotes
the prefix exponent. Below $[.0098]$ omit no coordinates.
On the extra-test range omit the head through exponent
$x_H=\max\{s_0,2(C-P_s)\}$ in each sorted class. Above the
middle omit the entire load. In the middle replace these rules
by the strip procedure of Section~\ref{sec:t17}.

\begin{lemma}[Dyadic descent]\label{lem:t11-dyadic}
Take $\tau_s$ dyadically equivalent to $n^{-\rho_0}$. Outside
the middle there is a nonnegative potential whose decrease,
apart from openings, is at least
$2\beta_s u_s\T(g_s-E_s^o z)-o(K^{-10})$ per update. Before
division by $\tau_s$, base openings cost $\tO(n^{1+s})$ over
the motion schedule and raises cost
$O(n^{-2c}\sum_{\rm raised}\lambda_i^2)$ per state, using the
final raised weights.
\end{lemma}

\begin{proof}
Number the slots from zero in each intersection of a refresh
interval with a library lifetime. Keep the initial target as a
known constant, zero at refresh or evaluated at library creation.
For every aligned dyadic interval $[i,l)$ define a known shift
and a residual displacement by
\[
 d_{il}=-E^o\Pi_l z(i),\qquad v_{il}=z(l)-(I-\Pi_l)z(i),
\]
where $\Pi_l$ is the explicit projection at its close. Their
sum $d_{il}+E^o v_{il}$ is the exact change of target.
Store original coefficients at starts, pair with the current
explicit columns, solve in their Gram matrix and apply the cached
images to evaluate the shift to grid accuracy. This uses the
same split products as the raw estimates.

At slot $b$ decompose $[0,b)$ by the set bits of $b$, longest
first. Display the initial constant plus the shifts and one
variable of target $E^o v_{il}$ per interval. On increment retain
the common prefix with its learned values, delete the old suffix
and open the single new interval at zero. The potential sums
squared $\Lambda^{\rm b}$-norm errors of the variables divided by
$\tau_s$. Deletion removes a nonnegative summand. At fixed length
all intervals ever opened are disjoint. Lemma~\ref{lem:t03-projected},
using Lemma~\ref{lem:t02-motion} after removal of the final
explicit span, bounds the sum
of squared true displacements by $\tO(n)$. Replacing each endpoint
by its reconstruction adds $O(1)$ squared error per interval by
contraction and Section~\ref{sec:t08}. Summing over the
$O(h)$ lengths gives
\[
 \sum_{[i,l)}\|\Lambda^{\rm b}E^o v_{il}\|^2
 \le\tO(n^s)\sum_{[i,l)}\|v_{il}\|^2=\tO(n^{1+s}).
\]

Clamp the sum to its current raw box, dividing any displacement
equally among the open variables of that coordinate. This is
orthogonal projection onto a strip containing the target tuple,
since the individual squares have equal weight. On a used base
coordinate outside the head apply
\[
             -\tau_s\beta_s u_{si}/(\lambda_i^{\rm b})^2
\]
to \emph{each} variable and project again. At slot zero the
known target needs no update. Keep the base process on all
outputs, with zero gradient wherever unused. A raised coordinate
uses one variable for the whole target, initialized at raw at
state start, with update $-\tau_s\beta_s u_{si}/\lambda_i^2$
and the same box projection. If a weight rises within the state,
copy the current value after its update and use the new weight
thereafter. Discard the local variable at state end. Every new
square costs at most $4\lambda_i^2 n^{-2c}$ before step division.
Geometric growth pays for earlier raises, and reversion to base
has no opening cost.

Writing $\mathcal H$ for the omitted set, expansion of the
squares bounds the decrease below by
\[
 2\beta_s u_s\T(g_s-e_s)
 -O\left(|\beta_s|n^{-c}\sum_{i\in\mathcal H}|u_{si}|
       +h\tau_s\beta_s^2\sum_{i\notin\mathcal H}
                         u_{si}^2/\lambda_i^2\right).
\]
Indeed the linear terms add to the error of the sum, whereas
the quadratic cost occurs once per open interval. The sorting,
distributions and updates use $\tO(n)$ work.

In a sorted class let $\gamma$ be the upward-rounded reciprocal
of $\lambda\sqrt m\,n^{p+3t}$ used in both the prefix test
and its attaining vector. The first $m$ entries of the normalized
load have absolute sum at most $1/\gamma\le n^{p+3t}\lambda\sqrt m$.
Consequently entry $m$ divided in magnitude by $\lambda$ is
$O(n^{p+3t}/\sqrt m)$. Between powers of two use the preceding
bound doubled for mass, or the preceding last-entry bound
for magnitude. Changing the exponent $x$ by one dyadic step
changes $n^{p(x)}$ by at most $\sqrt2$. At the lower boundary
use the ordinary test through $s_0$ and the first extra test
thereafter, doubling the preceding bound in a gap. If the first
weight already exceeds the head cutoff, the head is empty.
Since $2(C-P_s)=s-[.000016]<S$, omitted mass has exponent at
most $\max(I+s_0/2,C)+4t<c$ on the extra-test range. Indeed
$I+s_0/2=[.252480]$ and $C=[.252487]$. Above the middle
$U\le(1-s)/2+d<c-4t$.

On the remaining tested ranks use $p=P_s$ and sum $1/m$.
At the last cutoff $X_c=A$ below $[.0098]$ and $X_c=S$
thereafter, multiply the last normalized magnitude by the
remaining normalized absolute mass, at most $n^{U+3t}/\lambda$.
The resulting squared exponent is at most
$P_s+U-X_c/2+6t$. If no rank fits the budget, square the
absolute bound divided by $\lambda$ instead, giving at most
$2U-X_c+6t$. Both suffice since
$2U\le1-s+2d$ and $[.504990]+X_c>1+2d$ for either cutoff.
A class ending earlier has no tail. Including all logarithms
gives squared exponent at most $2P_s+7t$, whereas
$\rho_0-2P_s=10^{-6}u$. This also works for a negated guard
with its stored head and classes, since increased weights can
only reduce the quadratic cost. Both errors are $o(K^{-10})$.
\end{proof}

\subsection{Probe coordinates and response}

Let $T$ be the compressed level map, $X_i=T\T A\T J\T e_i$,
$L_D$ the explicit projection in its augmented space, and $H$
a conditioned frame for the implicit span off $L_D$. Put
$L=L_D+\proj_H$, $Y_i=(I-L)X_i$, and use the transformed
distance $D'_{il}=\max(Q^{-300},\|Y_i-Y_l\|)$ on distinct
blocks, zero on the diagonal.
Keep the original points, the unprojected local inputs
$(I-L_0)X_i$ at local start $L_0$, and the normalized deviations
from every padded cell mean. Retain all subsequent generator
columns, including explicit additions and promotions. Write
$N_i=X_i/t_i$ for a good point with level divisor $t_i$.
When working off $L_0$ we use $a_i^0=(I-L_0)N_i$.
The squared operator norm of either stack of good rows is
$\tO(n^s)$, as is that of the normalized padded deviations.
These are the stack estimates of Section~\ref{sec:t04} and
their contractions. The ideal display on input $w$ has entries
$Y_i\T w$. Its pairing with a row $v$ is at most
$2\widetilde w(v)\|w\|$ in magnitude by the projected dual
bound of Section~\ref{sec:t03}.

\paragraph{Individual right lengths.}
Let $\Phi$ be the conditioned frame of all increments off
$L_0$, including those since made explicit. Its orthogonal
projector is $\Pi_\Phi=L-L_0$. For each good or bad right put
$x_l=(I-L_0)X_l$ and let $c_l^*$ be its least-squares
coefficient on $\Phi$. The unit for correlations is
$r_l=\|(I-\Pi_\Phi)x_l\|=\|Y_l\|$. Before applying any
pair-distance floor, use the individual origin fit of
Section~\ref{sec:t05} on each $x_l$. Remove the explicit
increment exactly, fit on $H$ and express the combined fitted
vector in $\Phi$. Choose the fit separately for each $l$ by
the median coefficient comparison among $O(h)$ independent
copies of Lemma~\ref{lem:t05-ladder}, and denote the resulting
coefficient in $\Phi$ by $c_l$. On the simultaneous good
event, conditioning gives
\[
 \|\Phi(c_l-c_l^*)\|=O(n^{-[.00009]}r_l)+O(Q^{-600}),\qquad
 \|x_l-\Phi c_l\|^2=r_l^2+\|\Phi(c_l-c_l^*)\|^2.
\]
Choose the grids of Section~\ref{sec:t22} to give this absolute
allowance also in the norm estimates. Let $\widehat r_l$ be
the length of a fresh sign sketch of the selected residual
with distortion below $1/200$.
Thus $|\widehat r_l-r_l|\le0.009r_l+O(Q^{-600})$ for large
$n$, giving one-percent accuracy down to constant multiples
of $Q^{-500}$. For the simultaneous tests apply the sign
rows by the adjoint in each copy, then read each selected
answer. Only logarithmically many copies are needed.
Freeze each selection and divisor before the independent
product sketches. For endpoint sums, differences and adjoints
keep the common linear fit of Lemma~\ref{lem:t05-common-fit}.

\paragraph{Compression, frame and floor signs.}
On the compressed axes, including the private axes, prepare
independent sign vectors times $n^{-U-t}$. Their dimension
is $\tO(n^{2U})$, so their norms are $\tO(n^{-t})$. Prepare
the endpoint, edge and split-map pairings in a stack of height
exponent $q_s+2t$ at library creation by the materialization
products of Section~\ref{sec:t03}. Apply the compression to
the right inputs first and use zero extension on private axes.
Keep changes factored and read only the rows consumed. This
preserves fresh signs conditional on the installation. Also
use independent block signs times $Q^{-240}$ as displays of
zero. They need no learner. Their pairings on unit-mass rows
are at most $Q^{-240}$, negligible against the mass floor
$Q^{-200}$ and the physical width floor $Q^{-153}$.

For a scalar response $Z=\sum_a \sigma_a z_a$ with independent
uniform signs, expansion gives $\E Z^2=\sum_a z_a^2$ and
$\E Z^4\le3(\E Z^2)^2$. If the second moment is positive,
Cauchy--Schwarz on $Z^2>\E Z^2/2$ gives probability at least
$1/12$. Use $O(h^2)$ independent repetitions for every family.
Scalar sign tails on every coordinate also bound a signed
vector's squared norm by $\tO(1)$ times the sum of its squared
column lengths. Condition on the inputs before each signing,
then union bound over pairs and installations. Thus some floor
sign covers every $D'_{il}\le Q^{-250}$ by flow, and on larger
pairs some frame sign has ideal gap
$\Omega(n^{-U-t}D'_{il})$. This suffices for absolute tests
by the $n^{-2t}$ factor in their attaining coefficients.

\paragraph{Incidence directions.}
For a requested prefix put $x=\log_n(m\lambda^2)$ and
$\theta=n^{-p-x/2}$ with $p=I$ or $p=p(x)$. The test direction
has coefficient $O(n^{-2t}\theta)$ per requested output.
There are $\tO(n^x)$ original incidences. For each incidence
at a good $i$ include the first direction $N_i$. For the second
direction use the current correlation
\[
 d_{il}=\frac{|N_i\T Y_l|}{\|Y_l\|},\qquad
 B=\begin{cases}
 U-I+[.000001]&s<[.252],\\
 \Delta+[.000001]&[.252]\le s\le[.495025].
 \end{cases}
\]
Ignore $t_i\le Q^{-300}$. Before division discard rights with
$\widehat r_l$ below half the cut $Q^{-350}$ on good rights
or $Q^{-500}$ on bad rights. This retains every right above
its cut and excludes zero lengths. For ordinary prefixes
list correlations above $n^{-B}$ with constant slack. Use the
smaller required saving $U-p-x/2$ with slack when this allows
a shorter list. Given a listed right, remove the explicit part
of $X_i-X_l$, subtract its common linear fit on $H$ and divide
by the estimated $D'_{il}$. Multiply by an upper estimate of
$d_{il}$. Before this multiplication the vector has bounded
norm by Lemma~\ref{lem:t05-common-fit}, and its projection
is $(Y_i-Y_l)/\widehat D'_{il}$. Use one term per distinct
right per incidence. Sign independently and scale by $\theta$.
On good rights the normalized stack is a projection of the
good stack rescaled by polylogarithms by survival. Thus each
squared row sum is $\tO(n^s)$. On bad rights use the squared
surcharge of Section~\ref{sec:t12}. The total squared cost
before scaling is $\tO(n^{x+s})$, giving input norm saving
$P=I-s/2$ for ordinary tests. Extra tests keep first directions
separate with saving $p(x)$ and price the other terms in
Section~\ref{sec:t13}.

To see the required response, fix a requested output $e$,
put $\delta_{il}=|R_{ei}-R_{el}|>0$, and put the larger
absolute incidence on the left. It is good since all touched
bad outputs were transferred. We have
$\delta_{il}\le h^{O(1)}\min(t_i,D'_{il})$ by incidence size
and flow. If $\theta\delta_{il}\le n^{-U}D'_{il}$ use the
frame. Otherwise
$t_i\ge h^{-O(1)}n^{p+x/2-U}D'_{il}$, hence $t_i>Q^{-300}$
outside the floor range. By survival $\|Y_i\|\ge h^{-O(1)}t_i$.
The first response is
\[
 N_i\T(Y_i-Y_l)=(\|Y_i\|^2-Y_i\T Y_l)/t_i.
\]
Either its magnitude is at least $\|Y_i\|^2/(2t_i)$ or
$|Y_i\T Y_l|\ge\|Y_i\|^2/2$. In the latter case
$\|Y_l\|\ge\|Y_i\|/2$ passes the length cut and
\[
 d_{il}\ge h^{-O(1)}\frac{t_i}{t_i+D'_{il}},\qquad
 d_{il}D'_{il}\ge h^{-O(1)}\delta_{il}.
\]
Thus the required correlation is listed and a second direction
has the desired response up to logarithms. It suffices to
include all candidates above the cutoff, without testing
failure by inspecting random signs. Each pair has only
polylogarithmically many incidences. With errors
$o(n^{-U-t})D'_{il}$ the slack $n^{-2t}$ therefore gives
\eqref{eq:t10-coverage} for ordinary tests.

\subsection{Affine implementation and references}

Since $H$ spans the implicit part of the increments off $L_0$,
write $H=\Phi T_H$ with $\|T_H\|_{\op}=O(1)$ by conditioning.
Keep one derivative table $M_\Phi$ for $E\Phi$, fixed on each
surviving block, and set $M_H=M_\Phi T_H$. On promotion apply
the new restriction in factors without resampling the table.
For a signed input $w$ put $w_0=(I-L_D)w$ and
$y_*=-(H\T H)^{-1}H\T w_0$. Fix the derivatives and reference
fits before the independent single-right series estimate
$\bar y$ of $y_*$. The routed target is $f'=E(w_0+H\bar y)$.
With $JAT=C_s+R_s\T E$, display for every learner proposal $X$
\begin{equation}\label{eq:t11-affine}
 B'(X,g')=C_s(w_0+H\bar y+\Phi X)+R_s\T(g'+M_\Phi X).
\end{equation}
At $X_*=T_H(y_*-\bar y)$ the direct argument is $w_0+Hy_*$
and $(M_\Phi-E\Phi)X_*=(M_H-EH)(y_*-\bar y)$. Use this same
linear part on the full frame in histories, both star tests
and frozen checks. Keep old entries on their original selection,
averages and routing through expiry, applying these same maps
to new columns for each retained observation.

Use the retention subdivision through
$[.008]$ and continue to $[.001]$ in gaps at most $[.0002]$,
with the last suffix of width exponent at most $[.0012]$.
Normalize each piece by Lemma~\ref{lem:t05-joint-norm}.
For derivatives use the fixed-left construction of
Section~\ref{sec:t05}. Flatten the prescribed library rows,
local points and normalized deviations by signed Walsh transforms
before adaptive right choices. Once the piece is fixed draw
fresh indices mixing uniform mass and its row energies. Multiply
sampled split maps into the piece before the sampled left rows.
Writing $w$ locally for the piece width exponent, we have
$w\le q+[.0012]$. At height exponent $W+q$,
with $q=0$ on the suffix, the row norm error saves
$(W+q-w)/2\ge[.2509]>[.2506]$ up to logarithms. For later
projected additions fix the normalized rows and the piece,
then use a fresh transform and fresh draws for these rows.
Bounded changes of coefficient coordinates preserve the saving.

For ordinary sums use independent height $W_d$ estimates of
$f'$ for $g'$, fixed for the learner. If $\|w\|=\tO(n^{-P})$,
the entry errors save $c+P$. The remaining bias at truth is
$(M_H-EH)(y_*-\bar y)$, saving $[.2506]+c+P$ by prescribing
the derivative errors in the series. For frame signs use the
exact cached pairings for $Ew_0$ and $H\T w_0$ including explicit
removal. By sign tails $\|H\T w_0\|=\tO(n^{-U-t+k/2+O(t)})$
with the growth allowance in the frame width. Use this smaller
right side for the series and sampled fitted addition.

On a path edge let $d_*$ denote the fully projected difference
and $d'$ its fine fitted residual after explicit removal.
Pair $d'$ with $w_0+H\bar y$. The difference from the ideal
gap is exactly
\[
             (d'-d_*)\T H(\bar y-y_*),
\]
since $d'-d_*$ lies in the span of $H$ and $d_*$ is orthogonal
to it. The common fit saves $[.00008]$ relative to $D'_{il}$
and the prescribed scalar saves $c$ times the right-side norm.
Sample the pairing at height $W_d$ by squared coordinates of
the combined vector with uniform mass, taking medians of
differences. For frame signs use cached unfitted pairings
and sample only the fitted term. The scalar error saves $c$
on the corresponding product of lengths. The necessary margins
are
\[
 c+I-s/2-U>[.000004],\qquad c-k/2>[.000004].
\]
Indeed $U\le0.5-s/2+d$ gives a first margin at least
$[.004985]-s/2-d$ below $[.0098]$ and $[.000005]-d$
thereafter, and $k\le a$. Thus both references and routed
errors at truth meet tolerances $n^{-U-\zeta}D'_{il}$ and
$n^{-\zeta}D_{il}$, where $\zeta=[5\cdot10^{-7}]$.
Check both star graphs as in Lemma~\ref{lem:t10-display},
rejecting above three quarters. Telescoping proves the lower
accuracy on transformed gaps and the physical upper bound
by ideal duality. For the sparse probes of Section~\ref{sec:t13}
use physical checks against zero at raw centers and restrict
tight transformed checks to their specified pairs.

To evaluate a sum, accumulate endpoint coefficients before
applying the common fit, including the negative endpoint
and the fitted subtractions. A scan of the request rectangle
suffices. For a reference pull the functional back through
the fit and the explicit projection first. Apply the sampled
vector to explicit and frame columns, then to the coefficients
of the common fit. Read split tables on sampled rows, applying the
two factors successively for a single vector. Restrict the
pairing tables to bad points, sparse extensions and transferred
outputs before applying $C_s$ to $\Phi$ or $w_0$. Use the
selection exponent $A_{\mathrm{sel}}$ of Section~\ref{sec:t06},
equal to $[.49585]$ below the middle and $[.5035]$ otherwise.
A dense read of selected rows on original inputs costs exponent
$1+A_{\mathrm{sel}}$. The selected products of
Lemma~\ref{lem:t06-pool} still have limiting shapes
$(.5,5/6,.5)$ and $(1,0.5,1/3)$ for $s\ge1/6$. For a factored
direct term retain the two products of Lemma~\ref{lem:t06-pairings}
at exponent $1+[.5032]$ per generator or retained observation.
The affine maps are retained, so evaluation of a changed
proposal costs $1+k+O(u)$ in exponent before the repeated
path tests of Section~\ref{sec:t19}.

\subsection{Current correlations on requested rectangles}

For the following calculations $N$ has rows $(a_i^0)\T$ fixed
at local start. Keep the entire fixed list through the interval
and restrict to survivors at use. A surviving good right is a
row of this list up to the factor $t_l/\|Y_l\|=\tO(1)$ after
projection. Use the same individual unfloored $\widehat r_l$
in this ratio for every term. The required accuracy is for
the signed numerator in these estimated units. Take absolute
values only after subtraction.

\begin{lemma}[Ordered Schur complements]\label{lem:t11-schur}
Below the middle, on good rights one can obtain the required
signed correlations for requested lefts with pointwise error
$o(n^{-B})$ for $x\le1/3$. For $x>1/3$ one can attain error
$o(n^{-(U-P_s-x/2)})$ whenever that cutoff is needed.
The limiting costs are $1.5+q$ at piece birth of clock $q$
and $1.5$ at use.
\end{lemma}

\begin{proof}
Let $\Phi$ be the frame prefix before a piece $V$, $G=\Phi\T\Phi$,
and $\Pi_\Phi=\Phi G^{-1}\Phi\T$, zero for the empty prefix.
Set
\[
 B_V=NV-N\Phi G^{-1}\Phi\T V,\qquad
 Q_V=V\T V-V\T\Phi G^{-1}\Phi\T V.
\]
The columns of $(I-\Pi_\Phi)V$ span the orthogonal increment
and have Gram $Q_V$. Hence subtract from $NN\T$ the sum
in prefix order of $B_VQ_V^{-1}B_V\T$. All prefixes are
conditioned by Lemma~\ref{lem:t05-joint-norm}. The old rows
$N\Phi G^{-1}$ are fixed before normalization of $V$, so their
cross with $\Phi\T V$ saves $[.2506]$ in row norm by that
lemma. The independent fixed-left sample of
Section~\ref{sec:t05} on the flattened rows of $N$ estimates
$NV$ with the same row saving as proved above. Thus this
derivative table alone approximates $B_V$ to that accuracy.

Here are the accuracy details for the small inverse. At birth
use fresh samples for every cross and every action in each
inverse expansion. In $G^{-1}=\sum_{a\ge0}(I-G)^a$ act first
on the right piece, including the current right energies,
the frame energies and uniform mass in the sampling law.
Include $V$ also at the final cross. Use height $W+q$, with
$q=0$ on the last suffix. The right images have bounded
operator norm and squared Frobenius exponent at most
$q+[.0012]$. The joint embedding error saves $[.003]$
since $(W-[.496])/2>[.003]$. On a prescribed pair of unit
arguments the per-draw second moment is
$\tO(n^{q+[.0012]})$ by the right energies, and the summand
has exponent at most $([.496]+q+[.0012])/2$ by both energies.
Bernstein gives saving $[.2506]$ since
$(W-[.0012])/2=[.2509]$ and the summand divided by the
height has still smaller exponent. This applies also to
$V\T V$. Telescope with true left factors and the already
sampled right factors, conditioning on the latter before
the next action. This proves both the operator and prescribed
bilinear estimates for $Q_V$.

The joint Gram estimate gives $\|I-Q_V\|_{\op}=O(n^{-[.003]})$
by the Schur formula. Expand $Q_V^{-1}$ by the same rule,
using independent realizations of the preceding construction
at each action. In both series take length at least
$\lceil10^5/u\rceil$, increasing it until the contraction
exponent times the length exceeds the desired grid precision
plus all polynomial norm losses. The geometric tail is then
negligible. Telescoping on the true $B_V$ rows gives the
same scalar saving. The resulting inverse is bounded, so
substitution of the derivative rows on both sides costs
$O(n^{-[.2506]})$ up to logarithms. Retain this one inverse
through expiration. Piece actions fit
$\mathcal U(1,.5+q,q)=1.5+q$ at the limit, including
the suffix by slicing.

For $x\le1/3$ restrict the local pairing table and the left
factor to the request before multiplying by the inverse,
then by all right rows. The products fit
$\mathcal U(1,0.5,1/3)=1.5$. The scalar saving exceeds
$B<[.2476]$, since below $[.0098]$ we have
$B\le0.25-[.002494]+d$, and thereafter
$B\le0.25-s/2+[.002486]+d$.
For $x>1/3$,
\[
 U-P_s-x/2\le0.25-[.002495]+d-1/6<.084,\qquad
 U-P_s-x/2<\Delta.
\]
The second inequality uses $s<[.252]$. For an ordinary
prefix the needed saving is $U-I-x/2$. If $I<P_s$,
then $P_s-I\le[.000080]$ since $s\ge[.0098]$,
so both strict comparisons hold for this saving as well.
Use the signed static lists of Section~\ref{sec:t13} with
zero off list, including on levels below $[.0098]$.
For the projection apply the small inverse to fresh independent
sign columns first and take inner products of the two sketched
factors at height $.256$. On bounded vectors a normalized
sign inner product is unbiased and has variance $O(n^{-.256})$
by the fourth moment calculation. Medians of independent
copies give saving $.127$ simultaneously. These products
fit $\mathcal U(1,0.5,.256)=1.5$. The losses in both branches
are smaller than the needed cutoffs by a power. Use constant
slack at those cutoffs.
\end{proof}

\begin{lemma}[Middle stream]\label{lem:t11-middle-stream}
In the middle, for the exceptional requests of
Section~\ref{sec:t13}, the signed estimates on good and bad
rights have error $o(n^{-B})$ in residual units. The dense
sketch height is $.256$ and its preparation clock is $.32$.
\end{lemma}

\begin{proof}
At clock $.32$ prepare independent dense Gaussian rows on the
common compressed maps in chunks covering the slot demand,
with logarithmic copies. The product fits
$\mathcal U(1,.75,.5765)<1.82$. At local start compose the
reserved rows with both factors of each intervening thin
change, including new endpoint blocks as additional columns
in the common coordinates. The bound
$\mathcal U(1,.3202,.2562+k)\le1.5+k$ holds at the limiting
endpoints $k=0,.25$ and between by tensor interpolation.
Advance by rows actually consumed, returning unread suffixes
on expiry. The cursor argument in Section~\ref{sec:t12}
applies also to this single stream. Use separate rows for
fits, crosses and final multiplication.

Use all eligible lefts against bad rights, then requested
lefts against good rights as in Section~\ref{sec:t13}.
For both rectangles use the whole added frame $\Phi$ and set
$X_{\cdot l}=x_l/\widehat r_l$, $(C_1)_{\cdot l}=c_l/\widehat r_l$
from the individual origin fits. The unfloored length estimate
and orthogonality above give $\|D_{\cdot l}\|\le2$ for
$D=X-\Phi C_1$ on every retained right. Moreover
$(I-\Pi_\Phi)D=(I-\Pi_\Phi)X$. Assemble $C_1$ by taking the
selected columns from each copy, using the same divisor on
both terms. Freeze these columns before sampling the products.
On sampled rows apply the frame to $C_1$
on the small side before subtracting. Thus the errors depend
on the residual lengths. Estimate $ND$ and $\Phi\T D$ by
fresh $.256$ sketches. The former saves $.127$ pointwise.
For each column of the latter append that residual to the
frame in the embedding estimate. The cross error saves
$.001$ in norm since $k\le[.2516]$ and $.256-k>.002$.
In particular the sampled columns stay bounded.

Use an independent Gram sample at height $.5+u$ for
$\Phi\T\Phi$. With $k=W-s$ and $2\Delta=S-s$, the saving
$(.5+u-k-O(d+t))/2$ exceeds $\Delta+[.00001]$.
Conditioning and the inverse difference identity give this
same saving for its inverse. Condition on that inverse and
the derivative estimates for $N\Phi$ before testing each
scalar of the sampled cross. The fixed left row is bounded,
so its scalar error saves $.127$, even though the cross
norm bound alone is weaker. Subtract this estimate of
$N\Phi(\Phi\T\Phi)^{-1}\Phi\T D$ from that of $ND$.
For the final wide multiplication sketch the bounded factors
again independently at $.256$, saving $.127>B$. The Gram
product fits $\mathcal U(1,0.5,.25)$ and the wide products
fit $\mathcal U(1,0.5,.256)$ at the limit. All sketches here
are applied to fixed arguments conditionally, and amplification
precedes the selection of signed winners.
\end{proof}

\section{Preliminary correlation rectangles}\label{sec:t12}

Fix $s<[.252]$ and put $m=[.4956]$. At local start fix the
matrix $N$ of normalized left rows off the starting span, with
bounded row lengths and $\|N\|_{\op}^2=\tO(n^s)$. Here and below
bounded lengths may include logarithmic factors. Let $\Phi$ be
the growing conditioned frame of subsequent additions, including
those made explicit, and let $\Pi_\Phi$ be its orthogonal
projector. The right endpoints are the bad columns of
Section~\ref{sec:t04}, at most $\tO(n^m)$ in number. For each
column $x_l$ off the starting span use the individual origin
fit $c_l$ of Section~\ref{sec:t05} and estimate
$r_l=\|(I-\Pi_\Phi)x_l\|$ before applying the pair-distance
floor. As in Section~\ref{sec:t11}, the fitted vector error is
$O(n^{-[.00009]}r_l)+O(Q^{-600})$. Test the unfloored
$\widehat r_l$ against $Q^{-500}/2$ before division. For each
retained right freeze the fit choice and divisor before any
independent product sketches and put $X_{\cdot l}=x_l/\widehat r_l$.
Store endpoints unscaled, including block averages. Apply the
current divisors only at the end of a cached linear calculation.
Thus no cache depends on a future residual length.

We construct a signed table $T$ and a nonnegative table $R$
such that for some $\kappa>B=U-I+[.000001]$,
\begin{equation}\label{eq:t12-goal}
 |T-N(I-\Pi_\Phi)X|\le R+O(n^{-\kappa})\1\1\T,\qquad
 \|R\|_F^2=\tO(n^{s+[.50490]}).
\end{equation}
The absolute value and inequality are entrywise. Here
$B<[.2476]$ and $B\le0.25-s/2+.01u$ by the two choices of $I$.
All probability assertions are simultaneous up to the first
invalid input, with arbitrary polynomial confidence for each
fixed program. We use fresh randomness conditional on the
columns on which an estimate is requested.

\subsection{A certified product and its schedule}

\begin{lemma}[Gaussian block product]\label{lem:t12-gaussian}
Let $Y$ have bounded columns and width exponent $z$, and let
$L$ be a fixed left factor in frame coordinates. With block
count exponent $1/3$ and total height exponent $b_G=1/3+10u$,
one can estimate $L\Phi\T Y$ with computable entrywise error
allowances of squared sum
$\tO(n^{z-b_G})\|L\|_F^2$. The final multiplication by $L$
is exact to grid accuracy. For the widths below the limiting
cost is $1.5$ at use and $1.5+l$ at a preparation of clock $l$.
\end{lemma}

\begin{proof}
Fix $L$ and the final columns of $Y$ before the pilots. In
residual units this includes the individual fit selections
and unfloored divisors. Pad and partition the ambient coordinates into
$\lceil n^{1/3}\rceil$ blocks of size $O(n^{2/3})$. Include
private diagonal terms exactly. On each block $a$ use independent
logarithmically many Gaussian pilot rows to estimate each column
energy within a factor two, taking a doubled estimate and
summing to obtain $E_a\ge\|Y_a\|_F^2$. The Gaussian squared
norm tail and a union bound give $E_a\le4\|Y_a\|_F^2$,
up to a negligible grid floor. Set
$b_a=1+\lceil n^{b_G-z}E_a\rceil$. The sum of these counts
is $\tO(n^{b_G})$. Conditional on the pilots use independent
standard Gaussian matrices $S_a$ of $b_a$ rows and compute
\[
        L\sum_a (S_a\Phi_a)\T S_aY_a/b_a.
\]
For a row $v$ of $L$ and right column $y$, a single product
of Gaussian linear forms with arguments $\Phi_a v\T,y_a$
has mean their inner product and variance
$\|\Phi_a v\T\|^2\|y_a\|^2+
\langle\Phi_a v\T,y_a\rangle^2$ by expansion. Independence
therefore bounds the sum of variances in that row by
\[
 2\sum_a\|\Phi_a v\T\|^2\|Y_a\|_F^2/b_a
       \le O(n^{z-b_G})\|\Phi v\T\|^2.
\]
Sum over $v$ and use conditioning of $\Phi$. For a factored
$Y=Y_1Y_2$ use the energies of the final columns and apply
$Y_2$ after the bottom product on every copy. No bound on
individual intermediate columns is needed.

To certify the errors keep the first estimate and generate
$O(h^2)$ independent copies with the same allocation. Each
scalar error has the law of $\sum_i \lambda_i(g_i^2-1)$
for independent standard normals $g_i$, by diagonalizing a
symmetric quadratic form. Its variance is $2\sum_i\lambda_i^2$.
For $|t'|\le1/(4\|\lambda\|_2)$ the logarithm of its moment
generating function is at most $O((t')^2\|\lambda\|_2^2)$
by expanding $-t'\lambda_i-\log(1-2t'\lambda_i)/2$.
Thus all copies have error at most $O(h^2)$ standard deviations.
The difference of two independent copies has twice the variance
and fourth moment at most a constant times its variance squared,
by expanding independent centered terms with finite fourth
moment. Cauchy--Schwarz above half its mean square gives constant
probability of exceeding one original standard deviation in
magnitude. Take a sufficiently large multiple of $h^2$ times
the maximum absolute difference on disjoint pairs. Simultaneously
these allowances dominate the errors and are at most logarithmic
factors times their standard deviations. A zero variance gives
zero error. This proves the asserted squared sum. One may couple
the Gaussian entries to grid values by truncating at $h^2$ and
rounding on the fine grid of Section~\ref{sec:t22}. The union
tail is negligible, and polynomially bounded factors make the
resulting additive errors negligible even after division by
the floors. Add the corresponding grid bound to the certificates.

Start the streams at clock $2/3$, subdividing to the inner
boundary $[.4955]$ in gaps at most $[.00005]$, with the
schedule cuts of Section~\ref{sec:t03}. In each block use
chunks of height exponent $l+11u$ at clock $l$. Generate a
chunk at first demand, composing it with the current block
maps. At a child borrow the next interval of rows from the
parent. For a map change $T_0\mapsto T_0+AB\T$ multiply the
rows by the block of $A$, then by $B\T$, retaining unchanged
values. A cursor advances only by actual consumption. Return
the unused suffix at expiration. Equivalently partition global
row indices into chunks anew at each node. A child chunk
meets at most two parent chunks, and descendant overhang is
at most the sum of chunk lengths on one path. Unused entries
are never inspected for decisions. Pilots have separate
streams. Thus even adaptive allocations expose independent rows.

A node pays one partial chunk per block plus total consumption
divided by chunk height. The latter is
$\tO(n^{l+b_G-l-11u})$ for its ordinary slots. Extra uses
are charged by their actual count times height, divided by
chunk length, summed over nodes at the clock. This includes
restarts by the use and growth caps of Section~\ref{sec:t03}.
At the limit the products satisfy
\[
 1/3+\mathcal U(1,l,l)\le1.5+l\qquad(.5\le l\le2/3).
\]
Indeed the excess over $1+l$ in $\mathcal U$ is $l^2/4$
at either endpoint, at most $1/9$. Tensor the endpoint
programs for intermediate clocks. This includes the first
block width $2/3$. Slice for the $O(u)$ changes in widths
and the last clock. Apply later corrections at consumption
on the concatenated rows by $\mathcal U(1,0.5,1/3)=1.5$.
The final dense product has one side of exponent at most
$1/3+O(u)$ in the applications below.
\end{proof}

\subsection{Narrow products}

Assemble $(C_1)_{\cdot l}=c_l/\widehat r_l$ from the individual
fits. For $Y=X-\Phi C_1$ the orthogonal decomposition of
Section~\ref{sec:t11} gives
\[
 \|Y_{\cdot l}\|^2=
 \frac{r_l^2+\|\Phi c_l-\Pi_\Phi x_l\|^2}{\widehat r_l^2}\le4.
\]
Indeed even at the cut $r_l=\Omega(Q^{-500})$ the grid
allowance is negligible. Since projection kills $\Phi C_1$,
the desired product is
$NY-N\Phi G^{-1}\Phi\T Y$, where $G=\Phi\T\Phi$.
The two narrow cases have the following bounds on output
width exponent $z$ and frame width exponent $f$.
\[
\begin{array}{c|cc}
 &z&f\\ \hline
 s\ge1/6 &\le m&\le1/3+.001u\\
 s<1/6\text{, outside the batches below}
       &\le1/3+[.0003]&\le a+[.00001].
\end{array}
\]
The frame bounds follow from $f\le k+[.00001]$ and the local
clocks. In the second case form the sampled residual directly
on the indicated width. Flatten the fixed left rows by signed
Walsh rotation, sample uniform coordinates at height $.5+u$
and apply the same samples to both terms of $Y$. For a bounded
right column the per-draw second moment against a flat left
row is $\tO(1)$, since ambient dimension times the largest
squared left coordinate is $\tO(1)$. Independent medians
therefore give any saving strictly below $(.5+u)/2$.
The restriction to the outside width makes these products
fit $\mathcal U(1,0.5,1/3)$ at the limit.

\paragraph{Interpolation on all coefficient rows.}
In the first case $z$ may be large. Use a sufficiently small
inverse-polynomial ridge $\delta$ and form a thin factor
\[
 Z=C_1\T(C_1C_1\T+\delta I)^{-1/2},\qquad S_1=ZZ\T.
\]
Equivalently the heavy and complementary projectors are the
orthogonal row projector of $[C_1,\sqrt\delta I]$ and its
orthogonal complement. Their compressions to the original
columns are $S_1$ and $I-S_1$. This distinction allows singular
coefficient arrays. By singular values $\|S_1\|_{\op}\le1$
and $\|C_1(I-S_1)\|_{\op}\le\sqrt\delta$. Thus
\[
 NY=NX(I-S_1)+N(YZ)Z\T-N\Phi C_1(I-S_1).
\]
The last term is negligible. Test column lengths of $YS_1$
by fresh one-percent norm sketches at threshold five.
On accepted columns the lengths are at most six. On the
rejected subset restrict $X$ and all rows of $C_1$ to those
columns and recompute the ridge with the same fits and divisors.
For $m'$ current columns, $\|YS_1\|_F^2\le\|Y\|_F^2\le4m'$,
whereas each rejection contributes at least $(5/1.01)^2$.
Thus fewer than half remain. Stop on the empty subset.

After the length tests draw a fresh uniform Walsh sample of
height $.5+u$ for the whole product in each repetition. Apply $Z$
first to sampled endpoint rows, compute the sampled frame
action on $C_1Z$, apply sampled left rows and finally $Z\T$.
Take medians only then. By linearity this is the estimator
for each bounded final column, even if $YZ$ has large columns.
Apply the two thin factors separately also on $NX$. All
products at use have the required thin side $f$.

For $NX$ prepare a cache at clock $.07$, cut also on local
restart. Include already bad endpoints and potential marks
whose projection on any tested normalized point or padded
deviation reaches one quarter of the lower marking threshold,
with constant slack. The stack trace bound
$\|S_0\Pi\|_F^2\le\|S_0\|_{\op}^2\operatorname{rank}\Pi$
for each such stack $S_0$ gives the same cap $m$ as for
marks. Use the pairing table, apply the two thin change
factors successively and average for mergers. The limiting
cost $\mathcal U(1,0.5,.5)=25/16$ leaves $3/400$ at $.07$.
For a surviving point outside the selection a new mark
requires projection at least an inverse logarithmic factor
on the orthogonal increment, by Pythagoras and the threshold
gap. Its rank is at most exponent $.07+O(u)$. The same trace
bound, counting new blocks separately, bounds the outside
width by $s+.07+O(u)<1/3$, with limiting room $1/75$.
Compute these columns at use. Include only changes through
local start in $NX$, accounting for later projections in
the fit.

\paragraph{Eliminating the inverse.}
Use $L$ from the ordinary derivative table for $N\Phi$.
For each piece $V$ of clock $q$ drop a row of its table if
its estimated length is below $n^{-[.249]}$, and otherwise
use twice that length as an upper bound. Lemma~\ref{lem:t11-schur}
and the derivative saving $[.2506]$ justify both rules.
The dropped cost on bounded right arguments is pointwise
with saving $[.249]>B$. The retained squared row lengths
sum to $\tO(n^{s+q+[.0012]})$ by the stack bound and the
piece rank, including the last suffix at $q=0$. Over the
whole frame $\|L\|_F^2=\tO(n^{s+f})$ by relative accuracy
on retained rows.

Compute $NY-L\Phi\T Y$ using Lemma~\ref{lem:t12-gaussian}
for the second term. Use independent pilots and product rows
on the bounded residuals $Y$, combining the two sampled terms
of $X-\Phi C_1$ before measuring energies or taking products.
Besides derivative errors the omitted term is
$N\Phi(I-G)G^{-1}\Phi\T Y$. Its final right arguments are
bounded. Decompose $I-G$ by new pieces. The preceding rows
times the old-to-new cross save $[.2506]$ pointwise by
prescription before normalization. For the transpose cross
and new diagonal discrepancy multiply the doubled row length
on $V$ by a constant times
$n^{-(W+q-f)/2+[.0002]}$, the joint embedding bound at its
birth. For dropped rows use the pointwise bound. Replicating
over the $n^z$ columns and adding the Gaussian certificates
gives squared exponents, after subtracting $s$, at most
\[
 z+f-W+[.0017],\qquad z+f-1/3-10u.
\]
Indeed the rank slack $[.0012]$ and twice $[.0002]$ fit
$[.0017]$. In the first case $z+f\le5/6-.0034u$ and in
the second $z+f\le5/6-.00466u$. Both displayed bounds
are strictly below $[.50490]$. This proves~\eqref{eq:t12-goal}
on the narrow populations.

\subsection{Batches of first inclusions}

For $s<1/6$ put $p=1/3-s$. Subdivide from $k$ down to $p$
in gaps at most $[.00005]$. At each boundary retain the union
of earlier potential marks and add the points passing the
current potential test. Use a strictly increasing sequence
of constant fractions between one quarter and one half of
the lower actual marking threshold. There are finitely many
for fixed $u$. Use derivative estimates with errors below
one tenth of the smallest gap. Include existing bad points,
mergers and new requesters at the appropriate boundary.
Keep a separate batch for each first inclusion, retaining old
columns even if later inactive. Freeze the union at $p$.

At the initial boundary the full cap $m$ satisfies
$m\le s+k+.001u$, also on the branch $k=a$. At a later
boundary $q$ a new projection mark uses at least an inverse
logarithmic fraction of its normalized length on the added
orthogonal span, by the gap and Pythagoras. The trace argument
on rank exponent at most $q+[.0002]$ bounds the new width
by $s+q+[.0002]\le[.4952]+[.0002]<m$. Mergers and new bad requesters are counted by growth (each requester
is counted by its bad endpoint identity, while fresh good
representatives stay solely in the selected-row computation of
Section~\ref{sec:t06} and contribute no right column here). Thus a batch has
width exponent
\[
                z\le\min(m,s+q+.001u).
\]
The same argument after $p$ bounds the outside width by
$s+p+[.0003]=1/3+[.0003]$, as used above.

Align the piece schedule with these clocks. At a $q$ boundary
consolidate trailing growth since the preceding such boundary
as a $q$ piece. Equivalently end a separate schedule there and
continue on finer clocks. Cut a batch interval whenever its
frame prefix changes. An oversized arrival closes the interval
before the affected use, paying for the arriving width at its
own clock. Consequently the prefix pieces at birth have clocks
at least $q$ up to one subdivision gap. Each cut is paid by
a boundary, a use cap or actual growth as in
Lemma~\ref{lem:t03-schedule}. There are only constantly many
simultaneous schedules for fixed $u$.

\begin{lemma}[Joint coordinates]\label{lem:t12-joint-basis}
Each batch admits a basis $Q$ of its unscaled endpoints and
the added frame, with old columns fixed under extension.
Here $Q$ denotes a matrix locally, and the integer $2n$ is
written explicitly in precision bounds. A single linear table
$\widehat L$ on these coordinates gives~\eqref{eq:t12-goal}
using limiting work $1.5+q$ at birth, $1.5+l$ on subsequent
pieces of clock $l$, and $1.5$ at use.
\end{lemma}

\begin{proof}
Give every input column a separate diagonal axis of length
$(2n)^{-C_0}$, including duplicate and explicit columns.
Choose $C_0$ larger than the polynomial norm and reciprocal
floor exponents plus the required precision. Indeed the
actual frame is conditioned, so the inverse difference identity
on its Gram bounds the change of its projector by a constant
times the padding norm. Multiplication by the scaled endpoint
norms still leaves negligible error. The augmented joint list
has full column rank with polynomial reciprocal singular values.
Include these axes exactly throughout. All coefficient changes
take place on the small side. The joint width exponent is at
most $f=\max(z,k)+.001u$.

\paragraph{The two birth orders.}
If $q\ge0.5-2s$, put the endpoints first. Form their Gram
from the unscaled columns in the common local coordinates,
and their product with $N$ from the pairing table through
the thin changes of width exponent $[.4954]$. Orthonormalize
using the padded Gram and make the same change in this product.
The limiting cost $\mathcal U(1,0.5,.5)$ fits since
$q\ge p\ge1/6$. Append the \emph{entire} frame prefix as
one piece of width $k+O(d+t)$.

If $q<.5-2s$, keep the ordinary prefix and its derivative
table unchanged, then append the endpoints as one piece.
By the alignment and ordinary joint normalization the old
Gram error saves at least $(W+q-k)/2-.0005u$.
In both orders append only frame pieces thereafter.
The joint width $f$ can exceed $[.496]$, so we give the
thin-action argument at the required dimensions. Write $b'$
for the height exponent and $w$ for the new width exponent.
At birth use $b'=.5+q+10u$ and $w\le s+q+.002u$ by the
choice of order. Later use $b'=.5+l+10u$ and
$w\le l+[.0012]$, including $l=0$ on the suffix.
In either case $w\le f\le0.5-.003u<b'$.

Keep the existing basis $D$ fixed and put $G_D=D\T D$.
In the preliminary ladder metric constructed below project
the new columns off $D$ and whiten the remainder to obtain
$V$. The sampled joint Gram is block diagonal with conditioned
blocks, so $[D,V]$ is well conditioned in the true metric
by the ladder embedding. Estimate $G_D^{-1}D\T V$ by sampling
the cross and using the series in $I-G_D$ of Section~\ref{sec:t05},
with fresh draws from right to left at every occurrence.
Omit this step for empty $D$.

For each action condition on the current thin right image
$Z_0$, initially $V$ and subsequently $D$ times the current
coefficients. Use Lemma~\ref{lem:t05-pilots} to mix uniform mass
with the row energies of $D,V,Z_0$, each divided by its column
count, omitting empty blocks. For $m'=\lceil n^{b'}\rceil$
draws at probabilities $\pi_i$, sum $D_i\T (Z_0)_i/(m'\pi_i)$
to estimate $D\T Z_0$. For the analysis apply these same
weights to the Gram of $[D,V,Z_0]$. Each summand has norm
$\tO(n^{f-b'})$ by the energy bounds. The variance sum has
the same bound since the
summands are positive and their expected sum is bounded.
Matrix Bernstein gives operator error $\tO(n^{(f-b')/2})$.
For a prescribed bounded row $a$ the unaveraged draw
$aD_i\T (Z_0)_i/\pi_i$ has second moment
$\tO(n^w)$ by cancelling $\|(Z_0)_i\|^2$
against $\pi_i$ and summing $|aD_i\T|^2$. The two energy
bounds give size $\tO(n^{(f+w)/2})$. Hence the row error is
\[
 \tO\bigl(n^{(w-b')/2}+n^{(f+w)/2-b'}\bigr)
 =\tO(n^{(w-b')/2}).
\]
The old Gram differs from identity by a negative power of
$n$ initially and inductively by the bounds below. The sampled
old iteration factors therefore contract by a power as well,
keeping the right images bounded. Truncate as in
Lemma~\ref{lem:t11-schur}. Telescope with exact left factors
and already sampled right factors, so each left test is fixed
before its draw. This gives the same operator and prescribed
row errors for the coefficient estimate $\widehat C$.

Put $V'=V-D\widehat C$ and independently estimate its Gram
at the same height using uniform mass and its row energies.
The exact Schur complement is bounded below by conditioning
of $[D,V]$, and the projection error adds a positive
semidefinite term to it. Thus the sampled inverse square
root is bounded. Multiplying $V'$ by it on the right gives
diagonal Gram error $\tO(n^{(f-b')/2})$. The old cross before
this multiplication is
$G_D(G_D^{-1}D\T V-\widehat C)$, so prescribing $aG_D$
gives the row bound even after normalization. The operator
bound on the cross and diagonal closes the induction by
block summation over the fixed number of pieces.
Apply the thin right coefficients before the sampled maps and the
transposed coefficients last, using original generators
and unscaled endpoints.

The limiting thin products have shapes
$(1,.5+q,.5-s)$ and $(1,.5+q,s+q)$ respectively. They cost
$1.5+q$. At $q=.5-2s$ both thin sides equal $.5-s$ and
$(1.5+q)(.5-s)\le0.5+q$. The difference of the right and
left sides increases with $q$ in the first order. In the
second order $(1.5+q)(s+q)-(.5+q)$ increases with $q$.
Later use $\mathcal U(1,.5+l,l)$. These comparisons include
the pilot actions by slicing.

\paragraph{Separate conditioning ladders.}
Use separate preliminary ladders from the point solves and
from other batches. On each regularization rung take the
orthogonal coefficient complement of the preceding component
in the previous rung's nearly isometric coordinates. Keep
old components and their distributions fixed, rescale the
diagonal regularizer axes together on halving, and use fresh
draws per descendant use. As in Lemma~\ref{lem:t05-ladder},
sample each component with its width times $n^{[.00021]}$
draws and use the reciprocal summed intensity including
uniform mass. The components have bounded joint condition
number by the block Gram estimate on the fixed number of
ancestors. Thus the summed energies dominate joint leverage,
giving summand bound $O(n^{-[.00021]})$ and saving
$[.00009]$ by Bernstein at each rung.

In the first order start this ladder with the whole raw
prefix off the endpoints. Its stacked rows cost
$\mathcal U(1,.5+q,k)$ and restriction to the explicit
endpoints costs at most $1+q$ at the limit. In the second
order take the endpoint complement on the existing ladder
with fresh rows over the $q$ interval. Those rows on the old
raw frame cost $\mathcal U(1,q+z,k)\le1.5+q$ at the limit.
Indeed replace $z$ by $s+q$ and $k$ by $.5-s$ and tensor
the programs at $(s,q)=(0,1/3),(0,.5),(1/6,1/6)$.
The respective costs are at most $11/6,2,5/3$.
Obtain old component rows on endpoints by restriction.
For later pieces retain the added component in the nested
ladder. The scheduled old samples on new raw columns and
new samples on all columns fit the two products of
Lemma~\ref{lem:t05-ladder}. Use separate draws for basis
construction and subsequent tests.

\paragraph{One linear table.}
At each birth estimate $N$ on the new basis columns by an
independent derivative sample at the normalization height.
For new width exponent $w$ mix right energies and uniform
mass in the flat Walsh coordinates of $N$. For a fixed left
row the per-draw vector second moment has exponent $w$ and
the summand norm exponent $w/2$, by flatness and the right
energies. For a prescribed old row against the new cross
use the row estimate just proved. At birth $w\le s+q+.002u$
in either order, since $.5-s\le s+q$ in the first.
Bernstein therefore gives both row savings at least
$J=.25-s/2+.1u$. Later $w\le l+[.0012]$ gives at least
$.25+.1u$. In both cases the linear Bernstein term suffices
since $f\le0.5-.003u$. The retained ordinary derivative
saves $[.2506]$. Concatenate the estimates without changing
old entries. Thus
\[
 \|\widehat L_i-N_i Q\|=O(n^{-\min(J,[.2506])})
\]
where $N_i$ here denotes row $i$ of $N$. Both savings exceed
$B$. For $G=Q\T Q-I$ the principal prefix through clock $l$
has norm at most $O(n^{-(.5+l-f)/2+.001u})$. Indeed each
new cross and diagonal has the joint embedding bound at its
own height, preceding clocks are larger, and the old prefix
in the second order has the stated ordinary bound. The
$10u$ excess on new pieces gives power accuracy also at
$l=0$. In particular $Q$ remains conditioned.

Let $P$ be the exact Euclidean projector in coefficient space
onto the coordinates of the frame columns. This table uses
$P$ directly, with no fitted coefficient substitution.
Old coordinates extend
by zeros. For an endpoint with scaled coordinates $x$ put
$y=(I-P)x$. Its norm is bounded since the true residual
is bounded and $Q$ is conditioned. At $p$ cache
$\widehat L(I-P_p)x_{\rm raw}$ for the whole unscaled batch
and the then current projector $P_p$, in limiting cost
$\mathcal U(1,0.5,.5)<1.5+p$. At use subtract
$\widehat L(P-P_p)x_{\rm raw}$ before dividing by the
length. Factor $P-P_p$ through an orthonormal basis of
its range of rank exponent at most $p+[.0002]$ and apply
the two thin factors separately. This fits
$\mathcal U(1,0.5,1/3)$ at the limit. Since both old inputs
and old projected inputs are zero extended, the result is
exactly $\widehat L y$ up to grid error. Only the final
difference must be bounded. Independent approximations to
the two products would lose this cancellation.

\paragraph{The change of metric.}
The true residual is $Q(y-v)$ where $Pv=v$. Orthogonality
in the true metric says $P(I+G)(y-v)=0$, or
\[
                 v=PG(y-v).
\]
Equivalently $v=(I+PGP)^{-1}PGy$, and $y-v$ is bounded.
The table error on $y$ was bounded above. It remains to
bound $u_iPG(y-v)$ for $u_i=N_i Q$, including the effect
of the inverse on the left.

Decompose $P$ into its birth projector and successive
orthogonal increments $\delta P_c$. Each is fixed at its
birth and supported through block $c$. For columns of a
later block $b$, summing the terms $c<b$ gives exactly
$u_iP_{<b}$ times the old-to-new cross of $G$. This true
bounded row was prescribed before drawing block $b$.
Its contribution saves $.25+.1u$ pointwise. On columns
through $c$ bound the term by $\|u_i\delta P_c\|$ times
the principal prefix norm and the bounded right length.

To compute the projected lengths form an orthonormal
coefficient basis $Z_c$ of each increment. Its image $QZ_c$
lies in the corresponding ordinary frame prefix, say
$QZ_c=\Phi_c T_c$ with $\|T_c\|_{\op}=O(1)$ by conditioning.
Multiply the ordinary derivative table by $T_c$ at birth.
This costs $\mathcal U(1,0.5,.5)$ initially and at most
$1+.5+l$ by direct products thereafter at the limit.
The row error saves $[.2506]$. Drop estimated lengths below
$n^{-[.249]}$ at pointwise cost and otherwise double them.
The retained squared lengths sum to at most a constant
times $\|N\|_{\op}^2\|QZ_c\|_F^2$, hence have exponent $s$
plus the rank exponent. The latter is at most $k+[.0001]$
initially and $l+[.0012]$ thereafter, independent of the
number of endpoint additions.

Replicate the doubled lengths times the corresponding
principal norm bounds over the batch. Squaring and subtracting
$s$ from the resulting exponents gives respectively
\[
 z+k+f-.5-q+.003u,\qquad z+f-.5+.004u.
\]
Use both caps on $z$. From $z\le s+q+.001u$ and
$k\le[.4952]-s$ we have $z+k\le0.5+q+.001u$.
From $z\le m$ and $k\le a$ we have $f\le0.5-.003u$.
Thus the first exponent is at most $.5+.001u$ and the
second at most $m+.001u$, both below $[.50490]$.
There are constantly many pieces and batches. Adding their
allowances proves~\eqref{eq:t12-goal}.
\end{proof}

\paragraph{Charging the preliminary list.}
Use the absolute signed estimate plus its allowance and the
pointwise error bound, with the constant divisor distortion
included. Retain an upper estimate when it reaches half the
required cutoff, using a further constant factor for rounding.
Every required entry is retained. Since $\kappa>B$, the
pointwise term on a retained entry is absorbed by a constant
fraction of its upper estimate. Thus each retained upper
estimate is bounded by a constant times true magnitude plus
allowance. True squared mass is $\tO(n^{s+m})$ by applying
the stack bound to each bounded residual. The total squared
upper mass is therefore $\tO(n^{s+[.50490]})$. Add the
\emph{undiscounted} squared sum at each left to every incident
output before transfers. Each left has only logarithmic
multiplicity. A request of exponent $x$ now pays at most
$\tO(n^x)$ for these terms, and the raised mass is strictly
below exponent $s+2c$ since $2c=[.50498]$. This gives the
transfer bound of Section~\ref{sec:t06} without any additional
transfer based on projected row length.

\section{Successive prices and free probe coordinates}\label{sec:t13}

Work on $[.0098]\le s\le[.495025]$. Below the middle this
section handles extra prefixes. In the middle it handles pairs
touching bad or additionally marked endpoints. The remaining
middle pairs use Sections~\ref{sec:t14}--\ref{sec:t18}.
Prices are squared costs assigned to individual incidences
before the winning test is known. All weights are fixed before
conservative transfer. A discount $R$ means that a cost $a$
adds $n^{-R}a$ to the squared weight.

\subsection{Requests and exceptional pairs}

Below the middle use the prefix exponent $x=\log_n(m\lambda^2)$
and individual coefficient $\alpha_e=n^{-p(x)-x/2}$ on each
requested output $e$. In the middle let $v_e$ be the primary
coordinates of a feasible homogeneous label. The conditions
used here, proved in Section~\ref{sec:t17}, are
\[
 |v_e|\le 2n^{-c},\qquad
 \sum_e w_e v_e^2\le 2n^{-\rho_0},
\]
where $w_e$ dominates the rounded incidence count $d_e$ and
all discounted charges on $e$. Request every nontransferred
output with $|v_e|\ge n^{-U-[.00000025]}$ and take
$\alpha_e=|v_e|$. In a dyadic bin $\alpha_e\asymp n^{-b_1}$
put $x=2b_1-\rho_0$. The total requested incidence count
in this bin is $\tO(n^x)$ by the metric bound. Since
$2U-\rho_0\le1+2d-[.504991]<[.495010]$, we have
$x<[.49502]$ including the cutoff slack. On every additional
middle family multiply the final signed sum once by
$n^{[.000002]}$. This dominates $n^{5\eps}$ and logarithmic
losses. Below the middle no such factor is used.

For a requested output compare its exact incidence difference
$\omega=|R_{s,ei}-R_{s,el}|$ with the current distance, placing
the larger absolute incidence on the left. The frame case is
\begin{equation}\label{eq:t13-frame}
 \alpha_e\omega\le
 \begin{cases}
 n^{-U}D'_{il}&\text{below the middle},\\
 n^{-U-[.00000025]}D'_{il}&\text{in the middle}.
 \end{cases}
\end{equation}
Smaller unrequested middle entries together cost at most
$\tO(n^{-U-[.00000025]})D'_{il}$ by flow. Use the floor
signs for $D'_{il}\le Q^{-250}$. Include $\alpha_e N_i$
for each requested incidence. For a larger distance, if
$|\|Y_i\|^2-Y_i\T Y_l|<\|Y_i\|^2/2$, the first-direction
calculation of Section~\ref{sec:t11} gives
$d_{il}D'_{il}\ge h^{-O(1)}\omega$ for
$d_{il}=|N_i\T Y_l|/\|Y_l\|$. Hence beyond the frame case
the needed current entries exceed $n^{-\Delta-2\eta}$,
where $\eta=10^{-9}u$. Indeed
\[
 U-p(x)-x/2\le U-C<\Delta-[.000001],\qquad
 U+[.00000025]-c<\Delta-[.000003].
\]
For the first inequality the margin before subtracting
$[.000001]$ is $.0000015u-d$, and for the second it is
$.00000425u-d$. These tests are sufficient conditions for
coverage. In implementing them retain all candidates with
constant slack at the relevant cutoffs. In particular an
ambiguous first response may always use the second direction.

The static list construction applies also below $[.0098]$
for the large requests of Lemma~\ref{lem:t11-schur}.
At local start list the signed static products
$(a_i^0)\T a_l^0$ on good points, with $a_i^0=(I-L_0)N_i$.
Write $D^0_{il}$ for their magnitudes. Both row and column
squared sums are $\tO(n^s)$. Use cutoff $n^{-\Delta-10\eta}$
and signed accuracy $n^{-\Delta-20\eta}$. For a direct
one-sided reading, hash columns into $n^{[.4953]}$ buckets
with independent signs. After removing the target sign,
the other terms have mean zero and variance
$\tO(n^{s-[.4953]})$ by pairwise cancellation, sufficient
since $s+2\Delta=S$. For each column-index bit form the
same sum restricted to bit one. In a bucket containing an
entry above cutoff, all noises are below one eighth of
cutoff with constant probability by Chebyshev and a union
bound over bits. Read a bit as one when the restricted
magnitude exceeds half the unrestricted magnitude. Repeat
independently $O(h^2)$ times and verify candidates by
medians on fresh signed tables, retaining readings above
three quarters of cutoff. The same variance bound suffices
at accuracy $n^{-\Delta-20\eta}$. This is the one-sided
case of Lemma~\ref{lem:t16-hashing}. The
scheduled two-sided and cached implementations for the
different local widths are given in Lemma~\ref{lem:t16-decoding}.
Bin by dyadic magnitude after verification, retaining signs
for the subtraction in Lemma~\ref{lem:t11-schur}. A missing
entry is zero in that subtraction with error at most the
static cutoff.

For bad rights below the middle use the preliminary scan of
Section~\ref{sec:t12}. In the middle run
Lemma~\ref{lem:t11-middle-stream} first on \emph{all} eligible
good lefts against all bad rights passing the length cut.
Do this before transfers and independently of any label or
request. Use the label-independent cutoff
$\tau=n^{-\Delta-[.000001]}$. Write $\widehat d$ for a signed
estimate and $e$ locally for a conservative error bound in
the same units. The power saving of the lemma allows
$e=\tau/h=o(\tau)$ for large $n$, giving
\[
 \left|\widehat d-\frac{N_i\T Y_l}{\widehat r_l}\right|\le e.
\]
Keep an entry if and only if $|\widehat d|+e\ge\tau/2$ and
use $2(|\widehat d|+e)$ as its upper estimate for $d_{il}$.
This allows for the divisor distortion. Every needed entry
survives since $n^{-\Delta-2\eta}/\tau$ grows by a power.
The preliminary scan costs exponent at most $1+[.5031]$
up to logarithms.

Only after pricing restrict the good-right rectangle to
requested lefts, using Lemmas~\ref{lem:t11-schur}
and~\ref{lem:t11-middle-stream} in their respective ranges.
On good pairs require both the current cutoff $n^{-\Delta-2\eta}$
and the cutoff from failure
of~\eqref{eq:t13-frame}, allowing logarithmic losses. More
precisely one can use a lower cutoff
$n^{-\min(\Delta+2\eta,Z_x)}$ with
\[
 Z_x=\begin{cases}
 U-p(x)-x/2+\eta &\text{below the middle},\\
 U+[.00000025]-b_1+\eta &\text{in the middle}.
 \end{cases}
\]
Use constant slack and discard a bin if even the largest
possible correlation cannot reach it. The signed errors are
smaller than these cutoffs by a power, also for $x>1/3$ by
the $.127$ and static bounds in Section~\ref{sec:t11}.
Length estimates affect only constant factors. During this
$\tO(n^{1+x})$ scan discard from the sparse lists every
candidate with one-percent estimate $\widehat D'_{il}<Q^{-250}/2$,
assigning it to the floor signs. There is no scan over all
good pairs at a state start.

\begin{lemma}[Individual prices]\label{lem:t13-prices}
The first price covers exceptional good pairs and also bad
rights in the middle. Its total squared charge is at most
$\tO(n^{s+[.5141]})$ before discount and
$\tO(n^{s+[.5044]})$ afterwards. Each subsequent price
adds at most $\tO(n^{s+[.5041]})$ after discount. The
undiscounted bad-right charge below the middle fits
$\tO(n^{s+[.50490]})$. First directions and the first
price admit the ordinary checks. Later prices admit the
sparse checks below.
\end{lemma}

\begin{proof}
Let $\Pi$ project onto the span added since local start,
including explicit additions. On each good point test its
normalized final padded deviations for projection length
at least $n^{-v}$, with constant slack. Use the original
cells and radius divisors throughout. Mark a point if any
test passes. Use nested marks by retaining earlier marks.
The derivative row saving $[.2506]$ gives the required
accuracy at every threshold below. In particular the
squared additive error is $O(n^{-[.501]})$. For each
deviation stack $S_0$, $\|S_0\Pi\|_F^2\le
\|S_0\|_{\op}^2\operatorname{rank}\Pi$. Thus a threshold
$v$ gives at most $\tO(n^{s+k+2v+O(d+t)})$ marks.
These additional marks have no effect on the extension
or on which endpoints are bad.

Start with severe threshold $v=[.0055]$ and discount
$R_1=[.0098]$. Assign to this price all good pairs touching
a severe mark, and all growing correlations. The latter
are entries on the required current list missing from the
static list or exceeding $n^\eta$ times their static
magnitude, with constant slack in the estimates. On
remaining pairs the static magnitude is at least
$n^{-\Delta-4\eta}$ for large $n$. To charge growth without
a new all-pairs computation, use survival to write
\[
 d_{il}\le h^{O(1)}
 \left(D^0_{il}+|(\Pi a_i^0)\T a_l^0|\right),\qquad
 \sum_l |(\Pi a_i^0)\T a_l^0|^2
        \le\tO(n^s)\|\Pi a_i^0\|^2.
\]
Indeed $Y_l=t_l(I-\Pi)a_l^0$ and $t_l/\|Y_l\|$ is
polylogarithmic on the eligible good rights. On growth
the second term alone suffices up to logarithms, including
missing static entries by the cutoff gap.

In the middle let $b_i$ be the sum of squared upper estimates
over just the retained bad rights at left $i$. Below the
middle set $b_i=0$, charging the bad rights once without
discount as in Section~\ref{sec:t12}. For the set $\mathcal M$
of severe marks charge each original left incidence at $i$
a sufficiently large logarithmic multiple of
\begin{equation}\label{eq:t13-charge}
 n^s\1_{\{i\in\mathcal M\}}+
 \sum_{l\in\mathcal M,\ {\rm listed}}(\widehat D^0_{il})^2+
 n^s\widehat p_i^2+b_i.
\end{equation}
Here $\widehat D^0$ is a constant-factor static upper estimate
and $\widehat p_i$ is an upper estimate for $\|\Pi a_i^0\|$
obtained by the derivative and the conditioned frame, with
$\widehat p_i^2=O(\|\Pi a_i^0\|^2+n^{-[.501]})$.
The first three terms cover the good pairs by the two
inequalities and the good squared row bound. On a retained
bad entry $2e=o(\tau)$ gives, for large $n$,
\[
 |\widehat d|+e\le |N_i\T Y_l|/\widehat r_l+2e
 \le |N_i\T Y_l|/\widehat r_l+(|\widehat d|+e)/2.
\]
Thus its upper estimate is $O(d_{il})$. For each such right
the good-left stack applied to $Y_l/r_l$ gives
$\sum_i d_{il}^2=\tO(n^s)$. Summing over the at most
$\tO(n^{[.5031]})$ bad rights and logarithmic incidence
multiplicities bounds the total contribution of $b_i$ by
$\tO(n^{s+[.5031]})$ before discount, uniformly in the
eventual label.

Sum~\eqref{eq:t13-charge} over left incidences. Each point
has polylogarithmic multiplicity. The first two terms cost
$\tO(n^s|\mathcal M|)$ by the column bound, and the third
costs $\tO(n^s(n^{k+s+O(d+t)}+n^{1-[.501]}))$ by trace.
Since $k+s\le W$ and $W+2[.0055]=[.514]$, the first
undiscounted exponent fits $s+[.5141]$. Subtraction of
$R_1$ leaves less than $s+[.5044]$.

Increase the threshold exponent successively by $[.003]$,
shortening the last step to stop at
\[
 v_{\rm end}=\begin{cases}
 s/2-[.004]&\text{below the middle},\\
 \Delta+[.0001]&\text{in the middle}.
 \end{cases}
\]
Skip the loop if the severe threshold already suffices.
At $v'$ assign each remaining pair touching a new mark
exactly once and discount by $R'=2v'-[.001]$. Use the
first two terms of~\eqref{eq:t13-charge} on these marks
and include the projected-row term to cover the current
correction. Equivalently one can bound the latter on
non-growing entries by $n^{2\eta}$ times the static square.
The exponent after discount is at most
$s+W+[.001]+O(d+t+\eta)<s+[.5041]$.
There are constantly many steps for fixed $u$. All sums
are computed by scans of the static lists, projection
tables and bad rectangle. Add the prices to the output
squares, in the middle to $w_e$ before its factor
$n^{\rho_0}$. This uses the actual incident charges even
when a request selects only part of the list.

For a price of discount $R$ a prefix or middle bin has
squared cost $\tO(n^{x+R})$ before its coefficient, since
the sum of its weights is $\tO(n^x)$. First directions
cost $\tO(n^x)$ by incidence count. Thus first directions
save at least $P_s-[.000002]$ in norm, using
$\rho_0/2\ge P_s$ in the middle. For bad and first-price
pairs use the fitted differences of Section~\ref{sec:t11}
weighted by the current upper correlation and $\alpha_e$.
Their saving is at least
\[
 P_s-R_1/2-[.000002]>\Delta+[.00007],
\]
since $P_s-\Delta=.0049805u$. As
$c+\Delta-U=.0000045u-d>[.000004]$, the ordinary
derivative, raw and reference checks apply.

For later prices the same squared calculation bounds the
input norm saving below by
\begin{equation}\label{eq:t13-saving}
          P_0=c-s/2-v'+[.001]/2-[.000004].
\end{equation}
It exceeds $c-s$ below the middle and $[.004]$ in the
middle by the stopping thresholds. On the remaining
unmarked pairs below the middle use the good squared row
sum, giving $P_0=P_s-s/2>0$. The preceding threshold $v$
on a step satisfies
\[
 v+c+P_0>U+[.0005],\qquad
 [.2506]+c+P_0>U+[.0005].
\]
For the first inequality subtract $U$ and use
$2c-.5-[.003]+[.001]/2-[.000004]-d
=.002476u-d$. On the remainder use $v\ge s/2-[.004]$
to get $.000985u-d$. The second inequality follows also
from $[.2506]+c-.5=.00309u$ and $P_0>0$.
These margins will control the substitution in the tight
checks.
\end{proof}

\subsection{Signing sparse lists}

\begin{lemma}[Sparse sums]\label{lem:t13-sparse-sum}
On a later price or the unmarked remainder below the middle,
one can sign the required directions with the norm savings
$P_0$ above. On every prescribed unit row the saving is at least
\begin{equation}\label{eq:t13-fixed}
 f=[.25248]-(S+s+[.00001]-h_0)_+/2,\qquad
 h_0=\begin{cases}.60&\text{below the middle},\\
                  {[.496]}&\text{in the middle}.
       \end{cases}
\end{equation}
The response holds after the current orthogonal projection.
The limiting work exponent per installation is at most $1.5$.
\end{lemma}

\begin{proof}
Bin current correlations at dyadic size $n^{-z}$, separately
by coefficient bin and price. The cutoffs give
$x+2z\le S+[.00001]$. Indeed below the middle use
$2U-2p(x)+2\eta\le1+2d-[.504990]+2\eta$,
and in the middle use
$2U-\rho_0+2[.00000025]+2\eta$. Both are below the stated
bound including dyadic rounding. The good squared row sum
bounds the number $M$ of terms by $\tO(n^{x+s+2z})$.
Thus the support exponent is at most $S+s+[.00001]$.
Apply the distance cut above even to extra candidates admitted
by slack, before forming any unit column. A discarded pair has
$D'_{il}<Q^{-250}$ and is covered by the floor signs. For a
retained pair the floor $Q^{-300}$ is inactive for large $n$.
Nesting of the projections gives
\[
 \|(I-L_0)(X_i-X_l)\|\ge\|Y_i-Y_l\|=D'_{il}
 \ge Q^{-250}/(2\cdot1.01).
\]
Deletion can only decrease the squared charge. Count $M$
after this cut and skip empty bins. Put the unit local differences
\[
 d_j=\frac{(I-L_0)(X_i-X_l)}{\|(I-L_0)(X_i-X_l)\|}
\]
in a matrix $D$ with $M$ columns.
The index $j$ here just enumerates columns. Use the upper
dyadic product $\alpha$ of the individual coefficient and
correlation sizes in this bin, including the extra middle
factor once. Rounding increases squared cost by a constant.
For the current residual projector $P=I-L$, survival gives
$\|Pd_j\|\ge h^{-O(1)}$ on the required pairs above the floor,
since the pre-final distance is at most logarithmic factors
times the final one.

We construct a signing matrix with squared Frobenius norm
$O(M)$ and squared operator norm $O(1+M/n^{h_0})$. Its
transpose applied to $Pd_j$ will have length at least a
constant times $\|Pd_j\|^2$ up to negligible error. Hence
the sign repetitions of Section~\ref{sec:t11}, multiplied
by $\alpha$, give the required gap up to logarithms after
restoring the local difference length. In particular the
norm bound uses $\alpha^2 M$ for the \emph{actual} list,
so the price proof applies unchanged.

Below the middle and through $s=.375$ in the middle,
partition the bin arbitrarily into batches of at most
$\lceil n^{h_0}\rceil$ columns. For each batch $D_b$ use
\[
             B_b=D_b(D_b\T D_b+\delta I)^{-1/2}
\]
with inverse-polynomial $\delta$ small compared with the
squared length floors. Its norm is at most one and its
squared Frobenius norm at most the batch size. By singular
values $\|(I-B_bB_b\T)d_j\|\le\sqrt\delta$ for its columns.
Pairing with $Pd_j$ and using $\|B_b\T d_j\|\le1$ proves
the response, even for an arbitrary further orthogonal
projection. Concatenating batches adds their squared
operator bounds. Form the batch Gram by four endpoint
reads per pair and the factored local subtractions on
the selected endpoints of Section~\ref{sec:t06}. Obtain the
local squared lengths from the unnormalized diagonal first.
Each reciprocal length is $O(Q^{250})$, so scaling a Gram
entry costs at most $O(Q^{500})$ in absolute error amplification
from that entry. Use Section~\ref{sec:t22} for the corresponding
precision in the reads, square roots and reciprocals. Apply the
small inverse square root to signs before expanding the
differences. The limiting cost of the square operations
including the thin subtractions is at most
$2.25(.60)+.15$ below the middle, and $2.25(.5)+.375$
through $.375$ in the middle. Both are $1.5$.

For $s>.375$ put $A=DD\T$ and $H=1+M/n^{h_0}$, a scalar
in this construction. Draw $b=\lceil n^{[.498]}\rceil$
uniform column indices independently with replacement and
form $A'=(M/b)\sum_{a=1}^b d_{j_a}d_{j_a}\T$. For a small
bin one may instead use $A'=A$. To analyze the sample
only, conjugate by $T=(A+HI)^{-1/2}$. Each positive
summand $X_a$ of $TA'T$ is bounded in norm by
$M/(bH)\le n^{-[.002]}$, and $\|\sum_a\E X_a\|\le1$.
Since $X_a^2\preceq n^{-[.002]}X_a$, the centered variance
norm is at most $n^{-[.002]}$. Lemma~\ref{lem:t01-bernstein}
gives $\|T(A'-A)T\|_{\op}<.1$ with arbitrary polynomial
confidence. In particular $.9A\preceq A'+.1HI$.

Use the smooth matrix and signing columns
\[
       B=A'(A'+HI)^{-1},\qquad
       \mathcal D=[\,\sqrt H B,\ (I-B)D\,].
\]
Indeed $\sqrt H B(d_j/\sqrt H)+(I-B)De_j=d_j$, so
each $d_j$ is a combination with coefficient norm at most
$\sqrt2$. Cauchy--Schwarz against $Pd_j$ proves the response.
On an eigenvalue $a\ge0$, $H(a/(a+H))^2\le a$, so the first
block has squared Frobenius norm at most $\tr A'=M$ and
squared operator norm at most $H$. The second has squared
Frobenius norm at most $M$ by contraction. Sandwiching the
preceding matrix inequality by $I-B$ gives
\[
 \|(I-B)A(I-B)\|_{\op}\le
 \frac{\sup_{a\ge0}aH^2/(a+H)^2+.1H}{.9}
 =\frac{(1/4+.1)H}{.9}.
\]
This proves both required size bounds without a spectral
cutoff. Form the sampled covariance by a padded square
product and solve the positive definite system of
Lemma~\ref{lem:t01-spd}. Its dimension has exponent
$r\le0.625+O(u)$, with $2.25(.625)<1.5$. Sum the signed
columns of $D$ before applying $I-B$, and apply $B$ only
to the other sign vector. The explicit differences and
these sums cost at most exponent $S+s+[.00002]+r$,
which fits $1.5$ at the limit. No dense matrix action on
all columns is required.

Finally, on a prescribed unit row the sign tail costs
$\tO(\alpha\sqrt{1+M/n^{h_0}})$. Below the middle
$p(x)+x/2\ge C$ and in the middle $b_1\ge c-o(1)$
by the label box. The logarithmic factors in the largest
correlation and the middle multiplier still leave saving
$[.25248]$ before the batch loss. This proves
\eqref{eq:t13-fixed}. For later use,
\[
                       [.2506]+f>U+[.001].
\]
With zero positive part the margin over $U$ is at least
$.00308u+s/2-d$. Otherwise it is at least
$.00308u+(h_0-S-[.00001])/2-d$, which suffices on both
branches. All row prescriptions precede the sign draws.
\end{proof}

\subsection{Free coordinates and tight gaps}

\begin{lemma}[Frozen and free targets]\label{lem:t13-free}
The sparse sums of Lemma~\ref{lem:t13-sparse-sum} admit
affine displays with physical upper gaps $o(K^{-5})D_{il}$
and transformed gap errors $o(n^{-U-t})D'_{il}$ on every
required pair of their lists. At the true correction the
only nonnegligible routed displacement in the normalized
pairing is the signed free-coordinate loss times $D$ of
Lemma~\ref{lem:t10-norm}. The opening cost in base squares
is $\tO(n^s)$ per installation, before step division.
\end{lemma}

\begin{proof}
Return to the frame notation $H$ of~\eqref{eq:t11-affine}.
For each signed input $w$ use $w_0=(I-L_D)w$,
$y_*=-(H\T H)^{-1}H\T w_0$, its special estimate $\bar y$,
and target $f'=E(w_0+H\bar y)$. With $H=\Phi T_H$ keep the
same block derivatives $M_\Phi$ and their restriction
$M_H=M_\Phi T_H$ as in Section~\ref{sec:t11}. For every
proposal $X$ in the frame of all increments display
\[
 C_s(w_0+H\bar y+\Phi X)+R_s\T(g'+M_\Phi X).
\]
Use this linear part for the frozen and physical checks
through promotions, retaining historical entries on their
original selections through expiry. Use the same routing
and transfers throughout the state.
Take one common raw estimate of $f'$ at height $W_d$ on all
coordinates with error $\tO(n^{-c-P_0})$. Retain this
estimate separately for strips and physical checks, even
where a more accurate frozen value is used for display.
A free coordinate has target $f'_e$ and can move within
$n^{-c}$ of raw. A frozen coordinate displays the accurate
estimate constructed below. Keep the same mathematical
target $f'_e$ for its strip. Include both endpoints of
every required pair in the frozen support and freeze all
outputs incident to either endpoint. Include each requested
left's own eligible unmarked pairs even when another
direction supplies their response. Use the cutoff scan of
\eqref{eq:t13-frame} with slack, so the same squared row
bound gives support exponent $S+s+[.00001]$ including
multiplicity. No free coordinate enters these gap checks.

For a pair of a later price neither endpoint had a preceding
mark. On the unmarked remainder use the final threshold.
Let $v$ denote the corresponding threshold exponent and put
$d_0=(I-L_D)(X_i-X_l)$. Take a common padded cell at the
first dyadic radius above the pre-final distance. Subtract
its mean from both endpoints. Each normalized deviation
has projection at most $O(n^{-v})$ onto the added span,
and its divisor is at most logarithmic factors times
$D'_{il}$ by survival. Since the implicit span is in the
added space off the explicit projection, this proves
\[
       \|H\T d_0\|\le\tO(n^{-v})D'_{il},\qquad
       \|d_0\|\le\tO(1)D'_{il}.
\]
For the second bound one can also use contraction from
the pre-final distance. These statements apply to every
eligible pair before choosing the winning repetition.

Compute $w_0$, $Ew_0$ on the frozen support and $d_0\T w_0$
on these pairs in compressed coordinates. Accumulate signed
coefficients first, pull any common fitted subtractions
back through the linear fit, and use the cached explicit
pairings for the projection. The support plus ambient
exponent is at most $S+s+[.00002]+r$, as above. For the
fitted part use derivatives on $E$ and on the two padded
deviations with row saving $[.2506]$ in the corresponding
units. Prepare their error rows before signing. For any
such row $a$, the functional
\[
 a y_*=-a(H\T H)^{-1}H\T(I-L_D)w
\]
has coefficient norm $O(\|a\|)$ by conditioning.
Lemma~\ref{lem:t13-sparse-sum} on these prescribed rows
therefore gives saving $[.2506]+f>U+[.001]$ for the true
fitted contribution's estimation error. Prescribe the same
rows before the independent special series. Their errors
on $\bar y-y_*$ save $[.2506]+c+P_0$. Thus the frozen
values approximate $f'$ to $\tO(n^{-U-[.000003]})$ or
better. If the original raw guarantee is tighter, use that
value. This also puts the frozen values in the raw boxes.

Use $d_0\T(w_0+H\bar y)$ estimated by the same operations
as the reference on the selected pair. Substitution for
$y_*$ costs $|d_0\T H(\bar y-y_*)|$, with saving
$v+c+P_0>U+[.0005]$ relative to $D'_{il}$ by prescribing
$H\T d_0$. At $X_*=T_H(y_*-\bar y)$ the affine bias on all
outputs is $(M_\Phi-E\Phi)X_*=(M_H-EH)(y_*-\bar y)$, with
saving $[.2506]+c+P_0$.
Flow converts the frozen and derivative errors to gap units.
Check the displayed endpoints against the references at
$n^{-U-[5\cdot10^{-7}]}D'_{il}$, rejecting above three
quarters with the signed linear discrepancy. Truth passes
with power slack. Compute each displayed endpoint once per
changed proposal and scan the selected pairs. Passage gives
the asserted tight error by the triangle inequality.

On the physical star paths check against zero with all
entries at common raw, at tolerance $n^{-[5\cdot10^{-7}]}$
times estimated physical length. Ideal duality bounds the
true physical gaps by $\tO(n^{-P_0})D_{il}$, and the raw
and derivative errors cost less than the tolerance by
flow. Here even the smallest remainder saving is at least
$[.000495]$. After passage any box motion or frozen
substitution adds only $\tO(n^{-c})D_{il}$. Telescope the
star paths. For the true correction, pairing with a
normalized row and subtracting
\[
 D\ell_B,\qquad
 \ell_B=\pm\sum_{e\ {\rm free}}u_{se}(g'_e-f'_e)
\]
leaves the ideal signed pairing and the frozen and derivative
errors. The sign is the winning sign. Ideal duality and
$\|u_s\|_1\le n^{U+3t}$ bound the remainder by
$o(K^{-10})(\widetilde w(v_{\rm row})+D)$ for the normalized
row $v_{\rm row}$. All these estimates hold simultaneously
before conditioning on the winner.

Initialize free base entries by projecting zero into their
boxes. Projection cannot increase distance to the target.
The weighted library bound and bounded length of
$w_0+H\bar y$ give $\|\Lambda^{\rm b} f'\|^2=\tO(n^s)$.
Initialize raised entries at raw and charge any later
increase in squared weight times $4n^{-2c}$. By
Lemma~\ref{lem:t13-prices} and Section~\ref{sec:t12} the
raised mass has exponent at most $s+[.50490]<s+2c$.
Discard on replacement. Use the projected step of
Lemma~\ref{lem:t11-dyadic} on free entries with the winning
signed load and no level multiplier, or the middle strip
update of Section~\ref{sec:t17}. These operations do not
change the affine derivative. This proves the opening and
feedback assertions.
\end{proof}

\section{Middle levels, witnesses and sampled centers}\label{sec:t14}

Fix a middle level $[.252]\le s\le[.495025]$. We construct lists
at local start, before knowing which pairs will require a separating
direction. For each such pair we will either have a direction with
a large response or include its endpoints in a small set for terminal
signing. The size guarantee must hold for labels chosen after all
the lists and samples have been inspected.

Recall that $U=r/2$, $r=1-s+2d$ on this range,
$2\Delta=S-s$, $\rho_0=A_0-s$ and $\rho=[.50483]-s$.
Use the sampling exponent, cell size exponent and scalar tolerance
\[
 T=2\Delta+[.008],\qquad h_c=[.504]-2\Delta,\qquad
 \theta=n^{-U-[.000001]} .
\]
The following margins will be used with $u>0$ fixed. Substitution
gives $T=.5-s+.003029u$ and hence
\[
\begin{aligned}
 s-T&\ge .000971u,& \rho_0-T&=.001962u,&
 \rho-2\Delta&=.009801u,\\
 \rho_0-\rho&=.000161u,& s+2c-(1-T)&=.008009u,&
 c+\Delta-U&=.0000045u-d .
\end{aligned}
\]
Also $2U-A_0\le 2\Delta$ and $2U-\rho_0<[.495010]$.
In particular, powers used to absorb logarithms in these comparisons
can be much smaller than any of the literal clock exponents.

\paragraph{Populations and labels.}
Use every final grid copy and every dyadic radius $D_c$ above
$Q^{-300}$, retaining the points good at local start. In the sampled
construction a cell may be restricted to a fixed part as specified in
Section~\ref{sec:t15}. In that case all centering, subdivision and
sampling below take place on that part. We call the resulting nonempty
set a cell $C$ and use $D_c$ as its unit of length. Write $\bar z_B$
for the arithmetic mean of an array $z$ on a nonempty set $B$.

Let $R^0$ be the original routing on the points, before extension,
origin subtraction or transfers. For an output $e$ let $d_e$ be its
original incidence count, raised to at least one and rounded up to
a power of four. Use the transformed points $X_i$ and the projection
$L_0$ at local start. A primary scalar array $v$ and a vector $w$
in the common compressed space obey
\begin{equation}\label{eq:t14-input}
 |v_e|\le 2n^{-c},\qquad \sum_e d_e v_e^2\le 2n^{-\rho_0},
 \qquad \|w\|\le 2n^{-A_0/2}.
\end{equation}
Set $\psi=(R^0)\T v$ and $X_i^0=(I-L_0)X_i$. In this construction
$t_i$ denotes a residual label. Define
\[
 a_i=(X_i^0-\bar X_C^0)/D_c,\qquad
 t'_i=(\psi_i-\bar\psi_C)/D_c,\qquad t_i=t'_i-a_i\T w .
\]
In particular both labels have mean zero in each cell. For columns
$z_i$ we call $\|\sum_i z_i z_i\T\|_{\op}$ their squared stack norm.
The centering also identifies the geometric row of $t'_i$.
On the actual library rows the original routing telescopes to
$X_i$ up to a common translation. Subtracting the cell mean
cancels this translation, so after division by $D_c$ and removal
of $L_0$ the row is $a_i$. This identity will allow a single linear
estimate on the difference of the two sides of a witness relation.

\begin{lemma}\label{lem:t14-cells}
For fixed scale and copy the $a_i$ have lengths $\tO(1)$ and squared
stack norm $\tO(n^s)$. Both labels have absolute value $\tO(n^{-c})$.
Let $0\le q\le\Delta$ and take disjoint subblocks $B$ within cells,
each subblock of pre-final diameter $\tO(n^{-q}D_c)$. For both
$z=t'$ and $z=t$ we have
\begin{equation}\label{eq:t14-fluctuation}
 \sum_B\sum_{i\in B}|z_i-\bar z_B|^2\le\tO(n^{-\rho_0-2q}).
\end{equation}
There are nested partitions and an assignment of centers to copies
such that in each magnitude bin $[n^{-b_1},2n^{-b_1}]$ above the
request cutoff $n^{-U-[.00000025]}$, every requested center is
active at one depth. At a fixed depth of exponent $q$ the blocks
containing such centers satisfy
\begin{equation}\label{eq:t14-active}
 \sum_{\text{active }B}|B|\le n^{2b_1-\rho_0-2q+4\eps}.
\end{equation}
\end{lemma}

\begin{proof}
The diameter and stack estimates of Section~\ref{sec:t04} survive
orthogonal projection. Recentering on disjoint subsets decreases
the sum of squares in each test direction, since each subset mean
minimizes that sum. Flow bounds each difference of $\psi$ within a
cell by $\tO(D_c n^{-c})$. The vector term obeys the same bound in
cell units since $A_0/2>c$.

For $t'$ use Jensen's inequality to bound the left side
of~\eqref{eq:t14-fluctuation} by
\[
 \sum_B |B|^{-1}\sum_{i,l\in B}
     \left|\sum_e (R^0_{ei}-R^0_{el})v_e/D_c\right|^2 .
\]
Each difference uses $\tO(1)$ outputs with coefficients
$\tO(n^{-q})$ by Lemma~\ref{lem:t04-grids}, since origin subtraction
cancels in a difference. After Cauchy--Schwarz,
an incidence at $i$ is charged once for each choice of $l$, with
total weight one, and likewise with the two indices interchanged.
Disjointness therefore gives the bound by~\eqref{eq:t14-input}.
For the vector term choose for each $B$ a padded fine cell containing
it at a common enlarged dyadic radius $\tO(n^{-q}D_c)$.
These scales are above the filtering floor since
$D_c\ge Q^{-300}$ and $\Delta\le 1/8$. Within each choice of fine
copy subtract the fine cell mean before restricting to $B$, then
use optimality of the mean on $B$. The fine stacks give a total
of $\tO(n^{s-2q}\|w\|^2)$, including all copies. This proves the
claim since $s-A_0=-\rho_0$. In particular taking the cells
themselves at $q=0$ gives $\sum_i t_i^2\le\tO(n^{-\rho_0})$.

Begin with the undivided cell at depth zero. Use grid depths
$m=1,\ldots,J$ with $q_m=\min((m-1)\eps,\Delta)$, stopping at
the first equality with $\Delta$, even for $\Delta<\eps$.
Intersect successive independently shifted grids on a common
logarithmic-dimensional sign embedding of the local points.
At depth $m$ use scale $n^{-q_m}D_c$. For example, in dimension
$D$ with distortion at most two, choose side $16JD n^{-q_m}D_c$
and require distance at least $2n^{-q_m}D_c$ from each face.
The union bound over coordinates and depths costs at most $1/4$
per point for continuous shifts. For discrete shifts take mesh at
most $n^{-q_m}D_c/(100JD)$ and reserve one mesh interval at each
face. The failure probability is then below $1/2$.
Repeating independently $O(h^2)$ times and assigning each
point as a center to its first simultaneously padded copy succeeds
with high probability. The grid and survival estimates of
Section~\ref{sec:t04} give the required pre-final diameters.
Centers assigned to distinct blocks of one cell in the same copy
at depth $q=q_m$ have local separation at least $n^{-q-\eps}$
in cell units, since some grid through that depth separated them.
Call a block central if it contains an assigned center with
$\|a_i\|<n^{-q-2\eps}$. A factor-two ambiguity in this test is
harmless. By the triangle inequality at most one block per cell
is central, and every assigned center outside it has
$\|a_i\|\ge n^{-q-3\eps}$. Averages always include unassigned members.

Bin the requested $|t_i|$ dyadically, with fixed ties, writing
$h_0=n^{-b_1}$ for the lower end. The box bound and request cutoff
allow $c-\eps\le b_1\le U+26\eps$. For center $i$ choose the first
depth $m$ at which its block $B$ satisfies
\[
             |\bar t_B|\ge (1/4+m/(4J))h_0 .
\]
Call $i$ active there. At the last depth the variation in the block
is $\tO(n^{-c-\Delta})$ by flow and the diameter bound on the
projected points. This is $o(h_0)$ since $c+\Delta-U>[.000004]$.
The initial cell mean is zero. Thus the depth exists and each
active block mean differs from its parent mean by at least
$h_0/(4J)$. For the first depth use the undivided cell as parent.
Jensen bounds the sum of $|B|$ times these squared differences by
the parent fluctuation. The preceding exponent is at least
$q-\eps$, which proves~\eqref{eq:t14-active} after absorbing
logarithms. Using the same approximations throughout, errors
$o(\theta)$ in labels cost at most half this mean gap for large $n$.
\end{proof}

\paragraph{Requests and initial lists.}
Put $x=2b_1-\rho_0$. Then $x<[.49502]$ since
$2U-\rho_0<[.495010]$ and $52\eps<[.000010]$.
For the exceptional pairs of Section~\ref{sec:t13}, request every
nontransferred output with $|v_e|\ge n^{-U-[.00000025]}$.
The incidence count in a bin is at most $2n^x$ by~\eqref{eq:t14-input}.
Smaller entries contribute at most
$\tO(n^{-U-[.00000025]})$ times the pair distance by flow.
Use $|v_e|$ on the incident first direction and on its exceptional
test. To see the cutoff for this test, let $\omega$ be the absolute
difference of the two routing coefficients of $e$, and order the
endpoints $i,l$ by decreasing absolute incidence. A nonzero
nontransferred incidence has a good endpoint. Write $\delta_i$ for
its point divisor, $Y_i,Y_l$ for the current projected points,
and $D'_{il}$ for their floored distance. By flow and survival,
$\omega\le\tO(\min(\delta_i,D'_{il}))$ and
$\|Y_i\|$ is comparable to $\delta_i$ up to logarithms above the
floor. The first direction $X_i/\delta_i$ succeeds if
$|\|Y_i\|^2-Y_i\T Y_l|\ge\|Y_i\|^2/2$. Otherwise
$|Y_i\T Y_l|\ge\|Y_i\|^2/2$, so the correlation
$d_{il}=|Y_i\T Y_l|/(\delta_i\|Y_l\|)$ is at least
$h^{-O(1)}\delta_i/(\delta_i+D'_{il})$. Hence if
$|v_e|\omega>n^{-U-[.00000025]}D'_{il}$, then $d_{il}$ passes
the $n^{-\Delta-2\eta}$ cutoff with slack, since
$U+[.00000025]-c<\Delta-[.000003]$. Use the fitted difference
with this correlation as in Section~\ref{sec:t13}.

For the remaining pairs we require a response of order $D_c$ before
the bin multiplier $n^{-b_1}$, from an active center $i$ to each
currently good unmarked witness $l$ at pre-final distance in
$[D_c/2,D_c]$, with $i$ also currently good and unmarked. The
last projection marks give, in these units, a change of at most
$\tO(n^{-\Delta-[.0001]})$ in the difference $a_l-a_i$.
We prepare lists for every possible active center and depth.

For $|C|\le n^{h_c}$ take the whole cell and start at list exponent
$e=h_c$. On larger cells require the residual mean of each central
block to be $\tO(\theta)$ by the pins of Section~\ref{sec:t15}.
Such a block cannot be active at that depth. For each other assigned
center take the first direction $n^{q+5\eps}a_i/\|a_i\|$.
If $|a_i\T a_l|<\|a_i\|^2/2$, its absolute response on the local
difference is at least $n^{2\eps}/2$, and the change under projection
is $o(1)$. The sum of squared lengths over active centers, including
the bin multiplier, is at most $n^{-\rho_0+16\eps}$
by~\eqref{eq:t14-active}. List all pairs with
$|a_i\T a_l|\ge\|a_i\|^2/2$, retaining only those above
$\|a_i\|^2/4$ with constant slack. Use the estimates of
Section~\ref{sec:t16} against $a_i/\|a_i\|$ and restrict to the
cell after decoding. For each center the squared sum against this
unit row is $\tO(n^s)$. For each witness the squared sum against
the unnormalized centers is also $\tO(n^s)$. Thus the forward and
reverse counts fit $s+2q+10\eps$ and $s+4q+16\eps$, respectively.
Start these lists at $e=s+2q+[.000001]$. When only a subset of
witnesses is required, intersect the initial lists with that subset.

\begin{lemma}\label{lem:t14-lists}
Before sampling centers, a list of length $\tO(n^e)$ can be reduced
to terminal entries, directions covering discarded entries, or a
probability row $P_i$ supported on the remaining list with
\begin{equation}\label{eq:t14-diffuse}
 \max_l P_{il}\le O(n^{-e+[.000026]}),\qquad
 \left\|a_i-\sum_l P_{il}a_l\right\|\le n^{-\Delta-[.000009]} .
\end{equation}
Here $e$ in~\eqref{eq:t14-diffuse} is the exponent at the stage
producing the row. All conclusions hold simultaneously with high
probability.
\end{lemma}

\begin{proof}
At $e\le\rho+2q$ stop and send the remaining list and its center to
terminal signing if active. Empty lists need no work.
By~\eqref{eq:t14-active} the number of endpoints so used is at most
$\tO(n^{2b_1-(\rho_0-\rho)+4\eps})$. Otherwise pass a row shorter
than $n^{e-[.000001]}$ directly to the next stage, decreasing $e$
by $[.000001]$. Use the same decrease after each early exit below,
so only a fixed number of stages is needed for fixed $u$.

Uniformly permute each longer row. Expose in order $N$ disjoint groups
of $m_0$ entries, where
\[
 N=\lceil n^{2\Delta+[.00005]}\rceil,\qquad
 m_0=\lfloor n^{e-2\Delta-[.00007]}\rfloor .
\]
They fit because $Nm_0=O(n^{e-[.00002]})$ and $e>\rho>
2\Delta+[.009]$. Start with $z=0$. In a group estimate
$z\T b_l$ to within $1/8$ for every offset $b_l=a_l-a_i$.
Call an entry bad if its estimate is below two, and set
$\beta=n^{-[.000005]}$. If fewer than a $\beta$ fraction are
bad, take $z$ as a direction. Scan the entire row afresh, passing
to the next stage those with estimate below $5/4$. This retains
all responses below one and only responses below $3/2$.
Every discarded response remains bounded below by a positive
constant after the projection change, by the norm bound below.

To justify this exit, condition on the history before exposing the
group. If more than $2\beta$ of the remaining offsets have response
below $3/2$, a uniform group contains fewer than $\beta m_0$ of
them with probability $\exp(-\Omega(\beta m_0))$. Indeed, for
indicators $I_l$ of this property the moment of
$\exp(-\lambda\sum I_l)$ on a group is the elementary symmetric
mean of order $m_0$ of the numbers $\exp(-\lambda I_l)$.
Averaging two numbers at fixed sum leaves terms using neither or
just one unchanged in total, and increases their product. Repeatedly
averaging a largest and smallest number converges to the constant
array. Hence the moment is at most the with-replacement moment,
bounded by $\,{\bigl(1-2\beta(1-e^{-\lambda})\bigr)}^{m_0}$ for $\lambda>0$.
Apply Markov with $\lambda=\log 2$. All these low responses test
bad on the accuracy event. Even including every previously exposed
entry the next size is $\tO(\beta n^e+Nm_0)\le n^{e-[.000001]}$
for sufficiently large $n$.

If the exit test fails, record the uniform law $\pi_g$ on
\emph{all} bad entries in group $g$. Draw one index independently
from this conditional law and add its offset $B_g$ to $z$.
The squared norm increases by at most $2(2+1/8)+\|B_g\|^2=\tO(1)$.
Thus throughout, $\|z\|\le\tO(\sqrt N)\le n^{\Delta+[.000026]}$.
When all groups finish set $P_i=N^{-1}\sum_g\pi_g$.
Disjointness gives $\max_l P_{il}\le 1/(N\beta m_0)$, which
implies the first bound of~\eqref{eq:t14-diffuse}.

For the second bound let $Y_g=B_g-\sum_l\pi_g(l)b_l$ and
$Z_g=\sum_{a=1}^g Y_a$, padding by zeros after stopping. Conditional
on the group and its tests and the entire past, $Y_g$ has mean zero
and norm at most a deterministic $L=\tO(1)$. For any fixed positive
integer $p$, expand
\[
  {\big(\|Z_{g-1}\|^2+2Z_{g-1}\T Y_g+\|Y_g\|^2\big)}^p .
\]
The term linear in $Y_g$ vanishes in conditional expectation.
Every remaining nonconstant term has degree $j\ge2$ in $Y_g$ and
absolute value at most a constant depending on $p$ times
$L^j\|Z_{g-1}\|^{2p-j}$. Splitting at $\|Z_{g-1}\|=L$ bounds
their sum by $O_p(L^2\|Z_{g-1}\|^{2p-2}+L^{2p})$. Summing in $g$
and inducting from the zeroth moment one obtains
$\E\|Z_g\|^{2p}\le O_p(L^{2p}g^p)$, since
$\sum_{a=1}^g a^{p-1}\le g^p$. Choosing $p$ sufficiently large
for the fixed $u$, Markov gives $\|Z_N\|/N\le n^{-\Delta-[.000024]}$
with any prescribed polynomial failure bound. The same bound holds
for $\|z\|/N$ by its squared increments. Subtract the two sums to
obtain~\eqref{eq:t14-diffuse}.

For the tests use a random sign diagonal followed by an orthonormal
Walsh transform in padded dimension $D$. Lemma~\ref{lem:t01-walsh}
bounds all coordinates of every fixed transformed offset by
$\tO(1/\sqrt D)$ simultaneously. Preparation costs exponent $1+r$.
Writing hats for transformed vectors, at a fresh uniform coordinate
$J'$ the unbiased product $D\widehat z_{J'}\widehat b_{l,J'}$
has second moment at most
$D\|\widehat b_l\|_\infty^2\|z\|^2=\tO(N)$. Only the offset needs
this coordinate bound. Use fresh independent samples of size
$\lceil n^{2\Delta+[.0002]}\rceil$ with replacement per group and
for the final scan, taking medians of $O(h^2)$ independent means.
Chebyshev and amplification give the stated accuracy conditional
on every previous valid step. This reasoning stops at the first
failed estimate, so the bound on $\|z\|$ used here is available.
Store the selected indices and sum their offsets on the sampled
coordinates. The costs per row for rebuilding $z$ and for testing
are bounded respectively by exponents
\[
             6\Delta+[.00031],\qquad e+2\Delta+[.00021],
\]
from $O(N^2)$ representative uses and $\tO(n^e)$ offset uses
times the sample height. Both fit $.5+k+O(u)$ since at the limit
$2\Delta=k\le .25$ and $e\le .5$. Thus all rows fit the local
start budget. Uniform permutations and choices can use successive
uniform ranks among remaining entries with rejection of out-of-range
bit strings. Capping each draw at $O(h^2)$ attempts couples it to
the exact draw except with negligible probability.
\end{proof}

For each completed probability row impose the scalar relation
$|t'_i-P_i t'|\le\theta$ on the centered array, with the
raw-relative implementation of Section~\ref{sec:t17}. Propagated
errors of $\tO(\theta)$ are allowed. The prescribed raw difference
has the small geometric norm in~\eqref{eq:t14-diffuse}. Since
$\Delta+A_0/2\ge U$,~\eqref{eq:t14-input} gives
\begin{equation}\label{eq:t14-relation}
                     |t_i-P_i t|\le\tO(\theta).
\end{equation}
This includes centers subsequently sampled.

\begin{lemma}\label{lem:t14-sampling}
Fix the populations, lists, directions and probability rows first.
In each sampled population draw independent center coins of a common
dyadic probability in $[n^{-T}/2,2n^{-T}]$ and require
\begin{equation}\label{eq:t14-sampled}
 |t_i-t_l|\le\tO(\theta)\qquad
 \text{for sampled members of the same cell}.
\end{equation}
With high probability, simultaneously for all subsequent labels
satisfying the indicated bounds and relations, every required pair
left by the directions can be covered by terminal signing with at
most $n^{2b_1-[.000090]}$ endpoints per bin, including copies.
\end{lemma}

\begin{proof}
Fix a bin, scale, type and copy. Send every cell of size at most
$n^{T+[.0005]}$ containing an active center to terminals in full.
There are at most $\tO(n^{2b_1-\rho_0})$ such cells
by~\eqref{eq:t14-fluctuation}. Simultaneously every larger cell
has at least $|C|n^{-T}/4$ sampled points by the binomial lower
tail. Send such a cell in full if any sampled magnitude is at least
$h_0/8$, where $h_0=n^{-b_1}$. Then all its sampled magnitudes
are at least $h_0/9$ by~\eqref{eq:t14-sampled}. Summing their
squares bounds the total number of endpoints in both kinds of
deleted cells by $n^{2b_1-\rho_0+T+[.001]}$. These tests admit
$o(\theta)$ errors with the same estimates.

Fix a stage of exponent $e$ producing probability rows. We claim
that outside the deleted cells at most
\begin{equation}\label{eq:t14-missed}
                       n^{2b_1-e-[.0006]}
\end{equation}
such rows have active centers. Condition on everything fixed before
the coins. Extend the rows by zero outside their cells. They have
squared length at most $M^2=O(n^{-e+[.000026]})$ by their maximum
entry and unit sum. Let $R^2=\tO(n^{-\rho_0})$ bound $\|t\|^2$.
If $MR<h_0/2$,~\eqref{eq:t14-relation} rules out every such active
center.

Otherwise any vector $y$ of norm at most $R$ admits a simultaneous
approximation to its row pairings. Starting with $y'=0$, whenever
$|P_i(y-y')|>h_0/16$ add $h_0P_i\T/(16M^2)$ with the sign of that
pairing. Expanding the squared distance to $y$ shows a decrease of
at least $h_0^2/(256M^2)$ per addition. After at most
$256M^2R^2/h_0^2$ additions every error is at most $h_0/16$.
There are polynomially many signed row choices per addition, so the
logarithm of the number of possible sums is at most
$\tO(n^{2b_1-e+[.000026]-\rho_0})$.

Now set $y=t$ on the remaining cells and zero on the deleted cells
\emph{before} constructing $y'$. The set
$\{i:|P_i y'|>h_0/2\}$ contains every remaining active row
by~\eqref{eq:t14-relation}. It contains no sampled row. Indeed a row in
a deleted cell pairs to zero with $y$, and every other sampled row
has $|P_i y|\le h_0/8+\tO(\theta)$. For a fixed sum whose set
exceeds~\eqref{eq:t14-missed}, the probability of missing the set is at
most
\[
                   \exp(-n^{2b_1-e-[.0006]-T}/2).
\]
The exponent of the negative logarithm exceeds the counting exponent
by $\rho_0-T-[.000626]>0$. It is positive by a fixed margin even
at the cutoff $MR\ge h_0/2$, which implies that the counting exponent
is at least $-o(1)$. A union bound over sums proves the claim. The
same family of sums works for every deletion decision.

Send the entire remaining list and center of each row counted
in~\eqref{eq:t14-missed} to terminals, costing
$\tO(n^{2b_1-[.0006]})$. Add the deleted cells and the direct
terminal count of Lemma~\ref{lem:t14-lists}. Since
$\rho_0-T=.001962u$ and $\rho_0-\rho=.000161u$, the stated bound
absorbs all depths, stages and logarithmic repetitions. In a
population restricted to individually pinned
witnesses,~\eqref{eq:t14-relation} already forces each completed row's
center
to have magnitude $\tO(\theta)$. There only direct terminals are
needed, without any center coins.
\end{proof}

\paragraph{Evaluating the labels.}
For the homogeneous vector used in Section~\ref{sec:t18}, the
search supplies a linear combination of dictionary columns with
absolute coefficient sum at most $\tO(n^{U+[.000001]-A_0})$.
After fixing the dictionary, flatten all its columns and the
cell deviations by a common fresh signed Walsh transform. Take
one common sample of $\lceil n^{4\Delta+[.0003]}\rceil$ uniform
coordinates with replacement. The dimension times the product of
two fixed transformed coordinates is bounded by logarithms on the
flatness event. Scalar Bernstein and a union bound over column
pairs give error at most $n^{-2\Delta-[.00012]}$ on every required
pairing. Apply the linear sample to the chosen combination itself.
Even for coefficients depending on these readings the total error
is $o(\theta)$, since $2U-A_0\le2\Delta$. Accumulating the
combination in sampled coordinates and pairing it with the rows
costs exponent $1+4\Delta+[.0003]$ per use. This is at most
$1.5+O(u)$ throughout the middle range.

\section{Connecting sampled points and pinning averages}\label{sec:t15}

We implement the equality requirement~\eqref{eq:t14-sampled} by
connecting points through a sequence of coarser time intervals.
An edge is evaluated at the time its two positions were stored.
Corrections along the path account for subsequent motion. We will
also use paths to construct the vectors for central block means.

\paragraph{Pins.}
A dictionary consists of columns $D_j$ of length $\tO(1)$ in the
common zero-extended compressed space, each with a scalar variable
$y_j$. For a linear functional $\alpha$ on cell indices put
$a(\alpha)=\sum_i\alpha_i a_i$ and $t'(\alpha)=\sum_i\alpha_i t'_i$.
We use point evaluations, differences and uniform averages.
A pin supplies coefficients $\lambda_j$ of absolute sum $\tO(1)$
satisfying
\begin{equation}\label{eq:t15-pin}
 \left\|a(\alpha)-\sum_j\lambda_j D_j\right\|
        \le n^{-\Delta-[.000008]} .
\end{equation}
Impose the corresponding scalar constraints
\[
 \left|t'(\alpha)-\sum_j\lambda_j y_j\right|\le\theta,\qquad
                   |y_j-D_j\T w|\le\theta .
\]
Here we give the homogeneous constraints. Section~\ref{sec:t17}
uses their two signs and the prescribed differences for the
raw-relative constraints. Errors of $\tO(\theta)$ from the scalar
definitions have the same effect. By~\eqref{eq:t14-input} and
$\Delta+A_0/2\ge U$ the absolute residual $|\sum_i\alpha_i t_i|$
is then $\tO(\theta)$. Thus an individual pin excludes an active
center, and a mean pin excludes activity at that block and depth.

\paragraph{Successive populations.}
Write $\kappa=.5-s$, so the local clock is $k=\kappa+.003u$.
Start with the dense endpoint Gram of
Lemma~\ref{lem:t03-materialization} at clock $[.4952]$, called the
root. Insert reductions with consecutive gaps at most $[.00002]$
down to the cache stop
\[
 P_*=\begin{cases}
       .27 & s<.365,\\
       .5-1.6\kappa & s\ge .365 .
     \end{cases}
\]
For $s<.365$ continue in such gaps to $k$, retaining positions but
deferring the new Gram entries below $P_*$. For $s\ge .365$ the
last connection goes directly from $P_*$ to $k$ with the special
rule below. These are decreasing clocks since on the second branch
$.004975u\le\kappa\le .135$. Use the growth and restart rules of
Section~\ref{sec:t03} and the marked populations, true means and
padded copies of Section~\ref{sec:t04} at every pass. Retain the
actual stored coordinates when a later pass changes the population.

Consider a transition from parent clock $p$ to its child. On
unchanged blocks the parent positions are acted on by a common
contraction $V$, including the local removal at the last step.
The materialization and filter factorizations give
\[
              V-I=H G\T,\qquad
              \operatorname{rank}(V-I)\le\tO(n^{p+[.00004]}).
\]
Indeed each new removal contributes its range, the preceding
stop contributes its surviving correction rank, and each new
generator contributes at most one column. For a product of maps
$V_j$ the difference from identity is the sum of
$(V_j-I)V_{j-1}\cdots V_1$. Thus ranks add, with the preceding
stop and growth bounds $M(p)-s=p+[.00002]$ and the fixed
number of subdivisions absorbed by the displayed allowance.
We use the thin factors of this sum. In the common space new
private axes are zero on real inputs at creation. Errors from
the private floors are negligible even after division by any
of the cell units.

Let $x_i$ denote the parent position and let
$d_i=(x_i-\bar x_E)/D_E$ for parent cell $E$ of unit $D_E$.
Use the true mean of the entire parent cell in this definition.
In a regular transition call a member exceptional if marked in the
parent, in a changed block, or if $\|(V-I)d_i\|>n^{-.001u}$ in
any parent copy or scale. All other members are ordinary. For every
parent stack,
\begin{equation}\label{eq:t15-trace}
 \sum_i\|(V-I)d_i\|^2
 \le \left\|\sum_i d_i d_i\T\right\|_{\op}\|V-I\|_F^2
 \le \tO(n^{s+p+[.00004]}),
\end{equation}
since $\|V-I\|_{\op}\le2$. The count of exceptional members fits
$s+p+.003u$ by division by the squared threshold and the mark
and growth bounds. For ordinary members separately store a change
column
\begin{equation}\label{eq:t15-change}
             g_i=(V-I)d_i
       \quad\text{if }\|g_i\|>n^{-\Delta-[.00025]} .
\end{equation}
Use zero for an omitted change when evaluating a path. The number
of candidates in~\eqref{eq:t15-change} fits $S+p+[.0006]$
by~\eqref{eq:t15-trace} and $s+2\Delta=S$. Tests within a constant
factor of either threshold may go either way.

\paragraph{Finding a parent.}
All ordinary members of one child cell lie in a common enlarged
parent cell. To see this, take two of them at parent pre-final
distance $d_0$ and insert the true mean of a padded parent cell
at a dyadic scale between $d_0$ and $2d_0$. Above the parent
floor, survival bounds $\|x_i-x_l\|$ below by $d_0$ divided by a
logarithmic power. The change in their difference has norm
$\tO(n^{-.001u}d_0)$ by the two deviation tests in that copy.
Consequently $d_0$ is at most logarithms times the child unit,
by the child diameter bound. Distances below the parent floor
already satisfy this upper bound. Enlarge the child scale by a
common logarithmic factor rounded up dyadically, then choose a
parent copy padded around one ordinary member for this enlarged
radius. This contains all ordinary members at once. A scan of
cell names finds a suitable copy. A singleton uses the same rule,
and an empty ordinary part sends no demands. Use fixed choices
throughout. The product of the unit ratios on a branch is bounded
by a logarithmic power since the number of transitions is fixed
for fixed $u$. We may separate all sequences of scales and copies
in counts and table operations at a logarithmic cost.

\begin{lemma}\label{lem:t15-pins}
One can represent every difference of two sampled members in the
same cell by a path of $\tO(1)$ dictionary columns with geometric
error $\tO(n^{-\Delta-[.00025]})$. A bounded-degree tree of
difference pins in each final sample enforces~\eqref{eq:t14-sampled}.
\end{lemma}

\begin{proof}
Before any center draws, split each child cell into its exceptional
and ordinary parts. Match the smaller part injectively into the
larger, using index order to resolve all choices, including ties.
Store current positions of all exceptional members and both ends
of every matching edge. The number stored is at most twice the
exceptional count. At the root store all positions.

After the draws, demand each sampled point in its cell. Process
from child to parent. If both parts contain demands, choose the
least indexed demanded member of the smaller part, demand its mate
as well, and add their matching edge as a bridge. Connect all
demanded exceptional vertices, including any such mate, by a
balanced binary tree on the vertices themselves, for example
by indexing them in heap order. Pass every ordinary demand,
including any ordinary mate, to the chosen parent cell. Combine
demands received there, removing duplicates. At a root cell use
the same tree on all demands. An empty or singleton tree has no
edges. Use as dictionary columns the oriented edge differences
in the units of their own cell and the retained change columns
for passed demands, sharing each repeated column. Edge endpoints
are stored at the same pass. Each vertex has at most three tree
neighbors and one bridge there.

Induct on the number of ancestors. Within the exceptional part
the exact tree path suffices. For two ordinary vertices $i,l$
use a single parent path between them. If the child unit is $D_C$,
their child difference in these units is
\[
 \frac{D_E}{D_C}
 \left(\frac{x_i-x_l}{D_E}+(V-I)d_i-(V-I)d_l\right).
\]
Multiply the parent path and the two signed changes by this same
ratio. The two omissions cost at most
$\tO(n^{-\Delta-[.00025]})$. A mixed pair uses one exceptional
path, the exact bridge and one ordinary path, whose endpoints are
both ordinary even when one is a mate. Thus at most one recursive
path is used at each level. This proves the error bound and the
logarithmic bounds on path length and absolute coefficient sum.
Parent pointers and depths recover a path in time proportional
to its length up to logarithms.

Finally form a separate balanced binary tree on the sampled members
of each final cell. For every edge impose a pin using the recovered
path, with the actual difference of $t'$ on the scalar side.
The geometric error satisfies~\eqref{eq:t15-pin} because
$[.00025]>[.000008]$. Even after the unit conversions its
pairing with $w$ is $o(\theta)$ since
$\Delta+[.00020]+A_0/2>U+[.000002]$.
Summing the scalar errors along this last tree
gives~\eqref{eq:t14-sampled}. Each sampled vertex contributes only
$\tO(1)$ scalar incidences in total when counted by final edges.
\end{proof}

\begin{lemma}\label{lem:t15-closure}
The noncentral dictionary of sampled edges and changes has squared
stack norm $\tO(n^{s-T})$, size and total path incidence count
$\tO(n^{1-T})$ with high probability. Without sampling, the
corresponding squared stack bound is $\tO(n^s)$.
\end{lemma}

\begin{proof}
Before sampling, form the following closure for every possible
initial demand. At each level include its vertex and its possible
mate whether or not a bridge will be needed. Continue with every
ordinary vertex so obtained. This includes every choice of demanded
bridge endpoint that can occur when several demands arrive. Each
closure has bounded size at fixed $u$ per copy sequence. Conversely
a vertex can arise from itself and at most one mate at a step,
by injectivity. Within a copy its child cells are disjoint, and
an unchanged ordinary vertex has a unique identity across that
step. Induction gives bounded reverse multiplicity per sequence.
In particular the actual demanded vertices are covered by the
union of the closures of successful coins, even with the bridge
choices made after the draws.

For each possible coin $i$ sum in $B_i$ the outer products of
all cell deviations in its closure and of the associated change
columns. Count multiplicities. Then $0\preceq B_i\preceq L I$
for $L=\tO(1)$ and $\|\sum_i B_i\|_{\op}\le\tO(n^s)$.
For changes this follows because each stack is a restriction of
the parent deviation stack acted on by the same norm-two map.
Let $\xi_i$ be the independent indicators of means $\pi_i$
within a factor two of $n^{-T}$. The mean sum has norm
$\mu=\|\sum_i\pi_i B_i\|_{\op}\le\tO(n^{s-T})$ and the centered
variance matrix satisfies
\[
 \sum_i\E[{(\xi_i-\pi_i)}^2 B_i^2]\preceq L\sum_i\pi_i B_i .
\]
By Lemma~\ref{lem:t01-bernstein} with a positive tail parameter
of order $h^2$, the sampled sum has norm at most
$\mu+O(h\sqrt{L\mu}+h^2L)=\tO(n^{s-T})$ with high probability.
Here $s-T=.000971u>0$ at the first middle level and increases
thereafter. Each edge outer product is bounded by twice the sum
of its endpoint deviation outer products. Bounded degree now
proves the stack claim. Using all $B_i$ gives the unsampled bound.
The binomial upper tail and the closure size give the remaining
claims by Lemma~\ref{lem:t15-pins}. More generally, a fixed set
of $m$ candidate versions meets at most $\tO(m)$ possible initial
coins, so at most $\tO(1+mn^{-T})$ versions are demanded with
high probability. This last estimate applies to sets fixed before
the draws.
\end{proof}

\paragraph{Caching actual positions and separate changes.}
Through $P_*$ store the Gram of all versions on the branch.
Let $z_i$ be a stored position, $z_i^0$ its root position and
$h_i=z_i-z_i^0$ its accumulated correction. For a block born
since the root take $z_i^0=0$ and include its full birth position
as a new range column. Concatenate these columns and the ranges
of all departures from identity through the present boundary.
The growth bound from clock $[.4952]$ and the rank bound at each
transition give total width at most exponent $[.4954]$. Subsequent
changes of a birth position lie in the subsequent ranges. The
coefficients of $h_i$ follow by applying each thin right factor
to the position just before that change, padding earlier versions
by zero coefficients. An earlier change column itself has root
zero and lies in the same concatenation.

For a new position $z_i$ and any stored version $z_j$, including
one from the new batch, use
\[
 z_i\T z_j=(z_i^0)\T z_j^0+h_i\T z_j+(z_i^0)\T h_j .
\]
Read the first term from the root submatrix. Pair the concatenated
range with all actual versions and with the root positions. Multiply
by the new coefficients for the second term and by the old or new
coefficients against the new root indices for the third. This
counts the correction against correction once. For a new change
$g_i$ in~\eqref{eq:t15-change}, use only the current factors $H,G$.
Apply $G\T$ to all parent points and true means, subtract and divide
in parent units, and apply $H$ to obtain the actual changes.
Pair $H$ with all stored rows including the new positions and new
changes, then multiply by the short coefficients $G\T d_i$.
This includes new change against change and all earlier change
against position entries. Keep each version fixed at its original
precision for future reads. Compute differences before rescaling,
with the polynomial precision of Section~\ref{sec:t01}, allowing
for all inverse cell units.

By Theorem~\ref{thm:t01-rect}, at limiting exponents the rectangular
products for a parent of clock $p$ are bounded by
\[
\begin{array}{lll}
 \text{positions}&\mathcal U(1,r,.5)&\mathcal U(1,s+p,.5)\\
 \text{changes}&\mathcal U(1,r,p)&\mathcal U(1,.5+p,p).
\end{array}
\]
Here the two batch sizes follow respectively from the exceptional
and change counts. All costs fit $1.5+p$. Indeed $r\le .75$ and
$\mathcal U(1,.75,.5)<1.761<1.5+.27$. For the second product
we need $s\le .25+p/2$. On the first branch $.365<.25+.27/2$,
and on the second $.25+P_*/2=.5-.8\kappa\ge s$. Thus it suffices
to use dimensions $(1,.25+1.5p,.5)$. At $p=.27$ the cost is
$\mathcal U(1,.655,.5)<1.678$, and at $.5$ it is
$\mathcal U(1,1,.5)=2$. Tensor interpolation of these programs
gives the asserted bound throughout. For changes $r\le .5+p$,
and $p(.5+p)\le .5$ makes the positive part in the rectangular
bound vanish for $(1,.5+p,p)$. The same products and scans pay
for length tests, localization and materialization. Slicing pays
$O(u)$ in the cost exponent for the finite widths and for charging
to the child clock, whose gap here is at most $[.00002]$.

\paragraph{Uncached transitions for $s<.365$.}
Below $.27$ continue the tests and storage of positions and changes
without updating their Gram. The thin applications still fit
$1.5+p$ since $r=.5+\kappa$ at the limit and $p\ge\kappa$.
The union of later candidate versions has exponent at most
$.77+O(u)$ by the two counts above. Lemma~\ref{lem:t15-closure}
bounds demanded later versions by exponent $.77-T+O(u)$.
Multiply them directly against all demanded versions, then recover
edge products by subtraction and unit conversion. For each large
cell and depth use the exact average of its central block's $a_i$
as one additional dictionary column. The number of these columns
fits $1-h_c=[.496]+2\Delta$, since there is at most one block per
large cell at a given depth. Their squared stack norm is
$\tO(n^s)$ by Jensen and disjointness. Compute all products involving
them directly, including central against central, since
$[.496]+2\Delta<1-T$.

For clarity, the two limiting costs and strict upper bounds at
the endpoints are
\[
\begin{array}{lcc}
 \toprule
 &\kappa=.135&\kappa=.25\\
 \midrule
 \mathcal U(.77-\kappa,1-\kappa,.5+\kappa)&<1.617&<1.541\\
 \mathcal U(.5+\kappa,1-\kappa,.5+\kappa)&<1.617&<1.688\\
 \bottomrule
\end{array}
\]
Both chords lie below $1.5+\kappa$. This gives access to the full
first Gram with exact entries up to working precision. Store the
central rectangle explicitly. For two edges use the four entries
of the endpoint rectangles with their signs and unit conversions.
A change uses one row of these rectangles. Thus the noncentral
submatrix can stay in the cached and deferred rectangles.

\begin{lemma}\label{lem:t15-second-copy}
For $s\ge .365$ one can use two vector variables with a common
target and shared primary scalars. The sampled dictionary retains
the preceding path and closure bounds on its noncentral rows and
has an explicit Gram. The other dictionary has squared stack norm
$\tO(n^s)$ and size at most exponent
\[
 b_*=S+P_*+[.0006]=1-1.6\kappa-.004371u<1-T .
\]
It needs only sparse dual interactions and vector actions.
\end{lemma}

\begin{proof}
In the last transition from $P_*$ to $k$ declare late every parent
mark, changed block or merger, and every point with change above
$n^{-\Delta-[.00025]}$ on any normalized parent deviation.
By~\eqref{eq:t15-trace} the count fits $b_*$. In each child cell
use its remaining ordinary part for the first vector. Recenter
both the labels and the points there, using separate auxiliary
averages and nested partitions. Differences of primary labels
within the part are unchanged by recentering, and the incidence
and stack arguments of Lemma~\ref{lem:t14-cells} apply on these
disjoint subsets. Pass ordinary demands directly to the enlarged
parent. Both changes in the difference formula are now below the
omission threshold, so this jump needs no stored changes or bridge.
The earlier path induction and closure bound apply unchanged.

Use the second vector on every pair touching a late member,
centering on the original whole cells. Pin each late point by its
exact $a_i$ and every large-cell central block by its exact mean.
By disjointness per depth and Jensen these columns have squared
stack norm $\tO(n^s)$. The central count fits $[.496]+2\Delta$
which is below $b_*$ since $\kappa\le .135$. Also
$1-T-b_*=.6\kappa+.001342u>0$. Each late residual is
$\tO(\theta)$. If a pair needs a large residual response, its
other endpoint must therefore be the active center. Use only late
witnesses in that center's initial list. Every completed probability
row averages pinned labels, so~\eqref{eq:t14-relation} excludes
activity there. First directions, group exits and direct terminals
suffice without a second center sample.

It remains to implement the first dictionary's central pins.
For each central block $B$ of a large ordinary part $C$ draw
$m=\lceil n^{2\Delta+[.00015]}\rceil$ independent pairs, with
independent uniform endpoints in $B$ and $C$, respectively.
The mean of their differences $a_i-a_l$ has expectation $\bar a_B$
because $\bar a_C=0$. The expected squared error is $\tO(1/m)$
by independence. Replacing one pair changes the norm of the error
by $\tO(1/m)$. Bounded differences thus gives error at most
$n^{-\Delta-[.00005]}$ simultaneously with high probability.
Indeed the deviation above the expected norm has tail at most
$\exp(-\Omega(m n^{-2\Delta-[.0001]}/\polylog(n)))$.
Use the same capped uniform draws as in Lemma~\ref{lem:t14-lists}.

For each pair run the connection with just those two demands,
using the fixed matchings and cached versions. Average their
corrected path vectors as a single dictionary column. The additional
path error is $\tO(n^{-\Delta-[.00025]})$, so this column
satisfies~\eqref{eq:t15-pin} with the \emph{actual} block mean of $t'$ on
the scalar side. No Bernoulli closure bound is needed for it.
For any test direction the squared evaluation of one path is at
most logarithms times the sum of squared evaluations on deviations
and changes in its two closures, by Cauchy--Schwarz. Jensen bounds
the squared evaluation of the average by the average of these
bounds. Within a part, each possible member has total weight at
most two in this average even if repeatedly drawn. There is at most
one central block per part per depth. Summing over disjoint parts
and using the full closure multiplicity bound proves squared stack
norm $\tO(n^s)$ for these rows.

Sum the paths explicitly for each central vector. Sum cached Gram
entries for its products with all sampled noncentral rows, using
their edge or change expressions. Multiply central rows directly
against one another. The respective limiting cost bounds follow
from
\[
 \begin{aligned}
 .5+2\kappa+\max(.5+\kappa,1-\kappa)&\le 1.5+\kappa,\\
 \mathcal U(.5+\kappa,.5+\kappa,.5+\kappa)
       &=\tfrac94(.5+\kappa)\le1.5+\kappa
 \end{aligned}
\]
for $0\le\kappa\le .135$. The first line counts paths times
ambient width or sampled dictionary size. Store the noncentral
submatrix by reference to the cached Gram with an edge or change
expression per row. This gives exact random access in a bounded
number of reads and avoids copying an array of limiting size
exponent $2(1-\kappa)>1.5+\kappa$ at local start.

Give each vector block the metric $n^{A_0}I$ and the same target
as in the one-vector construction. Use both families of probes
and add both opening potentials. Duplicating a target multiplies
its squared norm by two. Each pair uses a single vector at both
endpoints, and the vector blocks are orthogonal in the metric.
Consequently no cross-dictionary scores are used. The second
dictionary is kept as explicit columns for the vector actions of
Section~\ref{sec:t17} and uses the sparse tables of
Section~\ref{sec:t16} for dual scores.
\end{proof}

\section{Signed buckets and sparse Gram tables}\label{sec:t16}

We need lists of large static correlations for the prices, initial
witness lists for the middle levels, and sparse interactions for
the dual search. The last lists serve a different purpose from
the exact Gram reads of Section~\ref{sec:t15}. We must find all
entries above a cutoff without scanning the full Gram at local
start. All products in this section use the common compressed
space before any restriction to pairs in a cell.

\begin{lemma}\label{lem:t16-hashing}
Let $A_{ij}=x_i\T y_j$ for two fixed arrays of vectors. With $B_1$
row buckets and $B_2$ column buckets a signed reading of $A_{ij}$
is unbiased and has variance at most
\begin{equation}\label{eq:t16-variance}
 \frac{\sum_{l\ne j} A_{il}^2}{B_2}
 +\frac{\sum_{k\ne i} A_{kj}^2}{B_1}
 +\frac{\sum_{k\ne i,l\ne j} A_{kl}^2}{B_1 B_2}.
\end{equation}
If this is smaller than the squared cutoff $\tau^2$ by a power
of $n$ for every entry, one can recover all entries of magnitude
at least $\tau$ with high probability, with no entries below
$\tau/2$ retained. The scan uses $\tO(B_1B_2)$ operations and
the retained list has size at most $4\|A\|_F^2/\tau^2$.
\end{lemma}

\begin{proof}
Take independent uniform names $f_i\in[B_1]$, $g_j\in[B_2]$
and independent uniform signs $\sigma_i,\zeta_j$, with independence
between the two sides even for identical arrays. Round bucket
counts up to powers of two. Pair the sums
$\sum_{i:f_i=a}\sigma_i x_i$ and
$\sum_{j:g_j=b}\zeta_j y_j$ for all bucket pairs $(a,b)$.
For entry $(i,j)$ multiply the reading at $(f_i,g_j)$ by
$\sigma_i\zeta_j$. Writing $I_k=\1_{\{f_k=f_i\}}$ and
$J_l=\1_{\{g_l=g_j\}}$, the result is
\[
 \begin{aligned}
 A_{ij}
 &+\sum_{l\ne j}J_l\zeta_j\zeta_l A_{il}
  +\sum_{k\ne i}I_k\sigma_i\sigma_k A_{kj}\\
 &+\sum_{k\ne i,l\ne j}
   I_k J_l\sigma_i\sigma_k\zeta_j\zeta_l A_{kl}.
 \end{aligned}
\]
Conditionally on names each noise monomial has mean zero, and two
distinct monomials leave at least one sign to an odd power in
their product. Taking expectations of their squares
proves~\eqref{eq:t16-variance}. For one-sided hashing use distinct fixed
row names and keep just the first variance term.

For each row-index bit also form the row sums restricted to indices
with that bit one, pairing with unrestricted column sums. Do the
symmetric operation for every column-index bit. Use the same names
and signs throughout a trial. In the target bucket each restricted
signal is either zero or the original signed entry, and its noise
has the same variance bound. By Chebyshev and a union bound over
the $O(h)$ tests, for each fixed large entry all noises including
the unrestricted one have absolute value at most $\tau/8$ with
probability at least $.9$ for large $n$. For every bucket pair
with unrestricted magnitude at least $3\tau/4$, declare a bit one
when the corresponding magnitude exceeds half the unrestricted
magnitude. Under the stated event these tests recover both indices
of the large entry. Discard invalid indices and names inconsistent
with the bucket. Retain the union of candidates from $O(h^2)$
independent trials.

Check the candidates on independent tables with fresh signs and
names, removing the two entry signs in each reading. The median
of $O(h^2)$ readings has error at most $\tau/8$ simultaneously
with high probability. Filter at $3\tau/4$. This gives the two
inclusions and the size bound by summing squared entries. Each
trial proposes at most one candidate per bucket pair, so sorting,
checking and merging fit the scan bound. With power slack the
same proof gives any fixed smaller constant times $\tau$ as
additive error, or one may run at a finer cutoff. In all uses
reserve part of this slack for arithmetic errors. Diagonals of
Gram tables are read directly from squared lengths, independently
of the decoding. With ambient width exponent $r$, forming the
sums and reading the diagonals cost at most exponent $1+r$ for
$\tO(n)$ rows per side. The remaining cost is the product of
the two bucket arrays and the scan.
\end{proof}

\begin{lemma}\label{lem:t16-decoding}
At the local boundary of clock $k$, work of exponent $1.5+k+O(u)$,
together with work of exponent $1.5+l+O(u)$ at the indicated
earlier boundaries of clock $l$, suffices for the following
simultaneous lists with high probability.
\begin{itemize}
\item On the good normalized points after local removal, list
static correlations at magnitude $n^{-\Delta-10\eta}$ with
constant slack and additive error at most $n^{-\Delta-20\eta}$.
\item In each middle population, supply the initial lists of
Section~\ref{sec:t14}, with error at most $n^{-q-20\eps}$ against
unit center rows.
\item For dual scores supply the dictionary interactions at cutoff
$n^{-2\Delta-[.00010]}$ with constant slack. Missing entries
have magnitude at most the cutoff. The first dictionary has an
explicit central rectangle, and the second dictionary uses sparse
lists throughout.
\end{itemize}
\end{lemma}

\begin{proof}
At a fixed choice of scales, copies and depths write $X,Y$ for
matrices with rows $x_i\T,y_j\T$. We use repeatedly
\[
 \sum_j |x_i\T y_j|^2\le\|Y\|_{\op}^2\|x_i\|^2,\qquad
 \|XY\T\|_F^2\le\|Y\|_{\op}^2\sum_i\|x_i\|^2 .
\]
All rows used here have length $\tO(1)$. Use fresh hash tables
conditional on the populations at their preparation. When rows
are chosen later from earlier tables, we use the simultaneous
entrywise guarantees for those earlier tables.

\paragraph{Levels through $.43$.}
Use $\lceil n^{.75+u}\rceil$ buckets on each side, rounded as in
Lemma~\ref{lem:t16-hashing}. The table gives exponents for the
three numerators of~\eqref{eq:t16-variance}, followed by the
saving $v$ for a working cutoff of order $n^{-v}$.
\[
\begin{array}{lcccc}
 \toprule
 \text{Population}&\text{Row}&\text{Column}&\text{Total}&v\\
 \midrule
 \text{Static}&s&s&1+s&\Delta+20\eta\\
 \text{Initial}&s&s+2q&1+s&q+20\eps\\
 \text{Sampled noncentral}&s-T&s-T&1+s-T&2\Delta+[.00011]\\
 \text{Entire second dictionary}&s&s&b_*+s&2\Delta+[.00011]\\
 \bottomrule
\end{array}
\]
The static vectors are $(I-L_0)N_i$ with the original point
divisors and norm floors of Section~\ref{sec:t11}. Their squared
stack norm fits $s$. For the initial table the witnesses are the
$a_l$ and the centers are $a_i/\|a_i\|$ outside the central block.
Normalization costs at most $2q+6\eps$ in the squared stack
exponent, so the column entry in the table allows an additional
$6\eps$ of bin slack. The total follows by summing the row bound
on unit centers. Use Lemma~\ref{lem:t15-closure} for the third
line, bounding the number of rows by $\tO(n)$, and
Lemma~\ref{lem:t15-second-copy} for the fourth. Only use the
fourth line on $s\ge .365$. Read the central rectangle of the
first dictionary separately, including the central square. Its
scan fits since $[.496]+2\Delta+1-T=1.5-.012u$.

For each line add $2v$ to the first two exponents for comparison
with $.75+u$ and to the third for comparison with $1.5+2u$.
The static comparisons use $s+2\Delta=S$. For the initial column
and the other middle comparisons we have, only on the middle range,
\[
             s+4\Delta=2S-s\le .75-.011942u
                                   \le .75-.0119u .
\]
This absorbs the extra $6\eps$ and $40\eps$ in the initial
column. The initial total uses $1+s+2q\le1+S$. For the sampled
total use $1+s-T+4\Delta=1+S-[.008]$. For the last total,
$b_*+s+4\Delta=1.5-.6\kappa-.014313u$. These give strict power
margins, including the indicated dual slack. Thus a finer working
cutoff followed by filtering supplies the desired estimates.
For example, filter the initial estimates at $3\|a_i\|/8$ in
absolute value before restricting to the cell. The error is
$o(\|a_i\|)$, so the two list thresholds are respected.

The limiting product cost is bounded by $2-s$. At $s=0$ the
bound $\mathcal U(.75,.75,1)=1.890625$ suffices and at $s=.43$
we have $\mathcal U(.75,.75,.57)<1.567<1.57$. Interpolating
the endpoint programs proves the cost bound on the interval.
Summation costs $1+r$ and the arrays and scans fit $1.5+O(u)$.
Since $k=.5-s+O(u)$ and $r=1-s+O(u)$, slicing pays for the
finite dimensions and bucket rounding.

\paragraph{Cached interactions above $.43$.}
At the root and each cached transition form sparse tables for
the normalized pass deviations and all separately stored changes,
including crosses with every earlier such population. Use $.79$
as the bucket exponent on both sides and saving $2\Delta+[.00016]$.
The full stacks have squared exponent $s$ by contraction
and~\eqref{eq:t15-trace}, using the norm-two bound on the change map.
Here $s+4\Delta=2S-s<.57$, whence
\[
  1+s+4\Delta+[.00032]<1.58,\qquad
  \mathcal U(.79,.79,.57)<1.66 .
\]
Both single-bucket bounds follow as well. This fits the cache
boundaries since $P_*\ge .388$ in this range. For sampled
noncentral rows each edge uses a difference of two deviations
in one cell, and each change uses one row. Make reverse lists
from these deviations and changes to their dictionary occurrences.
Degrees in the trees and bridges are bounded per pass and copy,
and repeated changes are shared. Enumerate candidates by joining
each retained table entry to the two reverse lists. Recompute a
candidate using at most four signed lookups with the unit factors.
All missing terms together cost $\tO(n^{-2\Delta-[.00016]})$
per entry, so no required interaction can be lost. The number
of entries scanned fits $1+s+4\Delta+[.0004]$ by the Frobenius
bound in Lemma~\ref{lem:t16-hashing}.

In both ranges of $s$, filter the explicit first central rectangle
at the dual cutoff for the sparse lists, retaining its exact values
separately for primal actions. For any first-dictionary input column
$D_j$, including a central one, Lemma~\ref{lem:t15-closure} gives
\[
 \sum_{i\ {\rm noncentral}} |D_i\T D_j|^2
       \le \tO(n^{s-T})\|D_j\|^2 .
\]
Thus the number of retained noncentral outputs per column fits
$s-T+4\Delta+[.00020]<[.495]$ by the final cutoff.

\paragraph{An intermediate pass for local rows.}
For the static and initial lists and the entire second dictionary,
insert a pass at clock $.16$ between $P_*$ and local start.
Prepare the same $.79$ tables at that pass on normalized points
and pass deviations, including all relevant copy and scale pairs.
Their limiting product cost is strictly below $1.5+.16$.
At local start mark changed blocks, parent marks and every member
whose change on any parent normalized point or normalized deviation
exceeds $n^{-2\Delta-[.00023]}$. These marks are local to the
table construction. By~\eqref{eq:t15-trace} with $p=.16$ their
count fits
\[
                 s+.16+4\Delta+[.0006]<.74 .
\]
Use the same padded parent argument as in Section~\ref{sec:t15}.
For any two unmarked members of a child population the difference
of their positions in child units differs from its parent version
by $\tO(n^{-2\Delta-[.00023]})$. This uses deviation tests about
one true enlarged parent mean for both members.

For the static table denote the parent and child point divisors
by $\delta_i^{\rm p}$ and $\delta_i^{\rm c}$. On a retained
unmarked point use the parent normalized row multiplied by
$\delta_i^{\rm p}/\delta_i^{\rm c}$. Indeed the normalized
parent row changes by at most $n^{-2\Delta-[.00023]}$ under
the contraction. A point above the child norm cut cannot come
from below the parent survival floor, by contraction and the
separation of the norm cuts from that floor. Explicitly the left
divisor cut is $Q^{-300}$ and the good right length cut is
$Q^{-350}$, above the $Q^{-400}$ survival threshold. The
unmarked parent length is at least its divisor divided by a
logarithmic power. The change test preserves this lower bound
up to logarithms at the child, whose length is at most a
logarithmic multiple of its divisor. Hence the ratio is $\tO(1)$.
Scale the older Gram on both sides by these ratios. For entries
incident to a mark use one-sided products with the actual local
rows as below.

\paragraph{Recentering a restricted Gram.}
Work separately with each whole cell and, where required, with
its ordinary part as a population. In such a population let $E$
be its unmarked subset. With $a_i$ centered on the population,
define $b_i=a_i-\bar a_E$ on $E$ and zero elsewhere. Set
$c_i=a_i-b_i$. Thus $c_i=a_i$ on marks and $c_i=\bar a_E$ on
unmarked members. Omit the mean if $E$ is empty. If there is no
mark the mean is zero. These two arrays result from complementary
orthogonal projections in the row index space, so each has squared
stack norm $\tO(n^s)$ and bounded lengths up to logarithms.
There is at most one nonzero common mean per group containing
a mark. Hence the marked rows and distinct common means together
have count exponent at most $.74$.

Write $a,b,c$ here for the matrices with these vectors as rows.
For the $b$ term restrict the older deviation Gram to the selected
unmarked indices, rescale each side by its parent-to-child unit
ratio, and center on \emph{both} sides within the respective
unmarked sets. Indeed if $B$ is the array of these rescaled parent
rows and $J$ subtracts the group means, the resulting table is
$JBB\T J\T$. Each row of $JB$ is the average of its parent
differences against the group, so it differs from $b_i$ by
$\tO(n^{-2\Delta-[.00023]})$. Centering multiplies the maximum
entry error by at most four, and the scale ratios cost logarithmic
factors. This proves the required approximation to $bb\T$.
For different copy choices use the corresponding rectangular
restriction with its own centering on each side.

Recover the full table by the identity
\begin{equation}\label{eq:t16-center}
            aa\T=bb\T+ca\T+ac\T-cc\T .
\end{equation}
Use one-sided buckets of exponent $.59$ on the full $a$ array
against the distinct special rows of $c$. Obtain special against
special by the same procedure on representatives, whose stack is
a restriction of the full $c$ stack. Apply this rule also to
marked static rows against all static rows. The single variance
numerator has exponent $s$ and
\[
 s+4\Delta+[.0004]<.59,\qquad
                 \mathcal U(.74,.59,.57)<1.5 .
\]
Thus working saving $2\Delta+[.00016]$ suffices, with scan
exponent at most $.74+.59$ before replication.

On the second dictionary first reconstruct the whole-cell
table~\eqref{eq:t16-center}. Select the late rows and average over the
disjoint central blocks for the mean rows, applying these operations
on each side. In particular, for late $i$ and central block $B$
the entry is $|B|^{-1}\sum_{l\in B}a_i\T a_l$, and for two
central blocks it is the double average. These are exactly the
columns used for the second pins. There is no ordinary-part
recentering in these products. Process different depths and copies
as separate rectangles, including their cross products.

\paragraph{Sparse implementation and error.}
Use intermediate cutoff $\tau_0=n^{-2\Delta-[.00012]}$ or finer
by a fixed factor. Treat omitted entries as zero. To subtract a
group mean on one side, sum sparse entries by group and opposite
index, divide by the full group size, and broadcast a mean to
that group only if its magnitude reaches the intermediate cutoff.
Merge the resulting lists by index, subtract and threshold again.
Repeat on the other side. Averages for the final central indices
need only one output per aggregate. Averages preserve uniform
errors, subtractions add them, and each thresholding adds at most
its cutoff. With the fixed number of operations the accumulated
error is $O(\tau_0)$, since logarithmic rescalings occur on the
finer older estimates before these truncations.

To bound this work, the initial sparse arrays have squared
Frobenius norm $\tO(n^{1+s})$: each kept entry is within a
constant factor of its true magnitude. Restriction and logarithmic
rescaling preserve this bound since each parent member occurs
only once per copy sequence. Taking means and repeating them on
a group does not increase the squared sum by Jensen. Addition or
subtraction costs at most twice the sum of the two squared norms,
and thresholding only decreases it. For special rows, broadcast
only retained entries from the finer estimates with constant
relative accuracy. Charge all repetitions to the true expanded
terms in~\eqref{eq:t16-center}, each of squared sum
$\tO(n^{1+s})$ by the full $a,c$ stack bounds. Thus the number
of entries visited in scans, broadcasts and merges fits exponent
\[
                1+s+4\Delta+[.0004]\le 1.5+k+O(u),
\]
by division by the squared working cutoffs. Aggregating central
blocks on either side has the same bound by Jensen.

Finally $O(\tau_0)=o(n^{-2\Delta-[.00010]})$. Filter the dual
entries with constant slack at that last cutoff, reading all
diagonals directly. The error also suffices for the static
threshold and, after division by the center length, for the
initial lists since
$2\Delta+[.00012]-q-3\eps>q+20\eps$ for $q\le\Delta$.
This completes the construction.
\end{proof}

\section{Primal strips and dual separation}\label{sec:t17}

Fix a middle level $[.252]\le s\le[.495025]$. Recall that
$U=r/2$, $2\Delta=S-s$, $T=2\Delta+[.008]$,
$\rho_0=A_0-s$ and $r=1-s+2d$. Put
\[
 p=U+[.000001],\qquad \theta=n^{-p},\qquad
 p_*=\max\{c,p\},\qquad \theta_{\min}=n^{-p_*}.
\]
Scalar boxes have width $n^{-c}$ and all other strips have width
$\theta$. We use their minimum $\theta_{\min}$ for scalar scheduling,
norm bounds and counting.
We work in the compressed coordinates of the level. We use the entire
output library, including outputs later transferred to the direct map.
The two right sides $x$ that occur below are $Z\T z$ (zero extended)
for the point and $w_0+H\bar y$ for a probe with free entries, in the
notation of Sections~\ref{sec:t11} and~\ref{sec:t13}. Thus the primary
targets are respectively $E^o z$ and $Ex$. We refer to the full target
tuple as truth. The same linear constraints will serve both to correct
a display and to separate a load.

\paragraph{Scalar coordinates.}
Use the populations of Sections~\ref{sec:t14} and~\ref{sec:t15}.
Below $.365$ use the sampled construction on whole cells. From $.365$
on, use it on ordinary parts recentered on those parts, and use a second
construction on whole cells for pairs meeting a late member. Share
the primary entries across all populations. Write $C'$ for any one
of these sets in a cell of unit $D_c$, and $R^0$ for the routing
before extension, origin subtraction and transfers. For primary values
$v$ form
\[
 m_e=\min_{i\in C'}R^0_{ei},\qquad
 p_i=\sum_e (R^0_{ei}-m_e)v_e/D_c,\qquad
 t'_i=p_i-|C'|^{-1}\sum_{l\in C'}p_l.
\]
This realizes centered differences without storing a dense centered
row. Nonnegative coefficients missing at any member have minimum zero.
A scan counting occurrences and taking minima suffices. Each surviving
coefficient divided by $D_c$ is logarithmically bounded by flow between
$i$ and a minimizer. Store the $p_i$, a balanced binary tree of their
means, and the $t'_i$ obtained by subtracting the root. Store separate
balanced trees on the $t'_i$ for all requested block means. At a fork
use the proportions of leaves in the two children. Include every member
in a mean, regardless of center assignment.

Give primary coordinates base squared weights $d_e$, the rounded
incidences, tree nodes their numbers of leaves, and other individual
auxiliaries weight one. Denote these weights by $b_i$ and this linear
enlargement by $\mathcal E$. At each tree depth Jensen's inequality
charges a mean times its subtree size in squared norm to its leaves.
The root subtraction costs at most twice each of the two squared
terms, and Cauchy--Schwarz on a sparse leaf row charges its entries
to original incidences. Summing over depths and copies gives
\[
 \sum_i b_i(\mathcal E v)_i^2\le h^{O(1)}\sum_e d_e v_e^2.
\]
There is no additional price on a block. Round $2b_i$ up to a power
of four for the persistent weight. Keep it as $w_i$ if it covers
$b_i$ plus the surcharges of Section~\ref{sec:t13}. Otherwise raise
$w_i$ to that sum rounded up to a power of four for the state. In the
latter case $w_i$ is at most eight times the surcharge.

For each dictionary column $D_j$ add a scalar $y_j$ of target
$D_j\T x$. Treat it as raised, rounding $4$ plus its path incidence
count divided by $n^{[.5045]}$ up to a power of four. Here and below
a dictionary index includes its copy. The sampled size has exponent
$1-T$, and the second size has exponent
$b_*=1-1.6(.5-s)-.004371u<1-T$ on its range. Even counting all
terms in central averages, path incidences fit $1+2\Delta+[.00015]$
by Lemmas~\ref{lem:t15-closure} and~\ref{lem:t15-second-copy}.
The sum of raised weights is smaller than $n^{s+2c}$ by a power,
since
\[
 1-T<s+2c,\qquad
 1+2\Delta+[.00015]-[.5045]<s+2c,\qquad [.50490]<2c.
\]
The second comparison is tightest at $s=[.252]$. The last one
covers all the individual price bounds.

Add one vector variable $w$ with target $x$ per dictionary, with no
coordinate boxes on these vectors. Write $\mathsf W$ for the diagonal
metric with scalar entries $W_i=n^{\rho_0}w_i$ and a block $n^{A_0}I$
for each vector. Use $\|z'\|_{\mathsf W}^2=(z')\T\mathsf W z'$
and $\|r'\|_*^2=(r')\T\mathsf W^{-1}r'$. In particular the two
vector blocks are orthogonal even though their targets coincide.

\begin{lemma}\label{lem:t17-strips}
There are affine strips containing truth within one tenth of each
threshold. Their common homogeneous rows, with probe-specific frozen
pins omitted, have the following properties.
An error of any feasible display satisfies each common row within
twice its threshold. A homogeneous feasible label of metric norm at
most one gives primary values $v$ and, in each copy, a vector $w$
satisfying
\[
 |v_e|\le n^{-c},\qquad \sum_e d_ev_e^2\le n^{-\rho_0},
 \qquad \|w\|\le n^{-A_0/2}.
\]
Its actual centered values satisfy the witness, path and pin relations
of Sections~\ref{sec:t14} and~\ref{sec:t15} to $\tO(\theta)$.
\end{lemma}

\begin{proof}
First fix a common linear raw estimate of the scalar targets. Compute
the component on the local starting projection $L_0$ to grid accuracy
on both sides of the product. Cache the frame pairings with endpoints
and split inputs, including $Z$ on the point side. At local start
apply $Z\T$ to the implicit columns, combine their coefficients in
compressed space, then apply the full output array. The intermediate
materializations of Section~\ref{sec:t03} use width $[.4954]$ for the
accumulated corrections, with new columns applied through their own
thin factors. The final full application costs exponent $1+r$ at this
boundary, where $k=W-s$. A refresh starts again with zero.

For the point use the nested raw anchors of Section~\ref{sec:t05}
from $\min(a,k)$ down to zero in gaps at most $d$, ending at
the current slot. Include growth and survivor restarts, resetting
all finer anchors on a restart.
For an edge from time $i$ at clock $q''$ to time $l$ at clock
$q'\le q''$, let $\Pi_l$ project onto the explicit span at $l$.
Write the increment as
\[
 z(l)-z(i)=-\Pi_l z(i)+v_{il},\qquad
 v_{il}=z(l)-(I-\Pi_l)z(i).
\]
Apply the explicit shift through the cached columns to grid accuracy.
By Lemma~\ref{lem:t03-projected}, even at a crossing the remaining
argument has norm $O(n^{q''/2+t})$ before the contractions by
$Z\T$ and the complementary projection. Store one common linear
estimate of the increment on each edge until its child changes.
Use it on both sides of every raw relation. A single probe uses
one bounded argument up to logarithms, with $q'=0$.

After classification flatten the complementary left rows by a fresh
signed Walsh transform. Prescribe all primary and enlarged rows,
dictionary rows and the \emph{difference} of the two sides of every
witness average and every pin, including paths and central means.
The prescription concerns a probability bound, so dense linear
combinations need never be formed. Use the uniform and right-energy
mixture of Section~\ref{sec:t05} at height $W_d+q'$ on each
complementary right argument. Use the same weighted sample on all
rows of a product and enlarge its output linearly. If the padded
dimension is $m$,
a flattened prescribed row $l$ has entries at most
$h^{O(1)}\|l\|/\sqrt m$. With right argument $z_1$ and sampling mass
at least a constant times $(1/m+|(z_1)_i|^2/\|z_1\|^2)$, the rescaled
product is bounded by $h^{O(1)}\|l\|\|z_1\|$ and has second moment
at most $h^{O(1)}\|l\|^2\|z_1\|^2$. Return zero for zero argument.
The pilot implementation of Lemma~\ref{lem:t05-pilots} gives these
bounds up to logarithms. Draw fresh indices after fixing each
argument. Only the prescribed left rows require flatness.
Bernstein gives error $\tO(n^{-(W_d+q')/2})\|l\|\|z_1\|$.
Since $(q''-q')/2\le d/2$, summing along the anchor chain
at fixed program index gives simultaneous total error
$\tO(n^{-W_d/2+d/2+t})\|l\|$, also valid for a probe.
Apply split maps to the argument first, so the cost exponent is
$1+W_d+q'+O(t)$, with $q'=0$ for probes.

For $t'_i$ the left row after removal is exactly the centered
deviation $a_i$, by telescoping the original routing. The removed
part of any difference is already evaluated. Hence ordinary raw
errors are $o(n^{-c})$, and the errors on the prescribed differences
are $o(n^{-U-[.000002]})$ by the geometric residual bounds
$n^{-\Delta-[.000008]}$ for pins and $n^{-\Delta-[.000009]}$
for witnesses. Here $W_d/2-d-t>c$ and $c+\Delta>U+[.000004]$.
The same conclusions hold with negligible additive grid errors.

Keep absolute scalar variables and write $\dot g$ for their
deviations from raw. Impose both signs of each of the following
rows, with threshold $\theta_a=\theta$ unless specified otherwise.
\begin{itemize}
\item Bound each scalar deviation by $n^{-c}$ in absolute value.
On deviations impose each sparse leaf definition, each binary
averaging identity and each subtraction, bounding the residual.
\item For each witness law $P_{il}$ impose the residual
$\dot t'_i-\sum_l P_{il}\dot t'_l$. For every pin use
$L(\dot t')-\sum_j\lambda_j\dot y_j$, where $L$ takes the indicated
point, block mean or difference. This includes signed paths for the
sample tree, the whole-cell late pins and both kinds of central pins.
\item Center transferred primaries on their selected estimates and
frozen probe primaries on their frozen estimates, in absolute values.
Use the selected actions of Section~\ref{sec:t06} and the accuracy
proved in Section~\ref{sec:t18}.
\item On absolute entries impose $|y_j-D_j\T w|\le\theta$ in the
corresponding vector block.
\end{itemize}
Truth satisfies the defining identities and the absolute dictionary
relations exactly up to grid precision. The raw difference estimates
and selected and frozen accuracies give the stated slack on the other
rows. Changing raw changes only affine centers. Subtracting truth
proves the error assertion.

For homogeneous rows set all centers to zero. The boxes and metric
give the three bounds in the statement. At each fork a discrepancy
is bounded by the larger child discrepancy plus $\theta$. Thus all
computed means, centered entries and block means agree with the
enlargement of $v$ within $\tO(\theta)$. The witness weights sum to
one and path coefficient sums are logarithmically bounded. Substituting
$D_j\T w$ for $y_j$ and using the geometric residual times
$n^{-A_0/2}$ gives the claimed relations also for
$t_i=t'_i-a_i\T w$. Summing the tree differences uses only logarithmic
depth. Transferred entries have magnitude at most $\theta$. Setting
them to zero for display changes any normalized difference by
$\tO(\theta)$ by flow.
\end{proof}

\paragraph{Opening and repairing the primal variables.}
For the opening potential alone use the aligned binary decomposition
of Lemma~\ref{lem:t11-dyadic}. Partition the elapsed slots since
the later of refresh and local start into maximal aligned dyadic
intervals, longest first.
Keep the known initial constant fixed. In the original coordinates
split the change on $[i,l)$ as
\[
 z(l)-z(i)=-\Pi_l z(i)+v_{il},\qquad
 v_{il}=z(l)-(I-\Pi_l)z(i),
\]
where $\Pi_l$ projects onto the explicit span at $l$. Both partitions
telescope to the same point before sampling or gridding. An aligned
interval may straddle a raw restart, so we use only the disjoint
interval square bound here. Apply the known shift through the cached
columns, then enlarge it. For the remaining
target keep one zero-initialized variable per interval, for both the
base scalars and the vectors. Preserve the common prefix when the
partition changes and discard the old suffix. Include a zero-target
summand to allow updates even at initialization. Raised scalars use
a separate single variable initialized at raw each state, leaving
the unused base process intact. Probe bases and vectors start at
zero, raised entries at raw, and expire on replacement.

The potential is the sum of squared metric errors of the individual
summands in use or retained, excluding known constants. At each
length the opened intervals are disjoint. Their squared remainder
lengths sum to $\tO(n)$ by projected motion, including the bounded
reconstruction errors at both ends. The base enlargement has squared
operator cost $\tO(n^s)$ before multiplication by $n^{\rho_0}$,
by the weighted output bound of Section~\ref{sec:t11}. The vector
target map has bounded norm. A probe opens with bounded input norm
up to logarithms, and a raised opening costs at most
$n^{\rho_0-2c}\sum_{\rm raised}w_i$. Consequently all openings
together cost $\tO(n^{1+A_0})$, including the logarithmic installations
per state. Discards only decrease the potential.

Before use, including after a change of state, test signed strip
residuals to error at most $\theta_a/8$. If an estimate exceeds
$3\theta_a/4$, subtract from every active summand on the indicated
coordinates the corresponding entries of
\[
 c_*\theta_a\mathsf W^{-1}a,\qquad
 c_*=n^{\rho_0}/\log^{C_*}(2n),
\]
where $a$ is the unnormalized signed normal and $C_*$ is a sufficiently
large constant. Repeat until all tests pass, subject to the priority
rule below. The true signed residual exceeds $5\theta_a/8$ on a
repair. Thus the linear decrease is at least
$2(5/8-1/10)c_*\theta_a^2$. The scalar absolute sum and vector
length of $a$ are logarithmically bounded. The squared step, including
summand multiplicity, costs at most
$h^{O(1)}c_*^2\theta_a^2 n^{-\rho_0}$, so the decrease exceeds
$c_*\theta_a^2/2$ before vector rounding. A passing display is
feasible. Use it throughout the inspection and compute all updates
from the same pre-update values. Discarded entries need no final repair.

\begin{lemma}\label{lem:t17-search}
Let $\mathcal A$ consist of zero and both signs of $a/\theta_a$
for the common rows, including transferred pins and excluding frozen
pins. For a raw greedy row $b$ and trial scale $D_0$ covering the
absolute test, let $u_L=R_s b/D_0$ extended by zeros. Put
$\delta=n^{-\eps}$. In at most $\lceil n^{[.49502]}\rceil$
Frank--Wolfe steps one obtains either
\begin{equation}\label{eq:t17-split}
 u_L=r'+\delta y,\qquad \|r'\|_*\le2\delta,\qquad
 y\in\operatorname{conv}\mathcal A
\end{equation}
or a homogeneous feasible label of metric norm at most one pairing
with $u_L$ by at least $\delta/8$.
\end{lemma}

\begin{proof}
Start with $y=0$ and step number $i=1$. Set
$r'=u_L-\delta y$, $v'=\mathsf W^{-1}r'$ and $d'=\|r'\|_*$.
Stop with \eqref{eq:t17-split} at $d'\le3\delta/2$.
Otherwise find an atom $A$ and an upper bound $H$ on the maximum
of $A\T v'$ over the atoms, with $H-A\T v'=o(\delta^2)$.
If
\[
 u_L\T v'>\delta H+(d')^2/3,
\]
return $v'/(2\max(d',H))$. Indeed the denominator controls both
the metric and the strips. If $H\ge d'$ the pairing exceeds
$\delta/2$, and otherwise it exceeds $d'/6$. These comparisons
allow additive $o(\delta^2)$ errors in scores, squared norms and
pairings. Use upper enclosures for the normalizing quantities,
and allow the stop test a corresponding squared-norm tolerance.
All assertions concern the true metric.

On failure replace $y$ by $(iy+A)/(i+1)$ and increment $i$.
The failed inequality gives
$\langle r',u_L-\delta A\rangle_*\le.4(d')^2$, where the inner
product uses $\mathsf W^{-1}$. As in Section~\ref{sec:t10}, round
the reciprocal of each exact positive test denominator upwards
to the least power of two at least that large, a factor less
than two. Use the same factor in the test and its attaining
direction. Thus $D_0\ge n^{-U-3t}\|R_s b\|_1$,
so $\|u_L\|_1\le n^{U+3t}\le n^{p_*}$.
Each atom has scalar absolute sum $\tO(n^{p_*})$. Only dictionary
strips have a vector part, of length $\tO(n^p)$, since their
width is $\theta$ and box atoms are purely scalar. As $w_i\ge1$
and $A_0\ge\rho_0$, the squared dual norms of the load and every
atom are $\tO(n^{2p_*-\rho_0})$. Throughout the middle range,
\[
 2p_*-\rho_0
 =\max\{2c-A_0+s,\,1+2d+2[.000001]-A_0\}\le[.495014].
\]
Indeed the first term increases to $[.495014]$ at $s=[.495025]$
and the second equals $1/2-.0049889998u$. Allowing $[.495015]$
for logarithmic losses, expansion of the new squared residual gives
\[
 (d'_{\rm new})^2\le
 \frac{i^2+.8i}{(i+1)^2}(d')^2+
 \frac{O(n^{[.495015]})}{(i+1)^2}.
\]
Multiply by $i+1$ and sum. The resulting harmonic numerator divided
by $i$ is $o(\delta^2)$ at the step cap since
\[
 [.49502]-[.495015]-2\eps=(.000005-2\cdot10^{-8})u>0.
\]
The initial zero is counted in the average, so the returned
combination always belongs to the indicated hull.

Start at the maximum of the score $M_0$, the mass floor
$Q^{-200}\|b\|_1$ and the other tests of Section~\ref{sec:t10},
including all absolute tests. Handle a zero row before division.
Double until every middle level gives \eqref{eq:t17-split}. A
polynomial increase makes the zero combination suffice on every
level, hence only logarithmically many trials occur. On an increase
use the last failed label, at half the final scale, with primary
part $v$ zeroed on transfers. Set
\[
                    \phi=n^{5\eps}R_s\T v.
\]
Transferred entries have zero load, so $b\T\phi\ge
n^{5\eps}\delta D_0/16>n^tD_0$. Without an increase use the
original winner. Retain the successful decompositions, negating
them on a negated guard. The common rows stay fixed through the
state. Scale comparisons use exact linear forms and doubling.
Compute bounded normalized ratios to grid precision and absorb
any load discrepancy into $r'$ using the stop slack.

By Lemma~\ref{lem:t17-strips} omitting $\delta y$ costs at most
$2\delta$ against either feasible error. On frozen entries the
difference between using the full error and the free loss is
$\tO(n^{U+3t}\theta)=o(K^{-10})$. For a gradient subtract
$\mathsf W^{-1}r'$ from each active summand, with level multiplier
$\beta_s$ for the point or the winning sign for the probe.
The linear decrease uses the error of the sum and the quadratic
penalty is $\tO(\delta^2)=o(K^{-10})$.
\end{proof}

\begin{lemma}\label{lem:t17-heaps}
After setup of exponent at most $1+[.50401]$ per state or
installation, the scalar queues and dual vector scores take
$\tO(n)$ expected work per search. The scalar queues for primal
gradients and repairs take $\tO(nT_*)$ expected work on stopped
prefixes with $\tO(T_*)$ expected total repair decrease, where
$T_*=\lceil n^{1+W_d+40t}\rceil$. The normalized score errors in
the search are $o(\delta^2)$ simultaneously with high probability.
\end{lemma}

\begin{proof}
Store forward rows and reverse incidences. Each scalar support has
exponent at most $[.50401]$ by the list sizes $h_c=[.504]-2\Delta$
and $s+2q+[.000001]$ for $q\le\Delta$. The tree roots used once
per member have weight at least their multiplicity. The original
incidences, bounded-degree path endpoints and surcharged dictionary
coordinates therefore give reverse counts $\tO(w_i n^{[.5045]})$,
apart from long witness lists treated below. The small-cell reverse
count alone fits $[.504]$. At setup compute all primal scores.
Start each dual heap with implicit zeros, touching just primary
loads and their incident rows, of total size $\tO(n)$. Clear only
touched entries at the end of a trial.

Maintain each scalar score using copies of the current coordinates.
Refresh a copy once its displacement from the last copy reaches
$\theta_{\min}/\log^{C_1}(2n)$, with an additional factor
$n^{-5\eps}$ in dual trials. Since $\theta_{\min}/\theta_a\le1$
and the unnormalized row absolute sums are logarithmically bounded,
choosing $C_1$ large makes the copy error in threshold units below
$1/32$ in the primal heap and $o(\delta^2)$ in the dual heap,
including on boxes. Maintain signed maxima, keeping the vector
contribution to a dictionary strip separate.

Read actual entries and exact row coefficients for a selected
update. Here exact coefficients mean those of the common stored
dyadic rows of Section~\ref{sec:t22}. Round each row once on a
fine mesh. At a fork round one proportion and take the other
to be its complement. For a witness
law round masses down and add the missing mass to a largest entry,
preserving nonnegativity and total mass one. With support size $m$
and mesh $\lambda$, the total coefficient error is at most
$2m\lambda$. Choose the mesh so that this bound times the polynomial
coordinate bound is below the smallest reserved strip slack, allowing
also for subsequent normalizations and the capped number of uses.
Use identical rows for scores and updates. Exact oracle comparisons
remain separate.

In the dual keep the integer numerator $iy$ on a common grid.
Between touches each scalar coordinate of $v'$ is constant plus
a constant divided by $i$. Binary search its next mesh crossing
on the remaining integer times and schedule it in a priority queue.
At a touch first process the denominator change, then the numerator
change and reschedule. Clear denominators in comparisons. Maintain
the three coefficients of the squared scalar norm as a quadratic
in $1/i$, and the two for the load pairing, updating only touched
coordinates. The sum of absolute coordinate changes weighted by
$w_i$ is $\tO(n^{p_*-\rho_0})$ per trial. Indeed inverse weighting
cancels $w_i$ and leaves $n^{-\rho_0}$. The scalar absolute sums
of a new atom and the old average are both $\tO(n^{p_*})$, so
each of the two changes costs $\tO(n^{p_*-\rho_0}/(i+1))$.
Sum harmonically. The same total bound holds per primal gradient
by the load and atom bounds, including summand multiplicities.

For a long witness list at stage exponent $e>\rho+2q$,
Lemma~\ref{lem:t14-lists} gives reverse count
$\tO(n^{s+4q+16\eps})$ and a coefficient bound
$O(n^{-e+[.000026]})$. Here
\[
 s+4q-e/2\le s+3\Delta-\rho/2<[.496].
\]
Group reverse lists by stage and exponent $e$, so that the
selection probability below is common within each list.
Serialize changed copies and merge repeated incidences in each row.
The center term is direct. For a copy change $\Delta x$ put
$D=|\Delta x|/\theta$ in witness strip units. Sample each distinct
affected witness row independently with probability
$\pi=\min(1,Dn^{-e/2+[.001]})$ rounded upwards dyadically.
Add the signed normalized increment divided by $\pi$ on a hit.
Handle $\pi=1$ exactly without counting hits. In a static reverse
list generate successive hits by geometric gaps, inverting
$(1-\pi)^l$ by binary search with repeated squaring and a fresh grid
uniform. With the polynomial cap, inverse-polynomial absolute errors
chosen below the union allowance couple all such choices to the
exact choices. Recompute a row exactly from the copies, including
the new value, at $m_e=\lceil n^e\rceil$ random hits. Clear its
counter. Rebuilding costs $\tO(m_e)$ and is charged to those hits.
Thus conditional expected work including rebuild credits is
$\tO(1+Dn^{[.498]})$ per change.

For the accuracy proof stop a row also if the cumulative probabilities
$P$ of the random hits since rebuilding exceed $3m_e$ before the
counter $N$ reaches $m_e$. This extra stop need only be used in the
analysis. Since a Bernoulli hit $X$ satisfies
$\E[\exp(-X)\mid\text{past}]=1-(1-\exp(-1))\pi$, the process
$\exp((1-\exp(-1))P-N)$ is a nonnegative supermartingale starting
at one. At the extra stop its value is at least
$\exp((3(1-\exp(-1))-1)m_e)$. Stopping at the cap thus bounds
the probability by $\exp(-\Omega(m_e))$. Before either stop the
centered error increment has magnitude at most
$n^{-e/2-[.00096]}$ and conditional variance at most $\pi$ times
the square of this bound, since the unsampled increment is bounded
by $Dn^{-e+[.00003]}$. Summed variance is $O(n^{-[.00192]})$.
The conditional Bernstein bound of Section~\ref{sec:t01} gives error
below $n^{-[.0001]}$ on every prefix with high probability, by a
union over rows, prefixes and possible rebuild starts. Each rebuild
resets the error to zero. This argument permits subsequent updates
to depend on the heap.

Let $V_s$ be the weighted scalar variation from initialization
of the copies. Between successive refreshes of a coordinate the
variation covers the displacement of its copy. Thus the additive
one per long-list crossing costs $\tO(V_s n^{5\eps}/\theta_{\min})$
in total, while the $Dn^{[.498]}$ terms cost
$\tO(V_s n^{[.498]}/\theta)$ since $w_i\ge1$. Including the
direct reverse lists, conditional summation bounds the expected
refresh cost by $\tO((\E V_s)n^{[.5045]+5\eps}/\theta_{\min})$.
Direct touches and refreshes per trial or gradient fit by
\[
 [.49502]+[.50401]<1,\qquad
 [.5045]+2p_*-\rho_0+5\eps\le 1-.00048595u<1.
\]
In the primal a repair has weighted scalar variation at most
$h^{O(1)}c_*\theta_a n^{-\rho_0}\sum_{i\ {\rm scalar}}|a_i|
=\tO(\theta_a)$ by the row bound and summand multiplicity.
At each level both the count and the variation in mesh units are
paid for up to logarithms by
\[
 1\le\frac{\theta_a}{\theta_{\min}}
 \le\left(\frac{\theta_a}{\theta_{\min}}\right)^2
 =\frac{c_*\theta_a^2}{c_*\theta_{\min}^2}.
\]
Since $(c_*\theta_{\min}^2)^{-1}=\tO(n^{2p_*-\rho_0})$, the
expected sum is $\tO(T_*n^{2p_*-\rho_0})$ by the repair decrease,
hence at most $T_*n^{[.49502]}$ for large $n$.
Use this last bound for direct touches and the unrelaxed exponent
$2p_*-\rho_0$ for refreshes.

\paragraph{Vector scores.}
Use the tables of Section~\ref{sec:t16} separately in the two
blocks. A vector atom affects a single column. The box atoms have
zero vector part, so only width $\theta$ enters here. In normalized
scores the Gram multiplier before averaging has magnitude at most
$n^{2U+2[.000001]-A_0}\le n^{2\Delta+[.000002]}$.
Consequently dropping entries below $n^{-2\Delta-[.00010]}$
and using the table accuracy costs $o(n^{-6\eps})$ even after
averaging. For sampled noncentral outputs the retained degree has
exponent at most $[.495]$, by
$s-T+4\Delta+[.00020]<[.495]$, including inputs from the central
rectangle. Add the sparse column to the numerator and use denominator
events at mesh $n^{-5\eps}$ in score units as above. Direct touches
fit $[.49502]+[.495]$, and summed variation fits
$[.495]+2\Delta+[.000003]$ by the harmonic sum.

Treat the sampled central outputs and all second-copy outputs as
central. In each prepared column group retained entries by dyadic
magnitude $n^{-v}$, taking logarithmically large entries in the top
range $v=0$. On step $i$, after choosing the atom, sample each
whole class with fresh probability
\[
                p_{iv}=\min(1,n^{4\Delta-2v+[.0004]}/i)
\]
rounded upwards dyadically, dividing its contribution by the actual
probability. For a fixed output and prefix of length $l$, divide
each numerator increment by $l$ for the error analysis. Its
unweighted magnitude before this division fits
$2\Delta-v+[.000003]$. For $p_{iv}<1$ the centered divided
increment is therefore bounded by
$O(n^{-2\Delta+v-[.000397]})$ using $i/l\le1$.
The sum of conditional variances is at most
\[
 O\left(n^{2[.000003]-[.0004]}
                 \sum_{i\le l}i/l^2\right)=O(n^{-[.00039]}).
\]
Since $v\le2\Delta+[.00011]$, conditional Bernstein gives error
below $n^{-[.0001]}$ uniformly by a union over prefixes and outputs.
The true denominator $l+1$ only reduces this bound. The stack
estimate gives class size $\tO(n^{s+2v})$, so expected touches
fit $s+4\Delta+[.0004]<[.996]$. For denominator events each score
has magnitude at most $\tO(n^{2\Delta+[.000003]})$ by the prefix
bound. Sum the changes due to the denominator harmonically, paying
numerator jumps directly on touches. Including mesh crossings the
exponent is at most
\[
 \max\{[.496]+4\Delta,b_*+2\Delta\}+[.00001]<1
\]
with the second term used only for $s\ge.365$. Here the sampled
central count fits $[.496]+2\Delta$. Stop the work analysis at the
first accuracy failure, allowing the last touches.

Finally precompute exact diagonals to grid precision. For the vector
part $y_v$ of the average and incoming vector part $A_v$ use
\[
 \|(y_v)_{\rm new}\|_*^2=
 \frac{i^2\|y_v\|_*^2+2i\langle y_v,A_v\rangle_*+
                       \|A_v\|_*^2}{(i+1)^2}.
\]
Read the cross term from the incoming score \emph{before} adding
the atom, undoing the factor $-\delta$ since the load has no vector
part. The diagonal is exact. At any final denominator $l+1$ the
propagated cross weights sum to $\sum_{i\le l}2i/(l+1)^2\le1$.
Multiplying back by $\delta^2$ gives $o(\delta^2)$ squared residual
error. Use the heap maximum plus the uniform error allowance for
$H$. The returned vector is represented by its true column
coefficients, independently of the approximate scores.
\end{proof}

\begin{lemma}\label{lem:t17-motion}
The primal vector updates implement the mean gradient with additional
expected squared cost $o(K^{-10})$, and give conditional expected
decrease at least $c_*\theta_a^2/3$ on ordinary repairs.
For the second copy, the estimated signed discrepancies in units
of $\theta$ have uniform error $o(B)$ with high probability,
where $B=n^{-c}/\theta$.
On stopped prefixes with expected total potential expenditure
$\tO(T_*)$ the expected number of vector actions per copy is
$\tO(T_* n^{2\Delta+[.00004]})$. Beyond setup the second-copy
projection work per unit of $T_*$ has exponent at most
$b_*+3\Delta+[.0011]<1$.
\end{lemma}

\begin{proof}
Put $\xi_v=n^{-U-[.00003]}$. On a dictionary repair round its
vector coefficient to neighboring multiples of $\xi_v$ with
unchanged mean. Use the same outcome on every open summand. Other
ordinary repairs have zero vector part. On a gradient, let $L_1$
be the absolute coefficient sum after inverse weighting and all
multipliers. It is $\tO(n^{U+[.000001]-A_0})$ by
\eqref{eq:t17-split}. Randomly round $L_1/\xi_v$ to adjacent
integers with the same mean, then draw this many independent columns
with probabilities proportional to absolute coefficients, using
their signs and step $\xi_v$. Skip zero sums. Prepare the distribution
from the atom list. Draw these coins after all inspection and update
decisions. The conditional variance for fixed count is bounded by
the count times $\tO(\xi_v^2)$, and the count variance is at most
its mean. Thus the extra expected metric square is
$\tO(n^{A_0}\xi_v L_1)$, including multiplicities. This is
$o(K^{-10})$ for gradients and $o(c_*\theta^2)$ on a repair with
$L_1=c_*\theta n^{-A_0}$. This proves the decrease. The expected
draw counts are bounded by $L_1/\xi_v$ in each case. Summing the
repair counts with their decrease gives at most
$\tO(T_* n^{-A_0}/(\theta\xi_v))$, which also bounds the gradient
count up to logs since $2U-A_0\le2\Delta$. A repair takes at most
one nonzero step since $\rho_0-A_0+[.00003]<0$.

Use exact Gram actions on the first dictionary. Store each open
component and its actions separately, adding and deleting these
arrays at boundaries. Initial or shifted actions can be formed in
exponent $1-T+r$, and a column update and strip scan cost
$\tO(n^{1-T})$. This fits because $2\Delta+[.00004]<T$.
On the second dictionary keep the actual compressed vectors, forming
each draw in exponent $r$ and evaluating the initial summed actions
exactly. This direct vector work fits since $r+2\Delta+[.00004]<1$.
Within a run of fixed raw values put
\[
 z_i'=(D_i\T w-\mathrm{raw}_i)/\theta,\qquad
 V=\max_i |z_i'| ,
\]
where $w$ is the sum and $\mathrm{raw}_i$ is the dictionary scalar
estimate. Since $U$ is smallest at $s=[.495025]$, we have
\[
 B=n^{p-c}\ge n^{-.0000014999u},\qquad
 \frac{\xi_v}{\theta B}=n^{c-U-[.00003]}
 \le n^{-.0000275001u}.
\]
Before ordinary primal tests take a maximizing index $i$ for
$\widehat V=\max_j|\widehat z_j'|$ and give it priority if
$\widehat V>3B$. The uniform error $e=\max_j|\widehat z_j'-z_j'|$
is $o(B)$ by the renewal estimate below. Thus $|V-\widehat V|\le e$.
On a trigger the selected sign is correct and
$|z_i'|\ge\widehat V-e>2B$, with $|z_i'|\ge V-2e\ge V/2$.
Otherwise $V\le4B$.

Move each active vector summand by $-\xi_v D_i$ times the selected
sign. The raw error is $o(n^{-c})=o(B\theta)$, so the signed
pairing of $D_i$ with $w-x$ is at least $\theta V/3$.
The squared steps cost $\tO(n^{A_0}\xi_v^2)$ including multiplicity,
which is $o(n^{A_0}\xi_v\theta V)$ by the ratio above. The decrease
is therefore $\Omega(n^{A_0}\xi_v\theta V)$. The expected sum of
$V$ on priority steps is $\tO(T_* n^{2U-A_0+[.000031]})$.
Dividing by $2B$ bounds the expected number of these steps by
$\tO(T_*n^{2\Delta+[.00004]})$ since $2U-A_0\le2\Delta$ and
$.000031+.0000014999<.00004$. This test has no role in the dual.

\paragraph{Displacement.}
Measure the summed vector in $\theta$ units and count only changes,
combining all draws of a gradient. Its coefficient absolute sum
fits $2\Delta+[.00004]$ and its length fits $\Delta+[.00006]$
with high probability. For length, the mean is bounded by
$\tO(n^{-A_0/2}/\theta)$ by the dual norm. Conditioning on either
count changes it by at most one draw up to logs. The centered
second moment is bounded by the count times
$\tO((\xi_v/\theta)^2)$, and changing one draw changes the length
by $O(\xi_v/\theta)$ up to logs. Bounded differences gives the
claim. Check this event only after the entire step.

Give gradients auxiliary duration $\lceil n^{2\Delta+[.00004]}\rceil$
and other changes duration one. Charge a gradient $n^{3\Delta+[.0002]}$,
a nonzero ordinary repair $n^{\Delta+[.0001]}$, and a priority
step $n^{[.0001]}V$. Total expected charge is
$\tO(T_* n^{3\Delta+[.0003]})$. Each charge covers the squared
increment and the starting discrepancy times duration. Indeed
$V\le4B$ off priority steps and $B\le n^{\Delta+[.000002]}$.
On a priority step $n^{[.0001]}V>2n^{[.0001]}B$, which tends
to infinity by a power, whereas the squared increment in these
units is $\tO((\xi_v/\theta)^2)=o(1)$.

For any interval of duration $m$, expand squared distance from its
initial point of discrepancy $V_0$. At each change the cross term
is at most twice the absolute coefficient sum times $V_0+V$,
by subtracting the same raw value in each column pairing. Hence
squared distance is at most logarithms times the interval charge
plus $\tO(mV_0)$. Choose a step meeting the first half of elapsed
duration with minimum starting discrepancy. Its discrepancy times
$m$ is at most twice the duration-weighted discrepancy sum, hence
covered by the interval charge. Apply the expansion from that step
to the end. Recurse strictly before that step, on duration at most
$m/2$. The triangle inequality over logarithmically many suffixes
bounds squared displacement by the total interval charge up to logs.
This choice also handles a single long step straddling the midpoint.

\paragraph{Renewal.}
Set nested anchors initially at the starting vector, with radii
$n^y$ from $y=0$ in gaps at most $[.0001]$ to a fixed polynomial
bound larger than all capped motion. On exceeding a radius renew
that anchor and all finer ones to the current point. Store differences
to the next coarser anchor and evaluate the finest remainder at
each change. The sum telescopes from the exact initial action.
At an independent crossing of radius $n^y$ the elapsed interval
pays $n^{2y}$ up to logs by the preceding bound. These intervals
are disjoint at fixed radius, including restarts due to coarser
crossings. Finer renewals forced at the same time have zero mutual
differences.

Flatten each fixed dictionary row once by signed Walsh rotation.
For a renewed difference of norm at most $n^{y'}$ to the parent,
$y'\le y+[.0001]$, take fresh uniform coordinate averages of height
$2y'+[.0006]$, or evaluate exactly if this exceeds $r$.
For a flat row and arbitrary difference, the variance per rescaled
draw is at most logarithms times $n^{2y'}$, by the flat entry bound.
Conditional on the past and the fixed difference, an average
therefore has variance $\tO(n^{2y'}/n^{2y'+[.0006]})
=\tO(n^{-[.0006]})$. Chebyshev bounds
the probability of error above $n^{-[.0002]}$ by
$\tO(n^{-[.0002]})$. Take the median of $O(h)$ independent
averages with a sufficiently large constant. A majority of
failures then has probability below any prescribed inverse
polynomial. Union over all capped draws and rows. The radius list
has fixed length at fixed program index, so the summed error
in threshold units is $O(n^{-[.0002]})=o(1)$ uniformly over all
rows and times. It is $o(B)$ since
$n^{-[.0002]}/B\le n^{-.0001985001u}$.
The finest remainder uses $y'=0$. Distance tests and transforms
cost $\tO(n^r)$ per change. Scan dictionary strips after changes,
using scalar heaps between them. Dividing the sampling cost by
the crossing charge gives excess at most $2[.0001]+[.0006]$.
The resulting exponent per unit of $T_*$ is
\[
 b_*+3\Delta+[.0011]
 =1-.1(.5-s)-.0107275u<1.
\]
Here the formula for $b_*$ is used only on the second-copy branch.
All estimates apply up to the first failed accuracy test. The
conditional charges use the decision to perform a step before
its random outcome, as required for the stopped sum in
Section~\ref{sec:t20}.
\end{proof}

\section{Signing and installing a separating label}\label{sec:t18}

We prove the pairwise guarantee \eqref{eq:t10-coverage} for a
winning test. In the middle let $v$ be the primary label of
Lemma~\ref{lem:t17-search}, keeping its transferred entries for
the centered calculations and suppressing them in the pullback
$\phi=n^{5\eps}R_s\T v$. Use $w$ for the vector label of whichever
copy is under consideration. As in Section~\ref{sec:t11}, write
$X_i$ for a compressed point, $L_0$ for the local starting projection,
$L=L_D+\proj_H$ for the current projection and $Y_i=(I-L)X_i$.
An input $p$ has ideal response $(Y_i-Y_l)\T p$ on a pair. Write
$D'_{il}$ and $D_{il}$ for its transformed and physical lengths.
All additional middle families below have a common factor
$\Lambda=n^{[.000002]}$. Apply it once, after constructing a family.
This leaves power slack over $n^{5\eps}$ and logarithmic losses.

\paragraph{Signing rule.}
For each family of columns $p_j$ draw independent uniform signs
$\sigma_j$ and use $\sum_j\sigma_jp_j$ as a single input. Use
independent families and $O(h^2)$ repetitions. Conditional on the
columns, for any fixed scalar responses $z_j$ put $Z=\sum_j\sigma_jz_j$
and $m=\sum_jz_j^2$. Expansion gives
\[
 \E Z^2=m,\qquad
 \E Z^4=\sum_jz_j^4+6\sum_{i<j}z_i^2z_j^2\le3m^2.
\]
For $m>0$ the contribution to $\E Z^2$ from $Z^2>m/2$ is at least
$m/2$. Cauchy--Schwarz therefore gives
$\Prb\{Z^2>m/2\}\ge1/12$. Thus on every pair some repetition
achieves at least a constant times the Euclidean norm of its response
list. Also, by sign tails, on each prescribed unit row the signed
input is bounded up to logarithms by the row's response norm, and
its squared length by logarithms times $\sum_j\|p_j\|^2$, by applying
the same tail to the coordinates and summing. Prescribe derivative
errors, old inspection covectors and reference rows before drawing
the signs. Union over pairs, rows and repetitions conditional on
the preceding transcript, then over the capped installations. This
gives simultaneous conclusions before selecting any winning sign.

Start every installation with the frame and floor families of
Section~\ref{sec:t11}. Independent block signs of magnitude $Q^{-240}$
separate distinct blocks by $2Q^{-240}$ on some repetition. This
covers $D'_{il}\le Q^{-250}$ by flow and the label boxes, with
negligible physical error. On larger pairs use signs of magnitude
$n^{-U-t}$ on the compressed axes, including private axes.
Their norm is $\tO(n^{-t})$, and their ideal gap on some repetition
is $\Omega(n^{-U-t}D'_{il})$. Thus the frame covers, even after
multiplication by $n^{5\eps}$ and logarithms, any contribution
bounded before multiplication by
\[
                 \tau D'_{il},\qquad \tau=n^{-U-[.00000025]}.
\]
The ordinary transformed tolerances are smaller than the frame
response by a power.

\begin{lemma}\label{lem:t18-coverage}
On the events of Sections~\ref{sec:t13}--\ref{sec:t17}, every
middle pair reduces to the following ideal response tests. For
exceptional pairs use first directions and the successive prices.
For other pairs use the appropriate vector label, the cell first
directions, group exits and terminal endpoints. Each contribution
above the frame allowance is covered up to logarithms before the
common factor $\Lambda$.
\end{lemma}

\begin{proof}
Call a pair exceptional if it touches a bad point or an additional
projection mark. Request all nontransferred outputs with
$|v_e|\ge\tau$. The absolute contribution of the others is at most
$\tO(\tau D'_{il})$ by flow. In a dyadic bin
$|v_e|\asymp n^{-b_1}$ the requested incidences number at most
$\tO(n^x)$ for $x=2b_1-\rho_0<[.49502]$, since
$\sum d_ev_e^2\le n^{-\rho_0}$. Use the request rectangle of
Section~\ref{sec:t13} and retain the individual multipliers
$|v_e|$.

For one such output let $\omega=|R_{s,ei}-R_{s,el}|$, ordering
the endpoints with the larger absolute incidence first. All
nonzero surviving incidences are original ones at good points,
since outputs meeting bad columns after extension are transferred.
Two bad endpoints give zero. Write $\tau_i$ for the good point
divisor, $N_i=X_i/\tau_i$. Include $|v_e|N_i$ once per requested
incidence. Suppose $|v_e|\omega>\tau D'_{il}$.
Then $\omega\le\tO(\min(\tau_i,D'_{il}))$, so $\tau_i$ exceeds
the small-length cutoff. By survival
$\|Y_i\|\ge h^{-O(1)}\tau_i$ and $\|Y_i\|=\tO(\tau_i)$.
The response before weighting is
$(\|Y_i\|^2-Y_i\T Y_l)/\tau_i$. Either it has magnitude at least
$\|Y_i\|^2/(2\tau_i)$ or $|Y_i\T Y_l|\ge\|Y_i\|^2/2$.
In the latter case $Y_l$ also passes the length cutoff and
\[
 d_{il}=\frac{|N_i\T Y_l|}{\|Y_l\|}
 \ge h^{-O(1)}\frac{\tau_i}{\tau_i+D'_{il}},
 \qquad d_{il}D'_{il}\ge h^{-O(1)}\omega.
\]
Thus $d_{il}$ passes the $n^{-\Delta-2\eta}$ list cutoff by
$|v_e|\le n^{-c}$ and $U+[.00000025]-c<\Delta-[.000003]$.
Use the fitted difference of $X_i-X_l$ after explicit removal,
divided by the length estimate and multiplied by $|v_e|$ times
the correlation estimate. The subtracted fit lies in the current
span, so its projected response has magnitude
$\Omega(|v_e|d_{il}D'_{il})$ up to the length distortion.
Apply Lemmas~\ref{lem:t13-prices} and~\ref{lem:t13-sparse-sum}
to the price containing the pair. The first price includes bad
rights, severe marks and growing correlations. Subsequent prices
use the first new mark on either endpoint. In a correlation bin
$n^{-z}$, failure of frame coverage gives
$z\le U-b_1+[.00000025]+O(\eta)$, hence
$x+2z\le S+[.00001]$ as required there.

For clarity, if $C_e$ is the squared cost assigned to a requested
output before discount $n^{-R}$, the diagonal surcharge gives
$\sum_e v_e^2 C_e\le\tO(n^{R-\rho_0})$. First directions cost
$\tO(n^{-\rho_0})$ before $\Lambda^2$. For $R=[.0098]$ the norm
saving after signing and scaling is at least $\Delta+[.00007]$
since $\rho_0/2-\Delta=.004981u$. For a later threshold $v'$
use $R=2v'-[.001]$ and the saving
$P_0=c-s/2-v'+[.001]/2-[.000004]$ of Section~\ref{sec:t13}.
These estimates use actual squared costs, so no union of marked
rights has to be expanded.

Now take two good unmarked points above the floor. Choose a padded
cell at the first dyadic radius $D_c$ above their pre-final distance.
Survival compares $D_c$ and $D'_{il}$ up to logarithms. Use the
sampled population for two ordinary members and the whole-cell
second copy for a pair meeting a late member when that copy exists.
Within this population let $a_i$ be the centered local point in cell
units, $t'_i$ the centered primary value and $t_i=t'_i-a_i\T w$.
On good points origin subtraction cancels and the transfer pins
cost $\tO(\theta)$ in cell units. The final deviation marks give
\[
 \left\|(a_i-a_l)-(Y_i-Y_l)/D_c\right\|
                  \le\tO(n^{-\Delta-[.0001]}).
\]
Include the single column $w$ with its own sign for each copy.
Since $\|w\|\le n^{-A_0/2}$, the normalized difference to cover
before scaling satisfies
\[
 \frac{(R_s\T v)_i-(R_s\T v)_l}{D_c}
   = t_i-t_l+\frac{(Y_i-Y_l)\T w}{D_c}+\tO(\theta).
\]
Both endpoints here use the same vector. If both residual magnitudes
are below $\tau$, the frame covers their difference. Otherwise take
the larger in absolute value as center in its bin. In the late
copy each late residual is $\tO(\theta)$ by its pin, so the other
endpoint is the only possible active center.

To implement this test, expand the vector coefficient list from
Lemma~\ref{lem:t17-search} in exponent $[.49502]+r$. Its absolute
sum is $\tO(n^{U+[.000001]-A_0})$ since the factor $\delta$ in
the numerator cancels against the lower bound on the normalization.
At local start flatten the fixed dictionary and endpoint vectors
in common coordinates by signed Walsh rotation in exponent $1+r$.
Use one linear sample of uniform coordinates at height
$4\Delta+[.0003]$. Products of two fixed flattened coordinates
rescaled by the dimension are logarithmically bounded for bounded
vectors, so Bernstein gives simultaneous pairwise error
$O(n^{-2\Delta-[.00012]})$. Evaluate the chosen combination on
the sampled coordinates before taking all pairings. Its total
error on each $a_i$ is $o(\theta)$ since $2U-A_0\le2\Delta$.
The cost at use is $1+4\Delta+[.0003]$. Use these same estimates
in all bins and means, allowing the vanishing error in the threshold
gaps of Lemma~\ref{lem:t14-cells}.

At the first active depth $q$ multiply the family by $n^{-b_1}$.
The active blocks have total size at most
$n^{2b_1-\rho_0-2q+4\eps}$. In large cells the central block
mean is pinned and cannot be active there. For a noncentral center
include $n^{q+5\eps}a_i/\|a_i\|$. Its response on the projected
difference in cell units is bounded below by a constant unless
$|a_i\T a_l|\ge\|a_i\|^2/2$, by the length lower bound
$n^{-q-3\eps}$ and the final mark. All such failures occur in the
initial list. Small cells start with the whole cell. Use the
entire remaining list of each active center, restricted to late
witnesses on the second copy. By Lemmas~\ref{lem:t14-lists}
and~\ref{lem:t14-sampling}, the witness relations and sampled
differences leave only the group exits and at most
$n^{2b_1-[.000090]}$ terminal endpoints per bin. On the second
copy every diffuse row averages pinned late witnesses, so its
center cannot be active. A group exit has response at least one
before projection with the slack of the list test. Its squared
length is at most $n^{2\Delta+[.00006]}$, so the projection loss
is $o(1)$. The terminal response and the preservation of these
bounds under signing are proved next.
\end{proof}

\begin{lemma}\label{lem:t18-signing}
With high probability every installation yields a polylogarithmic
list of probes. For every passing proposal throughout its lifetime,
\[
 |B'_i-B'_l|=o(K^{-5})D_{il}\quad\text{for each probe},\qquad
 |\phi_i-\phi_l|^2\le\sum_{B'}(B'_i-B'_l)^2
\]
simultaneously for all pairs. The group and terminal inputs have
norm saving $[.000035]$ and saving $[.126]$ on prescribed unit rows.
Installation takes exponent $1.5+O(u)$ per slot up to logarithms.
\end{lemma}

\begin{proof}
Separate the families by level, scale, bin, copy, depth and list
stage. These choices cost only logarithmic powers at fixed program
index. The vector label uses ordinary checks since
$c+A_0/2>U+[.001]$. The large-cell first directions, including
their factors $n^{q+5\eps}$, cost squared norm at most
$n^{-\rho_0+16\eps}$ before $\Lambda^2$ by the active block bound.
They save at least $\rho_0/2-[.000003]$ in norm and use ordinary
checks as well.

\paragraph{Group exits.}
For these exits only, batch active centers of one type in groups
of $\lceil n^{[.244]}\rceil$, allowing a last shorter group.
Concatenate their directions before the common multipliers into
a matrix $D$. Put $A=n^{2\Delta+[.00009]}$ and replace $D$ by
\[
                B=D(I+D\T D/A)^{-1/2}.
\]
At a fixed exit stage each center contributes a direction of
squared length at most $A$. For $X=DD\T$ we have
$BB\T=A(I-(I+X/A)^{-1})$ by singular value decomposition.
This function preserves semidefinite order by inverse monotonicity,
is at most both $X$ and $AI$, and dominates $X/2$ when
$0\preceq X\preceq AI$ by the scalar eigenvalue inequality.
Apply the lower comparison first to the single center's outer
product and then use monotonicity to pass to the batch. Thus any
pair retains at least half that center's squared response. The
trace cannot increase.

After multiplying by $\Lambda n^{-b_1}$, the trace summed over
batches is at most
\[
 \tO\left(n^{2[.000002]-2b_1}
 n^{2b_1-\rho_0-2q+4\eps} n^{2\Delta+[.00006]}\right).
\]
The square root saves more than $[.000035]$. On a fixed unit row
the standard deviation is at most
\[
 \tO\left(n^{[.000002]-b_1+\Delta+[.00009]/2}
 \sqrt{1+n^{2b_1-\rho_0-2q+4\eps-[.244]}}\right).
\]
For the first term use $b_1\ge c-\eps$ and
$c-\Delta\ge[.126]+[.00006]$. For the second use
$\rho_0/2-\Delta=.004981u$ and $[.244]/2=[.122]$.
Both save $[.126]$ including the sign tails.

\paragraph{Terminal endpoints.}
Within each cell take one common member as origin and include
each required terminal endpoint and center relative to it, in local
coordinates divided by $D_c$. Include every required member when
an entire cell is sent to terminals. Batch columns arbitrarily at
exponent $.50$. For each batch $D$ use
$B=D(D\T D+\lambda I)^{-1/2}$ with $\lambda=Q^{-100}$.
Its squared operator norm is at most one and its trace cost
$\tr(BB\T)$ is at most the column count. If $d$ is one column,
then $\|(I-BB\T)d\|\le\sqrt\lambda$ by maximizing
$\lambda x/(x^2+\lambda)$ over singular values $x\ge0$.
For a required pair let $y$ be the current projection of
$d_i-d_l$. Then
\[
 y\T(d_i-d_l)=\|y\|^2\ge h^{-O(1)}.
\]
One of the two columns $d$ therefore has $|y\T d|\ge\|y\|^2/2$.
Since $\|B\T d\|\le\|d\|=\tO(1)$, the inequality
$|y\T d|\le\|B\T y\|\|B\T d\|+\sqrt\lambda\|y\|$
gives an inverse-logarithmic response on its own batch. This
works even for endpoints in distinct batches. The terminal count
bounds the scaled trace by
$\tO(n^{2[.000002]-[.000090]})$, and the fixed-row deviation by
\[
 \tO\left(n^{[.000002]-b_1}
     \sqrt{1+n^{2b_1-[.000090]-.50}}\right).
\]
These give the same two savings. All inverse square roots here
use Lemma~\ref{lem:t01-spd}, with errors chosen below the response
slack.

\paragraph{Support and implementation.}
For group probes include the currently good unmarked pairs in
each active center's initial list at the required scale, before
any group or sample deletions. For terminals include every required
unmarked endpoint and active center, checking its difference to
one common included unmarked endpoint per nonempty cell. Freeze
all routed outputs incident at either end of each check. A terminal
pair uses at most two checks, regardless of batch. These lists
are fixed before signing. The physical star graphs have $\tO(n)$
edges and use raw centers, so they require no further frozen entries.

For small cells the support of the group checks fits
$[.49502]+h_c$. For large cells add $s+2q+[.000001]$ to the
active block exponent, using $2U-\rho_0<[.495010]$ and
$b_1\le U+26\eps$. Thus the support including incident outputs
and unfitted references fits
\[
 \max\{[.49502]+h_c,\ S+s+[.00003]\}
\]
for groups and $2U+[.000001]$ for terminals. Actual signed group
directions have at most exponent $2\Delta+[.00006]$ original
offsets per center. Form their sums directly in compressed space
and form each small batch Gram by inner products. The two cost
exponents are at most
$[.49502]+2\Delta+[.00006]+r$ and $[.49502]+[.244]+r$.
At the limit, with $\kappa=.5-s$, these are
$.5+\kappa+r$ and $.5+.25+r$, at most $1.5$.
For terminals read the endpoint submatrix of the intermediate
Gram and apply the thin corrections through width $[.4954]$,
including local removal. Differences to a common member require
only row and column subtractions. The limiting cost for all
batch factors including the last is
$\max(2U-.5,0)+2.25(.5)\le1.5$.

Apply the batch factor to the sign vector first. Accumulate
coefficients on original endpoints, including both ends of every
offset. Distribute a coefficient on a cell mean in one scan.
Use the common fit on the combined argument and its adjoint on
a scalar reference. For the exceptional requests the rectangle
has exponent at most $1+[.49502]$ and the sparse support is at
most $S+s+[.00001]$ by Section~\ref{sec:t13}. Restrict the direct
actions to selected rows as in Section~\ref{sec:t06}. Multiplying
the frozen and unfitted support bounds by the compressed width
adds $r$ to their exponents. The limiting bounds are
$\max(1-\kappa,.5+s)+r$ and $2U+r$, both at most $1.5$ since
$r=.5+\kappa$ and $\kappa\le.25$. Thus the required unfitted
products can be evaluated to grid accuracy. All support estimates
precede expansion of the sums.

\paragraph{From ideal responses to displays.}
Use the full frame in \eqref{eq:t11-affine}. On input $p$ put
$w_0=(I-L_D)p$, $y_*=-(H\T H)^{-1}H\T w_0$ and let $\bar y$
be its fitted estimate. Set $f'=E(w_0+H\bar y)$. Let $\Phi$ be
the conditioned frame of all increments off $L_0$, including
those since made explicit. Write $H=\Phi T_H$ with $T_H$ bounded
by conditioning. Keep one derivative $M_\Phi$ for $E\Phi$ and
set $M_H=M_\Phi T_H$. For every learner proposal $X$ and routed
array $g'$ use the display
\[
 C_s(w_0+H\bar y+\Phi X)+R_s\T(g'+M_\Phi X).
\]
At $X_*=T_H(y_*-\bar y)$ and $g'=f'$ the routed bias before
pullback is exactly $(M_H-EH)(y_*-\bar y)$. Use the same derivative
for both star graphs, frozen checks and histories, retaining each
surviving block with its original selection until expiry.
For ordinary families the bounds in Section~\ref{sec:t11} apply,
since even the first price has $c+\Delta+[.00007]>U+[.000004]$.
For later prices use
Lemma~\ref{lem:t13-free}. We verify its accuracy requirements
for the group and terminal families. In forming a reference to
an included endpoint in a cell, use the same unit $D_c$ on both
incident differences, even if one difference is much shorter.

Compute $w_0$, $Ew_0$ on the frozen support and the unfitted
reference pairings to grid precision. For a checked difference
$d_0$ after explicit removal, measured in cell units, subtraction
of the two padded deviations gives
$\|d_0\|=\tO(1)$ and $\|H\T d_0\|=\tO(n^{-\Delta-[.0001]})$,
even for the short reference differences. Prepare the derivatives
for $E$ and the padded deviations before signing. By the fixed-left
construction of Section~\ref{sec:t05}, flatten the original rows
by signed Walsh transforms before adaptive choices of right pieces
and apply explicit removal in factors. After fixing a piece of
clock $q$ and width exponent $w\le q+[.0012]$, draw fresh indices
with uniform and piece-energy mass at height $W+q$, including
$q=0$ on the suffix.
For later projected additions use fresh transforms and samples
after fixing the rows and piece. The row norm error saves
$(W+q-w)/2\ge[.2509]>[.2506]$.
For the cross of a prescribed preceding coefficient row with the
new piece, joint normalization in Lemma~\ref{lem:t05-joint-norm}
gives saving $[.2506]$. The bounded restriction by $T_H$ preserves
this saving. Applied to $y_*$ the restricted errors
save $[.2506]+[.126]>U+[.001]$, because the pullback through
the conditioned fit is a fixed row of comparable length. Applied
to $\bar y-y_*$ they save $[.2506]+c+[.000035]$ by prescribing
these errors in the single-right series. Thus the frozen estimates
of $f'$ have error $o(n^{-U-[.000003]})$. For the reference
$d_0\T(w_0+H\bar y)$ the substitution for $y_*$ saves
$\Delta+[.0001]+c+[.000035]>U+[.0001]$ by prescribing
$H\T d_0$. Keep the common linear raw array of
Lemma~\ref{lem:t17-strips} separately. Display the accurate values
on frozen outputs and use the other entries as free coordinates.

Use physical checks against zero at raw centers for these free
families, at tolerance $n^{-[5\cdot10^{-7}]}D_{il}$.
At truth the ideal input norm, the raw error and the derivative
bias give power slack. Subsequent free motions within the boxes
and substitutions on frozen entries cost only
$\tO(n^{-c})D_{il}$ by flow. On the specified tight pairs test
against the fitted references at tolerance
$n^{-U-[5\cdot10^{-7}]}D_c$. No free coordinate occurs there.
The corresponding ordinary checks on the two star graphs and
the direct sparse checks use Section~\ref{sec:t11} and
Lemma~\ref{lem:t13-free}. Telescoping the physical paths gives
the asserted upper gaps on every passing proposal. For ordinary
families include the ideal bound $\|p\|D'_{il}$ up to logarithms,
using $\|p\|=\tO(n^{-t})$ or smaller and the physical comparison.
Floor signs use the physical floor directly.

Finally the tight errors are smaller by a power than every required
response, since $26\eps<[5\cdot10^{-7}]$. The signing rule retains
the lower responses simultaneously for every required pair.
There are only logarithmically many contributing incidences on
a pair. On the good pairs use the vector response and the larger
residual magnitude in Lemma~\ref{lem:t18-coverage}. Thus either the
frame or floor suffices, or $\Lambda/n^{5\eps}$ absorbs the sum
of the logarithmic losses. Some actual probe then dominates
$|\phi_i-\phi_l|$ in absolute gap. The absolute and ordinary
prefix tests already have this conclusion by Section~\ref{sec:t11}
and the extra tests by Section~\ref{sec:t13}. Counting one column
per sign pair proves \eqref{eq:t10-coverage}. The argument uses
only the prescribed pair responses and their accuracy on passing
proposals.
\end{proof}

\section{Probe histories and path corrections}\label{sec:t19}

A probe learner predicts the correction $H(y_*-\bar y)$ in
\eqref{eq:t11-affine}. Use coordinates $x$ in the conditioned
frame of all additions since local start, including columns since
made explicit, and denote the true coordinates by $x_*$. The old
inspection functionals will be evaluated on a new input at startup.
The physical and tight path checks are specific to that input.
We keep only inspections in the histories.

\begin{lemma}\label{lem:t19-probe-hist}
For each probe kind and position one can maintain a single live
learner with insertion count of exponent at most $1+[.0091]$.
In the range requiring retention, inherited labels at a startup
have error $\tO(n^{-e})$ for
$e=\max\{0,(k-[.0093])/2\}$. Their total squared error over all
startups fits $1+[.0093]+O(t)$.
\end{lemma}

\begin{proof}
For $k\le[.009]$ discard the learner at replacement. For larger
$k$ restart histories at local starts and use nested periods with
exponents $l_1>\cdots>l_J=[.008]$ from just below $l_0=k$,
with gaps at most $[.0002]$. Include growth and survivor restarts
and close all descendants on a parent close. Use common columns
through each prefix, starting with empty remaining span. At each
piece birth form the new piece off its predecessors by the
conditioned construction of Sections~\ref{sec:t05} and~\ref{sec:t08},
without private right sides. Keep all prefix derivative entries
unchanged until expiry. Continue the pieces down to $[.001]$
in the same gaps even below the last storage period. On a shorter
lifetime use the actual available pieces.

Prepare derivatives for the transformed output library, normalized
local points, padded deviations and projections of all new
generators. Form means by a scan per copy and apply explicit
removal in factors. Flatten the fixed arrays once at local start
in exponent $1+r$. For clock $l$ take height $W+l$ with the
fixed-left estimates of Section~\ref{sec:t05}. On the remaining
suffix take height $W$. A piece has width exponent at most
$l+[.0012]$ including growth slack, also for $l=0$ on the suffix.
Thus the row norm saving is at least $[.2506]$ by
$(W-[.0012])/2>[.2506]$ and the bounded conditioned changes
of coordinates. Multiply the sampled split maps into each new
piece before applying the left array, using the thin products
of Lemma~\ref{lem:t05-joint-norm}. Earlier pieces require no
new projection. For a new derivative on an old observation use
the original averages, selection and routing and apply them to
the new columns. This fixes the derivative whenever its prefix
is locked.

\paragraph{Insertion and retention.}
Use the inspection system with a positive inverse-polynomial
ridge as in Lemma~\ref{lem:t09-learner}. Insert on leverage
above two, with the slack interval $[3/2,5/2]$. Keep every
insertion through the current learner. At insertion test the
row on prefixes through the successive period starts, in order
from longest period to shortest. On prefix $j$ use the ridge
and the observations already retained at levels $1,\ldots,j$
restricted to that prefix, including those added in the current
learner. Retain through the first period passing the test of
leverage above $\theta_j=.01\cdot100^{j-J}$ with slack between
$\theta_j/2$ and $2\theta_j$. Lock every entry on that prefix.
Drop an insertion passing none of the tests at learner end.
Keep the original row on the current learner regardless of the
retention decision.

Here are the determinant charges of Lemma~\ref{lem:t09-retention}
in this setting. A retained row gains at least
$\log(1+\theta_j/2)$ in log determinant on its prefix by the
rank-one determinant formula. For an insertion the gain on the
full system is at least $\log(5/2)$. At the first level the
available gain per period is bounded by $O(h)$ times the width.
At each later level split the determinant into the preceding
principal block and its Schur complement. The latter has
eigenvalues between the ridge and a polynomial, by minimizing
the quadratic over the preceding coordinates. Its width fits
$l_{j-1}+O(t)$. Order the additions retained at preceding levels
first on the principal block. Their gains sum to at most the
preceding level's gains by persistence and inverse monotonicity.
Each other addition failed the preceding test and contributes
at most $2\theta_{j-1}$ there, since the reordering only adds
earlier retained rows to its comparison. This is absorbed by
its gain at level $j$. The same comparison on the full inspection
system uses the last prefix, leaving width $[.008]+O(t)$ per
learner. There are no extra columns in this count. Summing over
$1-l_j+O(t)$ in period count exponents gives retention exponent
at most $1+[.00021]$, and insertion exponent at most $1+[.0081]$
with retention. For current learners alone the dimension bound
per startup gives $1+[.0091]$, including the logarithmic number
of installations per slot. At any time at most $\tO(n^{k+O(t)})$
rows are live by the same ridge bound on each period.

\paragraph{Labels in the original units.}
For a signed probe inspection let $v$ be the normalized greedy
row, $D$ its scale and $\widehat q$ its width estimate. Write
$A(x)$ for its signed display pairing at the current entry values
and $\widehat\ell_B$ for the estimated signed free-entry loss of
Section~\ref{sec:t20}. Use the derivative of $A$ divided by
$D+\widehat q$, with live label
\[
               \frac{D\widehat\ell_B-A(0)}{D+\widehat q}.
\]
The inspection supplies the sign and margin independently of the
label error. For reuse keep the sign, denominator, original block
averages, direct map, selected terms and normalized routed load.
Use the negative of the old zero-correction pairing on the new
input, with every routed entry at its target
$f'=E(w_0+H\bar y)$, in the original units. This uses the fitted
input also for free entries because subtraction of their loss
cancels exactly their displacement. No old ordering is assumed.

To justify the zero ideal pairing in this prescription, fix the
old individual fit at retention. Store its generator part and
residual in birth coordinates, with the explicit subtraction and
the original lift. The exact projected covector in the transformed
space has norm at most $2\widetilde w(v)$ before division, by
the geometric dual estimate. Thus its norm in the old units is
bounded by width comparison, and the growing projection can only
decrease this norm. Equivalently, subtract the combination in
the old span before applying the later projection, since the
old span remains among the generators. At a new start this gives
a prescribed bounded row before signing. Use the norm bound on
ordinary inputs or the fixed-row sign bound on the other inputs.
For the zero-correction evaluation keep the generator pairings
at their original anchor, add subsequent explicit changes by
their cached products and evaluate the selected part on the
single combined argument as in Section~\ref{sec:t06}. In particular
no current block average replaces a birth average. The old
routed load, denoted by $p$, has $\|p\|_1\le\tO(n^{U+4t})$
in its old units by the absolute test. The difference between
the stored derivative at truth and the exact correction action is
the sum of the derivative errors on the true correction. Each
piece error is fixed before the new special series. Prescribing
it there gives saving $[.2506]+c+P-U$ on this load for an input
of norm $\tO(n^{-P})$. For frames the fitted right side has
norm $\tO(n^{-U+k/2+O(t)})$, giving saving $[.2506]+c-k/2$
up to $O(t)$.

\paragraph{Sparse historical products.}
At retention store independent versions of a sparse row $\tilde p$.
For $m=\lceil n^{[.504]}\rceil$ keep entries larger in magnitude
than $\|p\|_1/m$ exactly. On the remaining entries of total absolute
mass $L$ take the mean of $m$ independent draws
$L\operatorname{sign}(p_i)e_i$ with probabilities $|p_i|/L$.
Use zero for the sampled part if $L=0$. Compute the sparse product
with the old transformed library $E$ and its split products by
combining the selected rows first, in exponent $1+[.504]$ per
retention. For the residual row $R=(p-\tilde p)\T E$, independence
and the bounded row lengths give
\[
 \E\|R\|^2\le \frac{L}{m}\sum_{i\ \mathrm{remaining}}|p_i|\|E_{i,:}\|^2
           \le \tO(n^{2U-[.504]+8t}).
\]
By Markov with a sufficiently large constant, then a binomial
tail on $O(h^2)$ versions, at least three quarters have norm at
most $\tO(n^{U-[.504]/2+4t})$ simultaneously at all births.
This is a norm event independent of the future choice of input.

At startup let $z_1=w_0+H\bar y$, using just the fitted addition
for frames since their unfitted pairings are cached. Add the
stored sparse action to a fresh estimate of $Rz_1$. In the common
Walsh coordinates sample indices with mass $\pi_i$ at least a
constant times $|(z_1)_i|^2/\|z_1\|^2$, mixed with uniform mass.
Return zero on zero input. For a draw the estimator
$R_i(z_1)_i/\pi_i$ has mean $Rz_1$ and second moment at most
$O(\|R\|^2\|z_1\|^2)$. Use independent averages at height
$[.502]$ with medians, conditionally on all the residuals and
the new argument. Take a median across versions as well. This
gives saving $([.504]+[.502])/2+P-U=[.5030]+P-U$ up to
$O(t)$, or $[.5030]-k/2$ for frames.

For the simultaneous calculation apply the transpose of the
sampled row map to the one weighted sample vector first. In
particular, if $S_1$ restricts the Walsh coordinates with the
sample rescaling included, form $E S_1\T(S_1z_1)$ once and pair
with the stored coefficients $p-\tilde p$ of all rows. Use the
appropriate old library within the common local interval, with
the unchanged full output array and zeros for transfers in the
loads. Evaluate the stored sparse part on the combined split
input before pairing with its coefficients. The sampled array
costs $1+[.502]$ in exponent and all coefficient pairings cost
$1+k+O(t)$, with the same thin changes and pilot restrictions
as in Section~\ref{sec:t09}. This association avoids a separate
sampled matrix product per historical row.

\paragraph{Startup margins.}
It suffices to check positive $e$, with bounded errors otherwise.
For $k>[.0093]$ write $2e=k-[.0093]$. Below the middle
$k+s\le[.4955]$. Hence for ordinary $P=I-s/2$,
\[
 2(P-e)\ge 2I-[.4955]+[.0093],
 \qquad I=P_s\ \text{below }[.0098],\quad
 I=[.247515]\ \text{thereafter}.
\]
In the first range use $2P_s=[.504990]-s$.
For the first price use
$2\Delta-2e\ge S-W+[.0093]$ and $P\ge\Delta+[.00007]$.
First directions and vector labels have at least these savings
on their respective ranges. For sparse sums use the fixed-row
saving $f=[.25248]-(S+s+[.00001]-h_0)_+/2$ with
$h_0=.60$ below the middle and $h_0=[.496]$ within it.
If the positive part vanishes use $k\le a$. Otherwise
\[
 2(f-e)\ge 2[.25248]-S-[.00001]+h_0-W+[.0093].
\]
Both branches give $f>e+[.00004]$. In the middle $k=W-s$,
so $e<[.121]$ and $U+e<[.496]$ at $s=[.252]$ and thereafter
by monotonicity. This also covers the $[.126]$ fixed-row bound
for group and terminal sums. Frame signs on the old row save
$U+t$ up to logs, more than $e+[.00004]$ since $k+s\le W$.

For both scalar error estimates it suffices to use
$J_0=[.5030]\le[.2506]+c$. On frames
$J_0-k/2-e\ge J_0-a+[.0093]/2$. For ordinary sums
$J_0+P-U\ge J_0+I-.5-d$ and $e\le(a-[.0093])/2$.
For first prices use
$J_0+P-U\ge J_0+(S-1)/2+[.00007]-d$.
Below the middle sparse sums have $P\ge c-s$, whence
$J_0+P-U-e\ge J_0+c-.5-d-([.4955]-[.0093])/2$.
In the middle one may use $P=0$ on all free families by the
bound on $U+e$. Each difference from $e$ in these comparisons
exceeds $[.00004]$, absorbing growth factors and logarithms.
Thus the inherited error has the asserted size. Charge it once
as a fresh scalar error at startup. Since $k-2e\le[.0093]$
and there are $\tO(n)$ startups, this proves the squared budget.
\end{proof}

\paragraph{Current standardized tests.}
Write the physical and tight path checks of
Sections~\ref{sec:t11}, \ref{sec:t13} and~\ref{sec:t18} as
$Ax\simeq b$ by subtracting the zero-correction display from
the reference and dividing both sides by the appropriate
tolerance. Include each direct pair check. Use raw centers for
physical checks of free families, and the fixed frozen entries
on all their tight checks. Thus no free variable occurs. There
are $N=\tO(n)$ rows and $m=\dim x=\tO(n^{k+O(t)})$ columns.
Writing $a_i$ for row $i$, truth obeys
\[
 \|Ax_*-b\|_\infty=o(n^{-\alpha}),\qquad
 \alpha=\begin{cases}
 \max\{0,[.0048]-s/2\}&s<[.0098],\\
 0&\text{otherwise}.
 \end{cases}
\]
Indeed below $[.0098]$ the ordinary excess $c+P_s-s/2-U$
is at least $[.004985]-s/2-d$. On frames use the cached
unfitted pairing and sample the fitted addition at $W_d$,
giving $c-k/2\ge c-a/2$. The reference substitution pairs
the fine fit error with the error of that same fitted addition,
so it has the extra fit saving. These exceed $\alpha$ even
after the tolerance exponent $[5\cdot10^{-7}]$. The remaining
truth errors have power slack by the preceding sections.
Also $k-2\alpha\le[.486]$. For $s<1/6$ use
$k\le[.4952]-s$ on either side of $s=2[.0048]$.
For $s\ge1/6$ use $k\le W-s$.

\begin{lemma}\label{lem:t19-leverage}
For a nonempty current list one can construct weights $\bar w_i$
of total at most $2m+1$ such that for an inverse-polynomial
ridge $\delta>0$ the matrix
$G=\delta I+\sum_i\bar w_i a_i\T a_i$ satisfies
$a_iG^{-1}a_i\T\le4$ for every $i$. One can simultaneously
compress the weighted residual quadratic with ridge to $m$ rows
and a constant, within relative error $.01$ before arithmetic
rounding. The construction succeeds with high probability and
takes exponent $1.5+O(u)$ per startup.
\end{lemma}

\begin{proof}
We give the regularized, sampled version of the ellipsoid
iteration of \cite{CohenCLY19}. Take $\delta$ a dyadic square
small enough that $\delta\|x_*\|^2\le1$ under the polynomial
bounds. Initialize $w_i=1/N$. For any current weights let
\[
 G(w)=\delta I+\sum_i w_i a_i\T a_i,\quad
 \ell_i(w)=a_iG(w)^{-1}a_i\T,\quad
 B=\operatorname{diag}(\sqrt{w_i})[A,b].
\]
We estimate the quadratic of $B$ including its last column.
Pad its row count to a power of two $M$. Apply a fresh signed
Walsh rotation $R$ on these rows, and sample $L=\lceil
n^{[.496]}\rceil$ independent uniform rows of $RB$, rescaling
each by $\sqrt{M/L}$. Denote the sampled matrix by $\widehat B$.

To see the relative error, fix an orthonormal basis matrix $Q_0$
of the column space of $B$ conditional on the current weights.
For rank zero the conclusion is immediate. Otherwise every entry
of $RQ_0$ is at most $O(h/\sqrt M)$ in absolute value with
high probability by scalar sign tails. The sampled outer products
on this basis sum in expectation to the identity. Each has norm
at most $C h^2(m+1)/L$ for an absolute constant $C$. Its square
is bounded by this number times itself in semidefinite order,
so the same bound controls the summed centered variance.
Matrix Bernstein gives simultaneous distortion below $.01$
on this space since $[.496]>a+O(t)$. This proves
\[
 .99\|Bz\|^2\le\|\widehat Bz\|^2\le1.01\|Bz\|^2
 \quad\text{for all }z .
\]
Add the ridge on the variable columns exactly. The sampled
variable Gram $\widehat G$ thus lies between $.99G(w)$ and
$1.01G(w)$. In particular the estimate applies to residuals
even when $b$ is nearly in the column span of $A$.

To estimate all variable leverages draw fresh independent
Rademacher vectors $\sigma$ of length $m$ and compute
$\widehat G^{-1/2}\sigma$ first. The square of each subsequent
row product has mean $a_i\widehat G^{-1}a_i\T$ and second moment
at most three times the mean squared by the fourth moment
calculation of Section~\ref{sec:t18}. Constant-size averages
and $O(h^2)$ independent median repetitions give relative error
at most $.1$ simultaneously, by Chebyshev and the binomial
tail. Multiplying by $4/3$ gives estimates $L_i$ with
$\ell_i(w)\le L_i\le2\ell_i(w)$ by inverse order. Set $L_i=0$
on zero rows. Use the simultaneous replacement
\[
                     w_i^+=w_i L_i+1/N .
\]
The trace identity
$\sum_i w_i\ell_i(w)=\tr(G(w)^{-1}(G(w)-\delta I))\le m$
gives $\sum_i w_i^+\le2m+1$.

Average the pre-update weights over
$J=\lceil10\log(2N+2m)\rceil$ rounds. For $a_i\ne0$,
Cauchy--Schwarz in the $G(w)$ metric, with equality at the
normalized inverse image of $a_i\T$, gives
\[
 \ell_i(w)^{-1}=\min_{a_i z=1} z\T G(w)z .
\]
This reciprocal is positive and concave as an infimum of affine
functions. Its negative logarithm is convex. Hence with superscripts
denoting the successive rounds,
\[
 \begin{aligned}
 \log\ell_i(\bar w)
 &\le J^{-1}\sum_{j=0}^{J-1}\log\ell_i(w^{(j)})
 \le J^{-1}\log\frac{w_i^{(J)}}{w_i^{(0)}}\\
 &\le J^{-1}\log\bigl(N(2m+1)\bigr)<\log4 .
 \end{aligned}
\]
The middle inequality uses $w_i^+\ge w_i\ell_i(w)$. No logarithm
is taken for zero rows.

Draw a fresh augmented estimate at $\bar w$. Write its quadratic
at $(x,-1)$ including ridge as
$x\T\widehat Gx-2x\T g+c_0$. Completing the square, put
$x_0=\widehat G^{-1}g$ and express it as
\[
 \|\widehat G^{1/2}(x-x_0)\|^2+c_0-g\T\widehat G^{-1}g .
\]
The constant is nonnegative by minimization. The variable Gram
dominates $.99G$, and the cost at truth before dropping the
constant is at most $1.01$ times the true cost. This proves the
claimed compression.

Rotations and multiplication by the sign images cost $\tO(Nm)$
up to padding and linear terms. Small products and inverse square
roots cost exponent at most $(9/4+t/10)[.496]$ by
Lemma~\ref{lem:t01-spd}. The analysis conditions anew at every
round. Products on the sampled array can be accumulated exactly
on their operand grids. For numerical implementation fix the
stored rows first. A nonzero row has inverse-polynomial norm,
so its leverage has an inverse-polynomial lower bound by the
upper spectral bound on $G(w)$. Round the inflated estimates and
updates within the strict factor slack above, for example rounding
$w_i L_i$ upward on a finer grid within the upper bound and
adding $1/N$ exactly. The ridge bounds all inverse losses.
Approximate the sampled quadratic to negligible absolute error
on polynomial arguments, using the relative estimate on the
unrounded sample. This requires no lower bound on the smallest
nonzero singular value of the augmented matrix. With $m=0$
all leverages vanish and only the constant remains.
\end{proof}

\begin{lemma}\label{lem:t19-paths}
The path checks can be enforced without inserting path rows in
any history. Inspection insertions and low-leverage inspection
corrections together have count exponent at most $1+[.00965]$.
The sum of one plus the maximum absolute standardized residual
over rejected internal trials fits $1+[.490]$. The summed
sampling heights for changed differences fit $1+[.495]$.
No internal trial uses a screening coin.
\end{lemma}

\begin{proof}
Put $d_1=[.240]$ and $\tau=n^{-d_1}$. At each installation
augment the ordinary inspection least squares system by the
compressed rows $\tau\widehat G^{1/2}$ with labels
$\tau\widehat G^{1/2}x_0$. Skip this step and the associated
tests for an empty list. Charge these rows as one fresh error
block with zero initial offset. At truth the squared error is at
most
\[
 1.01\tau^2\left(\delta\|x_*\|^2+
       \sum_i\bar w_i|a_ix_*-b_i|^2\right)
       \le\tO(n^{[.486]-2[.240]+O(t)}) .
\]
The excess $[.486]-2[.240]=[.006]$ is paid once per startup.
Keep this block and its offsets on ordinary inspection changes
during the installation.

\paragraph{Coordinates for fast path evaluation.}
We specify one further block of the proposal system. It permits
fast flattening even when the coefficient width is close to
$n^{1/2}$. In each physical and transformed star of
Section~\ref{sec:t10} choose a good representative if the cell
contains one. This choice preserves both the diameter and the
two-edge path proof. In each partition at most the number of bad
members many star edges can then touch a bad member. Call these
edges and all separately checked tight pairs the exceptional rows
for this calculation.

Let $\zeta=[5\cdot10^{-7}]$. For ordinary probes, including frames,
put $R_0=n^{U+\zeta}$. For a free family with tight checks confined
to a selected list put $R_0=n^\zeta$. Add the rows $\tau R_0 I$
with label zero and fresh identity offsets. This adds
$\tau^2R_0^2 I$ to the proposal normal matrix and leaves the
leverage iteration unchanged. To bound the opening cost,
prescribe the coordinate rows of the bounded change of basis
from the fitted correction to the enlarged frame in the
single-right series. The coordinate error saves $c$ times the
input norm by Lemma~\ref{lem:t05-joint-norm}. Thus
\[
 \|x_*\|\le\tO(n^{k/2-c-P+O(t)})
\]
for sums, with $P=U-k/2$ up to $O(t)$ for frames by the fitted
right-side bound. On ordinary families $c+P-U>\alpha+\zeta$
by the truth comparisons above and the first-price estimates.
On free families $\alpha=0$ and $P\ge0$, so $c+P>\zeta$.
Consequently $\tau^2 R_0^2\|x_*\|^2$ fits the same
$k-2\alpha-2d_1+O(t)$ startup exponent.

Every remaining star row has length $\tO(R_0)$ in the original
coefficient coordinates. Indeed write $\Phi$ for the bounded
frame mapping the enlarged coefficients to the correction.
On a good pair the exact derivative is
$(X_i-X_l)\T\Phi$, and its error is the routed derivative
error of norm $\tO(n^{-[.2506]}D'_{il})$ by flow. By survival
in Lemma~\ref{lem:t04-flow},
$\|X_i-X_l\|\le\tO(D'_{il})$ on good pairs, also below the
pre-final floor by contraction and the transformed floor.
Use $D'_{il}\le3D_{il}$ for physical checks. Division by the
tolerance proves the assertion, since the remaining stars for
free families are physical only.

Write $G_1=\widehat G+R_0^2 I$. For exceptional rows form
$a_iG_1^{-1/2}$ explicitly. The cost is small for the following
reason. Bad star edges have count exponent at most
$s+q_s+[.00002]\le .5+O(u)$ by the marking bound. Below
the middle the additional tight list has exponent at most
$S+s+[.00001]$ by Section~\ref{sec:t13}. At limiting exponents
$k=.5-s$ this product costs at most
\[
 \mathcal U(.5+s,k,k)=1+\frac{k^2}{4(.5+s)}\le1.125 .
\]
Within and above the middle even $\mathcal U(1,k,k)\le1.5$
at the limit since $k\le.25$. These comparisons use
Theorem~\ref{thm:t01-rect} with slicing for the finite widths.
Thus no multiplication of the full list by a dense square
factor is required at the widest levels.

\paragraph{Offset update.}
Let $D$ now be the full observation matrix including inspection
ridge and compressed rows, $M=D\T D$, and write its labels as
$y=Dx_*+B e_0$, with $e_0$ the concatenated unknown errors.
Here $B$ concatenates the fixed error maps of the learner, of
logarithmically bounded norm. Fresh scalar and compressed errors
have identity maps. With offsets $h_0$ initialized to zero at
each error birth use
\[
                    x=M^{-1}D\T(y-Bh_0).
\]
For an inspection use the ordinary inspection leverage for the
insertion decision. It dominates the augmented leverage by inverse
order. On insertion extend the older error maps by zero, add the
fresh label error, and retain as in Lemma~\ref{lem:t19-probe-hist}.
Otherwise use the low-leverage update on the entire system.

For a path trial estimate all signed residuals to absolute error
$1/10$ and take a largest absolute estimate. Pass if it is at
most $3/4$, so every true residual has magnitude below one.
Otherwise let $i$ be the selected row, $\sigma$ its estimated
sign and $V=\|Ax-b\|_\infty$. Then
\[
 \sigma(a_i x-b_i)\ge\max\{13/20,V-1/5\},
 \qquad \sigma a_i(x-x_*)\ge c_1(1+V)
\]
for some absolute $c_1>0$ by truth accuracy. Use
$l=\tau a_i/3$. Its leverage is at most $4/(9\cdot.99)<1$
by Lemma~\ref{lem:t19-leverage} and $M\succeq\tau^2 G_1$.
There is no test on distance to the design center. No path
rejection adds a row.

For either low-leverage step set $w=DM^{-1}l\T$, with $l$ the
inspection row in inspection units in that case. Then
$\|w\|^2=lM^{-1}l\T\le5/2$ and
$l(x-x_*)=w\T B(e_0-h_0)$. Use the known sign $\sigma$ and add
$\sigma\mu B\T w/C_2$ to $h_0$, where $\mu=\gamma$ for inspections
and $\mu=\tau\gamma$ for paths, $\gamma=n^{-10^{-7}u}$.
Choose the logarithmic power $C_2$ large enough to dominate
$\|B\T w\|^2$ with constant slack. The decrease in squared offset
error equals
\[
 \frac{2\mu}{C_2}\sigma l(x-x_*)-
                \frac{\mu^2}{C_2^2}\|B\T w\|^2.
\]
It is at least $\gamma^2/C_2$ on an inspection and
$\Omega(\tau^2\gamma^2(1+V)/C_2)$ on a path rejection, using
the signed bound just proved. The fixed truth and offset maps
are needed only for the current learner. Expiring errors may
be discarded. Grid errors can be taken smaller than half these
decreases by the polynomial bounds.

The startup and insertion charges of Lemma~\ref{lem:t19-probe-hist},
the bounded individual inspection errors and ridge, and the
compressed startup exponent $1+[.006]+O(t)$ therefore pay
$1+[.00965]$ in inspection count exponent, including
$\gamma^{-2}$ and logarithmic factors. The signed linear decrease
also pays the sum of $1+V$ on path rejections since
$[.00965]+2[.240]<[.490]$. Perform these checks to completion
before a proposal is released to the screening procedure.

\paragraph{Displacement on an interval.}
A run keeps the observation system, labels and error maps fixed
between external changes. Write $z=h_0/\tau$ for scaled offsets
and $V_i$ for the maximum residual at trial $i$. A path step
has scaled length $\tO(1)$. For two trials with differences
$\Delta x,\Delta z$, orthogonal projection onto the column
space of $D$ gives
\[
 \tau\|G_1^{1/2}\Delta x\|
     \le\|D\Delta x\|\le\tau\|B\Delta z\|.
\]
Expand the squared distance from $z_i$ at each subsequent step
$j$, writing $a_{p_j}$ for the rejecting row. The cross term is
exactly
\[
 2\langle z_j-z_i,z_{j+1}-z_j\rangle
     =\frac{2\gamma}{3C_2}\sigma_j a_{p_j}(x_i-x_j),
\]
by the transpose update and the affine proposal formula.
The current signed residual is positive, so subtracting it
bounds the right side by $2\gamma V_i/(3C_2)$. After $m'$ steps
the squared distance from trial $i$ is therefore
$\tO(m'(1+V_i))$.

On any nonempty interval of steps choose a starting trial among
the first $\lceil m'/2\rceil$ minimizing $1+V_i$. Its charge times
$m'$ is at most twice the sum of charges on the interval. The
bound from this trial covers its suffix to the end. Recurse on
the steps strictly before the chosen trial, at most half the
interval. The triangle inequality over logarithmically many
pieces, including a possible single step, bounds squared
displacement on the whole interval by logarithms times its
charge. This holds also in the design coordinates
$G_1^{1/2}x$ by the projection inequality.

\paragraph{Testing the maximum.}
At the first trial of a run compute all residuals exactly to
grid accuracy in exponent $1+a+O(t)$. Initialize anchors there
at radii $n^y$, starting with $y=0$ and increasing by gaps at
most $[.001]$ to $.75$. Measure distances in the design
coordinates. The last anchor never moves on the charged prefix,
since $1+[.490]<1.5$. Renew any exceeded anchor and all finer
anchors at the current point. Store the action on each difference
to the next coarser anchor until it changes. Add these to the
exact starting residual and the action on the finest remainder
at each trial. A crossing at exponent $y$ costs at least
$n^{2y}$ up to logarithms in interval charges by the displacement
bound. Independent crossings use disjoint intervals at each
radius. On a forced simultaneous renewal the finer differences
are zero.

Use two representations of the action on a difference $v$.
On ordinary star rows pair $a_i/R_0$ with $R_0v$, and on the
exceptional rows pair $a_iG_1^{-1/2}$ with $G_1^{1/2}v$.
Both left lengths are logarithmically bounded, the latter by
leverage. Both right lengths are at most the design length.
Cache the small factors. Flatten the two fixed row arrays once
per run by fresh signed Walsh rotations after zero padding.
This uses exponent $1+a+O(t)$ including the preceding restricted
products. On the simultaneous flatness event every entry of a
rotated row of padded width $m_0$ is $\tO(1/\sqrt{m_0})$.

For a renewed difference with parent radius $n^y$, use fresh
uniform coordinate averages of height $2y+[.0005]$ in the
corresponding rotated basis. The finest remainder uses $y=0$.
When this height exceeds $a$, evaluate directly on the original
rows at cost exponent $1+a+O(t)$. Otherwise for a flattened
row $p$ and transformed argument $q$ the draw $m_0p_iq_i$
has mean $p\T q$ and second moment at most
$m_0\|p\|_\infty^2\|q\|^2\le\tO(n^{2y})$.
Chebyshev gives error less than $1/(20(J_1+1))$ with probability
at least $3/4$ for large $n$, where $J_1$ is the number of
radii. Use medians of $O(h^2)$ independent averages and union
over the rows and capped changes. The right argument may be
adaptive because only the fixed left array needs flatness and
the coordinate draws are new. Telescoping the stored estimates
leaves error less than $1/10$ including grid slack.

Charge each nonzero refreshed difference to a crossing at the
child radius, whose exponent is at least $y-[.001]$. The total
height exponent, including direct evaluation in place of a larger
sample, is bounded by
\[
 1+[.490]-2(y-[.001])+2y+[.0005]<1+[.495].
\]
The finest remainders cost at most $1+[.490]+[.0005]$ in height
exponent including the last passing trial of each run. If the
row list is empty, or the dimension is zero, evaluate constant
residuals directly and omit the anchors.

\paragraph{Remaining work.}
Each run ends at an external change of the learner data.
Installations and inspection corrections and insertions bound the
run count by exponent $1+[.0098]$. Store the normal inverse,
offset maps and both small coordinate factors at run start.
The active observation and offset dimensions are
$\tO(n^{k+O(t)})$ by the determinant count and compression.
Within a run, evaluating the new proposal, applying the transpose
step, forming the two small arguments and comparing distances
take quadratic small work per trial. The Walsh transforms after
the small matrix actions are near linear in the width. Beyond
the common factor $n$, the small work exponents are bounded by
$2a+[.490]+O(t)$ for internal changes and
$(9/4+t/10)a+[.0098]+O(t)$ for rebuilding. Initialization of
the full rows and the exact anchor uses $1+a+[.0098]+O(t)$
on the same scale. Scanning all rows per sampled coordinate
uses $1+[.495]$ there. All fit $1.5+O(u)$, and the internal
steps change only proposal offsets and the cached path actions.
\end{proof}

\section{Feedback and the stopped search}\label{sec:t20}

During a separation the represented block point $x_*$ and its metric are
fixed. The order display $x$, the incumbent and the observations of the
learners can change. We first specify how to preserve the point when the
representation changes between separations. We then give the feedback
rule and bound the work up to the first failure of a trial.

\subsection{Changing coordinates and inspecting a row}

\begin{lemma}\label{lem:t20-convert}
An extension by $n^x$ generators, $0\le x\le a$, preserves the old
measurements and changes the point by $O(n^{-[.002]})$ in the old
local norm. Its work exponent is at most $1.5+x+O(u)$. Flush before
a larger extension. For a prescribed block row $v$ of unit absolute
mass, an individual inspection gives estimates of
$Z=v\T x_*$ and $q=\widetilde w(v)$, the proxy width denoted
by $\omega(v)$ in \textnormal{(W)}, with
\[
             |\widehat Z-Z|,\ |\widehat q-q|\le K^{-100}q
\]
on the accuracy events of Sections~\ref{sec:t03},~\ref{sec:t05}
and~\ref{sec:t08}. The row may depend on all previous inspections.
\end{lemma}

\begin{proof}
Use the two sides of the starting projector separately. In the
augmented coordinates let $y$ be the displacement from refresh,
$\Pi$ the explicit projection and $\Phi$ the old residual frame. The
stored data specify the original column measurements, equivalently
$y_D=\Pi y$ and $m_y=\Phi\T y$. Extend by zero on all new private axes.
On the forbidden side keep the displacement zero. On the other side
residualize against the old explicit space, then use the preliminary
embedding of Lemma~\ref{lem:t05-ladder} with the old columns first.
Orthogonalize the new columns against the old ones in this embedding
and whiten their remaining Gram. Denote the resulting columns by $V$.
The embedded cross block vanishes and both diagonal blocks have
singular values bounded above and below by constants. The embedding
inequality gives the same bounds in the original space for $[\Phi,V]$.
The private axes make the triangular coefficient change invertible,
including for repeated physical columns.

Keep $m_y$ and $y_D$ literally unchanged. For $z_*=(I-\Pi)y$ use
the estimate $z$ of Lemma~\ref{lem:t08-recon} and measure $V\T z$
with a further independent sample of height exponent $W+x$.
The prescribed scalar estimate of Lemma~\ref{lem:t05-pilots} gives
error $\tO(n^{-(W+x)/2}\|z\|)$ per entry. Summing the squares and
using $\|z\|=O(n^{a/2+t})$ gives length error
$\tO(n^{-(W-a)/2+t})$, where $(W-a)/2=.003985u>[.002]+t$.
Substitution for $z_*$ costs at most $\|V\|\|z-z_*\|$ jointly.
Solve the triangular change on measurements back to the original
columns, writing only the new entries. The joint lower singular
value bounds the displacement change by $O(n^{-[.002]})$.
It annihilates every old generator, including all old exceptional
rows and penalty and equality directions. The surviving form on
this complement is bounded by the identity in whitened coordinates,
up to the private-axis and proxy errors of Lemma~\ref{lem:t03-whitening}.
Thus the same estimate holds in local norm. Add incoming rows before
recentering and the two merger directions before introducing their
penalty. The birth width in units of incoming slack is bounded, so
the new relative slack error is also $o(1)$. A pure basis change
preserves the measurements. A flush materializes the old point
and starts with zero displacement.

Apply the sampled map to the single argument first, then its transpose
through the split tables. For $0\le x\le.5$ the limiting product
has $\mathcal U(1,.5+x,x)=1.5+x$, since $x(.5+x)\le.5$.
Slicing pays the $O(u)$ change of dimensions.
The ladder and explicit pairings have the same allowance by
Sections~\ref{sec:t05} and~\ref{sec:t06}. This avoids forming the
true Gram of the implicit columns.

For inspection set $p=A\T J\T v$, with whitening map $A$ and current
block averaging $J$. Write $p_D=\Pi p$ and fit $p-p_D$ on $\Phi$ with
coefficient $\alpha$ and residual $r_p=p-p_D-\Phi\alpha$. At the exact
least squares fit, squared width is the sum of the squared small
dual norm of $(p_D,\alpha)$ and $\|r_p\|^2$, using the exact small
metric. Indeed the remaining orthogonal complement has identity
metric. For \emph{any} fit the score is
\[
 v\T Jx_{\rm ref}+p_D\T y_D+\alpha\T m_y+\langle r_p,z_*\rangle,
\]
where $x_{\rm ref}$ is the refresh point. Advance the individual
inspection cursor of Section~\ref{sec:t05} only on use, with fresh
descendant samples and the projected complements at each rung.
For this fixed input the coefficient error is
$O(n^{-[.00008]}\|r_p\|)$. Its cost in small dual norm is at most
twice its Euclidean norm by domination of the second coordinate
square in the primal metric. The residual changes by at most a
constant times the same error. Consequently $\|r_p\|=O(q)$ even
for very small $q$. Use the approximate small metric and fresh
signs of height exponent $[.00012]$ on its whitened dual vector.
The relative norm error is $O(n^{-[.00004]})$ by the sign estimate
and $[.00012]/2>[.00004]$.

Use separate residual-energy samples at height exponent $[.49527]$
for length and pairing with $z$. Their saving is
$[.24760]$. The score error is bounded by
\[
 O\bigl((n^{-[.24760]+a/2+t}+n^{-[.002]})q\bigr),
 \qquad [.24760]-a/2=.000085u>[.00007].
\]
Together these prove \textnormal{(W)} with room for the physical
display tolerance $n^{-[5\cdot10^{-7}]}$ and grid errors. All these
savings exceed $100t/10000$. Freshness here concerns one prescribed
residual at a time. No uniform embedding for adaptive residuals is
required.
\end{proof}

\subsection{One iteration}

\paragraph{Fixing the candidate.}
Complete the path trials of Lemma~\ref{lem:t19-paths} and the point
checks of Lemma~\ref{lem:t10-display}. On the point edges test the
display at raw box centers against the common reference with
tolerance $n^{-[5\cdot10^{-7}]}$ times the estimated edge length.
Correct a discrepancy exceeding three quarters of tolerance in
its observed direction, using the reference minus the zero-correction
gap divided by tolerance as label. Repeat the checks after
correction. Keep proposals and fitted data fixed until correction
or installation. Give priority to the
dictionary corrections of Lemma~\ref{lem:t17-motion}, and repair
the strips of Lemma~\ref{lem:t17-strips} before using their entries.
For a signed normal $a$ with threshold $\theta_a$, test to accuracy
$\theta_a/8$ and repair above $3\theta_a/4$ by subtracting
$c_*\theta_a\mathsf W^{-1}a$ from every active summand, with
$\mathsf W$ the enlarged metric and $c_*=n^{\rho_0}/\log^{C_*}(2n)$
as in Section~\ref{sec:t17}. Use the actual width $n^{-c}$ for
boxes and $\theta=n^{-p}$ for all other strips, where
$p=U+[.000001]$. Schedule scalar copies at the finer width
$\theta_{\min}=n^{-p_*}$, $p_*=\max\{c,p\}$, with the mesh
factors of Lemma~\ref{lem:t17-heaps}. Repeat until the priority
and strip tests pass.
Internal rejections and repairs do not advance the iteration clock.

Apply Lemma~\ref{lem:t10-guard}. If the current guard
$(b_g,D_g)$ has $b_g\T x<-3D_g$, take $b=-b_g$ and $D_0=D_g$
for feedback only. Otherwise evaluate every prefix of $x$ and, when
guarded, of $x\pm B'$ for every stored column and of
$x-\phi/(k_*(k_*+1))$ for the guard direction $\phi$.
Keep the first guard's birth row and incumbent for the large-prefix
test on all later orders. Apply that exit when triggered. Update the
incumbent on all orders, including the auxiliary last order. Maximize
the resulting extension score over the nonauxiliary orders and take
its greedy row $b$, with score $M_0\ge0$. Exit on a zero row before
normalization. For $\sigma=\|b\|_1$ start with
\[
                  D_0=\max\{M_0,V(b),Q^{-200}\sigma\},
\]
where $V(b)$ is the maximum load test. Complete the doublings of
Lemma~\ref{lem:t17-search} until every middle level passes. Use
the last failed separator at half the final scale if a doubling
occurred. On guard negation use the stored decompositions negated.
In either case use the birth mass $\sigma=\|b\|_1$ and put
$v=b/\sigma$, $D=D_0/\sigma$ and $u_s=R_s v/D$.
For a new winner let $M=M_0/\sigma$ and let $A_b$ be the pairing
of $v$ with its signed perturbation, zero on the unperturbed order.
Thus $M=v\T x+A_b$. Comparison with the opposite sign gives
$A_b\ge0$, but this pairing does not enter the scale maximum.

\paragraph{Loss and update.}
With the pre-update displays of Sections~\ref{sec:t10}
and~\ref{sec:t13}, put
\[
 \ell_x=\sum_s\beta_s u_s\T(g_s-e_s),\qquad
 \ell_B=\pm\sum_{i\ {\rm free}}u_{si}(g'_i-f_i),\qquad
 \ell=\ell_x+\ell_B.
\]
Here $e_s=E_s^o z$, and $g'_i$ is the free entry with fixed
target $f_i=f'_i$ in the notation of Section~\ref{sec:t13}
for the winning probe at level $s$. Use its winning sign,
and set $\ell_B=0$ in the absence of such a probe. Fix the weights,
head, candidate, screening results and all inspection decisions
before drawing the vector update coins. Perform the update even
when inspection is skipped. Use the old arrays for this step before
committing any replacement or discarding variables.

We record the decrease in the sum of weighted squared errors of the
active summands. On ordinary levels take step $\tau_s=n^{-\rho_0}$
up to dyadic rounding. On each used summand outside the head subtract
$\tau_s\beta_s u_{si}/\lambda_i^2$ for weight $\lambda_i$, then
project the sum into its current box by sharing the displacement
equally. Use $\pm u_{si}$ in place of $\beta_s u_{si}$ on the
winning probe's free entries. Projection cannot increase distance
to the target tuple. In the potential with weights
$\lambda_i^2/\tau_s$, expansion gives twice the respective loss,
less at most a logarithmic multiple of
\[
 n^{-c}\sum_{\rm head}|u_{si}|
       +\tau_s\sum_{\rm outside\ head}u_{si}^2/\lambda_i^2.
\]
The head bounds of Section~\ref{sec:t11} and
$\rho_0-2P_s-7t=10^{-6}u-7t>0$ make this $o(K^{-10})$.
Above the middle the absolute bound with $U<c$ suffices. On
negation keep the original head, since later increases of weights
only reduce the second sum.

In the middle use the decomposition of Lemma~\ref{lem:t17-search}
for both losses. In the enlarged metric with diagonal weights $W_i$
it writes the zero-extended load as $r'+n^{-\eps}y'$, where
$\|r'\|_*\le2n^{-\eps}$ and $y'$ is a convex combination of
signed normalized strip rows and zero. Subtract $r'_i/W_i$ from
each used summand with the same factors and signs as above.
The omitted pairing costs at most $2n^{-\eps}$ per unit multiplier
by feasibility of truth and display. Indeed, if $e$ is their
difference, then $|a\T e|\le2\theta_a$ for each common row
and $|(y')\T e|\le2$ by convex averaging. The difference between the
full probe pairing and its free part costs
$\tO(n^{U+3t}\theta)$ by the frozen pins, where
$\theta=n^{-U-[.000001]}$, and transferred entries have zero load.
The squared charge is $\tO(n^{-2\eps})$ before random rounding.
Lemma~\ref{lem:t17-motion} bounds the additional conditional
squared charge by $o(K^{-10})$. Thus the conditional expected
decrease apart from openings is at least
\begin{equation}\label{eq:t20-descent}
                         2\ell-o(K^{-10}).
\end{equation}

To account for openings, keep the base process on unused coordinates
with zero gradient. At a fixed interval length the opened point
increments are disjoint. Their squared lengths sum to $\tO(n)$
by Lemmas~\ref{lem:t02-motion} and~\ref{lem:t11-dyadic}, including
the endpoint reconstruction errors. At a probe installation start
ordinary base entries at the projection of zero into their boxes,
and middle base summands at zero before repair. The base operator
bound applied to the probe input $w_0+H\bar y$ of
Lemma~\ref{lem:t13-free} gives the same bound per installation
as for a bounded point increment. There are $\tO(n)$ installations
by strict growth in Lemma~\ref{lem:t10-guard}. In each case the
base squared operator costs $\tO(n^s)$ before the factor
$n^{\rho_0}$, with $s+\rho_0=A_0$. A raised entry starts at raw
or copies its current value on a rise. Its opening costs at most
four times its squared weight times $n^{-2c}$ before step division.
Geometric increases charge the last weight, and the raised mass
bound of Section~\ref{sec:t13} uses $[.50490]<2c$.
The enlarged arrays and vector terms satisfy the same opening
bound by Lemma~\ref{lem:t17-strips}. Summing over lengths, states
and levels gives $\tO(n^{1+A_0})$.

\paragraph{Full inspection.}
Use Lemma~\ref{lem:t20-convert} and estimate the two losses
separately to $\zeta=n^{-[5\cdot10^{-7}]}$. Write
$\widehat\ell=\widehat\ell_x+\widehat\ell_B$. If
$\widehat\ell>K^{-5}/8$, take no further action beyond the
descent step. Otherwise use the following tests in order.
Let $P_v=v\T\mathcal P(X-X_*)$ denote the point proposal error
in \textnormal{(D)}. The absolute tests imply
$\|u_s\|_1\le 2n^{U_s+3t}$, so the derivative remainder gives
\[
              v\T x-Z=P_v+D\ell_x+o(K^{-10})D.
\]

\begin{enumerate}
\item On a negated guard $v\T x>3D$, $Z\le D$ and $q=o(D)$
by the installation conditions below, unchanged in this state.
Since $\ell_B=0$ and $\ell_x\le K^{-5}/8+2\zeta$, it follows
that $P_v>D$. Cut the point learner towards smaller pairing
and end the inspection. Never return a negated row.
\item For a new winner put $A'=A_b-D\ell_B$ and
$\widehat A'=A_b-D\widehat\ell_B$. At the true probe
correction the pairing after subtracting $D\ell_B$ has magnitude
$o(K^{-10})(D+q)$. Indeed the free entry errors cancel, the
fixed and derivative errors cost $o(K^{-10})D$ by the absolute
loads and Lemmas~\ref{lem:t09-deriv} and~\ref{lem:t13-free},
and the ideal pairing is bounded by twice $q$ times the small
input norm of Sections~\ref{sec:t11} and~\ref{sec:t18}.
If $\widehat A'>2K^{-5}(D+\widehat q)$, cut the signed probe
learner towards smaller pairing and end the inspection. This
test cannot fire on the unperturbed order.
\item Otherwise return the greedy row with $M,\widehat Z,\widehat q$
if
\[
                   \widehat Z\ge M-K^{-4}(M+\widehat q).
\]
For the rounded uniform lift let $p_{\rm b},q_{\rm b}$ be its
actual physical score and logarithmic width. Lifting changes the
score by at most $n2^{-300h}$ and the width by at most this much
in addition to the $O(\xi)$ relative proxy discrepancy.
By \textnormal{(G)}, $q\ge Q^{-153}$ and $\xi=o(K^{-80})$.
It follows that
\[
 \begin{split}
 p_{\rm b}&\ge M-4K^{-4}(M+q_{\rm b})\ge M-K^{-2}(M+q_{\rm b}),\\
 |\widehat Z-p_{\rm b}|&\le K^{-80}(M+q_{\rm b}),\qquad
 |\widehat q-q_{\rm b}|\le.002q_{\rm b}+K^{-80}M.
 \end{split}
\]
These are \textnormal{(B)}. For a crossing arrow at either center
use a fresh individual inspection on $(e_i-e_j)/2$, with $M=0$.
The tail precedes the head and the order gap error is
$o(K^{-4})D_{ij}$ by the point and probe checks, or by the common
reference alone at the second center. Since $q=D_{ij}/2$, the
same inequalities follow.
\item On nonacceptance cut the point learner downwards if
\[
 M-\widehat Z-\widehat A'>
           K^{-5}(D+\widehat q)+2K^{-100}\widehat q.
\]
Indeed substitution of the point identity gives
\begin{equation}\label{eq:t20-pairing}
                 P_v=M-Z-A'-D\ell+o(K^{-10})D.
\end{equation}
Since $|\widehat A'-A'|\le D\zeta$ and
$\ell\le K^{-5}/8+2\zeta$, the test implies
$P_v>K^{-5}(D+q)/2$.
\item In the remaining case nonacceptance gives the lower bound
below and adding the two failed cut tests gives the upper bound
\[
          K^{-4}(M+q)/2<M-Z\le 7K^{-5}(D+q).
\]
Hence $M+q=o(D)$ and $Z\ge-D$. Since $q\ge Q^{-153}$,
the floor cannot win. Without a doubling $D_0=V(b)$, and after
a doubling the last failed test supplies the direction.
If $\widehat\ell<-1/8$, then~\eqref{eq:t20-pairing} and
$A'\le 2K^{-5}(D+\widehat q)+D\zeta$ give $P_v>D/10$.
Cut the point learner downwards. Otherwise install $(b,D_0)$
with its winning direction, successful decompositions and signed
columns from Lemma~\ref{lem:t18-signing}. The inequalities
$b\T x_*\ge-D_0$ and $D_0\ge Q^{-200}\sigma$ hold. The guard
therefore satisfies all the hypotheses used on subsequent visits.
\end{enumerate}

In the units of Lemma~\ref{lem:t09-learner}, the two inspection
labels, with zero-correction displays $x(0),A_b(0)$ evaluated on
the same entries, are respectively
\[
 \frac{\widehat Z+D\widehat\ell_x-v\T x(0)}{D+\widehat q},
 \qquad
 \frac{D\widehat\ell_B-A_b(0)}{D+\widehat q}.
\]
Their errors at truth are $O(\zeta+K^{-100})+o(K^{-10})$ by the
two affine identities. Each cut has the indicated sign and margin
at least $\gamma=o(K^{-5})$ after normalization. Only an upper
bound on $A'$ was used. Call a correction, installation or exit
an event. Every full inspection with $\ell\le K^{-5}/12$ consumes
an event, in particular every one with $\ell<-1/4$.
The history and path counts of Sections~\ref{sec:t09}
and~\ref{sec:t19}, together with guard growth, bound the number
of events by $\tO(n^{1+[.00965]})$.

\subsection{Screening and stopping}

\begin{lemma}\label{lem:t20-screening}
Set $T_*=\lceil n^{1+W_d+40t}\rceil$. Through this cap, except
with vanishing probability, every accurate prefix satisfies
\[
 \sum (K^{-5}/12-\ell)_+
 \le \tO(n^{-t}T_*)+2n^{1+[.5047]}=o(K^{-5}T_*).
\]
The screening, inspection and proposal work has total exponent
at most $2.5+O(u)$.
\end{lemma}

\begin{proof}
For each relevant level draw an entry proportionally to its
absolute raw load. Multiply the signed entry discrepancy by the
normalized total absolute load and $\beta_s$. For the probe draw
independently on its free entries and use the winning sign in
place of $\beta_s$. A zero mass contributes zero without a draw.
These estimates are unbiased by summation under the ideal draw
law. Section~\ref{sec:t22} couples the finite draws to this law.
The boxes and absolute tests bound both their separate magnitudes
and the magnitude of their sum by $L=n^{[.24752]}$, since $.5-c=[.24751]$ and the
gap absorbs $3t$ and all logarithmic factors. Combine input
coefficients once and read one cached scalar row per sampled
term, at $\tO(n)$ cost for a draw over all levels. By scalar
Bernstein a full estimate takes $\tO(L^2 n^{[.000001]})$
independent draws. In fact the variance is at most $L^2$, so
the exponent in the tail bound for $m$ draws is at least a
constant times $m\zeta^2/L^2$. Include a factor $h^2$ for
amplification since $[.000001]/2=[5\cdot10^{-7}]$ is equality.

Partition each state into portions ending after
$\lceil n^{[.00966]}\rceil$ events or at state end. There are
$\tO(n)$ portions. At position $i\ge1$ in a portion set
\[
 T_0=n^{W_d},\qquad p_i=\frac{n^{[.00967]}}{\max(T_0,i)}.
\]
Toss a base coin of probability $p_i$ for full inspection.
Independently for every dyadic $1\le R\le L$ toss a coin of
probability $Rp_i$. On a hit use $\tO((L/R)^2)$ fresh draws to
estimate $\ell$ within $R/4$, forcing full inspection if the
estimate is at most $-R/2$. Round probabilities up to dyadic
powers, at most doubling them. They fit since
$[.00967]+[.24752]<W_d$. Inspect at most once per iteration.
A forced inspection has $\ell\le-R/4$ and consumes an event.

Continue the independent coin streams hypothetically to $T_*$
in each portion. Harmonic summation bounds the expected base hits
by $O(h n^{[.00967]})$ and the scale hits by $R$ times this.
The indicator tail bound gives the same orders up to logarithms
simultaneously. Extra full inspections are bounded by the portion
event count. Summing over scales gives at most
$\tO(n^{[.00967]}L^2\sum_R 1/R)=\tO(n^{[.00967]}L^2)$
preliminary draws per portion. Proposals and measurement rows use the
prepared arrays at cost exponent $1+a+O(u)$ each, with internal
path rejections charged in Section~\ref{sec:t19}. Even cubic
history work fits since $3a+[.0098]<1.5$. The comparisons for a
portion are
\[
 [.00967]+\max\{a,2[.24752]+[.000001],[.49531]\}<W_*,
 \qquad [.00967]+[.00012]<a.
\]
In particular precompose the small signs together, keeping unused
columns private. Charge the fresh fit cursor, restarts and final
samples by the inspection schedule of Section~\ref{sec:t05},
including its $O(u)$ product allowance. No skipped inspection
uses a cursor entry.

For the base coin designate positions with $\ell\le K^{-5}/12$,
and for the scale $R$ designate those with $\ell\le-R$. These
predicates are fixed before drawing the respective coins.
For one stream let $B_0$ sum the actual designated probabilities
and $N_0$ count designated hits, padding stopped prefixes by
zeros. At a designated position of conditional probability $p$
the conditional multiplier of $\exp(-N_0)$ is
$1-(1-e^{-1})p\le\exp(-(1-e^{-1})p)$. Iteration gives
\[
                    \E\exp((1-e^{-1})B_0-N_0)\le1.
\]
On an accurate prefix each designated hit uses an event, including
a scale hit since its estimate is at most $-3R/4$. In a prefix
of length $k$, more than $n^{-t}\max(T_0,k)$ base designations,
or more than $n^{-t}\max(T_0,k)/R$ scale designations, imply
$B_0\ge n^{[.00967]-t}$ while $N_0\le\lceil n^{[.00966]}\rceil$.
Exponential Markov and a union bound over the polynomially many
possible starts, prefixes and scales exclude these violations.
This bounds the intersection with accuracy without conditioning
the coin streams on it.

Charge positive deficits with $\ell>-1$ to the base count
at cost at most two each. Charge $-2R<\ell\le-R$ to the
scale count at cost at most $3R$ each.
The sum of $\max(T_0,k)$ over portions is
$\tO(nT_0+T_*)$. This gives the first term of the asserted
bound for all complete portions and the current partial portion.
The allowance $2n^{1+[.5047]}$ also covers a stopping boundary,
since even one extra deficit is at most $L+1$.
Both terms are negligible since $K^5=O(n^{5t/10000})$
and $[.5047]<W_d$.
\end{proof}

\begin{lemma}\label{lem:t20-stopped}
Let $N$ count executed descent iterations through the first
invalid input, accuracy or deficit failure, work or evaluation
overrun, or iteration cap, with the stopping convention below.
For a repair of row $a$ let $\theta_a$ be its threshold and
$c_*=n^{\rho_0}/\log^{C_*}(2n)$ its step coefficient from
Section~\ref{sec:t17}. Then
\[
 \frac{K^{-5}}6\E N+
 \frac13\E\sum_{\rm repairs}c_*\theta_a^2
 \le \tO(n^{1+A_0})+o(K^{-5}T_*).
\]
The probability of reaching $T_*$ is $o(1)$. The stopped
expected work and evaluations have exponent at most $2.5+O(u)$.
\end{lemma}

\begin{proof}
Stop before supplying an invalid input. Test the outcome of a
randomized action, including its work and accuracy, only after
its entire draw. For analysis allow the one final action to
finish even if the implementation aborts at a cap. Stop on
crossing the prefix deficit budget or on the first failed
guarantee. At most one additional loss of size $O(L)$ occurs.
Truncate also at the deterministic caps, padding by null steps.
Immediately before each step its execution indicator is
measurable in the history used for its conditional decrease.
More precisely, write $\mathcal F_i$ for the history just before
draw $i$, $I_i$ for its execution indicator and $D_i$ for its
potential decrease, excluding openings. Then
$\E[I_i D_i]=\E[I_i\E(D_i\mid\mathcal F_i)]$. For a descent
draw the candidate and inspection decision belong to $\mathcal F_i$.
For a repair the selected row and step size belong to it.
Apply~\eqref{eq:t20-descent} and the conditional repair
inequality of Lemma~\ref{lem:t17-motion} inside these expectations.
Summing telescopes because openings are
charged on their actual prefixes and discards are nonincreasing.
Priority corrections give an additional nonnegative decrease.
The final squared potential is nonnegative. Now
$2\ell\ge K^{-5}/6-2(K^{-5}/12-\ell)_+$, so
Lemma~\ref{lem:t20-screening}, the extra $O(L)$ and the
$T_*o(K^{-10})$ error give the asserted inequality. This argument
uses no success event for future draws. Since
$W_d-A_0=2\cdot10^{-6}u$, division by $K^{-5}T_*$
gives $\E N=o(T_*)$, proving the cap claim by Markov's inequality.

Fix a middle level. In scalar weights $w_i=W_i/n^{\rho_0}$ a
repair has weighted absolute variation $\tO(\theta_a)$ by the
absolute row sum. Since every box and strip has
$\theta_a\ge\theta_{\min}$, the stopped inequality gives
\[
 \E\sum_{\rm repairs}1
 \le \E\sum_{\rm repairs}\frac{\theta_a}{\theta_{\min}}
 \le \frac{\E\sum_{\rm repairs}c_*\theta_a^2}
          {c_*\theta_{\min}^2}
 \le \tO(T_* n^{2p_*-\rho_0}).
\]
The second inequality uses $x\le x^2$ for $x\ge1$.
By Lemma~\ref{lem:t17-search}, $2p_*-\rho_0\le[.495014]$,
so even after summing over the fixed list of levels the expected
count is at most $T_* n^{[.49502]}$ for large $n$. A gradient has
variation $\tO(n^{p_*-\rho_0})$, hence the same bound in mesh
units as the repairs after summing over $T_*$ iterations.
For direct touches use $[.49502]+[.50401]<1$. For the reverse
lists and denominator heaps of Lemma~\ref{lem:t17-heaps} use
$[.5045]+2p_*-\rho_0+5\eps\le1-.00048595u<1$.

Count repairs of the dictionary strips separately. Each has charge
$c_*\theta^2$, so their expected number at this level is at most
$\tO(T_* n^{2p-\rho_0})$. Conditional on such a repair the expected
number of vector actions is at most
$c_*\theta n^{-A_0}/\xi_v$, where $\xi_v=n^{-U-[.00003]}$.
Multiplication gives $\tO(T_* n^{2U-A_0+[.000031]})$.
Box repairs have zero vector part. Since $2U-A_0\le2\Delta$,
the result, including gradient draws, is
$\tO(T_* n^{2\Delta+[.00004]})$ per type. At priority steps
with normalized discrepancy $V$, retain the decrease of order
$n^{A_0}\xi_v\theta V$ in the telescoping inequality. This bounds
the expected sum of $V$ by $\tO(T_* n^{2U-A_0+[.000031]})$.
As in Lemma~\ref{lem:t17-motion}, dividing by $2B$ still gives
at most $\tO(T_* n^{2\Delta+[.00004]})$ priority steps in expectation.
Thus scans of width exponent $1-T$ fit by
$2\Delta+[.00004]<T$. For second-copy renewals the charges
per gradient, nonzero repair and priority step are respectively
$n^{3\Delta+[.0002]}$, $n^{\Delta+[.0001]}$ and
$n^{[.0001]}V$. The preceding counts and the branchwise
$b_*+3\Delta+[.0011]<1$ of Lemma~\ref{lem:t17-motion}
pay for the renewed dictionary projections as well.

Each descent iteration, including a skipped inspection, uses
$\tO(n)$ further work and evaluations for display access,
sorting, order prefixes, membership edits, load preparation and
updates. There are $\tO(n)$ ordinary slots, with boundary
counts of exponent $1-l+O(u)$ at clock $l$ and charged group
counts of exponent $1-q+O(u)$ at width exponent $q$ by the
schedule and reservation bounds of Sections~\ref{sec:t03}
through~\ref{sec:t19}. Their work allowances are respectively
$1.5+O(u)$, $1.5+l+O(u)$ and $1.5+q+O(u)$.
Summing these charges, the screening costs and the stopped
iteration costs proves the claim.
\end{proof}

\section{Deterministic verification, recovery and fallback}\label{sec:t21}

The only acceptance criterion for a trial is a verified proof of
optimality. We first describe that proof independently of the
search. We then show how to recover its numerical witnesses
without repeating the search or trusting its estimates.

\subsection{Chronological verification}

\begin{lemma}\label{lem:t21-verifier}
The following deterministic verifier accepts only minimizers.
Its certificates have size $\tO(n^2)$ and it uses $\tO(n^2)$
evaluations and edits. Its additional work consists of
$\tO(n^2)$ operations and one exact grid product of dimension
$O(nh)$.
\end{lemma}

\begin{proof}
Evaluate the claimed set to obtain $u_{\rm out}$ and evaluate
both endpoints. Require $u_{\rm out}\le\min\{f(\emptyset),f([n])\}$.
Throughout the replay call $X$ protected if $f(X)\le u_{\rm out}$.
Start with singleton blocks and no arrows. Check a chronology of
$O(nh)$ row births, scans, arrows and balance records, with at
most $n-1$ mergers. Use fixed upper bounds from the transition
counts of Section~\ref{sec:t02}. Reject malformed sizes, missing
witnesses, forward references, invalid indices and any failed
check. Inductively, protected sets are unions of the current
blocks and respect every proved arrow. In particular, a protected
set can be read in every earlier partition.

\paragraph{Greedy and arrow rows.}
For each greedy birth check that the supplied partition is the
partition at that time and that the order is a permutation of
its blocks. Require a witness set $W_i\subseteq[n]$, evaluate
it, and check
\[
 u_{\rm out}\le f(W_i)=\nu_i\le\min\{f(\emptyset),f([n])\}.
\]
Form $G_i$ on the birth blocks by setting both endpoints to zero
and using $f([A])-\nu_i$ on proper nonempty block sets $A$,
where $[A]$ denotes their union. The upper bound makes both
endpoint changes decreases, which preserve submodularity.
Recompute the greedy vector $b_i$ by evaluating the order
prefixes and taking successive differences. Diminishing returns
gives $b_i(A)\le G_i(A)$ by summing the marginals of members
of $A$ on the full prefixes. Hence the unscaled slack
$d_i=G_i-b_i$ is nonnegative, submodular and zero on prefixes.
For protected $X$ one has $b_i(X)\le G_i(X)\le0$.
A zero row proves optimality immediately, since a strictly better
set would be protected, proper and nonempty, with $G_i(X)<0$.

An arrow row must be $b_i=e_j-e_k$ for an already proved arrow
$j\to k$ on the birth partition, with distinct endpoints. Its
sum on a protected set is nonpositive as well. For every row
used subsequently require a validated birth and positive birth
normalization $\sigma_i=\|b_i\|_1>0$. On coarsening, sum its
coordinates into each current block, retaining $\sigma_i$.
Denote this aggregate by $a_i$. It has the same value as $b_i$
on protected sets.

\paragraph{Balance records.}
A record has $m\ge 2n\ge 2$ slots, $m=O(nh)$, counting unused
cube slots as in Lemma~\ref{lem:t02-balance}. Check that the
noncube slots reference previously validated nonzero rows on
valid birth partitions, allowing copies. Here $w_i$ denotes a
certificate weight. Require dyadics
$Q^{-11}\le w_i\le Q^{126}$ on mesh $2^{-400h}$.
For each referenced row lift $b_i/\sigma_i$ uniformly inside
each of its birth blocks, rounding each entry within $2^{-300h}$
on that mesh. Multiply the lifted columns by the weights exactly
and \emph{sum the resulting entries onto the current pause
partition}. Check that the resulting vector $\widetilde Y$
has $\|\widetilde Y\|_1\le5m$. For the true aggregate
\[
       Y=\sum_i w_i a_i/\sigma_i,\qquad
       \|\widetilde Y-Y\|_1\le mnQ^{126}2^{-300h}<m/10,
\]
since block summation contracts $\ell_1$ error. Thus passing
implies $\|Y\|_1\le6m$ and true norm at most $4m$ suffices
to pass.

All summands of $Y(X)$ are nonpositive for protected $X$, so
each has magnitude at most $6m$. Permit exactly the following
balance deductions at this partition.
\begin{enumerate}
\item For a listed nonloop arrow with $w_i>12m$ merge its
endpoints. The arrow already excludes the tail alone, and the
head alone would contribute $-w_i/2<-6m$.
\item For a listed greedy row allow a scan with $B'=100m^2$
and $B=2B'\sigma_i/\chi_i$. Require a finite fixed-point dyadic
$\chi_i=k_i/2^{300h}$ on the screening mesh of Section~\ref{sec:t02}.
Require $k_i$ to be an integer and check $0<\chi_i\le2w_i$.
Both numerator and denominator have $O(h)$ bits since
$k_i\le 2^{300h+1}Q^{126}$. The scan is valid because
\[
 d_i(X)\le-b_i(X)\le 6m\sigma_i/w_i
                 \le B'\sigma_i/w_i\le B.
\]
\item For each greedy slot compute
\[
 r_i=2^{-300h}\left\lfloor 2^{300h}
       \min\{Q^{50},(\nu_i-u_{\rm out})/\sigma_i\}\right\rfloor.
\]
Allow termination if $\sum_{\rm greedy}w_i r_i>6m$.
Truncation and downward rounding precede weighting.
A proper nonempty protected set would have
$-b_i(X)\ge\nu_i-f(X)\ge\nu_i-u_{\rm out}$ for every such
row, giving $-Y(X)>6m$. As neither endpoint can improve the
answer, the test proves optimality.
\end{enumerate}

\paragraph{Single-slack scans.}
Besides the balance threshold one may always take $B=\sigma_i$
for a greedy row since $d_i(X)\le-b_i(X)\le\sigma_i$.
Validate the birth-block set $A$ and check $d_i(A)>4n^2B$
exactly, clearing the positive dyadic factor in the balance case.
Replay Lemma~\ref{lem:t02-implications} in its birth order.
Specifically, for prefixes $P_k$ find a member $j$ of $A$ where
$d_i(A\cap P_k)$ increases by more than $4nB$. Such a member
exists by telescoping. Diminishing returns and nonnegativity
give $d_i(S)>4nB$ for every $j\in S\subseteq A\cap P_j$,
using indices in birth order. Starting at $C=P_j$, examine
$k=j-1,\ldots,1$ and delete $k$ if
$d_i(C\setminus\{k\})-d_i(C)\le2B$.
For protected $X$ containing $j$, all previously retained
members belong to $X$ by induction. If $k\notin X$, put
$W=X\cup P_{k-1}$. Then $d_i(W)\le B$ by submodularity and
prefix tightness, and $C\cap W=C\setminus\{k\}$. Submodularity
forces deletion. Thus all retained members are forced by $j$.
At the end $d_i(C)\le2nB$, so at least one retained member
is outside $A$. Validate the claimed arrow against the scan
and map its endpoints to current blocks. The two passes use
$\tO(n)$ work and evaluations by maintaining the modular sum
and editing each underlying element a bounded number of times.

\paragraph{Mergers and completion.}
Also allow merger of two distinct blocks when the record exhibits
directed paths of proved arrows in both directions. Verify each
edge after mapping historical endpoints to current blocks.
Equality of membership follows along the paths. This and the
balance merger preserve the induction invariant. At one block
only endpoints can be protected, so one may terminate. Require
one of the proved termination rules and discharge every pending
check before returning, including for an early zero row.

To batch the checks, retain the partition at each record. Form
one matrix of rounded lifts on the original ground set and a
matrix with one weight column per pause, adding weights on
repeated references and using zeros elsewhere. Compute their
exact product by Theorem~\ref{thm:t01-rect} and aggregate each
column in $O(n)$ operations on its saved partition. Deferred
checks create no circular dependence. Conditional on passing
all numerical checks the induction uses only earlier deductions.
One may keep the mapped endpoints of all proved arrows explicitly
and update them at every merger. Orders, sets, paths, lists and
partition snapshots have $O(nh)$ entries per record, and the
fixed grid values occupy $O(1)$ logarithmic words each.
This proves the size, evaluation and work bounds.
\end{proof}

\subsection{Recovering the balance witnesses}

\begin{lemma}\label{lem:t21-recovery}
On an accurate terminating run a certificate passing
Lemma~\ref{lem:t21-verifier} can be constructed with work
exponent $2.5+O(u)$, including verification, and $\tO(n^2)$
additional evaluations.
\end{lemma}

\begin{proof}
Maintain the membership array in a persistent binary tree,
copying the root path on each edit at cost $O(h)$. At an
improvement remember the root for that evaluation. Materialize
the sets of retained incumbents from these versions. Record
first-center births, first guards used for large-prefix exits,
any terminating zero row, the inputs and conclusions of all
scans, and the arrows and paths used for mergers. A historical
arrow is referenced by its original proof. Keep the first-center
list fixed throughout each pause and log the actual screening
coefficients used there. A second-center pause needs just its
cycle. We explain how to supply the first-center weights.

\paragraph{Accuracy needed.}
At a pause let $V$ have the physical normals as rows, including
cube rows, and let $s_i$ be the actual slacks. Let $l_i$ be
the actual patched negative derivatives with respect to slack.
With $S$ the current block-constant space set
\[
 D=\operatorname{diag}(1/s_i),\quad H=V\T D^2 V,\quad
 g=V\T l,\qquad d=\mathcal R_S(H)g,\qquad
 \phi=l-D^2Vd.
\]
Thus the restricted solve uses the logarithmic metric, even in
a patch. By Lemma~\ref{lem:t02-balance},
$\|DVd\|_2\le1/128$, $\|Y(\phi)\|_1\le2m+1$ on noncube
slots, and $Q^{-10}\le\phi_i\le Q^{125}$. In particular
$2\|d\|^2\le d\T Hd\le1/128^2$.
Compute $d$ and slacks with Euclidean error below $Q^{-800}$,
increasing slack precision to evaluate each $l_i$ to $Q^{-1000}$.
Since $\|D\|\le Q^{122}$ and $\|v_i\|\le2$, the error in
$l_i-v_i\T d/s_i^2$ before final rounding is at most
\[
 Q^{-1000}+8Q^{366}Q^{-800}\|d\|+2Q^{244}Q^{-800}
                  < Q^{-420}<2^{-400h}
\]
for sufficiently large $n$, by the difference of reciprocal
squares. Here we first vary the slacks with $d$ fixed, then vary
$d$ at the computed slacks, requiring the computed reciprocals
to be clipped at $Q^{122}$ as permitted by \textnormal{(G)}.
Round to mesh
$2^{-400h}$. Since $\|a_i/\sigma_i\|_1\le1$, the change in
aggregate norm is at most $2m2^{-400h}$. Thus the weights lie
in the permitted range and satisfy
\begin{equation}\label{eq:t21-weights}
 0.9\phi_i\le w_i\le1.1\phi_i,\qquad
 \|Y(w)\|_1\le2m+2<4m.
\end{equation}

\paragraph{Reconstructing the represented points.}
At each pause save the measurements actually stored, the current
list indices, partition, refresh offset, row versions, offsets,
anchors and patch data. Retain the whitening map $A$, the original
split generators with their private axes, and the grid operands
of all implicit columns. Store common objects once, with separate
indices for distinct versions. For an inner epoch form all
implicit columns $A\T v$ together, split by $F_0,I-F_0$, and
append the private diagonals. Include cached explicit columns.
If a product was defined before rounding, evaluate it from its
original operands before rounding again. For the resulting
generator matrix $B$ form $B\T B$ once. At a pause with list
$I$ and measurement vector $m_I$ solve
\[
             (B\T B)_{I,I}z_I=m_I
\]
and pad $z_I$ by zeros outside $I$. The singular values of
$B_{:,I}$ are bounded below by $Q^{-10000}$ because each
column has its own private entry. This recovers the unique
displacement in the represented span, including any previous
step errors. Multiply $B$ by the padded columns together,
discard the dummy coordinates, apply $A$ in batch, add the
respective refresh points and average on the current blocks.
Multiplication by the matrix of epoch normals and subtraction
from the offsets now gives every required physical slack.

Use width exponent $[.498]$ for the union and for the pause
columns, splitting excess pauses into further batches. The
$[.4957]$ cumulative change bound fits this width, with a
closing jump processed across the boundary. Lemma~\ref{lem:t03-schedule}
bounds the number of inner starts by
$\tO(n^{1-[.4955]+t/20})$. Additional full pause batches
cost at most the total pause count divided by $n^{[.498]}$.
Every large product has a side of exponent at most $[.498]$,
hence costs $\mathcal U(1,1,[.498])+t/10=2+O(u)$ in exponent.
Each pause also uses a square solve of width exponent $[.498]$.
Thus both totals fit the claim. In particular logging a refresh
or a generator does not require materializing a new dense
operator at each pause.

\paragraph{The two master lists.}
Group ordinary states for the balance solves separately from
the inner epochs. Cut a batch at $\lceil n^{.750}\rceil$
changes, ordinary slots or pauses, whichever comes first.
Subdivide it by the same rule at $\lceil n^{.655}\rceil$.
Log every change of row status (including departures, returns
to the core, insertions and deletions), anchor replacement,
row version change and merger in the outer union. Count changes
with multiplicity at both scales. Close before a jump that would
cross the bound, incorporating it in the next baseline. There is no
pause inside a jump or tilt path. Charge an early close to
the preceding count together with the crossing jump, so each
change is counted at most twice per scale. Include all carried
exceptions at either start, of exponent at most $[.4955]$ up
to logarithms. They occupy a vanishing fraction of either
budget. Each return to the core replaces an anchor, and each
replacement follows a birth or departure. Thus the row and merger
counters and Lemma~\ref{lem:t02-motion} bound the total by
$\tO(n/\xi^2)$, giving
$\tO(n^{1-.750+O(u)})$ batches and
$\tO(n^{1-.655+O(u)})$ sub-batches, including inherited cuts.

Save the same data at each start as at a pause. Reconstruct
starting slacks with the pause columns above, adding at most
one column per start and thus $\tO(n)$ columns in all.

Let $L$ have the normalized block indicators at the outer start
as columns. Index copies and versions separately, even for equal
normals, and put $c_i=L\T v_i$. At every state $z$ use the
survivor status of the \emph{current inner epoch} of
Section~\ref{sec:t03}. Define the proxy without penalties by
$P(z)=\sum_i\lambda_i(z)c_i c_i\T$, where the weights are
\[
 \lambda_i(z)=
 \begin{cases}
 r_i(z)^{-2} & \text{for a survivor with current core anchor }r_i(z),\\
 s_i(z)^{-2} & \text{for a live exception with actual slack }s_i(z),\\
 0 & \text{for an absent or deleted version}.
 \end{cases}
\]
In particular a row that departed and was reanchored since the
outer start uses its new anchor whenever it is a survivor.
On every current survivor the departure test gives
$|s_i(z)/r_i(z)-1|\le 2\xi/3$, so the ratio of the true weight
to the proxy weight is $(s_i(z)/r_i(z))^{-2}=1+O(\xi)$.
Exceptional weights agree exactly. Write $P=P(z)$ and let $H$
be the true logarithmic Hessian at $z$. Since $\xi=o(1)$,
summing the positive semidefinite row forms gives for large $n$
\begin{equation}\label{eq:t21-sandwich}
                 0.99P\preceq L\T HL\preceq1.01P.
\end{equation}
Congruence preserves these inequalities on every allowed space.
The cube and \textnormal{(G)} give polynomial spectral bounds
in both directions there.

At the outer start $z_0$ form $H_0=P(z_0)$ and $R=H_0^{-1}$.
Write $P=H_0+CTC\T$ with constraint $E\T x=0$. For each changed
term use copies of $c_i$ in $C$ with diagonal entries
$-\lambda_i(z_0)$ and $+\lambda_i(z)$ in $T$, omitting zeros.
The two signs can share a column by taking the difference.
The columns of $E$ are successive unit merger differences, each
in the preceding allowed space and orthogonal to the new one.
They are orthonormal.

Here is the signed solve used at both scales. With
$U=[C,E]$, $B_0=\operatorname{diag}(I,0)$ and
$T_0=\operatorname{diag}(T,I)$ solve
\[
 (B_0+U\T R U T_0)y=U\T R b,\qquad
 x=Rb-RU T_0y.
\]
Substitution gives $y_1=C\T x$, $Px+Ey_2=b$, $E\T x=0$.
For arbitrary small-system right side $(r,s)$ instead, take
$x=-RUT_0y$. Then $y_1=C\T x+r$, $E\T x=-s$ and
$Px+Ey_2=-CTr$. Eliminate $x$ using $P^{-1}$.
When present $E\T P^{-1}E\succeq\|P\|^{-1}I$, giving a unique
polynomially bounded solution for unit data. Conversely this
solution recovers $y$. Thus the small matrix and its inverse
are polynomially bounded even for dependent normal columns.
Normal equations and Lemma~\ref{lem:t01-spd} suffice.

At either scale list the live exceptions at its start and the
old and new columns of every subsequent logged change through
the end of that interval, including all merger directions.
Until its next transition each starting survivor keeps its
core anchor scale. Varying the slack of an exception changes
only a diagonal entry. Thus the outer union and each sub-batch
list need only constantly many columns per initial exception
or change. Their widths are respectively
$\tO(n^{[.4955]}+n^{.750})$ and $\tO(n^{[.4955]}+n^{.655})$,
which fit $[.751]$ and $.656$ at fixed $j$.

Compute the image of the outer union under $R$ and its Gram
in $R$ once. At each sub-batch start $z_1$ apply the signed
formula for changes since $z_0$. Write $R_1$ for this constrained
solution operator and $L_1$ for an orthonormal basis of the
sub-batch starting space in outer coordinates. With $P_1=P(z_1)$,
\[
                  R_1=L_1(L_1\T P_1L_1)^{-1}L_1\T.
\]
In particular it vanishes on the perpendicular space. For each
pause $z$ in the sub-batch apply the formula again with $R_1$,
the sub-batch list and the mergers since $z_1$. Both signed
Woodbury updates use the same current-anchor rule. Hence the
coefficient of each $c_i c_i\T$ telescopes as
\[
 \lambda_i(z_0)+\bigl(\lambda_i(z_1)-\lambda_i(z_0)\bigr)
              +\bigl(\lambda_i(z)-\lambda_i(z_1)\bigr)=\lambda_i(z).
\]
Every nonzero difference occurs on the corresponding list.
In particular, if a row was reanchored before $z_1$ and remains
a survivor with that anchor through $z$, the last difference
vanishes even when $s_i(z_1)\ne s_i(z)$. Restricting this sum
to the nested merger spaces therefore gives exactly the proxy
in~\eqref{eq:t21-sandwich}.

In the second formula sandwich $R_1$ between the original second
columns or right sides. This inserts $L_1\T$ on each argument,
and later merger directions already belong to its range space
in outer coordinates. The conditioning proof therefore applies
on the smaller space. No inverse of a zero extension is needed.
Each exception at $z_1$ was exceptional at $z_0$ or entered
the outer union at a change. All later changes are logged there
as well, so every second column is available. Extract all cross
products from the union Gram. In each refinement apply the
first formula simultaneously to the second list and all pause
right sides in its sub-batch. For example the correction to a product
$U_2\T R b$ for second columns $U_2$ is
$-U_2\T R U T_0y$, using only small matrices. After both solves
combine the coefficients on the outer union before expanding
back into physical space. In particular the dense products
through $R$ are shared by the entire outer batch.

\paragraph{Residual correction and cost.}
Start at zero. For each pause repeatedly apply its two-stage
constrained proxy solve to $L\T g-L\T HLx$ and add the result
to $x$. The fixed point on the allowed space is $L\T d$.
On that space diagonalizing the restricted true metric in
the restricted $P$ metric gives eigenvalues in $[.99,1.01]$.
Hence the error contracts by a factor at most $.01$ in
$P$-norm. Multiply by the common physical row matrix and its
transpose on all pause columns together, inserting zero masks
and actual inverse squared slacks between products. Form $g$
similarly using $l$. Project by block averaging after every
step, storing one rounded value per block.

The initial error is polynomially bounded. Use $O(h)$ iterations
to reduce its exact contribution below $Q^{-800}/4$ in Euclidean
norm. All fixed-depth tables and one step at a bounded input
use products, reciprocals and polynomially conditioned systems.
The product triangle inequality and inverse difference identity
allow Euclidean error below $Q^{-1100}$ per step, including the
effects of common tables and projection. By \textnormal{(G)}
this is below $Q^{-950}$ in $P$-norm. Summing the geometric
series preserves the polynomial iterate bound and gives the
claimed accuracy. The final products $Vd$ also batch.

The dense outer work, first small systems per sub-batch and
second systems per pause have respective limiting total exponents
\[
  1-.750+2.25=2.5,\qquad
  1-.655+2.25(.75)=2.0325,\qquad
  1+2.25(.656)=2.476.
\]
The first small systems include the simultaneous right sides.
These estimates allow $O(u)$ in the exponents for the actual
widths, counts and product overheads.

\paragraph{Why the records pass.}
All retained incumbents lie between the final value and both
endpoints. On a large-prefix exit the first guard's actual birth
row gives $d_i(A)>(Q^{10}-1)\sigma_i>4n^2\sigma_i$.
At a first-center pause the screening bounds
$.95\phi_i\le\chi_i\le1.05\phi_i$ and~\eqref{eq:t21-weights}
give $0<\chi_i\le2w_i$, and $\chi_i>40m$ gives $w_i>12m$.
The crossing search of Section~\ref{sec:t02} supplies a row
with $(\phi_i/\sigma_i)d_i(A)>32n^2 B'$.
Since $32>8/.95$, this implies the strict scan inequality for
$B=2B'\sigma_i/\chi_i$. Use precisely the screening value
employed in that search. All second-center cycle edges have
already been proved by scans.

An endpoint decision implies
$\sum_{\rm greedy}\phi_i(\nu_i-\nu)/\sigma_i>B'$ at the then
incumbent $\nu\ge u_{\rm out}$. Thus the untruncated sum with
$w_i$ and $u_{\rm out}$ exceeds $.9B'=90m^2>6m+1$.
If any ratio reaches $Q^{50}$ its contribution alone is at
least $Q^{39}>6m$ by the slot bound. Otherwise downward
rounding loses at most $mQ^{126}2^{-300h}<1$. This proves
the endpoint test as well. The certificate sizes follow from
the $O(nh)$ separations and scans and at most $n-1$ mergers.
\end{proof}

\subsection{A deterministic fallback}

\begin{lemma}\label{lem:t21-fallback}
There is a deterministic certified algorithm using $\tO(n^2)$
evaluations and $O(n^{C_0})$ additional work for a fixed
integer $C_0\ge4$.
\end{lemma}

\begin{proof}
Use both centers of Section~\ref{sec:t02} with pure logarithms,
no resets and no random estimates. Start each at the origin
with the cube. Use $K=n^{1/1000}$ rounded up to a power of two,
and enumerate at the bounded sizes preceding the constant
inequalities below. Maintain the actual stored point constant
on each block. Clean before separation. In the first center
sort this point in decreasing order, evaluate every prefix and
update the incumbent before forming the greedy row. A zero row
terminates. Otherwise take $M$ to be the pairing of the raw row
with the block point divided by its birth mass. By summation
against successive gaps all proper prefix values after shifting
are nonnegative, so $M\ge0$. At a first-center pause apply the
immediate merger and endpoint rules or keep its list fixed and
run the second center. Use the decreasing order of that stored
point for the crossing search. The arrow leaving a prefix has
nonnegative pairing before rounding, so take $M=0$.
At a second-center pause extract the directed cycle and merge
in both centers.

Use the rounded uniform lift on mesh $2^{-300h}$. Rounding
changes either pairing by at most $n2^{-300h}$ in the cube.
Compute the rounded pairing and unrestricted dual width directly
to absolute error below $Q^{-200}$, using bounded ratios for
the normalized score. Since $q\ge Q^{-136}$ by \textnormal{(G)},
these errors imply all three bounds of \textnormal{(B)}.
Form gradients, Hessians, screening values and leverages directly,
using $l_i=1/s_i$. Solve the Newton and penalty systems in
orthonormal restricted coordinates. By \textnormal{(G)} the
inverse slacks, operator norms and inverse norms are polynomially
bounded, also after restriction. Thus one can meet the local
$10^{-6}$ step and gradient tolerances and the cleaning tolerances
by fixed polynomial precision, including rounding to a common
dyadic per block and averaging at a merger. The local step proof
of Section~\ref{sec:t02} applies with zero patch error. In
particular pair insertion and low-leverage deletion keep the
decrement below $1/32$ before recentering, and each recentering
restores it below $1/128$. Compute the weights directly by the
restricted formula in Lemma~\ref{lem:t21-recovery}.

For completeness, let $I_+,I_-$ count pair insertions and
deletions, $P_*$ the increases of the barrier minimum from
penalties and restrictions, and $r$ the surviving active copies
born with $M\le10^4q$. At insertion the two new terms together cost at least
$2\log(2/1.00001)$ at the old center. The new decrement is at
most $1/32$, so the new minimum is at most $1/1024$ below
this new barrier value. At deletion the removed logarithm is
at most $-\log 2$, since the tested slack exceeds twice its
birth scale, and the same decrement bound applies. Thus the
respective gains in the minimum are at least $1$ and $1/2$.
At zero each permanent or active term costs at most $.70$,
and those with $M>10^4q$
cost at most zero. There is no reset variation. Thus
\[
 I_++I_-/2+P_*\le 0.70(I_++r).
\]
For the reference matrix of cube and active rows with inverse
squared reference scales, order the $r$ surviving terms by
their last reference update. At birth their reference is
$2w\le640q$ and the preceding reference matrix is dominated
by $16H$ by cleaning. At doubling, leverage exceeds $2^{-14}$
and all relative slack ratios are bounded by a constant times
the maximizing ratio. Thus the squared dual length of the
newly scaled row in the preceding reference matrix is bounded
below by an absolute constant in either case. Indeed at a
doubling with old reference $u_i$, the matrix is at most
$O((s_i/u_i)^2)H$ and the new scale is $2u_i$.
Earlier surviving terms already had their final scales.
The determinant lemma gives growth by a constant factor per
term from $2I$. The trace is $O((n+I_+)Q^{200})$ since inserted
reference scales are initialized at twice the birth parameter
$w\ge2Q^{-100}$. The arithmetic-geometric mean inequality gives
$r=O(n\log(Q+I_+))$, hence $I_++I_-+P_*=O(nh)$
by the preceding display, first on the preliminary polynomial
caps of Section~\ref{sec:t02} and thus without reaching them.

Each reference doubles only $O(h)$ times by the slack bounds.
The merger homotopy uses $O(h)$ small-discrepancy increments
per merger and charges every other increment a constant to
$P_*$. Each first-center pause either terminates or leads to a
merger, possibly after second-center insertions. Each crossing
search tests the two adjacent prefixes and uses at most one
single-slack scan before insertion, merger or termination.
Consequently there are $O(nh)$ orders and scans, each with
$O(n)$ evaluations, and all other operations, including the
dense solves and deterministic verification, take polynomial
time. The accurate-run implications above apply to these
direct computations. Fix $C_0\ge4$ large enough to bound
their work, including all grid operations.
\end{proof}

\section{Precision, uniformity and the exact algorithm}\label{sec:t22}

We first implement a trial for fixed $j$. The constants in this
implementation may depend on $j$. We then construct one algorithm
that chooses a completed program using only the input size.

\subsection{Oracle operations and auxiliary precision}

\paragraph{Exact decisions.}
Keep oracle values in the linear registers of Section~\ref{sec:t01}.
Take differences on the actual queried prefixes. Compute absolute
values by sign comparisons, and sum these values to obtain the
birth mass. Within a weight class sort the absolute routed loads
and take their signs on the raw row before normalization.
Use common dyadic grids for routing, test and display coefficients.
For each exact positive denominator $b_0$ in~\eqref{eq:t10-tests}
round its reciprocal upward to the least power of two $\gamma$
with $\gamma\ge 1/b_0$. Then $1\le b_0\gamma<2$. As in
Section~\ref{sec:t10}, fix this factor before comparing scores
and use it in both the test and its attaining vector.
Clear the common power of two, the factor $k_*(k_*+1)$ in the
auxiliary order, and $Q^{200}$ in comparisons with the mass
floor. Maxima, winning signs, comparisons with guards and
doublings then use linear forms only. Retain the original row
and scale of each guard, so successive replacements do not
multiply the old denominators. Break ties consistently on the
stored entries, score the same entries and query all required
prefixes. Comparisons in a scan clear the positive dyadic
threshold before comparing the two linear forms.

For a nonzero row, $|b_i|/\sigma\le1$ and
$Q^{-200}\le D_0/\sigma\le Q^{O(1)}$ by the test coefficients,
display bounds and scale stopping rule. These bounds also hold
on negation. For a bounded ratio of linear forms, check the
denominator sign and range first, clipping where prescribed.
Compare the numerator with dyadic multiples of the denominator
by bisection, or subtract descending doubled multiples after
scaling to the required mesh. The remainder gives the exact
downward rounding and equality test. For sampling by absolute
load, compare a uniform dyadic fraction of the total raw mass
with the raw cumulative sums. Use the zero-mass rule only at
exact zero. This works for arbitrarily small positive totals.
All cleared integer multipliers on oracle registers have
polynomial size in magnitude at fixed $j$ and are implemented
by doubling and signed addition. Products of auxiliary numbers
are performed only after passing to bounded grid data. No
operation divides one unrestricted oracle value by another.

\begin{lemma}\label{lem:t22-precision}
For fixed $j$ the capped trial can be implemented with
$\poly(h)$ bits per auxiliary quantity and a factor $\poly(h)$
in work. For any fixed required failure power, the additional
failure probability from discrete sampling and private releases
can be made smaller than that inverse power of $Q$. All
deterministic error allowances used in the trial hold on the
specified conditioning events.
\end{lemma}

\begin{proof}
\emph{Choice of grids.}
Fix the dimensions and caps, floors, regularizers, private
lengths, norm bounds and inverse norm bounds first. All are
bounded by fixed powers of $Q$ or their reciprocals at fixed
$j$. Rational powers used for counts and dyadic rounding
can be compared by integer powering. When a side exponent is
$x=\log_n m$, use $n^x=m$ directly for classification.
Use the same rounded data and deterministic ties on each reuse.
In tests permitting an interval of answers choose an interior
threshold and leave enough error on either side for the stated
alternatives.

For an output tolerance $Q^{-A}$ propagate requirements backwards
through the finite lists of operations. For example, if the
arguments have norm at most $Q^b$ and their errors are at most
$e\le1$, the product error is at most $(2Q^b+1)e$ before
rounding. For an inverse use
\[
 X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}.
\]
When $\|X^{-1}\|\le Q^b$ take $e\le Q^{-b}/2$ first, so the
inverse error is at most $2Q^{2b}e$. Sum errors over additions,
charge the square root of the entry count for conversion to
Frobenius norm, and use Lemma~\ref{lem:t01-spd} for recursive
systems, triangular factors and square roots. A square root
at zero can instead use input error at most the square of its
output tolerance. For an inverse series with contraction
$O(n^{-\delta})$, take at least $\lceil10^5/u\rceil$ terms,
increasing the length until the tail, including all norm
factors, meets the local tolerance. These rules give internal
meshes $2^{-Bh}$ with computable fixed $B$ for fixed-depth
operations, allowing the additional guard bits of the recursive
routines. Use absolute errors on both large terms before a
cancelling subtraction, in particular in the joint rectangle
of Section~\ref{sec:t12}. Choose the internal table errors
smaller than the desired final error divided by all subsequent
norm and reciprocal floor factors.

Log exact grid operands for implicit products. Rebuild bases,
regularized Grams and refits from the original columns. Preserve
the regularizer and private axes exactly, keeping their specified
rational scales separately when necessary. Keep locked entries
literally fixed. This also makes the pause reconstruction of
Lemma~\ref{lem:t21-recovery} refer to the same point that
supplied the online measurements.

For repeated steps use the local estimates at the current
stored input. A new center step starts from the point after
the preceding conversion and rounding. Contractions of
refinements sum their errors geometrically, including on the
restricted spaces. For learner offsets and projected summands
work in the scaled Euclidean coordinates of the corresponding
potential. Perturbing an updated vector $x$ by length at most
$e$ changes its squared distance to target $x_*$ by at most
\[
                         2e\|x-x_*\|+e^2.
\]
Allow one extra unit in the total potential bound first.
The resulting bound on distances, the box and ridge bounds and
the update cap are polynomial. If these bound distance and
count by $Q^b$, choosing $e\le Q^{-A-2b-3}$ makes the sum
less than $Q^{-A}$, closing the enlarged bound by induction.
Use the same additive accounting for counters, shifts and
telescoping sums, charging the norm of any fixed subsequent
map. Choose $A$ to fit the smallest strict tolerance including
the conditional decreases. This argument does not require the
public comparisons to follow an infinite precision trajectory.

\paragraph{Sampling on finite grids.}
Take independent bit streams for the independent draws.
Couple a finite distribution with its grid sampler by one
uniform variate and its binary truncation. If cumulative
probabilities have error at most $\delta$ and the uniform
mesh is at most $\delta$, the chance of a different outcome
is at most $4k\delta$ on support of size $k$, by counting
boundary intervals. This applies at the current input to
successive tree decisions and to the exact raw comparisons
above. For a uniform hidden block index use bits directly
on a power of two, or reject unused strings of the next
power of two. In the latter case $h^2$ attempts suffice
except with probability at most $2^{-h^2}$, and each successful
index is exactly uniform.

Truncate a standard normal at $h^2$ in absolute value.
The discarded probability is at most $2\exp(-h^4/2)$.
Propose uniform fine-grid midpoints in this interval and
accept $x$ with probability $\exp(-x^2/2)$. A constant length
interval around zero gives acceptance probability
$\Omega(h^{-2})$, so a cap of $O(h^4)$ independent attempts
has negligible failure. For arguments of size $O(h^4)$ the
exponential series to polynomially many terms in $h$ gives
any specified inverse polynomial absolute error. For example
reduce the argument by powers of two to magnitude at most
one, use the series there and square back with clipping to
$[0,1]$ for negative arguments. The accumulated error is at
most the number of factors times the local error. Integrating
the bounded density derivative on each cell gives total mass
error $O(h^2\delta)$ for mesh $\delta$, after normalization.
An acceptance probability error $\delta'$ costs
$O(h^2\delta')$ in the conditional distribution by the lower
bound on acceptance. Thus the draw couples to a rounded
continuous normal on an arbitrarily fine internal grid.
Polynomially bounded means and noise scales are included in
the internal error budget.

For a Poisson mean $\lambda$ split into $\lceil\lambda\rceil$
independent equal means at most one, taking zero at zero.
The sum has the required law by multiplication of generating
functions. For each small mean compute the mass at zero by
the exponential series and obtain mass $k+1$ by multiplying
mass $k$ by the mean divided by $k+1$. Truncating at $h^2$
loses at most a constant times $1/\prod_{k=1}^{h^2}k$.
Couple the cumulative tests as above. In the sparse scalar
construction use this procedure on the dominating pilot
count of mean $Cmh^2$ from Lemma~\ref{lem:t07-scalar-tape},
where $m$ is its sample size. Route each draw independently
to a coordinate and signed jump type with probability equal
to its desired rate divided by the dominating mean, using
the pilot distribution followed by thinning. Discard unused
mass. For type probabilities $p_i$ and count mean $\lambda$
the joint generating function is
$\exp(\lambda\sum_i p_i(z_i-1))$, proving independence and
the required means. This costs a logarithmic factor times
the pilot budget. Couple the heavy-coordinate visits and
overflow tests up to the same caps.

For an exponential shift of rate $\lambda>0$ truncate at
$h^2/\lambda$ with loss $e^{-h^2}$, and invert the cumulative
function $1-e^{-\lambda x}$ by binary search on a fine mesh.
The exponential evaluation and boundary estimate apply to
the polynomially many possible endpoints. For distance ties
between distinct sources, condition on all but one shift.
Its density is at most $\lambda$, so a comparison within
$e$ of equality costs at most $2\lambda e$ in probability.
Union over source pairs and vertices, using the stored edge
lengths. Identical sources use the fixed tie rule. Continuous
gap weights change by at most their Lipschitz bound times
the mesh. For geometric skips with success probability $p$
use tail $(1-p)^k$ up to the remaining list length, treating
$p=0,1$ directly. Binary search and repeated squaring with
clipping to $[0,1]$ suffice. Each multiplication adds at most
the two input errors and its own rounding error, hence total
amplification is polynomial for polynomial $k$. The specified
probability floors control reciprocal weights.

\paragraph{Private releases.}
Compare with an ideal experiment using the continuous hidden
maps on the same represented public inputs. Couple the internal
random arrays by the preceding procedures. On the conditioning
events of Section~\ref{sec:t07}, all Gaussian norms and inverse
triangular norms are polynomial. Thus the product and solve
estimates also control the rotations and precomposed maps.
Use separate tapes for the scalar and matrix constructions.
Compute each batched grid product exactly on its operands
before rounding its individual answers. Keep unused columns,
hidden counts, timing and overflow private. Pad private work
to its prescribed budget and compare to the uncapped experiment
until the first overflow, which aborts the trial.

Use the dyadic release mesh $\Delta_0$ of Section~\ref{sec:t07}
within the public tolerance. Put $\delta_s=2^{-b_s}\Delta_0$
for a positive integer $b_s$. For each new scalar $z$ draw a
fresh independent uniform integer $J_s$ in $\{0,\ldots,2^{b_s}-1\}$.
Use the same hidden shift $s=J_s\delta_s$ in both experiments
and release only
\[
                  \Delta_0\lfloor(z+s)/\Delta_0\rfloor.
\]
The error is at most $\Delta_0$ and the residue of the reply
modulo $\Delta_0$ is always zero. Reuse an old release literally.
Up to the first disagreement the prior rounded transcript and
all public questions coincide. Condition on the coupled maps,
the two internal values and that transcript before the new shift.
If the values differ by at most $\delta_1$, disagreement requires
a shift within $\delta_1$ of a boundary modulo $\Delta_0$.
Splitting at zero gives at most two intervals of total length
at most $2\delta_1$, containing at most $2\delta_1/\delta_s+2$
grid points. Thus the conditional probability is at most
\[
 \frac{2\delta_1/\delta_s+2}{\Delta_0/\delta_s}
      =\frac{2(\delta_1+\delta_s)}{\Delta_0}.
\]
The ideal transcript reveals only functions of the allowed
answers and independent coins.
Choose $\delta_1,\delta_s$ after $\Delta_0$ so that summing
over all capped releases costs less than the required failure
budget. Induction to the first disagreement justifies this
union bound even for adaptive questions. Internal inspection
fits with a fixed public input need only the perturbation
bound on their Gram and residual estimates. Their internal
decisions are private and the public width and score use
the stipulated tolerances.

All caps are polynomial for fixed $j$, so the preceding meshes
and series require only $\poly(h)$ bits. Charge a field of
$B'$ bits in $\lceil B'/h\rceil$ limbs and charge all operations
on those limbs, including random bits, indices and addresses.
The recursive rational products of Section~\ref{sec:t01}
have the same precision convention. This proves the lemma.
\end{proof}

\subsection{Constructing a uniform program}

\begin{lemma}\label{lem:t22-program}
One can generate in order finite records for $j\ge6$, with
nonnegative rational excesses $\alpha_j=O(10^{-j})$ and
computable increasing cutoffs $N_j$. All sufficiently late
records are eligible. For each eligible record and $n\ge N_j$,
a fresh trial returns a verified minimizer with probability
at least $2/3$, using at most
\[
                  \left\lceil n^{5/2+\alpha_j+2u}\right\rceil
\]
of each of evaluations and additional work. The selection
of a record on input $n$ requires only $\poly(h)$ work and
the selected index tends to infinity.
\end{lemma}

\begin{proof}
\emph{Finite programs.}
At fixed $j$ list the clocks, subdivisions, level and price
ranges, product shapes, precision requirements and count
bounds of Sections~\ref{sec:t01}--\ref{sec:t21}. Use the
endpoint programs and their rational tensor interpolations
on variable ranges. Alternatively round variable dimensions
up on a finite rational mesh and slice, reserving part of
$t/10$ for this increase. For each rational shape enumerate
common block bases, powers and rational bilinear formulas by
increasing description length. For a base $B$ choose the
power so that the side lengths are integer powers of $B$,
clearing the exponent denominators. Expand every output
coefficient of the proposed formula over $\Q$ and check the
matrix product identities exactly. Require the rank and all
three flattening sizes to be strictly below the powers allowed
by the chosen exponent including its positive overhead.
These comparisons use integer powers after clearing rational
exponents.

The character bound and rational separation in
Theorem~\ref{thm:t01-rect} bound the infimum of the roots of
the ranks of the powers. With positive slack some finite
power therefore works. The flattenings are bounded by rank,
and unit sides can also be handled directly. Thus enumeration
terminates without a rate of convergence for tensor rank.
Read the constants for additions, padding, coefficient growth
and recursion from the verified formulas. Use padding to the
proved envelopes or dyadic slicing for smaller dimensions
and recursive solves.

\paragraph{Computing the excess.}
Price each product at its proved limiting bound plus the sum
of absolute displacements of its dimension exponents and
$t/10$. Slicing justifies this rule, including at a limiting
equality. Add the count exponents for the operation being
priced, including repetitions with nonzero power cost. Use
the maximum over alternatives and bound a finite sum by the
number of terms times its maximum. Use the interval endpoints,
one-sided branch bounds and interpolated programs of the
preceding sections for variable sides. Round upper bounds
outwards with total rational allowance at most $u$ per
charge. Take $\alpha_j$ to be the positive part of the
largest resulting total exponent minus $5/2$, for both
resources together.

Include the scalar queues of Lemma~\ref{lem:t17-heaps} with
$p_*=\max\{c,U+[.000001]\}$ and $\theta_{\min}=n^{-p_*}$.
At each middle level the stopped repair bound of
Lemma~\ref{lem:t20-stopped} pays for both the count and the
variation in mesh units, since
$1\le\theta_a/\theta_{\min}\le(\theta_a/\theta_{\min})^2$.
Dividing the bound by $c_*\theta_{\min}^2$ gives
$\tO(T_*n^{2p_*-\rho_0})$ in expectation, with
$2p_*-\rho_0\le[.495014]$. Per unit of $T_*$ the exponents for
direct touches and refreshes, including the dual trials, are
bounded respectively by
\[
 [.49502]+[.50401]<1,\qquad
 [.5045]+2p_*-\rho_0+5\eps\le 1-.00048595u.
\]
Dictionary repairs retain the divisor $c_*\theta^2$ for vector
work. Thus the scalar total fits $2+W_d+40t=5/2+O(u)$.

For the independent sign blocks preallocated in Section~\ref{sec:t05},
each start of clock $l=a$ or $q_s$ reserves height $\tO(n^l)$,
including fitted copies, cleaning, provisional attempts and
separate checks after adaptive choices. Lemma~\ref{lem:t03-schedule}
gives $\tO(n^{1-l+t/20})$ starts even with cuts on exhaustion.
The ordinary products on fixed maps and columns cost exponent
$\mathcal U(1,1,a)+O(u)=2+O(u)$ per refresh. The transformed
products cost $\mathcal U(1,r,q_s)+O(u)\le 1.5+q_s+O(u)$ per
library start by Lemma~\ref{lem:t03-materialization}. Adding
the respective start exponents gives $5/2+O(u)$ in both cases.
There are at most $\tO(n^{1+t/20})$ blocks in all. Applying
the current block to new columns and correcting the projection
therefore costs total exponent at most $2+[.4957]+t/20+O(u)$.

For the two current-anchor updates of Lemma~\ref{lem:t21-recovery}
charge the dense work once per outer batch, the first signed
system once per sub-batch and the second once per pause, up to
logarithmic repetitions. With widths $[.751]$ and $.656$ the
three totals have exponents at most
\[
 1-.750+2.25,\qquad 1-.655+2.25\cdot[.751],\qquad 1+2.25(.656)
\]
plus $O(u)$ each. Thus all three constructions have zero
limiting excess above $5/2$, as do the other slot, boundary,
group, reconstruction and verification charges.

Each individual price adds a bounded number of dimension
and count exponents displaced by $O(u)$ with absolute
coefficients independent of $j$. In Section~\ref{sec:t04}
the consecutive stop gaps used in the product charges are
at most $10^{-6}u$. The cumulative changes there telescope.
Traversing the clocks, series, levels and price lists adds
work over their members. Their lengths multiply the fixed
record constant, without multiplying the exponent loss by
a depth. The same reasoning for the descent count uses
$1+W_d+40t$ and the near-linear per-iteration bound. Thus
$\alpha_j=O(u)$ with a uniform implied constant. Retain as
eligible only records with $5/2+\alpha_j+2u\le4$, testing
this rational inequality directly. Eventually all pass.

\paragraph{Cutoffs and caps.}
For an eligible record bound the stopped expected costs by
$C_j h^{b_j}n^{5/2+\alpha_j}$. Include generation of the
trial data, preprocessing, oracle arithmetic, membership
edits, sorting, storage, addresses, bit streams, interpretation,
all limbs, logging, recovery and deterministic verification.
First absorb $C_j h^{b_j}$ into $n^u$. A further $u$ in
each cap bounds its overrun probability by $n^{-u}$ by
Markov's inequality applied to the stopped charges. Test
both counters before an operation can exceed either cap.
Abort on undefined operations, failed checks, oversize
lists or records and any overflow. The analysis of
Lemma~\ref{lem:t20-stopped} may finish the last randomized
action, so an actual overrun on a valid prefix is covered
by that bound.

We detail why a sufficient cutoff can be computed. Bound
constants by rational upper bounds, adding over alternatives
and multiplying through compositions. The subdivision lengths
are bounded by ceilings of reciprocals of the prescribed
rational gaps. Use the outer polynomial caps to fix a union
exponent $C$ for the tests and the desired failure power
before choosing private moments. In Section~\ref{sec:t07}
take an integer $p>100(C+1)/u$ in the Haar estimate and a
cutoff power $b_\chi>100p/u$. Increase the preceding tail
and moment orders to absorb $20p$ and the polynomial Gaussian
norm factors. The net cardinalities, finite moment expansions,
Gaussian moments and tilt bounds there give computable
majorants. For instance the even standard Gaussian moments
follow by repeated integration by parts, multiplying by
$2k-1$ at order $2k$. Use an extra factor $h$ in logarithmic
amplifications. Upper bound exponential tails by powers
using $e^x\ge x^k/\prod_{i=1}^k i$ for $x>0$ after absorbing
the corresponding net or union counts. For a residual exponent
$c h^2$ one may instead impose $ch\ge A$ to get
$e^{-ch^2}\le 2^{-Ah}\le Q^{-A}$. Include the first
invalid input bounds, coupling errors, prefix estimates,
iteration-cap probability and both Markov tails. Allocate
these finitely many failure bounds positive rational budgets
summing to at most $1/3$.

After clearing ceilings and fixed tolerances the residual
large-size conditions have the form
\[
                    C' h^b n^{-\delta}<c_0
\]
with computable positive rational constants and $\delta>0$,
decreasing the saving if necessary. In particular the stopped
estimate uses the positive gap $W_d-A_0=2\cdot10^{-6}u$ at
this fixed record. Double a lower bound on $h$ until each
test holds at $n=2^{h-2}$ and
$(1+1/h)^b<2^\delta$. The test then holds for all larger
$h$ since $n\ge2^{h-2}$. Take $N_j$ large enough for these
tests and larger than the preceding cutoff. An ineligible
index can be skipped with a dummy increasing cutoff. On the
remaining event the trial completes and passes by
Lemma~\ref{lem:t21-recovery}, proving the claimed probability.

\paragraph{Selection from scratch.}
On input $n$ simulate the record generator from its start for
exactly $h=\lceil\log_2(2n)\rceil$ \emph{bit steps}. Serialize
each record, including its cutoff, before marking it complete.
Ignore an unfinished record. Select the last completed eligible
one with $n\ge N_j$. If there is none, enumerate all subsets.
This occurs only at bounded sizes since a fixed eligible
record completes in finite time and has a finite cutoff.
For every fixed eligible index the entire generation through
that index eventually fits the bit budget and its cutoff is
eventually passed. Thus the selected index tends to infinity.
The completed description occupies at most $h$ bits. Scanning
it and comparing cutoffs costs $\poly(h)$ work. Interpret the
selected instructions by table lookup or a scan of the record,
with polynomial overhead in $h$ per instruction. Include all
record-dependent arithmetic constants in the cutoff test. In
particular the generation budget counts individual bit
operations even when the next search is arbitrarily long.
\end{proof}

\subsection{Independent trials}

\begin{lemma}\label{lem:t22-las-vegas}
For an eligible selected record, use independent capped trials
and then the deterministic algorithm of Lemma~\ref{lem:t21-fallback}.
The probability of invoking the fallback is at most
$(2n)^{-C_0-12}$. Every returned set is a minimizer.
\end{lemma}

\begin{proof}
Run at most
\[
                 r=\left\lceil(C_0+12)\log_3(2n)\right\rceil
\]
trials, returning the first answer accepted by
Lemma~\ref{lem:t21-verifier}. Compute $r$ by finding the least
integer with $3^r\ge(2n)^{C_0+12}$. Start each trial with
fresh coins and the original input. By Lemma~\ref{lem:t22-program}
the probability all fail is at most $3^{-r}$.
In that case run the deterministic fallback. Its expected
contribution to additional time is at most
$O(n^{C_0}(2n)^{-C_0-12})=O(n^{-12})$. Both acceptance
and fallback are deterministic proofs of optimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:subcubic}]
Enumerate for $n\le1$ and at the bounded sizes with no usable
record. Otherwise use Lemmas~\ref{lem:t22-program}
and~\ref{lem:t22-las-vegas}. The selected $j$ tends to infinity,
so $\alpha_j+2u=o(1)$. Even all $O(h)$ capped trials together
use $n^{5/2+o(1)}$ evaluations and additional time. The fallback
uses $\tO(n^2)$ evaluations, preserving the worst-case evaluation
bound, and polynomial additional time, preserving a polynomial
worst-case time bound. Its expected time contribution is
$O(n^{-12})$, and its probability is at most $(2n)^{-10}$.
Thus the additional time is $n^{5/2+o(1)}$ in expectation and
with probability at least $1-(2n)^{-10}$. The algorithm always
returns an actual minimizer and its value, independently of the
magnitudes and separations of the oracle answers.
\end{proof}

\part{Improved Query Complexity with Unbounded Computation}
\section{Finite-Prior Progress Framework and Uniform Compilation}
\label{sec:framework}

We first improve a fixed query exponent. The algorithm for a fixed
prior keeps a distribution on whole tables. It pays for a query either
as part of maintaining a list of candidate orders or by the expected
information in the answer. The principal difficulty is to show that
these two sources of queries suffice. We state the remaining progress
claim in Lemma~\ref{lem:p2-no-gain} and derive the query theorem from
it here. Section~\ref{sec:closing} proves the claim.

A sign tree reads entries of a table, tests signs of linear forms on
entries already read, and outputs a subset. Its query depth counts
reads. In a homogeneous integer sign tree the forms have integer
coefficients and zero constant term. A polynomial bit bound concerns
the length of each coefficient, including its sign. Randomization in
the following theorem means a finite distribution on finite trees.

\begin{theorem}[Fixed step]\label{thm:p2-step}
Fix $0<s\le 999997/3000000$ and put $a_0=5/3+s$.
Suppose that at every size $m$ there are randomized homogeneous
integer sign trees of polynomial coefficient bit length and query
depth $O(m^{a_0})$ returning a minimizer with probability at least
$2/3$ on each real submodular table. Put
\[
\begin{aligned}
 \delta_0 = 0.997s,\qquad
 C&=3+0.01527s+\delta_0=3+1.01227s,\\
 C'&=C+0.00001s=3+1.01228s.
\end{aligned}
\]
Then there are such trees of query depth
$q(n)=O_s(n^{2-1/C'})$. They can return the inclusion-least
minimizer with failure probability at most
$2^{-2^{4\sqrt{\log_2(2n)}}}$.
The constants may depend on the input family.
\end{theorem}

\paragraph{Parameters.}
Use $k=n^{1/C}$ as the base for powers. All terminating decimals
denote rationals. Table~\ref{tab:p2-params} specifies the global
choices. Local indices, including the motion tolerance index
$0<r\le1$, are scoped to their constructions. We write $P$ for
a varying fixed power of $\log(2n)$ times a constant and $L$ for
a varying $n^{o(1)}$, allowing the losses in the clocks. All
asymptotics are for fixed $s$. We first use rational $s$.

\begin{table}[t]
\centering
\small
\caption{Parameters of the fixed step (Path A). Entries called powers
are exponents to base $k$. The preliminary pass uses its own $r,H,K$.}
\label{tab:p2-params}
\begin{tabular}{@{}p{.32\linewidth}p{.65\linewidth}@{}}
\toprule
Use & Values\\
\midrule
Local solves and passes &
$a_0=5/3+s,\quad J_c=1+a_0,\quad f_0=1/3+0.012s$\\
Information and pressure &
$d_0=1/3+0.01225s,\quad g=1/3+0.011s,\quad x=1+0.0000066s$\\
Time and rejection &
$t=10^{-13}s,\quad \rho=k^t,\quad D=k^{x+10t}/n$\\
Gain rate and horizon &
$k/n,\quad H_{\rm hor}=\lceil n^2\rho^{16}/k\rceil$\\
Identification floors &
$1/(n\rho)$ ordinary, $1/(n\rho^2)$ conditional\\
Motion and metric floor &
$\xi=\rho^{-1},\quad K_r=\rho^{-1}r^{-2},\quad d_*=1/(n\rho^3)$\\
Birth length and clearance &
$w=k/(n\rho^4),\quad g_0=1/(nk\rho)$\\
Original domain and rank step &
$h_{\rm birth}=C-1+5t,\quad \delta=0.000002s$\\
Mesh and population &
$\zeta\asymp1/(n\rho^5),\quad \lfloor k\rfloor$\\
Scale and gap &
$\epsilon=t/1000,\quad\theta=k^{-3\epsilon},\quad
 \kappa\asymp k^{-4\epsilon},\quad\gamma=0.00008s$\\
Reservations per list &
$H_0=\lceil k^{C-1-0.000005s}\rceil,\quad
 H_1=\lceil k^{C-1-0.00001s}\rceil$\\
Density and switch &
$A=C/2-0.5-0.0000001s,\quad c_*=0.015s$\\
Site and clipping powers &
$S_{\rm site}=2+0.00003s,\quad S_{\rm clip}=2+0.00004s$\\
Expiration power &
$2+0.0304s+\delta_0$\\
Individual count power &
$P_e=C-S_{\rm site}=1+0.01524s+\delta_0$\\
Secondary and effective ranks &
$H_s=2+0.015245s+\delta_0,\quad H_e=1+0.01523s+\delta_0$\\
Fine boundary and tournament end &
$H_e+1,\quad U=0.70055$\\
Replay &
$m_0=1/3+0.01192s,\quad f_1=1/3+0.01196s$\\
Preliminary allowances &
$q_0=1.5+0.009s,\quad p_0=5/3-0.011s$\\
Preliminary powers &
$r=1/6-0.020s,\quad H=4/3+0.020s+\delta_0,\quad K=11/6-0.016s$\\
\bottomrule
\end{tabular}
\end{table}

Subtracting the exponents gives the sampling and probe margins
\[
\begin{aligned}
 C-1-f_0-a_0&=0.00027s,& C-J_c-d_0&=0.00002s,\\
 d_0-f_0&=0.00025s,& f_0-g&=0.001s.
\end{aligned}
\]
In particular $Pk^{f_0}$ solves costing $Pk^{a_0}$ each fit within
$n/k$. The count and both secondary intercepts move together since
$H_s-1-P_e=0.000005s$, $H_s-1-H_e=0.000015s$ and
$C-1-H_s=0.000025s$. The local secondary margin at index $E$
remains $\min(g,1+0.015s-E)$.
A grid step is an upper bound on the spacing. Insert endpoints and
all specified breakpoints, shortening the last step. Round counts up
unless a floor is displayed, keep strict comparisons strict, and use
a fixed order on labels, subsets and lists to resolve ties.
We keep $P,L$ in bounds at equality. In particular the original
domain has at most $Pn\rho^5/k=Pk^{h_{\rm birth}}$ positions by
Lemma~\ref{lem:p2-birth-res}. Even $1/w$ costs $n\rho^4/k$.
Disjointness controls the sum of slab sizes but does not remove
the factor $\rho^5$ from the position bound.

\subsection{Local calls and finite observations}

For an input on $[n]=\{1,\ldots,n\}$ subtract the reading at the
empty set throughout, so $f(\emptyset)=0$. Restore this offset when
comparing original values. A restriction with fixed included set $A$
and free disjoint blocks $C_1,\ldots,C_m$ reads
$f(A\cup\bigcup_{i\in S}C_i)-f(A)$ on $S\subseteq[m]$.
This is submodular since expansion preserves unions and intersections.
We also use modular additions whose coefficients are public rational
linear combinations of earlier readings. A local solution is compared
with the incumbent only after querying its expansion, with its actual
outside set.

\begin{lemma}[Local solver interface]\label{lem:p2-local-interface}
For every fixed $B_{\rm tail}>0$, a call on $m\le k$ free labels
returns the least minimizer of the specified restriction with error
at most $n^{-B_{\rm tail}}$ on each input, in $P(1+m^{a_0})$
queries, including output queries. The same cost suffices for the
two chains of constrained minima along one order. The starting
family may use integer affine tests. Under the precision conventions
below all these calls and the surrounding experiments use common
finite lists of polynomial-bit homogeneous signs and pairs of forms,
chosen before the prior.
\end{lemma}

\begin{proof}
First fix a size and the finite support of an affine solver. At a
test $a(f)+c$ with linear part $a$, test $a(f)$ and on zero use
the sign of $c$. For fixed $f$ let $h$ be the least nonzero
$|a(f)|$ over all nodes of all trees, using $h=1$ if there are
none. For any $\lambda>\max |c|/h$, $\lambda>0$, these decisions
are exactly the old decisions on $\lambda f$, including every node
where $a(f)=0$. Positive scaling preserves submodularity and all
minimizers. This proves the same pointwise guarantee with homogeneous
tests.

Next simulate these trees on $f+\alpha|\cdot|$ by using
$\operatorname{sgn}(\sum_S a_S|S|)$ on a zero of
$\sum_S a_S f(S)$. For nonzero tests take $\alpha$ smaller than
$|a(f)|/(1+\sum_S |a_S|\cdot |S|)$ at every such node. Also take it
smaller than every positive gap above the minimum divided by $m+1$
on a table of size $m$. These are finite collections, and an empty
collection imposes no constraint. The perturbation is modular.
If two sets minimize $f$, submodularity forces their intersection
and union to minimize it. The intersection of all minimizers is
therefore the unique one of smallest cardinality. It uniquely
minimizes the perturbed table. The simulation needs only the
original coefficients and the public tie decisions. In particular
the two transformations compose even when the original constant
term is nonzero.

Run independent copies, query every output, and minimize first the
unperturbed objective and then cardinality. One correct least
output suffices, so $R$ repetitions have error at most $3^{-R}$.
For local use take $R=\lceil B_{\rm tail}\log_3(2n)\rceil$
or increase the exponent to cover a polynomial number of calls.
Use enumeration at bounded sizes, including the empty restriction.
The guarantee holds conditional on a fresh start with the table
and all previous choices fixed.

For a chain of prefixes $P_i$ let $S_i$ be the least optimizer
subject to containing $P_i$. For $i<j$, $S_i\cap S_j$ is feasible
at $i$ and $S_i\cup S_j$ at $j$. Their summed values cannot
increase, so both are optimal and leastness at $i$ gives
$S_i\subseteq S_j$. Under the constraints $S_i\subseteq P_i$
the same intersection is contained in $P_i$ and the union in
$P_j$, proving nesting in this case too. Solve both ends, bisect
the index interval and fix all bits common to the two solutions.
The original least midpoint optimizer remains feasible and least.
At one depth the differences of bracketing solutions are disjoint,
so their free sizes $m_i$ satisfy
$\sum_i m_i^{a_0}\le(\sum_i m_i)^{a_0}\le m^{a_0}$.
There are $O(m+1)$ nodes and $O(\log(2m+2))$ depths. Allocate
error $n^{-B_{\rm tail}}/(4m+4)$ per solve. Abort on inconsistent
brackets or excess work, with a fixed default output. These guards
cannot fire before an error and impose the bound even after one.

\paragraph{Observation lists.}
Call a formal expression in queried entries \emph{measured} and a
quantity determined by the history and prior \emph{public}. Keep
addresses, listed signs (including zeros), ratio bins, public
random choices and observed coin bits. The exact magnitude of a
reading need not be public. A ratio coin on measured linear forms
$A,B$ first tests $B>0$ and $0\le A\le B$ and returns zero on
invalid arguments. Otherwise it returns the bit of a fresh uniform
height below $A/B$, keeping the height private. To sample by
nonnegative masses, take the next mass over the remaining total
until selected, with a separate null outcome at zero total.
For each bin boundary $c$ of a ratio use the sign of $A-cB$.
Use the original forms afresh on changing the denominator. Freeze
the denominator throughout a test, including when an output
improves the incumbent. Two measured magnitudes are never
multiplied together.

On a fixed branch the choice of an absolute value, maximum,
prefix, order, sign block or clipped sum selects a linear form.
A step integral is a sum with public interval lengths.
Substitution of the expanded entries and modular additions into a
solver sign preserves linearity. For linear programs with public
constraint matrix and measured right sides, enumerate bases,
solve each nonsingular system and test feasibility and objective
differences by public rational linear combinations. This rule
requires public objective coefficients. With a measured objective
use public vertices of a public feasible region. A measured scale
common to all constraints may be cleared once by its positive
sign, treating zero separately. We do not multiply a measured
objective by a measured vertex. All penalties used in executable
tests are finite linear expressions on their branches.

\paragraph{Precision and padding.}
Fix the inverse-polynomial floors first, including the distance
floor on distinct representatives, the matrix ridges and the
cutoffs for discarding small normalized terms. Use exact equality
classes before imposing a floor. For the finitely many strict
power comparisons at a fixed step take the losses in exponents
smaller than the least positive slack divided by a sufficiently
large constant to cover their sum. Choose absolute errors
$n^{-B}$ after bounding all amplifications by powers of $n$.
For example, if at most $n^b$ starts each incur at most $n^a$
times an error, use $B>a+b+100$. A polynomial bound on the
number of starts is given below. Round upper estimates up and
lower estimates down. Use comparable dyadics within a factor two
for sampling rates with constant slack, capping at one. For
an equality or a strict tie use the sign itself. For an inequality
with numerical tolerance enlarge the admissible outer bound by
the proven error and shrink the inner test by that amount.
Thus a point in the intervening strip satisfies the relaxed bound
whichever decision is made. Public tests without slack, including
gain comparisons, may be made exactly in the existence proof.

Here are details for laws and real-valued parameters used to
generate coefficients. Project the law to the distinct bit or
decision patterns needed by the calculation. A pattern uses
polynomially many bits, so their number $m'$ has polynomial
logarithm even for an arbitrarily large prior. On a dyadic mesh
of width at most $n^{-B}/(2m')$ round all masses down and give
the unused mass to one supported point. Total variation changes
by at most $n^{-B}$, and $\mu|v\cdot X|$ changes by at most
$2n^{-B}\|v\|_1$. For zero totals in the relevant classes the
positive transport floor $h$ gives
$\mathcal W_d(v)\ge h\|v\|_1/2$ by counting the mass moved.
This absorbs the error for $n^{-B}\ll h$ with the prescribed
additional precision. Ground constants separately when necessary.
For instance, a constraint involving $\sum_x p_x|v\cdot x|$
can use all rows $\sum_x p_x\sigma_x v\cdot x$, $\sigma_x\in
\{-1,1\}$, taking their maximum. This eliminates one auxiliary
variable per world. The common dyadic denominator bounds the bits
of every row by a polynomial regardless of the number of rows.
In dimension $m''$ a determinant of integer entries of at most
$b$ bits has at most $m''(b+\log_2(2m''))+1$ bits by expansion.
Clearing denominators row by row and applying this estimate to
the numerator and denominator proves the vertex bound in
polynomial dimension.

For public continuous choices used only through a finite outcome
take the induced law on that outcome. For a coefficient in a
bounded box use a finite dyadic net, refining until its mesh times
the number of coordinates and the bound on the normalized inputs
is below the allotted error. For a positive definite solve with
ridge $h$ an operator perturbation of norm $\beta<h/2$ changes
the inverse by at most $2\beta/h^2$, by subtracting the two inverse
identities. Round the state after each iterative update, retaining
the specified error padding. Even a product of polynomially many
polynomial Lipschitz bounds has polynomial logarithm, so one can
decrease the mesh by this product. Discrete choices use the
listed branches, including all exact degeneracies. Public laws,
posteriors and auxiliary real decisions used only to choose an
action impose no precision requirement on the unknown table.

For measured ratios in a range $[-n^a,n^a]$ include a dyadic grid
of spacing at most $n^{-B}/(n+1)$ and both overflow tests.
On a transcript fiber a vector $Z$ of at most $n+1$ such entries
has $\ell_1$ oscillation at most $n^{-B}$. If $T$ is the
transcript and $\|W'\|_\infty\le K'$, then
\[
 \left|\E[Z\cdot W']-\E[Z\cdot\E(W'\mid T)]\right|
 \le K'n^{-B}.
\]
Indeed redraw $Z$ independently given $T$ in the second term
and subtract. This proof works within the retained law as well.
No mesh on the absolute range of $f$ enters the argument.

\paragraph{Executable Comparison \& Precision Table.}
The following table specifies the lists for the entire step.
A unit $U$ in the middle column means that a comparison with
$c$ tests $A-cU$ on the unnormalized reading $A$. Test $U$
first, using the zero rule below. A dash denotes a direct sign.
Use a common dyadic grid of spacing $2^{-b_*}$
with $b_*=\poly(n)$ large enough for all the preceding error
bounds and the refinements below. Use nearest points unless an
arrow specifies the direction. In particular $[v]_\uparrow$
preserves zero and rounds a positive public weight upward to
relative error at most $n^{-B}$, using a finer grid if needed.
All positive weights so rounded have polynomially bounded
logarithms of their values and reciprocals. A prescribed dyadic
band endpoint or sampling rate with factor-two slack may itself
serve as the rounded value. Take $[v]_\downarrow$ with the
same accuracy from below. The named constructions are specified
in Sections~\ref{sec:p2-process}--\ref{sec:closing}.

\begin{center}
\small
\begin{tabular}{@{}p{.30\linewidth}p{.21\linewidth}p{.43\linewidth}@{}}
\toprule
Reading or decision & Unit & Coefficients and comparison\\
\midrule
Restrictions, expanded candidates, incumbent, prefix and sign
chains, constrained minima &
--- &
Integer differences, solver signs and exact tie signs.
Modular penalties use the fixed rational data of the call.\\
Greedy increments, cuts, rectangles, residuals, absolute sums,
pilot and packet tests &
--- &
Signed subset sums, four corners, rational pilot factors and
exact signs for maxima, clipping and ordering.\\
Window profiles, strip and terminal allowances, endpoint and
width lists, transient integrals &
--- &
Lattice lengths, upper dyadics for charges, exact dyadic
length bands and separate upper discounts on component lists.\\
Bank and exchange corrections, forest costs, transport,
incident and moment programs &
--- &
Subtree sums, upper grid lengths before closure, separating
bits and rational vertices on rounded data.\\
List, pass, cell, endpoint and continuation coins, sampled
weight bands &
Remaining mass, cap or common scale &
Listed pairs, public inverse lengths and rates, grid comparisons
after cancellation of the proposal masses.\\
Gaussian probes, forced cuts, bounded and regularized
greedy readings &
Calibrated width, threshold or probe cap &
Grid fields, rounded pattern matrices, enumerated incident
weights and exact signs on the resulting forms.\\
Cut planes, merge tests, discrepancy boxes and relaxations &
Absolute sum, score or direct sign &
Grid normals, public box vertices, rational bases on the
selected rows and exact objective comparisons.\\
Training, deletion and tuple tests, ordered scores and hits &
Local bound, recorded score or direct sign &
Rational projectors, gridded updates, upper metric costs,
lower failure thresholds and exact order statistics.\\
Scale, pressure bands, preliminary marks and replay &
$\Theta$, trimmed sum or frozen threshold &
Upper scale weights, dyadic band edges and outward mark
multipliers. Test zeros before forming bands.\\
\bottomrule
\end{tabular}
\end{center}

In particular a zero width, mass, cut normal, cost or score is
tested by its own linear form after the indicated sign choices.
At zero take no proportional draw, set normalized outputs to
zero and keep the specified zero-score order. Test divergence
zero for a flow by testing each coordinate after contracting
zero classes. Positive edge lengths make this equivalent to
zero incident norm. For a moment $\mu|gX|$ test $g x$ for each
supported bit pattern $x$ first. All these signs together decide
zero, even if a subsequent approximation drops tiny masses.
The table never substitutes an approximate equality test for
a tie of measured forms. In a rate comparison with an irrational
cutoff use a declared grid endpoint, lower for a sufficient
smallness test, upper for a sufficient largeness test. Use the
complementary branch at all remaining points, allowing the same
relative padding in its estimate. For example, a ratio below
$[k^{-r}]_\downarrow$ is small, and otherwise is at least
$(1-n^{-B})k^{-r}$. Zero denominators have their own branch.
An exact grid rate clipped at one takes every member.

Here are details of how continuous parameters enter the table.
\begin{itemize}[leftmargin=*]
\item Birth means, cones, conditional extensions including their
fixed points, density products, tapers and real orders before
rounding are public. Their uses are to select sets, orders,
membership, a rounded site or a coefficient on the indicated
grid. Form differences of sites on the same lattice. In a
dyadic length list use its declared lower dyadic, including for
$v'_s$ the dyadic below the actual length. Do not round the
summands of a canceling measured difference independently.
A continuous draw used only to select these discrete data has
the induced finite law, including simultaneous choices at all
relevant boundaries. For a uniform origin one can split its
interval at the finitely many comparisons and assign the
interval masses directly. This requires no rationality of
posterior probabilities.
\item For the ramp search normalize the period to one. For $m$
simultaneous population tests with means bounded by $3\alpha_i N_i$
at the respective fractions $\alpha_i$, allow $12m\alpha_i N_i$
in test $i$. Zero means fail only on a null set. Markov and a
union bound discard at most $1/4$ in measure. Avoiding the
broad ramp at zero discards at most $3\max_i\alpha_i\le1/4$
for large $n$ on the positive-power fractions. The full fraction
uses all labels and needs no avoidance. Each value gives at most
two boundary points modulo the period per test. With $M$ total
endpoints including zero and one, some surviving interval has
length at least $1/(2M)$. Search a grid of spacing below
$1/(4M)$ in its interior, or below the period divided by $4M$
in the original units. Here $M$ is polynomial. For the
flattening translations, require half the original gap on
each pair of the $\zeta/100$ net of Section~\ref{sec:p2-ramps}
in at least one trial. For a gap $b'$ this holds in one trial
with constant probability since the mean is at least $0.9b'$
and the maximum $2b'$. Round the translation within $\zeta/100$.
For an arbitrary gap $b\ge\zeta$ the net gap differs by at most
$2\zeta/100$. The two image errors together are at most
$8\zeta/100$ by the slope bound, leaving at least $b/3$
before rounding the images themselves.
\item In a forced probe use the unnormalized greedy vector and
the measured width as a common unit. Branching on the pattern
signs makes $\mu[X\operatorname{sign}(gX)]$ a public vector.
Round it, and the analogous matrix for each candidate statistic,
before pairing. For incident costs enumerate weights obtained
by rounding each nonnegative unit-vector entry up on mesh
$1/\lceil k\rceil$ and halving on a node of size at most $k$.
The added norm before halving is at most one. Each resulting
dual has public difference bounds with rounded distances.
Rounding a positive edge up by a factor at most $1+n^{-B}$
increases every nonnegative flow cost by at most that factor,
including the optimum. Normalizing a feasible dual by that
factor restores feasibility. The pattern approximation above
costs $2n^{-B}\|g\|_1$, absorbed using the positive edge floor,
also for incident cost since total cost is at most $\sqrt n$
times incident norm. For the forced normalized reading
$\|g\|_1\le2$ in width units. A field error $\beta$ in sup
norm costs at most $4\beta$ in maximizing value by comparing
the two maximizers on both fields. The same argument uses the
polynomial norm bound after Hamming regularization elsewhere.
Take the error below $n^{-100}$ and below the target floor
times $n^{-B}$ after all amplifications. For a growth comparison
$Y'\ge aY$ with errors at most $\beta$ in the two values,
either decision certifies its weak inequality up to
$(1+a)\beta$ plus the coefficient error times the value cap.
Above the floor this fits the constant reserve in the growth
proof. One may retain all readings through the prescribed
bounded number of radii, using the two proposed successors
and recording their comparisons. Quantiles, successful growth
steps witnessing a norm bound, true optimal flows and posterior
payoffs used to prove existence among these readings need no
test. No order stability under perturbation is assumed.
\item For cuts use the normal grid and interior slack of
Section~\ref{sec:cuts}, in particular error below one hundredth
of the stated strip tolerance on the box. Store the gridded
point and normal. Training uses the finite updates of
Section~\ref{sec:learning} on these data. To use a normalized
measured entry in a subsequent coefficient, first select its
grid cell by signs against multiples of the unit and use the
public representative. In a product involving a proposal
probability cancel its measured mass against the sampled
numerator first. For example choosing a cap $H_i$ with
probability $\alpha_i H_i/\sum_l\alpha_l H_l$ leaves the
single numerator $\sum_l\alpha_l H_l$ in place of
$\alpha_i H_i$ divided by this probability. At zero cap omit
the term. Losses, unmeasured centered widths, true improvements,
information charges and the choice of experiments by their
posterior expectations are analytical or public prior
calculations. They supply no further observed magnitudes.
\end{itemize}

Finally list all possible addresses and all coefficients and
pairs within the resulting bit bounds, including unused settings,
branch tests and tie tests. Clear positive denominators jointly
within a ratio pair. Linear substitutions have polynomial bit
cost. At each
linear operation multiply the common denominator of all stored
forms by the new scalar denominator. The coefficient growth in
bits is additive in the scalar lengths and the logarithms of
the fan-ins. Parallel alternatives are selected by signs and
do not accumulate denominators. The executable forms have
polynomially many such operations along a construction, with
rounded public states between solves. Thus the lists are finite
and independent of the prior.
\end{proof}

\paragraph{Simultaneous payoffs on a finite record.}
We give the separation argument used in Section~\ref{sec:p2-birth}.
For finitely many edges let $K$ be the convex hull of the payoff
vectors of the allowed record functions. On finite support these
functions are finite arrays in closed unit balls with the required
zero entries and sign constraints. This is a compact set and the
payoffs are continuous in the entries. In dimension $d$ every
mixture reduces to at most $d+1$ terms. Indeed for more positive
weights use an affine dependence to vary the weights, preserving
their sum and barycenter, until one vanishes. Thus $K$ is compact
as the image of a compact product with a simplex.

Suppose against every probability vector on the edges some
payoff has weighted mean at least the weighted mean of a target
vector $a$. If $K$ misses $a+\R_+^d$, take closest points $v,w$
in the two sets, respectively. They exist since one may restrict
the second set to a sufficiently large closed ball by boundedness
of the first. Put $u=w-v\ne0$. The one-sided derivatives of
squared distance along segments in the two sets give
\[
 u\cdot v'\le u\cdot v < u\cdot w\le u\cdot w'
 \qquad(v'\in K,\ w'\in a+\R_+^d),
\]
where the strict gap is $\|u\|^2$. Taking $w'=w+e_i$ gives
$u_i\ge0$, and taking $w'=a$ contradicts the hypothesis for
$u/\sum_i u_i$. Hence one mixture meets all targets. With no
edges the assertion is vacuous.

\subsection{Chronological epoch algorithm, potentials, and common scale}
\label{sec:p2-process}

\paragraph{Laws and stopping conventions.}
Fix any finite prior on the whole normalized table. A world is a
table in its support. Let $X$ be the indicator of its least
minimizer, with $X_\bot=0$ and $X_\top=1$. The ordinary posterior
$\mu$ at a history has weights proportional to prior weights
times the indicators of agreement with observed signs and
\[
 \prod_{\ell:\,b_\ell=1}p_\ell(f)
 \prod_{\ell:\,b_\ell=0}(1-p_\ell(f)),
\]
where $b_\ell$ is the bit of the $\ell$th ratio coin and
$p_\ell(f)$ its success probability on that history. The other
public choices have common likelihood factors. Write
$p_i^\mu=\mu[X_i]$ and $d^\mu_{ij}=\mu[X_i\ne X_j]$.

We distinguish two ways of restricting tables in the analysis.
A \emph{virtual check} is a test of a guarantee of the construction,
such as calibration, solver accuracy, a sampling tail or a support
bound. At its prescribed time in the analysis, reveal its indicator
and stop with failure if false. In the implementation follow the
success child without observing the indicator, computing the
posterior using the tables satisfying all virtual checks so far.
Use the default answer $\emptyset$ at a null history. Coupling
these procedures with the same table and random choices gives
identical paths up to the first failed check. Thus the analysis
can use ordinary posterior averaging, including the failure child
at every virtual observation. No implemented decision inspects
the hidden truth of a check.

An \emph{epoch} is the interval from initialization of a birth
law $\mu_0$ through the next restart or termination. Within it a
\emph{retention flag} $G$ starts true and may only be lost. Changes
to $G$ tag tables and leave the ordinary posterior unchanged.
They never reveal the flag. Put
\[
\begin{aligned}
 p^0_i&=n\mu_0[X_i],& d^0_{ij}&=n\mu_0[X_i\ne X_j],\\
 z=z_G&=\Prb(G),& g^{\mathrm{joint}}_{ij}&=\Prb(G,\,X_i\ne X_j),\\
 p^G_i&=\E[X_i\mid G],& d^G_{ij}&=\Prb(X_i\ne X_j\mid G).
\end{aligned}
\]
All current probabilities condition on the history. The first row
is in birth units. The retained means and distances in those units
are $a_i=np_i^G$ and $nd^G_{ij}$. In probability units write
$v^0_{ij}=d^0_{ij}/n$. At a \emph{live} visit all checks required
for the operation in question have passed, the current records
are installed and $1-z_G\le D$. In particular
$g^{\mathrm{joint}}_{ij}=z_G d^G_{ij}$ and
$nd^\mu_{ij}\le nd^G_{ij}+nD$.
For a distance $d$ in birth units the two truncations used below are
\[
\begin{aligned}
 D_*(d)&=\min(d,\sqrt d,k^{1-0.0002s}),\\
 D_a(d)&=\min(k^{-0.00004s}d,k^{-\nu}\sqrt d,k^{1-0.0001s}),
 \qquad \nu=0.0000001s.
\end{aligned}
\]
Divide their values by $n$ for probability units.

For a started epoch $e$ let $\delta_e$ be the conditional
probability at birth of loss of its flag by its stopped end,
including a last removal that forces expiration. Let $N$ be the
expected number of starts and $\mathcal B=\E\sum_e\delta_e$.
The live bound on $1-z_G$ is checked before observation batches
and before every use of a conditional law. It does not bound
$\delta_e$ by $D$. With $\mathcal F_e$ the birth history and
$\tau_e$ the stopped end, posterior averaging gives
$\delta_e=\E[1-z_G(\tau_e)\mid\mathcal F_e]$. This includes an
overshoot. All sums complete the last batch for accounting.

\paragraph{Permanent records and support.}
Use the dyadics from the first at or below $n^{-3}$ through $2$,
extending down by polynomial scales if needed. At scale $u$ the
current edges join all pairs with $d^\mu_{ij}\le u$, including
equalities, on the original labels and both fixed bits. For any
cut where a current crossing matching exceeds the stored crossing
multiplicity, insert the entire matching with multiplicity. Repeat
until there is no such cut. The graph bound of
Section~\ref{sec:zhu-imports} gives $O(n\log(2n))$ insertions
per scale. A current edge cannot cross a component cut of the
stored graph. Thus the latent vector $Y_u$ of signed differences
on its edges determines every current difference by path summation.
Use nested records by adjoining the lower scales when required.
The geometric sum of their insertion radii is $O(u)$.

At each scale and for each fixed bit separately register a label
once, at its first approach within $u$. Count actual disagreements
on these lists and crossing edges of each stored graph on the cut
$X$. These counts increase. Conditional on insertion each new
entry contributes at most $u$ in expectation. The expected final
counts are at most $O(nu\log(2n))$ for a graph and $(n+1)u$ for
a fixed bit. Virtually require each count to be at most
$C_1nu\log^4(2n)$ for a sufficiently large constant $C_1$.
Markov's inequality on the stopped final counts and a sum over
scales cost $o(1)$ in all. Reconsider eligibility after a virtual
observation. A new check is necessary only on enlarging a list.
This proves simultaneously at every birth the bound $Pnv$ on
disagreements on any matching with $v^0_{ij}\le v$, and on all
distinct labels within $v$ of either specified bit, rounding $v$
up to a dyadic. The domination holds for the matching chosen
after seeing the world.

\paragraph{Permanent and conditional restrictions.}
Use a fixed representative per class, preferring a fixed bit.
Permanently identify distinct representatives at ordinary distance
below $1/(n\rho)$, including zero, expanding queries on the
resulting restriction. Virtually require equality and charge the disagreement event
at the time of identification. There are at most $n$ mergers, so the total
error is at most $\rho^{-1}$. A permanent merger ends the current
epoch. Keep the records on all original labels. The label set for
an epoch consists of the representatives at its birth and the bits.
Before any conditional use expire if a pair of distinct birth
representatives violates
\[
         0.9d^0_{ij}/n\le d^\mu_{ij}\le1.1d^0_{ij}/n.
\]

For a matching selected over the course of this epoch in the band
$v/2<v^0_{ij}\le v$, write $\Prb_{T_{ij}}$ for probability at
the respective selection times. With $\E_e$ denoting expectation
given birth, the bound just proved implies
\begin{equation}\label{framework:discard}
 \E_e\sum_{ij\ {\rm selected}}
 \Prb_{T_{ij}}(G^c,\,X_i\ne X_j)\le Pnv\delta_e.
\end{equation}
Expand each probability at selection. A rejected world remains
rejected, and on every world the whole matching has at most
$Pnv$ disagreements. The same calculation applies to distinct
labels against one bit.

Maintain a growing cover $A_e$ by adding both endpoints of each
uncovered pair with $g^{\mathrm{joint}}_{ij}<v^0_{ij}/2$.
Add also each real label violating this comparison against either
bit, even if that bit is already covered. Insert a real pair
only when both endpoints are outside the cover. These pair additions form
a matching. Each selection in the band costs more than $0.2v$
on the left of \eqref{framework:discard}. Summing the dyadics and
the two bit lists gives $\E_e|A_e|\le Pn\delta_e$ at the end.
If two distinct current classes have $d^G_{ij}<1/(n\rho^2)$,
remove their disagreement from $G$ and merge on $G$ for the rest
of the epoch. Include deterministic equalities. Recheck the cover
after every removal, even the last, then the cap before dividing
by $z$. Pair vertices disjointly in each merged class of size $l$.
There are $\lfloor l/2\rfloor\ge(l-1)/2$ such pairs, each with
zero joint mass and distinct birth endpoints. Each meets the
cover. Thus expected mergers are at most $2\E_e|A_e|$, and their
total exclusion probability is at most $P\rho^{-2}\delta_e$.

We give the retained support construction since its charge is
needed at the stopping time. For each dyadic $u$ keep on $A_e$
a growing graph as above for joint distances at most $5u$.
Across its boundary keep a matching. Retire an edge when its
joint distance exceeds $4u$ or its outside endpoint enters $A_e$.
Greedily add unmatched pairs of joint distance at most $u$ until
none remains. For each fixed pair the joint distance is a
nonnegative supermartingale by posterior averaging and decreasing
retention. Stopping at retirement or epoch end shows that the
conditional probability of retirement for excess distance is at
most $1/4$. The other retirements and the final matching each
number at most $|A_e^{\rm final}|$. Hence the expected number
of additions is at most $(8/3)\E_e|A_e^{\rm final}|$.

Count disagreements at registration on the inside graph and the
crossing matching only on worlds then retained. Their expected
sum at scale $u$ is at most $Pu\E_e|A_e^{\rm final}|\le
Pnu\delta_e$. Remove worlds exceeding $P'nu$ for a sufficiently
larger logarithmic power $P'$. Markov's inequality summed over
scales costs $o(\delta_e)$, meaning a uniform vanishing multiple,
also at $\delta_e=0$. On a retained world consider any matching
of joint distances at most $u$. Route each crossing pair through
an incident maintained edge (one exists by maximality) and, if
necessary, one same-side edge of distance at most $5u$ by the
triangle inequality. Each maintained edge is used at most twice.
The same-side edges, including the original ones, have degree
at most three, counting one endpoint occurrence and at most two
intermediate occurrences. Greedy edge coloring needs at most five
colors since at most four incident edges obstruct a new color.
Inside use the graph domination and outside use the birth bound at
$10u$, or the trivial count if this exceeds one. A disagreeing
pair has a disagreeing link. This proves the bound $Pnu$ on every
such matching, also for $d^G_{ij}\le u$ and on representative
subsets. At fixed public data the cover only grows and joint
distances only decrease. New crossing edges can then retire only
on entry to the cover. Repeating these tests and the floor until
stable takes polynomially many changes since the inside graphs
have polynomial insertion bounds and a fixed count test cannot
exclude twice without a change.

\paragraph{Potential and gain.}
Use natural logarithms. For a probability law write $H$ for
Shannon entropy. Let $\mathcal Z_G$ contain all successive flag
versions including those from past epochs. Set $Y_u^+=(Y_u,\mathcal
Z_G)$ for $u\ge D$ and $Y_u^+=Y_u$ below $D$. Let $\mathcal D$
be the dyadic radii covering all the polynomial scales required
for contrast tests, and put $b_{ij}=p_i^\mu-p_j^\mu$. Define
\[
 \phi_b(y)=
 \begin{cases}y^2/(2b)& |y|\le b,\\ |y|-b/2& |y|>b.\end{cases}
\]
Fix one array $\alpha$ for each product or scalar test of
Section~\ref{sec:p2-density}, including its distance band,
calendar indices and required dyadic enlargements. Its Huber
radius is $b_\alpha=b_S$ and its registration threshold is
$T_{0,\alpha}=\min(1,2T)$ for product radius $T$ and one for
scalar tests. The calendar has boundedly many power steps for
fixed $s$, and each of the boundedly many scale indices ranges
over $O(\log(2n))$ dyadics. Hence there are only $P$ arrays.
On the original labels and both fixed bits register each
ordered pair $(i,j)$ in $\mathcal R_\alpha$
once, at the first ordinary check with
$d^\mu_{ij}\le T_{0,\alpha}$, including initialization.
Complete registration before freezing any experiment, whether
or not this test is currently requested. Never erase or register
again, even at a merger, new birth or change of witnesses.

For the ordinary row clocks at each graph radius $u$ set
$m=\lceil\sqrt{\log_2(n+2)}\rceil$ and
\[
 t_{il}^{\pm}=u+d^\mu_{il}\pm b_{il}/2,\qquad
 F_{iu}=\log\sum_l(t_{il}^+t_{il}^-)^{-m},
\]
including the diagonal and both fixed bits. Put
\[
\begin{aligned}
 \mathcal H&=\frac1n\sum_{b\in\mathcal D}\sum_{i,j}\phi_b(b_{ij})
   +\sum_\alpha\frac{1}{nT_{0,\alpha}}
         \sum_{(i,j)\in\mathcal R_\alpha}\phi_{b_\alpha}(b_{ij}),\\
 \mathcal V^+&=\sum_u H(Y_u^+)/u-\mathcal H-\sum_{i,u}F_{iu}.
\end{aligned}
\]
Use $\mathcal V_0$ for the version with $Y_u$ alone. For a
transcript with endpoint posterior $Q$ denote the law of a record
$Y$ by $Q_Y$ and the new contrast by $b'_{ij}$. Write
$D_\phi(y,x)=\phi(y)-\phi(x)-\phi'(x)(y-x)$. The realized
deficit $D_{\mathcal H}$ uses this formula term by term with
the displayed weights, freezing every array at the starting
history. For a row use its gradient in all $t^\pm$ entries.
With these conventions put
\[
 J^+=\sum_u \frac{\DKL(Q_{Y_u^+}\Vert\mu_{Y_u^+})}{u}
     +D_{\mathcal H}+\sum_{i,u}D_{F_{iu}}.
\]
Let $J_{\rm ord}$ use $Y_u$ instead, with the same deficits.
In particular $J^+\ge J_{\rm ord}$ by projection.

For every nested ordinary record $Y$ used for prediction, including
the trivial record, use the matrix
\[
 B_Y=hI+\mu[(X-\mu[X\mid Y])(X-\mu[X\mid Y])\T],
 \qquad B_{\rm mom}=hI+n\mu[XX\T],
\]
where $X$ here consists of the $n$ original bits and
$\eta_{\rm cov}=h=n^{-B_1}$
is a sufficiently small fixed ridge. Use the positive logarithms
of their determinants. Denote by $\Phi$ the sum of these terms,
$\mathcal V^+$ and the auxiliary signed-record entropies specified
below. The realized charge $J$ for $\Phi$ adds to $J^+$ the
corresponding matrix charges and weighted record divergences.
In an ordinary estimate one can instead use $J_{\rm ord}$ plus
the ordinary matrix and auxiliary charges. This is the ordinary
charge denoted locally by $J$ in Sections~\ref{sec:prices}
and~\ref{sec:closing}. It is bounded pointwise by the decision
charge. For a projection involving the flag use $J^+$ or the
full decision charge. All four charges include the registered
deficits. All records are frozen at the start of the transcript. A batch
of expected charged cost $Q_{\rm cost}>0$ is \emph{profitable}
if $\E J\ge(k/n)Q_{\rm cost}$.

\begin{lemma}[Stopped information bounds]\label{lem:p2-potentials}
For a matrix $B$ of dimension $m$, let $B''$ use the endpoint law
with the starting predictor and $B'$ the endpoint law with the
predictor refitted on the same record. For the second moment the
predictor is identically zero. The realized contribution is
\[
 J_B=\tr(B^{-1}B'') - m - \log\det B' + \log\det B \ge 0.
\]
Its conditional mean is the expected drop of $\log\det B$.
The total expected charges on disjoint observation batches are
at most $P(n+\mathcal B/D)$. The ordinary and joint record
bounds on disjoint stopped intervals with starting records are
$Pn$ and $P(n+\mathcal B/D)$, respectively.

At a live start freeze $G$ and put $\eta=k^{x+13t}\E J^+$.
There is a simultaneous relative error $\omega$ with
\[
 \left|(d^G_{ij})'-d^G_{ij}\right|
 +\left|(p_i^G-p_j^G)'-(p_i^G-p_j^G)\right|
 \le \omega d^G_{ij},\qquad
 \E[\omega\mid G]\le O(\sqrt\eta+\eta+D).
\]
The bound holds separately for either oriented probability with
the same total disagreement on the right. On disjoint watches
within epochs, store the two joint orientations and their sum at
a live start. Trigger if any changes by more than $\lambda$
times the starting sum, $0<\lambda\le1/2$, allowing earlier stops.
The expected number of triggers is at most
\[
 P\lambda^{-2}\bigl[k^{x+13t}(n+\mathcal B/D)+n\rho^2\mathcal B\bigr].
\]
\end{lemma}

\begin{proof}
At the endpoint subtract the new conditional mean and expand
the old prediction error. The cross terms vanish conditional on
$Y$, so $B''-B'$ is the second moment of the difference of the
predictors and is positive semidefinite. For the eigenvalues
$\lambda_i$ of $B^{-1/2}B'B^{-1/2}$ we obtain
\[
 J_B=\tr(B^{-1}(B''-B'))+
          \sum_i(\lambda_i-1-\log\lambda_i).
\]
Both terms are nonnegative since $\log v\le v-1$. Moreover
$\log v\le v/2$ for $v>0$, so
$\lambda_i\le2(1+J_B)$. The first term bounds the operator
norm of the conjugated positive difference. Hence
$B''\preceq(2+3J_B)B$ even for vectors selected at the endpoint.
For the entire bounded transcript, posterior averaging gives
$\E B''=B$, since the starting predictor is fixed. Only
$\tr(B^{-1}B'')-m$ cancels in expectation. This calculation
precedes selection of any high-charge event.

Each eigenvalue lies between $h$ and $h+n^2+n$ for the fitted
matrices. Inserting information in a predictor decreases its
residual matrix by least squares under the current law, hence
can only decrease its log determinant. Thus the sum of expected
observation drops is bounded by the initial minus final range
$O(n\log(2n))$ per matrix, with insertion drops omitted.
There are $P$ nested global levels. The second moment needs no
insertions and telescopes also between successive stopped epoch
ends. In particular expire before use if its realized charge from
birth exceeds $k^{0.000001s}$. This costs $Pn/k^{0.000001s}$
expirations in expectation. At use, writing the birth matrix as
$L_0L_0\T$ and $b_*=n(p^G-p^\mu)$ on real labels, we have
\[
 b_*b_*\T\preceq \frac{nD}{1-D} B_{\rm mom},\qquad
 \|k^{0.002s}L_0^{-1}b_*\|^2
 \le Pk^{x+10t+0.000001s+0.004s}<k^{x+0.006s}.
\]
Indeed $b_*=n\mu[(\1_G/z-1)X]$, and the squared density
difference has expectation $(1-z)/z$. Apply Cauchy--Schwarz in
each direction and the realized eigenvalue bound.

For a fixed record, expanding the logarithm in the divergence
shows its mean equals the entropy drop. For the contrast terms
the tangent has zero expected increment by posterior averaging.
The first Huber sum with factor $1/n$ has
range $O(Pn)$ since $0\le\phi_b(y)\le1$ on $[-1,1]$.
For a registered pair condition at its registration time $\sigma$.
Writing $\tau$ for the terminal stop and $T_0=T_{0,\alpha}$,
the remaining expected sum of deficits before weighting is at most
\[
 \E_\sigma[\phi_{b_\alpha}(b_{ij}(\tau))]
 \le \E_\sigma d^\mu_{ij}(\tau)
 = d^\mu_{ij}(\sigma)\le T_0.
\]
Indeed the tangent increments have mean zero at bounded stops,
the initial value is nonnegative, and
$\phi_b(b_{ij})\le|b_{ij}|\le d^\mu_{ij}$. Inserting the term
itself earns no observation charge. Division by $nT_0$ and
summation over ordered pairs costs $O(n)$ per array.
For a row let $P_i,P_i'$ be its two normalized summand laws.
Expanding $\DKL(P_i\Vert P_i')$ gives the row deficit
\[
 \DKL(P_i\Vert P_i')+
 m\sum_l P_i(l)\sum_\pm
       \left(t_{il}^{\prime\pm}/t_{il}^\pm-1-
                  \log(t_{il}^{\prime\pm}/t_{il}^\pm)\right)\ge0.
\]
Each $t^\pm$ is affine in the law and at least $u$, with equality
on the diagonal. The log sum therefore has range at most
$\log(n+2)$ per row and radius, giving total budget $Pn$.

Each inserted edge has at most
two nonzero symbols and probability at most $u$ of a nonzero
symbol, hence costs $Pu$ in entropy by the chain rule. The graph
bound and summation over scales give cost $Pn$ after weighting.
The initial flag in an epoch is constant. Each later flag is
determined by its predecessor and a change bit of probability
$p$. For any fixed $A'>0$ its entropy is at most
$O_{A'}((p+n^{-A'})\log(2n))$, by splitting at $n^{-A'}$
and using $-(1-p)\log(1-p)\le p$. A world loses its flag at
most once per epoch. Thus the expected sum of $p$ is $\mathcal B$.
Choose $A'$ above the polynomial bound on the number of updates
plus a constant. Since $\sum_{u\ge D}1/u\le2/D$, the added cost
is $P\mathcal B/D+o(1)$.

For clarity, auxiliary ordinary records of signed differences
sampled by endpoints in Section~\ref{sec:p2-stars} can be included
as follows. At target radius $S$ and rate $r$, use the average
entropy over independent list and membership seeds divided by
$rS$. Include the earlier nested levels in each such record.
In bin $b$ a list entry has disagreement probability at insertion
at most $Lb$, is retained with probability $\min(1,rS/b)$,
and therefore contributes at most $LrS$ before division.
The list clocks there give $Ln$ expected entries over all bins,
including initializations. The number of target scales and
doublings is logarithmic per grid. Divide this auxiliary sum by
a fixed subpower upper bound for these losses, so its budget is
$Pn$ and the unscaled divergence estimates incur a factor $L$.
Equivalently keep this factor in the information bounds for those
records. Insertion and averaging commute since the seeds used
for the potential are independent of the history. For any other
subsample of permanent edges the same calculation uses the edge
insertion bound and the inclusion probability times its radius.
The ordinary graph and joint flag terms retain their full weights.

More precisely, fix a public probe transcript and adjoin the
independent list seeds and nested inclusion heights to the record
under both the starting and ending laws. They have the same
marginal. Factoring the densities shows that the joint squared
Hellinger distance is the average of the seedwise squared
distances. It is bounded by the averaged divergence since
$-2\log x\ge2(1-x)$ applied to the square root likelihood ratio
gives this inequality. Restricting to good lists of probability
at least half defined by starting data and list seeds costs at
most two. At ordinary charge at most $k^{-0.26}$ the resulting
bound is $LrS k^{-0.26}$. For the endpoint estimator choose
common centers before membership. The distance test gives
starting leg disagreement at most $Lb$. Binary projection
on the unthinned graph at the enlarged radius $u\le Lb$
bounds the change in its square root by
$\sqrt{u k^{-0.26}}$, so the endpoint law also gives at
most $Lb$. Retain each endpoint with probability
$\min(1,rS/b)$ and divide its legs by this probability.
In bin $b$ the absolute
coefficient sum at endpoint $i$ is at most $2c_i/b$ for incident
cost $c_i$. Sum its legs before squaring. Weighted
Cauchy--Schwarz and disagreement at most $Lb$ give a second
moment at most $Lb(2c_i/b)^2$ under either law. Independent
inclusions add variance at most this times $b/(rS)$ when
$b>rS$, and zero otherwise. Thus, for $M^2=\sum_i c_i^2$,
each difference of consecutive unbiased estimates, also after
a common unit Lipschitz truncation, has second moment at most
$LM^2/(rS)$ by the squared triangle inequality over bins.
Factoring the two joint densities as a difference of square
roots times their sum now costs at most $Lk^{-0.13}M$ in
expectation difference. No bound for an individual seed is used.

Give each new coordinate its own slot, padding with zeros.
At any later history the earlier record is a projection of the
present one. For a stopped interval sum over its observations
before making the next insertions. The chain rule bounds the
expected information on the starting projection by the sum for
the current records. For each scalar convex term, summing expected
tangent deficits gives the difference of the expected endpoint
values, also for an interval stopped separately for that term.
These calculations are finite sums over nodes and apply to
disjoint intervals. For the residual matrices use one transition
per batch with the starting predictor, inserting only between
batches. This proves the budget.

\paragraph{Ordinary changes and whole splits.}
For a binary event determined by a record at $u$, let $p,p'$
be its probabilities. Projecting to this bit and integrating
the binary negative entropy curvature $1/(y(1-y))$ on the
segment yields
\[
 \frac{(p'-p)^2}{2\max(p',p)}
 \le\DKL(\operatorname{Ber}(p')\Vert\operatorname{Ber}(p))
 \le uJ_{\rm ord}.
\]
Use zero for $0/0$. Indeed the curvature is at least
$1/\max(p,p')$, and deterministic events stay deterministic.
Writing $v=|p'-p|$ gives $v^2\le2(p+v)uJ_{\rm ord}$, whence
$v\le\sqrt{2puJ_{\rm ord}}+2uJ_{\rm ord}$.
At $u\in[d^\mu_{ij},2d^\mu_{ij}]$ both orientations are
recorded for $d^\mu_{ij}\ge n^{-3}$. Adding and subtracting
gives variation of distance and contrast at most
$O(\sqrt{J_{\rm ord}}+J_{\rm ord})d^\mu_{ij}$.
For a contrast starting in $[-b/2,b/2]$, a displacement $v$
costs at least $c\min(v^2/b,|v|)$ in tangent deficit, by
integrating the curvature $1/b$ through the first
$\min(|v|,b/2)$ of the displacement. If $m'$ witnesses start
within $b/2$ of both means, one of the two contrasts per witness
moves by at least half the pair's change. Their deficits sum to
at most $nJ_{\rm ord}$, bounding the change by
$O(\sqrt{bnJ_{\rm ord}/m'}+nJ_{\rm ord}/m')$.
For registered witnesses in one density array their unweighted
deficits sum to at most $nT_0J_{\rm ord}$, giving instead
$O(\sqrt{b_S nT_0J_{\rm ord}/m'}+nT_0J_{\rm ord}/m')$.

For a slab of length $v_s$ in probability units, a split means
nonunanimity inside some prescribed part. The ordinary signed
record containing the connecting paths determines the entire
split event. If its current probability is at most $p_s$ and
the registration radius is $u_s$, the preceding binary bound
gives posterior probability $O(p_s+u_sJ_{\rm ord})$. For the
surviving original slabs the forest and split watches of
Section~\ref{sec:p2-birth} give $p_s=Pk\rho^6 v_s$, and the
short paths use $u_s\le Pk^{0.5+0.00001s}v_s$ when so restricted.
Even the original forest registration at $O(k\rho^6v_s)$
suffices for the bound $Pk\rho^6v_s(1+J_{\rm ord})$.
For singleton parts the split probability is zero. At posterior
flag mass $z'\ge1/2$ divide the ordinary estimate by $z'$.
At $z'<1/2$ the flag at the first dyadic above $D$ alone gives
$J^+\ge (z-z')^2/(4D)=\Omega(1/D)$ for large $n$.
Thus one may use the trivial bound one there, charged to
$O(DJ^+)$. This separates the two registration radii and avoids
a sum of errors over edges of a selected tree.

\paragraph{Joint changes.}
At a live start every positive $g_{ij}^{\mathrm{joint}}$ is at
least $1/(2n\rho^2)$ by the conditional floor. Abbreviate this
starting mass by $g_*$ for the pair in question. The first dyadic at least
$\max(d^\mu_{ij},D)$ satisfies
\[
 u\le2(g_*+D)\le (2+4k^{x+12t})g_*\le k^{x+13t}g_*
\]
for sufficiently large $n$. The signed path and flag determine
both joint orientations. For either one of mass $p\le g_*$ the
binary calculation with $J^+$ gives
$|p'-p|\le O(\sqrt{I_F}+I_F)g_*$ where $I_F=k^{x+13t}J^+$.
Zero joint masses stay zero. For $z'>0$,
\[
 \frac{z'}z\left|\frac{p'}{z'}-\frac pz\right|
 \le \frac{|p'-p|}z+\frac pz\frac{|z'-z|}z.
\]
Take the maximum of the required scaled errors over pairs with
positive mass, including sums and differences of the orientations.
Set the weighted error to zero at $z'=0$. Its ordinary expectation
is $\E[\omega\mid G]$ by the density $z'/z$. Now
$\E|z'-z|\le \E(1-z')+1-z=2(1-z)$ and
$\E\sqrt{I_F}\le\sqrt\eta$. This proves the asserted estimate.

At a trigger either the frozen joint quantity changed by at least
$\lambda g_*/2$, forcing $I_F\ge c\lambda^2$, or the posterior
mass of removals during that interval is at least
$\lambda g_*/2\ge\lambda/(4n\rho^2)$. Sum the first charge over
all disjoint intervals, including those ending early. For the
second expand the conditional masses at the stops. Removals are
disjoint within each epoch and have total expected mass at most
$\mathcal B$. This adds at most $4n\rho^2\mathcal B/\lambda$,
which gives the displayed watch bound. A zero starting mass
cannot trigger.
\end{proof}

\paragraph{Measurements at a decision.}
We specify the numerical data used by the process. The construction
of the orders and their maintenance costs are in
Section~\ref{sec:geometry}. A slab is an interval of birth means
with a fixed outside prefix $P_{s,-}$ preceding it in decreasing
order. Its far prefix $P_{s,+}$ includes the slab. Here the
subscript $s$ indexes a slab locally. Its length $v_s$ is in
probability units, with $nv_s\asymp k^b$ in a length band of
power $b$. Grouped slabs are partitioned into atoms, which are
single labels of the quotient on unions. Other free labels are
individuals. A reference order sorts a public vector $q$ of
rounded positions in $[0,1]$, using unrounded positions and then
the fixed birth order at ties. A grouped slab uses its common
midpoint. Keep the original, or old, system and the actual
systems, including the copy in which a severe change causes a
full repair. A transient slab is individual in the actual system
while its old grouped order is still stored. A full repair
replaces both records on the affected interval. Never reuse a
reading after a change in its set or its preceding context.

Let $U_{\rm inc}$ be the best original value queried, in normalized
units. Store its set as well. Read both end prefixes of every
visited slab and every threshold prefix at distinct sites of each
actual $q$. Update the incumbent with every candidate. Let
$A_s=f(P_{s,-})+f(P_{s,+})-2U_{\rm inc}$ and let $L_s$ be the
calibrated upper bound for the maximum symmetric width of the
original atom quotient in that prefix minor. Use
$A_s^\circ=A_s+2\lceil\log_2(2n)\rceil L_s$.
The following nonnegative measurements use the same incumbent.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item For each payment field use the actual window profiles of
Section~\ref{sec:p2-comparisons}. Include the old and actual
systems, the severe repair system, and the persistent, short,
stationary and passage copies wherever prescribed. Use one
index for a shared measurement with identical data and context,
and separate indices for distinct fields, copies, folds,
phases and windows. For a window $I$ of length $R$ let
$\mathcal P_I$ be its selected profile. On a piece $J$ use the
two masks at a common interior level for exact runs and at the
upper left limit and lower right limit, respectively, for strips.
For a stopped tree use the common offset on equal pieces of
length $\tau R$ and the two masks of $q\pm(v+2\tau Rz)$
with the scaled fold $v$ and collar sign $z$ of
Section~\ref{sec:p2-comparisons}.
For masks $A,B'$ include the preceding exterior and $A\cap B'$
in $Z$ and write $U=A\setminus B'$, $V=B'\setminus A$.
Measure every candidate profile before its activation pilot.
Let $\omega_I$ be the prescribed public list multiplier rounded
upward to a dyadic, one for an unweighted list. The selected
entries give
\[
 \begin{aligned}
 H_J&=f(Z\cup U)+f(Z\cup V)-f(Z)-f(Z\cup U\cup V),\\
 b_I&=\sum_{J\in\mathcal P_I}|J|H_J,\qquad
 S_{\rm win}=\sum_{I\ {\rm kept}}\omega_I b_I.
 \end{aligned}
\]
Use dyadic lattice lengths, refining the lattice for half
levels and collar scores. Include prescribed scalings in the
fields. Throughout the window sums, including omissions and
width comparisons, use the same upward dyadic list multipliers.
They multiply the entries outside each profile and cancel in
its piece probabilities. At a small omitted window meeting
only one grouped slab post $R$ times the certified quotient
width bound there, $L_s$ on the original quotient and $L'_c$
on current pieces at row $c$. Use zero on a singleton.
Let $O_{\rm win}$ sum these entries. Use the dyadic constant
$K_{\rm win}$ fixed below. For $S=S_{\rm win}+O_{\rm win}$
post $S$ for strip and quadrature error and $2K_{\rm win}S$
for truncated folds. Thus the single measured form is
\[
 E_{\rm strip}=S,\qquad E_{\rm fold}=2K_{\rm win}S,\qquad
 B=S+S+2K_{\rm win}S.
\]
Use the same allowances for every evaluation on this branch.
\item For each visited depth and length list with lower length
$a$, sort the $A_s$ in decreasing order and let $A_*$ be the
$H_0$th value. Add $a\sum_s\min(A_s,A_*)$ to $T_{\rm end}$.
For widths index the lists $\mathcal L$ separately by depth,
length band and quotient. Use the original atom quotient and
each eligible provisional component quotient on the whole node
of Section~\ref{sec:p2-passage}. Put $\omega_{\mathcal L}=1$
on the former and
$\omega_{\mathcal L}=2^{\lceil\log_2 k^{-d_c}\rceil}$,
$d_c=1-2c+0.0002s$, on the latter. Let $L_{s,\mathcal L}$
be the corresponding pilot bound and $L_{*,\mathcal L}$ its
own $H_1$th largest value. For the largest dyadic $v'_s\le v_s$
post
\[
 B_{\rm sl}=\sum_{\mathcal L}\omega_{\mathcal L}
     \sum_{s\in\mathcal L}v'_s
             \min(L_{s,\mathcal L},L_{*,\mathcal L}).
\]
Use zero for each missing clipping value, separately. Keep
visited ancestors. Reserve all winning lists before subdivision
and split their union. A decrease of the incumbent adds the
same amount to every endpoint sum. On surviving losers
$v_sA_s\le2T_{\rm end}/H_0$ and
$v_sL_{s,\mathcal L}\le 2B_{\rm sl}/(\omega_{\mathcal L}H_1)$,
since $v_s<2v'_s$ and all $H_1$ winners pay at the clipping
level with the same dyadic length.
\item A reference bank is the stored list of sampled price
measurements and their transport cost bounds at a given mesh.
Use exactly the old-price sampler of
Lemma~\ref{lem:p2-bank-sampler}. Write $e_i$ for unit vectors
including the dummy. On an intersection $E$ of successive
signatures meeting the unknown labels, $v_E$ is the finer
image vector minus the coarser one, and otherwise $v_E=0$.
The target is $\sum_E g_0(E)v_E$ over all levels, with $g_0$
the original price. The collected price $y$ requires all
corrections for $g_0-y$. A correction $\lambda(e_i-e_j)$
contributes $\lambda(v_{E(i)}-v_{E(j)})$, using a fair signed
endpoint with factor two. For each known label $i$ also add
\[
 g_0(i)\left(e_i-e_\star-\sum_{\rm levels}v_{E(i)}\right).
\]
This subtracts its contributions in mixed intersections.
Unknown labels telescope from the dummy to their own positions.
Let $M_0$ sum the minimizing installed measured caps of that
lemma, including the correction pilots and the minimum forest
cost of the signed known correction. On each valid installation
or renewal the lemma gives $T_+^0\le M_0\le P(T_+^0+J_0)$
for old augmented transport and separating widths. A fresh
draw costs $P$ queries and has conditional mean error at most
$n^{-b_0}M_0$ in one-norm for any fixed accuracy exponent $b_0$,
including inverse edge lengths. Return zero at zero cap.
\item At transient exposure query all prefixes of the old,
individual and contiguously expanded reference orders, and the
old negative-price set, with the same outside prefix.
Write $g_0^{\rm old}$ for the old vector concentrated at
representatives, $g_1$ for the contiguous expansion and
$g_{\rm ref}$ for the actual reference. Both differences
$g_1-g_{\rm ref}$ and $g_0^{\rm old}-g_{\rm ref}$ have zero
total within the slab. Sum their measured minimum forest costs
in $M_c$. Use the increasing direct metric off the cover, taking
the maximum of the fixed birth and base terms and the active
auxiliary differences, retaining the positive floor and rounding
up on the public mesh. Renew on a covered touch or a change of
the underlying entries. With entries fixed, renew the optimizing
Lipschitz witness when its value falls below half the current
optimum. Read the corresponding threshold prefixes and unions
in the same context. The previous witness stays feasible as
distances increase. For a fixed nonzero difference $y$ the
optimum lies between $n^{-O(1)}\|y\|_1/2$ and
$n^{O(1)}\|y\|_1$, so only $O(\log(2n))$ doublings are possible.
For a zero difference no renewal is needed.
\item For a transient with individual labels $i$ let
$q_{\min},q_{\max}$ be its extreme rounded mixed positions.
In $I_q$ sum the integrals
\[
 \int_{q_{\min}}^{q_{\max}}
 \bigl(f(P_{s,-}\cup\{i\text{ in slab }s:q_i\ge u\})
                   -U_{\rm inc}\bigr)\,du.
\]
These are sums over gaps between successive sites. Every
integrand is nonnegative since its prefix has been read.
\item Index by $i$ every original rank, score, schedule and band
of Sections~\ref{sec:p2-ranks} and~\ref{sec:learning}. Store its
measured threshold $R_i$, zero if missing, and its prescribed
threshold power $e_i$. Choose a dyadic $\gamma_i$ with
$k^{-e_i}\le\gamma_i\le2k^{-e_i}$. Auxiliary replay scores
never enter this list.
\end{enumerate}

For the forest computation use the shortest-path closure, including
the dummy $\star$ for an unbalanced vector. A transport on the
complete directed graph can cancel opposite arcs. On a remaining
undirected cycle perturb along the cycle with signs according to
orientation, choosing a direction of nonincreasing cost until an
arc vanishes. A directed cycle can just be removed. Iteration gives
an optimum on a forest. Cutting an edge determines its flow as a
signed sum of the demands on one side. Test component balance,
nonnegativity and minimum cost by signs, using public upward
distance estimates. A sample chooses an edge by flow times cost
and uses the total cost divided by that public edge length on the
sampled difference. Contract zero distances first. A zero cost
then requires no draw.

\paragraph{Pointwise comparison of payments.}
For analysis let $\mathcal J$ sum the ordinary centered widths
$J_q(v)=F(q+v)+F(q-v)-2F(q)$ on the indicated quotients and
prefix minors, including all copies, grid lists and scaled
folds. Fix the following constants as in
Section~\ref{sec:p2-comparisons} before choosing strip and
quadrature meshes. Let $d$ bound the number of fold levels
plus one, $m$ the number of field families including copies
and grids, and $A\ge2$ a power of two bounding the terminal
and auxiliary field comparison factors, with $A$ local to
this comparison. Take $K_{\rm win}$
the next power of two above $(4Adm)^6$. All are at most $P$.
This local constant is independent of the preliminary rank
power $K$.

The fold identity subtracts $J_q(|v|)$ from $J_q(v)$ by
integrating the four-corner masses of $\{q\pm v\ge y\}$.
Indeed intersection and union are the two masks of $|v|$
up to interchange. The next field is $|v|$ up to translation,
reflection and scaling by $c_{j+1}/c_j\ge1$, so convexity
makes its width at least $J_q(|v|)$. Here $c_j=1+j\eta_0$
with dyadic $\eta_0\asymp\log^{-2}(2n)$ for the stopped
profiles, and $c_j=1$ for families using only exact pieces
and strips. A last mesh fold is constant. For earlier stops
use the separating lists of Lemmas~\ref{lem:p2-density}
and~\ref{lem:p2-ramps}. The persistent remainder has amplitude
$O(K')$ above the short cap and its direct Lipschitz bound
below it. Short remainders use the base. Absolute value
preserves the difference bound, $c_j\le2$, and rounding costs
$O(\zeta/d_*)$. For a paying list of $N'$ fields of distortion
$C_v$ and weighted assignment multiplicity $m'\ge1$, choose
the sparse multipliers so that the remainder seminorm after
these factors is at most $1/(24dm'C_vN')$. Apply
Proposition~\ref{prop:zhu-imports}(4) to $8dm'$ times the
remainder and use convexity from zero. This charges at most
$1/(8dm')$ of the paying sum per assignment. Sum disjoint
minor widths by restriction of threshold residuals, counting
colors and repeated assignments in $m'$.
Thus the base has zero terminal cost, and substitution in
order through short, persistent and auxiliary lists costs at
most $Adm$ at each stage, counting copies and repetitions.
In summing from every starting fold each integral or terminal
is used at most $d$ times.

Let $E_{\rm err}$ sum the positive parts of the exact fold
integrals less the measured $b_I$ on kept windows. On a strip
in a run $(a,b)$ each jump of the decreasing deletion residual
at $y$ costs at most its size times $\eta'(y-a)$, and an
increasing addition jump costs at most its size times
$\eta'(b-y)$. A single cell is exact and every other strip
has length at most $\eta'$ times its nearer end distance.
Summing bounds the error by $\eta'$ times the integrated two
residuals, hence by $\eta'$ times the local centered width.
For stopped profiles the collar estimate of
Section~\ref{sec:p2-comparisons} bounds the underestimate
at \emph{every} offset by $P\tau$ times the local width sum,
with the factor independent of $1/\tau$. Within each parity
the enlargement minors are disjoint in reference order.
Proposition~\ref{prop:zhu-imports}(5) at zero reference loss
bounds their summed widths by the global widths. Take the
two fractions small enough that after all layers each error
coefficient is at most $1/(4K_{\rm win})$.

On successful width calibrations an omitted integral is at
most its posted entry since the two sides belong to that
quotient and the four-corner mass is bounded by the maximum
symmetric width by diminishing returns. Assign it to the
unique midpoint in its enlargement when $R<v_s/\rho$.
At each period only boundedly many intervals of a phase meet
that midpoint. Summing dyadic periods costs $O(v_s/\rho)$.
Apply this separately to every field, depth, color and copy.
The original loser terms sum to $PB_{\rm sl}/\rho$. For
pieces the two identifier sorts of Lemma~\ref{lem:p2-passage}
give $L'_c\le P(L_s+L_{s,\mathcal L})$. Thus the sum on
$Pk^{N_c}$ installed slots at row $c$ is at most
\[
 \frac{P B_{\rm sl}}{\rho}\,
 k^{N_c+1+0.00001s+d_c-C}
 \le \frac{P B_{\rm sl}}{\rho}\,k^{N_c+a_c-C},
 \qquad a_c=2-2c+0.0003s.
\]
Here $N_c+a_c=2.56+0.0013s$ at $c=0.470$ and
$3-c+0.0014s<C$ on later rows. This assignment includes
each folded field on the partition where its masks are used.
In particular $O_{\rm win}\le PB_{\rm sl}/\rho$.

Consequently
\[
 \mathcal J\le K_{\rm win}(S+E_{\rm err}),\qquad
 E_{\rm err}\le\mathcal J/(2K_{\rm win}).
\]
Indeed the repeated fold sums and three substitutions above
cost at most $d(1+Adm)^3\le K_{\rm win}$. Absorbing gives
$\mathcal J\le2K_{\rm win}S$ and $E_{\rm err}\le S$,
justifying both allowances.

For the reverse bound include the actual selected window
fields, since a collar can enlarge a mask. Define
$\mathcal J_{\rm win}$ by summing over selected profiles
and their pieces $J$ the centered width of $2R\1_U$ with
weight $|J|/R$ on the minor of $U\cup V$ after $Z$.
The two perturbed orders place $U$ first and last since
the span of $q$ there is at most $5R/3$. Their $U$ totals
differ by $H_J$. Relative to the reference interleaving,
their two sets of inversions partition the crossing grid,
so their summed loss is at most $(5R/3)H_J$ by
Proposition~\ref{prop:zhu-imports}(1). The width is $2RH_J$
minus this loss, between $RH_J/3$ and $2RH_J$, also for empty
sides. Thus $S_{\rm win}/3\le\mathcal J_{\rm win}\le2S_{\rm win}$
and on valid measurements
\[
 \mathcal J+\mathcal J_{\rm win}+O_{\rm win}\le P B,\qquad
 B\le P(\mathcal J+\mathcal J_{\rm win}+O_{\rm win}).
\]
All summands vanish together at zero. In the first comparison
it suffices to pay the selected profiles and omissions. In
the second the ordinary widths cost at most $B$. Neither
comparison replaces the form used in the denominator.

For the component part of $B_{\rm sl}$ sample the entire clipped
list before disqualification. Within a list the discount is
common, so each node has conditional share at most $1/H_1$
when the total is positive. Lost nodes cost their clipped shares.
On surviving nodes the forced residual of
Lemma~\ref{lem:p2-passage} pays the unclipped component width
times $v_s k^{-1+2c-0.0001s}/P$. The posted weight is at most
$2v_s k^{-1+2c-0.0002s}$. Thus the clipped payment costs at
most $Pk^{-0.0001s}$ times this residual. Sum on disjoint nodes
by prefix assembly and then over the $P$ lists and depths.
No surviving child is needed to pay a parent.

\paragraph{Freezing the scale.}
Post $B_{\rm sl}$ and the current endpoint sums first. For
each preparation trial form the candidate profile and read its
masses. At $b_I>0$ draw a piece with probabilities $|J|H_J/b_I$.
Reject if $RH_J<b_I/2$, discarding probability at most $1/2$
by summing lengths. Otherwise set $H_I=H_J$ and take the
largest power of two $p_I\le b_I/(2RH_I)$. Then
\[
 b_I/2\le 2Rp_IH_I\le b_I,\qquad p_I\ge |J|/(4R).
\]
At zero use zero activation and the reference order. Run the
grid, transport and loss pilots of Section~\ref{sec:p2-comparisons}
within the public preparation guards. Among admissible trials
minimize $p_I C_I-P_0 b_I$ for their measured total cap $C_I$
and the fixed logarithmic bound $P_0$ there. Use the measured
separating-bit cost of each exchange grid as its sampling cap
and the same form in its enclosing sum. Post $B$ on the selected
profiles and the minimizing bank caps with their corrections.
Include all readings in the incumbent, refresh endpoint and
transient sums, and restore the live checks. Renew invalidated
data in this same order. Only then freeze the denominator with
the available original thresholds, before any draw priced by it.
The common scale is
\[
 \Theta=B+B_{\rm sl}+k^{-\epsilon}T_{\rm end}
       +\kappa(M_0+M_c+I_q)+\sum_i\gamma_iR_i.
\]
Here $k^{-\epsilon}$ denotes $[k^{-\epsilon}]_\uparrow$,
$\kappa=[k^{-4\epsilon}]_\uparrow$, and all other scale weights
are the fixed dyadics specified above. Record the exact zero
sign and the ratio bins of the summands. For a
random variable $Y$ put
\[
 \Nav{Y}=\E\left[\left.\frac{Y\1_{\Theta>0}}{\Theta}\right|G\right],
\]
with integrand zero at zero. In particular
$\Nav{\Theta}=\Prb(\Theta>0\mid G)$.

\paragraph{Slacks and the zero case.}
Work on the restriction to current representatives, including
fixed bits in the outside sets and subtracting the resulting
constant from all values, including $U_{\rm inc}$ and $\min f$.
On the event of correct permanent identifications and retention,
$X$ is feasible there. Equivalently take the minimum on the
restriction throughout a comparison. Write $F_{\rm quot}$ for
the extension on atom unions. For a quotient order $\pi$ let
$g^\pi$ be its greedy vector and $b^\pi$ its lift to individuals.
The lift expands each atom in the minor after its actual preceding
atoms. On nonimproving slabs use the sign base of
Section~\ref{sec:p2-samplers}. On improvements use the order and
ties prescribed by the frozen rank tests below. A tied increment
can be assigned to one representative on sets respecting the tie.
Complete it by a contiguous greedy chain for a comparison on all
sets. This preserves the sum on each allowed set. For a union of
partial choices the sum of their minor values is at most the
value of the union by diminishing returns, since preceding whole
atoms contain the preceding partial choices. Thus feasibility
in each minor gives $b^\pi X\le f(X)$ on the flag. Define
\[
\begin{aligned}
 \Gamma&=F_{\rm quot}(q)-\min f,&
 \ell(q,\pi)&=F_{\rm quot}(q)-g^\pi\cdot q,\\
 T_\pi&=\mathcal W_{\bar D_*}(\widetilde{g^\pi}),&
 \Delta_\pi&=f(X)-b^\pi\cdot X.
\end{aligned}
\]
Here $\bar D_*$ means the prescribed payment distance with
dummy caps and shortest-path closure, in probability units, and the tilde balances at $\star$.
Keep one identity per system when the centers differ. In each
family fix the phase, insertion choices, permutations and tile
settings. Average the independent window activations on each
input first, denoting this average by brackets. Put
\[
 \Lambda=\max\left(n^{-20},\
       \max_{\text{family, fixed setting}}\Nav{\langle\Delta_\pi\rangle}
                  \right).
\]
Include the old and actual references, the severe repair copy,
both comparison systems, intermediate expansions, substituted
references, every window phase, independent insertions and
auxiliary orders used in lower tests. A fixed setting specifies
the rule on all tables. The maximum is outside both expectations.

We detail why these divisions suffice. Let $\sigma_q$ be the
reference order. The lower transport bound of
Lemma~\ref{lem:p2-bank-sampler}, with a positive floor $h_*$
on distinct live points including the dummy after closure, gives
$\|g_0^{\rm old}\|_1\le 2M_0/h_*$, and the two corrections
give the same bound with $2(M_0+M_c)/h_*$ for the actual
reference and its contiguous counterpart, allowing the constant
of metric equivalence. Indeed every unit of flow can account
for at most two units of absolute demand. Here $h_*^{-1}$ is
polynomial. Individual positions need no internal correction.
The two clipping inequalities and $v_s\gtrsim1/n$ give on
surviving original grouped slabs
\[
 A_s^\circ\le Pk^{1+0.00001s-b}\Theta.
\]
Let $m_s$ be the minimum in the slab with its outside prefix
restored. It is an improvement if it is below the incumbent
frozen for its test. On a nonimprovement the sum of the negative masses of
its sign bases is minus the sum of the atom minima in their
prefix minors. Assembling these minimizers by the partial
selection bound of Section~\ref{sec:zhu-imports} shows that this
mass is at most
$f(P_{s,-})-m_s+\lceil\log_2(2n)\rceil L_s$.
Adding twice this to the slab increment bounds the norm by
$A_s^\circ$ since $m_s\ge U_{\rm inc}$. This computation
compares the original system only. On current pieces use
$L'_c$ and the sign bound $P A'_c$ of
Lemma~\ref{lem:p2-passage}, where $A'_c=A_s+P L'_c$.
The same reservations give $v_s A'_c\le Pk^{a_c-C}\Theta$
without any division at zero.

Let $N_0$ bound the number of improvements on the original
list, with $N_0=Pk^{a_0}$ by the sampling check below. We spell
out the use of the lift bounds of Lemmas~\ref{lem:p2-ranks}
and~\ref{lem:p2-passage}. A missed prefix test bounds a difference
of two tested prefixes by twice its threshold. Changing the
outside context within the slab to the preceding atoms changes
a block marginal by at most the cut separating its atom, hence
by at most $L_s$. For a tied remainder subtract the other
increments from the block total. For a whole atom keep only its
total, since $X$ is constant there on the required event. In the
weighted anchor tests the exceptional part is bounded by the
largest block norm times the sum of the deviations from the
upstream bit, using the triangle inequality via that bit.
The clipped exclusions of Lemma~\ref{lem:p2-ranks} bound its
gap contribution by $Pk^{-0.010s}\Gamma$ on the primary test
and $Pk^{-0.06}\Gamma$ on the secondary margin test. These
bounds apply before sampling anchors. Thus in the reference
pairing the additional absolute bound, apart from $o(1)\Gamma$,
is at most
\[
 PkN_0\left(\sum_i R_i+n^{O(1)}\Theta\right).
\]
Here there are at most $k$ increments per slab, all inverse
nonzero score weights are polynomial, and the passage corrections
are bounded by their padded norms in Lemma~\ref{lem:p2-passage}.
At zero score the prefix differences in this argument are zero.
Whole-atom completions can have large individual entries, but
their internal pairing with $X$ minus its representative bits
vanishes exactly. No division by a score is needed at zero.

For $x_C=X_{i_C}$ at representative $i_C$ of atom $C$ let
$\widehat x$ repeat $x_C$ throughout $C$. We have the exact identity
\[
 0\le\Gamma\le\Gamma+\Delta_{\sigma_q}
 =g^{\sigma_q}\cdot(q-x)-b^{\sigma_q}\cdot(X-\widehat x).
\]
The first term is bounded by the reference norm using the
corrected old bank of Lemma~\ref{lem:p2-bank-sampler}, also
at zero cap. The preceding
estimates bound the second by $n^{O(1)}\Theta+o(1)\Gamma$,
since $R_i\le\Theta/\gamma_i$. Absorb the last term. In other
settings each averaged exchange has absolute mass bounded by
its measured transport or width allowance times the inverse
positive floor, with polynomial sampling multipliers as in
Lemma~\ref{lem:p2-two-samplers}. In an adjacent interchange
one of the two preceding sets grows and the other shrinks.
For each affected sign lift all coordinate changes have one
sign by monotonicity. Their absolute sum equals the absolute
change of the atom total, hence the two lifts together cost
twice the exchanged mass. Summing over the layers and adding
the passage bounds gives polynomial ratios for the averaged
pairings, slacks and transports. This justifies taking the
ratio mesh finer than their polynomial amplification.
At $\Theta=0$ the identity gives $\Gamma=0$. The threshold
prefixes have average value $F_{\rm quot}(q)$ under a uniform
level in $[0,1]$. Therefore
$\min f\le U_{\rm inc}\le F_{\rm quot}(q)=\min f$.
In this case it is sufficient to return a minimizer.

\paragraph{Passes and virtual predicates.}
A local predicate is a rule on an original slab and a table,
with the starting data of a completed pass saved. It specifies
membership in the incoming list, the candidate readings and
their order, all public masks, any trained policy used in the
score, the threshold and tie rule, the incumbent used in local
lowering, and the incumbent used in the final comparison.
Evaluating the rule on every prior row defines a virtual list.
An actual probe of one member reads its required entries in
the original table. The algorithm never learns the membership
of unqueried members. A path is a sequence of these predicates
with specified hit or miss outcomes. Always evaluate earlier
conditions first. A score hits a sampled rank when it strictly
exceeds the threshold. Use weak comparison when testing the
number reaching a positive threshold or a replay mark.

For a frozen incumbent $U_*$ an improvement means $m_s<U_*$.
For a nonimprovement $m_s\ge U_*$ the inequality persists as
the incumbent falls. Retain each earlier predicate with its own
$U_*$, even when testing current improvement against a smaller
value. Use full local lists before imposing priority between
paths. In particular a predecessor's pattern watches are placed
on the larger event at birth. Later selection cannot require a
retrospective registration.

\paragraph{Sampling tails.}
For a uniform sample of $m$ out of $N>0$ entries with $K$
marked, let $X'$ count sampled marks and put $\lambda=mK/N$.
For $z\ge1$ expand the product of $1+(z-1)I_i$ over the
sampled positions, with $I_i$ their mark indicators. Writing
$(a)_r=a(a-1)\cdots(a-r+1)$ and $(a)_0=1$, we get
\[
 \E z^{X'}=\sum_{r=0}^m \binom{m}{r}(z-1)^r
             \frac{(K)_r}{(N)_r}
 \le (1+(z-1)K/N)^m\le \exp((z-1)\lambda).
\]
After $i<K$ consecutive successes the next has probability
$(K-i)/(N-i)\le K/N$, and the coefficient vanishes for $r>K$.
For $0<z<1$
apply the first bound to $m-X'$ at $1/z$ and multiply by $z^m$
to obtain the same bound. Independent sampling gives the
product directly. Markov at $2$ and $1/2$ yields, for $a\ge0$,
\[
 \Prb(X'\ge2\lambda+a)\le
 e^{-(2\log2-1)\lambda}2^{-a},\qquad
 \Prb(X'\le\lambda/2)\le e^{-(1-\log2)\lambda/2}.
\]
Rounding a comparison by one costs at most a factor two.
In particular an additive logarithmic allowance suffices for
any fixed inverse polynomial upper tail. Letting $z$ decrease
to zero gives avoidance probability at most $e^{-\lambda}$.
An empty domain requires no draw.

\paragraph{Rank and solve rules.}
Carry a count exponent $r_{\rm in}$ and the last certified
improvement exponent $p_{\rm last}$ on each path. Their bounds
are $Pk^{r_{\rm in}}$ members and $Pk^{p_{\rm last}}$ actual
improvements against the current incumbent. Initially take
$(h_{\rm birth},a_0)$ by the birth sample below. At rank $h$
with thinning power $j$ apply the following priority.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item On a positive descent finish first if $r_{\rm in}\le f_0+j$,
taking the whole incoming list as final hits with solve power $j$.
\item Otherwise if $r_{\rm in}\le h$ pass all as hits, retaining
both powers. Next, on an ordinary pass, if the entire original
domain has fewer than $4\lceil k^h\rceil$ entries, pass all as
hits at count power $h$. Neither rule posts a positive threshold.
\item In the remaining ordinary case freeze scores and masks,
sample the original domain independently at common dyadic rate
$\pi_0\in[k^{-j},\min(1,2k^{-j})]$ and test the path on sampled
members. Use the $\lceil2\pi_0 k^h\rceil$th largest qualifying
score, zero if missing. The first $\lfloor k^h\rfloor$ in
fixed tie order supply fewer than this many draws and the first
$\lceil4k^h\rceil$ supply at least this many when present,
except with probability $\exp(-\Omega(\pi_0 k^h))$ by the
two tails. Pad a short first list for the upper tail. Thus a
positive threshold has at least $k^h$ weak reaches, and there
are at most $4k^h$ strict hits up to rounding. Take the union
over the prescribed scores, losing at most $P$ in count.
\item In the remaining trained case examine the first
$\lceil Nk^{-j}\rceil$ entries of a fresh uniform permutation
of the original domain of size $N$. For the frozen incoming
predicate $\mathcal S$ use the first $\lceil k^{h-j}\rceil$
qualifiers. If short, the hit predicate is \emph{all} of
$\mathcal S$, including unexamined members, evaluated lazily
on subsequent paths. Post no threshold. For $|\mathcal S|>2k^h$
the lower tail makes this event exponentially unlikely in
$k^{h-j}$. Otherwise the count already fits. Given the number
reached, permutation symmetry makes their order uniform without
replacement. Reveal only the used prefixes to the updates of
Section~\ref{sec:learning}, saving the policy before the winning
update. Include its candidates in later incumbents. Bound the
number of improvements in the entire sample before conditioning
on the number reached.
\end{enumerate}

At every effective hit transition at rank $h'$ use the outgoing
solve power
\[
                p_{\mathrm{out}}=h'-f_0.
\]
This includes a pass-all or trained short branch whenever its
size bound lowers the carried power. Freeze the whole hit
predicate first. Use fresh membership coins at rate $k^{-j'}$
and independent further thinning at $k^{j'-p_{\mathrm{out}}}$
at that pass's thinning power $j'$. Round each up to the
least dominating power of two and clip at one. Use their
product as the upward dyadic total rate, so its ratio to the
membership rate is exactly the further thinning probability.
Since $h'\ge f_0+j'$, the total rate
is between $k^{-p_{\mathrm{out}}}$ and
$\min(1,4k^{-p_{\mathrm{out}}})$. Solve only sampled hits and
query their expansions. The expected number solved on the
certified hit list is at most $Pk^{f_0}$, even $Pk^{f_0+\delta}$
on a predecessor list of power $h'+\delta$.
Both fit since $f_0+a_0=C-1-0.00027s$.

For any such sample with solve power $p'$ sort the improving
hits on a fixed table by true local minimum. If at least
$\lceil C_2 k^{p'}\log(2n)\rceil$ exist, the chance of missing
the first that many is at most $(2n)^{-C_2}$. Otherwise the
desired bound is automatic. A correct solve on any of them
leaves at most that many strict improvements. Impose this check
virtually before advancing, accounting for solver errors at
their starts. Store $(h',h'-f_0)$ on the hits. Restricting to
a sublist and lowering the incumbent preserve both bounds.
At either finish use $p'=j$, with no further thinning, and
leave at most $Pk^j$ improvements, none for $j=0$.

\paragraph{Inheritance before sampling.}
The invariant $p_{\rm last}\le r_{\rm in}-f_0$ holds initially
by $a_0+f_0<C-1$ and at every effective hit by the preceding
check. An initial miss uses the birth bounds on the next
eligible domain. A primary hit at cost $c<c_*$ enters secondary
with count power $2+0.000038s+c<H_s-c_*+c$. An initial
secondary hit has power $H_s$. On subsequent secondary hits
the target decreases by at most $0.000001s$, and on conditional
misses the equal increments of $E,j$ preserve the target.
Keep both incoming bounds on that miss sublist, without credit
for the solves on its complement. Across a string of pass-all
steps the first target below the carried count differs from it
by at most the last step. An actual size bound reducing the
count is used for inheritance only with the outgoing solve
above. At $E=1$ the conditional positive entrance has the same
target $H_s-1+j$. The unconditional entrance has $j=1$ and
target $h_{\rm birth}$, so passes all with the birth bounds.
Positive targets decrease by at most $\delta$. Thus at every
effective positive test, including the first,
\[
 r_{\rm in}\le h+\delta,\qquad
 p_{\rm last}\le r_{\rm in}-f_0\le h-f_0+\delta=:p.
\]
In particular a preceding effective hit at $h'$ supplies
$h'-f_0\le p$ before training or defining misses. The sample
of improvements has mean at most $1+Pk^{p-j}$ and upper tail
$P(1+k^{h-j-f_0+\delta})$. At $h=f_0+j$ retain $p=j+\delta$
for this input and its misses. Only its outgoing final hits
have $p_{\mathrm{out}}=j$. For the earlier whole-list finish
the count alone permits the fresh rate $k^{-j}$ since it
costs at most $Pk^{f_0}$ solves.

\paragraph{Order of execution.}
A batch starts with fixed data, performs a bounded observation
procedure and posts its full charge before the next checks.
Include the first reading, all output queries and the comparisons
of candidates. Cache answers. Coalesce operations requiring no
observations with the adjacent batch. On every realization of a started epoch initialization, measurement
batch, or experiment, charge the number of oracle reads, with a
compulsory new read of the empty set if that number would be zero,
and include this read in the expected cost used for the gain test.
There is no repeated zero-cost test. Start
with the empty and full sets and perform the following operations
in order.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item Complete ordinary insertions, fixed-bit registrations,
all first entries in the permanent Huber arrays, support checks
and permanent identifications. Revisit these after each virtual
observation and before freezing any experiment. Preserve the
arrays across restarts. If no free label remains, return the
expanded permanent solution. During an epoch check the ordinary
distance comparison, the frozen record divergences, second moment
charge and motion counts before relying on any old data. Expire
on the first violated cap. Preserve all permanent data, earlier
flag records and the incumbent across expiration.
\item If a birth is needed, freeze the ordinary law, labels,
order, length bands, potential windows, path menus, predictor
records and watches. Initialize $G$ to one. Use the subdivision,
representatives and reservations of Section~\ref{sec:p2-birth}.
Read all prescribed endpoint, original and provisional component
width measurements at a depth before choosing winners.
Include fair atom unions and complements, and
on an independent sample of rate $1/k$ the entire quotient chains
and their negative sets. In a size band of $m$ disjoint original
slabs sample with replacement
$\lceil m\log^2(2n)/k^{a_0}\rceil$ times and solve, retaining
the actual output readings. Make the median, calibration and
improvement-count checks virtually. Complete the birth work in
its starting contexts, then resume ordinary checks.
\item Check $1-z_G\le D$ before any conditional use and before
starting any observation batch within the epoch, even with
unchanged flag. On failure expire immediately. Apply the cover,
floor, graph and support rules to stability, appending each
flag version and checking the cap after every removal. At a live
check with all labels fixed on $G$ return the expanded solution.
Restore centers, exposures, fields and prefixes. Process pending
repairs, all intervening passage rows and reservations before
the next row, substitutions and new insertions. For each changed
context measure the candidate profiles, run the preparation
pilots, select the trials and post $B$ and the renewed bank
caps. Expire on a geometry cap before use.
After each bounded batch update the incumbent and return to the
first check. Pay even for an installation invalidated immediately.
\item Perform unfinished original sampling passes in predecessor
order, resolving unrelated tasks by the fixed list order.
Start at initial cost $c=0$, then increase by at most $0.000001s$
through one, using $j=c$ on the whole eligible domain
$b+c\ge0.000004s$. An initial miss advances to the next cost.
For $c<c_*$ start with rank $2+0.000038s+c$ and on a hit
enter secondary level $E=c_*$ with the same $j$. For
$c_*\le c<1$ start at $E=c$. At conditional secondary rank
$H_s-E+j$ advance $E$ on a hit and advance both $E,j$ by
the same step on a miss. Use steps at most $0.000001s$ ending
at $E=1$. Enter the positive ranks at $H_s-1+j$ from this
path or at $h_{\rm birth},j=1$ from cost one. Extend the last
position band through $h_{\rm birth}$ with its logarithmic
factor, counting virtual predecessors for positions only.
Descend on hits to $f_0+j$ by at most $\delta$, with the
finish and sampling priority above. The full first unconditional
step gives $h=2+1.012268s+5t$. The stationary estimates and
moving discards apply on both full ranges, including
$2+1.012268s$. Indeed above $h+b=2+0.00003s$ the largest
neighborhood power is $2+0.0000288s-b<h$. Below it when
$u=h-j>1+0.00001s$ the active sectors and remaining population
per sector have product power
$1+0.000008s+j+u-1-0.00001s=h-0.000002s$ by
Lemma~\ref{lem:p2-sampling}. Only moving training requires
both $h+b\le2+0.00003s$ and $u\le1+0.00001s$.
A positive miss supplies its order. On final hits use the last
missed conditional secondary, otherwise the preceding eligible
initial nonhit, and whole atoms at first eligibility.
Solve final hits with thinning exponent $j=0$. Section~\ref{sec:p2-ranks} specifies
the individual scores and pruning.
\item Freeze $\Theta$ with all original thresholds and the
registered arrays for the gain test. At a decision use all
admissible positive-cost experiments
on the current data, including each single probe, each combined
path probe, and each stopped continuation with its own first
reading. An admissible experiment uses only the fixed observation
lists and the polynomial query, decision and coin bounds below.
Evaluate its entire bounded transcript law at the start, holding
the flag and records fixed. If a profitable experiment exists,
run one and resume the first check. At the first common visit
with none, impose the pending rank exclusions of
Lemma~\ref{lem:p2-ranks} on their saved larger events. These
are removals from $G$ computed on prior rows. Keep them for the
epoch and return through the checks after every change.
\item At a live decision with no gain return the incumbent if
$\Prb(\Theta=0\mid G)>19/20$. Otherwise process the preliminary
and replay tasks of Sections~\ref{sec:p2-prelim-pass}
and~\ref{sec:p2-replay}. The induction variable $\ell$ bounds
$\Lambda$ by $k^\ell$ at this visit. Start at $22$, treating
all ordinary positive ranks at one level before decreasing
$\ell$ by $0.000001s$ to $0.000001s$, shortening the penultimate
step if needed. After an observation start the induction again
at $22$ with the completed predicates available. This induction
uses no queries except at the following unfinished tasks.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Each original rank and level has a separate preliminary
record and a permanent switch, initially unset. For $p\le q_0$
use the $p$ start directly, bypassing the switch and ratio
test. The rest of this step applies to $q_0<p\le p_0$.
Complete the preliminary auxiliary path sample, incumbent
updates and live checks before the first branch decision.
Use the pre-sample incumbent for
local lowering and the updated one for exceptions. Keep this
preparation across retries. At every live use first check the
switch. If set, keep the frozen top order on unmarked members
and use only the $q_0$ start on the marked predicate, regardless
of later ratios. Otherwise recompute
\[
 B_{\rm trim}=B_{\rm sl}+k^{-\epsilon}T_{\rm end}
\]
with the current incumbent and the same coefficients as in
$\Theta$. At zero scale use the zero convention. On positive
scale allow the $p$ start only while
$B_{\rm trim}/\Theta<k^{-r}$, using the sufficient lower
grid boundary. Recheck this premise before using any saved
part of that chain, including its sorting and floor estimates,
even at zero original score or below the replay cutoff.
A change of the denominator can destroy the saving.

When the check fails, suspend the $p$ chain. Mark the remaining
grouped members whose top score reaches the current threshold
$B_{\rm trim}k^{H+\ell}$. Check the expected count bound
$k^K$ immediately before sampling. Sample marks at rate $k^{-q_0}$
and solve up to the cap below. On the first completion set the
switch permanently for this rank and level in this epoch, saving
the top order, mark predicate and threshold. The frozen trimmed
sum is at most the current one at all later uses because the
width lists are fixed and endpoint excesses increase as the
incumbent falls. Thus its bound by the current $\Theta$ persists.
\item Index replay slots by original rank, induction level,
start ($p$ or $q_0$), dyadic band $[\lambda,2\lambda)$ of
$R/\Theta$ and step in that chain. Give each start its own
auxiliary samples, incumbent snapshots, dependent predicates,
terminal tasks and retry counters. The original threshold
bands run from $k^{C-p-0.00002s}$ through $Pk^{20}$. Zero
thresholds and smaller ratios skip only the score replay,
after the preceding sorting decision. Use $q$ here for the solve
allowance, independently of the center vector. While $q>j$
put
\[
 m=q+m_0,\quad T=C+\ell-q-0.000005s,\quad
 q'=\max(j,q-0.000015s).
\]
Define the score on the entire incoming list as the minimum
of the original and fresh grouped scores. Take the fresh
auxiliary sample of rate $k^{-j}$ and update the incumbent.
Store this preparation in its slot. Restore the live checks
and recheck the branch and band before using it for marking.
Resume a prepared slot only under its own start and band.
Use the order attaining the smaller score, marking when it
reaches $Rk^T/\lambda$, with multiplier rounded up within
a factor two. Check the expected count bound $k^m$, sample
marks at rate $k^{-q'}$ and solve up to the cap. Pass the
marked list on with $q=q'$ only after completion.
\item At $q=j>0$ install the previous-miss exclusions, including
auxiliary exceptions, at the first common unprofitable visit.
At $q=j=0$ solve the certified final list. Never lower $j$
in this loop. Keep each predecessor predicate frozen.
\end{enumerate}
The count tests use ordinary posterior expectations computed
on the virtual lists. The lower tests of
Lemmas~\ref{lem:p2-prelim-pass} and~\ref{lem:p2-replay}
exclude a violated bound under the current no-gain and induction
premises. If a profitable test intervenes, execute it first.
\end{enumerate}

A completed pass stores its starting comparison data and its
resulting predicate. On an interruption retain the readings,
incumbent, permanent exclusions and completed slots. Discard
every unfinished proposal whose premises changed. Return to
the first live check, then restart at $22$ on reaching no gain.
Recompute the branch and band before reusing a prefix, resuming
only the matching chain. Before the switch a suspended $p$ prefix
can be used again if the small test passes anew. After the switch
it is never consulted. In particular, on overflow of the
$\lceil k^{f_1}\rceil$ solve cap discard the attempt including
its threshold, leaving the switch unchanged. Retest both the
branch and expected count before any fresh attempt. Only a
completion freezes a new predicate. Treat each fresh attempt as
a batch. Virtual sampling checks concern a bounded completion
from its starting history, ignoring subsequent interruptions.
For a count guarantee needed only on completion charge the joint
event of completion and violation. Conditioning on completion
itself could bias the sample.

\paragraph{Stops and finite implementation.}
A watch stores its starting data and ends on the first violation
or earlier at expiration. The following caps are tested on the
proposed new entries, before use.
\begin{itemize}[leftmargin=*]
\item Expire on the ordinary distance test, or when
$|p_i^\mu-p_i^0/n|>\xi\min(p_i^0/n,1-p_i^0/n)$.
Use the second moment stop of Lemma~\ref{lem:p2-potentials}.
For each frozen ordinary graph at radius $u$ expire at divergence
above $uk^{0.000001s}$ from its birth law. Use the corresponding
averaged divergence divided by $rS$ for the joint law of
independent seeds and sampled endpoint records, with cutoff
$k^{0.000001s}$. Use the unscaled average, allowing the
factor $L$ of Lemma~\ref{lem:p2-potentials} in counting stops.
\item At each coefficient $r$ of Section~\ref{sec:p2-birth}
expire on exceeding $K_r$ ordinary support entries, propagating
larger coefficients down. Reserve constant fractions for
separate ordinary lists when taking unions. At the final
auxiliary level of Section~\ref{sec:p2-density} use the combined
cap $k^{e+0.000012s}$, half each for the preceding ordinary
support and the witness-loss entries. Apply all caps to the
proposed union, including the first excess.
\item Within every padded sector apply local overflow at $K_r$
also to passive copies, counting both ordinary and rejected
entries and all propagations before a contact, extension or
installation. Use $\lfloor K_r\rfloor$, allowing no entry if
$K_r<1$. Overflow activates a passive sector permanently or
refreshes an active one. Take a fresh active snapshot, clear
the local lists and rebuild affected copies before use.
Cap active snapshots, including first activations, at
$\lceil k^{1+0.000008s}\rceil$. Count entries to the cover,
crossing partners, conditional class changes and local restarts
at the same power, with separate counters. Use
$\lceil k^{1.6}\rceil$ for width failures.
\item Cap global memberships and auxiliary activations at power
$2+0.0304s+\delta_0$ before subdivision. Count full repairs
at power $1+0.000018s$, individual changes at $P k^{P_e}$
and passage installations at their padded row counts in
Lemma~\ref{lem:p2-passage}. Include unsuccessful insertions
and both increments of a refinement. Use the separate severe
repair copy and count a shared installation once.
At precision $k^{-y}$ the intersection, ordinary second-list
and cover caps for Section~\ref{sec:p2-tournament} have powers
$x+y+20t+0.0001s$, $2y+0.0001s$ and $x+20t+0.0001s$.
\item Use at most $\lceil C_3\log(2n)\rceil$ attempts per
retry slot for a fixed sufficiently large $C_3$, declaring
failure on exhaustion. A retry spends a slot attempt only
when its checked batch starts. Such a batch runs to completion
or overflow unless the process stops. Switching between
completed prefixes consumes no attempts. The two possible
starts at most double the replay slots since a switch is
permanent and there is no branching at later steps. The grids
have bounded length for fixed $s$ apart from logarithmic bands
and depths. A completed slot is never executed anew in the
epoch. A change of history cancels proposed work, with the
cost of every started attempt charged. Empty visits advance to
the next slot or decision.
\end{itemize}
Stop with default answer when posted charges reach $H_{\rm hor}$
or before an actual query would exceed it. For accounting alone
complete the current batch and make no further start. Thus every
started batch has its stated law even at the cutoff. A cutoff
requires completed charges at least $H_{\rm hor}$.

These rules give a deterministic polynomial horizon on the number
of observations. Indeed there are at most $H_{\rm hor}+1$ paid
starts. Each list is bounded by its number of labels or its
insertion cap, local lists are cleared only at counted restarts,
and a fixed exclusion is applied once per slot. The cover loop
was bounded above. Within a batch the original domains have
polynomial size, recursive chains have a linear number of nodes,
and the bounded probe repetitions and cut iterations of
Sections~\ref{sec:cuts}--\ref{sec:closing} use polynomially many
calls and ratio coins. Impose their displayed maxima, aborting
on a violated guard. A vector of all supported signs is one
observation. Posterior computation and maximization over a
finite list of policies require no oracle access. Thus the
bounds on queries, coins and decisions can be fixed before
choosing a prior. Complete all permanent registrations first.
At a start with positive history probability,
enumerate the bounded policies with their independent choices
fixed and evaluate their gains by summing over prior rows and
transcripts. A randomized proposal with its independent choices
recorded averages these gains and costs. This constructs the
policy from the root without assuming successful future actions.

In particular a full probe of cost $Pk^{a_0}$ at a visit without
gain satisfies
\[
       \E J\le Pk^{J_c-C}\le Lk^{-d_0}.
\]
This mean includes every registered array and dominates the
ordinary estimate. The matrix domination uses the realized
charge, with $\Prb(J>\tau)\le\E J/\tau$ at a cutoff $\tau>0$.
A stopped continuation costs its first reading plus the expected
cost on the event of continuation. All these inequalities concern
the starting records.

\begin{lemma}[No gain]\label{lem:p2-no-gain}
At any live no-gain check of the decision rule, with the required
passes and exclusions installed, one has
$\Prb(\Theta=0\mid G)>19/20$.
\end{lemma}

The proof in Section~\ref{sec:closing} proceeds at a fixed visit.
When it requires an uncompleted pass the process performs that
pass and reenters the checks. Thus the lemma applies at the
decision with no pending work. In the other case
$\Nav{\Theta}\ge1/20$, which is the premise of the contradiction
there. In particular a pass prescribed by that argument takes
priority over declaring a failure for lack of gain.

\begin{lemma}[Stopped accounting]\label{lem:p2-stop-ledger}
With the local estimates of Sections~\ref{sec:geometry}--\ref{sec:closing},
the stopped process satisfies
\[
 \mathcal B\le P k^{x+2t}N/n,\qquad
 N\le L(n\rho^3+\mathcal B/D).
\]
Consequently $N\le Ln\rho^3$ and $\mathcal B\le k^{x+6t}$.
Assuming Lemma~\ref{lem:p2-no-gain}, its prior success probability
is at least $4/5$ for all sufficiently large $n$.
\end{lemma}

\begin{proof}
We first bound the cost of the flag updates. Fix a slot at its
first common unprofitable visit. For each eligible slab consider
the combined unthinned probe that checks the entire local path,
including scores, predecessor events and prescribed ties, and
solves on the certified selection. Use the same probe to identify
a success and to observe its posterior. For a solve allowance
$p$ the total path cost before the selected solves is at most
$Pk^{C-1+j+5t}$. Indeed each initial test at $c\le j$ costs
$Pk^c$ per original position on a domain of size at most
$Pn\rho^5/k$. On a conditional secondary step the incoming
power is at most $H_s-E+j+\delta$ by the inheritance argument.
Multiplication by $k^E$ fits since $H_s+\delta<C-1$.
At unconditional entrance $j=1$ the entire domain at cost $Pk$
per member costs $Pk^{C+5t}$. Use the smaller of the carried
count and any newly certified tail, never a nominal truncation
at $C-1$. The additional positive and replay work uses
Lemmas~\ref{lem:p2-sampling} and~\ref{lem:p2-replay} with
the same original domain. Earlier tests have no larger $j$.

For the selected solves the count is at most $Pk^{p+f_0}$.
This is the certified outgoing hit count with $p=p_{\mathrm{out}}$,
the incoming bound $Pk^{h+\delta}$ on a tested positive miss
with $p=h-f_0+\delta$, or the completed count with $p=q$ on
replay. At the finish it is $Pk^{j+f_0}$ on the final hits.
Multiplying costs by $k/n$ gives
\[
 \sum_\sigma\E J_\sigma
 \le P(k^{j+5t}+k^{p+f_0+J_c-C})
 \le P(k^{j+5t}+k^{p-0.00027s})\le Pk^{p+5t}.
\]
In contrast, for the observed improving selection indicator
$I_\sigma$ we have $\sum_\sigma\E I_\sigma\le Pk^p$ by the
incoming or completion tail, up to fresh solver errors.
In particular $p=j$ does not remove the $5t$ in the information
bound. In using these
statements impose the cost guards also on failed branches.
For each fixed starting table, replacing a true hit by the
observed hit in a probability upper bound costs at most the
pointwise probability of a failed solve. In particular the
posterior on the observed success event is the one in the
combined experiment. Conditioning on a correct solver before
applying the information inequality would lose this property.

For clarity, the following is how the local exclusion estimates
enter the sum. For a test of a violation with conditional bound
$P k^\alpha(1+J_\sigma)/n$ on the observed hit, sum
$\E[I_\sigma(1+J_\sigma)]\le\E I_\sigma+\E J_\sigma$.
For a weighted test use the conditional mean of its clipped
statistic instead, since exceeding one in the sum of the
unclipped terms forces the sum of the terms clipped at one to
be at least one. This charges the additive divergence once per
combined probe. The cases are as follows.
\begin{itemize}[leftmargin=*]
\item At first eligibility with $c>0$, $b+c\le0.000005s$.
The whole split costs $Pk\rho^6v_s(1+J_\sigma)$ by the
ordinary signed record. Since $nv_s\le Pk^b$, the summed
cost at $p=c$ is at most $Pk^{1+b+c+11t}/n\le
Pk^{1+0.000005s+11t}/n$. At zero all final hits are solved.
\item For a previous miss let $j_-$ be its thinning power.
The last missed secondary or preceding eligible initial
nonhit satisfies $j\le j_-+0.000001s$, since later hits
do not increase $j$. For a statistic clipped at one on the
whole predecessor pattern the additive term of
Lemma~\ref{lem:p2-ranks} is
$Pk^{1-j_-+0.000002s}(1+J_\sigma)/n$.
Summing therefore costs power at most $1+0.000003s+5t$
after extracting $1/n$. Clipping a packet sum at its
allowance before this transfer and undoing the division on
the passing event charges this term once, independently of
packet size. The parent and last pruning tests cost at most
$1-j_-+0.0000045s$ before restoration. The final star has
at most $k$ edges of diameter power $0.0000045s-c$ on
primary and $0.0000045s-E$ on secondary, where $c=j_-$
or $E\ge j_-$ respectively. Thus these and the successor
tests cost at most $1+0.0000055s+5t$ after restoration.
For the primary weighted test the birth term has power at most
$(2/3-0.010s)+(1/3-0.014s)+0.000001s+0.010s$
after restoring the actual improvement count. For the extra
secondary margin test the corresponding birth power is at most
$1-g+0.000003s+0.06<1$. Both use the clipped additive bound
above. The tests precede the choice of analytical anchors.
\item On the terminal replay list the combined information
allowance is $Pk^{j+5t}$ since $q'=j$ and
$q'+f_0-d_0<q'$. The actual improving count remains $Pk^j$.
The previous miss has parameter at least $j-0.000001s$,
or this is first eligibility. The same next-step estimates
apply, including auxiliary exceptions.
At $j=0$ the terminal sample solves all. The original watches
on the larger events cover the intervening time.
\end{itemize}
All these are one-time removals for fixed predicates. In
particular there is no charge for a split on every improving
slab. There are only $P$ slots per epoch. As
$1+0.0000055s+11t<x$, their total expected exclusion from birth
is at most $Pk^{x+2t}/n$, including negligible errors. This
uses the tower property at each actual installation, even on
the final one. The additional conditional floor and support
costs were $o(\delta_e)$. Absorb their uniform coefficient on
the left and sum over starts to prove the first inequality.

\paragraph{Pressure with the original domain.}
On a uniform domain of size $M'\le Pk^{C-1+5t}$, suppose
the remaining reaching count after exclusions is at least
$k^h/P$ in expectation at the fixed start. The success
probability is at least $k^h/(PM')$. Dividing the mean path
information $Pk^{j+5t}/M'$ by this probability costs at most
$Pk^{j-h+5t}$ per success.
For the more conservative bound $Pk^{1+j-h+5t}$ used on
primary and secondary tests, the primary exponent is
$-1-0.000038s+5t<-g$. On secondary it is $1-H_s+E+5t$,
at most
\[
 -\min(g,1+0.015s-E)-(0.000245s+\delta_0-5t).
\]
The continuation costs power $J_c-C<-d_0<-g$. Initial
improvements have power $a_0$ below either initial rank.
Conditional tests have improvement power at most $h+\delta-f_0$
by inheritance, so these deletions are negligible before taking
a fresh sample. On the path-free alternative the power
$1-H_e-j+5t$ for $j>0.67$ is below $-g$.
For positive tests $j-h+5t\le-f_0+5t<-g$, and at
$h>2+0.0008s$ it is below $-d_0$. At preliminary and replay
count powers $K$ and $m=q+m_0$, use respectively
$1-K+5t<-d_0$ and $j-m+5t\le-m_0+5t<-g$.
In particular $M'D/k^m\le Pk^{x+15t-1-m}=o(1)$.
The same estimate holds with $K$ replacing $m$.
For the secondary packet calculation with $t'=1-E$,
$\pi=1/2$ through $E=0.4$ and
$\pi=(t'+0.00001s)/2$ thereafter, we still have
$1+0.00002s+\pi+5t<H_s-1+t'$ by $t'\ge0.6$ in the
first case and $t'\ge0$ in the second. On the raised floor
$p+b+\pi\le0.9$ in the first case and at most
$1-0.014985s$ in the second, so
$2+0.00007s+p+b+\pi+5t<C$. The separate $b>0.61$
long-layer bound $2.9+10t+5t<C$ also suffices.
Thus these uses charge the domain loss only on the path term.

\paragraph{Counting first crossings.}
We give the accounting before substituting a bound for
$\mathcal B$. To use local counts stated with the final
rejection bound, set
\[
             F_{\rm rej}=1+\frac{\mathcal B}{nD}.
\]
In each first-crossing count a term from rejected mass is linear
in $\mathcal B$ by \eqref{framework:discard}. Thus an upper
bound obtained there with $\mathcal B$ replaced by
$k^{x+10t}=nD$ is valid here with multiplier $F_{\rm rej}$.
This assertion concerns the sum of insertion counts before
multiplication by deterministic per-entry work. For a sum
$A_1+A_2\mathcal B$ with nonnegative coefficients it is just
$A_1+A_2\mathcal B\le(A_1+A_2nD)F_{\rm rej}$.
We detail the stopping arguments to justify this use.

Ordinary mergers account for at most $n$ expirations. For a
relative or endpoint failure the movement estimate from birth
requires $J_{\rm ord}\ge c\xi^2$ on the stopped interval,
using the appropriate bit for an endpoint. All positive
birth distances exceed $n^{-3}$. Thus these stops cost
$Pn/\xi^2$. Frozen graph divergence and determinant stops
cost $Ln$ by Lemma~\ref{lem:p2-potentials}, allowing the
subpower normalization of the additional lists. At scale $r$
a selected ordinary pair has changed its contrast by at least
$\xi r v^0_{ij}$. At the dyadic just above $v^0_{ij}$ use
the per-label clock of Section~\ref{sec:zhu-imports} at
tolerance $\xi r/4$. The birth visit witnesses the distance,
so at least one endpoint ticked. The selected pairs form a
matching per level per epoch, so no tick is used twice at that
level. Against a repeated bit stop the real label at first
selection or epoch end. For $y$ its ordinary distance to the bit,
the tangent deficit of $-\log(y+n^{-3})$ is
$v-1-\log v$ with $v=(y'+n^{-3})/(y+n^{-3})$.
A relative change of $\xi r$ from the birth floor gives
$|v-1|\ge\xi r/2$, costing $\Omega((\xi r)^2)$ by integration
near one and monotonicity farther away. The expected deficits
telescope to $O(\log(2n))$ per original label. Thus propagated
counts are $Ln/(\xi r)^2$ by the geometric sum over larger
levels. Dividing by $K_r$ and summing dyadics costs $Ln\rho^3$
expirations, also when a single insertion exceeds the cap.

For the auxiliary grid write $h_f=e/2+0.000005s$ and $h_-$
for the preceding index. Regardless of the shortened last step,
\[
 K_{k^{-h_-}}=k^{2h_--t}\le k^{e+0.000010s-t}
                <\tfrac12 k^{e+0.000012s}.
\]
Use this propagated support in the union, retaining its own
ordinary cap. The witness-loss count of
Lemma~\ref{lem:p2-density} is at most $Ln k^e$ by the registered
pair budget. Dividing by its half-cap costs $Ln k^{-0.000012s}$
expirations, including the first excess. The ordinary entries
at these levels cost at most $Ln k^{2h_f+2t}$ before division.
The combined power $e+0.000012s\le2+0.013327s<2+0.015s$
on the product and scalar lists also fits the replacement
budget. On the finer clipping lists use
$e\le2-0.000178s+0.015s-\delta_0$ with the same conclusion.
Neither the last coefficient nor the exterior chain changes.
The terminal union still contains the preceding support, and
its exterior excludes every lost-witness entry. Thus successive
exterior witnesses pass the earlier test and the last exterior
retains the required witness count.

For dense witnesses stop an ordered pair at the first match
of its designated endpoint or epoch end. The expected Huber
deficit from birth equals the expected change of $\phi_b$,
since the linear part averages to zero. The unused remainder
to epoch end has nonnegative expected increment by convexity.
Thus each ordered pair pays $O(1)$ per radius over all epochs.
With $m'$ witnesses and displacement $v\le b$ this gives
$O(n^2 b/(m'v^2))$ matches by the curvature calculation.
For larger displacement replace $v^2/b$ by $v$.

For pattern stops, at a fixed dyadic $u$ take disjoint slabs
of one color and depth, with pattern consisting of signed
differences through radius $u$. At most $Pnu$ patterns are
nonzero on each birth world, by choosing a disagreeing edge
per such slab. From the signed record output each nonzero
slab and its pattern with probability $1/(Pnu)$, and a dummy
otherwise. If $Pnu<1$ no nonzero pattern is possible.
Data processing, dropping the dummy term, bounds the sum over
nonzero coordinates of $a'\log(a'/a)-a'+a$ by $Pnu$ times
the record divergence, for old and new masses $a,a'$.
Sum first over active watches at each observation. Each coordinate
then telescopes in expectation to its own stopping time by
tangency of $a\log a$. The deficit dominates
$(\sqrt{a'}-\sqrt a)^2$. A spanning forest of the eligible
edges shows the birth nonzero probability is at most
$(\lfloor k\rfloor-1)u$. When this is at most $1/2$ the
squared change of the square root at zero is bounded by a
constant times the sum on the other coordinates, by factoring
the difference of the nonzero masses. For tests vanishing on
the zero pattern only the latter coordinates are needed.
Rejected nonzero patterns cost $Pnu\mathcal B$ by expanding
at their separate stops and using ultimate rejection. This
is the stopped form of the pattern estimates in
Lemma~\ref{lem:p2-birth-res}.

For the cover and crossing lists the preceding construction
costs $Pn\mathcal B$ entries, as does the version retiring at
twice the insertion radius, since its first retirement
probability is at most $1/2$. For sector restarts the routed
matching count of Lemma~\ref{lem:p2-centers} is
$Ln(1+\mathcal B)\rho^4/r^2$ before division by $K_r$.
Indeed the ordinary and rejected clock increments are subtracted
on links comparable to birth, and on shorter links the maintained
matching routes through at most one additional same-side edge.
A matching partner can be used at most twice per routing level
in a snapshot, with bounded sector overlap. For passive
copies the propagated ordinary and rejection counts at $r$
are at most $Ln/(\xi r)^2$ and $Pn\mathcal B/(\xi r)$,
respectively. The latter uses the disjoint rejected matching
in each birth band and the separate bit lists. Both fit the
same routed bound since $r\le8$. Charge a passive overflow
to the entries of its proposed union, including the first
excess. Each source label lies in only a bounded number of
padded sectors at a fixed spacing by the fixed support radius
in units of that spacing. The sector never becomes passive
again. Active overflows consume disjoint insertion intervals
between clearings. Hence division by the real $K_r$ gives
$Ln(1+\mathcal B)\rho^5$ snapshots even at subunit caps.

For a local contact a supplying coordinate is capped at a
constant times the sector cap $K$, or $R_0$ for the second
spacing, so its period is at most $PK$ or $PR_0$ by the
pre-fold separation. These are $o(V)$ and $o(V')$ respectively
in the notation of Lemma~\ref{lem:p2-centers}. Only boundedly
many padded sectors meet the enlargement. At one coefficient
the deep moving anchors are distinct members of the supplying
supports. Counting colors, bundles and levels with their
logarithmic multiplicities gives at most $PK_r$ movers, hence
factor $Pr\sqrt{K_r}=P/\sqrt\rho$. A global ordinary support
has its own cap before copying. Since
$x+15t<1+0.000008s$, the snapshot cap costs at most
$LnF_{\rm rej}$ expirations. No additional snapshot cutoff
is used.

For the intersection lists of Section~\ref{sec:p2-tournament}
weight each product of two part laws by the intersection size.
To bound the real marginal degree at each vertex by $P$, note that
on a uniform part $I$, $\sum_J|I\cap J|\le P|I|$, and a
fixed-bit part sends no mass to a real vertex. At birth radius
$u$ the endpoints of a maximal disagreeing matching cover the
disagreeing edges. Thus their total weight is $Pnu$ by the
birth and bit bounds. Dividing the stopped rejection sum by
$\xi k^{-y}u$ gives $Pn\mathcal B k^y/\xi$ entries. Together
with the ordinary and cover counts this costs $LnF_{\rm rej}$
expirations at the three stated caps. This calculation uses the
whole fixed list, so selection of the winners is immaterial.

For the remaining geometry counters the local insertion estimates
of Lemmas~\ref{lem:p2-birth-res}--\ref{lem:p2-passage} give the
following divisions. Extract $LnF_{\rm rej}$ from expected
counts. The two pattern classes, relative stops and rejected
patterns for width have powers at most
$1+0.50001+0.00001$, $1.20$ and $x+0.50001+10t$, all below
$1.6$. For full repairs the endpoint count at level $z$ has
power $1+0.000003s+2z$. Divide by
$\max(1,k^{2z-0.000006s})$ to get power at most $1+0.000009s$.
Severity contributes at most $x+10t+0.000003s$ by the disjoint
matching charge. The enlarged neighborhoods fit $1+0.000018s$.
The two membership powers away from the cutoff are
\[
\begin{split}
 &2+0.00002s+C-(1+0.0000108s)+0.00002s
       -\min(A+1-0.020s,2-0.010s),\\
 &C-\min(1+0.006s,0.015s+1-0.025s).
\end{split}
\]
They are $2+1.0222992s$ and $2+1.02227s$, respectively,
below $2+0.0304s+\delta_0$. Half the latter cap power, the
plateau powers $2+0.02202s+\delta_0-A$, $1+0.0145s+\delta_0$
and the site power $C-S_{\rm site}$ are at most $P_e$.
Keep the logarithmic factor on the last equality. For passage
rows the initial count has power
$x+\min(0.5+0.0000001s,b+0.0000001s)+0.0000001s$
and subsequent counts at row $c$ have power $1+c+0.0001s$.
The first is below $1.5+0.001s$ and, on direct entry to a lower
row, $b\le c+0.001s$ gives the bound $1+c+0.0011s$.
The subsequent counts fit the latter bound as well. All these
divisions charge the first excess, including proposals later
discarded. Thus together the additional expirations cost
$LnF_{\rm rej}$.

Finally an expiration due to rejection has posterior lost mass
greater than $D$ at its stop. The expected sum of terminal lost
masses is $\mathcal B$ by conditioning at the stops. Adding the
initial birth and all restart causes proves
\[
 N\le L(n\rho^3+\mathcal B/D).
\]
Substitution gives a coefficient of $N$ at most
$LP k^{x+2t}/(nD)=LP\rho^{-8}=o(1)$. Hence
$N\le Ln\rho^3$ and
$\mathcal B\le LP k^{x+5t}\le k^{x+6t}$ for large $n$.
In particular $F_{\rm rej}\le 1+\rho^{-4}$.

\paragraph{Query costs.}
By Lemma~\ref{lem:p2-birth-res} the initial partition and
lattice cost $P(1/w+n/k+n\rho^5/k)$. The additional winner
lists, grid exposures and density subdivisions have powers
\[
 C-1-0.000005s,\quad C-1-0.00001s,\quad
 2+0.000036s,\quad C+1+0.00001405s-(2+0.0000142s).
\]
The last divides total padded membership at each depth by
the split population, leaving $0.00000015s$ before the bin
loss $0.0000001s$. All four additional powers fit $C-1$.
Fair probes and the separate clipped lists cost $P$ per
original position, hence $Pk^{C-1+5t}$ in total. The extra
chains have expected cost $Pn/k$ by disjointness of the
underlying labels. In a size band of sizes in $[l,2l)$ the initial
minimum sample costs $P(1+m/k^{a_0})l^{a_0}$, where $m$ is
its cardinality. Sum using $\sum ml\le n$ per depth and
$l^{a_0-1}\le k^{a_0-1}$. The ceiling term costs $Pk^{a_0}$
over the bands, also below $n/k$. The probability of missing
the lowest $\lceil k^{a_0}\rceil$ when present is at most
$\exp(-\log^2(2n))$, proving the asserted $N_0$ tail.
The thinned paths cost $Pk^{C-1+5t}$ in expectation by
multiplying the unthinned bound by $O(k^{-j})$. For a rounded
permutation fraction the extra expected cost is at most the
maximum single path cost since the excess inclusion probability
is at most the reciprocal of the domain size. This costs at most
$Pk^{a_0}$ by the local score bounds. The hit solves cost at
most $Pk^{f_0+a_0}$ after thinning, or $Pk^{f_0+\delta+a_0}$
when charged on a predecessor. Both fit $n/k$. The capped
attempts use $f_1<f_0$. All slots and retries together thus
fit the birth allowance $Ln\rho^5/k$.

The cost for $B$ is that of installing the profiles and
selected trials of Section~\ref{sec:p2-comparisons}. Each
exact piece or strip uses four readings with its own exterior.
There are $P$ strips per support breakpoint by the geometric
shell subdivision. On a stopped tree count the union of paths
for all $O(1/\tau)$ pieces before drawing a piece. At length
$l$ each of $N$ exceptional labels is near a boundary with
probability at most $Pl/R$ under the initial offset law.
Counting all cells or the children of nonstopped parents
therefore gives expected work $P\min(1+R/l,1+Nl/R)$ per
depth, plus $P$ per plateau, including $P$ readings per
visited node. Reject above sixteen times the summed public
bound. As in Section~\ref{sec:p2-comparisons}, the work,
mass and excess cost tests together leave probability at
least $1-1/16-1/2-1/4$ apart from pilot errors. This uses
the work estimate before selection by mass.
For a support-only change start again at
the changed support runs and their incident boundaries, using
the fixed exterior prefixes only where their sets agree.
Charge new and invalidated contexts, including intersected
ties, to the corresponding rebuild. Omitted entries use
stored width bounds, and both error allowances are scalar
multiples of the same sum. Selecting a piece, recomputing
that sum and changing the incumbent require no perturbed
prefix sweep. Count rejected trials as well as selected ones.
Use the renewal bounds of Lemmas~\ref{lem:p2-bank-sampler}
and~\ref{lem:p2-ramps} for the local banks and the window
preparation bounds of Section~\ref{sec:p2-comparisons} in
the following products. These costs precede activation and
receive no activation discount.

For repairs extract $Ln$ from total expected work. A full change
uses the two site ends and lattice interior of
Lemma~\ref{lem:p2-ramps}. Its power is at most
$1+0.000018s+P_e<C-1$, including the smaller coarse copy
$1+0.000018s+1+0.0141s$. Individual changes use the short
lattice at power $1+0.000015s$ each, so their power is
$P_e+1+0.000015s<C-1$. This includes the $Pk$ prefix and
renewal cost per transient. For a period $h\ge\zeta$ on an
interval of length $I$, there are $O(1+I/h)$ cells with
$O(1+h/\zeta)$ sites per cell. The short rebuild uses the
interior and the two occupied ends, with the finer periods
bounded by the site count. For refined copies the two outside
powers at the copy boundary and the bound below it are
\[
\begin{aligned}
 &1+0.00001s+0.02902s+(2+0.000015s-0.02899s)/2,\\
 &1.5+0.00003s+(2+0.000015s-(1-0.02901s))/2,\\
 &1+c+0.0001s+(2+0.000016s-c)/2\qquad(c\le0.02901s).
\end{aligned}
\]
These are at most $2+0.01462s$ since the last expression
increases with $c$. Inside, for row count power $N_c$ and packet
power $2w_c=N_c-1-0.015s$, the bounds are
$N_c+1-2w_c=2+0.015s$ and $1+0.01519s+1+0.000015s$.
All fit $2+0.01521s<C-1$. The product and scalar entries of
Lemma~\ref{lem:p2-density} cost power at most $2+0.015s$
on their failed or successful lists. Even with $0.00002s$
for replacement and rounding this is below $C-1$.
The aggregate maintenance cost is consequently at most
$Ln^2\rho^8/k$ after multiplying the birth allowance by $N$.

The started profitable batches form disjoint intervals. By
conditioning at each start and completing the last batch their
expected charge is at most
\[
 \frac nk P(n+\mathcal B/D)\le Pn^2/k.
\]
Markov's inequality gives cutoff probability
$O((L+P)\rho^{-8})=o(1)$.

\paragraph{Failure probabilities.}
For preliminary sampling the expected number of marked solves
is at most $Pk^{K-q_0}$ by Lemma~\ref{lem:p2-prelim-pass}.
For replay with current count power $m=q+m_0$ it is at most
$Pk^{m-q'}$ by Lemma~\ref{lem:p2-replay}.
Here $K-q_0=1/3-0.025s$ and
$m-q'\le m_0+0.000015s=f_1-0.000025s$.
Markov thus bounds overflow at each verified start by
$Pk^{-0.000025s}$. By successive conditioning the chance of
reaching the retry cap with every attempt overflowing is smaller
than any fixed inverse polynomial. On a list larger than
$Pk^{q'+f_0}$ the binomial lower tail for at most
$\lceil k^{f_1}\rceil$ sampled members is exponentially small
in $k^{f_0}$, since $f_1<f_0$. The earlier minimum-sample
argument bounds missed improvements. Both are unconditional
bounds at the start, with $q_0$ substituted for $q'$ on the
preliminary pass.

Charge calibration errors, sampling tails and local solver
failures conditionally at their fresh starts, including interrupted
attempts. For $n^b$ possible starts and normalized amplification
at most $n^a$ take all adjustable tail exponents above $a+b+100$.
Sum conditional biases only on successful calibrations. A reused
calibration supplies no independence for a selected fresh draw.
The union of these failures, the permanent identification errors,
the birth support stops and the cutoff has probability $o(1)$.
At a return relying on $G$, sum over the disjoint return histories
$h$ the quantities $\Prb(h)\Prb(G^c\mid h)\le D\Prb(h)$.
This costs at most $D$ in total. On retention the zero-scale
return has additional error at most $1/20$ by the reference
identity. Determined bits yield the correct set on the surviving
event. Lemma~\ref{lem:p2-no-gain} excludes any remaining terminal
case. Thus success is at least $1-1/20-D-o(1)>4/5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p2-step}]
For each finite prior the policy just constructed has the same
observation lists, a common pathwise query bound $H_{\rm hor}$
and a polynomial upper bound $H_{\rm coins}$ on ratio coins.
These are the hypotheses of Proposition~\ref{prop:zhu-imports}(3),
including bounded decisions and the private-height convention.
To make the coefficient bound explicit, choose the first dyadic
mesh $\beta=2^{-r}$ strictly below $1/(100(H_{\rm coins}+1))$.
Round coin probabilities down to multiples of $\beta$. Couple
by common private heights up to the first different outcome.
The chance of any difference is at most $H_{\rm coins}\beta$
by conditioning on the common past. The old policy, including
all posterior decisions, stays fixed. Only the implementation
uses the additional signs of $A-l\beta B$ for
$0\le l\le 2^r$, together with the validity tests. Clearing
denominators costs polynomially many bits.

For clarity, a full signature records all listed signs on all
addresses, these extra signs and all pairwise comparisons of
entries. Take one representative per realizable signature.
For every weighting of these representatives the rounded policy
has error less than $1/4$ under the normalized weights. Fixing
all its independent choices by averaging gives a deterministic
tree with that weighted guarantee. Its decisions use only signs
on entries already read. Finite transfer, or the weight doubling
argument below, gives a power-of-two list of such trees with
error at most $1/3$ on each representative. Paths and minimizing
sets are constant on each signature. Thus the same guarantee
holds on all real tables with the stated polynomial bit bound.

Apply the leastness simulation of Lemma~\ref{lem:p2-local-interface}
and take $2^{4\lceil\sqrt{\lceil\log_2(2n)\rceil}\rceil}$
independent runs with output queries. Their factor is $n^{o(1)}$
and their joint failure is at most $2^{-2^{4\sqrt{\log_2(2n)}}}$.
The horizon has power $2-(1-16t)/C$ in $n$. Since
\[
 C'(1-16t)-C=0.00001s-16tC'>0
\]
by $C'<3.338$, the repetitions and ceilings fit the asserted
bound. Enumerate all subsets for the bounded exceptional sizes.
For a real $s$ below the upper endpoint choose a rational
$s_*>s$ in the interval with
$C(s_*)/(1-16t(s_*))<C'(s)$, possible by continuity and the
strict inequality. The input family meets the weaker input
bound at $s_*$, and the horizon calculation at $s_*$ still
fits the requested output exponent. The closed endpoint is
itself rational.
\end{proof}

\subsection{Uniform limit compilation}
\label{sec:p2-compile}

\begin{proof}[Proof of Theorem~\ref{thm:unbounded}]
By Proposition~\ref{prop:zhu-imports}, Zhu~\cite{Zhu26} gives
for all sufficiently large sizes a minimizer with probability
at least $2/3$ per input in at most
$\lceil n^{2-1/1000000}\rceil$ queries, with polynomially many
random bits and integer affine comparisons of polynomial bit
length. Fixing the bits at each size gives a finite mixture.
Apply just the homogenization of
Lemma~\ref{lem:p2-local-interface}, using enumeration for
bounded sizes. This gives the exact starting exponent
$5/3+s_0$, $s_0=1/3-10^{-6}=999997/3000000$.
Successive applications of Theorem~\ref{thm:p2-step} give
rational parameters
\[
 s_{i+1}=\frac13-\frac1{3+1.01228s_i}
        =\frac{1.01228s_i}{3(3+1.01228s_i)}<s_i/8 ,
\]
since $8\cdot1.01228<9$. Each fixed index has its own constants
and polynomial coefficient bound. We now construct one terminating
size-only search without an index parameter.

\paragraph{Histories and their size.}
Set $b'=n^{\lceil\log_2(2n)\rceil}$. Try depths
$q=1,\ldots,n^2$ in order, using exhaustive evaluation and
leastness by cardinality if none succeeds. Cache repeated queries.
Combining repeated coefficients from a depth-$q$ tree costs at
most $\lceil\log_2(q+1)\rceil$ additional bits, which we reserve
when fitting a fixed family into $b'$. A history records the
ordered distinct addresses read and the signs of every integer
homogeneous form with coefficients of at most $b'$ bits on
those values. Use the convention $|c|<2^{b'}$ with sign stored
separately. After $j$ reads scan all
$2^{O((j+1)(b'+1))}$ forms in a fixed order, including equality
outcomes. Compare the vector with the stored realizable children.
On an absent vector use a default output. The empty history has
one possible sign vector.

Here is a count that includes lower-dimensional faces. For at
most $N'$ proper hyperplanes in dimension $m$ let $R(N',m)$
be the maximal number of full-dimensional regions in their
complement. Adding a hyperplane splits only old regions whose
interiors it meets. Their intersections with it lie in distinct
regions of the restricted arrangement, because an old region
is the convex intersection of its strict halfspaces. A duplicate
hyperplane causes no splits. Hence, writing $N$ locally for
the number of hyperplanes,
\[
 R(N,m)\le R(N-1,m)+R(N-1,m-1),\qquad
 R(0,m)=R(N,0)=1.
\]
Induction using Pascal's identity gives
$R(N,m)\le\sum_{i=0}^m\binom Ni$.
For any sign vector choose a basis of $r$ vanishing normals
among the $N$ nontrivial forms. Their common kernel has dimension
$j-r$. All forms vanishing identically there have forced zero
signs, and the others must have strict signs there by maximality
of the basis. Thus the number of patterns is at most
\[
 \sum_{r=0}^j\binom Nr\sum_{i=0}^{j-r}\binom Ni
 \le (j+1)^2(N+1)^j
 =2^{O((j+1)^2(b'+1))}.
\]
Allowing $2^{nj}$ address sequences per stage and summing to
$n^2$ leaves $2^{n^{O(\log(2n))}}$ histories. This construction
uses a sequential sign scan at each node. It needs no bound
on comparison depth beyond the scan itself.

\paragraph{Rational representatives.}
For any given real table prescribe its signs on all address
lists of at most $q$ distinct entries and its pairwise value
comparisons, including pairs outside a single history. In
variables $x_S$ for all $2^n$ addresses and $\sigma\in[0,1]$
impose the submodularity inequalities, $|x_S|\le1$, all zero
equalities and $a(x)\ge\sigma$ for each strict row oriented
positively. Scaling the given table by a sufficiently small
positive constant puts it in the cube. The least of the
finitely many positive slacks and one is positive, and if
there are no strict rows take $\sigma=1$. Maximizing $\sigma$
therefore gives a positive optimum. To obtain a maximizing vertex,
on the compact maximizing face successively maximize each
remaining coordinate, obtaining a point that cannot be a
nontrivial convex combination of two feasible points.
At a vertex the tight rows span the ambient space, since
otherwise a small displacement of either sign in their common
kernel preserves every constraint.

The resulting square system has order $2^n+1$ and integer
entries of at most $b'+2$ bits. The determinant estimate in
Lemma~\ref{lem:p2-local-interface} bounds each numerator and
denominator by
$100\cdot2^n(b'+n+1)$ bits. Enumerate all tables with this bit
bound and positive denominators, retaining exactly the submodular
ones. Their number $M$ satisfies
\[
 1\le M\le 2^{O(2^{2n}(b'+n+1))}=2^{2^{O(n)}}.
\]
For every real input some enumerated table realizes all its
histories and has precisely its minimizing sets. Conversely all
enumerated histories are legal. Generate histories by scanning
the tables and address lists, retaining distinct patterns. The
online library will not need the enumerated tables.

\paragraph{Optimizing the trees.}
At each depth start the $M$ tables with unit weights. Take the
least power of two $a$ for which $(128/125)^a>M^3$.
This is $O(1+\log M)$ and is found by integer comparisons.
In a round let $w(x)$ denote the weight of table $x$. At
history $h$ let $\mathcal M_h$ be the consistent tables.
For each possible output $S$ its error weight is
\[
             \sum_{x\in\mathcal M_h} w(x)\1_{x_S>\min_T x_T}.
\]
At depth $q$, or if no unread address remains, minimize this
over $S$. At any earlier history take the smaller of the
best output cost and, for each next unread address, the sum
of the optimal costs of its children, minimizing over addresses.
The children partition $\mathcal M_h$. Induction backwards on
remaining depth proves optimality because the next action is
either an output or such an address, and the continuation can
be chosen independently in each child. Retain minimizing choices
with fixed ties. Any homogeneous tree within the bit bound can
be simulated in these histories since its intermediate sign
answers are present, even if it stops without another query.

Abort this depth if the optimum at the root exceeds a quarter
of total weight. Otherwise save the tree and double the weights
of exactly its mistakes. If all $a$ rounds finish, total weight
is at most
\[
 M(5/4)^a<(128/125)^{a/3}(5/4)^a=2^{a/3}.
\]
A table missed in more than $a/3$ rounds would alone exceed
this bound. A uniform random saved tree, chosen with $\log_2 a$
bits, therefore has error at most $1/3$ on every real input by
the representative property. Stop at the first successful depth.

\paragraph{Uniform bound and execution.}
Fix any $\eta>0$ and an index with $s_i<\min(\eta/2,1/6)$.
Use a constant number of repetitions and output queries if
needed to make its error at most $1/4$. Eventually its polynomial
bit length plus the cache allowance fits $b'$ and its depth
$O_i(n^{5/3+s_i})$ is at most $n^2$. For every weighting in
every round, averaging over this fixed family's coins gives a
deterministic tree with weighted error at most one quarter.
The search must therefore succeed no later than this depth.
Absorb the fixed constant into $n^{\eta/2}$ for sufficiently
large $n$. This proves an upper bound $n^{5/3+o(1)}$ for the
first successful depth. The search uses neither $\eta$ nor $i$.

Simulate the chosen mixture with the leastness tie rule on
every scanned form. For each input the modified signs agree
with those of a single sufficiently small positive cardinality
perturbation by finiteness, so even zero faces route to legal
children. Take
$R=2^{4\lceil\sqrt{\lceil\log_2(2n)\rceil}\rceil}$
independent runs, query their outputs and select the least pair
of value and cardinality. The extra query factor is $n^{o(1)}$,
and failure is at most
$3^{-R}\le2^{-2^{4\sqrt{\log_2(2n)}}}$.

Enumeration, submodularity checks, generation of histories and
the dynamic programs can all use repeated sequential scans.
Rational evaluations on a history need only products of at most
$n^2$ denominators of the stated length. Weights and their
sums have $O(a+\log(2M))=2^{O(n)}$ bits. Multiplying the
enumeration bound by the number of histories, rounds, depths,
addresses and forms and the bit cost of these operations gives
$2^{2^{O(n)}}$ size-only preprocessing time. Each saved tree
stores at most one decision per history with its sign vector
and child indices. The history bound times the scan length
and the number of rounds is $2^{n^{O(\log(2n))}}$ bits.
For a coefficient of $b'$ bits, binary doubling and addition
compute its multiple of a reading in $O(b'+1)$ exact additions
and subtractions. Compare the sum to zero and use the public
cardinality sum on equality. Sequential library access, the
full scans and all repetitions still take
$2^{n^{O(\log(2n))}}$ additional time, including the charge
$\lceil B/\log_2(2n)\rceil$ for a $B$-bit auxiliary operation.
The fallback enumerates the table directly and is used at most
at bounded sizes. This completes the proof subject to
Lemma~\ref{lem:p2-no-gain}.
\end{proof}

\section{Birth Geometry, Density Calendar, and Path Refinements}\label{sec:geometry}

We construct the orders used by the finite-prior process. A change of
order has two costs. We have to read the new prefixes, and we have to
compare the old and new prices on the hidden minimizer. We keep the
prefix sets needed for the first purpose and paths of signed bit
differences needed for the second. In particular, passing through an
intermediate partition without making an observation does not remove
that partition from the comparison.

Use the fixed step of Section~\ref{sec:framework}. Thus
$0<s\le999997/3000000$, $\delta_0=0.997s$,
$C=3+0.01527s+\delta_0$, $k=n^{1/C}$, $a_0=5/3+s$,
$J_c=1+a_0$, $f_0=1/3+0.012s$, $d_0=1/3+0.01225s$, $x=1+0.0000066s$,
$t=10^{-13}s$, $\rho=k^t$, $D=k^{x+10t}/n$, and $\xi=1/\rho$.
Write $P$ for a varying fixed power of $\log(2n)$ and $L$ for a
varying $n^{o(1)}$. A power in a count denotes an exponent to base
$k$. We round counts up, unless an integer upper bound is specified.
All meshes below are upper bounds on spacing. Insert all specified
endpoints, switches and kinks, shortening the preceding interval if
necessary. All choices among equals use a fixed public priority.
For scales one can use dyadics within a factor two, rounding a
protective radius outwards and an allowed error downwards. We retain
logarithmic factors at equalities of powers. We use the following
instances of the finite observation rules of Section~\ref{sec:framework}.
\begin{center}
\small
\begin{tabular}{@{}p{.24\linewidth}p{.22\linewidth}p{.46\linewidth}@{}}
\toprule
Operation & Unit & Executable data\\
\midrule
Centers, density, partitions & Public & Prior comparisons select
sets, permutations and lattice indices only.\\
Widths, minima, packets & Original minor & Exact signed sums, four
corners, tie and zero tests, solver signs.\\
Profiles, reservations, flows & Unnormalized & Dyadic lengths,
upward charges and discounts, signed subtree sums.\\
Sampling and activation & Remaining mass or cap & Signs against
dyadic multiples and private ratio coins on linear forms.\\
Forced probes & Positive width & Pattern signs, gridded public
matrices, rational dual vertices and score order.\\
\bottomrule
\end{tabular}
\end{center}
Use $[a]_\uparrow$ of Section~\ref{sec:framework} on every public payment
multiplier, including $k^{-\epsilon}$, preserving zero. Choose
$\zeta$ a power of two, refine for half levels, and round a
positive protective length upwards before shortest-path closure.
Use exact zero tests before clearing positive denominators and
zero output on an empty mixture. An arbitrary prior-dependent
coefficient never multiplies an oracle entry in a sign. For a
ratio of measured masses use the original forms after cancellation,
never the realized quotient as a coefficient. The fine meshes
below can be decreased together for all polynomial amplifications.

The permanent labels are $[n]=\{1,\ldots,n\}$ and the two bits $X_\bot=0,X_\top=1$.
Here $X$ is the least minimizer and $f(\emptyset)=0$. Write
$p_i^\mu=\mu[X_i]$, $d^\mu_{ij}=\mu[X_i\ne X_j]$ for the ordinary
posterior, and use birth units for
$p_i^0=n\mu_0[X_i]$, $d^0_{ij}=n\mu_0[X_i\ne X_j]$ at the birth
law $\mu_0$. To work on the unit interval put
\[
 y_i=p_i^0/n,\qquad \beta_{ij}=d^0_{ij}/n,\qquad
 z_G=\Prb(G),\qquad p_i^G=\E[X_i\mid G],\qquad a_i=np_i^G.
\]
The retained distance in probability units is
$d^G_{ij}=\Prb(X_i\ne X_j\mid G)$, in birth units $n d^G_{ij}$.
The joint mass $g^{\mathrm{joint}}_{ij}=z_G d^G_{ij}$ and rejected
mass $v^-_{ij}=d^\mu_{ij}-g^{\mathrm{joint}}_{ij}$ are unscaled.
At a live visit $1-z_G\le D$. Write $\mathcal B$ for the
expected cumulative rejection mass of Section~\ref{sec:p2-process}.
We use the graph, movement, pilot and
assembly primitives of Section~\ref{sec:zhu-imports} from Zhu~\cite{Zhu26}.
In particular a record through radius $h$ records signed differences
in probability units. A path whose edges are registered determines
its endpoint difference by addition, regardless of its total length.

\subsection{Birth partition, windows, reservations, and center updates}\label{sec:p2-birth}

Order by decreasing $y_i$, preserving the entire fixed order on ties.
For a consecutive interval of labels $\sigma$ let $P_{\sigma,-}$ be
its preceding set and $P_{\sigma,+}=P_{\sigma,-}\cup\sigma$. Store both
sets, the order, the geometric interval of length $v=v_\sigma$, and the
minor
\[
 f_\sigma(Y)=f(P_{\sigma,-}\cup Y)-f(P_{\sigma,-}),\qquad
 m_\sigma=f(P_{\sigma,-})+\min_{Y\subseteq\sigma} f_\sigma(Y).
\]
An improvement means $m_\sigma<U$ for the specified incumbent $U$.
Always include the empty and full sets and every set actually read in
the minimum defining $U$. In particular include unsuccessful candidates
and the outputs of local solves. Incumbents can only decrease.

\paragraph{Initial cuts.}
Put $w=k/(n\rho^4)$, $g_0=1/(nk\rho)$, choose a mesh
$\zeta\asymp1/(n\rho^5)$, and put $F_0=\lfloor k\rfloor$.
Divide $[0,1]$ into $\lceil2/w\rceil$ equal cells. Bisect a cell of
length $l>10^5/n$ if its concentric fivefold enlargement contains
more than $F_0$ real birth labels. Repeat until no such cell remains.
Call a leaf crowded if it still fails the count test. For each interior
cut incident to a noncrowded leaf, let $l_-,l_+$ be the shorter and
longer incident lengths. Use the interval of radius $l_-/20$ about
the cut and delete open neighborhoods of radius $l_+/(1000k)$ about
all birth means. Use the candidate rule below on this allowed set.
Keep other cuts fixed. The outermost leaves and crowded leaves are
untreated. Use individual mesh positions there. All subsequent grouping
is confined to cleared, treated, unexposed intervals.

\paragraph{Possible subdivisions.}
For a treated parent of length $l>10^5/n$ round $l$ down to the
geometric grid of ratio $1.01$, obtaining $l'$. Round the midpoint to
the nearest multiple of $0.005l'$. Take the window of radius $0.01l'$
about this point, deleting neighborhoods of radius $0.0011l'/k$ of
the means. A cut is within $0.0125l'<l/40$ of the midpoint. It leaves
children of lengths between $0.475l$ and $0.525l$. A requested split
at length at most $10^5/n$ instead exposes the node individually.
Additional subdivisions by population and by support membership are
specified below. They use the same candidates.

Before any observations generate $P$ independent candidates on each
allowed set, including every grid window internal to a possible
treated leaf with the indicated population bound. Use normalized
Lebesgue measure on the original allowed set as the comparison law.
For execution partition the line into dyadic cells of length at most
$n^{-B_0}$, retain cells wholly allowed and draw a cell uniformly,
using its midpoint. Here and below $B_0$ is a sufficiently large
fixed integer for the requested error exponent. The discarded length
is $O(n^{1-B_0})$ per window and allowed length is $\Omega(1/n)$
as proved below. Couple to continuous draws by cell containment.
The prefix is unchanged. For subsequent tests of an endpoint or
difference or sum of two endpoints against fixed grid lines, condition
on one of the two independent draws. The other has density $O(n)$,
so the probability of falling within four mesh units of a line is
$O(n^{1-B_0})$. Cancel identical variables first. There are only
polynomially many candidate pairs, lines and designation tests
before any choices. Thus the coupling error can be made smaller
than any prescribed inverse power. Condition the finite law on the
public designation bounds below, increasing their constants so the
conditioning event has probability at least half. For each requested cut query all its candidate birth
prefixes and use one of smallest value. The witness to a tie is the
actual prefix set.

\paragraph{Partitions and forest.}
Identify the length band by $nv\asymp k^b$, using the lower end of a
dyadic band when a common value is needed. Use $\sigma$ for a slab
index to distinguish it from the step parameter $s$. Take the largest
dyadic $v'_\sigma\le v_\sigma$ and put $\tau_\sigma=\rho^6v'_\sigma$.
Prepare the squared path partitions of Section~\ref{sec:p2-ramps} on
each possible node before merging. Start with singletons and only join
parts in a common cell of every required partition. Always require
a witnessing pair through $k^{0.5+0.0000001s}v$. For the short tree
rule, when $b\le0.5+0.00000005s$ require an actual witnessing pair
through $k^{b+0.000000003s}v$ for each join. For a forest of $r>0$
eligible edges on current parts test the birth probability that
\emph{every} part of the slab is unanimous and at least one forest
edge joins unlike bits. If this is at most $r\tau_\sigma$, merge
each forest component, recording the witnessing label edges, and
repeat. Stop when no such forest remains. Call the resulting parts
original atoms. Keep a representative in each, the merging trees,
and the separate shortest paths, including vertices outside the atom.
On a subdivision keep the old records and start the children's own
constructions. The final forest test applies only to eligible edges.
We give the separate signed tests for the excluded crossings below.

For a normalized minor $h$ on a set $E$, its symmetric width at $Y$
is $h(Y)+h(E\setminus Y)-h(E)$. A quotient restricts sets to unions of
parts. On each visited nonempty node measure the two endpoint values
and calibrate the maximum symmetric width on its original quotient
by the width pilot. Write $L_\sigma$ for the upper estimate, between
the maximum and four times the maximum on a valid calibration.
Separately toss independent fair masks on the quotient and retain
the largest actual symmetric cut $Y_0$ and its complement, also on
each provisional component quotient below. Indeed the symmetric
cut function is nonnegative submodular. From a maximizer of value
$D'$ retain half its members independently, then add each outside
member independently with probability half. In each stage the
expectation is at least the average of the two endpoint values
(pair complementary masks and use submodularity). Thus the final
mean is at least $D'/4$. For $D'>0$ a value at least $D'/8$ has
probability at least $1/7$ by the upper bound $D'$. Independent
logarithmic repetition gives simultaneously a witness of value
at least $L_\sigma/32$ on valid trials, charging failure at each
fresh start. Test zero exactly and skip a zero payment. Define
\[
 A_\sigma=f(P_{\sigma,-})+f(P_{\sigma,+})-2U,\qquad
 A_\sigma^\circ=A_\sigma+2\lceil\log_2(2n)\rceil L_\sigma.
\]
A new reading changes both endpoint excesses by the same amount
on lowering $U$. It does not change their ranking by sum.

\paragraph{Reservations.}
At each depth and dyadic length band $[a,2a)$ finish all measurements
before selecting children. Split the union of the first
\[
 H_0=\lceil k^{C-1-0.000005s}\rceil,\qquad
 H_1=\lceil k^{C-1-0.00001s}\rceil
\]
entries in decreasing endpoint and width order, respectively, taking
shorter lists in full. Include the component reservations of
Section~\ref{sec:p2-passage} in this union. Apply terminal exposure
in place of a split. For a full endpoint list let $A_*$ be its
$H_0$-th entry. Add to $T_{\rm end}$ the amount
\[
 a\sum_\sigma\min(A_\sigma,A_*)
 =a\left(H_0 A_*+\sum_{\text{endpoint losers }\sigma}A_\sigma\right).
\]
For a full width list with $H_1$-th entry $L_*$ add
$\sum_\sigma v'_\sigma\min(L_\sigma,L_*)$ to $B_{\rm sl}$.
Use zero on each short list separately. Include every visited node
permanently, even after a disturbance. Reevaluate the endpoint
expression at the current $U$. Only the measurement is clipped.
In what follows we use $\epsilon=t/1000$ and the two lower bounds
$\Theta\ge B_{\rm sl}$, $\Theta\ge k^{-\epsilon}T_{\rm end}$ on
the common scale. Ratios at zero scale are set to zero.

\begin{lemma}[Birth reservations]\label{lem:p2-birth-res}
There are at most $P(1/w+n/k)$ initial leaves and $Pn\rho^5/k$
initial positions including the additional birth subdivisions below.
Use $Pn\rho^5/k=Pk^{C-1+5t}$ for the original domain ceiling.
Simultaneously in all windows, at least half the original allowed
measure has prefix value at least that of the least candidate
(hypothetically evaluated in unvisited windows), except with inverse
polynomial probability of arbitrarily high order on each fixed table.
On the surviving grouped list,
\[
 \begin{aligned}
 \sum_\sigma v_\sigma A_\sigma&\le2T_{\rm end},&
 \frac{v_\sigma A_\sigma}{\Theta}&\le\frac{2k^\epsilon}{H_0},\\
 \frac{v_\sigma L_\sigma}{\Theta}&\le\frac P{H_1},&
 \frac{A_\sigma^\circ}{\Theta}&\le Pk^{1+0.00001s-b}.
 \end{aligned}
\]
The birth tail check leaves at most $Pk^{a_0}$ improving grouped
slabs. Its query allowance is $Pn/k$.
\end{lemma}

\begin{proof}
At a depth, fivefold enlargements overlap at most six times. Thus
$O(n/k)$ cells split there. Summing over depths proves the leaf
bound. Adjacent lengths differ by at most two. Otherwise the smaller
leaf's parent had to split, and its fivefold enlargement lies in the
larger leaf's fivefold enlargement, since the parent has length at
most half the larger leaf and abuts it. The larger leaf would have
split as well. Every obstruction to a shifted cut lies in the
noncrowded enlargement. Its deleted intervals have total length at
most $0.002l_+<l_-/10$. For a subdivision the deleted length is at
most $0.0022l'$ out of $0.02l'$. In either case the remaining length
is a constant fraction of the scale. The shifted treated leaves still
contain at most $F_0$ labels. Their lengths lie in $[10^4/n,w]$ for
large $n$, and both cuts have clearance at least
$\max(4g_0,v/(2000k))$. Inheritance preserves these inequalities
for children. Distance to either fixed bit is $\Omega(v)$, initially
by the adjacent length bound and subsequently by containment.
Crowded leaves have length at most $10^5/n$ and number $O(Pn/k)$
(in fact $O(n/k)$ at their terminal depth). The outer leaves have
length $O(w)$. The position count is therefore at most
\[
 P\left(1/w+n/k+(w+1/k)/\zeta\right)\le Pn\rho^5/k.
\]
Each further split adds one leaf and terminal exposure uses
$O(1+1/(n\zeta))$ sites. Reservations add $P(H_0+H_1)$ requests.
The additional population and ramp tests below add at most $Pn/k$
requests, and their full grid intervals are counted separately there.

For a public list of $m$ labels designate a candidate at scale $l$
if it is within $\alpha l$ of any member, $0<\alpha\le1$.
For each label only constantly many windows per scale qualify.
The sum of the probabilities over independent candidates is at most
$Pm\alpha$. For their count $Z$, independence gives
$\E\exp Z\le\exp((\exp(1)-1)\E Z)$. Markov's inequality gives
$Z\le P(1+m\alpha)$ simultaneously with probability at least $1/2$
for all nearest-label lists, their truncations, and dyadic radii,
hence also for intermediate radii by rounding up. Count a boundary
only once even if several members designate it. At scales at least
a constant times $l$ only $P$ candidate ends lie in any interval
of length $O(l)$, by packing at each scale. Hence there are only
$P$ possible nodes of lengths in $[l,2l)$ through a point, by pairing
the possible ends. Color these intervals greedily in increasing
left-end order, avoiding colors still occupied. This uses $P$ colors
and gives disjoint lists. Start all pattern, path and relative watches
on these lists at birth. No unused node needs a price reading.
For a fixed table the probability of missing a lower median set of
measure at least half is at most $2^{-m'}$ with $m'$ independent
continuous draws. Add the coupling error, sum over windows and
multiply the failure probability by at most two for conditioning.
The measure used in the integral remains the original one.
Assign each clipped endpoint sum to its larger end. The positive
prefix excess integral in that window is at least a constant times
the window length times the clipped sum, since the larger excess
is at least half the sum. An inherited cut has at least the required
length. A shared cut is used at most twice per depth.

A grouped leaf lost both rankings. Its length is less than $2a$,
and its excess and width are at most the respective clipping levels.
The first $H_i$ entries alone pay $H_0aA_*$ and at least
$H_1aL_*/2$. Summing the losing terms proves the first inequality.
Dividing by the scale proves the next two. Use
$1/v\le Pk^{C-b}$ and $0.000005s+\epsilon<0.00001s$ for the last.
For a combined width list of final leaves at one length, prepend
$H_1$ virtual widths equal to the maximum clipping level over depths.
Their measured mass is covered within a constant by the list attaining
the maximum. Actual weights are paid on their own lists. These entries
only offset the positions by $H_1$. Skip an entirely virtual band
and never solve on a virtual entry.

Finally, in each size band $j\le j_\sigma=|\sigma|<2j$ with $m>0$
final slabs, draw $\lceil m\log^2(2n)/k^{a_0}\rceil$ independent
uniform slabs with replacement. Solve on each and query its output
in the stored prefix. Apart from solver error, more than
$\lceil k^{a_0}\rceil$ improvements requires missing that many
lowest minima, of probability at most $\exp(-\log^2(2n))$.
Short bands already have the asserted bound. Since
$\sum j_\sigma\le n$ and $j_\sigma\le k$, total cost is at most
$P(k^{a_0}+nk^{a_0-1}/k^{a_0})\le Pn/k$.
On probing an ancestor one can check every disjoint descendant
by the same solves since $\sum j_\sigma^{a_0}\le(\sum j_\sigma)^{a_0}$.
At any one depth there are at most $Pk^{a_0}$ ancestors of improving final slabs.
\end{proof}

\paragraph{Pattern watches and losses from the lists.}
Each forest merger introduces new split worlds of probability at
most $r\tau_\sigma$ and reduces the number of parts by $r$.
Thus the total birth split probability is at most
$(j_\sigma-1)\tau_\sigma$. This bounds every internal disagreement.
For eligible pairs the terminal one-edge test gives distance
greater than $\tau_\sigma$. Use the first dyadic $h$ above $2k^{0.5+0.00001s}v$ and track all
signed differences through $h$. This records unanimity, and on
unanimity it records all eligible comparisons by their witnesses.
At each visit, before filtering and after each exclusion, test the
ordinary split probability against $4k\tau_\sigma$. Exceeding it
forces full exposure. For payment of the original width use the
following additional disqualification tests. Stop on rejected mass
of nonzero patterns above $10^{-6}\tau_\sigma$ or ordinary contrast
change above $k^{-0.60}\beta_{ij}$ on any pair in the node. Divide
witness distances into a first band through $k^{0.00001s}v$ and
successive doublings through $h$. At upper distance $H$ put
$m=\max(1,\lceil H/(k^{0.00001s}v)\rceil)$, using one on the first
band. On patterns witnessing a disagreement through $H$ test
$\sum(\sqrt{\mu}-\sqrt{\mu_0})^2$ at $10^{-6}m\tau_\sigma$,
and on those witnessing $m$ disjoint such disagreements at
$10^{-6}\tau_\sigma$. The summands use probabilities of the
\emph{whole} pattern through $h$.

Here is the stopped count. In a disjoint list, at most $PnH$ nodes
can witness a disagreement through $H$ on one surviving birth world,
by choosing one edge in each and using the birth matching bound.
The second class has multiplicity at most $PnH/m$. For either
multiplicity bound $M$, output each qualifying node and its pattern
with probability $1/M$ and otherwise output a dummy. For new and
old masses $u,u'$ use $u\log(u/u')-u+u'$, which dominates
$(\sqrt u-\sqrt{u'})^2$. Data processing and dropping the nonnegative
dummy term bound the sum of these divergences by $M$ times the
record divergence. Sum only over active watches at each transition.
Linear tangent terms have conditional mean zero, so the expected
divergences telescope to those from birth at the separate stops.
This argument also applies to the split test by restricting to
split patterns. If the zero pattern is included, its square root
change costs at most a constant times that of the nonzero coordinates
by the reverse triangle inequality, since birth nonzero mass is at
most $(j_\sigma-1)h=o(1)$ by a spanning forest of the tested graph.
The expected record budget at $h$ is $Pnh$. Thus after extracting
$Ln$, either band costs at most
$PnHh/(m\tau_\sigma)\le Pk^{1.5+0.00002s}$, and the split
test costs $Pnh^2/(k\tau_\sigma)$, with the sharper registration
$h=O(k^{0.5+0.0000001s}v)$ for the merging trees. Rejection costs
$Ph\mathcal B/\tau_\sigma$ by conditioning at the separate stops
and enlarging to final rejection. Relative contrast costs $Lk^{1.20}$
by the two endpoint clocks, choosing one disjoint pair per stopped
node. Thus a cap $k^{1.6}$ suffices for width failures, since
$1.5+0.00002s,1.20,x+0.5+0.00001s+6t<1.6$.

We spell out what the two pattern tests preserve. For any event on
the tested coordinates, its change in square root probability is at
most their square root distance. A terminal forest of $r$ eligible
edges has birth probability greater than $r\tau_\sigma$ of unanimity
and a disagreement. If $r\ge m$ and all edges are witnessed through
$H$, the first test preserves at least $r\tau_\sigma/2$ on the flag.
The second does so for any $r$ if this event implies $m$ disjoint
disagreements. In each case subtract rejected mass only on nonzero
patterns.

In particular these tests give a simultaneous signed alignment on
eligible pairs. To see this, fix nonnegative weights of total one
on witnessing pairs in one band. Aggregate on the atom graph.
Delete isolates and split a component whenever a proper cut weighs
less than its smaller side size divided by $Am'$, where
$A=100(1+\log_2(2n))^3$ locally and $m'$ is the current number of
nonisolates. Delete crossing edges and repeat. Each vertex on a
smaller side is charged at most $1/(Am')$, at most $1+\log_2 n$
times by halving. Ranking vertices in reverse deletion order bounds
the sum by $(1+\log_2 n)\sum_{i\le n}1/(Ai)<1/2$.
On unanimous inputs let $b_C$ be the surviving disagreeing weight
incident to atom $C$. Use $(2X_C-1)b_C/\|b\|_2$ on atoms, zero on
splits or zero denominator. Its weighted product with the bit
differences is at least $\|b\|_2$ and no deleted edge contributes
negatively. A nonconstant component gives $\|b\|_2\ge1/(Am')$
by its cut bound. A spanning forest has at least $m'/2$ edges.
Thus if $m'\ge4m$ the first test gives expectation
$\tau_\sigma/P$ or larger.

Otherwise split the remaining vertices initially in one block
whenever a cut of a block has witness matching number less than
$m$. Collect the endpoints of a maximal matching on that cut and
remove the crossing edges. Fewer than $2m'm$ labels are collected.
If at least a quarter of the original weight is removed, put
$2X_i-1$ on collected labels incident to a disagreeing removed edge,
zero elsewhere, and divide by the square root of their total
available count. This covers each removed witness. The expected
product is $\Omega(H/m)$ by ordinary comparability and the rejection
test, greater than $P\tau_\sigma$ for any fixed logarithmic power.
There is no such removal in the first band. Otherwise repeat the
weighted pruning on the remaining mass, at least a quarter, after
normalizing. An edge of its forest with differing bits on unanimity
splits a terminal block, hence witnesses $m$ disjoint disagreements
in the graph before the second pruning. Use the second test.
Apply the compact payoff separation argument of
Section~\ref{sec:framework} to the finite edge set and the convex
hull of the bounded record functions. This gives a mixture attaining
$\tau_\sigma/P$ on every edge. Its columns have Euclidean norm at
most one and depend only on the signed record. Combining the bands
costs a logarithmic factor.

For later payment discard also ancestors of improving final slabs
and nodes touched by a full change. The latter count at a length
$v$ is at most
$Pk^{1+0.000018s}(1+V/v)\le Pk^{2+0.00003s}$ by the repair radius
$V=k^{1+0.0000108s}/n$ below. All three losses have power strictly
less than $C-1-0.00001s$. A deleted node costs at most $P/H_1$ of
its trimmed list, or $P/H_0$ for endpoints. On all remaining nodes
the original boundaries are tight in the current order, since each
descendant retains its interval and outside sets. If $b'$ is the
current base restricted to the node, the residuals
$f_\sigma(Y)-b'(Y)$ on complementary original cuts sum to their
symmetric width. Thus width payment can still use the original
cut, even if the current partition has changed.

\paragraph{Support lists and marks.}
We first describe the center calculation for a base distance
$D^{\rm b}$ at birth. Its construction in Section~\ref{sec:p2-density}
uses only birth data. The properties needed here are the scalar
summand $|y_i-y_j|/16$ up to a maximum, increasing subadditive
distance transforms, and the common-endpoint estimate proved there.
Put $e_i=p_i^\mu-y_i$. At all dyadic $r$ from just below the
coefficient floor $1/(k^2\sqrt n)$ in Section~\ref{sec:p2-density}
through $[4,8]$, greedily match as yet unmatched
real labels violating
\[
 |e_i-e_j|\le \xi(D^{\rm b}_{ij}+r\beta_{ij}).
\]
Keep matches to epoch end. The support $S_r$ contains the endpoints
at this and every larger coefficient. Expire before use on exceeding
$K_r=\rho^{-1}r^{-2}$, including proposed insertions. Every upper
cap here and on copies means the real inequality, equivalently its
floor for integer counts. In particular $K_r<1$ permits no entry.
At birth and
after every observation restart on violation of ordinary distance
comparability $[0.9,1.1]\beta$ or
$|e_i|\le\xi\min(y_i,1-y_i)$. A violating pair forces a clock tick
at tolerance a constant times $\xi r$ on the dyadic scale just above
its distance. Since at each scale each endpoint is used once per
epoch, the expected matching count is $Ln/(\xi r)^2$. Dividing by
$K_r$ and summing the geometrically decreasing bounds for larger
coefficients costs $Ln\rho^3$ expirations. Endpoint and relative
restarts cost $Pn/\xi^2$ by the ordinary movement bound on the
disjoint birth-to-stop intervals.

Call a coefficient high when it exceeds $r_{\min}$. We use
the scales
\[
 \begin{gathered}
 r_{\min}=k^{-1-0.000019s},\quad U_0=k^{2+0.000036s}/n,\\
 nK=k^{1+0.0000094s},\quad nV=k^{1+0.0000108s},\quad
 nR_0=k^{1+0.000014s},\\
 V'=k^{1+0.000015s}/n,\qquad K'=k^{1+0.000008s}/n.
 \end{gathered}
\]
At every high level keep two more increasing lists, by greedily
selecting both unlisted real ends of violations respectively of
$|e_i-e_j|\le\xi r\beta_{ij}$ and $v^-_{ij}\le\xi r\beta_{ij}$.
Test also against either bit, inserting the real end alone. Propagate
downwards within each family. Apply ordinary expiration also to
the second ordinary list, reserving fixed fractions in ordinary
unions. A repeated bit uses the real endpoint's
one-column clock. Indeed the tangent deficit of
$-\log(d^\mu_{i\beta}+n^{-3})$ at a relative change $\xi r$
is $\Omega((\xi r)^2)$ by the ordinary floor. Rejection selections
cost $Pn\mathcal B/(\xi r)$ by summing the terminal rejected
mismatches on the selected matching at each dyadic distance, separately
against either bit. Thus weaker marks can be kept as list entries
until the support and passage thresholds below are reached.

Before a live use, identify ordinary pairs below $1/(n\rho)$ by
retaining equality and charging the discarded alternative. Use the
same rule against a bit. Restart on permanent contraction. Inside an
epoch exclude the unequal alternative at positive retained distance
below $1/(n\rho^2)$ and identify zero classes, retaining all original
records. Choose the bit as representative if present. Recompute the
flag law, the identifications and the following cover until stable,
restarting if the rejection budget is exceeded. On the still uncovered
labels take a maximal matching of
$g^{\mathrm{joint}}_{ij}<\beta_{ij}/2$, adding its ends to the cover.
Against bits always add the real end. At fixed history joint masses
can only decrease under exclusions. Maintain at each dyadic joint
radius through $10^6D$ a maximal matching between the cover and its
complement. Retire an edge if a partner changes side or if its mass
exceeds twice the insertion radius, filling vacancies before use.
Include the cover, both ends of every insertion and both bits in a
growing set $T$. Strongly mark real members of $T$, all real members
of nontrivial conditional classes and the full repair triggers below.
The cover, matching and identification counts use the stopped
matching budget of Section~\ref{sec:p2-process}. A strong mark causes
full replacement of its affected neighborhood, including every slab
within $20D$ and any intersected ends. There are at most
$O(F_0(1+nD))$ treated labels in this last interval by length packing.

\paragraph{Sector records.}
Use centers $jV$ from zero through the first one above one.
Use birth radii $4V,8V,16V$ for computation, support and watching,
enlarging all three by the same constant when using padded copies.
In the watch region keep on $T$ a forest at each dyadic $h$ from
$n^{-2}$ through $10^6D$. Join pairs at $d^G\le20h$ whenever they
connect distinct components. Never delete forest edges in the epoch.
Refresh on a local change of $T$, cover, class or crossing matching.
At a refresh record all such close pairs and refresh again as soon
as any recorded distance changes by more than $h/100$.
A sector starts passive with birth data. Activate permanently at the
first refresh, including at initialization if the watch region meets
real $T$ or a class or matching change. On activation expose all
slabs meeting radius $12V$. A refresh takes a new snapshot of the
metric, representatives, means and global supports.

Here are the two facts about this schedule used below. First, a
forest insertion has conditional entropy at most $Ph$ since the
signed bit is nonzero with probability at most $20h$. For a frozen
record $Y$, the expected increase of $-z_G H(Y\mid G)$ dominates
the expected final flag mass times the divergence from the starting
conditional law. Expand cross entropy at the starting law. The
starting unnormalized law is the average final one plus excluded
mass, whose cross entropy is nonnegative. Additional coordinates
contribute negative conditional entropy given the frozen ones,
also nondecreasing in expectation between insertions by concavity
and homogeneity of entropy. The terminal potential is nonpositive.
A changed watched distance costs $\Omega(h)$ by binary projection,
since the starting mass is at most $20h$ and
$(u-u')^2/(2\max(u,u'))$ lower bounds binary divergence.
Path summation makes this a projection of the frozen forest.
Thus refreshes from these watches cost $Pn\mathcal B$ in expectation
by bounded overlap and the entry count of $T$.

Second, retained distances on the support region stay comparable
to their snapshot values, including zeros. For $T$ pairs use the
scale just above their starting distance, and above $100D$ use
ordinary comparison and $v^-\le D$. Two uncovered endpoints compare
to birth. For a crossing pair of smaller distance $h\le10D$, take
a matching radius just above $2h$. By maximality one endpoint is
matched, and the remaining same-side link has length $O(h)$ by
the triangle inequality. Both links compare between visits, and
the intermediate point is within $O(D)$ in birth means, inside
the padding. Reverse the visits for the other direction.
At zero take a radius below the conditional floor. An uncovered
zero link between distinct labels is impossible by birth separation.
Against a bit use the explicit bit test. This also explains the
need to refresh on retirements.

\paragraph{Lists between snapshots.}
Write $s_{il}^j$ for the distance of $i,l$ stored in sector $j$
and $\alpha_i$ for the increment of
$p_i^G$ since its snapshot. In a passive sector use the ordinary birth
law as snapshot. Copy the second and rejection lists there, including
all downward propagations and every proposed insertion in the padded
support region. Before use test the union at every high $r$ against
$K_r$ (use fixed fractions for separately stored sources). On first
excess activate the sector, expose and repair as at a refresh, remove
the passive copies and start with empty incremental lists at the
current snapshot. Complete these tests also before any installation
in a newly exposed or copied interval. The underlying global watches
persist. Outside the union in a still passive sector the increment
of a contrast is at most $20\xi r\beta_{il}$
by subtracting rejected contrasts and dividing by $z_G$, since
$D=o(\xi r_{\min})$. In an active sector use
\[
 \begin{gathered}
 D_a(u)=\min(k^{-0.00004s}u,k^{-\nu}\sqrt u,k^{1-0.0001s}),
 \\
 \nu=0.0000001s,\qquad \chi(h)=D_a(nh)/n.
 \end{gathered}
\]
In decreasing coefficient order propagate entries to smaller
coefficients and greedily add unlisted real endpoints until off the
list $C_r$ we have
\[
 |\alpha_i-\alpha_l|\le20\xi\max\{r s_{il}^j,\chi(s_{il}^j)\}.
\]
Bits are exterior. On exceeding $K_r$ take a fresh active snapshot,
clearing the local lists. At the same visit the empty lists now pass.

For completeness we give the clock accounting for these insertions.
At a dyadic probability radius $h$, let
$R_{il}=\E[(X_i-X_l)\1_{G^c}]$ at the current history. For the
rejected clocks use the two entries
\[
 T_{il}^{\pm}=h+d^\mu_{il}
       -\lambda(v^-_{il}\pm R_{il}/2)/8.
\]
Take $\lambda=1$ for the overflow count. For the insertion count
above $100D$ also use $\lambda=h/(10D)$, so live entries are
comparable to $h+\beta_{il}$. On the growing local set $T$ use
separate joint clocks with entries
$h+g^{\mathrm{joint}}_{il}\pm\E[(X_i-X_l)\1_G]/2$.
All entries are supermartingales by nonnegativity of the variable
removed. For $m=\lceil\sqrt{\log_2(n+2)}\rceil$ keep the tangent to
$\log\sum_l(T_{il}^+T_{il}^-)^{-m}$, including the diagonal.
Write $W_i$ for normalized summands at the tangent start and primes
for current quantities. The tangent deficit is exactly
\[
 \DKL(W_i\Vert W'_i)+m\sum_l W_i(l)\sum_{\pm}
              (u_{il}^{\pm}-1-\log u_{il}^{\pm}),
 \qquad u_{il}^{\pm}=(T_{il}^{\pm})'/T_{il}^{\pm}.
\]
For tolerance $r'$ put $L'=2^{m+4}$, $\omega=r'/(1000L')$.
Tick and replace the tangent at deficit $2^{-100m}\omega^2$.
For endpoints within $h$ the two starting rows compare within
$10^{4m}$ by the triangle inequality and live comparison (use the
current joint metric and the first term of the deficit for joint
rows). At least half the mass is within $L'h$ by the diagonal
summand. The mass with either ratio differing from one by more than
$\omega$ at either visit is at most $18\cdot2^{-100m}/m$ since
$u-1-\log u\ge(\sqrt u-1)^2$. For joint rows one can transfer
between current and starting weights with total variation at most
$2^{-49m}\omega$ by the divergence term. Hence a common good
column exists. Subtract signs and then rows at that column. This
bounds the change of rejected contrast by $r'h/\lambda$, or of
joint contrast by $r'h$. Against a repeated bit keep the single
column on the real row and use deficit a sufficiently small constant
times $(r')^2$, which controls both ratios directly.

The normalized row range after subtracting the diagonal log is
$[0,\log(n+2)]$. Adding columns and refreshing joint tangents can
only increase their total, and a new row starts nonnegative.
Thus joint ticks cost $Ln\mathcal B/(r')^2$. For rejected rows
evaluate the last tangent at the terminal entries even if these
are no longer positive. Its excess over the log sum with the flag
restored is at most $P\lambda\sum_{l\ne i}W_i(l)v^-_{il}/\beta_{il}$
by Jensen and $\log u\le u-1$. The asynchronous column sums are
at most $L$. Indeed the weight at $l$ is at most a constant to power $m$
divided by the size of the birth ball about $i$ of radius
$2\beta_{il}$, which contains the ball about $l$ of radius
$\beta_{il}$. Sum by increasing distance to $l$. At each dyadic
distance the endpoints of a maximal disagreement matching cover
all disagreements, so the birth matching bound and the row and
column sums give terminal cost $Ln\lambda\mathcal B$ in expectation.
For one bit use the birth bit bound. Permanent deletion loses at
most $L$ per label since removing weight $w'$ costs
$-\log(1-w')\le Pw'$ by the diagonal share. Consequently rejected
ticks cost $Ln(1+\lambda\mathcal B)/(r')^2$.

On links comparable to birth use ordinary and rejected clocks.
Otherwise route across the snapshot matching as above and use joint
clocks on its $T$ links. Normalization adds $O(Ds_{il}^j)$.
Without a tick at tolerance a small constant times $\rho^{-2}r$
the list test cannot fail. Within one snapshot the selected pairs
are disjoint, and at a fixed routing scale each matching partner
is used at most constantly often. Hence propagation costs at most
$Ln(1+\mathcal B)\rho^4/r^2$ entries. For a passive overflow
assign the first excessive level its distinct local entries including
the triggering batch. At that level their expected count over all
passive copies is bounded by
\[
 P\big(Ln/(\xi r)^2+n\mathcal B/(\xi r)\big)
 \le Ln(1+\mathcal B)\rho^4/r^2.
\]
Indeed each global entry at a larger coefficient propagates once
per level into only constantly many padded sectors, and a sector
never becomes passive again in this epoch. Sum the geometric series
over larger dyadics, allowing $P$ for inserted levels. For active
overflow the selected entries between successive clearings are
disjoint as insertion records. Each overflow consumes more than
a fixed fraction of $K_r$, even at the first excess below one.
Division and summation give $Ln(1+\mathcal B)\rho^5$ snapshots
from both kinds of overflow. Cap active snapshots per epoch
at $\lceil k^{1+0.000008s}\rceil$, including first activations.
For the sharper insertion bound through $100D$ use tolerance $\rho^{-2}k^{-0.5-0.000005s}$, allowed by
$\chi(h)/h$ there. Above it put $u=\max(r,\chi(h)/h)$ and use
tolerances a small constant times $\rho^{-2}u$ and
$\lambda\rho^{-2}u$, omitting the latter when the absolute $2D$
bound suffices. Through $nh=k^{1.98}$,
$u^{-2}\le O(k^{0.00008s}+k^{2\nu}nh)$, and subsequently
$u^{-2}\le k^{2+0.000038s}$. In the latter range one can continue
the square root estimate up to $nh=k^{2-0.0002s}$, before using
the uniform bound. Thus the powers after extracting $Ln$ are at
most the maximum of
\[
 1+0.00001s+x,\quad 2x+2\nu,\quad
 2+0.000038s+(2x-2+0.0002s)_+,
\]
up to $O(t)$, all below $2+0.015s$. Indeed the rejected count
uses $(1+\lambda\mathcal B)/(\lambda u)^2$, so the large-distance
term gains $1/\lambda$ against $\mathcal B$. Passive copies use
$2+0.000038s$ and $x+1+0.000019s$.

\paragraph{The center equation.}
At a refresh store the retained distances $d^G$ on the current
representatives and pull them back to the permanent labels.
Write $\widehat d$ for this snapshot metric in its working
region, using $\beta$ in passive regions. Within that region
$d^G$ and $\widehat d$ compare in both directions by constant
factors, including at zero. Comparison with $\beta$ on an active
region also requires an additive allowance. For a
support $S$ on birth labels and trial coordinates $c$ put
\[
 l_{il}=r\widehat d_{il}+|c_i-c_l|/16,\qquad
 h_i=\min_{y\notin S}l_{iy},\qquad
 M^S_{il}=\min(l_{il},h_i+h_l).
\]
This contracts the exterior to a point. Use infinite depth for an
empty local exterior. Both fixed bits are exterior whenever present.
Take minima before restricting to representatives. The analogous
birth terms use $\beta,y$. For a scalar position $c_i$ join the
dummy $\star$ by length $\min(c_i,1-c_i)/16$ and take shortest
paths before using a grounded Lipschitz constraint. On the original
vertices this takes the minimum of the direct distance and the sum
of the two dummy lengths since the latter vary by at most the scalar
term.

\begin{lemma}[Center update and repair]\label{lem:p2-centers}
The following public update has $|c_i-y_i|\le3D$ and fixes both
bits. For the individual distance $W_{il}$, the maximum of the live
base, scalar, global contractions and the local terms below, it gives
\[
 |(p_i^G-c_i)-(p_l^G-c_l)|\le P\xi W_{il},\qquad
 |p_i^G-c_i|\le P\xi\min(c_i,1-c_i).
\]
Zero classes have equal centers. Grouped slabs keep their birth
prefixes and a rounded midpoint separated from other sites by at
least $v/3$. The old and individually expanded orders can be kept
with a separate full repair on severe stationary changes.
\end{lemma}

\begin{proof}
First use a clipped McShane extension of $e$ from the exterior
of $S_r$. At $i$ take the minimum of
$e_l+C_1\xi(D^{\rm b}_{il}+r\beta_{il})$ over exterior $l$, clipped
to the range of $e$. Here $C_1$ is an absolute constant covering
the bit tests. Use zero on an empty exterior. The unmatched
inequalities give agreement on the exterior. The top support is
empty by its cap and the bottom direct term is at most
$1/(k^2\sqrt n)=o(d_*)$ since $2+C/2>C+3t$. On distinct
birth labels $\beta_{il}\ge1/(n\rho)$, so the base contains
$d_*=1/(n\rho^3)$ there. Retain every intervening low level
in this extension and in the snapshot solve, charging their
insertions to Lemma~\ref{lem:p2-density}. The switch $r_{\min}$
only truncates the local high lists. Consecutive differences vanish on the exterior of the larger
support and are Lipschitz with constant $O(\xi)$ for its contracted
sum metric. This contraction is at most a constant times the
maximum of the base and the contracted direct term. Indeed if
$r\beta_{il}$ is smaller than the base use the direct route.
Otherwise, when the two depths win, each exterior witness has birth
distance at most $2\beta_{il}$ from its endpoint. Increasing
subadditive transforms then cost at most twice the old value and
the coefficient terms use the common endpoint and the exterior
scalar gaps. Telescoping gives the ordinary bound $P\xi$ times
the birth maximum, also after dummy closure by the endpoint tests.

At an active snapshot solve on all labels. Let $D(c)$ be the
maximum with global supports and the snapshot base. For high
levels in this solve use the second lists with direct lengths
$r\widehat d_{il}$, keeping the scalar part of the base. Evaluate
scalar terms at the trial point $c$ in the $3D$ box about $y$ in
$[0,1]^n$. Use the same coefficient data on a zero class. At the
snapshot $z_G\widehat d=d^\mu-v^-$ on the original labels since
representatives agree on $G$. Thus $v^-\le D$, $1-z_G\le D$ and
ordinary comparability give
\[
 0.9\beta_{il}-D\le\widehat d_{il}
 \le 1.1\beta_{il}+O(D).
\]
The maxima compare up to constant factors and additive $O(D)$
by comparing direct lengths and using the same two exterior
witnesses in each direction. Here the scalar displacement is
at most $3D$ and the density terms have the scalar slope proved
below. Thus the ordinary bound gives, for
$\lambda=P\xi$ sufficiently large within this notation,
\[
 A_i^- - A_l^+\le\lambda\overline{D(c)}_{il},\qquad
 [A_i^-,A_i^+]=[e_i-2D,e_i+2D].
\]
Use $[0,0]$ for bits and dummy. Any real endpoint gives $2D$
slack, absorbing $O(P\xi D)$. Form
$V_i(c)=\min_l(A_l^++\lambda\overline{D(c)}_{il})$ and replace
$c_i$ by $[p_i^G-V_i(c)]_{[0,1]}$, where brackets denote clipping.
The interval inequalities place $V_i$ in its interval and
$|p_i^G-p_i^\mu|\le D$ preserves the box. Direct scalar lengths
vary by at most $1/8$ times the sup norm change, two depths by
$1/4$, and the coefficient terms add $o(1)$. The map is a
contraction. At a clipped endpoint the dummy distance is zero,
forcing $V_i=0$, so the residual is exact. With the birth factors
fixed, interpolate each taper linearly before taking suffix minima.
Products with fixed metric entries, clipping, maxima, minima and
shortest paths on finitely many labels then give finitely many
affine cells. Solve the fixed point on each cell and check its
defining inequalities, using public priority on boundaries. These
operations on the prior select public data only. Store the solution
$x_i^j$ for this sector. In a passive sector
$x_i^j=y_i$.

Use hats $w_j(y)=(1-|y-jV|/V)_+$, through the first site above one.
On each coordinate solve
\[
 c_i=\sum_j w_j(c_i)x_i^j.
\]
The hats sum to one. Subtracting $y_i$ inside the derivative gives
slope at most $6D/V=o(1)$ since just two hats vary. The map
preserves $[0,1]$ and the box. Solve the affine equation on each
intersected cell and take the solution lying in it. This fixes
the bits and changes only positions in the working neighborhoods.

For each contributing sector include the contractions of the
snapshot high supports and the incremental lists in its padded
support region, capped at $K$. Use the central region through
$2V$ for comparison and taper outside it. Include $\chi$ on the
active working region. Write $\psi$ for the raw base with floor
defined below. Through $2U_0$, $r_{\min}h\le\psi(h)$ and
$\psi(U_0/4)\gg D\rho^{20}$, by the square root power
$1+0.000018s-\nu$ in birth units at $U_0/4$.
If $W_{il}>D\rho^{20}$ or $\widehat d_{il}>U_0$, use the ordinary
bound directly. The change of residual and the additive metric
error $O(D)$ are absorbed by $\xi W_{il}$.

Otherwise every hat used by either endpoint has both endpoints
inside its central region since the scalar gap is at most $16W_{il}$
and $D\rho^{20}=o(V)$. Extend $\alpha$ from each exterior as above
with slope $20\xi$ in $\max(r s_{il}^j,\chi(s_{il}^j))$ on active
sectors and $r\beta_{il}$ on passive ones. Consecutive differences
vanish on the preceding exterior in order of increasing coefficient.
For the two-witness route each unscaled witness distance is at
most a constant times the pair distance, so the added $\chi$ costs
$O(W_{il})$. The bottom term is paid by $\psi$ and $\chi$.
The cap cannot intervene since $K\gg D\rho^{20}$. Summing gives
increment error $P\xi W_{il}$. For the snapshot residual use the
stored supports, either directly or via the two current exterior
witnesses. Restriction to the region only increases depths.
For the snapshot high supports the direct and exterior proof
of the ordinary bound uses the second lists at high levels, whose unmatched bound
has no scalar summand. Low levels are paid by $\psi$ on this
range. Hence the old maximum is at most
$O(W_{il}+|x_i^j-x_l^j|)$ by comparability and the density slope.
Moving the small multiple of the residual difference to the left
gives
\[
 |(p_i^G-x_i^j)-(p_l^G-x_l^j)|
 \le P\xi(W_{il}+|p_i^G-p_l^G|).
\]
Average with the first endpoint's hats. The change of weights
costs $O(D/V)|c_i-c_l|$ after subtracting $y_l$. Use
$|c_i-c_l|\le16W_{il}$ and absorb the remaining $P\xi$ multiple
of the left side. At zero disagreement all direct routes cost
$O(|c_i-c_l|)$ with common coefficient data and no discrete floor
inside a zero class. Since $p_i^G=p_l^G$ the gap must vanish.
Against a bit, each transform and direct route costs
$O(d^G_{i\beta}+|c_i-c_\beta|)$, giving the dummy bound by
absorption.

\paragraph{Clearance and representations.}
The old system uses a common geometric midpoint on each surviving
slab, and $c_i$ elsewhere. Round monotonically to $\zeta$ fixing zero
and one, order by decreasing rounded position $q$, then by unrounded
position and then by birth order inside a slab. Every unmoved outside
label is beyond the slab end, and a moved label is separated by the
activation buffer since its displacement is at most $3D=o(V)$.
Thus the gap from a midpoint to an outside site is at least
$v/2-2\zeta\ge v/3$. An enlargement of length $2h$ for
$h<v/\rho$ meeting that midpoint sees only that slab. Across different
slabs the midpoint gap controls the sum of the participating lengths
within a constant, hence also the individual gap. For comparison with
a partially moved position, a point moved fraction $\lambda$ toward
the midpoint has distance at least
$(1-\lambda)v/(2000k)+\lambda v/2$ from either end. Use this
on the larger side. The opposite point stays on its side even
when moved all the way. This proof needs no neighbor ratio after
subdivision. For unrounded comparisons keep a dyadic reserve between
$v'_\sigma/(2\cdot10^5 k)$ and $v'_\sigma/(10^5 k)$, at least
$g_0$ for large $n$. Rounding equal positions preserves each outside
prefix by the unrounded priority. Every individual replacement in
the absence of motion is in the same interval. Thus the actual
preceding sets and both endpoints of a surviving slab are unchanged.
For the quotient on current parts query all distinct threshold
prefixes, with the empty and full sets. Integrating these values
over thresholds gives $U\le F_{\rm quot}(q)$ for its Lov\'asz extension.

A full repair deletes the affected grouped slabs permanently in
the old system. Marking, cover or class changes, snapshot changes
and full ordinary support tests require such repairs, including
already exposed slabs. On a sector change rebuild the computational
neighborhood with padding $30V$ (increased with the sector radii),
including entire incident slabs, old and new positions and all
intersected ties. Recompute each prefix whose set changes. A prefix
outside the interval has the same set by confinement of the changes.
Invalidate every incident window whose enlarged interval meets
this change, including its ends, using the three repair procedures
in Section~\ref{sec:p2-ramps}. A support insertion alone traces
supported sites and boundary paths without moving a position.
Only the unperturbed threshold prefixes above are required here.

For a passive individual exposure in the actual system keep the old
midpoint order and measurements. Call such a slab transient until
full repair or epoch end. Write $q_0$ for rounded old positions and
$q_1$ for rounded individual positions, using the individual birth
order inside a transient. Use the half mesh for
$q=(q_0+q_1)/2$ there. Elsewhere the two positions agree.
Read all internal prefixes of the old quotient order, its contiguous
expansion (each atom in individual order) and the individual order.
Let $g_0,g_1,g_{\rm ind}$ be the respective greedy vectors, placing
old totals at representatives. Read the old negative set as well.
These readings use the same outside prefix. Keep them until renewal.
For any old field $u$ replicated on atoms, convexity at the two
centers gives
\[
 J_q(u/2)\le J^0_{q_0}(u)/2,\qquad
 J_q(w)=F(q+w)+F(q-w)-2F(q),
\]
where $F$ is the expanded extension and $J^0$ uses the old quotient.
Indeed the individual order is tight at both endpoints and their
average. In sorting a contiguous expansion across slabs each swap
gain is a nonnegative mass times a gap, and the new gap is at most
a constant times the old one. Inside a transient, every prefix
intersects each atom in an internal prefix. Its price deficit is at
most $\lceil\log_2(2n)\rceil L_\sigma$ by partial assembly in the
stored minor. Integrating costs $PvL_\sigma$.

Keep a second actual copy for stationary exposure fields. On longer
transients put a plateau on the middle three quarters, tapering
linearly to zero at the ends with cap $k^{b-0.00003s}/n$.
The mixed positions are in the middle half up to one mesh unit.
On shorter transients $b\le0.5-0.00009s$, test at exposure and
before each use whether at some dyadic probability distance $h$
a matching inside the old atoms through $h$ has sum of rejected
masses exceeding $k^{-0.000003s}h$. Call the first such failure
severe and keep the mark. Use a third system with its own old
copy, measurements and renewal. In this system perform one full
stationary interval repair at severity and at each original full
passive repair. Enlarge on both sides by $k^{1-0.00004s}/n$,
including the slabs met, with plateau on the original interval
and linear taper in the enlargement of cap $k^{1-0.00009s}/n$.
Extend the taper even if the original slab was already individual.
Do not iterate the enlargement. The first system keeps its old
prefix readings. The third system has a subset of the first
grouped and transient lists, and only the two ends and the lattice
interior of this single rebuild are charged. No new transient
prefix sweep is made on its interior. The disjoint triggering
matchings cost $Pn\mathcal B k^{0.000003s}$ by terminal rejection.
Together with the ordinary triggers in Section~\ref{sec:p2-passage}
this fits $k^{1+0.000018s}$ repairs per epoch, using expiration
on the first excess. Stationary losses per band have power at most
$1+0.000018s+1+0.0000108s-b<2+0.00003s-b$.
All systems use the same incumbent. After fresh observations return
to identification and the live tests before further use. On reset
discard local lists, freeze new birth data and keep the permanent
signed records and the incumbent.
\end{proof}

\paragraph{Renewal of a transient price.}
Within a transient take the maximum of the fixed birth base at
the recorded arguments and the active auxiliary differences, keeping
separate coordinates for separate cells. This is an increasing
metric $d$ until full repair, since all labels are off cover and
new coordinates are added by maximum. Its positivity floor is
$d_*=1/(n\rho^3)$ on distinct classes. Use the direct metric
without dummy for zero-sum corrections. We prove the renewal
estimate here since it determines exactly which queries are needed.
Suppress the outside prefix, subtracting its value also from $U$.
Let $F$ extend the slab minor, $g=g_{\rm ind}$, $z=g_0-g$,
$R\ge v$ bound within-atom distances, and let $I$ be the integral
of $f_\sigma(\{q\ge t'\})-U$ over the internal span of $q$.
For $0<\alpha\le1$ we claim
\[
 \alpha\mathcal W_d(z)\le
 4\max_{\Lip_d u\le\alpha}(F-g)(q+u)+4I+O(RA_\sigma^\circ).
\]
For the measured costs round positive direct edge lengths upwards
to the next dyadic and close by shortest paths, retaining zeros.
The resulting metric is increasing and lies between $d$ and $2d$.
Use it also for the witness, halving the potential to ensure
feasibility in $d$ and allowing this constant in the estimate.
Read at installation and again only when the rounded optimum
doubles. With one coordinate pinned, enumerate vertices of the
rounded Lipschitz polytope and compare their pairings by
homogeneous signs. Polynomial aspect and the bounds
$\min_{i\ne l}d_{il}\|z\|_1/2\le\mathcal W_d(z)
\le\max d_{il}\|z\|_1$, also valid with the rounded metric
in all three expressions, give $O(\log n)$ choices, omitting $z=0$.
The last halved witness remains feasible and realizes at least
one quarter of the current optimum.

For such a witness $u$ put $w=q+\alpha u$. In each cell
$[jR,(j+1)R)$ let $S_j$ contain atoms with representative score
in $[(j-2)R,(j+3)R]$, and $B_j$ those strictly above that band.
Each threshold set is $B_j\cup Y$ with $Y\subseteq S_j$, using
unions of labels for $S_j,B_j$. With $S_j$ empty the integrand
of $g_0w-F(w)$ is nonpositive by quotient feasibility. Otherwise
read all such threshold increments over $B_j$ and the empty
increment. Write $m_j\le0$ for the least, attained at $Y_j$.
There are $O(j_\sigma)$ readings since each atom occurs at most
six times. The integrand is at most $\|g_0|_{S_j}\|_1-m_j$.
In a residue class modulo ten these lists are disjoint and can
be ordered with preceding sets $B_j$ by inserting intervening
atoms. Query their selected union. Partial assembly gives
$U\le f_\sigma(\bigcup_jY_j)\le\sum_jm_j+\lceil\log_2(2n)\rceil
L_\sigma$ in each class. The negative-set reading gives
$\|g_0\|_1\le A_\sigma^\circ$ by complementary feasibility.
Integrating yields $g_0w-F(w)\le O(RA_\sigma^\circ)$.
Also $(g-g_0)q\le I+O(vA_\sigma^\circ)$ by integration over
the span. Add $(F-g)(w)$ to obtain the claim. The other correction
$g_1-g$ is paid by the centered comparison and contiguous sorting
just proved. Sum the measured transport costs of both corrections
in $M_c$ and the integrals in $I_q$.

\paragraph{Reference bank updates.}
We give the local insertion rule for the old reference. Call a
stored list of choices of a grid origin and its associated pilot
readings a bank. For the augmented direct distance (base and auxiliary
differences) use the separating fields constructed below, scaled by
a common inverse logarithmic power for the centered comparison.
Take dyadic meshes $l$ from four down through $n^{-4}$. Shift each
plain boundary $jl$ independently in $[0,l/4]$. In each bin grid
both signed scores $q_0\pm u$ at mesh $l/P_1$ with common uniform
origin, $P_1$ a sufficiently large dyadic logarithmic power.
Use a dyadic lattice finer than $n^{-B_0}$ for scores and the
midpoints of its cells for origins, dividing every period exactly.
Thus a signed grid separates two scores with probability their
intervening lattice length divided by the period, capped at one.
For a plain boundary intersect that interval with its shift
range before dividing by the range length. Use a common
rounding on equal classes, with error negligible compared with
the least mesh and positive distance. Omit fields
below slot tolerance. For an auxiliary value $y$ use at this mesh
the coordinates
\[
 \frac l p\left(\operatorname{dist}(y+jp/4,p\Z)
            -\operatorname{dist}(jp/4,p\Z)\right),\qquad 0\le j<4,
\]
for dyadic $p$ from $l$ through eight times the larger of $l$ and
the span. They vanish at zero and have magnitude at most $l$.
For a gap at least $l$ choose $p$ between four and eight times
the gap. One phase has no turn in its interior and gives gap at
least $l/8$. Initialize a multiplier per cell, one on cells present at
initialization and zero at a later activation. On each subsequent
repair take the maximum, for already active cells only, with a
tent one on the repaired interval and decreasing to zero over
distance $l$. Multiply the phase coordinates by this multiplier. This adds
scalar slope at most one and preserves the depth bound.

Keep an unknown set $U_0'$ of old quotient labels. When a new
auxiliary entry becomes active query the two prefixes for each
affected label and remove it from $U_0'$. On invalidation by full
repair restore the label and promote its fields at all meshes.
Thus unknowns have full multipliers. Use the original label set
of a quotient item in every oracle query. Write $g_0$ for the
greedy vector in the original reference order on these items and
$\widetilde g_0=\sum_i g_0(i)(e_i-e_\star)$. The following
construction also applies separately on the severe copy.

\begin{lemma}[Local bank price sampler]\label{lem:p2-bank-sampler}
Let $T_+^0$ be transport of $\widetilde g_0$ in the old augmented
metric with dummy closure, and $J_0$ the sum of centered widths of
its separating fields, including the auxiliary comparison fields.
There is a measured cap $M_0$ such that, on valid preparations,
\[
 T_+^0\le M_0\le P(T_+^0+J_0)
 \le P\left(T_+(g)+M_c+B+B_{\rm sl}
                 +\sum_{\rm transient}v_\sigma A_\sigma^\circ\right).
\]
For any fixed accuracy exponent $b_0$, a fresh draw uses $P$
queries and returns a signed pair of absolute coefficient times
distance at most $M_0$, with conditional mean within
$n^{-b_0}M_0$ of $\widetilde g_0$ in one-norm. At zero cap return
zero. The preparation uses $P$ queries per visited tree node
including renewed local combinations.
\end{lemma}

\begin{proof}
A signature records the plain bin and every signed slot. Let
$C_l(i)$ be the class at mesh $l$, and $a_i^*$ the direct
dummy length. Map a class $C$ to $r_l(C)=\star$ if it has no
unknown or $\min_{i\in C}a_i^*<l$, otherwise to its first unknown.
Use an initial constant dummy map. For a nonempty intersection
$E=C\cap C'$ of fine and preceding classes set
\[
 v_E=\1_{\{E\cap U_0'\ne\emptyset\}}
       (e_{r_l(C)}-e_{r_{2l}(C')}),\qquad E_l(i)=C_l(i)\cap C_{2l}(i).
\]
By subtraction of opposite slots and the separating fields,
two unknowns of one class have direct distance at most $Pl$.
Indeed an auxiliary gap at least $l$ is detected by a phase above,
and the plain bin controls the scalar. The floor code separates
distinct classes at the finest mesh. If the image is dummy in a
class containing an unknown, scalar proximity bounds its dummy
distance by $Pl$. Routing through an unknown of $E$ therefore
bounds the length of $v_E$ by a fixed upward dyadic $R_l\asymp Pl$.
At the terminal mesh every unknown maps to itself. Work on the
positive-distance quotient, identifying zero dummy links first.

The required correction to $\sum_{l,E}g_0(E)v_E$ has coordinate
at $a$ (including $a=\star$)
\[
 z_a=\sum_{i\notin U_0'}g_0(i)
 \left(\1_{\{a=i\}}-\1_{\{a=\star\}}-
 \sum_l\1_{\{E_l(i)\cap U_0'\ne\emptyset\}}
 \left(\1_{\{a=r_l(C_l(i))\}}-
       \1_{\{a=r_{2l}(C_{2l}(i))\}}\right)\right).
\]
Indeed for unknown $i$ the inner differences telescope without
any omissions. This subtracts even a known contribution sent
on just one mixed intersection. Compute the minimum cost $Z$ for
$z$ with upward dyadic edge lengths and shortest-path closure.
Cancel opposite arcs and perturb around each undirected cycle
in a nonincreasing cost direction until an arc vanishes. Thus
enumeration of forests suffices, with signed subtree sums for
flows and homogeneous comparisons for cost. Draw proportionally
to absolute flow times length and return the oriented pair times
$Z$ divided by length. This has exact mean $z$.

\emph{Local orders.}
Intersect the two plain bins first. Each resulting interval $I$
is consecutive in the original order. Contract exactly the union
of the preceding intervals. Within $I$ count membership in all
upper slot masks of both levels, ignoring constant masks. The
count has range $P$ by cancellation of opposite scores, even
when the slot numbers are large. Let $E_I$ be the sum of the
mask deficits $f_I(S)-g_0(S)$ in this minor. It is used only
in the proof. Sort stably in decreasing count and within each
count group $G$ collect the intersections $E$ stably, putting
those with $\min_{i\in E}a_i^*\ge l$ last. Call this suffix
eligible. It includes every nonzero displacement and is fixed
without knowledge of $U_0'$. Let $y$ be the resulting greedy
vector. Use Proposition~\ref{prop:zhu-imports}(6) on each
eligible suffix quotient by $E$, contracting the preceding
intervals, earlier groups and the ineligible part of $G$.
Its ordered coordinates are exactly $y(E)$. Write $A_G$ for
the absolute pilot cap and $P_a A_G$ for its pathwise magnitude
bound, with a fixed logarithmic $P_a$.

Here are all paths used to recover $g_0-y$. A forward swap
delaying $i$ behind $j$ contributes $\lambda(e_i-e_j)$ to
old minus new, with $\lambda=\Delta^{P'}(\{i\},\{j\})$.
For two side lists $U,V$ in their induced orders the cell prefix
$P'$ is the actual outside set followed by both strict side
prefixes. This is the preceding set when the two labels cross
in a stable promotion. The full grid has mass the symmetric
width of the bit cut. Sample it by four-corner bisection and
return zero for a cell not crossed. Reversing a path negates
its contributions.
\begin{enumerate}
\item In each terminal block of the stopped tree below (in
particular each reached position tie), take both the input order
and its stable count sort to a common order by stable promotions
of the signature bits, least significant first. They agree
within each signature. Reverse the second path. Use the true
original preceding set of the block on both paths, updating
the induced side orders after every pass. The scalar cap is
twice the sum $H_I^{\rm bit}$ of the measured bit widths over
these blocks, since a full grid mass is independent of its
internal orders.
\item Merge the count-sorted blocks up the binary tree. Exchange
adjacent strictly inverted runs, keeping equal counts stable.
The prefix is all original items preceding the node followed by
the runs already ahead of this adjacent pair in the current merge.
Read each rectangle mass by four queries. Their sum $H_I^{\rm m}$
is at most $E_I$. Indeed the count objective gains at least
the exchanged mass, the net gain in each initial block is
nonnegative, and the sum of the fixed mask values bounds the
objective by feasibility. There are at most $P$ run pairs per node.
\item Within each $G$ collect by stable promotions of the bits
of the target class rank. Use the preceding groups in the sorted
order and the whole outside prefix of $I$. The cap $H_I^{\rm c}$
is the sum of the measured full bit widths in these group minors.
\end{enumerate}
In the last step write $d_G$ for the maximum symmetric width
on unions of intersections in $G$. We have $\sum_G d_G\le P E_I$.
Indeed the sum of the local mask deficits is at most the remaining
global deficit by diminishing returns, and the local sum $e_G$
is invariant under internal reorderings by constancy of the count.
Compare any two orders agreeing within intersections. Repeatedly
promote the same uniformly chosen nonconstant mask in both orders.
With $m$ masks the expected absolute change in either order per
pass is $2e_G/m$. After $\lceil4m\log(2n)\rceil$ passes every
distinct signature pair has been separated with probability at
least half by the union bound. On this event the orders coincide.
The triangle inequality bounds their original distance by $Pe_G$,
also trivial for $m=0$. Put a prescribed union first and last
to bound $d_G$. In particular $H_I^{\rm c}\le P E_I$, and the
suffix width is at most $d_G$ by extending its extreme orders.

\emph{Cap and draw.}
Use the following linear forms on the selected branch:
\[
 \begin{aligned}
 H_l&=\sum_I\left(2H_I^{\rm bit}+H_I^{\rm m}+H_I^{\rm c}\right),\\
 C_l^*&=R_l\left(P_a\sum_G A_G+2H_l\right),\qquad
 C^*=Z+\sum_l C_l^*,\qquad M_0=2C^*.
 \end{aligned}
\]
Here the sum over groups includes all intervals at the level.
Use a mixture proportional to the displayed nonnegative contributions
to $C^*$, skipping zeros, dividing the chosen output by its
selection probability. An absolute draw at $E$ multiplies its
signed scalar by $v_E$. For a grid of mass $H$ draw a cell by
mass. A retained correction $\lambda(e_i-e_j)$ requires
$\lambda(v_{E_l(i)}-v_{E_l(j)})$. Return $2H v_{E_l(i)}$ or
$-2H v_{E_l(j)}$ fairly, reversing signs on a reversed path.
The cell probability $\lambda/H$ gives precisely that correction.
All inverse probabilities cancel the corresponding scalar caps,
leaving only the common scale and public factors. On every path
the distance cost is at most $C^*$. The sole bias on valid pilots
is at most
\[
 2n^{-B_1}\sum_{l,G}A_G
 \le 2n^{-B_1} C^*\max_l R_l^{-1}.
\]
The factor two bounds the one-norm of each displacement.
A relative error $\varepsilon'$ in a mixture, if implemented
with rounded probabilities, costs at most $2\varepsilon'C^*/h_*$
in one-norm for least positive edge length $h_*$, by conditioning
on the selected path. Use exact ratio coins here. Both inverse
length bounds are polynomial, as is the diameter. Choose $B_1$
so the bias is at most $n^{-b_0}C^*$ and its transport at most
$C^*$, routing the balanced error via one vertex. At zero cap
every valid absolute target and all retained corrections vanish
in the projected sum and $z=0$. The triangle inequality gives
$T_+^0\le2C^*$ in all valid cases. Only one forest edge, pilot
or logarithmic rectangle descent is needed per fresh draw.

\emph{Upper estimate and renewal.}
Let $D_l^*=\sum_{E\ {\rm eligible}}|g_0(E)|$. The path bounds
give $\|g_0-y\|_1\le2H_l$, so valid pilots cost at most
$P(D_l^*+H_l)$ in scalar units. The forest costs at most
$2(T_+^0+\sum_l R_l D_l^*)$ by the correction identity.
We prove the existence of a stored assignment with
\[
 \sum_l l(D_l^*+H_l)\le P(T_+^0+J_0).
\]
For the first term split $g_0$ at each mesh by the hats
$(1-|q_0/l-j|)_+$, balancing each part at a local dummy
with dummy lengths truncated at $l$. Split a global flow by
the minimum endpoint hat weight and send differences to the
local dummies. The sum of the differences is
$O(\min(1,|\Delta q_0|/l))$, so the local optima sum to
$O(T_+^0)$ per mesh. Use direct edges and dummy edges before
closure. For each such local optimum a direct edge contributes
to the absolute class sums only if separated, at most twice
its mass. Separation requires a plain boundary or a signed
slot boundary of one of the two levels between its scores.
Test every possible incident bin in advance. Each event has
probability at most $P$ times the direct length divided by $l$
by the grid density and field slopes. A contributing dummy edge
has truncated length $l$ by eligibility. This proves the desired
mean bound independently of which eligible images later vanish.

For $E_I$ use the same signed origins. In a fixed padding
containing all possible incident bins, the local deficit of a
restricted mask is bounded by its deficit in the padding:
sum the local deficits over the consecutive partition by
diminishing returns and discard the other nonnegative terms.
Integrating a boundary of intensity $P/l$ gives at most $P/l$
times the padded centered width after summing both signs.
The stopped bit estimate in Section~\ref{sec:p2-ramps} gives
the same bound for $H_I^{\rm bit}$. The padded intervals have
bounded overlap per mesh and their local widths sum to at most
$PJ_0$ by the same restriction argument, integrating thresholds.
For auxiliary phase fields use the centered comparison of
Proposition~\ref{prop:zhu-imports}(4) after inverse logarithmic
scaling. Their direct slopes and the tent slopes are bounded
in the augmented distance. This proves the mean estimates.

Assign each boundary event to its own origin, including all
possible incident hats and fixed paddings. Use the full aligned
trees in those paddings for the bit and work tests, independently
of where the other plain boundaries fall. For each fixed hat
sum the separated masses of its fixed optimal flow before
testing, including all edges charged to this origin. Likewise
sum the deficits by padding and the work by tree. Each variable
has only $P$ such nonnegative tests. Markov with $4P$ times each
mean (increasing $P$ to dominate the test count) gives simultaneous
success with probability at least $3/4$, including the public work
bound. A zero mean gives zero almost surely. Store $P$ independent
trials per variable, discarding excessive trees before readings.
Keep all combinations at each intersection: two levels involve
only constantly many plain boundaries and bin origins. Enumerate
global assignments minimizing $C^*$ including the forest.
The good trials need never be recognized. A union bound over
fresh starts and all prepared local pilots suffices.

Use local witnesses fixed by the hat data and restrictions of
the fields at creation. Renew the incident variables whenever
these data, the prices or the underlying prefix sets change,
including both end paddings, and refresh all combinations
incident to a renewed variable. No neighboring choice changes
a fixed padding test. For the hats one may use the metric on
the frozen bank fields (maximum of their differences and the
scalar term, with dummy lengths as above), so a later auxiliary
insertion with multiplier zero changes no witness. This metric
is dominated within $P$ by the current direct metric, which
suffices for the flow splitting bound. One can equivalently
test the two levels together on their union of fields.
Making a price known changes only images and the explicit
forest. Conservative eligibility and the stored order do not
change. Thus minimization after any repair uses only the stated
local readings, and the fresh-draw and error proofs apply anew.

Finally the width comparison for the copies below gives
$J_0\le P(B+B_{\rm sl})$. To compare transport, test any old
unit potential, pulling it back to actual representatives.
Outside transients the distances agree within $P$. At transient
representatives the direct and exterior routes of
Section~\ref{sec:p2-passage} give the same comparison with
additive $P(v_i+v_j)$, where $v_i=v_\sigma$ there and zero
elsewhere, also for the dummy. Indeed changing the scalar
argument costs $O(v_i)$ in each scalar slope, and distances
between different sites control their displacements by clearance.
Thus the intervals of radius $Pv_i$ about the prescribed values
admit a $P$-Lipschitz selection in the actual metric: take the
minimum of the upper ends plus $P$ times distance, including
the pinned dummy. Pairing the errors costs at most
$P\sum v_\sigma A_\sigma^\circ$ by the negative-set readings.
The selected potential pairs against the actual reference and
the zero-sum corrections of cost $M_c$. Duality proves the last
inequality.
\end{proof}

\paragraph{Ordinary sampled thresholds.}
Freeze the score table as a function of the input, its public masks,
predecessor predicates and incumbent before sampling. Give ineligible
entries score zero. At rank power $h$ and reading power $j$ use a
common dyadic inclusion rate $\pi\in[k^{-j},2k^{-j}]\cap[0,1]$.
First on a positive descent finish at solve power $j$ if
$r_{\rm in}\le f_0+j$. Otherwise, if the incoming certified
power $r_{\rm in}$ is at most $h$, pass all qualifiers as hits, retaining the smaller count. Next, if the
whole original domain has fewer than $4\lceil k^h\rceil$ members,
pass all qualifiers with this actual size bound. Neither test
requires a threshold. Extend the last position band and unconditional
pass-all entrance to $C-1+5t$, retaining the true count until
a smaller certificate applies. The initial unthinned path costs
$Pk^{C-1+j+5t}$, hence summed information $Pk^{j+5t}$ at rate
$Lk/n$ up to the corresponding subpower factor. This does not
increase the improving population. The pressure allowance still
satisfies $1+0.0000055s+11t<x$.
When neither pass-all rule applies and the path has not finished,
take the $\lceil2\pi k^h\rceil$-th largest qualifying
sample score, zero if absent. The probability of drawing this many
among the first $\lfloor k^h\rfloor$ is at most
$\exp(-\Omega(\pi k^h))$ by the upper binomial tail. The probability
of fewer than this many among the first $\lceil4k^h\rceil$ is at
most $\exp(-\Omega(\pi k^h))$ by the lower tail when this
many qualifiers exist. Otherwise the strict count is automatic.
Pad a short first list for the upper tail. Thus a positive
threshold is reached by at least $k^h$ entries, and at most $4k^h$
strictly exceed it, up to outward integer rounding. Equal scores only enlarge the weak lower list.
These tests use $\pi k^h\gg\log^2(2n)$, or read the whole rank
list when that bound is unavailable and its size permits it.
The two tails and the without-replacement version used for training
are proved in Section~\ref{sec:p2-process}. On every effective
hit transition of rank $h'$ put $p_{\rm out}=h'-f_0$,
using $p_{\rm out}=j$ at the finish. Include a short pass lowering
the count. On a fresh membership sample thin the hits independently
at rate $k^{j-p_{\rm out}}$, rounding both rates upwards to
dyadic powers and clipping at one. The product lies between
$k^{-p_{\rm out}}$ and $\min(1,4k^{-p_{\rm out}})$.
Query all returned sets.
The hit count gives $Pk^{f_0}$ expected solves, or at most
$Pk^{f_0+\delta}$ allowing a predecessor step
$\delta=0.000002s$ ($0.000001s$ on secondary steps), affordable
since $f_0+a_0=C-1-0.00027s$. Missing the lowest
$Pk^{p_{\rm out}}$ improving hits has probability at most
$\exp(-P)$ by independence. Keep the last effective count and
solve certificates through unchanged pass-all and entrance steps, and the
incoming certificate on a conditional miss. At the next effective
descent $h\ge h'-\delta$ the inherited improvement power is thus
at most $h'-f_0\le h-f_0+\delta=p$, with the terminal sample
at $p=j$ on at most $Pk^{f_0+j}$ hits. At the unconditional
entrance use $a_0\le C-1+5t-f_0$ before the first decrease.
On an initial miss restore the birth bounds. Impose the virtual
tests before advancing. Use the
larger predecessor events in every watch. For a proper partial tie
at powers $a,y$ take the largest $\lceil k^{a-y}\rceil$ absolute
entries or all if fewer, before analytical anchors. For agreement
on a whole atom complete its increment by a contiguous greedy
chain for analysis, since internal differences pair to zero there.
Trained scores use the separate replacement statistics of
Section~\ref{sec:learning}. A short trained sample declares the
entire frozen qualifying set $\mathcal S$ to be hits, testing
unexamined memberships lazily.

\subsection{Density calendar and two-phase off-diagonal crossings}\label{sec:p2-density}

We construct the base promised in the center calculation. The
density tests have two uses. Low population limits the number of
moving labels in an order comparison. High population supplies many
copies of a contrast in the movement estimate. The two uses require
different radii.

\paragraph{Distance coordinates.}
Set
\[
 \begin{gathered}
 A=C/2-0.5-0.0000001s,\quad c_*=0.015s,\\
 S_{\rm site}=2+0.00003s,\quad S_{\rm clip}=2+0.00004s.
 \end{gathered}
\]
For a disagreement probability $h$ put
\[
 \begin{gathered}
 \psi_c(h)=\min(k^{-1-0.0000001s}h,
                      k^{-0.00000001s}\sqrt{h/n}),\\
 \psi(h)=\min(h/\rho,d_*)+\psi_c(h).
 \end{gathered}
\]
Use the progressive clips specified below on $\psi_c$. Keep the
floor separately. The transforms are increasing with nonincreasing
ratio to $h$ and hence subadditive. For nonnegative multipliers
$u_i$ and a pseudometric $m$ bounded by $H$ use
\[
 \mathcal D(u,m,H)_{il}
     =H|u_i-u_l|+\min(u_i,u_l)m_{il}.
\]
Integrate over levels of $u$. Above a level use $m$ on the active
labels and put the remaining labels at a single point at distance
$H$ from all active labels. This proves the triangle inequality.
The result dominates $\max(u_i,u_l)m_{il}$.

At a scalar argument $y$ and label $i$ use the birth population
$\{(l,y_l)\}$, including multiplicities. A test of power $u$,
scalar radius $b_S$ and disagreement radius $T$ uses the maximum
of $|y-y'|/b_S$ and $\beta_{il}/T$, dropping the latter in a
scalar test. Let $E$ be the closed set of points with at least
$m(u)=\lceil n/k^u\rceil$ labels within $1/100$ in this metric.
Use factor $n^{-20}$ on $E$, rising exponentially to one at
distance $1/100$ from $E$, then constant. Use one for empty $E$.
Interpolate the exponential linearly in its argument at spacing
at most $1/\log^2(2n)$. The logarithmic slope is $P$ by the
mean value theorem. Nonmaximality gives $m(u)$ witnesses within
$1/40$, whereas $m(u)$ labels in a ball of radius $1/100$ force
the minimum.

\paragraph{The calendar.}
Take dyadic probability scales $S_{\rm dist}$ through
$k^{-1-0.000015s}$, inserting that endpoint, and put
$R=\log_k(1/S_{\rm dist})$. Include $R=0$ with the first band.
Divide the range into intervals $(P_0,S]$ with
$S_0=\min(S,1)$ and $0<S_0-P_0\le0.006s$, inserting
$0.5-0.003s$ and ending with $(1-0.006s,1+0.000015s]$.
In this subsection $q$ as a list index is distinct from the
position vector, and $B$ denotes the witness exponent locally.
For each band run $q$ from zero by steps at most $0.0001s$ through
\[
 \begin{split}
 q_L&=\max((1-S_0)/2,(1+S_0)/4-0.008s),\\
 Q&=\min(q,(1-S_0)/2),\qquad B=1+0.0073s+Q,\\
 u&=1+0.006s-S_0-Q,\qquad b_S=k^{-B}S_{\rm dist}.
 \end{split}
\]
Insert $(1-S_0)/2$, the switch to raw payment at scalar failure.
At index $d_i=q+\lambda_i$ the ceiling is $k^{-A-d_i}$.
The scalar end has power $u$ and offset
$\lambda_{\rm end}=0.5+0.0000003s-u/2-q$. If nonpositive, use
only that test with ceiling $k^{-A-q}$. In this case
$1+0.0000006s-2q\le u$. Otherwise start at zero and insert
the exact scalar endpoint even inside the first mesh interval.
Before it use product power $u_i=1+0.000001s-2d_i$ and radius
$T=k^zS_{\rm dist}$. Replace a product with $T>1$ by a scalar
test of the same population. Use ordinary offset steps at most
$0.0000001s$ with $z=0.006s$ through $0.0054s$ and up to the
first transition. If the end exceeds $z-0.0005s$, insert that
offset and change radius there to
\[
 z'=\min(2(z-0.0005s)+0.005s,0.5-0.002s).
\]
Keep this product through the next transition, then repeat, stopping
at scalar. One may omit intervening product indices after a jump,
using just the transition indices. Use this latter convention.
The maximal end is $0.5-0.0029997s$, since $Q\le q$ and $S_0\le1$.
At $q_L$ it is at most $0.0050003s$ by substitution. Thus the
last list uses only the initial radius and all jumps terminate.
At equality with a transition use the scalar end. The product
at a jump satisfies $z'-2(d_i-q)\le0.005s$.

For each list index $i$ let $\omega_i(l,y)$ be its ceiling times the minimum
of the factors from this index through the end of its list,
floored at $1/(k^2\sqrt n)$. Use separate suffixes for different
lists. Include $\mathcal D(\omega_i,\min(\widehat d,S_{\rm dist}),
S_{\rm dist})$. On entering each new radius and the scalar end
include also the truncation at
$H_i=k^{d_i-q+\eta_i}S_{\rm dist}$, replacing both occurrences of
$S_{\rm dist}$ in this coordinate by $H_i$. The population tests
and suffix factors always use $\beta$, even when the distance
in the product is $\widehat d$. Here $\eta_i$ increases
strictly from zero with total at most $0.000003s$, divided among the
transitions. Each extended radius is inside the preceding product
radius by a power. Once the product test is scalar, no further
label extension is needed. The span is at most
$k^{-A-q+0.000003s}S_{\rm dist}$, so scalar slopes are at most
$Pk^{B-A-q+0.000003s}=o(1)$.

Take the maximum of the scalar gap divided by 16, the floor,
the clipped raw coordinates and these coefficient terms. Use
$\beta,y$ at birth, $\widehat d,c$ on individuals and
$\widehat d,q$ at rounded positions. Before restriction to
representatives take all exterior minima on birth labels.
Add the sector coordinates below by maximum. Denote the base by
$D_{\rm base}$ and its augmentation by active auxiliary absolute
differences by $D_+$. The full payment distance takes the maximum
also with the support contractions, then applies the specified
span caps on the corresponding copies and the dummy closure.
In particular a truncation of a copy leaves the original base
available. For internal birth comparisons the separate truncated
transform is $D_*(d)=\min(d,\sqrt d,k^{1-0.0002s})$ in birth
units. The active tuple transform is $D_a$ of the preceding
subsection, evaluated at $n d^G$ when using retained birth units.

\begin{lemma}[Density and motion]\label{lem:p2-density}
Suppose a contact compares two freely orderable lists of tiles
(groups of equal slots), of total population at most $N$, with
anchor separation at least $s_*$ across lists. Suppose moving tile
diameters are smaller than $s_*$ by a sufficiently large logarithmic
factor and every ball of radius $4t'$ has population at most $M$,
where $t'\ge s_*$ and $t'/s_*\le n^{O(1)}$. The crossing can be decomposed into $P$ phases
with the ratio of square root moving population to separation
bounded by
\[
 P\left(\sqrt M/s_*+\sqrt N/t'\right).
\]
For the calendar above the product and scalar witness entry powers
are at most $2+0.013315s$. The stopped ordinary matching count
at each coefficient is at most
$L\min(n/(\xi r)^2,n^2\xi^{-2}k^{-1-\Omega(s)})$.
For an experiment with expected ordinary and joint information
$Lk/n$, the expected change of retained contrasts, in units of
the augmented distance on representatives, is power-small,
simultaneously over pairs. Progressive clipping through
$S_{\rm clip}$ and the auxiliary routing below preserve these
bounds.
\end{lemma}

\begin{proof}
\emph{Two crossings.}
At a fixed preceding set $P'$ the mass of crossing disjoint sides
$A',B'$ is
\[
 f(P'\cup A')+f(P'\cup B')-f(P')-f(P'\cup A'\cup B').
\]
It is nonnegative and independent of both internal orders.
Splitting either side into consecutive pieces telescopes this
expression with preceding pieces added to the prefix. A positive
mass therefore admits proportional descent by four readings per
split. Return zero at zero mass.

Assign anchors to the first center of a uniform random permutation
within a common radius uniform in $[t',2t']$. Bin by distance
to the complement of the assigned part, using dyadic bins $[r,2r)$
with bottom $s_*$ and top $t'$, pooling the tails. For each anchor
the probability that its $2r$ ball is cut is at most
$P r/t'$. Indeed a center of distance rank $j$ can be the first
one in the boundary annulus only if the radius is in an interval
of length $4r$ and the center precedes the $j-1$ nearer centers.
Sum $4r/(jt')$ over $j$. By Markov and a union bound choose a
partition with every bin size at most $PNr/t'$, using the trivial
bound at the top. Cross the bin pairs in grid order and in each
pair order both lists by part. Bisect the common index range.
From $A_1 A_2 B_1 B_2$ cross $A_2,B_1$, process the two diagonal
blocks in parallel and finally cross $A_1,B_2$. Diagonal leaves
have population at most $M$ by part diameter. At an off-diagonal
node, with larger bin radius $r$, both lists together have size
at most $PNr/t'$ and separation $\Omega(r)$, using the given
separation at the bottom.

Inside each such crossing repeat the partition and bisection
on its two sublists. Preserve its outside prefix as a set.
Second diagonal leaves again use the local count. At a second
off-diagonal crossing of larger bin radius $r'$ retain \emph{both}
separations. The bound is
\[
 \frac{P\sqrt{Nrr'}}{t'\max(r,r')}\le\frac{P\sqrt N}{t'}.
\]
Group by both pairs of bins, both bisection depths and the side
crossed first or last, including diagonal leaves separately.
In a phase the intervals are disjoint. Their permutations and
insertion cuts can be chosen simultaneously, since earlier intervals
enter later prefixes only as sets. The first mass is unchanged by
both descents. Each partition uses $O(\log n)$ bins by the
aspect hypothesis, also on the inner sublists with the same
endpoints. Hence the depth and bin tuples give $P$ phases.
Here the bottom separations use bounded powers of $k$, dyadic
scales through the lattice floor and logarithmic divisors, and the
radii are bounded, so this hypothesis holds.

\paragraph{Common endpoint and contact populations.}
Write $H_i$ here for the row's truncation, ordinary or extended.
Include the coordinate $H_i \omega_i$
and products of $\omega_i$ with clipped separating fields through $H_i$,
including that scale. Their differences control $\mathcal D$ within
$P$. First pay the coefficient difference, then subtract its product
with one field value to recover the smaller coefficient times the
field gap. For a fixed scalar argument the logarithmic variation
on changing labels is at most $P\beta_{il}/T$ for the smallest
product radius still in the suffix. Thus up to $T/P$ the coefficients
are comparable and the scaled difference is bounded by
$P \omega_i(l,y)\min(\beta_{il},H_i)$, since $H_i\le T$. A scalar-only
suffix has no such variation. Beyond $T/P$ the coefficient at a
common endpoint in the next suffix is at least $k^{d_i-d_j}$ times
the earlier coefficient there, for next index $d_j$ entering the
larger radius. Its extended truncation covers the earlier span
because $\eta_j>\eta_i$. More explicitly, for an exterior pair
$(l,m)$ with $\beta_{lm}\le2\beta_{il}$, move the scalar argument
to that of $l$ first. If the coefficients at $m,l$ are not comparable,
pass to the next suffix. Until they are comparable, every skipped
radius is at most $P\beta_{lm}$, and the last extended truncation
is below that radius divided by a power. The last coefficient at
$l$ times its truncation therefore pays the earlier coefficient
at $m$ times its span, within logarithms. This proves the common
endpoint bound used in the two-exterior route. The scalar errors
are paid by the corresponding scalar gaps.

For either truncation $H$, fix the two multipliers and denote
the products $\mathcal D(\omega_i,\min(d,H),H)$ for $d=\beta$
and $d=\widehat d$ by $\mathcal D_{\rm birth}$ and
$\mathcal D_{\rm stored}$, respectively. For a universal
constant $C_{\rm met}\ge1$ we have
\[
 C_{\rm met}^{-1}\mathcal D_{\rm birth}-O(k^{-A}D)
 \le \mathcal D_{\rm stored}
 \le C_{\rm met}\mathcal D_{\rm birth}+O(k^{-A}D).
\]
Indeed truncation preserves the two-sided snapshot comparison,
the smaller multiplier is at most $k^{-A}$ and the coefficient
difference term is unchanged. Varying the scalar arguments
separately costs at most twice $H$ times the sum of the
multiplier changes, controlled by the scalar slopes above.
For slot stability we use the clipped cone extensions below,
which agree with the birth maps off cover. Their chosen values
change by $O(D)$ before multiplication, hence by at most
$O(Pk^{-A}D)=o(\zeta)$ after multiplication and summation,
since $A>x+15t$. This additive estimate concerns field values
at fixed scalar arguments. The metric comparison retains both
constant factors.

At a fold of height $h$ whose two scores differ by at least $h/P$
before folding, the scalar gap is $O(h)$. Subtract the scalar
variation first. Bin tiles by dyadic maximum coefficient $a'$.
For the larger class the remaining gap forces the stored
product to be at least $h/P$. By the upper comparison the birth product
is at least $h/P$ as well, enlarging $P$ if needed. The
birth product is at most $Pa'\min(\beta_{il},H_i)$ at the
common scalar argument, by the slope bound through $T/P$
and $H_i\le T$ beyond it (with constant coefficients across
labels for a scalar suffix). Thus $h\le Pa'H_i$ and the cross
separation is at least $s_*=h/(Pa')$.
Conversely, equal slots at mesh $h/P_1$ bound the stored
product from an anchor of coefficient comparable to $a'$ by
$Ph/P_1$ using the separating coordinates. Since the birth
product dominates the larger multiplier times the truncated
birth distance, the lower comparison gives
\[
 a'\min(\beta_{il},H_i)\le Ph/P_1+O(Pk^{-A}D).
\]
The additive term is smaller than $h/P_1$ by a power at every
lattice fold. Taking $P_1$ sufficiently large makes the right
side smaller than $a'H_i$ and gives diameter smaller than
$s_*$ by any prescribed logarithmic factor. Indeed the ratio
is at most $P/P_1+O(Pk^{-A}D/h)$ by the triangle inequality
through the anchor. Use the same comparison before division
by the next coefficient below.
If the coefficient is at its floor within a constant use the raw
bound. Otherwise its suffix supplies the population restrictions
throughout the padded interval, since $Ph+D+w=o(b_S)$.
At a product radius $T$ use $t'=T/10^5$. A neighborhood of
radius $4t'$ about a larger anchor has at most $m(u_i)$ labels
by the low-region test. At the scalar end this bound holds on the
whole interval with $u$ in place of $u_i$.

For precision about unequal classes, split off opposite tiles having
no individual within $T/P$ of a larger anchor, and move the larger
side against them at that separation. For every remaining tile
use such a near individual as anchor. At the next suffix both
anchors have comparable coefficients by the logarithmic slope.
The larger side's next coefficient is at least
$a'k^{d_i-d_j}/P$. For an ordinary coordinate the slot error
divided by this coefficient is at most
$Ph k^{d_j-d_i}/a'\le Pk^{d_j-d_i}S_{\rm dist}
\le Pk^{d_j-q}S_{\rm dist}$. For an extended coordinate the
corresponding bound is
\[
 Ph k^{d_j-d_i}/a'\le Pk^{d_j-q+\eta_i}S_{\rm dist}.
\]
At a genuine radius transition these bounds are below the next
truncation $k^{d_j-q+\eta_j}S_{\rm dist}$ by a power, since
$\eta_j>\eta_i$ (use $\eta_i=0$ for the ordinary estimate).
Thus the equal slots bound the actual diameter on both sides.
Moreover $d_j-q\le z-0.0005s$ also at a shortened scalar end,
and $0.0005s-0.000003s=0.000497s>0$, so the diameter is
power-smaller than $T$. Apply the two crossings at the
outermost radius first and repeat within diagonal leaves towards
the smaller radii. At an intermediate transition the total count
is the next population, by the enclosing diagonal ball or the
scalar bound. Off-diagonal and separated unequal classes therefore
cost, after multiplication by $h$, at most the power
\[
 C/2-A-q-u_j/2-z+0.000003s.
\]
For a product successor this is at most
$d_j-q-z+0.000003s$, and for a scalar successor at most
$\lambda_{\rm end}-z+0.000003s$. Both are negative by the
transition padding. At a diagonal leaf the power is
$C/2-A-d_i-u_i/2=-0.0000004s$ on products and at most
$-0.0000002s$ on scalar ends. The extended coordinate uses
the same diagonal calculation since $h$ cancels against its
actual inverse separation. A single scalar test needs only
this last calculation. The recursion has bounded depth for
fixed $s$.

\paragraph{Stopping and the last failure.}
Use the permanent weighted Huber arrays of
Section~\ref{sec:p2-process}, one for each test and dyadic
enlargement, including the progressive clips. There are $P$
arrays by the fixed meshes and logarithmic scale ranges. Register
an ordered pair once at first ordinary entry through $2T$, before
freezing an experiment, never deleting it on restart. Use
$T_0=\min(1,2T)$, registering all pairs at $T_0=1$ for scalar tests.
For clarity the Huber function at radius $b_S$ is quadratic
$y^2/(2b_S)$ on $|y|\le b_S$ and $|y|-b_S/2$ outside.
Its value on the ordinary contrast is at most disagreement.
From registration the expected sum of tangent deficits is
therefore at most $T_0$ per ordered pair by optional stopping
and the martingale property, since the conditional expected final
value is bounded by the disagreement at registration. The negative
sum with weights $1/(nT_0)$ in $\Phi$ contributes its nonnegative
deficits to $J_{\rm ord},J^+,J$, costing at most
$(n+2)^2T_0/(nT_0)=n+O(1)$ per array and $Pn$ over the run.
Within an epoch stop each ordered pair at its first
endpoint's match or the end of the epoch, summing the disjoint
interval charges before taking expectations.

For birth distance in $(S_{\rm dist}/2,S_{\rm dist}]$ start
at $q=0$. If the first coefficient is maximal at either endpoint
it pays $k^{-A}S_{\rm dist}/2$. A scalar gap at least $b_S/1000$
also suffices at that list's initial index since $A+q>B$.
Otherwise choose a failing endpoint first and use its last
nonmaximal test. At an ordinary product failure use the next
maximal coefficient on this endpoint. At a transition (including
the last ordinary product before a jump) pass to the next list,
using its initial index at most $q+0.0001s$ if maximal and
otherwise its own last failure. At a scalar end continue in this
way only below the raw switch. From the switch inclusive use raw
on scalar failure. There is always a next list at a jump since
the final list has no jump. No inequality compares coefficients
of distinct lists.

Let $H$ be the resulting separation lower bound, either
$k^{-A-d_{\rm next}}S_{\rm dist}$ up to constants or the raw
value. A failure supplies $m=m(u_i)$ witnesses within $b_S/2$
of both means with ordered pairs registered at $T_0$.
Indeed a witness is within $T/40$ of one endpoint and the
other is at distance at most $S_{\rm dist}$ more. A match
requires contrast change $\Omega(\xi H)$, with $H=o(b_S)$ by
$2B+R<C$ for the square root and $A+q>B$ for a coefficient.
At least one contrast per witness changes by half that amount.
The initial quadratic segment then gives deficit
$\Omega(\xi^2H^2/b_S)$ even if the final change is larger.
Dividing the match count by $Ln^2\xi^{-2}$ gives the bound
$b_ST_0/(mH^2)$ up to logarithms. For a coefficient its power is
\[
 u_i-B+\min(z,R)-(1+0.0000002s)+2d_{\rm next}.
\]
Use $R$ for $\min(z,R)$ on scalar tests. Ordinary steps use
$B-z\ge1+0.0013s$ with at most $0.0000002s$ mesh loss.
At a jump the sum before subtracting $B+1+0.0000002s$ is at
most $1+0.000001s+0.005s+0.0002s$. At a continuing scalar
it is at most $1+0.006s+q+0.0002s+0.000015s$ since $Q=q$,
so the $q$ cancels. At saturation
$u-B=-1-0.0013s$ and the raw square root loses $0.00000002s$.
For maximal initial coefficients use the ordinary clocks at
tolerance $\Omega(\xi k^{-A})$, giving power $2A-C$.
Below the last distance scale the raw ratio dominates $k^{-A}$
by the linear and square root formulas. This proves the second
matching bound before progressive clipping.

\paragraph{Witness losses and auxiliary support.}
Enter a label in a growing set $E_i$ for this test when at least
$m/4$ registered witnesses within $b_S/2$ in birth means have
contrast change at least $b_S/10$. Require birth disagreement
at most $2T$ for product registration. Each entry costs
$\Omega(mb_S)$ in ordered deficits. Thus its count after
extraction of $Ln$ has power
\[
 e=u_i+B+\min(z,R)\quad\text{or}\quad e=u+B+R
\]
on products or scalar ends. For the initial radius use
$Q\le q$ to get $e\le2+0.013301s$. At each later product use
$z-2(d_i-q)\le0.005s$. At a scalar end $Q$ cancels and
$R-S_0\le0.000015s$. Hence $e\le2+0.013315s$.
Also $2Q+R\le1+0.000015s$, giving
$2B+R\le3+0.014615s<C$.

Use an auxiliary grid of exponents $h_j$ from zero in steps
at most $0.0000005s$ to $h_f=e/2+0.000005s<1+0.0075s$.
At each level take the propagated ordinary support at coefficient
$k^{-h_j}$, inserting these levels in the matching lists. In the
last support take the union of $E_i$ and the actual preceding
propagated support at $k^{-h_-}$, with combined cap
$K^+=k^{e+0.000012s}$ and half reserved for each source.
Test proposed batches before use and expire on first excess.
Independently of the last step size,
\[
 K_{k^{-h_-}}=k^{2h_--t}\le k^{e+0.000010s-t}=o(K^+).
\]
Thus ordinary propagation including all higher levels fits, or
has already triggered ordinary expiration. For $E_i$ divide the
entry bound $Lnk^e$ by $K^+/2$ to charge at most
$Lnk^{-0.000012s}$ expirations, counting the first excess
entries once. Keep the previous support unchanged as a subset
of this union. Set the auxiliary height $a=k^{-A-Q}S_{\rm dist}$.
For padding use
\[
 l^0_j(i,l)=k^{-h_j-0.00000025s}\beta_{il}
                  +\rho^{-40}|q_i^0-q_l^0|/16,
\]
where $q^0$ is the rounded birth position. At each dyadic scale
including $a$ partition by first centers at common radius uniform
in $[a/8,a/4]$. The annulus calculation above pads a ball of
radius $a/(C_2\log(2n))$ about each label with probability at least
half for a large absolute $C_2$. Fix $P$ trials covering all
labels. Activate a cell when contained in the support. Start a
one-cell bundle and repeatedly merge adjacent bundles of equal
cell count. Each label is installed at most logarithmically often
per partition. Use this rule also for global supports in their
own direct birth lengths, and for growing local supports in
$\min(K,r s_{il}^j)$ at the snapshot, putting back the scalar
term at payment. For a contraction of value $b>0$ one endpoint
has depth at least $b/2$. At a dyadic scale in $[b/4,b/2]$ its
padded cell lies inside the support and stays in a bundle of
depth at least $b/P$. The direct route costs at least $b$.
Thus bundles recover the whole contraction within $P$ in the
padding metric, and the converse follows by containment.
Each replaced bundle charges a doubling of its cell count for
each participating label. Counting also failed proposals, the
power after extraction of $Ln$ is at most
$2h_f+0.000002s=e+0.000012s\le2+0.013327s<2+0.015s$.
Here ordinary matching contributes at most $2h_f+2t$ before
the logarithmic propagation and doubling factors.

For each auxiliary cell take one eighth of its capped depth to
the exterior, zero outside, and retain active cells only. Include
products with identifier bits and complements, and with clipped
unit separating maps in $\min(\beta/S_{\rm dist},1)$.
A depth at least $a$ from the support exterior gives a cell of
depth $a/P$ in a padded partition. For different cells the code
separates the pair, and in one cell subtract the depth difference
from the product difference. Thus when $\beta_{il}\gtrsim S_{\rm dist}$
the augmented distance pays $a/P$. This pays at least the
initial coefficient of this list, which suffices on entry from
the preceding failure.

If no depth suffices, for either endpoint choose an exterior
$z_j$ within $2a$ in $l^0_j$ at every level. The first distance
in $\beta$ is at most $Pk^{0.000001s}a$ and all birth scalar
errors are $O(P\rho^{40}a+w)$. Consecutive direct links multiplied
by the preceding coefficient cost $Pk^{0.000001s}a$.
The largest unscaled link is at most
$Pk^{h_f+0.00000025s}a$. Its coefficient and square root terms
are $o(b_S)$, and it is $o(S_{\rm dist})$, by
\[
 2A+Q-h_f>B,\qquad C+A+Q-h_f>2B+R,\qquad
 A+Q+R<C-x-10t.
\]
Indeed substituting $1+0.0075s$ for $h_f$ gives respective
slacks at least $0.0004698s+\delta_0$,
$0.0007899s+1.5\delta_0$ and $0.00761s+\delta_0/2$,
allowing the mesh loss. The last inequality also gives $D=o(a)$.
The unmatched tests bound drift differences along this chain
by $o(b_S)$, since both successive witnesses are exterior at
the earlier level, including $h_-$ by the union rule. The first
link uses ordinary comparison. The last witness is outside $E_i$.
The birth distances to the original endpoints are $o(S_{\rm dist})$
and the scalar errors are $o(b_S)$, so the original $1/40$-ball
witnesses meet its $2T,b_S/2$ registration tests (using the
initial scalar gap bound). Fewer than $m/4$ are lost there
for each endpoint. At least $m/2$ therefore lie within $b_S/2$
of both current means, with the same registrations. Against a
bit use the endpoint test directly.

\paragraph{Motion.}
For the realized charge $J$ the corresponding array gives an
unweighted deficit sum at most $nT_0J$. Each witness gives
a Huber deficit on one of its two contrasts. Summing the
quadratic segment followed by the linear segment bounds the
absolute contrast change by
\[
 P\left(\sqrt{b_S nT_0 J/m}+nT_0 J/m\right).
\]
This holds simultaneously, so take expectations only now.
With $\E J\le Lk/n$, the square root divided by $H$ has power
half of one plus the matching power. For the linear term require
$u_i+\min(z,R)+d_{\rm next}<A$ by using
$1-C+A<-A$. Ordinary products cost at most
$1+0.000001s-q+0.006s+0.0000001s$.
At jumps use one next index in the previous jump bound, giving
at most $1+0.000001s+0.005s+0.0001s$. Continuing scalars use
$1+0.006s+0.0001s+0.000015s$ since $Q=q$. Raw uses
$u+S/2\le0.5+0.0060075s<C/2-1-0.000001s$.
When a maximal coefficient pays directly at the initial list
the relative motion power is $(1-C)/2+A=-0.0000001s$.

For small retained distance $h$ use the joint signed record
through $O(h+D)$ and binary projection. For flag-weighted
expectation the square root and linear errors are bounded by
$L(\sqrt{h(h+D)k/n}+(h+D)k/n+Dh)$, including normalization
by the live mass. Indeed the two orientations have initial mass
at most $h$ and the change of the normalizing factor has expected
absolute value at most $2D$ after weighting by final flag mass.
Up to $k^{1-0.01s}/n$ divide by $d_*$ on distinct classes,
then through $100D$ use the raw linear arm. The resulting square
root powers apart from $O(t)$ are
\[
 (1-0.01s+x+1-C)/2,\qquad
 (x-(1-0.01s)+1-C)/2+1+0.0000001s.
\]
Both are negative. The linear terms have powers at most
$x+1-C+O(t)$ and $x+1-C+0.01s+0.0000001s+O(t)$.
From $100D$ to $k^{-1-0.00005s}$ use the same relative
calculation with the two raw arms. Their ratios to distance
are nonincreasing, so the endpoint powers are bounded by
$1+0.0000001s+(1-C)/2$ and $-0.000025s+0.00000001s$.
Clipping is inactive there since $(C+1+0.00005s)/2>S_{\rm clip}$.
Above this split replace by ordinary motion. The expected
replacement costs $O(D)$ by the tower property, with relative
power at most $x+10t-C+(C+1+0.00005s)/2+0.00000001s$
or $x+10t-C+S_{\rm clip}$ at the clip, both negative.
A zero link remains zero under the frozen flag.

\paragraph{Progressive clipping.}
Start at $L_0=C/2$. Given exponent $L_0$ for the previous height
choose
\[
 \begin{gathered}
 B'=\min(L_0-0.000001s,\,
       2S_{\rm clip}-C+c_*+1+0.000012s),\\
 L'=\min(S_{\rm clip},(B'+C-c_*-1-0.000012s)/2).
 \end{gathered}
\]
Use scalar radius $b'=k^{-B'}$ and $m(c_*)$ witnesses. Keep
the preceding raw height with the logarithmic taper of this test,
using $\mathcal D$ with exterior distance the preceding height.
Update $L_0$ to $L'$ until $S_{\rm clip}$, and include the last
clip unconditionally. The unclamped fixed point
$C-c_*-1-0.000013s>S_{\rm clip}$ proves finite termination.
Scalar slopes are power-small. At the first stage clipping below
the required raw distance use the preceding arm if either taper
is one. Otherwise advance while the next taper also fails at both
ends. At the last such failure the next arm or unconditional clip
pays $l'=k^{-L'}$, and both endpoints have witnesses.

For scalar gaps above $b'/1000$ use the first dyadic radius $b''$
at least 100 times the gap, otherwise start at a constant multiple
of $b'$. The witnesses are within $b''/4$ of both means after
constant enlargement. When $b''$ exceeds this starting range the
scalar gap itself pays $\Omega(b'')$. Thus the matching bound is
$P b'/(m(c_*)(l')^2)$, of power
$-B'+c_*-C+2L'\le-1-0.000012s$.
For motion run the auxiliary construction at all doubled radii
from $b'$ through $k^{0.000001s}k^{-A}$, or the starting radius
alone if larger. At each disagreement scale take all dyadic heights
from $k^{-A}S_{\rm dist}$ down through $l'/4$ when this range
is nonempty. If the top height is smaller the clip suffices for
direct relative motion. Otherwise let $r'$ be the maximum of
$l'$, the scalar gap and both exterior depths at all these radii
and levels, capped at the top height. Padding at the dyadic
height below the largest depth pays $r'/P$. At the top use direct
relative motion. Below it take the first radius at least
$k^{0.000001s}r'$ or the starting radius if larger. Use exterior
links of length at most $2r'$ in the preceding chain, subdividing
the auxiliary mesh to at most $0.0000001s$ here. Their scalar
errors are $O(P\rho^{40}r'+w)$, their successive scaled lengths
at most $Pk^{0.0000003s}r'$. The product and square root errors
are negligible since $h_f<A$ and $h_f+B'<C$ with mesh slack.
Indeed $e\le B'+c_*\le2-0.000178s+0.015s-\delta_0$ by the
second bound on $B'$. Hence even before subtracting $\delta_0$
the combined power is at most $2+0.014834s<2+0.015s$,
$h_f\le1+0.007416s<1+0.0075s$, and the preceding support
and first excess bounds hold on the finer mesh without any
lower bound on the last step.
The unused witnesses give the same current count. Since
$b''/(r')^2\le O(b'/(l')^2+k^{0.000001s}/l')$, the motion
powers are bounded by
\[
 (-B'+c_*+1-C)/2+L',\qquad
 1+c_*-C+L',\qquad x+10t-C+L',
\]
with the extra square root term negative by
$1+c_*+S_{\rm clip}+0.000001s<C$. All are strictly negative.
This proves the claimed estimates.
\end{proof}

\paragraph{Realizing the separating fields.}
We describe the stored coordinates explicitly. For each dyadic
$\lambda$ from $n^{-3}$ through four take the clipped distance-to-set
maps of Section~\ref{sec:zhu-imports} on $\beta$ in $[0,\lambda]$.
For such a map $X^0$ at a sector refresh replace its values by
\[
 \left[\min_l\{X_l^0+C_3D\1_{\{l\ {\rm covered}\}}+
                    C_3d^G_{il}\}\right]_{[0,\lambda]}.
\]
Indeed $X_i^0-X_l^0\le\beta_{il}\le C_3(d^G_{il}+D)$
at the refresh, and for two uncovered labels
$\beta_{il}\le2g^{\mathrm{joint}}_{il}\le2d^G_{il}$.
Thus for $C_3$ sufficiently large every cone at an uncovered
$i$ lies above or at $X_i^0$, with equality for $l=i$.
At any $i$ every cone is at least $X_i^0-C_3D$ and the self
term is at most $X_i^0+C_3D$. Clipping and averaging with
the sector hats at the actual arguments preserve these bounds.
For the density products
use these maps through the chosen truncation with multiplier
$\omega_i$ before forming slots. The resulting value error at
fixed multiplier is $O(k^{-A}D)$, also after taking differences
up to a constant. For the underlying maps at close pairs the
label difference costs $O(\widehat d_{il})$ and variation
of hats costs $O(\min(\lambda,D)|q_i-q_l|/V)$ after subtracting
the original value. Beyond birth gap $V/10$ the additive error
suffices. Scale by $\psi_c(\lambda)/\lambda$, applying the indicated
clips and scalar tapers, and include the corresponding multiplier
times the span. At distances above $D\log^{10}(2n)$ the original
separation at a comparable scale survives.

For smaller distances include through $D\log^{20}(2n)$ the clipped
maps of the stored working metric with the noncover contracted.
Subtract the common exterior value and take positive and negative
parts separately. With empty exterior just use the clipped maps.
Use multiplier one within $V$, decreasing linearly to zero at $2V$,
and combine sectors of equal index modulo 100. The added scalar
slope is $O(PD/V)$. If one endpoint at distance $h$ has depth
at least $h/\log^5(2n)$, the central contraction separates within
$P$. Otherwise both have noncover witnesses within
$O(h/\log^5(2n))$. Their mutual birth distance is comparable
to $h$. Comparison to these witnesses in every contributing sector
costs $O(h/\log^5(2n))$ before scaling, preserving the
$\Omega(h/\log(2n))$ separation. Include binary words on distinct
representatives times a dyadic in $[d_*,2d_*]$. This realizes
the floor. The same construction with $\chi$ on active sectors
uses a plateau on the working region and a taper over the next
spacing. The slope cost is at most $k^{1-0.0001s}/(nV)$.

For a persistent nonnegative birth field $X^0$ supported on a
cell and unit Lipschitz in $r'\beta+\gamma'|\Delta q^0|$, first
extend in the scalar argument by
\[
 X_i(y)=\min_l(X_l^0+r'\beta_{il}+\gamma'|y-q_l^0|).
\]
Use the preceding sector minimum with $X_l(y)$ in place of $X_l^0$
and $C_3r'd^G_{il}$ in the last term. Average at $q_i$, subtract
$C_4D$ and clip to the original nonnegative range, with $C_4$
large enough for the exterior to stay zero. This is possible
since $|q_i-q_i^0|=O(D)$ and $r',\gamma'$ are bounded.
The resulting function changes by $O(D)$, has label slope $O(r')$
and scalar slope $O(\gamma'+D/V)$, and is bounded by its distance
to the exterior times a constant. In an auxiliary product the
extra label variation is $O(k^{-A}(\widehat d_{il}+D))$.
Since $D/V=o(\rho^{-40})$ and $k^{-A}D=o(\rho^{-30}d_*)$,
the auxiliary differences are $O(\rho^{-30})$-Lipschitz in
the full metric, using the containing bundle and the direct and
exterior bounds. Round them at mesh $n^{-3}$ or finer.

For each global bundle keep both persistent coordinates and local
copies in the $V$ and $V'$ sectors capped at $K$ and $R_0$,
respectively. Use clipped separation on the contracted distance,
the exterior depth itself and the same plateau and taper. For the
second spacing no sector solve is needed. For a gap below one tenth
the spacing use the central copy, since an exterior outside its
padding has scalar cost above the cap. For a larger gap use the
scalar directly. Above $K$ the $O(D)$ error in the persistent
fields is negligible. Rebuild incident local copies down to
$1/(n\rho^4)$ at a geometry change, keeping the fixed installation
partition. Stop the persistent folds at $K'$, which is $o(K/P)$.
At these stops the residual field is paid by the short copies
above $K$ by amplitude, and below $K$ by its direct Lipschitz
bound. More precisely scale the sparse fields by a sufficiently
small inverse logarithmic power before folding. Absolute value
and translation preserve that Lipschitz bound. Rounding costs
$O(\zeta/d_*)$. The centered comparison of
Section~\ref{sec:zhu-imports} then charges the terminal short
fields to the base and the persistent ones to the short family.
This construction keeps the augmented fields for the banks
separate from later sparse insertions.

\subsection{Ramps, off-cutoff counts, and copies}\label{sec:p2-ramps}

The long fields must permit fast repairs even where many labels
have different values. We replace each by a function constant
between short ramps and retain its error as a separate coordinate.
The error requires a distance estimate on precisely the labels
near the preceding ramps.

\paragraph{Sites and the ramp table.}
Let $H$ be a dyadic bound on the span of an unfolded primary
coordinate. For the mesh $\zeta$ use the physical cutoff
$\widetilde S_{\rm site}=S_{\rm site}+6t<S_{\rm clip}$.
The extra strip pays for rounding to mesh units at the last
site. For $H\ge k^{-\widetilde S_{\rm site}}$ space sites by
$H\log^{C_5}(2n)$, with $C_5$ sufficiently large for all slot
losses. Use a tent equal to one up to half a spacing and falling
linearly to zero at a spacing. Combine sites modulo four, extending
by zero. Freeze the scalar coefficient, including the exterior
code, at the site. It varies within a factor two throughout twice
the padding by its logarithmic slope and the span inequalities.
Include the nearest tent at both ends of a close comparison. Its
multiplier is at least half when the gap is small compared with
$H$, and otherwise the scalar pays. Variation of the tent costs
at most the reciprocal logarithmic power in the scalar gap.
At these spans $D+w=o(H)$, so all potential participants lie in
the birth padding after constant enlargement.

Write $l=k^{-L_1}$ for the step, $r_{\rm last}$ for the final
broad fraction exponent before the addition of $Q$, and
$r_{\rm n},c_{\rm cap},c_{\rm lin}$ for the narrow fraction,
cap and inverse linear slope exponents. The following table gives
the entire schedule. In the raw row $[a,b']$ is a range of
$\log_k(1/H)$ in $[C/2,\widetilde S_{\rm site}]$ of width at most $0.005s$.
Put $L_{\rm n}=2+0.022s+\delta_0+P_0$ and
$L_{\rm r}=a+1+0.0145s+\delta_0$.
\[
\begin{array}{c|cc|c}
 \text{range}&L_1&r_{\rm last}&r_{\rm n}\\ \hline
 P_0<0.5-0.003s& L_{\rm n}&P_0+0.006s&\text{none}\\
 P_0\ge0.5-0.003s& L_{\rm n}&\max(0.0005s,1-0.020s-P_0)
     &P_0+0.006s+Q\\
 \text{raw}& L_{\rm r}&\max(0.005s,2-0.010s-a)&1-0.025s
\end{array}
\]
The first row has no crowded correction. For the other two use
\[
\begin{array}{c|cc}
 &c_{\rm cap}&c_{\rm lin}\\ \hline
 \text{second row}&1-0.005s-P_0&1-0.002s-P_0\\
 \text{raw}&C-L_1+0.003s&C-L_1+0.006s.
\end{array}
\]
Approach the last broad fraction from zero by steps at most
$0.006s$ on nonraw lists and $0.010s$ on raw lists.
Add $Q$ to every positive nonraw broad exponent \emph{only}
when making the ramp. Drop it in all subdivision tests.
For a fraction $\alpha$ center intervals of length $\alpha l$
at translates of $l\Z$ by a common offset. The staircase rises
linearly by $l$ on each interval and is constant between them.
Choose the common vertical translation to give value zero at
zero, avoiding the broad ramp there. All staircases then have
identical plateaus wherever both are flat between the same centers.

At each site choose the offset before subdivision. For every
fraction count the birth values in the threefold enlarged ramps
throughout the enlarged padding. Count also the broad values
restricted to uncrowded intervals defined below. Integration over
one step gives expectation at most three times the respective
fraction times the population. The excluded offsets at zero have
measure at most three times the largest fraction times $l$.
For large $n$ this exclusion costs at most $l/4$. For $m'$ counts
use Markov with multiplier $4m'$ on each positive mean, treating
zero counts exactly. The simultaneous good set has length at
least $l/2$. The counts are constant between $O(1+nm')$
endpoints modulo $l$. Some good interval therefore has length
$\Omega(l/(1+nm'))$. Take a dyadic in its middle half on a
mesh finer than one eighth of that bound. For
each map and preceding positive fraction $k^{-r}$ take the union
$U_r$ of the enlarged memberships over sites. It has size at most
$Pn k^{-r}$ by overlap, even after dropping $Q$. Use all labels
for $r=0$.

\begin{lemma}[Ramp and site bounds]\label{lem:p2-ramps}
The table admits all required intermediate slopes. The extra
partitions preserve the birth forest tests with a signed boundary
comparison. For a preceding fraction of exponent $r$, each atom
has diameter at most
\[
 P\left(k^{1+0.000003s-r}+k^{0.5+0.000001s}\right)v
\]
in birth disagreement probability, or each of its members has
an exterior neighbor within this bound. Both off-cutoff count
powers are less than $2+0.0304s+\delta_0$. With expiration at
this power the work at a repair end is at most $Pk^{P_e}$, where
$P_e=C-S_{\rm site}=1+0.01524s+\delta_0$.
\end{lemma}

\begin{proof}
\emph{Squared paths and boundary signs.}
Split a treated node on exceeding $k^{1+0.000002s-r}$ members
of a fixed $U_r$, exposing instead at terminal size. At each depth
this uses at most $Pn/k^{1+0.000002s}$ requests. In each node
use the complete graph with squared edge lengths $\beta_{il}^2$.
Take shortest paths and partition at
$K_{\rm sq}=k^{1+0.00000004s}v^2$ by a random first center with
common radius in $[K_{\rm sq}/4,K_{\rm sq}/2]$. Also do this
separately for every $U_r$, multiplying the squared lengths of
edges internal to $U_r$ by $k^{r-0.000002s}$ before shortest
paths. Intersect the partitions. Every pair in a part has a
simple path of squared cost at most $K_{\rm sq}$ in each
respective graph. Store these paths separately.

At dyadic distance $h$ count the endpoints of edges of ordinary
birth length at most $h$ crossing parts. For edges not internal
to $U_r$ the boundary annulus at an endpoint has thickness at
most $2h^2$. For internal edges its thickness is at most
$2k^{r-0.000002s}h^2$, but only $k^{1+0.000002s-r}$ endpoints
need be tested. Summing the first-center probabilities
$8h^2/(jK_{\rm sq})$ over distance ranks $j$ with these factors
gives expected count $Pk h^2/K_{\rm sq}$ in either case.
Markov over partitions and dyadics fixes one simultaneous choice,
with a further logarithmic factor. At distance $\tau_\sigma$
this is less than one since $12t<0.00000004s$.
For each scale put $2X_i-1$ on boundary labels actually differing
from some crossing neighbor through $h$, zero elsewhere, divided
by the square root of the boundary count. Use zero for an empty
boundary. All nonzero signs are determined by signed records.
The product of bit and column differences is nonnegative everywhere.
On a crossing in $(h/2,h]$ its mean is at least
\[
 \frac{h}{P\sqrt{Pk h^2/K_{\rm sq}}}
       \ge k^{0.00000002s}v/P.
\]
Here ordinary comparison suffices, and on the flag off cover use
the joint lower bound. For a crossing disallowed only by the
short tree cutoff take instead endpoints of a maximal matching
of actual disagreements through $h$, with the same signs divided
by $\sqrt{Pnh}$. These endpoints cover all such disagreements.
The norm is at most one by birth matching, and
$h/\sqrt{Pnh}\ge k^{0.0000000015s}v/P$ at the cutoff.
Above the full merging radius the individual signs divided by
$\sqrt k$ suffice. Thus each added comparison exceeds
$\tau_\sigma/P$ with room for logarithmic dilution.

From a member in $U_r$ follow a simple weighted path towards
another member. Before the first exterior vertex Cauchy--Schwarz
bounds its ordinary length, including the exit edge, by
\[
 \sqrt{k^{1+0.000002s-r}K_{\rm sq}k^{-r+0.000002s}}
       +\sqrt{K_{\rm sq}}.
\]
A vertex already outside has depth zero. If a member has no
exterior neighbor this close, paths from it give the diameter
bound by the triangle inequality. Otherwise every member has
such a neighbor. The exit edge is needed even when $r$ is close
to or above $0.5$. The unweighted paths also show that from
each vertex either the entire atom or at least $m$ slab vertices
are within $\sqrt{mK_{\rm sq}}$, by stopping after $m$ vertices.
The sum of lengths on edges longer than $h$ is at most
$K_{\rm sq}/h$ by summing their squares.

\paragraph{Choosing the inverse slopes.}
Put $I=A$ on nonraw lists and $I=C-b'-0.000001s$ on raw lists.
The frozen map has label slope $Pk^{-A-Q}$ in the former case
by the product radius bound also for extended truncations.
For a raw span $H$ the clipped square root field has slope
at most $Pk^{b'-C+0.0000001s}$ by inversion at its argument
scale. Thus the raw inverse has a reserve of $0.0000009s$.
For successive broad powers $r_1,r_2$ before adding $Q$ use
the midpoint $J$ of
\[
 \max(1+0.000003s-r_1,\,0.5+0.000001s,\,C-L_1)
                  < J < I-r_2.
\]
We verify the strict inequalities. On nonraw lists the first
arm has slack at least $A-1-0.006003s>0$. Put $p=P_0$,
$R=r_{\rm last}$. The remaining slacks are
$A-R-0.5-0.000001s$, $A-R-C+L_1$ and
$A+C-x-10t-L_1-R$. Each is affine between the following
endpoints, including the two one-sided values at the switch.
\[
\begin{array}{c|ccccc}
p&0&0.5-0.003s&0.5-0.003s&1-0.0205s&1-0.006s\\
R&0.006s&0.5+0.003s&0.5-0.017s&0.0005s&0.0005s.
\end{array}
\]
Indeed $R\le0.5+0.003s$, $R-p\le0.006s$ and
$p+R\le1$ throughout. Substitution gives lower bounds
$A-1-0.003001s$, $A-1+0.00073s$ and
$A-1-0.0067366s-10t$, respectively. All are positive.
For the crowded row the cap is positive since $p\le1-0.006s$.
It exceeds $C-L_1$ by $0.00173s$ and is below the linear power
by $0.003s$. After cancelling $Q$, the upper slack on the
linear power is $A-1-0.004s$. The condition
$L_1>C-1-0.0000108s+c_{\rm lin}$ has minimum slack
$0.0027408s$ at $p=0.5-0.003s$.

For raw lists $I\ge1+0.015239s+\delta_0-6t$, so
$I-0.010s>1+0.00001s$ even at the first step.
On the sloping arm $b'\le a+0.005s$ gives
$I-R\ge C-2+0.004999s$, and on the constant arm use
$I-R\ge1+0.010239s+\delta_0-6t$. Also
$I-(C-L_1)\ge1+0.009499s+\delta_0$.
These prove the midpoint inequalities and
$C-L_1<c_{\rm cap}<c_{\rm lin}<I-(1-0.025s)$.
The smallest $C-L_1$ is at least $0.00074s-6t$.
For the extension test use
\[
 L_1+R\le\max(3+0.0045s+\delta_0,\,3+0.01953s+\delta_0+6t)
          < I+C-x-10t.
\]
Finally $2L_1>2C-1-0.0000108s+0.006s$ follows at $a=C/2$
with slack $0.0077408s+\delta_0$. This proves the last
linear test too.

\paragraph{Successive differences and copies.}
For the first broad staircase apply the frozen function directly.
Its error relative to the identity has amplitude $O(l)$ and
inverse slope power greater than $1+0.00001s$, by the first-step
inequalities. This error is dominated within logarithms by the
raw arm since the linear slope is smaller and at the intersection
with the amplitude bound the square root suffices since
$C-L_1+0.00000002s$ is below that inverse power.
For later steps install on the preceding $U_{r_1}$, in birth
sectors of radius $6V$, the contraction of $k^{-J}\widehat d$
by the exterior, capped at $10l$. Use the stored metric and a
tent one within $V$ and zero from $2V$ on. Take the minimum
tent multiplier times the contracted distance plus $10l$ times
the absolute multiplier difference, as in $\mathcal D$.
Use clipped separating maps minus the exterior value and the
depth itself, capped at $10l$ also for empty exterior.
The scalar slope is $O(l/V)$ and $nl=k^{C-L_1}=o(k^J)$.
This is a fixed support, with no insertion for individual members.

Write $X$ temporarily for the frozen field, with slope bound
$K_0=Pk^{-I-Q}$ (use $Q=0$ on raw maps). Extend on the
$20V$ padding by the clipped minimum of
$X_j+C_6K_0(D\1_{\{j\ {\rm covered}\}}+d^G_{ij})$ and average
with the sector hats. Call the result $X'$. It is unchanged
off cover and differs by $O(K_0D)$ elsewhere. The inequality
$L_1+R<I+C-x-10t$ makes this error smaller by a power than
the last broad ramp width, including the $Q$ factor. For each
step use the new staircase minus the preceding one at the
\emph{same} $X'$. The difference is zero outside the enlarged
preceding support. Its amplitude is at most $2l$ and its label
slope is at most $Pk^{r_2-I}$. At close arguments freeze the hats
at one endpoint. Every exterior witness of the central sector
is available to every contributing extension by the larger
padding. Thus the direct estimate and the sum of the two exterior
depths both apply. Varying the hats costs
$O(Pk^{r_2-I}D/V)$ in scalar slope. Larger gaps pay by amplitude.
The first staircase changes by $o(\zeta)$ on replacing $X$ by
$X'$ by its inverse slope. Include the last broad staircase
and its difference from the original with opposite sign, so the
two coordinates sum to the original field after tent multiplication.

For the crowded correction divide the birth line into intervals
of length $V$. Expose individually at birth the $100V$ neighborhoods
of those with at least $k^{2+0.00002s}$ labels, including whole
incident leaves. There are at most $n/k^{2+0.00002s}$ such
intervals, hence at most $Pn k^{-2-0.00002s}nV\rho^5$
additional positions. Keep the grid fixed until activation.
On this grid add in both systems the transform in birth units
$\min(k^{-c_{\rm lin}}n d^G,k^{c_{\rm cap}})$, dividing by $n$
for payment, with plateau through $20V$ and taper over $V$.
For the narrow staircase subtract the final broad staircase
on the original argument first. Extend this difference by the
same clipped cones at its own slope and range $[-2l,2l]$.
Multiply by a cutoff one through $4V$ from crowded intervals
and zero beyond $6V$, linear between. Add this correction to
the broad coordinate and include its negative as a third
coordinate. On the unit cutoff off cover the sum in the first
coordinate is exactly the narrow staircase. In the transition
strip the two functions agree off the broad ramps. The new
difference costs $P\min(l,k^{-c_{\rm lin}}\widehat d)$ apart
from slope $O(l/V)$, since we extended the difference itself.
The cap and linear tests above imply $nl\ll k^{c_{\rm cap}}$
and $l/V=o(k^{-c_{\rm lin}})$. Thus its whole supporting
window is individual, and its contact factor is at most
$Pk^{(c_{\rm cap}-c_{\rm lin})/2}$.

Here is the contact check for the preceding support terms.
At gaps $h>Pl$ they are negligible. At smaller gaps classify
each tile by whether its anchor's scaled exterior depth times
the local tent multiplier $\lambda$ exceeds $h/P_2$, for a
large logarithmic $P_2$. Use a finer slot divisor than all
these losses. Split by both sides' classes in grid order.
If a difference supplies a gap $h/P$, then $\lambda l\ge h/P$
and the multiplier variation $O(h/V)$ is negligible relative
to $\lambda$. Two shallow classes cannot supply it. Move a deep
side. Its exterior and cap routes cannot explain equal slots,
so its diameter is logarithmically small relative to
$h k^J/(P\lambda)$ and this is a lower bound on cross distance.
Indeed a participating grouped slab has $v\le P\rho h$ by
midpoint clearance and omission below $v/\rho$. The two terms
of the neighbor bound times $k^{-J}$ are both $o(v/P)$.
A deep member therefore forces the diameter alternative. A
shallow opposite member can be replaced by its exterior witness
at negligible scaled cost, giving separation to every opposite
individual. If none of the differences supplies the gap, apply
the original test to the sum recovering the frozen coordinate.
For the deep case the factor $Ph\sqrt{n/(h k^J/(P\lambda))}$
is at most $Pk^{(C-L_1-J)/2}$. To see the square root count in
this factor, at every doubled distance $z$ above the separation
use padded parts of diameter $Pz$ covering each pair through
$z$ together at least once. Give moving anchors in mixed parts
their bit sign divided by $z$, zero otherwise. The number of
mixed parts and the sum of minority sizes are $Pnz$ by matching
within disjoint parts. Decompose each sign into its majority
value and an individual correction. The sum of squares of these
coefficients is $Pn/z$. Summing over scales costs a logarithm,
and each differing pair receives its sign at the first covering
scale. This also gives the two-sided raw factor
$P\psi_c(h')\sqrt{n/h'}$ at inverse distance $h'$.

\paragraph{Flattening and stopping.}
Only now flatten and round the fields. For a dyadic multiple
$a=2^m\zeta$ covering twice the range, recursively flatten the
middle fraction $1/(100(m+1))$ of each current interval at its
image midpoint, assigning the two remaining intervals to the
two image halves. After $m$ levels interpolate linearly. The
slope is at most $(1-1/(100(m+1)))^{-m}<2$.
Include translations uniform in the first half of the doubled
span. For a gap $b$ the mean image gap is at least $0.9b$ by
integrating the slope, since the flat pieces occupy at most
one percent of the span. The maximum is $2b$. Logarithmically
many translations therefore preserve a gap $b/3$ simultaneously
for all $b\ge\zeta$ by a union bound on a $\zeta/100$ net and
the slope bound. For instance use the threshold $b/2$ on the
net before perturbation, and couple continuous translations to
dyadics of spacing at most $\zeta/1000$. The two endpoint errors
sum to at most $4\zeta/1000$ by the slope bound. Enumerate
such lists until all net tests pass and round to $\zeta$.
Leave the binary floor fields unchanged. Fold a span $a'$ by
subtracting $a'/2$ and taking absolute value for the next half
span, using both signed scores before each fold. Stop at the
specified terminal span. Whenever $a'=\zeta$ is reached, use
an exact sweep on every kept window at $R=2\zeta$. The
enlargement has length $5R/3$ and hence only boundedly many
position lattice sites even on the half mesh.
Even on a tie the last fold has only the values $0,\zeta$
before centering, so there are boundedly many score breakpoints.
The absolute value after centering is constant, but the signed
fold still requires its four-corner readings. No raw collar
separation is needed at this last rounding boundary.
If a sum of $P$ unflattened coordinates has gap $b$, one
summand has gap at least $b/P$. Its preserving translation
still has gap at least $b/(3P)-2\zeta$ after rounding. Thus
fine slots separate down to the lattice error.

\paragraph{Stopped trees and the measured windows.}
At period $h$ align a binary interval of length $O(h)$ with
each enlargement and bisect to the position lattice. Retain
only occupied nodes. In the bank, trace the two plain bin ends
of each intersection down this fixed tree, cutting at actual
sites without splitting a tie. For the other windows trace the
ends of the enlargement. At length $l'$ stop if every relevant
signed score is farther than $8l'$ from its boundaries. Stop
unconditionally at a single occupied position. A stopped block
can contain many different signatures.

Here are details of the width charge needed in
Lemma~\ref{lem:p2-bank-sampler}. On a stopped block centered at
$q'$ the mask $q+u\ge y$ and its complement are upper masks
of $q+u/2$ at $(q'+y)/2$ and $q-u/2$ at $(3q'-y)/2$.
Indeed twice the gaps are the original gap plus $q-q'$ and
its negative plus $3(q-q')$. The margin preserves both signs.
At a position tie use its own position as center and interior
thresholds. The symmetric width equals the two residuals in
the actual block minor. Drop the stopping indicator on the
nonnegative substituted residuals. At a fixed depth the blocks
are disjoint and fixed before the draw. Integration has absolute
Jacobian $1/2$ and boundary intensity $P/h$, giving expected
total width times $h$ at most $P$ times the padded centered
width by convexity and restriction to disjoint intervals.
For a lattice implementation the same bound follows by
integrating over the whole cell giving the same mask, decreasing
the margin to $7l'$ if needed. At a tie the two signs agree
almost everywhere in that cell with the stated complementary
convention. A slot digit is a symmetric difference of threshold
masks up to complementation. For symmetric width $D'$,
submodularity on $A,B^c$ and disjoint subadditivity give
\[
 D'(A\triangle B)\le D'(A\setminus B)+D'(B\setminus A)
             \le D'(A)+D'(B).
\]
Each threshold occurs in at most $P$ digits. This proves the
bit charge even if other scores or plain cuts force extra
descents. For the work test count the children of nonstopped
parents. Uniform grid origins put a fixed score within $8l'$
of a boundary with probability at most $Pl'/h$. Thus $N$
exceptional labels cost in expectation per depth at most
\[
 P\min(1+h/l',1+Nl'/h)\le P(1+\sqrt N),
\]
besides the plain end paths and the plateau paths counted below.

For the first comparison write $R=h$ and use the profiles of
Section~\ref{sec:p2-comparisons} on the enlargement by $R/3$
at both ends. Include both reference laws and all severe,
stationary, persistent, short and passage copies. Share an index
only for identical data including the outside prefix. Fix the
fold convention for the whole family at construction. Use
$c_j=1$ throughout families measured only by exact sweeps and
endpoint strips with common extreme exterior. Choose the strip
tolerance $\eta'$ and piece fraction $\tau$ as sufficiently
small inverse logarithmic powers rounded down to dyadic powers,
with the absorption bounds below. A strip profile determines
the piece masses separately from the traversal of the common
tree. In a family requiring stopped profiles use exact sweeps
where affordable, always at the last lattice fold, and stopped
profiles elsewhere. Throughout such a family use $v=c_j\phi$,
$c_j=1+j\eta_0$, $\eta_0\asymp\log^{-2}(2n)$ dyadic, with
the collar sign $z$ defined there only on stopped profiles.
Center each new fold before scaling. For a stopped profile
use $1/\tau$ equal pieces of length $\tau R$ with
a common offset uniform modulo $\tau R$, testing
$q\pm(v+2\tau Rz)$ there. Here $a'>\zeta$, so the sign change
is at a midpoint flattened in the first $m$ levels. The strict
domains on the original line have gap $R/P$ by flattening.
Collars of radius one quarter of that gap leave opposite signs separated by at
least half the gap. Their slopes after multiplying by $R$
are at most $P$ times the old slope. On a plateau the original
argument varies only by the scalar tent, so choosing its
spacing logarithm large enough retains signed score slope
between $1/2$ and $3/2$ up to lattice error. If the exterior
is constant before the fold it remains constant after the
collar. Take dyadic collar data preserving the flat parts and
use midpoint offsets on a subdivision containing the score
breakpoints as endpoints. The stopping mesh is finer than the
least tested length. Thus each score has boundary probability
at most $Pl'/R$ for the \emph{union over all pieces}, since
$1/\tau\le P$. This estimate precedes any mass selection.

For masks $A,B'$ on piece $J$ put $U=A\setminus B'$,
$V=B'\setminus A$, and let $Z$ contain the entire preceding
exterior and $A\cap B'$. Read the four values for
\[
 H_J=\Delta^Z(U,V),\qquad b_I=\sum_{J\in\mathcal P_I}|J|H_J.
\]
Use the two interior limits specified in
Section~\ref{sec:p2-comparisons} on strips. Thus preparing
the cumulative sums takes four calls per piece, $P$ per
supported breakpoint on strip sweeps and $4/\tau$ per stopped
profile. At positive $b_I$ choose by the masses $|J|H_J$ using
ratio coins, rejecting $RH_J<b_I/2$. Summing lengths bounds
rejection by $1/2$. On acceptance take $H_I=H_J$ and the
largest dyadic power $p_I\le b_I/(2RH_I)$. Then
\[
 b_I/2\le2Rp_IH_I\le b_I,\qquad p_I\ge |J|/(4R).
\]
Use zero activation and the unchanged order at zero.

At each stopped block retain the reference subsequence in
every tile of equal slots and mask bits. Sort stably by the
mask key and count of Section~\ref{sec:p2-comparisons}.
For every exchange calibration of Lemma~\ref{lem:p2-two-samplers},
including merges and terminal crossings, use the following
nested passes in the actual prefix minor. Contract zero distances
with common interiors. If the quotient has at most one class,
return a zero cap. Otherwise let $U$ locally denote the first
dyadic scale above the quotient diameter and $C_v$ the
distortion of the separating $1$-Lipschitz coordinates
$v^a$. In each trial draw one uniform phase $X_a\in[0,U)$ per
coordinate, independently across coordinates. On both paths
pass through the coordinates in the same fixed order, using
$\lfloor(v_i^a+X_a)/u\rfloor\bmod 2$ on every member of tile $i$
at every scale $u=U,U/2,\ldots$ through the first scale strictly
below the least positive distance divided by $C_v$.

Refine stably within each parent, zeros first. At $U$ the span
is less than $U$, so equal parity implies a common strip. A
strip of index $r$ at $2u$ has just the children $2r,2r+1$
at $u$, distinguished by parity. Intervening passes only take
subsets. Thus every pass parent has diameter at most $2C_vu$.
After the last scale all spans are below its strip width, so
distortion forces singleton classes in the quotient. The
terminal orders are identical even for interleaved initial
tiles, since the interiors agree.

For each coordinate partition $[0,U)$ at all $mu-v_i^a$ in
range over integers $m$, tiles and scales. For $N'$ tiles
there are $O(N'\sum_u U/u)$ breakpoints, polynomial by
aspect. All indices are constant inside each interval.
Choose by interval length, rounding the cumulative
law once on the fine mesh, and use one interior phase throughout.
The sum of the endpoint rounding errors fits the mesh allowance.
Every rounded choice preserves the containment and terminal
order just proved. Before rounding, $X_a\bmod u$ is uniform
and the integer part of $X_a/u$ can only complement the bit
globally. Thus symmetry and linearity give the same expected
full-cut bound at all scales. Minimize the measured sum of
scale times full symmetric cut over independent whole trials,
retaining the winning bits for fresh readings. A zero sum
leaves only zero-mass swaps on the two joining paths.

If $d_A$ is the maximum width on tile unions, comparing
orders by promotions of signature
digits as in the bank bounds $d_A$ by $P$ times the sum of
the boundary widths. The position change is at most $PRd_A$
by the same promotions, or zero at a tie. Use a width pilot
for its measured bound. The proof of the stopped charge
$R\sum_A d_A$ in Section~\ref{sec:p2-comparisons} uses the
half-score substitution above for uniform grids and for every
piece of a stopped profile, paying the small collar term by
the separating fields. The sparse strip case uses the stored
grid bound below. At a parent merge
adjacent strictly inverted runs in the current order, reading
each mass after the preceding whole runs. Calibrate on their
joint tile quotient with these same prefixes, then collect in
constant-key runs and prepare the terminal crossing. Each
child has $P$ keys since opposite signed slot counts cancel
up to $P$ over the enlargement. Hence there are $P$ pairs
and $P$ calls per node including all grids and both directions.
The nominal key range, including zero placeholders for absent
fields, and all priorities are fixed before the trials.

For a stopped profile apply the public work test to the union
of paths over all pieces before any piece draw. Descend to
every occupied site only for an affordable exact sweep or
using a common tree already stored to that depth.
For a sparse strip update first read all piece masses, then
refine the stopped common tree only along the supported paths
and the two actual exterior paths of the selected strip,
including their margin neighborhoods and newly exposed siblings.
Each exterior boundary adds boundedly many nodes per depth
since its score is a translate of the position. This work
bound is uniform in the strip. The common slot tests do not
depend on its selection. Use only the grid intensity for the
common strip tree. Allow sixteen times the expected
work bound including all depths and the deterministic plateau
term. A trial fails this test with probability at most $1/16$.
For the cost bound write $C_I$ for the measured loss and
transport caps, using the actual nested pass sums retained
for Lemma~\ref{lem:p2-two-samplers}. In the estimate of
Section~\ref{sec:p2-comparisons} the explicit $p_I RH_I$
terms cost at most $P_0 b_I$ for a fixed logarithmic power
$P_0$ rounded up to a dyadic power. For the remaining
nonnegative terms of the upper bound use
\[
 \frac{|J|H_J}{b_I}p_I\le\frac{|J|}{2R}.
\]
Use the grid and stopped-block estimates, with the collar
estimate for stopped profiles and the endpoint residual bound
below for strips. These bound the accepted mean of the remainder
by $P\mathcal J_I$, where $\mathcal J_I$ sums the local
centered widths including the scaled folds. Thus by Markov
a trial is within the work bound, accepted and has
$p_I C_I-P_0 b_I\le P\mathcal J_I$ with probability at least
$1-1/16-1/2-1/4$ apart from pilot failures. Repeat $P$ times
and minimize this last measured difference among admissible
trials. All trials, including rejected ones, incur their full
guarded cost. Only the energy estimate uses activation.

\paragraph{Posting and comparing the widths.}
Post the reservations, form every candidate $b_I$ before its
pilot and keep the selected forms. Sum them as $S_{\rm win}$
and put $S=S_{\rm win}+O_{\rm win}$, where $O_{\rm win}$
posts $RL_\sigma$ or $RL'_c$ on the omitted windows as proved
in Section~\ref{sec:p2-passage}. Use zero for a singleton and
the same upward dyadic list multipliers in all sums. Use exactly
the strip and terminal allowances of Section~\ref{sec:p2-process}:
\[
 B=S_{\rm win}+O_{\rm win}+E_{\rm strip}+E_{\rm fold},
 \qquad E_{\rm strip}=S,\qquad E_{\rm fold}=2K_{\rm win}S.
\]
Here $K_{\rm win}$ is the next power of two above $(4Adm)^6$
for the common terminal comparison bound $A\ge2$, fold count
plus one $d$ and family count $m$ there. Post this one form
and the minimizing bank caps, update $U$ on all readings,
refresh endpoint and transient sums and restore the live
tests. Only then freeze $\Theta$ with all available original
thresholds. Use this order again on invalidation.

For clarity, let $\mathcal J_f$ sum the theoretical centered
widths of all the scaled folds, with the same copy conventions.
Subtracting the width of $|v|$ from that of $v$ integrates the
exact four-corner mass, since intersection and union are its
two threshold sets. The next width dominates that of $|v|$
by convexity since $c_{j+1}\ge c_j$. Thus the exact integrals
and terminal widths bound each starting width by telescoping.
In the sum from every fold each term occurs at most $d$ times.
Apply the terminal bounds successively to the short, persistent
and auxiliary families, using the preceding separating list
on each occasion. The base ends at a constant. The scaled
terminal amplitude changes by at most two and the direct
seminorm by at most two plus $O(\zeta/d_*)$. Choose the
sparse scaling to meet Proposition~\ref{prop:zhu-imports}(4)
after these losses, first on short and then on persistent
copies. Each substitution costs at most $Adm$, including
the multiplicities of assignments. Thus with $E_{\rm err}$
the sum of positive underestimates on kept windows,
\[
 \mathcal J_f\le d(1+Adm)^3(S+E_{\rm err})
 \le K_{\rm win}(S+E_{\rm err}).
\]
The run estimate and the uniform collar underestimate in
Section~\ref{sec:p2-comparisons} cost at most
$\eta'\mathcal J_I$ and $P\tau\mathcal J_I$, respectively,
with constants independent of the mesh fractions. Within a
parity disjoint minor widths sum to at most the full widths by
restriction of threshold residuals. Choose the fractions so
that each error after summing copies and layers costs at most
$\mathcal J_f/(4K_{\rm win})$. Hence $\mathcal J_f\le
2K_{\rm win}S$ and $E_{\rm err}\le S$.

For the converse include the selected window fields. In the
minor on $U\cup V$ after $Z$, the centered width of
$2R\1_U$ at the actual positions is between $RH_J/3$ and
$2RH_J$. Indeed its two orders put $U$ first and last, so
the gain in the field pairing is $2RH_J$. Relative to the
reference interleaving their inversion sets partition the
crossing grid, giving summed position loss at most
$(5R/3)H_J$ by the enlargement length. With weight $|J|/R$
these widths sum to $\mathcal J_{\rm win}$ between
$S_{\rm win}/3$ and $2S_{\rm win}$. Consequently
\[
 \mathcal J_f+\mathcal J_{\rm win}+O_{\rm win}\le PB,\qquad
 B\le P(\mathcal J_f+\mathcal J_{\rm win}+O_{\rm win}).
\]
All these statements are pointwise on valid calibrations,
including zero by nonnegativity. A collar can enlarge a mask,
so the reverse inequality explicitly retains the chosen
directions. None of the analytical widths is used in a sign.

\paragraph{Local replacement of the trees.}
Store the set of original labels at every node, its outside
prefix as a set, the ordered runs with their signature partitions,
and the pilot data of the stopped comparisons and merges. Store
the grid trials even when not selected. Reserve the plain and
common field grids and the key ranges at installation, with
separate keys for the field family under test. A support trial
uses the common separating fields and the fields of its own
bundle. Thus the growth of another sparse contraction alone
does not change its keys. The augmented common coordinates are
treated separately below. At birth every period has at most
$P$ incidences per occupied position. Even descending to all
these positions for the merge trees costs only $P$ times the
birth count. Use the stopped profiles for the masses whenever
the number of distinct perturbed breakpoints, including those
inside ties, exceeds this allowance.

\emph{Full sector.}
Take the union of the padded repair intervals in
Lemma~\ref{lem:p2-centers}, including the entire old and new
traces of affected labels, ties and incident slabs. Include
the supports of every changed tent and the bank paddings
testing a changed hat. A window whose enlargement misses these
traces keeps its membership and preceding set on original
labels: an exterior label stays on the same side and both masks
include it or both omit it. Its scores, thresholds, tie order,
tile interiors and restricted metric data are unchanged. Hence
every queried union and all calibrated minors remain identical,
even if an earlier interval is internally reordered. For a
local metric use the stored fields and snapshot on its padding,
with the same public distortion bounds throughout its lifetime.
A change of any such data is itself included in the trace.
For a period $R$ the additional incident bank paddings extend
the trace by $O(R)$ at each end, since the auxiliary multiplier
has range one mesh and a hat has range one mesh.

Rebuild an intersected enlargement, including its profile,
from its root. Use fresh common shifts and all stopped comparisons
and recompute the terminal grids, even when the change touched
only part of a former stopped block. A cut through a stopped
interval descends the two boundary paths. At each split take
the higher child's outside prefix to be the parent prefix,
and adjoin that entire child to obtain the lower child's prefix.
This constructs the true minor on every new block. Charge the
new stopped comparisons even for siblings with no changed
label. Long windows use the guarded trees just proved, including
the entire piece distribution. At short periods $R\ge\zeta$
an interval of length $I'$ meets $O(1+I'/R)$ enlargements of
$O(1+R/\zeta)$ sites each. At finer periods count only occupied
sites and their two ends. For a full change $I'=O(V+w)$ up to
the fixed padding. For $R>I'$ there are only boundedly many
incident windows per period. Thus the lattice interior costs
$P(1+V/\zeta)$, and the long ends cost the plateau and exceptional
bounds below. Include both systems at severity.

\emph{Short copy.}
On passive exposure or a change confined to the short partition
keep the old long measurements and their old label sets. In
comparisons extend each old item contiguously in its stored order,
keeping its fields constant on the children. Every union in a
long grid expands to the same original set, and expansion at a
midpoint does not change the exterior. The correction readings
of Lemma~\ref{lem:p2-centers} use precisely this convention.
Rebuild only incident actual copies through $PR_0$, taking
the whole slab span, old and new sites and both ends in the
trace. This costs $P(1+R_0/\zeta)$ by the lattice count for
individual changes. For a passage at a fixed site use the
stopped profile on the entire padded population, without
distinguishing plateaus. The expected tree size per trial is
then $P(1+\sqrt N)$ for $N$ padded labels. When the copying
rule of Section~\ref{sec:p2-passage} applies, coalesce unchanged
children on every old measurement and trace only the new bundle.
A change requiring a full repair takes priority over this rule.

\emph{Support alone.}
For each enlargement keep $P$ independent common shift choices
with trees through the stable merges for constant main key.
Before any dependent support choice, the work and residual
bounds above give a stored choice with grid energy and stopped
boundary charge at most $P$ times the common local width, except
for the amplified tail. Use every surviving choice, without
testing this analytical condition. For a fresh bundle trace
each supported site to its tie. Off the support every added
score is a translate of $q$. Trace its plain grid boundaries
when installing its slots. For a strip refine the resulting
stopped common tree along the supported paths and only the
two actual exterior boundaries of the selected endpoint masks.
Include the $8l'$ neighborhoods of the traced paths at each
depth. For a stopped profile count the paths for all pieces
before selection. On an untouched subtree all added keys are
constant. The old stable sort, tile partition and internal merge prefixes are
unchanged, since the subtree is processed before crossing its
siblings. When splitting a stopped block prepare every newly
exposed sibling, even one containing no support. Give the
higher child the parent's outside set and the lower child
that set together with the entire higher child. Recalibrate
in these minors and recompute traced merges from the leaves
upwards, then the terminal records.

On every remaining multisite block the added masks are
constant, so only old grid cuts contribute to the stopped
charge. For each old mask restrict the reference greedy base
to the consecutive children. The marginal of the mask in a
child with all earlier children preceding it is at most its
marginal with only their masked elements preceding it. The
latter marginals telescope, and the greedy terms add exactly.
Thus the sum of restricted residuals is at most the parent
residual, also for the complement. Iteration preserves the
stored grid bound under the selected subdivision. Single sites
use tie calibration with zero position loss.

For $m_I>0$ supported labels read all four corners anew on
each of at most $P m_I$ strips or $1/\tau$ stopped pieces.
The traced paths, margins and siblings cost $P m_I$ per
enlargement over all trials, including rejected draws.
Omit enlargements with no supported label since the
field is constant there. In particular $\sum_I m_I$ per fold
is at most twice the bundle population. For the good common
choice the old contribution is bounded deterministically.
Conditional on the stored data use the prescribed intensities
only for fresh uniform grids and stopped profile offsets.
For the two deterministic strip endpoint masks use no
uniform-origin estimate. Their full-window residuals are
bounded by the corresponding residuals at every interior
threshold by the deletion and addition monotonicities of
Section~\ref{sec:p2-comparisons}. Weighting by $|J|/(2R)$
therefore gives the same integral bound. A common shift
never has to be redrawn to certify an adaptively chosen bundle.

For precision, a new auxiliary cell also changes the common
augmented distance on its members. In each common tree leave
the initial auxiliary coordinates fixed and put subsequent
cells in separate doubling bundles, using the identifier
coordinates to separate cells. Different bundles have zero
exterior values and the maximum of their depths controls every
cross-bundle difference within a factor two. Keep the original
common shifts. For each new or combined bundle independently
prepare its additional signed slots, tracing its members and
plain exterior boundaries in every live trial, including the
stored alternatives. The following choice avoids taking a
product of the numbers of shifts over the bundle ages.

For each proposed additional grid measure an upper bound for
the slot mesh times the sum of its mask deficits. Use the plain
prefix outside affected position ties. On each affected tie $C$
replace the greedy contribution to a mask $M$ by
$f_C(C)-f_C(C\setminus M)$ in its actual prefix minor.
Feasibility gives a lower bound with error at most the symmetric
cut on that tie. Summing uses $P m_I$ readings: there are $P$
plain prefix changes and each supported item changes once per
signed score. At a tie keep its last marginal until its next
change, using multiplicities on stretches of identical masks.
Integration over the grid pays the deficits by the signed
centered widths. It pays the errors by the centered widths
on the ties, since their centers are constant. Their sum is
bounded by the local centered widths by disjoint restriction.
Trace every supported site to its tie, so added masks have zero
cut width on all remaining nonsingle-site leaves. At the tie
use the tie transport calibration with zero position loss.
Keep the least measured sum over $P$ fresh trials. Markov and
repetition prove the bound including at zero, independently
of later refinements. Sum these bounds over the logarithmically
many current bundles. This buys the extra common energy in
every trial, with no change of its main masks or piece masses.
For a deleted bundle remove its keys along the same paths.
Use the common refinement of the current stopping trees, merging
back where the old stop is valid again. Every removed or new
nonconstant key has a supported or exterior path, so all changed
nodes, newly stopped siblings and ancestors cost $P m_I$.
An added constant key on a remaining subtree simply translates
its counts. Recalibrate a changed joint quotient, never reuse a
pilot on a refined tile partition. Recompare the stored trial
costs after updating the caps. The good old trial still bounds
the unchanged mask and grid energies and the added terms have
the preceding simultaneous bounds. This also applies on
invalidation before an installation is used. The price bank
instead uses the known-label correction until full renewal.
Each entry pays for at most logarithmically many doublings per
partition, and all failure probabilities are charged at creation.

\paragraph{Counting the exceptions.}
For $h\le k^{-\widetilde S_{\rm site}}$ use the lattice count
$P(1+h/\zeta)$. At the nominal cutoff the top term on this
lattice would be $k^{C-S_{\rm site}}\rho^5$ up to logarithms.
For larger periods omit fields below the slot tolerance.
A relevant site meets only constantly many sites of its own
spacing per window. Off the unit cutoff all labels are from
uncrowded intervals by the buffer. A broad map meets
$P(1+H/V)$ intervals. The span bound is
$k^{-A-Q-P_0+0.00002s}$ on nonraw lists and $k^{-a}$ on
raw lists. Use the simultaneous restricted broad count and
$P_0+r_{\rm last}\ge1-0.020s$ on crowded nonraw bands.
For the $H/V$ term the first count power is at most
\[
 2+0.00002s+C-(1+0.0000108s)+0.00002s
       -\min(A+1-0.020s,2-0.010s).
\]
The single-interval term costs at most $2+0.00002s$.
On the unit cutoff count the narrow ramps, using the terminal
scalar population or the raw clipping population. Indeed a
larger population in the padding forces minimum coefficient
there, with the resulting field below slot tolerance. In the
first nonraw row use its last broad fraction everywhere.
Since $u+P_0+0.006s+Q=1+0.012s-(S_0-P_0)\ge1+0.006s$,
the second count power is at most
\[
 C-\min(1+0.006s,0.015s+1-0.025s).
\]
For the first display $A+1-0.020s>2-0.010s$ at the present
$C$, giving $2+0.0252992s+\delta_0$. The second gives
$2+0.02527s+\delta_0$. Both are strictly below
$E_{\rm exp}=2+0.0304s+\delta_0$. Count cover exceptions,
sparse memberships and auxiliary activations separately, expiring
at $k^{E_{\rm exp}}$ including proposed entries. Their insertion
powers are below this threshold by the preceding counts.

A plateau has fixed label value before the tent. After the tent,
flattening and folding its signed score is the scalar plus a
function of scalar of slope below $1/2$ up to $O(\zeta)$
rounding. Thus a boundary neighborhood of width $O(l')$ has
preimage of length $O(l')$ through lattice resolution. Only
$P$ boundaries occur per plateau and window. There are
$P(1+H/l)$ plateaus. Their powers are bounded by
$2+0.022s+\delta_0-A+0.00002s$ and
$1+0.0145s+\delta_0$ on nonraw and raw maps. The former is
below $P_e$ by substitution and the latter by $0.00074s$.
Also $E_{\rm exp}/2=1+0.0152s+\delta_0/2<P_e$.
For the exact site count the physical cutoff uses only $6t$
of the spare clip interval. Subdivide the extra strip as a
last raw interval. On the constant arm this decreases the
lower bounds on the inverse slope by at most $6t$, within
the strict margins above. At the physical cutoff
$h/\zeta\le Pk^{C-S_{\rm site}-t}$ there, and the intervening
coarser strip uses the same ramp calculation. Thus the nominal
site power $C-S_{\rm site}=P_e$ is an equality, without
absorbing a factor $\rho^5$ into a polylogarithm.
\end{proof}

\subsection{Passage installations, signed comparison, and pressure interface}\label{sec:p2-passage}

A passage replaces one partition at a fixed midpoint by a finer
one. We keep the original atom order, placing children consecutively
in their parent and preserving the representative on its own child.
An individual exposure ends the passage sequence. A passage through
several levels installs every intervening partition, even if the
next test has already failed.

\paragraph{Short and coarse copies.}
For $n\widehat d\le k^{2+0.01525s}$ the raw arm dominates
$k^{-A}\widehat d$, since $A>1+0.0000001s$ and
$2A-0.00000002s>2+0.01525s$. At the upper boundary the raw
height in birth units exceeds $nR_0$ by a power. Thus up to $R_0$
the short copy needs only the raw fields, floor, scalar, active and
local support fields and the added radius fields below. For an old
transient atom the unweighted path bound gives disagreement diameter
at most $Pk^{1+0.00000002s}v$. Its raw diameter in birth units
is at most $Pk^{1+0.00000001s}$, by $nv\le k$, and its coefficient
diameter at most $Pk^{2+0.00000002s-A}$ plus the scalar variation.
For a global support at coefficient $k^{-H}$ impose a full ordinary
repair also when
\[
 \begin{gathered}
 1+0.00000002s+b-H\ge1+0.000013s,\\
 |\sigma\cap S_{k^{-H}}|\ge
 \left\lceil k^{\max(0,2(H+0.000011s)-1-0.00001s)}\right\rceil.
 \end{gathered}
\]
Use mesh at most $0.000001s$ in $H$, taking the larger containing
support and reducing the count by a constant for each source.
The power after division of the $2H$ count is at most
$1-0.000012s$ before mesh losses. If the first inequality fails,
use the direct diameter. Otherwise the path bound through this
many neighbors gives radius $Pk^{H+0.000011s}v$ or an exterior
witness at that radius from each endpoint. Either route after
scaling costs $Pk^{0.000011s}v$ plus scalar displacement $O(v)$.
Local caps and auxiliary differences respect $R_0$ as well.
This proves the diameter hypothesis used in renewal. Comparing
old and actual representatives uses the same direct and exterior
routes, with displacement $O(v)$ absorbed by the midpoint gap
on leaving the slab. Within a slab extend an old dual field by
lower cones in the actual distance, allowing it to decrease at
old representatives by $Pv$. The negative-set bound then charges
at most $PvA_\sigma^\circ$ there. Conversely old replicated fields
at half scale and new short fields suffice. A pair above $R_0$
uses the two representatives and their $O(R_0)$ distances to
the pair, while a smaller distance uses the short fields.

On lengths $b\ge1-0.014s$ include a coarse copy with linear
coefficient $k^{-0.5-0.008s}$. Split at birth above
$k^{1+0.00002s}$ labels within $30v$ or
$k^{2+0.00004s-b}$ within $k^{1+0.00002s}/n$.
The overlap factors at a depth are respectively $O(1)$ and
$O(k^{1+0.00002s-b})$, so both tests cost $Pn/k^{1+0.00002s}$.
The latter padding contains every incident sector and its neighbors
for large $n$, giving population power at most
$2+0.00004s-(1-0.014s)<1+0.0141s$. Use this linear arm by
maximum, with the active or stationary cap and taper in the
corresponding individual copy. Include it also on the grid with
this population test. A gap $h/P$ at multiplier $\lambda$ requires
separation at least $hk^{0.5+0.008s}/(P\lambda)$ since the
multiplier variation times the cap is $o(h/P)$. Equal slots
force moving diameter smaller by the chosen logarithmic factor.
The resulting power $(1+0.0141s)/2-0.5-0.008s$ is negative.

\paragraph{Component rows and provisional reservations.}
Take a decreasing grid from $0.470$ to $0.015s$ of step at most
$0.001s$, inserting $0.02901s$ and the tag row
$b_*=1/3+0.009s$. A slab enters at the largest row strictly
below $b$ and goes directly to individuals if no such row exists.
At every possible node and each eligible row $c$ form the
components of the graph on the entire node with edges
$\beta_{il}\le k^{c-0.00001s}v$. Store a spanning forest.
The provisional pieces are intersections of these components
with original atoms. The components are nested since the threshold
decreases. Their paths may leave an atom. Use the following
row parameters.
\[
\begin{array}{c|c}
 \text{quantity}&\text{power}\\ \hline
 \text{ordinary relative watch precision}&c-0.00002s\\
 \text{number of forced rows}&2c-0.0001s\\
 \text{width discount }d_c&1-2c+0.0002s\\
 \text{allowance }a_c&2-2c+0.0003s\\
 \text{whole-atom radius allowance }i_c&0.5+0.0002s-c
\end{array}
\]
Index $B_{\rm sl}$ by disjoint depth and length lists $\mathcal L$
and by $j$ equal to the original quotient or any eligible component
row $c$. Let $L_{\sigma,j}$ be that quotient's width pilot,
$L_{\mathcal L,j}^*$ its $H_1$-th largest reading or zero on a
short list. Use $\delta_{\rm orig}=1$ and the least dyadic power
$\delta_c\ge k^{-d_c}$. The complete sum is
\[
 B_{\rm sl}=\sum_{\mathcal L,j}\sum_{\sigma\in\mathcal L}
 D_{\sigma,j},\qquad
 D_{\sigma,j}=\delta_j v'_\sigma
       \min(L_{\sigma,j},L_{\mathcal L,j}^*).
\]
Each row uses its own eligible list. Read all rows, store signs
and the actual fair complementary witnesses, and reserve the
first $H_1$ of each before selecting children. Split the union
of winners. Freeze these payments before sampling, retaining
visited ancestors. Run the row watches from
birth. In bins of $b$ of width at most $0.0000001s$ with lower
end $b_{\rm lower}$, split also when the population in padding
$k^{1+0.00001405s}/n$ exceeds the power
$2+0.0000142s-\min(b_{\rm lower},1-0.029s)$.
Indeed the sum of padded populations at a depth is at most
$Pk^{C+1+0.00001405s-b_{\rm lower}}$ by length packing.
Division saves $0.00000015s$ beyond $C-1$, more than the bin
rounding. Use this test only for nodes eligible for passage.

Write $L'_c$ for a calibrated upper bound for the symmetric width
on pieces. It suffices to take a logarithmic multiple of the
original and component bounds. To see this, stably order a piece
permutation by the bits of both identifiers, least significant
bit first in a fixed key. A pass promoting a union $Y$ moves
mass $f_\sigma(Y)-g(Y)$ for the current greedy vector $g$, at most
its symmetric width by complement feasibility. The absolute change
is twice the mass. The final order is common to all starting
permutations. Compare two orders putting any prescribed union
first and last to bound its symmetric width. Use actual nested
widths for monotonicity, or take running maxima of the calibrated
bounds on earlier partitions. Put
$A'_c=A_\sigma+P L'_c$, with the logarithmic factor large enough
for these passes and assembly. On a losing node the clipped lists
give
\[
 v A'_c/\Theta
 \le P(k^\epsilon/H_0+(1+k^{d_c})/H_1)
 \le Pk^{a_c-C}.
\]
Here $1+0.00001s+d_c=2-2c+0.00021s<a_c$.
The provisional tests, the signs determining a winning list
and all actual packet readings are stored at installation.

\paragraph{Paying for a component cut.}
Disqualify for this payment a node with a touched boundary,
an improving descendant or ordinary contrast change exceeding
$k^{-c+0.00002s}\beta_{il}$ on a pair in the node. At first
crossing the two endpoint clocks charge at most $Lnk^{2c}$
over the run. Even power $1+2c$ fits below $C-1-0.00001s$.
On the remaining nodes the actual reference is feasible with
tight endpoints. Subtract it from $f_\sigma$ to obtain a
nonnegative zero-end residual $H$. On the stored fair component
mask $Y_0$ and its complement the residuals sum to the actual
symmetric cut value, at least $L_{\sigma,c}/32$. Choose the side
$Y$ of larger residual, at least $L_{\sigma,c}/64$, as rows and
its complement $Z$ as columns. For $R\subseteq Y$
let $m(R)=\min_{R\subseteq T\subseteq Y}H(T)$.
For a bisection $R=R_1\cup R_2$ union of minimizers and
nonnegativity give $m(R)\le m(R_1)+m(R_2)$. Starting with
$Y$ keep the half of larger minimum until at most
$M=\lceil k^{2c-0.0001s}\rceil$ rows remain. There are at most
$\lceil\log_2(k/M)\rceil$ bisections. The retained minimum is
at least a constant times the calibrated width times
$k^{-1+2c-0.0001s}$. Empty or zero-width cuts require no probe.

For this forced rectangle define the directed extension
\[
 H'(S)=\min\{H(T): R\cap S\subseteq T,\quad
                           T\cap(Z\setminus S)=\emptyset\}.
\]
It is nonnegative, vanishes at both ends and is at most $H$.
Intersection and union of optimizers are feasible at intersection
and union of arguments, proving submodularity. Its greedy prices
are nonnegative on rows, nonpositive on columns and zero elsewhere.
Normalize by the original calibrated component width, taking zero
at zero. For a bound on values observe that $T=Y$ is always
feasible and $H(Y)$ is at most that width. All readings are
monotone chains of constrained minima. To implement one chain,
solve at its middle argument. The least optimal sets are nested.
Indeed intersection and union of two optimizers at ordered constraints
attain both minima, so leastness gives inclusion. Restrict the
two recursions respectively to the middle minimizer and its
complement, contracting it for the latter. The free sets at a
depth are disjoint. Thus the sum of solve powers is at most
$k^{a_0}$ per depth, including the bisections within a logarithmic
factor. Read the reference on the same prefix minor.

Use the vector of forced-row signs $(2X_i-1)_{i\in R}/\sqrt{|R|}$
as the statistic $U'$ and set $V'_{\rm row}=\mu[X(U')\T]$.
For the Euclidean distances $d'_{il}$ of its rows,
$d'_{il}\ge d^\mu_{il}/\sqrt{|R|}$ when $i\in R$ by the
$i$-th column. Prescribe on $Y,Z$ the displacement
$w_i=y_i-p_i^\mu+3v\1_{\{i\in Y\}}$.
On the same side the relative watch controls differences.
Across sides $\beta_{il}>k^{c-0.00001s}v$ by the component
cut. Thus the displacement has slope $Pk^{-c+0.00002s}$
in ordinary distance on these lists. Keep the row values and
extend by the lower cones
\[
 \max_{i\in R}\{w_i-C_7 k^{-c+0.00002s}\sqrt M\,d'_{il}\}.
\]
With $C_7$ sufficiently large this agrees on rows and only lowers
columns. Its slope in $d'$ is $Pk^{-0.00003s}$. At the shifted
ordinary means the forced rows are above all columns by at least
$2v$ since birth means span $v$. Threshold integration gives
at least $2v m(R)$ before normalization. The extension cannot
decrease this lower bound, by the signs just proved.

\paragraph{Calibration for the forced rectangle.}
Here are details of the bounded case of Lemma~\ref{lem:p2-align}
used in this construction. Write $H_b$ for the normalized directed
extension, $\Phi$ for its Lov\'asz extension, $p=p^\mu$ on the node
and $T_b$ for the lower bound just obtained in normalized units.
Every greedy vector has absolute sum at most two, since all positive
entries are on the rows and their sum is at most $H_b(R)\le1$.
We show that among the recorded greedy readings $g_b$ one
has a positive analytical pairing $Y_b$ satisfying
\[
 Y_b\ge T_b/14,\qquad
 \mu[(g_b X)_+]\ge Y_b/3,\qquad
 \max(M_{d^\mu}(g_b),\mu|g_b X|)\le k^{0.0001s}Y_b.
\]
Here $M_{d^\mu}$ is the minimum Euclidean norm of incident costs,
on the whole node. For a directed flow $f_{il}\ge0$ of divergence
$g_b$ the incident cost at $i$ is
$\sum_l(f_{il}+f_{li})d^\mu_{il}$. Identified labels are combined
before taking the norm.

For a vector statistic $U_b$ of norm at most one put
$V_b=\mu[XU_b\T]$. Begin with $U'$ above. At radius $\tau$ draw
a standard normal vector $Z$ and read the greedy order at
$p+\tau V_b Z$. Put $L_0=100\log(2n)$ and let $m$ be the
$0.95$ quantile of its value. For any greedy vector $a$,
$m-ap\ge\tau\|aV_b\|_2$ by the scalar normal tail. The maximum
$A(Z)$ of zero and the forms $\tau aV_b Z/(m-ap)$ with positive
denominator has slopes of norm at most one and exceeds one with
probability at most $0.05$. Terms of zero denominator have no
random variation. For independent $Z,Z'$ integrate the derivative
of $A$ along $Z\cos u+Z'\sin u$ from zero to $\pi/2$. At each
$u$ the velocity is an independent standard normal. Jensen on
the integral and the normal moment formula bound the exponential
moment of $\lambda(A(Z)-A(Z'))$ by $\exp(\pi^2\lambda^2/8)$.
One can ignore ties of distinct forms on a null set. Intersecting
with $A(Z')\le1$ proves a superpolynomial tail at $L_0$.
Consequently $\E\Phi(p+\tau V_b Z/L_0)\le m+n^{-100}$ by
Cauchy--Schwarz and the polynomial second moment.

For $|u_i-u_l|\le\|(V_b)_i-(V_b)_l\|_2$ this last expectation
dominates $\E\Phi(p+\tau u Z_1/L_0)$. To see this, smooth $\Phi$
by independent normal noise of variance $\varepsilon'>0$.
The Hessian has zero row sums by translation invariance and
nonpositive off-diagonals since increasing another score can
only reduce a greedy marginal. Interpolate the covariance linearly
from $uu\T$ to $V_bV_b\T$. Differentiation of the normal density
in a covariance direction gives half its second spatial derivative
in that direction, as follows by differentiating the exponential
and determinant. Integrating twice by parts gives the derivative
of the mean as
\[
 \frac{\tau^2}{2L_0^2}\sum_{i<l}
 \E[-\partial_{il}\Phi_{\varepsilon'}]\,
 \left(\|(V_b)_i-(V_b)_l\|_2^2-(u_i-u_l)^2\right)\ge0.
\]
Bounded slopes permit sending $\varepsilon'$ to zero. Condition
$Z_1$ to exceed the threshold in $(0,1)$ giving conditional
mean one, which exists by continuity from $\sqrt{2/\pi}$ to
a value above one. Its probability exceeds $1/7$. Nonnegativity
and Jensen give $\Phi(p+\tau u/L_0)\le7(m+n^{-100})$.
Thus for $\tau/L_0$ above the displacement slope the first
reading reaches $T_b/14$ with probability at least $0.05$.

For each reading try two next matrices. The statistic
$\operatorname{sign}(g_b X)$ gives a one-dimensional field of
pairing $\mu|g_b X|$. For the second, if $M=M_{d^\mu}(g_b)>0$,
divide the optimal incident cost vector by $M$. Differentiating
the norm towards any feasible flow shows that these weights
give minimum weighted flow cost $M$. Round weights up to multiples
of $1/\lceil k\rceil$ and halve, preserving norm at most one.
Enumerate all such weights $w'$ and maximize the dual pairing
subject to
$|\phi_i-\phi_l|\le(w'_i+w'_l)d^\mu_{il}$ with a fixed zero
coordinate. Flow duality gives at least $M/2$. The statistic
$(w'_i(2X_i-1))_i$ has matrix row distances at least
$(w'_i+w'_l)d^\mu_{il}/2$ by its two indicated columns.
Thus half the dual field is admissible. Skip the second choice
at zero, detected by testing every class sum of the unnormalized
greedy vector exactly. Indeed after zero contraction every
nonzero divergence has positive incident cost. Use a radius
$\tau'=\tau L_0^5$ and retain the larger new reading. Applying
the quantile bound to the better of the two fields gives, with
constant conditional probability, a reading at least
\[
 \bigl(g_b p+\tau'\max(M,\mu|g_b X|)/(8L_0)\bigr)/7-n^{-100}.
\]
For the previous reading use
$Y_b=\mu[(g_b X)(1+\tau U_b\T Z)]$. Truncating $U_b\T Z$
at $\pm L_0$ costs at most $n^{-90}$ except with negligible
probability, by the scalar tail averaged over the starting law
and the uniform price bound before choosing $g_b$. Hence
$|Y_b-g_b p|\le\tau L_0\mu|g_b X|+n^{-90}$ and
$Y_b\le2\mu[(g_b X)_+]+n^{-90}$ if $\tau\le L_0^{-3}$.
Failure of the desired norm bound forces growth by $k^{0.00003s}$
on a successful next reading. For analysis take the first failure
of this growth among the retained readings. Since
$T_b\ge v k^{-1+2c-0.0001s}/P$ and values are
polynomially bounded after normal truncation, a fixed number
of steps depending on $s$ suffices. Choose the initial radius
by dividing $L_0^{-3}$ by the product of the growth factors
$L_0^5$ for that many steps. This still exceeds the required
slope times $L_0$. The probability of success throughout one
trial is bounded below for fixed $s$. Repeat independently $P$
times, running the full fixed number of stages and storing every
reading. The quantile, growth test, true moment and norm inequalities
only identify a successful reading in the proof.
\par
For execution keep the directed minima and greedy differences
unnormalized. Test $L_{\sigma,c}=0$ first. On the positive branch
the common divisor cancels from all comparisons. For the moment
statistic take exact signs of the unnormalized $g_b X$ for each
bit pattern, with sign zero at equality, then form the public
matrix for that sign pattern. For the dual choice contract zero
distances exactly and round positive distances up within a factor
$1+\varepsilon_0$, using a dyadic $\varepsilon_0\le n^{-B_0}$
and mesh at most $\varepsilon_0 n^{-3}$ since positive distances
are at least $n^{-3}$. Enumerate pinned feasible vertices for
each rounded weight vector. All true potentials remain feasible,
and dividing the winner by $1+\varepsilon_0$ restores true
feasibility. Its pairing therefore exceeds $M/3$ for positive $M$. All vertex tests use rational coefficients of
polynomial bit length by clearing the common denominator and
the determinant bound. Keep exact ties by public priority.
Truncate the normal coordinates at $L_0$, round them and each
matrix entry to mesh at most $n^{-B_0}$ and finally round the
score vector to mesh at most $n^{-100}$. The first perturbations
cost $O(n^2 L_0 n^{-B_0})$ in sup norm, less than $n^{-101}$
for sufficiently large $B_0$. The finite normal cell probabilities
can be rounded with total variation $n^{-B_0}$ by using another
factor equal to the number of cells in the precision. The absolute
norm bound two gives loss at most $5n^{-100}$ in the maximizing
pairing, including comparison of the two next readings. This
argument uses no separation between adjacent scores. The first
quantile bound gives $T_b/7-O(n^{-100})$ before rounding, and
the next bound still uses $1/8$ since the admissible pairing is at
least $M/6$. These errors fit the displayed margins since
$T_b\gg n^{-50}$. Measured comparisons use only the rounded
public scores and unnormalized readings.

\paragraph{Transferring a reading to the posterior.}
We detail the information estimate to specify exactly which
records enter the cutoff. On the ordinary law use the two-sign
row clocks above with entries
$b+d^\mu_{il}\pm(p_i^\mu-p_l^\mu)/2$ at each dyadic distance
$b$ down through the identification floor. Here $b$ locally
denotes a distance. Use the tangent threshold $2^{-100m}$ for
$m=\lceil\sqrt{\log_2(n+2)}\rceil$. The diagonal bound and
martingale tangents give $Ln$ starts. The divergence term in
the deficit bounds variation of the row law by $2^{-49m}$.
For $d^\mu_{il}\le b$ the two current row laws have pointwise
ratios within $2^{8m}$, since each entry changes by at most
$3b/2$ and is at least $b$. Each row has mass below $2^{-20m}$
beyond $2^{4m}b$ by comparison with its diagonal.

Use $2^{12m}$ common independent streams of uniform proposed
labels and unit heights, shared across starting times. At a
row start take the first proposal below its stored probability.
Keep its signed leg only through $2^{5m}b$ at insertion and
again test this bound at use. For each close pair the useful
intersection of acceptance regions has measure at least
$2^{-8m-1}/(n+2)$ after the variation and tail losses, whereas
the union has measure at most $2/(n+2)$. The first acceptance
in the union is common with probability at least $2^{-8m-2}$.
Hence all pairs have a common useful center except with negligible
probability. Truncating each stream after $n^3$ proposals and
using height mesh $2^{-\lceil\log^3(2n)\rceil}$ adds negligible
error by the geometric tail and a union bound. These auxiliary
coins are independent of all probes. Restricting to good lists
for analysis costs at most two in the averaged information.

At dyadic target distance $S$ and doubling rates $r$ from
$r_0\asymp k^{-1/2}$ through one include each endpoint in bin
$b\le S$ independently at rate $\theta_b=\min(1,rS/b)$, using
nested uniform heights. Register all its stored legs on inclusion.
Each leg has entropy at insertion at most $Lb$, so dividing by
$rS$ costs $L$ per start. Fix the public transcript. Put the
independent list seeds and all nested inclusion heights in the
sample space, with the same marginal $\nu_0$ under the starting
and posterior laws. For conditional record laws $P_u,Q_u$ at
seed $u$, factor out the common square root density to obtain
\[
 H^2(\nu_0 P_u,\nu_0 Q_u)=\int H^2(P_u,Q_u)\,d\nu_0(u)
 \le LrS k^{-0.26}
\]
at the information cutoff, by the averaged divergence charge
of Section~\ref{sec:p2-process}. Goodness depends only on the
starting data and list seeds. Restricting both laws to these
lists and renormalizing costs at most two, leaving the heights
independent. No estimate conditional on every good seed is
required. The unthinned graph at an enlarged bin gives leg
disagreement at most $Lb$ under both laws by binary projection.

For every reading include the ratio signs of
Section~\ref{sec:framework} for each greedy difference in units
of $L_{\sigma,c}$ on $[-2,2]$, including overflow tests. This
uses the same chain values. On a successful transcript fix for
analysis a successful vector from one compatible table and
trial. Its distance in one-norm from the corresponding normalized
reading on every other compatible table passing the virtual
checks is at most $n^{-B_0}$. Thus we can transfer this one
fixed vector and use feasibility of each table's own reading
at the end, losing at most $n^{-B_0}$ in positive part.
Take a minimizing flow for this fixed $g_b$. For the
part $T$ of $g_b X$ on edges through $S$, split each difference
at a common center chosen before the membership draws. In $T_r$
retain each leg with its own endpoint and divide by $\theta_b$.
Conditional on bits and centers this is unbiased. In bin
$(b/2,b]$ the total coefficient at endpoint $i$ is at most
$2c_i/b$ for incident cost $c_i$. Group all its legs before
squaring. By Cauchy--Schwarz the squared sum is at most the
total coefficient times the sum of coefficients on disagreeing
legs. Independence between endpoints gives variance under either
law at most $Lb\sum_i(2c_i/b)^2/\theta_b$ when $\theta_b<1$,
and zero otherwise. Summing bins costs logarithms, giving
$LM^2/(rS)$.

For a layer $a\le g_b X<2a$ round $8\sqrt k M/a$ up to $S$,
capping at one. Omitted edges have absolute mass at most $a/8$
by $\sum_i c_i\le\sqrt k M$. Put $F_a(T)=\min(a,(T-a/2)_+)$.
It is at least $a/4$ on the layer and at most $4(g_b X)_+$
everywhere. Telescope $F_a(T_r)$ over doubled rates. Each
difference is determined by the larger record and the coins.
On the joint space restricted to good lists, factoring square
roots of probabilities bounds the change of its expectation by
the joint Hellinger distance times the square root
of twice the sum of its two second moments. Lipschitz continuity
and the variance bound give $Lk^{-0.13}M$ per doubling.
For the initial term assume the posterior positive mean is
at most $Y_b$, as otherwise the desired transfer holds already.
The exact term contributes second moment at most
$La k^{0.0001s}Y_b$ under either law. Since $aS\le16\sqrt k M$, its contribution
is at most $L\sqrt{k^{-0.26+0.0001s}M Y_b}$. Both errors are
$o(Y_b)$ even summed over the logarithmically many dyadic
layers above $n^{-50}$. A layer carrying at least $Y_b/P$
of the starting positive mean therefore gives posterior positive
mean at least $Y_b/P$. This argument holds for any successful
reading on the transcript and needs no oracle test of success.

\paragraph{Exceptions in the component payment.}
To allow the halving choices, the probe
first records the constrained minima and chooses $R$ on the fixed
table. The matrix uses the starting law for each possible $R$.
The simultaneous record bound uses the whole transcript, whose
expected information is $Lk^{-d_0}$ at no gain. The charge cutoff
$k^{-0.26}$ fails with probability at most $Lk^{0.26-d_0}$.
For direct rejection choose a maximizing rejected discrepancy
pair per node and dyadic distance. Across disjoint nodes these
pairs form a matching, so the sum of mismatches divided by
distance on a birth world is $Pn$. For a posterior choice first
bound the maximum of conditional expectations by the conditional
expectation of the within-node maximum. Sample the full clipped
list with probabilities at most $P/H_1$ before disqualification.
The tower property gives $PnD/H_1$ expected rejected ratio.
Markov at $k^{-0.55}$ saves a power since
$x+10t+0.55<C-1-0.00001s$. On the good event, the rejected
contribution to the positive part is at most the sum of $f_{il}$ times rejected disagreements,
where $f_{il}$ is the minimizing incident flow. This is at most
$k^{-0.55}\sum_i c_i\le k^{-0.55}\sqrt k\,k^{0.0001s}Y_b$
by Cauchy--Schwarz. On the flag the positive part is bounded
by $H_b(X)+n^{-B_0}$ by feasibility and nonnegativity. Write
$t_\sigma=v_\sigma k^{-1+2c-0.0001s}$. Since $H'\le H$,
on each remaining transcript the ordinary posterior expectation
of $\1_G H(X)/L_{\sigma,c}$ is at least $t_\sigma/P$, absorbing
the mesh error. This estimate includes the probability of the
flag. To sum, fix
one component row, depth and length band. The actual nonnull
sampling weights are $D_{\sigma,c}/\Theta$, before any deletions,
with the remainder null. They sum to at most one and each is
at most $1/H_1$ since all winners have the same $v'_\sigma$ in
the band. Thus every list of $m'$ disqualifications costs at most
$m'/H_1$, with the powers above strictly below the denominator
power. Information and rejection failures cost their probabilities
under this same draw. For each surviving transcript bound its
probability by $P/t_\sigma$ times its contribution to the
expectation of $\1_G H(X)/L_{\sigma,c}$ under the draw.
Here $t_\sigma$ is fixed before selection. Average back by the
tower property, dropping the success restriction by nonnegativity.
Pointwise on positive widths,
\[
 \frac{D_{\sigma,c}}{\Theta L_{\sigma,c}t_\sigma}
 \le\frac{\delta_c v'_\sigma}{\Theta t_\sigma}
 \le\frac{2k^{-0.0001s}}{\Theta}.
\]
Zero widths are never selected. Thus the surviving payment
costs at most $Pk^{-0.0001s}$ times the expected sum of
retained node residuals divided by $\Theta$. For disjoint nodes, concatenate their
prefix minors with the intervening gaps. Diminishing returns
bounds the sum of their values on $X$ by $f(X)$ after including
the gaps, whose residuals are nonnegative by feasibility.
Subtract the common reference base. The sum of the node residuals
is therefore at most its slack. Summing the $P$ rows, bands and
depths gives $Pk^{-0.0001s}\Lambda+o(1)$ for the component
part of $\Nav{B_{\rm sl}}$. This uses no improvement implication
from a parent to a child.

\paragraph{Passage watches.}
We specify the stopping tests and counts. All counts below are
after extraction of $Ln$ from expected totals, using
$\mathcal B\le k^{x+6t}$ in powers, or retaining the factor
$1+\mathcal B/k^{x+10t}$ before the stop ledger is closed.
Use a mesh of at most $0.000000001s$ in the coefficient index
$H$ for $r=k^{-H}$. On the initial partition set
\[
 \begin{gathered}
 r_b=\min(0.5+0.00000008s,\max(0.0149s,b+0.00000005s)),
 \\
 m_H=\max(0,2H-1-0.00000014s,H-b-0.00000003s).
 \end{gathered}
\]
Apply the local union and overflow test first, including every
propagated rejection entry in passive copies. On sectors that
remain passive omit the last arm for $b>0.5+0.00000005s$.
Through $r_b$ test support membership directly. Above it test the count
$\lceil k^{m_H}/8\rceil$ in the slab per source, reducing the
constant further for a bounded union of sources. Count the
preceding index also at the current enlarged radius. Test through
$H=1+0.000019s$. Smaller coefficients use the direct base bound
on internal pairs. For membership through the start include
neighboring slabs within $k^{0.000000006s}$ times their own
length of the entry. Use ordinary sources for full repair and
rejection sources for passage. The ordinary full test continues
on all rows. On row $c$ use the latter tests directly through
$c+0.000001s$ and thereafter replace $m_H$ by
\[
 m'_H=\max(0,2H-1-0.00000014s,H-c+0.000004s,m_H),
\]
where an arm defined only above its start is included only
there. For the count exceeding the slab population the test
cannot fire. Retain each fixed support's witnesses at installation.

For the corresponding absolute tests use pairs in the
$k^{0.000000006s}v$ enlargement, with distance through
$k^{H+0.000000008s}v$ and tolerance $k^{-0.000000003s}v$
on $|e_i-e_l|$ and $v^-_{il}$. Use one offending pair through
the direct start (with $0.000000004s$ radius padding), and a
matching reaching the preceding or current count divided by
eight thereafter. The initial rejected split test on original
atoms has threshold $k^{-0.0000001s}v$. On row $c$ use
$k^{-0.000004s}v$ for any internal piece split. Impose from
birth for each earlier parent of path exponent $p$ the further
watch
\[
 \Prb(G^c,\ \text{some such parent splits})\le
                         k^{p-c+0.0001s}v.
\]
Here $p=\min(0.5+0.00001s,b+0.00001s)$ for original atoms
and otherwise the preceding component row. One can raise $p$
to $c$ if smaller. A split of a parent forces a differing
edge along a recorded path even if intermediate vertices are
outside that parent. For the matching tag, at every dyadic
$h$ test the rejected expectation of the maximum number of
disjoint disagreeing pairs through $h$ against
$hk^{-1/3-0.008s}$. On failure tag permanently and advance
through $b_*$ if available, recording every row. Tag also
shorter slabs and those already at or below $b_*$.

For full ordinary contrast repairs test the whole slab through
$z=0.5+0.00001s$ in steps at most $0.0000001s$ for a matching
of changes $|e_i-e_l|>k^{-z}\beta_{il}$ of size
$\lceil k^{2z-0.000006s}\rceil$, using one below power zero.
Disjoint first crossings cost at most $Lnk^{2z}$ endpoints by
the ordinary clocks, even allowing the looser power
$1+0.000003s+2z$ after extraction. Division costs at most
$1+0.000009s$ with this allowance. The support tests cost
$2H-m_H\le1+0.00000014s$ above the start and at most
$2r_b$ below. For absolute tests the same bounds hold with
twice the distance and tolerance losses in the exponent.
Color the enlarged intervals at each length using
$O(k^{0.000000006s})$ colors by length packing.
Together with the strong split test, the extra diameter test
and severity these costs fit $1+0.000018s$.

For rejected comparisons the corresponding powers are $x+H-m_H$
or $x+H-m'_H$, with one copy of the tolerance loss. Indeed on
each stopped matching of distance through $h$ the sum of rejected
masses is controlled by the terminal number of mismatches, at
most $Pnh$ on any birth world. Apply this after summing disjoint
first crossings. Initially $H-m_H\le\min(0.5+0.00000007s,
b+0.00000003s)$ when the tree applies, and the square bound
suffices otherwise. The split watch uses the actual shorter
witnessing tree through $k^{b+0.000000003s}v$ or the merging
edges through $k^{0.5+0.0000001s}v$. Thus first starts have
power at most
\[
 x+\min(0.5+0.0000001s,b+0.0000001s)+0.0000001s
\]
on eligible lengths. Below the shortest row use the direct start
$0.0149s$ or $b+0.00000005s$ if larger. On a row $c$ the extra
arm gives $H-m'_H\le c-0.000004s$ and the direct test costs
$x+c+0.000001s$ before the small mesh losses. A piece split
uses an edge through $k^{c-0.00001s}v$, giving power
$x+c-0.000006s$. For the earlier parent watch choose one split
edge per failing slab on each rejected world, at scale $Pk^pv$.
Its count power is $x+c-0.0001s$. For the tag use the entire
matching, giving $x+1/3+0.008s$ on the traversed rows.
Each subsequent passage therefore fits $1+c+0.0001s$.
On leaving the last row, including direct individual entry,
this is at most $1+0.0151s<P_e$. Cap actual individual changes
at $k^{P_e}$.

\paragraph{Radius witnesses.}
For the absolute comparisons on the initial partition, store the
following band (radius) fields \emph{only} at the initial-partition
indices $H>r_b$, using the original initial-partition neighbor
counts $m_H$ (with the direct test below $r_b$). The row-dependent
counts $m'_H$ on row $c$ govern only sparse rejection supports and
the piece/parent rejected matching propagation below; they create no
new band or radius fields entering the measured window widths (in
particular, no band field is created on $c+0.000001s<H\le r_b$).
At length $v$ put $H_v=k^{0.000000002s}v$.
For each $H>r_b$, take the prescribed initial neighbor count
$\lceil k^{m_H}/8\rceil$ in the ordered list of
\[
 k^{-H}\beta_{il}+k^{-0.000000001s}|y-y_l|
\]
at scalar argument $y$, padding by infinity and clipping the
order statistic at $H_v$. Denote this radius by $R_i(y)$.
Include it and clipped separating maps on $k^{-H}\beta$
at dyadic heights $l\le H_v$ times $\min(1,R_i(y)/l)$.
Use multiplier one within $k^{0.000000006s}v$ of the band's
midpoints, tapering to zero at twice this distance. At birth,
before freezing the population tests, split at $k^{1+0.00001s}$
birth labels in a constant enlargement of these windows and
subdivide further at $k^{1+0.0000001s}$, exposing terminal
nodes as in the initial cuts. At each length the padded
windows overlap at most $O(k^{0.000000006s})$ times by
packing. Counting label incidences and dividing by the two
thresholds bounds the respective request counts by
$Pn k^{-1-0.00001s+0.000000006s}$ and
$Pn k^{-1-0.000000094s}$ over all lengths.
The order statistic is Lipschitz in the displayed
direct length by comparing each entry. Comparing radii first
and then the clipped map at the smaller of the direct distance
and the larger radius proves separation within $P$. Thus either
two representatives are close directly or they have the indicated
neighbor lists. For the initial tree arm one can take consecutive
vertices of the merging path, with radius power at most
$m_H+b+0.000000006s<H$. On the positive squared arm the
corresponding radius power is
$(1+0.00000004s+m_H)/2=H-0.00000005s$.
When the count exponent is zero use the tree, or, above its
range, $2H>1+0.00000014s$ at the start.

For clarity, the ordinary lists and band fields retain the initial
tests and counts $m_H$ ($H>r_b$, direct for $H\le r_b$), and all
initial path alternatives apply verbatim to subsets of atoms
(pieces) with the same lists of neighbors in the slab. To propagate
an absolute bound from one list to the next (using the initial
counts $m_H$ above $r_b$ for ordinary contrasts $e_i-e_l$, and using
the row counts $m'_H$ above $c+0.000001s$ for rejected contrasts
$v^-_{il}$ \emph{within a piece at the supplying bundle's installation}
on row $c$), take the first index with pair distance at
most $k^{H+0.000000006s}v$. If the direct test does not apply,
the earlier indices must supply lists since the direct alternative
would already place the pair inside the preceding enlarged
range: for ordinary contrasts ($H>r_b$) these neighbor lists are
supplied by the initial paths and stored band fields, whereas for
row-$c$ rejected contrasts inside a current piece on the extra arm
(including $c+0.000001s<H\le r_b$) they are supplied directly by
that piece's component path (whose edge exponent $c-0.00001s$ gives
radius $k^{m'_H+c-0.00001s}v \le k^{H-0.000006s}v = o(k^Hv)$),
without requiring any band field at $H\le r_b$. (Whenever two
endpoints lie in different current pieces of an earlier parent of
path exponent $p$, we bypass this fine propagation for $v^-_{il}$
altogether and invoke the parent split watch directly, as below.) The first neighbors pass the direct test against their
endpoint. At each next index match preceding good neighbors to
new ones violating the previous bound by more than the absolute
tolerance. Each such edge is a violation by triangle inequality
for the rejected metric or the contrast difference, and fits
the current enlarged radius. If a quarter of the new list were
bad one could match at least an eighth of the smaller list,
contradicting the preceding-count test. At the last index match
the two good lists against each other. Adding the tolerances
over the bounded number of levels costs $P$ times the tolerance.
The same reasoning applies to a smaller slab in a larger
enlargement because the required counts decrease with $b$.
For a support test use an exterior neighbor among the list
whenever the whole piece is not already close.

For a parent preceding increment row $r\ge c$ keep the paths
at its own installation. When two endpoints belong to different
current pieces of such an earlier parent, we do not invoke the
same-scale fine propagation for $v^-_{il}$; instead the earlier
parent watch gives directly
\[
 v^-_{il} \le \Prb(G^c,\ \text{some such parent splits})
          \le k^{p-c+0.0001s}v.
\]
For the coarse payment diameter and ordinary mean displacement on
this earlier parent, on the extra arm follow the first
$\lceil k^{m'_H}\rceil$ vertices of its installation path or stop
upon reaching the other member; the radius after scaling has power
at most
\[
 m'_H+p-H\le p-c+0.000004s
\]
when that arm binds. On the squared and tree arms use the
original paths just proved. In a current piece at the supplying
bundle's installation, the extra arm uses its component path of
edge exponent $c-0.00001s$, giving radius
$k^{m'_H+c-0.00001s}v\le k^{H-0.000006s}v$ (strictly below $k^Hv$
by a power), which supplies the same-scale fine propagation above.
For ordinary initial displacements apply the same exterior
extension to $e$ and to the rejected contrast separately.
For the latter one may also extend distance from a fixed label,
since its differences are bounded by $v^-_{il}$. The passive
snapshot has zero initial residual. Consecutive extensions
vanish on their preceding exterior, and the neighbor estimates
bound both direct and exterior differences. The scalar inside a
grouped site is common. Consequently both the payment diameter
and ordinary mean displacement on each such parent are at most
$Pk^{p-c+0.0003s}v$. On the whole original atom one can use
$Pk^{i_c}v$, since $(1+0.00001s+m'_H)/2-H\le i_c$ on the
extra arm for $H\ge c$. Here $i_c\le0.5-0.0148s$.
All comparisons use the birth labels before restriction.

\paragraph{Copying rule.}
For $b<1-0.029s$ copy existing slots on passage at rows
$c\ge0.02901s$. Store a fixed nested lexicographic order of
children, with every existing bundle evaluated on the partition
at its own installation. Keep those values constant on all
descendants until replacement. New rejection bundles, including
the triggering one, use the new piece representatives only after
the passive cap test, with activation taking priority. A refresh
installs all affected lists anew. At levels $H\ge1-0.029s$ the
squared arm already dominates the extra arm, since
\[
 2H-(1+0.00000014s)>H-0.02901s+0.000004s
\]
with slack at least $0.00000586s$. Thus the common high slots
need no new partition there. On a surviving low bundle the
support, paths and neighbor counts at installation persist.
Apply the installation comparison to its representative and
any member of a descendant. The difference from a fresh slot
is at most $Pv$ on that installation piece, using the direct
route or its two exterior witnesses. This holds even for
bundles of several ages. Between sites the midpoint gap pays
this error. Inside a site binary identifiers times $v$ bound
the discrete distance, costing $PvL'_c$ by the bit passes.
Unchanged lists after coalescing have identical signatures,
preceding sets and tie pilots. Trace the support and exterior
boundary paths on inserting a new bundle. On a full rebuild
use fresh representatives. For contact comparisons use the
installation neighbors on the moving side and sample the
current piece on the other side.

\paragraph{Mixed contacts.}
At a sparse contact of period $h$ a deep moving anchor has
separation at least $s_*=hk^H/P$ from every opposite individual,
with multiplier at most one. Indeed the changed row counts $m'_H$
concern sparse rejection supports rather than band fields: for a
piece at the supplying bundle's installation, failing the direct
diameter test supplies a shallow neighbor exterior to the sparse
support at the same angular position within $o(k^Hv/P)$, obtained
directly from the preceding list count and that piece's component
path (whose radius is $k^{m'_H+c-0.00001s}v\le k^{H-0.000006s}v$,
including on $c+0.000001s<H\le r_b$; older parents do not supply
same-scale witnesses for newer bundles).
Its depth after scaling is negligible compared with $h/P$ since
$h\ge v/\rho$. It cannot be the deep mover. On the original band
(radius) fields, every stored index satisfies $H>r_b$ by
construction, and the same argument uses the order statistic (with
all initial path alternatives valid on subsets of atoms) while
equal slots force logarithmically smaller moving diameter.
For a local copy the field vanishes outside its padded sector,
and the cap and taper confine a contributing period to at most
$P K=o(V)$ (or $P R_0=o(V')$ on the second spacing).
Thus a window meets only constantly many such sectors per color.
Charge distinct moving tiles to distinct supported anchors in
their installation lists. In a copied tile keep descendants
together for this charge. Global contractions have the global cap,
and each passive union, active incremental list and frozen ordinary
snapshot has at most $K_r$ entries, with only $P$ bundle ages
and partitions. Hence even summing the moving lists in a contact
costs $PK_r$ movers, zero for $K_r<1$. The support sign factor is
$Pk^{-H}\sqrt{K_{k^{-H}}}\le P/\sqrt\rho$ at every sparse-support
index (including $c+0.000001s<H\le r_b$, using no band population
estimate there). At an original band field (which always satisfies
$H>r_b$ by construction), write $a=0.5+0.00000008s$ and use the
mixed-part argument of Lemma~\ref{lem:p2-ramps}, of power at most
$(b+0.000000002s-H)/2$ above the tree start. If $2H>1+0.00001s$,
the fine birth population $k^{1+0.0000001s}$ gives direct sign
power $(1+0.0000001s)/2-H < -0.00000495s$. In the middle range
$1+0.0000001s<2H\le1+0.00001s$, if $H\ge a$ the same fine birth
population gives direct sign power
$(1+0.0000001s)/2-H \le -0.00000003s$. In all remaining cases
($H<a$, covering both $1+0.0000001s<2H\le1+0.00001s$ with $H<a$
and $2H\le1+0.0000001s$), the condition
$r_b = \min(a,\max(0.0149s,b+0.00000005s)) < H < a$ forces
$H>b+0.00000005s$ in the short tree range, so the mixed-part
estimate gives exponent $(b+0.000000002s-H)/2 < -0.000000024s$.
Every case strictly beats $-t/2 = -5\cdot 10^{-14}s$ uniformly,
exhausting all band fields.

We give the two readings explicitly. Crossing two blocks in
the lifted order changes the two individual price vectors
with opposite coordinatewise signs, by monotonicity of the
sign lift in its preceding set. Each absolute sum is the cell
mass. For positive mass divide the two vectors by it. Their
difference of bit means can be evaluated with independent
draws from these two distributions. For contiguous opposite
pieces the sum through a prefix is the difference of the two
prefix marginals by tightness, so bisect by these masses.
On a contiguous individual lift first sample the individual
by the same bisection. Inside a grouped piece use the actual
conditional jump weights, computed by the sign chains on
the second reading. Zero masses are skipped.

Split at $H=2/3-0.011s$. Above the split the joint registration
factor on a mixed pair is at most
$P(1+nD/k^{2/3-0.01101s})$ by $h\ge v/\rho$.
The exact probe fits since
$x-(2/3-0.01101s)+J_c<C$.
Below it, if a grouped lift requires an exact reading, the
short contact is off cover by the activation margin. A covered
opposite point separated by this margin instead uses the large
distance bound. On the first, $P$-cost reading keep the moving
anchor $i$ and sample the opposite piece $B'$ as just described.
Let $j_0$ minimize $d^\mu_{ij}$ there and put $d'=d^\mu_{ij_0}$.
Off cover the rejected disagreement at this pair is at most
$(1-c_1)d'$ for an absolute $c_1>0$. The rejected opposite
split costs at most $k^{-0.000004s}v$ on a piece, or
$k^{-0.0000001s}v$ on an original atom, both $o(d')$.
Register these events through $P(d'+D)$ and
$P(k^{0.5+0.00001s}v+D)$ respectively. The first reading
has mean information $Lk/n$. After division by $d'$ the
linear cost is at most
$P\rho(k^{0.5+0.00001s}+nD)Lk/n=o(1)$, and the square
root cost vanishes by Cauchy--Schwarz. Thus their sum remains
below $(1-c_1/2)d'$ except with power-small probability.
These bounds precede cell selection.

After the exact reading Markov and the tower property leave
constant conditional probability of sum at most $(1-c_1/4)d'$.
This bounds the rejected disagreement against every opposite
member. Simultaneously ordinary distances are at least
$(1-c_1/8)d^\mu_{ij}$ except with power-small unconditional
probability by ordinary movement at mean charge $Lk^{-d_0}$.
Consequently the anchor sign times the exact jump pays
$\Omega(s_*)$ in expectation before replacing the anchor.
Indeed $(2X_i-1)(X_i-X_j)=\1_{\{X_i\ne X_j\}}$ is nonnegative on
all transcripts. The replacement costs at most twice the
maximum posterior moving mismatch. Its expectation is negligible
by the moving diameter and the simultaneous ordinary upper
bound $P(1+J)$ times the initial distances, where $J$ is the
realized ordinary charge. This argument uses a split watch
only on the opposite piece.

\paragraph{Public slots and packet readings.}
For each current row $c$ use $\lceil k^{N_c}\rceil$ slots, with
\[
 N_{0.470}=1.5+0.001s,\qquad
 N_c=1+c+0.0011s\quad(c<0.470),\qquad
 2w_c=N_c-1-0.015s.
\]
Assign successive installations to successive slots, including
installations immediately superseded. Expire on the first excess.
Use a dummy for an unused or no longer applicable slot. On direct
entry below the first row $b\le c+0.001s$, and on passage the
preceding row is at most $c+0.001s$. The first-start and passage
bounds therefore fit these counts with a power margin. The tag
trigger reaches only rows at least $b_*$ and has power
$x+1/3+0.008s<1+b_*$. The padding is fixed before any test
on the table used in a probe.

At installation divide the successive pieces in their nested
order into packets of size $\lceil k^{2w_c}\rceil$, shortening
the last packet. Read every packet prefix in the slab context.
Also toss independent fair bits on the pieces. In parallel in
each packet retain the mask of pieces with bit one. Adjoin the
masks in packet order and read every resulting prefix. Read the
union of masks with positive increments. Include complementary
queries on the slab and enter every reading in the incumbent.
Repeat with independent bits $P$ times. Empty packets need no
reading. This costs $Pk^{1-2w_c}$ queries.

Here is the norm certificate obtained from the readings. Fix a
greedy piece vector $z$ before tossing the bits. For a queried
union $T$ the two queries and the width give
\[
 U-f(P_{\sigma,-})\le f_\sigma(T)
 \le f(P_{\sigma,+})-U+L'_c.
\]
For mask increments $u_j$ the sum of the positive ones is at
most the value on their union, by removing the intervening
masks from their contexts. The sum of all increments is the
last prefix value. Thus $\sum_j|u_j|\le 3A'_c$. For masks $T_j$
the positive part of $u_j-z(T_j)$ sums to at most $L'_c$ by
the same deletion argument and complement feasibility of $z$.
The total difference is nonnegative, so
$\sum_j|z(T_j)|\le3A'_c+2L'_c$. For one packet $I$ write its
masked sum as half the sum of $z(I)$ and independent random
signs times the entries of $z$ on $I$. Its second moment $M_2$
is at least $\|z|_I\|_2^2/4$. Its fourth moment is at most
$3M_2^2$, by expanding and retaining only even multiplicities
of every sign. The contribution to $M_2$ above $M_2/2$ in
squared value is at least $M_2/2$. Cauchy--Schwarz gives
probability at least $1/12$ there when $M_2>0$. With the
specified repetitions every packet has such a trial except
with inverse polynomial probability of arbitrarily high order.
Sum over trials, then apply Cauchy--Schwarz inside each packet.
It follows that $\|z\|_1\le Pk^{w_c}A'_c$. Any other greedy
vector differs by at most $2L'_c$ in absolute sum, by testing
the union of positive differences. Thus the certificate applies
after choosing the order. The tests can be made on a fixed
table before using the past history to select a packet order,
by taking the fixed nested order for $z$.

\paragraph{Lifting through a partition.}
In a quotient lift put each total on its retained representative.
For an order prescribed on individuals traverse parents in the
given order, restricting the prescription to each successive
part and contracting the preceding parts. In particular both
orders in one increment have the same total on each parent.
A sign block uses the greedy increments of
\[
 S\longmapsto\min_{T\supseteq S}h(T)+\min_{T\subseteq S}h(T)-\min h
\]
for its induced normalized minor $h$ and the prescribed traversal.
Use the same modular shift, if present, restoring it afterwards.
For completeness, both minima are submodular by intersection
and union of their optimizers. For a minimizer $Z$ of $h$ their
sum minus $\min h$ is at most
$h(S\cup Z)+h(S\cap Z)-h(Z)\le h(S)$, with equality at the
two endpoints. Thus greedy increments give a feasible base by
diminishing returns. The first minimum increases and the second
decreases. The negative mass is at most minus the minimum of
$h$, and feasibility on $Z$ forces equality. For either chain,
least optimizers increase along prefixes by the same intersection
and union argument as for the forced rectangle. Solve the two
ends and bisect, contracting the smaller optimizer and deleting
the complement of the larger one at each call. Nestedness
preserves the least optimizer. At one depth the free differences
are disjoint, so the sum of solve costs on $m$ labels is at most
$P(1+m^{a_0})$ over the logarithmic depths. This is the sign
rule of Lemma~\ref{lem:p2-sign-solve}.
Use the same restriction at each end of an exchange. A proper tied
block required to agree stays whole
in these restrictions. Its use requires agreement on the flag
and containment in a piece, as tested by the rank rules of
Section~\ref{sec:p2-ranks}. For agreement on a whole original
atom only its total pairs with the retained bits. In this case
complete the order contiguously within that atom. For a whole
tied increment one may use its internal greedy increments in the
actual context for analysis. This takes at most one extra reading
per label. A sign block crossing a new boundary is split in its
induced contexts, without imposing any agreement across the split.

To verify the norm bound for a prescribed order, stably refine
each current bin by one identifier bit at a time, retaining the
relative traversal on each side. For a promoted label preceding
labels disappear. In a split sign block the other side is also
forced absent in both minima. For either minimum compare an
old optimizer at the smaller prefix with a restricted optimizer
at the larger prefix. Intersection respects absence and the
smaller constraint, and union respects the larger unrestricted
constraint. Submodularity bounds the sum of their costs by the
old sum. Hence the restricted increment increases. For the
delayed side use the restricted optimizer at the smaller prefix
and the unrestricted one at the larger prefix. Union preserves
forced presence, giving the reverse inequality. Changes of
external context have these same signs by diminishing returns
and the sign-chain comparison. The changes within a moved
whole tie have one sign by its fixed internal traversal.
The promoted mass increase is bounded by the bin's symmetric
width on the split, by feasibility on both sides. To sum over
bins, concatenate the promoted parts first and the delayed parts
second, keeping bin order within each side. Removing preceding
labels only increases the respective increments on each side
when evaluated separately. Subtracting all bin totals telescopes
to subtraction of $f_\sigma(\sigma)$. Thus the sum of split
widths is at most the width of the union of promoted parts.
The absolute change in one pass is at most $2L'_c$. Summing
over the bits compares either assembly with the common unsplit
prescription. This argument bounds the \emph{difference} even
when an internal individual price is large.

On a nonimprovement, start with one sign block for the slab,
in traversal order. Its total negative mass is
$-\min f_\sigma\le f(P_{\sigma,-})-U$. Its total positive mass
is $f_\sigma(\sigma)-\min f_\sigma\le f(P_{\sigma,+})-U$.
Thus its absolute sum is at most $A_\sigma$. Encode the desired
piece order by successive binary numbers. Split first by the
most significant bit and recursively by each remaining bit,
keeping the traversal within every bin. The resulting sign
blocks have exactly the preceding whole pieces contracted in
their respective minors. Each of the at most $\lceil\log_2(2n)\rceil$
passes costs at most $2L'_c$ by the preceding argument. This
bounds the absolute sum of the assembled sign lift by $PA'_c$.
Use $A_\sigma^\circ$ and $L_\sigma$ alone only on original
quotients. In every fold, assign a small omitted window to the
unique midpoint in its enlargement, on the partition actually
used for the masks. A four-corner mass is bounded by the
symmetric width of the first side in the whole slab, by removing
the preceding set from the first marginal and adding all remaining
labels to the last. Hence post $RL_\sigma$ on original atoms
and $RL'_c$ on current pieces. There are constantly many windows
per midpoint and period per copy, and the geometric sum below
$v_\sigma/\rho$ is $O(v_\sigma/\rho)$. Original losers cost
$PB_{\rm sl}/\rho$. Each installed piece list uses its own
slot, including on immediate replacement, with at most $P$
fields, folds and colors per slot. By the two identifier passes
and the losing reservations, $v_\sigma L'_c\le
P B_{\rm sl} k^{1+0.00001s+d_c-C}$. Thus its row costs at most
\[
 (P B_{\rm sl}/\rho) k^{N_c+a_c-C},\qquad
 N_c+a_c=
 \begin{cases}
 2.56+0.0013s & c=0.470,\\
 3-c+0.0014s & c<0.470.
 \end{cases}
\]
The first power is below $C$, and the second is at most
$3-0.0136s<C$ since $c\ge0.015s$. This argument works at
zero scale without division.

For an increment at row $r$ write $g'$ for the new lift minus
the preceding lift. Both the packet and stable refinement
arguments use widths on nested partitions. Every allowed old
union is still allowed, so the old actual width is at most the
new one. To apply the certificates at both installations without
assuming monotonicity of packet sizes, take the child greedy order with each parent
contiguous and sum within parents. This bounds the parent
norm by the child certificate regardless of the older packet
size. Put $Q_r=a_r+w_r+0.000025s$ to allow for rounding. For each
parent $I$ the bounds are
\[
 \sum_{i\in I}g'_i=0,\qquad
 \|g'\|_1\le A'_{\rm padded},\qquad
 \frac{v A'_{\rm padded}}{\Theta}\le Pk^{Q_r-C}.
\]
Here one may take $A'_{\rm padded}=Pk^{w_r+0.000025s}A'_r$
with fixed sufficiently large logarithmic factor. Substitution
gives
\[
 \begin{aligned}
 Q_{0.470}&=1.3100-0.006675s\le1.3105-0.006675s,\\
 Q_r&=2+0.000325s-2r+(r-0.0139s)/2\quad(r<0.470).
 \end{aligned}
\]

\paragraph{Rebuilding costs.}
On a changed site refresh only windows meeting the site in
their enlargement and only through $PR_0$. Trace each of their
$P$ versions from the root, using the square root stopping
rule on the padded population, including tie pilots. Above this
range the old system persists. Within the copy range only new
bundles need tracing. The other outside rebuilds have the
following costs after extraction of $Ln$. On short direct entry
the count grows as $1+0.00001s+b$ and the square root power
decreases with slope $-1/2$ in $b$. Take the last bin at the
copy boundary. On $b\ge1-0.029s$ use the full first-start
count and the truncated population. These two bounds are
\[
 \begin{aligned}
 1+0.00001s+0.02902s+(2+0.000015s-0.02899s)/2
     &=2+0.0145425s,\\
 1.5+0.00003s+(2+0.000015s-(1-0.02901s))/2
     &=2+0.0145425s.
 \end{aligned}
\]
On leaving $c\le0.02901s$, use $b\ge c$ for the population.
This costs at most
$1+c+0.0001s+(2+0.000016s-c)/2\le2+0.014613s$.
Inside, the packets cost $N_c+1-2w_c=2+0.015s$.
Direct individual entry and exit cost at most
$1+0.01519s+1+0.000015s=2+0.015205s$.
All are below $2+0.01521s$.

For comparison the full, individual, auxiliary and coarse copy
products, in this order, are bounded by
\[
 \begin{gathered}
 1+0.000018s+P_e,\qquad P_e+1+0.000015s,\\
 2+0.015s+0.00002s,\qquad 1+0.000018s+1+0.0141s.
 \end{gathered}
\]
The first two use the full-repair count times the end population
and the individual count times the short lattice work. The third
uses the failed or succeeding list count with replacement and
rounding, and the fourth charges every full repair the entire
coarse population. Their largest possible power is at most
$2+0.015258s+\delta_0<C-1$. The estimates concern stopped
proposals, including the proposal causing expiration.

\paragraph{The signed comparison.}
At a live check use the common scale of
Section~\ref{sec:p2-process}. For a reference order $\pi$ with
lift $b^\pi$ write
\[
 \begin{gathered}
 \Delta_\pi=f(X)-b^\pi\cdot X,\qquad
 \Nav{Y}=\E\left[\left.\frac{Y\1_{\Theta>0}}{\Theta}\right|G\right],
 \\
 \Lambda=\max\left(n^{-20},
 \max_{\text{family, fixed setting}}\Nav{\langle\Delta_\pi\rangle}
 \right).
 \end{gathered}
\]
The brackets average independent window activations on each
table before taking the maximum. The settings include the
intermediate references, with all outside choices fixed.
The following lemma permits charging a signed term first on
the original labels. The absolute value in its proof will
apply to a difference of expectations.

\begin{lemma}[Passage comparison]\label{lem:p2-passage}
Use the component installations and public slots above at a live
no-gain check. For an increment $r\ge c$ at current row $c$ the
normalized norm multiplied by length has power at most $Q_r-C$.
The total normalized transport, initial displacement and rejected
split charges for these increments are power-small, as are the
ordinary changes of unselected quotient and representative terms
read with $Pk$ queries. On a transcript-selected collection of
disjoint reference intervals the signed correction from the
original to the installed lift costs $o(1)(1+\Lambda)$ in
normalized expectation, with a power saving, also on improvements.
For positive pressure one may substitute the original sign
prescription on all refined nonimprovements for the specified
incumbent. Any subset of their original residuals then fits the
substituted slack pointwise. The original floor exponent is
$F=1+0.000033s-b$.
\end{lemma}

\begin{proof}
Use the parent path exponent $p$ for the increment from the
partition preceding $r$. At $r=0.470$ we have
$p\le0.5+0.00001s$. Otherwise $p\le r+0.00101s$, also on
direct entry by the mesh bound. The payment diameter times
the absolute norm bounds transport, by moving positive mass to
negative mass within each parent. The same estimate applies
to a mean displacement after subtracting a common value on each
parent. For the ordinary pairing with $X$ at the starting law,
the birth means themselves vary by at most $v$ in the slab.
Thus the bound for all three uses, divided by $\Theta$, is
\[
 Pk^{Q_r-C+p-c+0.0003s}
\]
per slot. A pairing with the bits is zero on unanimity in every
parent. For a rejected contribution, use the public bound
$Pk^{Q_r-C}/v$ on the normalized norm before averaging over
the observation. The posterior probability of rejected splitting
then averages to its starting probability, at most
$k^{p-c+0.0001s}v$. This works for a selected subset by dropping
its indicator after applying the bound. Division by $z_G$ costs
at most two.

We describe the ordinary displacement estimate for a cheap
reading. Use the original representative $j(i)$ of each atom
and $Z_i=X_i-X_{j(i)}$. For $z$ from zero through
$0.5+0.00001s$ at spacing at most $0.00001s$, let
$\mathcal R_z$ be the permanent signed record through $k^zv$,
rounded upwards. Use nested records, including smaller radii.
Project $Z$ to its conditional expectation under $\mu$ on
each record and take successive differences $D_z$, starting
at the zero vector. The final projection is exact by the merging
paths. For the first projection the ordinary split bound gives
second moment at most $Pk\rho^6v$ per coordinate. For a later
one, draw two independent copies conditionally on the preceding
record at $z'$. Edges through $k^{z'}v$ cancel in the difference
of endpoint increments along the unweighted squared path.
The remaining edges have sum of birth lengths at most
$K_{\rm sq}/(k^{z'}v)$ since each length is bounded by its
square divided by $k^{z'}v$. Ordinary comparability on the
uncovered slab bounds the expected absolute difference by
$PK_{\rm sq}/(k^{z'}v)$. The difference is bounded by two, so
half its second moment, the expected conditional variance,
has the same bound. Orthogonal projection gives
\[
 \max_i\mu[(D_z)_i^2]\le Pk^{1+0.000011s-z}v.
\]
For any fixed transcript and vector $u$ of absolute sum at
most one, convexity gives this bound also for $u\cdot D_z$.
For posterior $Q'$ let $J$ be its realized ordinary charge.
The squared difference of square roots of the two record laws,
summed over outcomes, is at most their relative entropy, hence
at most $Pk^zvJ$ by Lemma~\ref{lem:p2-potentials}. Expand the
mass difference about the starting square root. Cauchy--Schwarz
on the cross term and the absolute bound two on the quadratic
term give, upon summing the increments,
\[
 |(Q'-\mu)(u\cdot Z)|
 \le Pv\left(k^{0.5+0.00003s}\sqrt J+k^{1+0.00001s}J\right).
\]
This is simultaneous in $u$. The representative subtraction
cancels because parent sums vanish and parents refine original
atoms. A quotient chain and its representative correction use
$Pk$ prefix queries. At no gain their expected charge is at
most $Lk^{2-C}$. Jensen's inequality gives the square root
of this bound for the first term.

For each current row and increment, sample a uniform padded
slot \emph{before} testing its indicator. Run the relevant
probe there, returning zero on a dummy, and multiply the mean
by the padded count. This bounds a sum of charges even if
the probability of being selected is small. For the signed
comparison use a separate full probe including the incumbent,
the selection rule, improvement status, prescribed order, both
sign chains, any intermediate orders and the scale readings.
Use the local solve to test the minimum, and the nested
chain recursion of Lemma~\ref{lem:p2-sign-solve} on each
induced minor. At each partition the minor sizes sum to at
most $k$, and the number of partitions depends only on $s$.
Together with the rank readings of Section~\ref{sec:p2-ranks}
this costs $Pk^{a_0}$ and has $\E J\le Lk^{-d_0}$. The
expectation includes slots on which the test fails.

On an improvement restore the representative pairing before
taking a difference. For midpoint $m$, representative map
$j_\pi$ and lift $b^\pi$ on the slab, the identity is
\[
 \sum_i b_i^\pi(m-X_{j_\pi(i)})
 -\sum_i b_i^\pi(X_i-X_{j_\pi(i)})
 =b^\pi\cdot(m\mathbf 1-X).
\]
Since the total is fixed, the change is $-g'\cdot X$. Apply
this identity at both occurrences of the canceling midpoint
term. The original rank calculation includes the representative
term before expansion. Keep the actual partition at both
exchange ends, including in the exchange mean. This leaves
the entire selected change for the full probe. On a
nonimprovement take the difference of the two sign lifts.

Set $g'=0$ off the selection. On each fixed transcript use
$Y=g'\cdot X/A'_{\rm padded}$, with value zero at zero bound.
To make the normalization precise one can take the public
bound $M=Pk^{Q_r-C}/v$ and use $A'_{\rm padded}=M\Theta$
for this statistic. Record $g'/\Theta$ by homogeneous ratio
comparisons, testing zero first and clipping the absolute sum
at $M$. At zero scale the reservations give zero correction.
Round in units of $M$ toward zero, restoring zero parent sums
at the representatives and allowing a factor two in $M$.
With mesh $n^{-100}$ the error per unit of $M$ is at most
$2n^{-99}$. All slot counts and $1/v$ are polynomially bounded,
so this costs $o(n^{-20})$ in the sum. Use these bounded
recordings on every transcript, including rejections. In exact
notation $|Y|\le1$. For fixed coefficients subtract the bit at
a parent representative throughout each parent and sum signed
edge differences along its stored paths. Thus $Y$ is a function
of the global permanent record through $Pk^pv$, even for paths
leaving the slab.

Write $q_\omega,m_\omega$ for the posterior and starting
probabilities of a record outcome $\omega$, and
$h_\omega=\sqrt{q_\omega}-\sqrt{m_\omega}$. For
$\eta=k^{-0.01}$, expand about the posterior square root and
apply $2ab\le\eta a^2+\eta^{-1}b^2$. This gives
\[
 \begin{aligned}
 |(Q'-\mu)Y|
 &\le\sum_\omega |Y(\omega)|
       (2\sqrt{q_\omega}|h_\omega|+h_\omega^2)\\
 &\le\eta Q'|Y|+(1+\eta^{-1})\sum_\omega h_\omega^2\\
 &\le\eta Q'|Y|+O(\eta^{-1})Pk^pvJ.
 \end{aligned}
\]
For the last step use
$(\sqrt q-\sqrt m)^2\le q\log(q/m)-q+m$
and projection of the ordinary charge to the record. The
starting mean of $Y$ is bounded by the initial displacement
already proved, uniformly for the recorded coefficients.
Removing the rejected part of $Q'Y$ and bounding that of
$Q'|Y|$ both use the parent watch and the tower property above.

We check the powers before estimating the retained absolute
term. After multiplying by $M$ and the number of slots, the
two required strict inequalities are
\[
 \begin{aligned}
 N_c+Q_r+\max\{p-c+0.0003s,\,
       0.5+0.00003s+(2-C)/2,\,3+0.00001s-C\}&<C,\\
 N_c+Q_r+p+0.01-d_0&<C.
 \end{aligned}
\]
The last two arms of the maximum are negative. For
$r=c=0.470$ we have $N_c+Q_r\le2.8105-0.005675s$.
The first expression is at most $2.8405$ and the second
at most $2.8105+0.5+0.01-1/3<2.988$.
For $r=0.470>c$ the first is at most
$2.3105+c-0.005575s+0.5-c+0.00031s\le2.8105$,
and the second at most $2.7805+0.5+0.01-1/3$.
For $r<0.470$ we have
$N_c+Q_r=3+c-1.5r-0.005525s$. The first expression
is at most $3-0.5r-0.004215s$. The second is at most
$3+0.5r+0.01-1/3<2.912$, using $c\le r$.
All the margins absorb $L$ for fixed $s$.

It remains to sum $\eta Q'|Y|$ on the flag. On each actual
table and selected interval subtract each lift from the
\emph{same} minor evaluated at the actual bits. Denote the
two residuals by $R,R'$. Feasibility gives $R,R'\ge0$,
including when the minor improves the incumbent. The tied
completions agree with the retained evaluation. Consequently
$|g'\cdot X|=|R-R'|\le R+R'$. To sum this bound, partition
the full order into the selected intervals and the intervening
blocks. For blocks $I_j$ put $P_j=\bigcup_{l<j}I_l$ and
$h_j(T)=f(P_j\cup T)-f(P_j)$. Diminishing returns gives
\[
 \sum_j h_j(X\cap I_j)
 \le\sum_j\bigl(f(X\cap(P_j\cup I_j))-f(X\cap P_j)\bigr)
 =f(X).
\]
The whole-block totals telescope, and outside the selected
intervals we keep the same feasible lifts. Subtracting the
assembled price bounds the sum of the selected residuals by
the full slack, separately for each lift. This calculation
uses the table on which the probe ran, with its own bits and
its own scale.

Let $S,S'$ be the expected normalized slacks before and after
undoing this increment on the selected intervals. Their
difference is the signed pairing estimated above. Averaging
the last pointwise bound first on each transcript and then
over the slots and window choices gives
\[
 |S-S'|\le o(1)+O(\eta)(S+S').
\]
The additive error is power-small. Move the coefficient of
$S'$ to the left in the upper estimate for $S'$. For large
$n$ this gives $S'\le(1+O(\eta))S+o(1)$. Starting at the
actual reference, whose normalized slack is at most $\Lambda$,
undo successive installations in reverse order, including
each intervening row. There are boundedly many steps for
fixed $s$. Summing their signed differences costs
$o(1)(1+\Lambda)$. The argument works for a single selected
miss category and for the collection with its recorded
prescriptions.

\paragraph{Reference for positive pressure.}
For a fixed incumbent replace the sign lift by the original
atom sign lift on \emph{all} refined nonimproving slabs in
the reference, preserving the outside sets. Apply the preceding
signed estimate to this entire substitution. On each table
the assembly inequality bounds the sum of original residuals
on any subsequently selected subset by this substituted slack,
because the omitted residuals are nonnegative. Its normalized
expectation is at most $\Lambda+o(1)(1+\Lambda)$.
For a saved incumbent $U_{\rm old}$, the implication
$m_\sigma\ge U_{\rm old}\ge U$ permits the current
nonimproving sign rule on the old nonimprovements. Use the
frozen endpoint excess for the lower test. It is at most
the current excess since $U$ only decreases. Normalize at
the current scale. Lemma~\ref{lem:p2-birth-res} now gives
power $1+0.00001s-b$ for the original allowance, leaving
$0.000023s$ for rounding and test losses at
$F=1+0.000033s-b$. This use of a subset requires only
nonnegative residuals after substitution. In both closing
comparisons keep the same actual expanded prescriptions,
pricing signed misses on original labels first and adding the
signed corrections separately.
\end{proof}

\section{Sign-Chain Sampling, Endpoint Stars, Exchange Pricing, and Rank Rules}
\label{sec:prices}

We work at a live check of Section~\ref{sec:p2-process}. Freeze the incumbent,
the ordinary law $\mu$, the flag $G$ and all starting records. Write $Q$ for
the ordinary law after a probe, $Q_G$ for its restriction conditioned on $G$
when defined, and $J$ for the realized ordinary charge of
Lemma~\ref{lem:p2-potentials}. Here $J$ is $J_{\rm ord}$ plus
the ordinary matrix and auxiliary record charges. The permanent
weighted Huber deficits and one-transition row tangent excesses
of Lemma~\ref{lem:p2-stars} are already in $J_{\rm ord}$.
For projection to
a record containing the flag use $J^+$, and for simultaneous
bounds use the full decision charge dominating both. At a live
use $z=\Prb_\mu(G)$ satisfies $1-z\le D$. The ultimate epoch loss
$\delta_e$ includes the last removal and may exceed $D$.
A probe may stop on a test of its transcript,
including a test of a posterior probability. It cannot stop on the value of
a hidden bit. In estimates using no gain we include each stopped version
among the alternatives at the check.

We use Table~\ref{tab:p2-params}, in particular $\delta_0=0.997s$,
$C=3+0.01527s+\delta_0$, $k^C=n$ and $a_0=5/3+s$.
Here $P$ denotes a variable polylogarithm and $L=n^{o(1)}$ includes the
clock losses. We display powers of $\rho$ separately or include them in
explicit power margins. All lengths and distances in the first three
subsections are probabilities. Thus a slab of length $v$ has $nv\asymp k^b$,
and an edge of birth length $u$ has $d^0_{ij}=nu$.
We use ordinary distances $d^\mu_{ij}$, even when estimating a payment
conditional on retention. All public grids include their endpoints and
the indicated breakpoints, shortening the last step. Counts are rounded up,
ties use a fixed order, and probabilities used for upper bounds on work are
rounded up to dyadics and capped at one. We describe exact sampling laws.
Implement ratios as in Lemma~\ref{lem:p2-local-interface} by first
testing zero, clipping to the asserted bounds and bisecting by
homogeneous comparisons. Choose inverse polynomial mesh and tail errors
smaller than the reciprocal of the product of all polynomial ranges and
numbers of uses times $n^{-100}$. Coupling by common uniform heights costs
at most the sum of the endpoint errors. In estimates below we omit this
additive error, including on zero outputs.

\subsection{Monotone sign-chain solves and the two base samplers}
\label{sec:p2-samplers}

A context $A$ for a set $I$ is a disjoint prefix. Its normalized minor
is $h(S)=f(A\cup S)-f(A)$ on $I$. In a blocked order each coordinate
is a whole block and the minor is evaluated on unions of blocks.
We need a base whose changes on moving the prefix have known signs.

\begin{lemma}[Sign-chain solve]\label{lem:p2-sign-solve}
For a normalized submodular $h$ on $m\le k$ ordered coordinates one can
read a specified base $b(h)$ with $P(1+m^{a_0})$ queries, with the error
budget of Lemma~\ref{lem:p2-local-interface}. It is tight on every
minimizer, with negative and positive masses $-\min h$ and
$h(I)-\min h$. If $h'-h$ is increasing then $b(h')\ge b(h)$ entrywise.
\end{lemma}
\begin{proof}
Write $u(S)=\min_{T\supseteq S}h(T)$, $l(S)=\min_{T\subseteq S}h(T)$
and $K=u+l-\min h$. For either minimum the intersection and union of
two optimizers are feasible at the intersection and union of the
constraints. Submodularity proves submodularity of each minimum.
Now $K(\varnothing)=0$, $K(I)=h(I)$ and, for a minimizer $Z$,
$K(S)\le h(S\cup Z)+h(S\cap Z)-h(Z)\le h(S)$.
Take the greedy increments of $K$ in the given order. Their sum on
any $S$ is at most $K(S)$ by diminishing returns. Since $u$ increases
and $l$ decreases, their total negative mass is at most
$l(\varnothing)-l(I)=-\min h$. Feasibility on $Z$ forces equality
and tightness, and the total gives the positive mass.

For constraints $A\subseteq B$ take optimizers $S,T$ at $A,B$ for
$h,h'$ respectively. Increasing difference and submodularity give
\[
 h'(S\cap T)+h(S\cup T)\le h(S)+h'(T).
\]
The two left sets are feasible at $A,B$ respectively for either type of
minimum. Thus each primed minimum minus its unprimed counterpart increases.
Taking adjacent differences proves the assertion. Adding outside labels
decreases the increments, by applying this result in reverse. It also
applies to a fixed modular subtraction followed by adding the same
coordinates back. When an ordered block is split into a promoted and a
delayed part, the promoted part forces the other part absent in both
minima and loses preceding labels. For the absence constraint use the
same inequality with the restricted optimizer at the larger prefix
constraint and the unrestricted one at the smaller constraint, so the
intersection respects absence. For the delayed part force presence,
using the union for presence. The promoted increments increase and
the delayed ones decrease. Keep the induced order, shift and tie rule
at every restriction. This proves the comparison also for successive
stable binary refinements. A blocked base gives feasibility only on
unions until it is completed or separately certified.

For each minimum use the least optimizer at every prefix. With $h'=h$
both inequalities in the intersection argument must be equalities.
Leastness at $A$ forces $S\subseteq T$. Solve at the empty and full
prefixes, then at the middle index of every bracket with an interior
index, rounding down. Fix the lower solution in and the complement of
the upper solution out, also imposing the middle prefix constraint.
The least optimum survives, so this restriction returns that very
optimum. Recurse on the two resulting brackets, copying equal solutions
and reading the output values. At one depth the free sets lie in
disjoint differences of consecutive nested solutions. Their sizes
$m_j$ satisfy $\sum m_j^{a_0}\le(\sum m_j)^{a_0}\le m^{a_0}$.
There are $O(\log(2+m))$ depths and $O(1+m)$ nodes. Use the amplified
least solver on each nonempty restriction, comparing outputs first by
value then by size. Abort on nonnesting, inconsistent constraints or
excess work. The union bound applies conditionally at each start.
The empty minor needs only the zero vector.
\end{proof}

For a grouped slab indexed by $\sigma$ use the endpoint and width allowance
$A_{\sigma}^\circ$ of Lemma~\ref{lem:p2-birth-res}. A nonimprovement means
that the best set between the two slab prefixes has value at least
the frozen incumbent. For any atom or contiguous piece let its contrast
be $X_i-X_{r(i)}$, with $r(i)$ its fixed representative. Write $Z$ for
the vector of these contrasts. We estimate internal prices by multiplying
a bounded vector paired with $(Z-\E[Z\mid G])/v$ by a sampled weight $W$.
This scalar is distinct from the transport norm $\mathcal W_d$.

\begin{lemma}[Two samplers]\label{lem:p2-two-samplers}
There are first readings of cost $P$ and completions of cost $Pk^{a_0}$
for the nonimproving reference lift and the change of lift from reference
to a specified mixture of orders, divided by $\Theta$. The internal
vectors have one-norm at most one and
\[
          0\le W\le P\rho^{1000}k,\qquad
          \E[W\mid G]\le P\rho^{1000}.
\]
Call a draw on the uninflated initial position tie an
exact-position draw. For untagged exchange slabs its contribution to
$\E W$ on any one slab, conditional on the table, is at most
$Pk^{4/3-0.016s-C}$. The weighted ordinary mass failing the matching
test defined below at any specified stopped reading is at most
$Lk^{-1/3-0.007s}$.
\end{lemma}
\begin{proof}
Give zero at $\Theta=0$ and omit zero masses throughout. For reference
put $T_0=\sum_{\sigma}v A_{\sigma}^\circ/\Theta$ over the eligible list.
Draw proportionally to these summands, take scalar $T_0/v$ and on
nonimprovement output the concatenated reference sign bases divided
by $A_{\sigma}^\circ$, otherwise zero. Indeed the sum of atom minima,
with the outside prefix value added, is at least the incumbent minus
$\lceil\log_2(2n)\rceil L_{\sigma}$ by the assembly inequality of
Section~\ref{sec:zhu-imports} applied to the minimizing sets.
Summing the two sign masses gives exactly the required norm bound.
The product of probability, scalar and vector is the desired lift
divided by $\Theta$. Even on an installed slab this reading uses
original atoms, representatives and outside prefixes. The signed
change of prescription is separate, by Lemma~\ref{lem:p2-passage}.
The stored sums give $T_0\le P(1+k^\epsilon)$. Guard the individual
shares $vA_\sigma^\circ/\Theta\le Pk^{1+0.00001s-C}$ before sampling,
including on improving and rejected tables.

\emph{Calibration of the exchange paths.}
Fix a normalized prefix minor and its signature tiles. Denote its
quotient by $f$ for this calculation, the ground set by $E$, its
extension by $F$, and the polynomial-aspect payment distance on
tiles by $D$ locally. Contract zero-distance classes, fixing the
same internal subsequence on both paths. In the applications the
positive floor separates distinct movable classes. There is no
exchange on a quotient of size at most one. Write
\[
 \mathcal D=\operatorname{diam}_{\mathcal W_D}
       \{g^\pi_f:\pi\text{ a quotient order}\}.
\]
Use the $O(\log^2(2n))$ separating $1$-Lipschitz coordinates $v^a$
of Proposition~\ref{prop:zhu-imports}(7), with
$D_{ij}\le C_v\max_a|v_i^a-v_j^a|$, $C_v=O(\log(2n))$.
Let $U$ be the first dyadic scale strictly above the $D$-diameter,
so every coordinate has span less than $U$. Halve from $U$ through
the first scale strictly below $\min_{D_{ij}>0}D_{ij}/C_v$.
In each trial draw one uniform phase $X_a\in[0,U)$ per coordinate,
independently across coordinates and trials. Use it on both paths
at every scale. At scale $u$ pass through the coordinates in a
fixed order, using the strip index and bit
\[
 r_i^a(u)=\left\lfloor(v_i^a+X_a)/u\right\rfloor,\qquad
 r_i^a(u)\bmod 2.
\]
Starting with one parent, stably put zeros before ones inside
each current parent and keep the nonempty children.

After each scale every surviving parent lies in one strip of
that scale for each coordinate. Indeed at $U$ the indices for
any one coordinate differ by at most one, so equal parity forces
equal indices. Inductively, a strip of index $r$ at $2u$ has
just the two children $2r,2r+1$ at $u$ since the phase is unchanged.
The pass for that coordinate distinguishes them by parity.
Intervening passes only take subsets and preserve containment.
Thus before every pass at $u$ all coordinate spans in each parent
are less than $2u$, giving $D$-diameter at most $2C_vu$.
After the last scale all spans are less than its strip width,
so the separation inequality precludes two distinct quotient
points in one parent. The ordered children depend only on the
common bits. Stability preserves the fixed tile interiors, hence
the terminal orders coincide for every choice of phases, even
for initially interleaved tiles.

For $A\subseteq E$ put $D_f(A)=f(A)+f(E\setminus A)-f(E)$.
This nonnegative symmetric submodular function vanishes at both
ends. Subadditivity on disjoint sets and uncrossing $A,B^c$ give
\[
 D_f(A\triangle B)\le D_f(A\setminus B)+D_f(B\setminus A)
       \le D_f(A)+D_f(B).
\]
For each $(a,u)$ the residue $\xi=X_a\bmod u$ is uniform on
$[0,u)$ since $U/u$ is an integer. Removing the integer multiple
of $u$ from $X_a$ at most complements the entire bit set, leaving
$D_f$ unchanged. Up to complementation this set is the symmetric
difference of the threshold sets at $mu-\xi$ in the coordinate
range, $m\in\Z$. Integrating over one period counts each threshold
once and gives
\[
 \E[uD_f(\text{bit})]\le
 \int_{\R}D_f(\{v^a\ge z\})\,dz
 =F(v^a)+F(-v^a)\le \mathcal D.
\]
The endpoint terms in the two level integrals cancel. The last
sum pairs $v^a$ with the difference of the two maximizing greedy
bases, so the bound follows by transport duality.

Measure the full cut $H_l=D_f(\text{bit}_l)$ of every pass
$l$ at scale $u_l$ without reference to either endpoint order.
For $m$ passes put $H=\sum_l u_lH_l$. Linearity over all coordinate
and scale pairs gives $\E H\le m\mathcal D$ without independence
across scales. By Markov a trial exceeds $2m\mathcal D$ with
probability at most $1/2$ when $\mathcal D>0$, and otherwise
$H=0$ almost surely. Keep the least measured $H$ and its bits
from $N_{\rm cal}=\lceil(C_{\rm tail}+1)\log_2(2n)\rceil$
independent whole trials. The probability that all exceed the
bound is at most $2^{-N_{\rm cal}}\le n^{-C_{\rm tail}}$.
Use the conditional
tail convention of Section~\ref{sec:zhu-imports} over all installations.

For each coordinate partition $[0,U)$ at all public breakpoints
$mu-v_i^a\in[0,U)$ over $m\in\Z$, labels $i$ and scales $u$.
There are $O(|E|\sum_u U/u)$ such points, polynomially many by
the aspect bound. All indices at all scales are constant inside
each interval. Choosing an interval proportionally to its length
and using one interior $X_a$ thus realizes the exact joint bit law.
Round this cumulative law once per coordinate per trial on the
mesh fixed above. The sum of the endpoint errors fits the mesh
reserve, and every rounded outcome still gives nested strips and
identical terminal orders.
The aspect bound gives $m\le P$. Four prefix queries per cut and
comparisons of dyadically weighted sums suffice, hence $P$ queries
and homogeneous comparisons per calibrated minor. The bit
computations depend only on public data.

\emph{Fresh reading.}
Conditional on the installed grids and specified orders, use
fresh independent coins for each reading. Work on the actual
items, repeating a tile's bit on all its members.
For each path concatenate the induced side lists in current parent
order. With sides $i_1,\ldots$ and $j_1,\ldots$, let $F_{uv}$ be
the value on their first $u,v$ items together with the actual
outside prefix. The cell mass is
\[
 m_{uv}=F_{u-1,v}+F_{u,v-1}-F_{u-1,v-1}-F_{u,v}\ge0.
\]
Rectangular sums use the same four corners. The full sum is exactly
$H_l$ since the sides are complementary tile unions. Retain only
inverted cells in one parent. At each such swap all earlier parents
are present, and the earlier items of both sides in this parent
are precisely the rest of the prefix. With $i_u$ on side zero and
$j_v$ on side one, the greedy vector before the swap minus that
after it is $m_{uv}(e_{j_v}-e_{i_u})$. Reverse the second path.
Since the terminal orders coincide, the signed changes telescope
to the exact difference of the two input greedies with no residual.
In particular, if $H=0$ then every full cut and hence every
nonnegative cell mass vanishes, so the exact exchange is zero.
Choose the path fairly, pass with
probability $u_lH_l/H$, cell with probability $m_{uv}/H_l$ by
bisecting rectangles, and endpoint fairly. Reject a nonretained cell.
If a setting with desired coefficient $\alpha\ge0$ was proposed with
probability $\beta>0$, use absolute scalar
$4\alpha H/(\beta u_l\Theta)$, including every enclosing window,
activation and list choice in the ratio. Thus on either specified end
the product is
\[
 \beta\,\frac12\,\frac{u_l H_l}{H}\,
 \frac{m_{uv}}{H_l}\,\frac12\,\frac{4\alpha H}{\beta u_l\Theta}
       =\frac{\alpha m_{uv}}{\Theta}.
\]
Here a setting $i$ specifies a calibrated minor in a fixed list.
Its coefficient $\alpha_i$ includes the activation $p_I$ and
every prescribed mixture weight. Use the measured cap
$B_i=H_i=\sum_l u_{i,l}H_{i,l}$,
where $H_{i,l}$ denotes the full cut of pass $l$ in minor $i$.
With $Z_0=\sum_i\alpha_i B_i$ draw with probability
$\beta_i=\alpha_i B_i/Z_0$, equivalently by subtotals down the
lists. Thus zero coefficients and zero caps need no draw.
Give zero for $Z_0=0$, inactive lists and padding.
On the support $H_i/B_i\equiv1$, so the weight is exactly
$4vZ_0/(u_l\Theta)$. This cancellation precedes any later selection.

Use these grids on the initial position ties, the disjoint runs
and the joint quotients of merging or crossing runs in
Section~\ref{sec:p2-comparisons}. At a partial crossing use the
two actual local orders, with the earlier runs on both sides
included in the outside prefix. Indeed, factor the interleaving
by the diagonal rounds of the full crossing. For each run pair
compare concatenation to the restriction of the desired
interleaving. At an inverted cell the earlier items of both
lists, including the earlier runs, are precisely the strict
predecessors in its full-crossing grid. For a fixed item the
opposite items passing it form an initial or final segment,
so the changed contexts concatenate in crossing order, with
at most one partially passed run. Thus the changes in the
lift telescope item by item, including at partial crossings.
Singleton indices used to locate a prefix
of the fixed opposite list do not refine its calibration tiles.
Permutations and insertions preserve each tile's subsequence.
No calibration of a finer quotient is charged to this diameter.

For fixed terminal orders let $M_A$ be the sum of retained incident
masses at atom $A$ over both paths and the successive local changes
between those orders, before the common activation multiplier.
Each pass contributes a contiguous opposite run within
the parent, whose sum is the difference of the two endpoint marginals.
Use the actual prefix, including the fixed earlier items of the tile.
A merge tree visits one branch per item and there are only $P$ incident
runs over its levels, bit passes and overlapping windows. On a contiguous
subinterval of pieces the same marginal difference, with preceding
pieces inserted, gives the sum for that subinterval. Bisect by those
sums and draw one piece proportionally, keeping the scalar. In what
follows $A,M_A$ can denote the resulting piece and its mass. Its expected
absolute scalar, including selection, is $\alpha M_A/\Theta$.
Use vector $(b_A^\pi-b_A^{\rm ref})/M_A$ with identical internal
prescriptions at the two contexts. At a swap every changed coordinate
of this end has one sign by Lemma~\ref{lem:p2-sign-solve}, and their
sum in absolute value is the cell mass by tightness. Telescoping gives
the norm bound and the asserted expectation. Piece totals relative
to old representatives are the separate changes of
Lemma~\ref{lem:p2-passage}. Only the two terminal lifts need solving.

\emph{Enclosing payments.}
In both laws $W=v\cdot\text{scalar}$. We specify the accounting
for $Z_0$. Use the single measured $B$ of Section~\ref{sec:p2-process}.
Post $B_{\rm sl}$ and the current endpoint sums first. For each
trial in Section~\ref{sec:p2-comparisons} read the full candidate
profile $b_I=\sum_{J\in\mathcal P_I}|J|H_J$ at window length
$R$, with $H_J$ the four-corner mass on piece $J$. At $b_I>0$
draw by these summands, rejecting when $RH_J<b_I/2$.
Otherwise put $H_I=H_J$ and take the largest power of two
$p_I\le b_I/(2RH_I)$, so $b_I/2\le 2Rp_IH_I\le b_I$.
Use the reference order and zero activation at zero profile.
Run the grid pilots above within the preparation guards. For
measured loss plus transport caps $C_I$ minimize
$p_I C_I-P_0 b_I$ over admissible trials, with $P_0$ the fixed
logarithmic power of that section. Count each shared measurement
once and all distinct copies in both systems. Let $\omega_I$ be
the public list multiplier rounded upward to a dyadic, one for an
unweighted list. It acts outside the raw profile and leaves the
piece probabilities and trial rule unchanged. With the dyadic
$K_{\rm win}$ of Section~\ref{sec:p2-process}, post
\[
 S_{\rm win}=\sum_{I\ {\rm kept}}\omega_I b_I,\qquad
 S=S_{\rm win}+O_{\rm win},\qquad B=S+S+2K_{\rm win}S.
\]
Use the same outer multiplier $\omega_I$ on each window's
contribution to every comparison, error and omission sum.
Thus $O_{\rm win}$ sums $\omega_I R$ times the certified width
on omitted windows. The second $S$ covers strip and quadrature
error and the last term covers truncated folds. Post the bank
caps with corrections, update the incumbent, endpoint and
transient sums, restore live checks and renew invalidated data
in that order. Only then freeze $\Theta$ with the available
original thresholds, before any draw priced by it.

For clarity, write $\mathcal J$ for the theoretical centered
width sum including folds, $E_{\rm err}$ for the summed positive
underestimates on kept windows. The fold and strip estimates of
Section~\ref{sec:p2-comparisons} give
$\mathcal J\le K_{\rm win}(S+E_{\rm err})$ and
$E_{\rm err}\le\mathcal J/(2K_{\rm win})$, hence
$\mathcal J\le2K_{\rm win}S$ and $E_{\rm err}\le S$.
For the reverse bound include the selected fields, since a
collar can enlarge a mask. On the actual two-side minor after
the exterior and intersection, displace one side by $\pm2R$.
The two orders put it first and last. Their losses sum to at
most $(5R/3)H_J$ by the span bound and the complementary
inversion grids, so the centered width is between $RH_J/3$
and $2RH_J$. Summing with weights $\omega_I|J|/R$ defines
$\mathcal J_{\rm win}$ between $S_{\rm win}/3$ and $2S_{\rm win}$.
Thus pointwise on valid measurements
\[
 B/P\le\mathcal J+\mathcal J_{\rm win}+O_{\rm win}\le PB,
\]
including simultaneous vanishing at zero. At $R<v/\rho$ the
omitted window sees just one position. Sum over dyadic periods
and bounded overlap in each fold. Use $L_\sigma$ on original
lists, giving $PB_{\rm sl}/\rho$, and $L'_c$ on installed
pieces. The two identifier sorts and the discounted clipped
lists give $vL'_c\le P(1+k^{d_c})B_{\rm sl}/H_1$, hence at
most $(PB_{\rm sl}/\rho)k^{N_c+a_c-C}$ on row $c$ after
summation, with $d_c=1-2c+0.0002s$, $a_c=2-2c+0.0003s$.

For each trial the sum of the actual $H_i$ is at most $P$
times the sum of the local diameters on simultaneous calibration
success. The disjoint-run diameter and activated energy estimates
of Section~\ref{sec:p2-comparisons} then bound the selected
$p_I C_I$ by $P(\mathcal J_I+b_I)$ for local centered width
sum $\mathcal J_I$. Multiply this local bound by $\omega_I$.
Disjoint enlargement minors in each parity sum to at most the
global widths by diminishing returns, so
$Z_0\le P(\mathcal J+S_{\rm win})\le PB$ for the window lists.
Adding the separately paid bank terms costs at most
$P\kappa^{-1}\Theta$. Hence $Z_0\le P(1+\kappa^{-1})\Theta$.
Calibration is paid at installation, with $P$ readings per
occupied position over the merge levels and trials. A fresh
draw uses stored subtotals and logarithmically many rectangle
bisections. Test zeros exactly and compare each numerator with
dyadic multiples of its denominator, at cost $P$ comparisons
per choice. Round cumulative probabilities monotonically,
preserving equal endpoints and both ends of the unit interval.
Use the cancelled weight formula even for tiny positive shares.

Every retained cell lies in one pass parent, so strip containment
gives $D_{ij}\le 2C_vu_l$ in the local metric even after rounding.
Consequently $W\le P(1+\kappa^{-1})v/D_{ij}$ there.
The positive floor $1/(n\rho^3)$ and $nv\le k$ give the stated
pointwise cap. Away from an exact position the gap is at least
$v/P$ up to the rounding factors, or the inflated tile distance
is at least $h/P$ for window scale $h\ge v/\rho$. Stable interiors
exclude same-tile pairs, and smaller windows meeting the slab have
only that position. Thus here $W\le Pk^{0.00001s}$, with the sharper
$P\rho^{1000}$ for the first moment (the floor, inflation and
$\kappa^{-1}$ together cost at most $P\rho^{10}$).
The uninflated exact-position grids are on the initial position
ties with the actual slab prefix. Before restricting to a cell
check $u_lH_l\le H_i$ on every grid and the entire four-corner
cut $H_l$ against $L_\sigma$ on a position tie,
or against $L'_c$ on the current piece quotient. This passes
because the bit is a union in that quotient. For inflated grids
use the distance estimate above, without bounding a mixed cut
by a single slab width. By cancellation the contribution of
one tie pass per end is at most $vH_l/\Theta$ times activation.
Summing costs $P\sum vL_\sigma/\Theta$ on the original list.
On installed lists guard $v A'_c/\Theta\le Pk^{a_c-C}$ per
padded slot as in Lemma~\ref{lem:p2-passage}. For
$a_c=2-2c+0.0003s$ the sums of exponents are
\[
 N_c+a_c=\begin{cases}
 2.56+0.0013s<C & (c=0.470),\\
 3-c+0.0014s<C & (0.015s\le c<0.470).
 \end{cases}
\]
Thus $O_{\rm win}\le PB_{\rm sl}/\rho$ including all installations.
These estimates give the first moment. Check the enclosing sum,
cut and share bounds on every table, returning zero on a failed
guard. All pass on valid trials, including on rejected inputs,
so no coefficient in the displayed cancellation is lost there.
The first-reading weights are polynomially capped even on failure.
Their errors from invalid trials and rounding, including after
division by $v$, fit the initial tail budget.

For a band $(z/2,z]$ of $W$ let $p'$ be its retained probability.
Use these bands also below one down to $n^{-B_1}$, with $B_1$ larger
than the polynomial amplification exponent plus 100. Smaller weights
are negligible. Continue only on this band. At no gain the weighted
expected charge for a $Pk^{1+a}$ continuation is at most
\[
 Pz\{k+(p'+D)k^{2+a}\}/n
 \le P\rho^{1000} k^{2+a-C},\qquad 0\le a\le a_0-1,
\]
since $zp'\le 2\E[W\mid G]$ and $kD=o(1)$. For an observable
trigger of ordinary weighted mass $m$ the extra full probe adds at
most $LPm k^{-d_0}$, since $J_c-C=-d_0-0.00002s$.
Sum over bands, taking these expectations before conditioning on
any later test. The same bounds hold for the charge of the whole
stopped transition. A fixed number of powers $\rho^{1000}$ in these
estimates costs less than $k^{0.00000001s}$.

For each dyadic birth length $u$ monitor on each possible slab the
ordinary expectation of $\1_{G^c}$ times the maximum number of
disjoint disagreeing pairs of length at most $u$. At a value above
$uk^{-1/3-0.008s}$ tag permanently and force passage through
$b_*=1/3+0.009s$ if available, installing every intervening row.
Tag shorter slabs and those already at or below that row as well.
At disjoint first crossings the chosen matchings on a rejected table
unite to a matching. The surviving birth bound of
Section~\ref{sec:zhu-imports} gives $Pnu$ edges. At each stop
enlarge rejection to ultimate rejection in the epoch, whose
expected losses sum to $\mathcal B=\E\sum_e\delta_e$. By the tower
property the expected count over all epochs is at most
$Pn\mathcal B k^{1/3+0.008s}$ per disjoint family. After extracting
$\mathcal B/D$ this leaves $PnD k^{1/3+0.008s}$, within
$k^{1+c+0.0001s}$ on each traversed row since $c\ge b_*$. On tags
the component paths or the original short paths connect every piece
through length $k^{b_*+0.0001s}v$ in the global signed record.

On an untagged slab $b>b_*$ the original share is at most
$Pk^{1+0.00001s-C}$ or the installed one has
$a_c\le2-2b_*+0.0003s<4/3-0.017s$. The full-cut guard proves the
claimed exact-position bound. Multiplying it by the matching sum
divided by $u$ and by $D$ gives power at most
$x+10t+4/3-0.016s-C<-2/3-0.031s$. Away from exact positions the
first reading costs $P$ and has weighted charge at most
$Lk^{1+0.00001s-C}$. The watched variable is recorded with the
flag at scale $O(u+D)$ and bounded by $P\min(k,nu)$. Project
$J^+$ here, using the same no-gain bound for the full charge.
For a bounded nonnegative variable $V$ on a record,
$Q[V]\le2\mu[V]+2\|V\|_\infty\sum(\sqrt Q-\sqrt\mu)^2$.
After division by $u$ the extra multiplier is at most
$P(k+nD)$, giving power $x+10t+1+0.00001s-C<-1-0.015s$.
Both estimates persist at a later stopped reading by conditioning
back on the first reading. Sum over dyadics and apply Markov at
$k^{-0.0003s}$ to the maximum of the posterior expectations divided
by $u$. This proves the matching assertion.
\end{proof}

\subsection{Endpoint-factored star sampling and aligned calibration}
\label{sec:p2-stars}

For a zero-sum price $g'$ on each atom, orient a nonnegative flow
$f_{ij}$ with divergence $g'$ inside the atoms. Write
$c_i=\sum_{e\ni i}d^\mu_e f_e$ and minimize $\|c\|_2$ to obtain
$M=M_{d^\mu}(g')$. A whole slab with zero total may serve as one
atom. Contract zero distances first, summing demands in each
class. We evaluate $M$ only after checking zero total on every
atom. We shall compare the positive
part of $g'X=\sum f_{ij}(X_i-X_j)$ under two laws, allowing $g'$
to be selected by the observation. For laws $P_1,P_2$ on a record
write $\mathsf h^2(P_1,P_2)=\sum(\sqrt{P_1}-\sqrt{P_2})^2$.

\begin{lemma}[Endpoint stars]\label{lem:p2-stars}
There are ordinary joint records indexed by dyadic target length $S$
and doubling rate $r$ from $r_0\asymp k^{-1/2}$ to one. Their total
expected insertion entropy, divided recordwise by $rS$, is at most
$Ln$. Suppose their squared Hellinger changes averaged over the
record coins are at most $rS k^{-0.012s}$ simultaneously. If
$Y>0$, $\mu[(g'X)_+]\ge Y/3$ and
$\max(M,\mu|g'X|)\le k^{0.0001s}Y$, then
$Q[(g'X)_+]\ge Y/P$ up to negligible floors. The conclusion holds
also with saving $0.006s$ instead of $0.012s$.
\end{lemma}
\begin{proof}
Use all ordinary distance bins $(b/2,b]$ through the first dyadic
covering one, beginning below the identification floor. Include zero
pairs in the permanent graph. The following modification of the
clock argument of Zhu~\cite{Zhu26} controls lists shared by nearby
endpoints. Let $s'=\lceil\sqrt{\log_2(n+2)}\rceil$ and, at bin $b$,
put
\[
 t_{il}^\pm=b+d^\mu_{il}\pm(p_i^\mu-p_l^\mu)/2,\qquad
 \Phi_i=\log\sum_l(t_{il}^+t_{il}^-)^{-s'}.
\]
Include both fixed bits and $l=i$. Normalize the summands to a row
law $P_i$. At new rows denoted by primes the excess above the old
tangent equals
\[
 \DKL(P_i\Vert P_i')+
 s'\sum_l P_i(l)\sum_\pm
 \left(t_{il}^{\prime\pm}/t_{il}^\pm-1-
             \log(t_{il}^{\prime\pm}/t_{il}^\pm)\right).
\]
This follows by expanding the log ratio of the normalized rows.
Include this nonnegative tangent excess for every row and dyadic
bin in the ordinary charge $J$ from the start to the end of each
probe, as in Section~\ref{sec:p2-grouped}. Its expectation is
the expected increase of $\Phi_i$ because the tangent is affine
in the law. These are the same row terms used for disjoint
displacements below. For the storage clock restart at the first
excess at least $2^{-100s'}$. Between restarts
the tangent has constant conditional expectation since its arguments
are affine in the posterior. At a restart its value increases by at
least the threshold. The self summand bounds the range of $\Phi_i$
by $\log(n+2)$, so the total expected number of starts is $Ln$.
Since $x-1-\log x\ge(\sqrt x-1)^2$, factoring the difference of
probabilities shows that stored and current rows differ in total
variation by at most $2^{-49s'}$.

When $d^\mu_{ij}\le b$, corresponding arguments differ by at most
$3b/2$ and are at least $b$. Before and after normalization the
ratios therefore cost at most $4^{4s'}$ in total. The overlap of
current rows is at least $2^{-8s'}$. Outside $2^{4s'}b$ a row has
mass at most $(n+2)(2/2^{4s'})^{2s'}<2^{-20s'}$ for large $n$.
For each bin use $2^{12s'}$ independent streams of proposals
(uniform label, uniform height in $[0,1]$), common to all labels
\emph{and all storage times}. At a start keep the first proposal
below the stored row probability in each stream, storing its signed
leg only within distance $2^{5s'}b$. Filter again by current distance
at use. The accepted regions have union of area at most $2/(n+2)$.
After the two tail deletions and the variation losses their useful
intersection has area at least $2^{-8s'-1}/(n+2)$. The first proposal
accepted by either row thus works for both with probability at least
$2^{-8s'-2}$. Truncate at $n^3$ proposals (failure at most
$\exp(-n^3/(n+2))$ per row), rounding heights to a dyadic mesh
$2^{-\lceil\log^3(2n)\rceil}$. The union bound over proposals, trials,
rows and bins gives negligible failure for a fixed configuration.
Return zero on failure. These coins are independent of the history,
and the potential averages over them. Conditioning on good lists for
this comparison increases the averaged divergence by at most two.
No favorable list is exposed to the probe.

For each $b\le S$ give each endpoint an independent membership
height, common to all rates. Include it at height at most
$\theta_b=\min(1,rS/b)$, recording all its stored signed legs
permanently. Each leg is nonzero with probability at most $Lb$ at
insertion. Binary entropy plus the sign costs $PLb$ in expectation
before thinning, and $\theta_b b\le rS$. Summing over starts proves
the entropy assertion. Keep also the unthinned ordinary graphs at
all enlarged radii. They certify leg probabilities at most
$Lk^{0.000001s}b$ under both laws, since projection onto a signed
leg and the square-root bound give this estimate up to expiration
at charge $k^{0.000001s}$ in units of its registration radius.
Use birth lists for birth comparisons and live lists for small
subsequent changes, enlarging bins by a constant for comparable
distances. This check includes centers outside the slab. The nested
records of actual signed edges used below and the retained recovery
graphs of Section~\ref{sec:p2-grouped} are separate records.

Fix good lists and select a common center for each edge before
looking at memberships. For the sum $T$ on edges through $S$ replace
each difference by its two oriented legs through that center. In
$T_r$ keep each leg with its own endpoint and divide by $\theta_b$.
Conditional on bits and lists this is unbiased, with $T_1=T$.
Group \emph{all} legs at $i$ before squaring. If their signed sum
is $A_i$, Cauchy--Schwarz gives
$A_i^2\le(\sum f_e)\sum f_e|X_i-X_{\rm center(e)}|$ on this bin.
The coefficient sum is at most $2c_i/b$. Independence between
endpoints and the leg bound under either law now give bin variance
zero at full inclusion and otherwise at most
\[
 Lk^{0.000001s} b\,\theta_b^{-1}\sum_i(2c_i/b)^2
       \le Lk^{0.000001s}M^2/(rS).
\]
Summing bins by Cauchy--Schwarz costs a logarithm.

For a dyadic layer $a\le g'X<2a$ round $8\sqrt k M/a$ up to
$S$, capped at one. Empty layers may be omitted since
$\sum f_e d_e^\mu\le\sqrt k M$. The discarded terms have absolute
sum at most $a/8$. Thus $L_a(T)=\min(a,(T-a/2)_+)$ is at least
$a/4$ on the layer and at most $4(g'X)_+$ everywhere. Telescope
from $L_a(T_{r_0})$ through the doublings. The larger record and
the coins determine both terms of a difference. Indeed the smaller
membership set is obtained by lowering the threshold on the same
heights, and every required leg is already in the larger set. For any function $A$
of that joint record,
\[
 |(Q-\mu)A|\le
 \mathsf h(Q,\mu)\sqrt{2(Q+\mu)[A^2]},
\]
by factoring the densities, including the common coin law. The
Lipschitz bound and the variance calculation give cost at most
$Lk^{(0.000001-0.012)s/2}M$ per doubling. Initially assume
$Q[(g'X)_+]\le Y$, since otherwise we are done. The additional
second moment is at most $O(ak^{0.001s}Y)$ by the exact truncation.
Since $aS\le16\sqrt k M$ and $r_0\sqrt k=O(1)$, its error is at
most $L\sqrt{k^{(-0.012+0.001)s}MY}$. Both errors sum to $o(Y)$
over logarithmically many layers between the polynomial floors and
caps, also with $0.006s$. This proves the claim. The negative part
uses the reversed flow.

For later use replace the saving by $-0.000001s$ up to expiration.
The same two calculations, using the larger absolute moment in the
initial term and $2\sqrt{ab}\le\eta a+b/\eta$ with inverse
polylogarithmic $\eta$, give in either direction
\[
 \mu|g'X|\le P Q|g'X|+Lk^{0.006s}M.
\]
Indeed one can absorb half the larger moment after adding both signs.
This argument uses the fixed starting records for the whole interval.
\end{proof}

We next obtain the incident cost bound needed in this lemma from a
sequence of greedy readings. Write $F_H$ for the Lov\'asz extension
of a nonnegative submodular residual $H$ with zero endpoint values.
Work in fixed homogeneous units in which the base norms are polynomially
bounded. Put $p=p^\mu$ and take a vector statistic $U$ with
$\|U\|_2\le1$ pointwise. Set $V=\mu[XU\T]$ and
$d'_{ij}=\|V_i-V_j\|_2$ before the Gaussian draw.

\begin{lemma}[Aligned calibration]\label{lem:p2-align}
Suppose $F_H(p+u)\ge T$ for some field with
$|u_i-u_j|\le\lambda d'_{ij}$, where $\lambda$ is a sufficiently small
inverse logarithmic power. For direct sums impose the inequalities
within summands. A $Pk^{a_0}$ probe obtains, except for an arbitrarily
small inverse polynomial tail on a fixed table, a greedy reading $g'$
and value $Y$ satisfying, up to negligible floors,
\[
 Y\ge T/14,\qquad
 \max(M_{d^\mu}(g'),\mu|g'X|)\le k^{0.0001s}Y,\qquad
 \mu[(g'X)_+]\ge Y/3.
\]
Outside the joint and rejection exceptions specified below,
$T\le P Q[\1_G H(X)]$. For a calibrated original width, in units
of that width, one can take $T=\tau_{\sigma}/P$ with
$\tau_{\sigma}=\rho^6v'_{\sigma}$ and $v/2\le v'_{\sigma}\le v$.
\end{lemma}
\begin{proof}
First we prove the scalar comparison. Put $L_0=100\log(2n)$ and
let $m$ be the $0.95$ quantile of $F_H(p+\tau VZ')$ for a standard
normal column $Z'$. Each base $a$ satisfies
$ap+\tau\|aV\|_2\le m$ by the one-dimensional normal tail.
The maximum of zero and $\tau aVZ'/(m-ap)$ over greedy bases with
positive denominator is one-Lipschitz, and exceeds one with probability
at most $0.05$. Zero denominators have zero variance. To see the
tail bound directly, for this maximum $A$ and independent normals
$Z',Z''$ integrate its derivative along
$Z'\cos t+Z''\sin t$, $0\le t\le\pi/2$. At each $t$ the velocity
is an independent normal, so Jensen on the integral bounds
$\E\exp(\lambda'(A(Z')-A(Z'')))$ by
$\exp(\pi^2(\lambda')^2/8)$. The derivative exists almost everywhere
after removing duplicate forms. Since $\Prb(A(Z'')\le1)\ge0.95$,
the probability of $A(Z')>L_0$ is superpolynomially small.
Polynomial second moments thus give
$\E F_H(p+\tau VZ'/L_0)\le m+n^{-B_1}$.

If $|u_i-u_j|\le d'_{ij}$, the latter expectation dominates
$\E F_H(p+\tau u Z'_1/L_0)$. Indeed smooth $F_H$ by independent
Gaussian noise of variance tending to zero. Its Hessian has zero
row sums by translation invariance and nonpositive off-diagonals
because raising another score decreases a greedy marginal.
Interpolate the covariances from $uu\T$ to $VV\T$. Differentiating
the Gaussian integral and integrating twice by parts gives half the
expected Hessian paired with the covariance increment times
$(\tau/L_0)^2$. This is a sum over $i<j$ of nonnegative multiples of
$(d'_{ij})^2-(u_i-u_j)^2$. Bounded slopes justify passage to the
limit. Condition the scalar normal to exceed the unique level between
zero and one giving conditional mean one (the conditional mean
increases continuously from $\sqrt{2/\pi}$). Its probability exceeds
$1/7$. Jensen and nonnegativity prove
$F_H(p+\tau u/L_0)\le7(m+n^{-B_1})$.

For a read $g'$ try $U=\operatorname{sign}(g'X)$, giving the scalar
field $V$ of payoff $\mu|g'X|$, and the following second choice.
If $M>0$, an optimal flow exists by positivity after contraction.
Differentiating its cost norm toward any feasible flow shows that
it minimizes $\sum w_i c_i$ for $w=c/M$, at value $M$. Round up
on mesh $1/\lceil k\rceil$ and halve, retaining norm at most one.
Enumerate these rational vectors and maximize the dual value
\[
 \max_\phi g'\phi,\qquad
 |\phi_i-\phi_j|\le d^\mu_{ij}(w_i+w_j)
\]
within atoms, grounding one coordinate per atom. Linear programming
duality for the directed flow gives at least $M/2$ since every
rounded cost is at least half the old one. Enumerating vertices after
rounding the public distances with negligible relative error uses
only rational comparisons on the readings. For $U_i=w_i(2X_i-1)$
the $i,j$ components of $V_i-V_j$ have magnitudes
$w_i d^\mu_{ij},w_j d^\mu_{ij}$. Halving the dual field suffices.
Including rounding, one of the matrices thus admits a unit Lipschitz
field paying $\max(M,\mu|g'X|)/8$. Skip the zero norm case.

Start at radius $\tau_0$ with $\lambda\le\tau_0/L_0$. A quantile
success has probability at least $0.05$. At each new radius
$\tau'=\tau L_0^5$ keep the larger of the two new readings. Conditional
on the old one it reaches at least
$(g'p+\tau'\max(M,\mu|g'X|)/(8L_0))/7$ up to negligible error
with constant probability. Clip $U\T Z'$ at $\pm L_0$ in the
identity $Y=\mu[(g'X)(1+\tau U\T Z')]$. Before selecting the
greedy base bound the expected clipping loss by the uniform polynomial
base cap times the integrated normal tail. Markov makes the loss
negligible even after selection. Hence
$|Y-g'p|\le\tau L_0\mu|g'X|$ and $Y\le2\mu[(g'X)_+]$ up to that
loss when $\tau\le\log^{-3}(2n)$. Continue only on growth by
$k^{0.00003s}$. If the middle conclusion fails, the new lower bound
forces this growth since $\tau'/L_0\gg\tau L_0$ and
$\tau' k^{0.00007s}/L_0\to\infty$. Above the target floor the
polynomial cap bounds the number of growth steps by a constant
depending on $s$ and the cap and floor powers. Choose $\tau_0$ by
dividing the last permitted radius by $L_0^5$ that many times, and
truncate superpolynomial Gaussian tails. The product of the conditional
success probabilities is positive uniformly in $n$. Repeat independently
$P$ times and retain all readings. This proves the three assertions.

For an initially unbounded residual use
$\min_T(H(T)+K|T\triangle S|)$ at $S$. Uncrossing in both variables
proves submodularity and the new value lies between $\min(H(S),K)$
and $H(S)$. On a rational field mesh choose $K$ so that one oversized
prefix times the smallest positive interval already exceeds the
target cap. For a continuous target double the radius and raise
a changed threshold set by half the enlarged allowance times the
minimum positive row separation, so it occupies at least this much
length. Contract identical rows. Use the individual sign block below
if a polynomial separation is needed. The regularized slopes are
bounded by $K$ per coordinate. Along a prefix chain the modular
penalties for inclusion decrease coordinatewise. Least solutions
therefore nest by the intersection proof of Lemma~\ref{lem:p2-sign-solve},
and its midpoint recursion applies. These operations and rounding
the Gaussian fields before ordering cost $Pk^{a_0}$, including
the linear readings. A recorded greedy vector satisfies its base
inequality for every consistent table up to the recorded mesh error.

Apply Lemma~\ref{lem:p2-stars} at the joint transcript. Markov and
Lemma~\ref{lem:p2-potentials} charge joint failure at most
$Lk^{0.012s-d_0}$ for a full probe. For rejection write
$r_{ij}=Q[\1_{G^c}|X_i-X_j|]/d^\mu_{ij}$ on positive pairs.
If all ratios are at most $k^{-0.55}$, the minimizing flow loses
at most $k^{-0.55}\sqrt k M=o(Y/P)$. To justify this event on
reserved lists, at each distance bin take one maximizing witness
per disjoint original node. On a fixed table these pairs form a
matching. The sum of rejected indicators divided by bin length
is at most $Pn\1_{G^c}$ on the surviving birth support. For adaptive
selection first bound the maximum of conditional expectations within
a node by the conditional expectation of the maximum, then sum the
disjoint nodes. A uniform padded slot or a sampling law bounded on
every table by $P/H_i$ costs $PnD/H_i$ by the tower property.
For $i=1$ its power is $x+10t+1+0.00001s-C<-1-0.015s$,
and $H_0\ge H_1$. Markov at $k^{-0.55}$ suffices. On exchange
use instead the matching test of Lemma~\ref{lem:p2-two-samplers}.
In each distance bin a matching of ratios above $a$ has size at
most $Pk^{-0.0003s}/a$ by taking expectations on it. Weight both
ends of a maximal such matching by $2a$ for dyadic $a$. Their
union covers the edges in the ratio bin. Since no ratio exceeds
$Pk^{-0.0003s}$, summing the norms
$O(a\sqrt{Pk^{-0.0003s}/a})$ costs $Pk^{-0.0003s}$. The resulting
loss is at most $Pk^{-0.0003s}M=o(Y/P)$. On retained inputs
$(g'X)_+\le H(X)$, proving the posterior assertion.

\paragraph{The width target.}
At reservation time on each original and each provisional
component quotient keep a witness separately from the upper
estimate $L_\sigma$. Let $D$ locally denote the maximum of its
symmetric cut function and $Z$ its value on a fair independent
mask. For a maximizing set $A$, first fix the mask $T$ on $A$.
By convexity of the extension, averaging over the complement
gives at least $(D_f(T)+D_f(T\cup A^c))/2$, as these two sets
are nested. Averaging $D_f(T)$ gives at least $D_f(A)/2$ by
the same argument on $A$. Thus $\E Z\ge D/4$. For $D>0$,
$\E Z\le D/8+(7D/8)\Prb(Z\ge D/8)$ gives
$\Prb(Z\ge D/8)\ge1/7$. Read both sides of
each of $\lceil 7(C_{\rm tail}+1)\log(2n)\rceil$ fresh masks
and store the largest actual cut and its complement. Except
on the prescribed tail this gives at least $L_\sigma/32$,
since $L_\sigma\le4D$. Skip zero width throughout.

Fix a surviving original node $\sigma$ with positive calibrated
width and forest threshold $\tau_\sigma=\rho^6v'_\sigma$.
Subtract the actual reference lift from its prefix minor,
obtaining $H_\sigma$.
The two original boundaries are tight even after subdivision, since
all descendant positions lie between them and boundary priority is
preserved. The lift on each surviving descendant is feasible on
individuals. Only tightness at the two boundaries is needed.
On the stored complementary unions the lift cancels in the sum
of residuals. Read both and take the larger side $Y_0$, so that
$H_\sigma(Y_0)\ge L_\sigma/64$. Concatenate the sign bases of
restriction to $Y_0$ and contraction by $Y_0$. The first has no negative mass and the second
no positive mass, so the resulting tight base $y$ has
$\|y\|_1=2H_\sigma(Y_0)\le2L_\sigma$ up to the calibration constant. Put
\[
 H(S)=L_\sigma^{-1}\min_T\{H_\sigma(T)+\sum_{i\in S\triangle T}|y_i|\}.
\]
It has zero ends, lies between $y(S)/L_\sigma$ and $H_\sigma(S)/L_\sigma$,
and has bounded greedy norms by testing the positive set. The
preceding penalty recursion works coordinatewise.

We describe the ordinary statistics used in $U$. Each has norm at
most one. The individual statistic $(2X_i-1)/\sqrt k$ on the slab
pays $\Omega(d^\mu_{ij}/\sqrt k)$ in expected product with
$X_i-X_j$ when differenced at $i,j$. This suffices above
$k^{1/2+0.0000001s}v$. For each partition preceding the forest and
dyadic length $h$ use on its boundary labels the signs $2X_i-1$
when they disagree with an outside neighbor through $h$, zero
elsewhere, divided by the square root of the boundary count.
Omit empty lists. Use $K_{\rm sq}=k^{1+0.00000004s}v^2$
as in Lemma~\ref{lem:p2-ramps}. For edges of squared cost at
most $a h^2$ and common radius $r'$, look at the first center
within path distance $r'+a h^2$ of the endpoint. If it lies
within $r'-a h^2$, it captures the endpoint and every such
neighbor, since no earlier center can reach either. Thus a
boundary requires an annulus of thickness $2a h^2$ by the
path triangle inequalities. A witnessing center of distance
rank $i$ must be first among the first $i$ centers (order equal
distances consistently). The radius and permutation cost at most
$8a h^2/(iK_{\rm sq})$ by independence and the radius interval
$[K_{\rm sq}/4,K_{\rm sq}/2]$. For ordinary edges count at most $k$
endpoints with $a=1$. For internal edges of $U_r$ use instead
\[
 a\,|U_r\cap\sigma|\le
 k^{r-0.000002s}k^{1+0.000002s-r}=k.
\]
Harmonic summation and the simultaneous choice in that lemma
give boundary count $m_h\le Pk h^2/K_{\rm sq}$ over all these
partitions. For a contracted exterior retain the interior
endpoints. On a crossing in $(h/2,h]$ at least one endpoint
contributes on disagreement, and the product is always
nonnegative. With the actual nonzero boundary count the mean
is at least
\[
 h/(P\sqrt{m_h})\ge \sqrt{K_{\rm sq}/k}/P
       = k^{0.00000002s}v/P\ge\tau_\sigma/P,
\]
since $6t<0.00000002s$. Combine scales with logarithmic loss.

For a crossing excluded only by the short tree cutoff, take
a maximal matching of disagreeing pairs through $2h$ for dyadic
$h$ from half that cutoff through the long cutoff. Use signs on
its endpoints divided by $\sqrt{Pnh}$, zero elsewhere. The birth
support bound ensures norm at most one with a suitable $P$. Every
disagreeing pair through $2h$ touches a matched endpoint. The mean
product on lengths in $(h,2h]$ is at least $h/(P\sqrt{nh})$,
which pays $\tau_\sigma/P$ since $h\gtrsim k^{b+0.000000003s}v$.
These signs are functions of the signed record.

For the remaining permitted cross-atom pairs we give the simultaneous
argument. Use the full signed pattern through the short cutoff,
including splits. Group witnesses through $k^{0.00001s}v$ first,
then by dyadic upper length $h$ up to the short cutoff. Put
$m_0=\lceil h/(k^{0.00001s}v)\rceil$, one in the first band.
Use the broad and narrow pattern tests on at least one and at least
$m_0$ disjoint disagreements through $h$, with squared root-distance
tolerances $10^{-6}m_0\tau_\sigma$ and $10^{-6}\tau_\sigma$ respectively.
They use the entire pattern on these events. Indeed the respective
multiplicities on disjoint nodes are at most $Pnh$ and $Pnh/m_0$
by the birth matching bound. To see the charge, output the patterns
of the stopped nodes in each class, blank elsewhere. On a fixed
global record the sum of their nonblank indicators is at most that
multiplicity. The sum of the restricted squared Hellinger changes
is at most this multiplicity times the global divergence, by
Cauchy--Schwarz on each fiber. For different stopping times use
the terminal conditional expectation of the likelihood ratios
and convexity of $(\sqrt x-1)^2$ at each stop. Registration at
radius $O(k^{0.5+0.00001s}v)$ gives power at most
$1+0.5+0.00001s+0.00001s$ after the common ordinary budget.
The relative contrast watch at $k^{-0.60}$ costs $1.20$ by the
squared change charge, and rejected nonzero patterns at tolerance
$10^{-6}\tau_\sigma$ cost $x+10t+0.5+0.00001s$ by the same multiplicity.
These fit the $1.6$ deletion bound. Compare probabilities of
events in a tested class by taking square roots. In particular an
event of birth mass at least $r\tau_\sigma$ retains at least
$r\tau_\sigma/2$ under the ordinary law if $r\ge m_0$ on the broad test
or $r\ge1$ on the narrow test.

Give the individual witnesses of one band arbitrary nonnegative weights of
sum one, aggregated on atom pairs. Delete isolates and repeatedly
split a component across a proper cut of weight less than the
smaller side size divided by $A m$, where $m$ is the current
nonisolated count and $A=100(1+\log_2(2n))^3$. Delete the crossing
edges and remove isolates. A charged vertex on a smaller side is
charged at most $1+\log_2 n$ times by halving. At each charge $m$
is at least its reverse deletion rank, ordering survivors last.
Thus the loss is bounded by $(1+\log_2 n)\sum_{i\le n}1/i$ divided
by $A$, below one half. At termination every component has the
stated expansion at the final $m$. Let $b_C$ be incident disagreeing
weight on atom $C$ and take $(2X_C-1)b_C/\|b\|_2$ on unanimous
patterns, zero on splits or at zero denominator. The weighted
payoff is at least $\|b\|_2$, since even deleted edges contribute
nonnegatively. If a component is nonconstant, averaging on its
smaller bit class gives $\|b\|_2\ge1/(Am)$. A spanning forest has
at least $m/2$ edges since each component has at least two vertices.
The forest test at birth gives probability at least $m\tau_\sigma/2$
of unanimity with some such disagreement. For $m\ge4m_0$ the
broad test therefore gives at least $m\tau_\sigma/4$ now.

For $m<4m_0$ repeatedly split the surviving vertices wherever the
crossing witnesses have matching number less than $m_0$, keeping
the endpoints of a maximal matching at each split. There are fewer
than $2mm_0$ collected labels and they cover all removed witnesses.
If weight at least $1/4$ was removed, normalized individual signs
on these labels pay $\Omega(h/m_0)$ by distance comparability
(the first band cannot lose positive weight). Otherwise renormalize
the remaining weight, at least $1/4$, and repeat the smaller-side
pruning. A disagreeing edge of its spanning forest separates a
terminal block of the preceding splitting, hence witnesses $m_0$
disjoint disagreements on unanimous patterns, even using edges
subsequently deleted. The narrow test gives the same lower bound
with the new vertex count. This proves payoff $\tau_\sigma/P$ for
every weight distribution. Separating the convex hull of attainable
payoff vectors from the translated positive orthant now gives
simultaneous payoffs since a separator would be nonnegative and could
be normalized to a contradicting weight distribution. Average the
individual and atom statistics separately, lifting the latter
constantly on atoms in the pairing. Concatenate the blocks with
a common logarithmic divisor over all bands so the statistic has norm at most one.

To compute the resulting support lower bound, let $G_C$ be independent
standard normals, $g_i$ independent standard Laplace variables,
$\varsigma_i=\operatorname{sign}(g_i)$ and $\delta=\log^{-2}(2n)$.
Use greedy vector $r$ at scores $z_i=G_{C(i)}+\delta g_i$.
At the crossing $z_j=z_i$ take the mixed four-corner mass at the
strict upper prefix times the density
$\exp(-|z_i-G_{C(j)}|/\delta)/(2\delta)$ and average over the
remaining variables. Denote the result by $a_{ij}$. It is nonnegative
and symmetric by integration against both densities at the common
score. For its Laplacian $L'$ (off-diagonals $-a_{ij}$, zero row sums)
we have
\[
 \E[r_i\varsigma_j]=\delta L'_{ij},\qquad
 \E[r_iG_C]=\sum_{j\in C} L'_{ij}.
\]
Indeed the signed Laplace density is minus its derivative, and
$r_i$ drops by the mixed mass when $j$ crosses upwards. The diagonal
follows by zero total. Differentiating the conditional expectation
in $G_C$ differentiates the translated densities, multiplying by
$\sum_{j\in C}\varsigma_j/\delta$. Bounded slopes and the exponential
density justify the derivative and Gaussian integration by parts.

The ordered cross mass is $\E\sum_i r_iG_{C(i)}=\Omega(1)$.
Greedy optimality bounds the latter below by the expected support
at the replicated normals minus $O(\delta\E\max_i|g_i|)=o(1)$.
For thresholds in $[-1,1]$, atoms are included independently with
a common probability $p_*$ bounded away from zero and one.
Convexity of the extension first on $Y_0$, then on the remaining
atoms conditional on the chosen subset of $Y_0$, gives expected
value at least $p_*(1-p_*)H(Y_0)$, with
$H(Y_0)\ge y(Y_0)/L_\sigma\ge1/64$ by tightness.
Integrate and use nonnegativity elsewhere. Now use the same
$\varsigma$ on every individual block and
the same $G_C$ on each atom block as the coefficient column $Z''$
of $V$. The two identities expand $\E[rVZ'']$ into sums over
$i<j$ of $a_{ij}\mu[(X_i-X_j)(U_i-U_j)]$, with multiplier
$\delta$ for individual blocks and the common divisor understood.
Thus $\E[rVZ'']\ge\tau_\sigma/P$. Sign and normal tails on each block
give $|(V_i-V_j)Z''|\le P d'_{ij}$ simultaneously except on a
superpolynomial tail. Bounded norms and second moments make the
lost expectation negligible. Take a realizing field and rescale
to the allowed radius. This gives target at least
$\tau_\sigma/P-F_H(-p)$ without observing $r$.

Let $W_*=\max_{\Lip_{d^\mu}\le1} F_H$. The individual block
also gives $W_*/(P\sqrt k)-F_H(-p)$. By the relative watch,
$F_H(-p)\le O(v)+Pk^{-0.60}W_*$, subtracting the birth means
$p^0/n$ of span $O(v)$ and using the bounded norm. Averaging
the two lower bounds absorbs the second term, and
$\rho^6/P\to\infty$ absorbs the first. This proves the target.
For endpoint calibration alone the individual block covers the
birth displacement since $Pk^{-0.60}\ll\lambda/\sqrt k$.

Index $B_{\rm sl}$ by depth, length band and quotient list.
Use the original list with multiplier one and a provisional
component list for each eligible row $c$ with multiplier the
upward dyadic rounding of $k^{-d_c}$, $d_c=1-2c+0.0002s$.
Post these before sampling. In each list clip at its own
$H_1$-th width, multiply by $v'_\sigma$ and the list multiplier,
and use zero for a short list. Draw by these payments divided
by $\Theta$, padding with a null outcome. A share is at most
$P/H_1$ before deletions. The deleted counts of
Lemma~\ref{lem:p2-birth-res}, the joint cutoff and direct
rejection thus lose a power-small amount on original lists.
Undo the normalization by multiplying by the clipped width,
at most the measured width, and condition back on the draw.
The original list costs $P\rho^{-6}$ times normalized slack
apart from these exceptions.

On a component list use the stored witness above in the forced
rectangle calculation of Section~\ref{sec:p2-passage}. For
component width $L$ that calculation pays
$vLk^{-1+2c-0.0001s}/P$ in residual on success. The discounted
clipped payment is at most $2vLk^{-1+2c-0.0002s}$, hence costs
at most $Pk^{-0.0001s}$ times that residual. Use the same
pre-deletion share for the exceptions there, including the
additional contrast deletions of count power $1+2c<C-1-0.00001s$.
In either case sum on disjoint nodes of one list first. Inserting
the actual subsets in order, replacing preceding subsets by full
preceding nodes only decreases marginals. The other intervals
have nonnegative residual, so the sum is at most reference slack.
Sum depths, bands and rows last. This proves
$\Nav{B_{\rm sl}}\le P\rho^{-6}\Lambda+o(1)$. The original
calibration applies only to the original quotient. On current
pieces use $L'_c$ and the sign bound $P A'_c$ of
Lemma~\ref{lem:p2-passage}.
\end{proof}

\subsection{Consecutive post-selection and recentered discrepancy boxes}
\label{sec:p2-exchange}

Use the full ordinary signed records frozen at the check. On the
selected piece write $D_r$ for the contrast matrix whose row at $i$
is the difference of the coordinate rows at $i,r(i)$. Thus $Z=D_rX$.
The subscript here denotes the representative map. Independently,
index the records by a level $r$ from zero through $R=0.5+0.00001s$
in steps at most $0.000001s$, inserting $t_*=1/3+0.001s$ and
$b_*+0.0001s$. Let $\mathcal D_{\le r}$ include all lower records
and the first dyadic covering edges through $k^rv$ with the fixed
comparability enlargement. Write $U_r$ for the successive differences
of $\mu[Z\mid\mathcal D_{\le r}]$, starting at zero. Define
\[
 q_r=k^{1+0.00002s-r}v,\qquad
 A_p=1/3-0.009s,\qquad a_{\rm mid}=1/6+0.004s.
\]
Take precisions $a$ from zero to $A_p$ in steps at most $0.001s$,
including $a_{\rm mid}$. Use zero as the initial crude precision,
and denote the previous clear precision by $a'$.

\begin{lemma}[Internal prices]\label{lem:p2-exchange}
At a no-gain check, the exchange reading of
Lemma~\ref{lem:p2-two-samplers} has expected signed centered internal price
of absolute value $o(1)(1+\Lambda)$. The reference price has the
same bound after adding the cheap reference predictor on improvements.
Thus its subtraction there is a signed miss charge. The estimates
hold for each fixed setting with its prescribed averaging.
\end{lemma}
\begin{proof}
We give the posterior estimates first. On a path in the original
partition the sum of squared edge lengths is at most
$k^{1+0.0000001s}v^2$. Hence the final record determines $Z$ by
path summation, even when the path leaves the piece. On tags stop
at $R=b_*+0.0001s$ for exchange. At a positive level condition two
independent copies on the preceding record. Short edges cancel in
the difference. The sum of lengths on the other edges is at most
the squared budget divided by the preceding cutoff. Averaging
the two copies and using ordinary comparability bounds the absolute
first moment of the prediction error by twice this quantity up to
constants. At zero use the birth split bound $Pk\rho^6v$ and
comparability. Conditional Jensen and $|U_{ri}|\le2$ give
\[
 \mu|U_{ri}|+\mu[U_{ri}^2]\le Pq_r,\qquad
 \mu[(eU_r)^2]=\mu[(eZ)(eU_r)]
       \le\|e\|_1\max_i|e\,\mu[ZU_{ri}]|.
\]
The identity follows by orthogonality, also for the first projection.
The vector $e$ is held fixed in these prior moments. On untouched
atoms $\|\mu Z\|_\infty\le Pk^{0.014s}v$ by the original span and
passive comparison. On installed pieces the parent bound of
Lemma~\ref{lem:p2-passage} with $p=c$ gives $Pk^{0.0003s}v$.
For the original reference on an installed slab use instead
$Pk^{i_c}v$ on the whole atom, where
$i_c=0.5+0.0002s-c\le0.5-0.0148s$. This fits even
$q_R/v=k^{0.5+0.00001s}$ in units of $v$.

\paragraph{Selection after the reading.}
Normalize differences to one-norm at most two, dividing by a
constant and restoring it afterwards when necessary. Factoring
square roots on the record at $r$, and expanding
$Q-\mu=2\sqrt\mu(\sqrt Q-\sqrt\mu)+(\sqrt Q-\sqrt\mu)^2$, gives
\begin{equation}\label{prices:linear}
 |(Q-\mu)eU_r|\le
 P\sqrt{k^rvJ\,\mu[(eU_r)^2]}+P\|e\|_1 k^rvJ.
\end{equation}
For later use retain the last radius in this calculation. Every
original merging edge has birth length at most
$k^{0.5+0.0000001s}v$ by the forest rule. For two labels retained
in a refined leaf use their original paths, including any
intermediate labels outside the leaf, in the permanent global
record. Thus even on selected leaves stop at
$R=0.5+0.00001s$ for original contrasts. The preceding squared
path argument with mesh $0.000001s$ gives
$\mu[U_{ri}^2]\le Pk^{1+0.000011s-r}v$, also at zero.
Convexity gives the same estimate for $eU_r$ up to constants.
Summing \eqref{prices:linear} only to this radius gives
\[
 |(Q-\mu)eZ|\le Pv\left(k^{0.5+0.00003s}\sqrt J+
                          k^{0.5+0.00001s}J\right).
\]
At the short cutoff $J\le k^{0.000005s}$ the two powers after
division by $v$ are at most $0.5+0.0000325s$ and
$0.5+0.000015s$. For unrestricted $J'$ use
$\sqrt{J'}\le1+J'$. These ordinary bounds precede rejection
and normalization. For example, writing $z_Q=Q(G)>0$,
\[
 z_Q(Q_G-\mu)Z=(Q-\mu)Z-Q[\1_{G^c}Z]+(1-z_Q)\mu Z.
\]
Use the split bound for the middle term and the appropriate
initial span above for the last, keeping the factor $z_Q$ in
joint estimates.

For a sharper estimate suppose $\mu[(eU_l)^2]\le Pq_l k^{-a'}$
at every $l\ge r$. Include the trivial record in the conditional
covariance list. For either bracketing record $\mathcal D$ the old
prediction error of $eZ$ has second moment at most $Pq_r k^{-a'}$
by orthogonality. With $\eta_{\rm cov}=h=n^{-B_1}$ the ridge
of Lemma~\ref{lem:p2-potentials}, put
$B=\eta_{\rm cov}I+
\mu[(X-\mu[X\mid\mathcal D])(X-\mu[X\mid\mathcal D])\T]$.
With $B''$ evaluated under $Q$ using the old predictor and $B'$
refitted, Lemma~\ref{lem:p2-potentials} charges
$\tr(B^{-1}B'')-n-\log\det B'+\log\det B$. Since $B''\succeq B'$,
each eigenvalue of $B^{-1/2}B''B^{-1/2}$ has
$\lambda-1-\log\lambda\le J$, hence $B''\preceq O(1+J)B$.
This uses the realized charge. Only the trace minus the dimension
has mean zero. Apply the inequality to $D_r\T e$ at both records
and subtract the two old errors. Center the first projection by
its constant mean, which cancels against $Q-\mu$. The resulting
posterior second moment is at most
\[
 P(1+J)\{q_r k^{-a'}+\eta_{\rm cov}\|D_r\T e\|_2^2\}.
\]
Since $\|D_r\T e\|_2\le2\|e\|_1$, the ridge is negligible at the
chosen polynomial precision. Factoring square roots at this very
level gives
\begin{equation}\label{prices:consecutive}
 |(Q-\mu)eU_r|/v\le Pk^{(1+0.00002s-a')/2}(\sqrt J+J).
\end{equation}
For the whole tail after $t_*$ use exactly
$Z-\mu[Z\mid\mathcal D_{\le t_*}]$, the single old error there,
and the last record in the square-root factor. The consecutive
estimate avoids paying this last radius on each individual term.

We record the change of law used below. A bounded vector contributes
on rejected bits at most a constant times the split indicator.
For an untouched original atom use the rejected split watch
$k^{-0.0000001s}v$. For exchange on an installed piece use
$k^{-0.000004s}v$ on splits within pieces. In these two cases
the weighted posterior rejected split mass divided by $v$ after
the first reading costs at most
$P\rho^{1000}(k^{-0.0000001s}+k^{x+10t+2-C})$.
Indeed register the split with the flag at the larger of $D$
and the path radius, project $J^+$, and apply the square-root
bound of Lemma~\ref{lem:p2-two-samplers} using
$D/v\le O(nD)$ and first charge $P\rho^{1000}k^{2-C}$.
The split event is then fixed, so conditioning back preserves
this bound under further readings. Subtraction of the prior
rejected mean uses the same watches.

For the original reference after installation keep the earlier
parent. A split between two unanimous pieces still counts.
For a fixed slot let $S_\sigma$ be a split of some original
atom there. The watch gives
$\mu[G^c\cap S_\sigma]\le k^{0.5+0.00001s-c+0.0001s}v$.
On every table the probability of this reference choice times
$W$ is at most $vA_\sigma^\circ/\Theta\le Pk^{1+0.00001s-C}$,
by the original share guard. For a later selected reading
bound the absolute contribution by a constant times
$W Q[G^c\cap S_\sigma]/v$ on that slot. Use the recorded
upper band endpoint in place of $W$ at cost at most two.
Drop the selection indicator, condition back to the draw,
and apply the pointwise share bound before averaging
the rejected indicator. The same bound holds for the prior
rejected mean by pulling its fixed probability outside the draw.
Summing over $Pk^{N_c}$ padded slots, both costs have power
at most
\[
 \begin{aligned}
 &N_c+1+0.00001s-C+0.5+0.00001s-c+0.0001s\\
 &\quad=\begin{cases}
 -0.470+(0.00112-1.01227)s & (c=0.470),\\
 -0.5+(0.00122-1.01227)s & \text{later}.
 \end{cases}
 \end{aligned}
\]
An absolute whole-atom mean on these slots costs separately
$Pk^{N_c+1+0.00001s-C+i_c}$. Substituting
$i_c=0.5+0.0002s-c$ adds $0.00009s$ to each displayed power,
leaving both negative. For all three cases normalizing the initial retained
mean costs at most $P\rho^{1000+6}k^2D$ by the pointwise cap,
the ordinary split bound and $z\ge1-D$. These costs vanish by
powers. Thus we can price each bounded recorded difference
against $(Q-\mu)Z/v$ at its recording stop. For later residual
payments keep $\1_G$ inside the posterior. On multiplying by $W/v$
the factors $A_\sigma^\circ$ or $M_A$ cancel by the two sampler
identities. Each endpoint residual sums over disjoint intervals to
at most the slack of its own terminal order by the prefix argument
above. Consequently the total weighted charge for a normalized
residual divided by $v$ is at most $P\Lambda$. For a selected
subset use nonnegativity before summing, with both orders included.
No maximum over settings is taken inside the expectation.

\paragraph{Initial predictors and small changes.}
On reference put $A=A_\sigma^\circ$, let $r_b$ be the greedy vector
in birth order within original atoms with the actual reference
prefixes, and $c_b$ the sign lift. In birth probability units put
\[
 \mathcal A(u)=M_{d^0/n}(u)+k^{-0.010s}\mu_0|uX|.
\]
First test feasibility of matching the atom totals of $r_b$
with one-norm at most $2A$. This is the observable comparison
$\sum_I|r_b(I)|\le2A$ over atoms $I$, since one representative
per atom realizes equality in the minimum norm. On failure
record $w_b=0$ and an automatic first trigger, skipping the
flow objective and column tests. Otherwise choose a feasible
$w_b$ minimizing $\mathcal A(r_b-w_b)$. Only here is its
argument balanced on every atom. At $A=0$ record the same
feasibility bit, take the zero predictor and zero normalized
reading, and skip optimization, as the share vanishes.
Use a rational mesh of the near-unit sphere for the flow norm
and enumerate the finite absolute-value signs for the moment.
The resulting linear programs use rational normals, with distances
and probabilities rounded to negligible error. A constant factor
in the norm suffices. Record the feasibility bit and bounded
predictor $w_b/A$. On nonimprovements $c_b$ is feasible by the
sign norm bound and tightness, so for $A>0$ the correction
$e=(c_b-w_b)/A$ satisfies
$\mathcal A(e)\le O(\mathcal A(r_b-c_b)/A)$.
Price the predictor on all slabs. Improvements have weighted mass
at most $Pk^{a_0+1+0.00001s-C}$ by the birth count and the
per-slab share. This includes every infeasibility trigger on
valid calibrations. The predictor there is subtracted separately.
No preliminary decision tests the hidden improvement event.

For exchange write $f_1,f_2$ for the terminal normalized piece
minors and $b_1,b_2$ for the prescribed lifts. Put
\[
 h=(f_1-f_2)/M_A,\quad c=(b_1-b_2)/M_A,\quad
 \operatorname{disc}(y)=F_h(y)-cy.
\]
The last expression is the discrepancy at $y$. Every chain of $h$ has total
absolute variation at most one by the swap argument applied in that
chain order in both contexts. Hence $F_h$ is one-Lipschitz in
sup norm by integrating its slopes on a segment. Use its slope
$r_p$ at the live mean in decreasing order, and $e=c-r_p$.
Both cheap predictors cost $Pk$. Their prices vanish by
\eqref{prices:linear} with crude moments, since the squared and
linear powers are $1+0.00002s+2-C$ and $R+2-C$.

For precision about the displacement test, the row tangent argument
also gives, over any disjoint pairs of positive starting distance,
\[
 \sum_{ij}\min\{1,|(\Delta p_i-\Delta p_j)/d^\mu_{ij}|^2\}\le LJ
\]
for the ordinary change $\Delta p$. Indeed take the first dyadic
above the starting distance and use the two row tangents in
Lemma~\ref{lem:p2-stars}. For clipped relative change $\alpha$,
if both deficits are below $2^{-30s'}\alpha^2$, the mass of ratios
differing from one by more than $\alpha/(100(1+2^{s'+1}))$ is at
most $2^{-20s'}$ in each initial row, by the squared-root inequality.
The overlap and the self-term tail give a common good neighbor
within $2^{s'+1}$ radii (transfer the second bad set by the row
ratio bound). Subtract the two signs of the arguments at that
neighbor and then subtract the endpoint changes. The resulting
gap is less than $\alpha d^\mu_{ij}$, a contradiction. Sum the
one-transition row tangent excesses at the disjoint endpoints,
bounded in total by $J$. At small $J$ no clipping
occurs. Maximal matchings at dyadic ratios as above now give
$E_{2,d^\mu}(\Delta p)\le L\sqrt J$.

The birth-to-live correction is included in these tests. For each
dyadic relative threshold $k^{-z}$ through $z=0.5+0.00001s$,
with mesh at most $0.0000001s$, repair at the first matching of
size $\lceil k^{2z-0.000006s}\rceil$ on the slab, starting at
$z=0$ and testing one edge for negative count powers. Use the full
repair on crossing. At a stop the last display charges at least
$k^{-0.000006s}/L$ per disjoint slab, so the repairs fit the
$Lnk^{0.000018s}$ allowance. Below the final threshold put that
weight on all coordinates. The endpoint covers then have summed
norm at most $Lk^{-0.000002s}$. These weights also shift the
center from $p$ to $p^0/n$ in the Gaussian test.

At the exact reading test $J\le k^{-0.0004s}$. On passing, amplify
the selected displacement by $k^{0.00006s}$. At each attempt start
require total charge from the original law at most $k^{-0.000003s}$.
The amplified weights and the change to the attempt center have
power-small Euclidean norm. The sign blocks of
Lemma~\ref{lem:p2-align} therefore realize the needed shifts at
inverse logarithmic radius. For exchange use opposite directions
in the two contexts, choosing their common sign to pay the absolute
pairing. At $p$ each ordinary greedy minus prescribed base has
nonnegative pairing. Thus the sum of the two residual supports at
the shifted points dominates the amplified discrepancy. For reference
the birth pairing $(r_b-c_b)p^0/n$ is nonnegative, and the two-law
conclusion of Lemma~\ref{lem:p2-stars} and comparable distances give
$\mathcal A(u)\le P(M_{\rm start}(u)+\mu_{\rm start}|uX|)$.
Use the two optimizing matrices for $u=r_b-c_b$, together with the
center shifts. Duality and the predictor inequality therefore pay
at least the amplified absolute correction up to logs, since
$k^{0.00006s}L\sqrt J=o(1/P)$. If a slope is unbounded scale its
feasible inequality toward zero until its target reaches the
polynomial cap for the bounded pairing. The distance floor and
incident norm then bound its coefficients. Equivalently use the
oversized-prefix rule of Lemma~\ref{lem:p2-align}. A nontrivial
recorded tie is impossible on a good ordinary and matching transcript since
a positive ordinary disagreement stays comparable, whereas all
of it would have to be rejected. Test this at the initial exact
and selected final readings.

Make at most $\lceil k^{0.40}\rceil$ attempts, using fresh repeated
Gaussian trials from each current start. Retry only upon failure
of the incremental joint cutoff $k^{-0.012s}$, aborting on a
total cutoff, matching failure or exhaustion. Test total charge
also at the selected end. If the weighted cost of reaching the exact
reading in information units is $I$ including one full attempt,
and the sum of expected incremental charges is $I'$, failed trials
have weighted count at most $Lk^{0.012s}I'$. Hence
$I'\le O(I)+Lk^{0.012s-d_0}I'$ by the stopped band calculation,
so $I'=O(I)$. The same bound holds for the expected total charge
to an observable stop by treating the experiment as one transition.
Exhaustion costs at most $Lk^{0.012s-0.40}I'$ by dividing by the
number of failures. Successful prices cost
$Pk^{-0.00006s}\Lambda$ by cancellation. To justify restricting
the rest to actual failures, freeze the absolute price at the
exact reading. If the test pays an upper bound on it, multiply
the certificate inequality by the price divided by that bound,
zero for zero bound. Condition on the continuation. On success
use the certificate, on failure retain precisely the original
absolute price. Negligible Gaussian exceptions use the bounded
price cap. This permits further stopped experiments on failures.

\paragraph{Preliminary readings.}
For each precision use mesh spacing $q_r k^{-a-0.0002s}$.
The following trigger mass estimates use a separate full probe
from the live law on one offending field, with fixed priority.
It uses the large-error joint cutoff $k^{-0.006s}$ or the stronger
$k^{-0.012s}$, and hence failure mass at most
$Lk^{0.012s-d_0}$ besides matching and ordinary cutoffs.
On reference the matching expectation is $PnD/H_1$ by the
per-slab share, giving saving at least $1+0.015s$ before Markov.
The Gaussian comparison is made on the fixed table before its
coins. A payment of $k^\beta v$ in normalized units thus bounds
the paying mass by $Pk^{-\beta}\Lambda$.

On reference take the automatic infeasibility trigger first.
On the feasible positive-share branch trigger if
$\mathcal A(r_b-w_b)> k^{1/3-0.003s-a}vA$. The norm test just
proved, with no displacement, pays this amount on nonimprovements.
Otherwise, for each column $y=\mu[XU_{ri}]$ integrate
$(f_{\rm slab}(S)-w_b(S))/A$ clipped to $[-10,10]$ on the upper
sets of $p^0/n\pm\lambda y$, where $\lambda$ is as in the calibration.
Use a common interval of length $Pq_r$ around the slab center
containing both ranges. Repeat each mesh with independent uniform
offset $\lceil\log^2(2n)\rceil$ times, including partial endpoints,
and trigger if either sign exceeds $q_r k^{-a}$ every time.
On nonimprovements the integrand lies between $e(S)$ and
$e(S)+(f_{\rm slab}(S)-c_b(S))/A$. The linear integral has
mesh error at most $\|e\|_1$ times the spacing by integrating
each coordinate. Thus a clear reading implies $|ey|\le Pq_r k^{-a}$,
using the $O(v)$ birth span. Conversely
$|(r_b-w_b)y|/A\le Pk^{1/3-0.003s-a+0.010s}v$ by the moment
comparison, negligible against $q_r k^{-a}$. The two linear
pairings of $r_b-c_b$ sum to a nonnegative number and each is
bounded above by the corresponding whole-slab residual integral.
If their residual sum is less than a tenth of threshold, the
linear terms are below a fifth, and the nonnegative clipped excess
has unbiased offset integral of mean at most a tenth. Markov
and repetition make a false trigger negligible. Otherwise use the
column $U_{ri}/4$ and the birth shift in Lemma~\ref{lem:p2-align}.
Including improvements, the first trigger mass is therefore at most
$L(1+\Lambda)k^{a-1/3+0.004s}$.

For exchange use grounded fields $y=\mu[wZ]$ for
$w=1,1\pm\lambda U_{ri}\in[0,2]$. Their ranges fit $Pq_r$.
Read the threshold integral of $h$ by the same mesh, subtracting
the full-set value below zero. Each threshold takes a constant
number of queries on the selected piece. The variation bound gives
error at most the spacing, including the two end intervals.
Require all candidate slopes to match $h(A)$, so grounding
does not change discrepancies. Through $t_*$ trigger when the
estimated absolute discrepancy of $r_p$ exceeds a large logarithmic
multiple of $k^{-a}q_r$. Each discrepancy is a difference of
greedy slacks in the two contexts. For each context the sum at
opposite fields of the greedy slacks is at most the corresponding
residual sum, by greedy tightness at $p$. Thus calibration with
$U_{ri}/4$ pays $k^{-a}q_r/P$. Round both fields symmetrically
about the rounded greedy center before applying this argument,
using the bounded difference for the rounding error.

Above $t_*$ use $y=\mu[XU_{ri}]$. On its upper sets integrate the
sum of both symmetric cuts divided by $M_A$, clipped above at four.
Use $Pk^{a+0.0002s}$ independent uniform thresholds in the enlarged
interval of length $Pq_r$, triggering above $k^{-a}q_r$.
The bounded-variable Chernoff bound after division by four gives
factor-two accuracy down to half threshold. Every preceding record
edge has equal $y$ values at its ends by conditional centering.
The proper ties verified in Section~\ref{sec:p2-ranks} are connected
there. For a union $S$ of classes both base sums in a given context
lie between $f_i(A)-f_i(A\setminus S)$ and $f_i(S)$. Thus the
difference of \emph{any} slope of $F_h$ and $c$ on $S$ is bounded
by the tested sum and also by two. On a clear upper test at $a'$
this proves $\mu[(eU_r)^2]\le Pq_r k^{-a'}$ for every such
difference by the moment identity, including later selected orders.

Here is the payment argument for an upper trigger. On a good
payment transcript no nontrivial tie remains. By complementary
cancellation choose one context and one of $y,-y$ with large
clipped residual integral. Color preceding components independently
red or blue. At a threshold force in red members of its upper set
and force out blue members of its complement. The four choices
obtained by flipping the colors independently on the two sides
have constrained minima summing to at least the original residual. To see this,
unite optimizers for complementary row choices, then intersect for
complementary column choices, using nonnegativity and submodularity.
The sides consist of disjoint components. At each threshold the
chance of retaining at least a quarter is at least $1/4$.
Integrate the clipped original value times this success indicator.
Since the result is bounded by the original integral, a constant
probability retains at least an eighth of the integral in successful
thresholds. Repeat logarithmically. Bisect the red rows, retaining
the larger integrated constrained minimum until at most
$\lceil k^{2r-0.0004s}\rceil$ remain. Union of optimizers proves
a loss at most two per bisection. Each comparison uses nested
constraints and the midpoint solver. Thus this packet retains at
least a $1/(Pk^{1-2r+0.0004s})$ fraction without multiplying
failure probabilities by the number of packets.

Include the column $U_{ri}/4$, individual signs on the packet
divided by the square root of its size, and the birth correction.
On a row-column pair the row metric dominates $|y_i-y_j|/P$
and $k^{-r+0.0002s}d^\mu_{ij}/P$. Different preceding components
give $d^\mu_{ij}\ge k^{r-0.000001s}v/P$, so even after inverse
logarithmic scaling the latter covers the birth span. Consequently
one can put packet rows above a common constant plus $\lambda y_i$
and blue columns below that constant plus $\lambda y_j$ after
displacing $p$. Take the maximum of the required lower bounds
minus the allowed metric distances, which respects every upper
bound by the pair inequalities. Integration now pays
$k^{r-a-0.0004s}v/P$. This proof chooses a packet by readings
before its Gaussian test.

The only remaining upper exception is agreement on a whole
original atom at first eligibility. If $y$ is nonconstant on it,
a pair outside the preceding record has ordinary distance at least
$k^{1/3-0.001s}v/P$. Either the ordinary charge exceeds an inverse
polylogarithm or the posterior rejected split probability is at
least that distance up to constants, by agreement and the relative
estimate. The second event costs weighted mass at most
$Lk^{-1/3+0.001s}$ by the split estimate. The first costs the
corresponding expected charge times $P$. Use crude moments on
these events for a first replacement, since $A_p<1/3-0.001s$.
For direct exchange pricing apply agreement to the whole
retained pairing before decomposing into projections. Its
contrast vanishes, leaving the initial allowance
$Pk^{0.014s}v$ on untouched atoms or $Pk^{0.0003s}v$ within
installed pieces, and the rejected split term. These tend to
zero after weighting on the exceptional event. Whole original
reference terms on installed slots use the separate sum above.

\paragraph{Branches.}
Write $I_*=L(1+\Lambda)$ and define $d_{\rm inf}$ by the upper
bound $I_* k^{-d_{\rm inf}}$ on weighted information. Stop at
the first trigger. Tags enter the minimax procedure immediately.
The low saving is at least $1-0.0004s-t_*-A_p$ up to the preliminary
failure bound. The upper saving is at least
$\min(1/3-0.002s,1/3-0.001s-a)$ by the packet estimate and matching.
Thus low and early upper triggers save at least $1/6-0.006s$.
Applying the band bound at each observable stop gives
\[
\begin{array}{lll}
\toprule
\text{branch}&\text{preceding precision}&d_{\rm inf}\\
\midrule
\text{reference trigger}&a'\ge a-0.001s&f_0+1/3-0.004s-a\\
\text{reference clear}&A_p&f_0\\
\text{exchange tag}&0&f_0\\
\text{low or upper at }a\le a_{\rm mid}&a'\ge a-0.001s&0.5+0.005s\\
\text{later upper}&a'\ge a-0.001s&f_0+1/3-0.001s-a\\
\text{exchange clear}&A_p&f_0\\
\bottomrule
\end{array}
\]
Here the low row includes low triggers at every precision.
Indeed $2+A_p+0.0002s-C<-2/3-0.024s$ and
$d_0+1/6-0.006s>0.5+0.005s$. On reference large changes use
$\sqrt J\le k^{0.0002s}J$ in \eqref{prices:consecutive}.
On small failures use Cauchy--Schwarz with the failure mass,
bounded by $I_*k^{0.00001s-d_{\rm inf}}$ plus matching and
exhaustion as above. Both estimates fit
$1+0.00042s-a'-2d_{\rm inf}<0$ since the trigger expression is
increasing in $a$ after substituting $a'=a-0.001s$, and the
clear expression is $-0.01458s$. This finishes reference.

\paragraph{A common witness for a box.}
At precision $a$ minimize the maximum absolute discrepancy against
the mesh values of $F_h(y)$ divided by the respective $q_r$, over
the one-norm unit ball with the prescribed total. Use a rational
linear program, comparing after multiplication by $M_A$. The true
$c$ is feasible. If $\delta_r$ is its largest actual normalized
discrepancy at level $r$, the minimax vector differs from $c$ on
each field by at most $Pq_r(\max_l\delta_l+k^{-a})$ by subtraction.
At the final reading select a maximizing field separately per level
using the recorded $c$. Allow the mesh error twice. Unless it
already covers $\delta_r$, choose a comparable dyadic lower bound
$d'$ on the absolute normalized discrepancy and record the sign.
On the closed sup box of radius $d'q_r/8$ about this field, the
signed difference remains at least $d'q_r/2$ by the two one-norm
bounds. Intersect the coordinate intervals within each tied class.
If a class interval is empty, its largest lower and smallest upper
endpoints give two conflicting coordinates. No field constant on
that class is within the stated radius.

Otherwise the winning residual $H=f_i-b_i$ (first for positive
sign, second for negative) on unions of classes is nonnegative
with zero ends. Regularize on classes by
\[
 B(S)=\min_T\{H(T)/M_A+4|S\triangle T|\}.
\]
The signed residual difference divided by $M_A$ changes by at most
two on changing a class, by the sup Lipschitz bounds. Hence $B$
still dominates this signed difference on every set, and integration
gives $F_B\ge d'q_r/2$ throughout the tied box.

At each open interval between consecutive class endpoints force in
classes with lower endpoint above the threshold and out classes
with upper endpoint below. Least minimizers of $B$ are nested as
the threshold decreases, by intersection and union. The entry
thresholds give a point $z_0$ in the box. For each block entering
at $t$ contract earlier blocks and delete later blocks. Every subset
avoiding classes with upper endpoint $t$ has value at least the
empty value by optimality just above $t$. Every subset containing
the classes with lower endpoint $t$ has value at least the full
value by optimality just below. Use the two minimum chains of
Lemma~\ref{lem:p2-sign-solve}, putting upper endpoints equal to $t$
last in the subset chain and lower endpoints equal to $t$ first
in the superset chain. The orders can differ since the two base
inequalities add on every set. Negative entries are confined to
upper endpoints and positive ones to lower endpoints. Concatenation
therefore gives a base $g'$ with
\[
 g'z'\ge g'z_0=F_B(z_0)\ge d'q_r/2
 \quad\text{on the entire tied box}.
\]
Each coordinate is bounded by four. Record this one witness.
In every constrained solve eliminate the unconstrained external
bits $S$ by copying $T$, leaving a modular penalty for each forced
bit. As thresholds decrease the penalties for membership only
decrease. For the two sign chains concatenate their prefix
constraints across blocks, inserting the full prefix at each
transition. Earlier blocks stay in and later blocks out. In each
chain the least internal solutions nest, so the midpoint algorithm
costs $Pk^{a_0}$ in total, including recovery of the external sets.
This avoids a separate full solve per threshold.

We spell out the change of measure used with the witness. Given
$0\le w\le2$ start with the same total mass at the trivial root
of the nested signed records under $\mu,Q$. Within each parent
assign each child $A$ its target $(w\mu)(A)$ clipped at $4Q(A)$.
Fill or remove mass in fixed order to reach the assigned parent
total, respecting capacities. This is feasible since capacities
add. The sum of absolute errors increases by at most twice the
clipped excess, by the triangle inequality. A deficient child has
$Q(A)<\mu(A)/2$ and excess at most
\[
 2\mu(A)\le24(\sqrt{\mu(A)}-\sqrt{Q(A)})^2.
\]
More explicitly, write $E_l$ for the sum of absolute errors at
depth $l$ and $c_A$ for the excess clipped off child $A$. The
change needed to fill a parent is at most its old error plus
$\sum_{A}c_A$ over its children. Hence
\[
 E_{l+1}\le E_l+2\sum_{A}c_A
 \le E_l+24\sum_{A}(\sqrt{\mu(A)}-\sqrt{Q(A)})^2.
\]
For the last inequality put $u=\sqrt{Q(A)/\mu(A)}$ on positive
cells. Then $2c_A/\mu(A)\le(4-8u^2)_+\le24(1-u)^2$, since
$24(1-u)^2-4+8u^2=32(u-3/4)^2+2$.
Divide final masses by their posterior probabilities, using zero
at zero, to get $0\le w'\le4$. The one-norm discrepancy on the
record at $r$ is at most $Pk^rvJ$ by projection and geometric
summation over dyadic radii. On the last record it bounds
$\|Q[w'Z]-y\|_\infty$ since $y=\mu[wZ]$. Deleting rejected worlds
costs at most four times the posterior rejected piece split mass
$r_{\rm rej}$. The remaining field respects all ties. Either
$d'q_r\le P(k^RvJ+r_{\rm rej})$, including the conflicting
coordinates case, or it belongs to the box. In the latter case
the witness has zero total, and its inequality on each consistent
retained table gives $d'q_r\le P Q[\1_G H(X)/M_A]$.
All terms are nonnegative so these alternatives can be added.

\paragraph{Tags and early triggers.}
Replace $r_p$ by the minimax predictor at first trigger (from
precision zero on tags), then successively at steps at most
$0.010s$ to $2/3-0.001s$, and finally by $c$. Read each selected
difference at the stop determining it. The final mesh costs less
than a full probe since $1+2/3-0.001s+0.0002s<a_0$.
By the box and cancellation, the weighted average of the maximum
$\delta_r$ on this branch, divided by $I_*$ in the estimate, has
power at most
\[
 \max\{-2/3+0.001s,\ R-1-0.00002s+(R-d_{\rm inf})_+\}.
\]
Indeed sum the certificates over levels, dividing their residual
and split bounds by $q_r/v$ and the divergence term by the same
factor. Here $R<d_{\rm inf}$ on both branches, giving savings
$0.5-0.0001s$ on triggers and $2/3-0.010s$ on tags.
For every replacement the moment bound follows by subtracting
the plain field from the two perturbed fields in the orthogonality
identity. The preceding error is $Pq_r(k^{-a'}+\max_l\delta_l)$,
using the clear lower and upper tests for the first replacement
and minimax thereafter. A crude first estimate suffices at zero.
Use \eqref{prices:linear} and Cauchy--Schwarz in weighted expectation.
For the mesh part the squared power is at most
$1+0.00002s+0.010s+2-C<0$ (use spacing $q_r k^{-a}$ on these
additional minimax meshes). For the discrepancy part it suffices that
\[
 \min(0.5-0.0001s+0.5+0.005s,\ 2/3-0.010s+f_0)>1+0.00002s.
\]
The last mesh error is smaller than either discrepancy allowance.
Linear terms use $R-d_{\rm inf}<0$. This proves both estimates.

\paragraph{Late upper triggers and clear exchange paths.}
Here $a'+d_{\rm inf}\ge2/3+0.003s$ and
$f_0\le d_{\rm inf}\le0.5+0.007s$, by substituting the two
endpoints $a_{\rm mid},A_p$ and the clear row. Run the small-change
procedure and let $\mathcal F_{\rm late}$ be actual failure, including large
initial changes. With $F_*=1/3+0.006s$ its weighted mass is at most
$I_*k^{-F_*}$. Indeed the four savings for matching, initial
cutoff, total cutoff and exhaustion are respectively
$1/3+0.007s$, $d_{\rm inf}-0.0004s$, $d_{\rm inf}-0.00001s$
and $d_0+0.40-0.012s$ (the first attempt cost can be bounded
by the unrestricted full probe). The preliminary payment experiment
is separate and is never counted as a failed continuation.
Above $t_*$ use \eqref{prices:consecutive} at the exact reading,
with Cauchy--Schwarz on $\mathcal F_{\rm late}$. The squared root term and
the linear term fit since
$1+0.00002s-a'-F_*-d_{\rm inf}<0$ and
$(1+0.00002s-a')/2-d_{\rm inf}<0$.

For each lower level choose the worst low field $y$ by the mesh
at $a'$. Put $z=1/6-0.002s$. On observed failure run
$\lceil k^z\rceil$ successive fresh tests, keeping contexts fixed.
At each start $Q$ redistribute the original weight to capacity
four as above and set $\widetilde y=Q[w'Z]$. For any slope of
$F_h$ minus $c$, denoted by $e$, we have
\[
 |e(\widetilde y-y)|/v\le
 P\{k^{t_*}J+k^{(1+0.00002s-a')/2}(\sqrt J+J)\}.
\]
Indeed the bounded prediction at $t_*$ costs the one-norm change
of the weighted record there. On a higher increment the one-norm
change is at most $Pk^rvJ$. Cauchy--Schwarz against the sum of
the two weighted measures costs its square root times
$\sqrt{P(1+J)q_r k^{-a'}}$ by the two old predictor errors.
The all-orders upper test permits the slope to depend on this
start. Integrate over the order intervals of the segment to bound
$|\operatorname{disc}(\widetilde y)-\operatorname{disc}(y)|$ by the same expression times $v$.

Read the actual discrepancy at $\widetilde y$ by one chain and
apply the box construction with its actual magnitude. Redistribute
again, now from this start to its end with capacity eight.
Specifically, apply the construction to $w'/2\le2$ under $Q$,
then double the output and its error bound. The new error uses only the incremental charge
$\Delta J$, giving a residual, a rejected split and
$Pk^{0.5+0.00001s}v\Delta J$. This applies also to empty tied boxes.
The expected weighted start charge at each start and the sum of
the expected weighted incremental charges are bounded by
$I_*k^{-d_{\rm inf}}$. For the former stop separately at each
start and evaluate the matrix charge as one transition. For the
latter telescope the conditional information drops. The extra
probe term has saving $d_0+F_*-z>d_{\rm inf}$ and reaching
$\mathcal F_{\rm late}$ is charged once. Average over tests. Each residual
and split costs at most $I_*$ in length units by the tower property.
The incremental and low linear powers are
$0.5+0.00001s-d_{\rm inf}-z<0$ and $t_*-d_{\rm inf}<0$.
Cauchy--Schwarz with the failure mass therefore gives
\[
 \E[W\1_{\mathcal F_{\rm late}}|\operatorname{disc}(y)|/v]\le
 I_*\{1+k^{0.5+0.00002s-a'/2-(F_*+d_{\rm inf})/2}\}.
\]
Restore the low mesh error, use the preceding clear test on $r_p$,
and subtract the plain field. The weighted prior second moment of
$(r_p-c)U_r$ on failures divided by $v$ is bounded by this right
side plus $I_*k^{1+0.00002s-r-a'-F_*}$. At the original exact
reading \eqref{prices:linear} gives the final squared powers
\[
 \begin{split}
 &1+0.00002s-a'-F_*-d_{\rm inf},\qquad r-d_{\rm inf},\\
 &r+0.5+0.00002s-(a'+F_*+d_{\rm inf})/2-d_{\rm inf}.
 \end{split}
\]
They are at most $-0.00898s,-0.011s,-0.01548s$ respectively
by $r\le t_*$ and $a'+F_*+d_{\rm inf}\ge1+0.009s$.
The linear power is the second one. This closes the exchange bound.
\end{proof}

\subsection{Rank schedules, pruning, and fair and fine floors}
\label{sec:p2-ranks}

We return to birth units. In particular the directed mass from $i$
to $j$ is $a_{ij}=n\mu_0[X_i=1,X_j=0]=(d^0_{ij}+p_i^0-p_j^0)/2$.
All disagreement charges below are divided by $n$ on conversion to
probability. A rank $h$ means a list of order $k^h$, and a sampling
exponent $j$ means inclusion with probability comparable to $k^{-j}$.
Let $U$ denote the incumbent in this subsection and $\Gamma$ the
quotient extension at $q$ minus $\min f$, so $U-\min f\le\Gamma$.
The purpose of pruning is to select a feasible internal order when
the slab improves $U$ but is missed by an earlier score.

\begin{lemma}[Ranks and pruning]\label{lem:p2-ranks}
The schedules below cost $Pk^{C-1+5t}$ queries in expectation
per pass, including sampled solves. With improvement allowance $p$
and sampling exponent $j$, improving selections have count at
most $Pk^p$ and summed ordinary probe charge at most
$P(k^p+k^{j+5t})$ in the senses below. Earlier miss orders cost
at most $Pk^{1+0.0000055s+11t}/n$ in flag exclusions per family.
Their centered pairing errors are power-small in normalized units,
apart from an absorbable $o(k^{-\gamma})\Gamma$ before normalization.
Let $I_+$ integrate positive prefix excess above $U$ on unchanged
passive expansions at unrounded individual positions.
Every earlier threshold $R_i$ with weight $\gamma_i$ specified
below satisfies $\gamma_i\Nav{R_i}=o(1)(1+\Lambda+\Nav{I_+})$, with a
power saving.
\end{lemma}
\begin{proof}
We first specify the tests and the order in which they are run.
We then construct the orders for misses and bound their costs.
\paragraph{Domain, thresholds and paths.}
At each length band order the original leaves by decreasing
calibrated width, including the $H_1$ virtual preceding entries
of Lemma~\ref{lem:p2-birth-res}. Use an initial position band
through exponent $\max(1.5+0.000042s,2+0.00003s-b)$, then steps
of at most $0.000002s$ through $C-1+5t$. Indeed the birth
ceiling including positions is $Pn\rho^5/k=Pk^{C-1+5t}$
by Lemma~\ref{lem:p2-birth-res}. Retain logarithmic factors
at the upper end and the nominal bound on a truncated band.
Virtual entries count for positions only. Work on the original
eligible domain with earlier predicates, before applying priority.
Freeze all geometric data, scores as functions of the table, and
public masks for a pass. Keep a separate threshold for every
schedule, size, weight and resolution band. A score is the maximum
of the absolute normalized-minor readings specified below unless an
order statistic is specified. Here normalization subtracts the
value at the outside prefix.

First apply the positive finish rule below. Next, if the
carried incoming count $Pk^{r_{\rm in}}$ has $r_{\rm in}\le h$,
pass all qualifiers as hits with no threshold and keep the
carried bounds. Next, on ordinary ranks pass all if the entire
original domain has fewer than $4\lceil k^h\rceil$ entries.
Otherwise on an ordinary rank use a common dyadic rate
$\pi_0\in[k^{-j},2k^{-j}]\cap[0,1]$, independently per member.
Visit sampled original positions and check membership along the
path. Take the $\lceil2\pi_0 k^h\rceil$-th largest qualifying
score, zero if absent. A hit requires strict exceedance of at
least one threshold. With the table fixed, the
top $\lceil k^h\rceil$ members in a fixed tie order contribute
fewer than this many sampled members, and the first
$\lceil4k^h\rceil$ contribute at least this many if present,
except with probability $\exp(-\Omega(\pi_0 k^h))$ by the two
binomial tails. Thus a positive threshold is reached by at least
$k^h$ members up to rounding and the strict upper tail has size
at most $4\lceil k^h\rceil$. These statements allow ties.
On trained positive ranks use the replacement statistics of
Section~\ref{sec:p2-exposures}. A short training sample passes
the entire frozen qualifying set $\mathcal S$, testing membership
lazily on subsequent visits, even for unexamined members.
Outside pass-all, zero score is a rank nonhit. Keep the actual
minimizing order and deleted coordinates even when both index
miss sets of the training update are empty.

Set $c_*=0.015s$, $H_s=2+0.015245s+\delta_0$ and
$H_e=1+0.01523s+\delta_0$. Use the following finite decision tree.
\begin{enumerate}[leftmargin=*]
\item Take initial costs $c$ from zero through one in steps
$0.000001s$, inserting $c_*$. Test the entire eligible domain
$b+c\ge0.000004s$ with $j=c$. An initial miss advances to
the next cost. For $c<c_*$ start at primary rank
$2+0.000038s+c$. On a hit start conditional secondary tests
at $E=c_*$ with unchanged $j$. For $c_*\le c<1$ the initial
test itself is secondary at $E=c$.
\item Secondary rank is $h=H_s-E+j$. On a hit increase $E$
alone. On a conditional miss increase $E,j$ equally. Use steps
at most $0.000001s$, inserting $0.4,0.61,1-0.029s,1$ when
crossed. Stop at $E=1$. Thus $j\le E$ and a conditional miss
keeps $h$ fixed. The first secondary after primary can exceed
the incoming bound. Apply the pass-all rule until the first
effective decrease.
\item Enter conditional positives at $H_s-1+j$ and unconditional
positives at $C-1+5t,j=1$ from the last initial cost, passing
all at this latter entrance. Descend on hits by at most
$\delta=0.000002s$ to $f_0+j$, including the range above
$C-1$. A tested positive miss supplies its own order.
At the last rank strict hits are final. Before any new test
finish immediately with all as final hits if the incoming
exponent is at most $f_0+j$. End the initial search once the
entire domain can be finished.
\item On final hits take the most recent missed conditional
secondary on that path, otherwise the preceding eligible initial
nonhit. With neither, use whole original atoms. Solve all final
hits of sampling cost zero. Fix the first applicable path by
priority only after retaining the full predecessor lists.
\end{enumerate}
\emph{Outgoing solves and inherited improvements.}
Carry the actual last certified count power $r_{\rm in}$ and its
improvement bound. At birth and on first eligibility these are
$C-1+5t$ and $Pk^{a_0}$, respectively, by
Lemma~\ref{lem:p2-birth-res}. An initial nonhit can use these
same bounds at the next cost. On a rank $h'$ reducing the
carried power, the outgoing strict hits have count at most
$Pk^{h'}$ on the rank tail event. This includes a union over
the prescribed bands. For a pass-all reducing the power, use
the entire hit predicate instead, justified by the domain size
or the trained short-sample tail of Lemma~\ref{lem:p2-sampling}.
In either case use a fresh solve sample with
\[
 p_{\rm out}=h'-f_0,\qquad
 \text{total rate } k^{-p_{\rm out}}
       \text{ rounded up to a dyadic and clipped at one}.
\]
Indeed $h'-f_0\ge j$ on all three schedules. Use fresh membership
coins of rate $\pi_0$ and independently thin hits at rate
$k^{j-p_{\rm out}}$. Rounding both rates up to dyadics and
clipping at one puts their product between $k^{-p_{\rm out}}$
and $\min(1,4k^{-p_{\rm out}})$.
At an early finish use $p_{\rm out}=j$ on all incoming members,
and at $h'=f_0+j$ use it on the final hits. Solve all at $j=0$
on these finishes. Query the returned sets with offsets and
lower the incumbent.

Condition on the table, pre-sample incumbent and frozen predicate.
Sort improving hits by increasing true minimum. More than
$Pk^{p_{\rm out}}$ remaining improvements require missing the
first that many, of probability at most $\exp(-P)$ by independence.
Use this virtual check on the full lists before priority. There
are boundedly many paths for fixed $s$ apart from polylogarithmic
bands. Charge tails unconditionally at first failure. Thus a
completed reduction carries count power $h'$ and improvement
power $h'-f_0$. A pass-all with no reduction keeps both previous
bounds. Restriction and a lower incumbent preserve them. An
actual size bound alone may reduce the work but does not improve
the solve guarantee.

For a primary or initial secondary test the birth bound suffices
since $h'\ge2+0.000038s>a_0$. After a primary hit the secondary
target $H_s-c_*+j$ exceeds $2+0.000038s+j$. Keep the primary
bounds until the target first crosses that count power. Secondary
hits then decrease the target by at most $0.000001s$. A conditional
miss preserves the target and both incoming bounds on its
sublist, even through consecutive misses. No solve on a hit
is credited to its complementary miss. At $E=1$ the target
is exactly the conditional positive entrance $H_s-1+j$.
Unconditional entrance retains the birth ceiling, with
$a_0+f_0=C-1-0.00027s$. Thus at the first effective conditional
secondary or positive test and thereafter the last carried power
$h'=r_{\rm in}$ is at most $h+\delta$ (use $0.000001s$ for a
secondary crossing). On a string of nonreducing passes this
follows from the last target still at least $r_{\rm in}$.
Consequently the incoming improving count \emph{before} a fresh
positive pass, including its training and misses, satisfies
\[
 Pk^{h'-f_0}\le Pk^{h-f_0+\delta}=Pk^p,
 \qquad p=h-f_0+\delta.
\]
At the last test this still applies to the input. After either
finish use $p=j$ for the remaining improvements, none at $j=0$.

\emph{Work and information.}
Initial costs $Pk^j$ per original member require unthinned work
$Pk^{C-1+j+5t}$. For a conditional secondary use
$Pk^{H_s-E+j+\delta}$ incoming members at cost $Pk^E$ each,
giving $Pk^{C-1+j}$ since $H_s+\delta<C-1$. Conditional
positives enter with this latter bound at cost $Pk$ per member.
At unconditional entrance use the true birth ceiling until a
tested tail or actual size bound takes over. A full first step
has $h=2+1.012268s+5t$. The stationary and discard estimates of
Lemma~\ref{lem:p2-sampling} apply throughout both descents,
including $h=2+1.012268s$. Restrict moving training to
$h+b\le2+0.00003s$ and $u=h-j\le1+0.00001s$.
The additional positive costs are charged in Section~\ref{sec:learning}.
Earlier sampling powers never exceed the present $j$, so thinning
restores the pass bound. The expected number of hit-solves is
$Pk^{f_0}$, or at most $Pk^{f_0+\delta}$ even charging the
predecessor count $Pk^{h'+\delta}$ at rank $h'$. Both fit since
$f_0+\delta+a_0<C-1$.

For the combined probe visit a uniform original member without
thinning, read the path and on the selected hit read the needed
scores, orders, signs and exact solve. Multiply its no-gain
bound by the domain size. For selection from count power $r$
this gives summed expected ordinary charge
\[
 P(k^{j+5t}+k^{r+a_0+1-C})\le P(k^{j+5t}+k^p),
\]
using $r\le h+\delta$ on positive input, $r\le h'$ on outgoing
hits with $p=h'-f_0$, and $r\le f_0+j$ at a finish. The
improving count is pointwise on the virtual checks. In particular
at $p=j$ the summed information can be $Pk^{j+5t}$.
A final hit using a missed test has $p\le j_{\rm miss}+0.000001s$
since only misses increase $j$. This includes the terminal previous
miss in Section~\ref{sec:p2-replay}. Thus the sum of $1+J'$
on such improving selections, in expectation for combined charge
$J'$, is at most $Pk^{j_{\rm miss}+0.000001s+5t}$.
At first eligibility with $c>0$, $b+c\le0.000005s$ and $p=c$
in the absence of a later miss. Whole-atom agreement costs
$Pk\rho^6v(1+J')$ per selected probe by the original split record,
hence at most $Pk^{1+0.000005s+11t}/n$ after summation.
At $c=0$ with no later miss all final hits are solved.

The same split record pays the subtraction of $w_b$ on these
improving selections and on all earlier misses. Indeed a spanning
tree of the atom at the original split scale witnesses any nonzero
contrast. The birth split bound and the ordinary watch give
probability at most $Pk\rho^6v$ before the probe. Factoring square
roots on the record gives at most $Pk\rho^6v(1+J')$ afterwards,
also bounding the joint mass with $G$. The centering term uses
the starting bound divided by $\Prb(G)$. Multiply by
$\|w_b\|_1/\Theta\le Pk^{1+0.00001s-b}$ and sum with
$Pk^{p+5t}$ for count plus information. The price is at most
$Pk^{2+0.00001s+p+11t-C}=o(1)$ since $p\le1+0.000001s$
on these events.

\paragraph{Exposures.}
Use ordinary floor $F=1+0.000033s-b$ and raised floor
$2+0.00004s-b$ where needed at $h+b\le2+0.00003s$.
Before such a conditional test put $u=h-j$. Thin freshly by
$k^{-j}$ and mark intervals of length $V$ with at least
$\lceil k^{\max(0,u-1-0.00001s)}\rceil$ qualifying members.
Expose the length band there with its geometric buffer, omitting
the intervals on that branch. The incoming bound gives at most
$Pk^{1+0.000012s}$ marked intervals, and binomial lower tails
give at most $Pk^{j+\max(0,u-1-0.00001s)}$ incoming members per
unmarked interval. Packing at $nV=k^{1+0.0000108s}$ gives grid
loss $Pk^{2+0.0000228s-b}$. The active count at power
$1+0.000008s$ gives $Pk^{2+0.0000188s-b}$ and stationary full
intervals cost at most $Pk^{1+0.000018s+1+0.0000108s-b}$.
Above the boundary all three are $o(k^h)$. Below it, moving
intervals at $u>1+0.00001s$ lose at most
$Pk^{1+0.000008s+j+u-1-0.00001s}=o(k^h)$.
Otherwise retain the moving tests and the overflow checks of
Lemma~\ref{lem:p2-sampling}, removing only overflowing sectors.
Discard individual transients above $P_e=C-2-0.00003s$, using
the actual count with its logarithmic factor at equality.
In particular $H_s-1-P_e=0.000005s$. Initial ranks are above
the grid boundary.

\paragraph{Directed cuts.}
Within an original atom set
$\delta_{ij}=(a_{ij}-\alpha d^0_{ij})_+$, for margin
$\alpha\le1/2$ specified below. This obeys the directed triangle
inequality since its untruncated value is
$(1-2\alpha)a_{ij}+\alpha(p_i^0-p_j^0)$. A cut includes a row
$i$ and excludes a column $j$. Construct positive weights $w_i$
so every allowed crossing within an atom satisfies
\begin{equation}\label{prices:cut}
 a_{ij}\ge\max\{\alpha d^0_{ij},\min(1/w_i,1/w_j)\}.
\end{equation}
Start at $n^{-5}$, add charges and round up dyadically.
In an ordered layer include all earlier layers. Parallel parts
may be selected independently. Distinct parallel parts of an
atom have paid both directions at their separation.

At width $H=k^z$ use nested dyadic bins within a factor two of
$H$, with a common uniform shift, in decreasing order of $p_i^0$.
Start above the span and the internal diameter at power $1+b$
with a polylogarithmic enlargement, using one bin above twice
the span. Decrease powers in steps at most $0.000002s$.
A crossing between bins pays at least the mean gap and at least
$d^0_{ij}/2$. Charge the row the reciprocal of the distance
to the separating lower boundary. Within each bin and old part
join pairs at $d^0_{ij}\le10H$. Partition this graph into
sets of ambient graph diameter at most $k^{0.0000005s}$ with
each closed unit ball meeting only a bounded number. Indeed
give vertices independent exponentials of rate $k^{-0.0000004s}$
and assign to the maximum of exponential minus graph distance
within the connected component. The maximum exponential is
below half the diameter bound with high probability. Centers
serving neighbors score within two of the maximum. Exponentiating
negative scores times the rate gives independent uniforms on
intervals starting at zero. Conditional on the $(m+1)$-st smallest
and the identities below it, the smaller uniforms are truncated
independently there. The probability that all $m$ are within
the requisite factor is at most $(2k^{-0.0000004s})^m$.
Take $m>10C/(0.0000004s)$ and union bound.

For a common uniform $r\in[H,2H]$ the signature of $i$ lists
the parts $A$ with $\min_{l\in A}\delta_{li}\le r$.
The mean span and $\alpha\le0.01$ for large $n$ imply that a
witness is within $10H$, so lists have bounded length.
Order by decreasing list size, taking different equal-size
lists in parallel. A part present at $i$ and absent at $j$
gives $\delta_{ij}>r-\min_{l\in A}\delta_{li}$, whose reciprocal
is charged to $i$. Equal signatures have diameter at most
$Pk^{0.0000005s}H$ by the part containing $i$. Truncate reciprocals
at $n^5$, harmless by the positive birth floor and the margin
bound once $\delta_{ij}>0$. Integrating the truncated reciprocals
over the shift and radius costs $P/H$ per label. Fix successful
choices by averaging over the finite subdivisions, avoiding boundary
equalities. At every width there are $P(1+k^b/H)$ layers since
a bin determines its ancestors and the number of signature-size
histories is bounded for fixed $s$.

For a fair layer use separate charges for its two ends and all
masks of its signatures. At an ancestor width $H'\ge H$ charge
an earlier included bin to the upper boundary of the active bin,
and labels of that bin to its lower boundary for later comparisons.
Within it use signature charges. Follow the two branches to their
first separation, paying parallel separations in both directions.
Per label the expected sum over active boundaries is $P/H'$
by integration and harmonic summation. Each such layer has
$O_s(P H'/H)$ descendants. Thus the sums $W_L$ of weights
for individual layers $L$ satisfy $\sum_L W_L\le Pk/H$.
Use dyadic upper bounds for size $m$ and weight $W_L$ in each
band. We write $W_L$ throughout to distinguish these cut weights
from the sampled scalar $W$.

\paragraph{Fair readings and packets.}
At each layer read both ends and $P$ independent fair whole-child
masks, with the preceding prefix included. For the minor on the
children let $w_*$ be its maximum symmetric width and $g_*$ a
fixed greedy vector. A fair mask and its complement detect
$\Omega(w_*)$ with constant probability because the symmetric cut
function is nonnegative submodular, and conditioning first on a
maximizing set and then its complement as in the Gaussian threshold
argument gives expectation at least $w_*/4$. Also the difference
of complementary modular sums has variance $\|g_*\|_2^2$ and
fourth moment at most $3\|g_*\|_2^4$. Cauchy--Schwarz on its
square above a quarter of the variance gives probability at least
$3/16$ of reaching half the norm. The error of a greedy sum on
any subset is between zero and $w_*$ by feasibility on the
complement. Hence on a nonhit at threshold $R$ both quantities
are $O(PR)$ virtually, giving absolute sum $P\sqrt m R$.
Any other tight feasible totals differ by at most $2w_*$ in
one-norm by testing the positive difference.

For secondary $E>0.4$ also partition large layers into packets
of at most $\lceil k^{1-E+0.00001s}\rceil$ signatures. Take
independent fair masks in the packets, read cumulative unions
in packet order and the union of masks of positive increment.
The positive increments sum to at most $2R$ by diminishing
returns and the prefix reading. The total has absolute value
at most $2R$, giving absolute sum at most $6R$. The sum of
positive excesses of increments over fixed greedy mask totals
is at most $w_*$ by the same union comparison, and the reverse
sum is bounded by this plus $w_*$. The fourth moment test
within each packet thus gives sum of packet Euclidean norms
at most $PR$ by summing over repetitions. Consequently the
absolute sum per layer is at most $Pk^\pi R$, where
\[
 \pi=0.5\quad(E\le0.4),\qquad
 \pi=(1-E+0.00001s)/2\quad(E>0.4).
\]
The extra cost is $Pk^{E-0.00001s}$ per resolution by disjointness,
including potential alternative refinements. Keep also the
$\sqrt m$ bound.

\paragraph{Peels and switches.}
Let $\eta=0.0000005s$. In a signature of incoming diameter
$Pk^{B-y+\eta}$ at depth $y$, take directed radius $u_0$
specified by the schedule. A successor of $i$ has
$\delta_{ij}\le3u_0$, including $i$. In a parent of size at
most $k^a$ take $B_*=\max(1,\lfloor k^{a-\eta}\rfloor)$.
Use centers with at most $B_*$ successors in this parent.
Choose a common radius uniformly in $[u_0,2u_0]$ and sample
centers independently at rates $1/k,2/k,4/k,\ldots,1$, capping
the last and starting fresh at each rate. At first coverage
order newly covered labels by decreasing number of sampled balls
containing them, taking equal lists together and different lists
of equal size in parallel. Rounds are successive. Each component
lies in a ball with a common upstream center and size at most
$B_*$. Recurse on these disjoint components at exponent
$\max(0,a-\eta)$, ending singletons immediately. The uncovered
remainder is a piece. Every member there has more than $B_*$
successors in the parent, since otherwise its own center
would have covered it. Fix $B_*$ such successors per member.
Begin each new radius with a full peel at threshold $\lfloor k\rfloor$
so the first remainder of the subsequent recursion also has
an upstream center. Use $a=1$ after this full peel.

A first coverage by a center $l$ charges
$1/(r-\delta_{li})$ truncated as above. The triangle inequality
gives \eqref{prices:cut} for earlier coverage or a distinguishing
list entry. Conditional on $q$ covering centers, a specified one
participates at first coverage with probability at most
$1/k+\sum_p p\exp(-pq/2)=O(1/q)$ over doubling rates after
the first. Since $q$ dominates its distance rank, integration
and harmonic summation cost $P/u_0$ per label. At first coverage
multiplicities are polylogarithmic with high probability. Indeed, above
mean $\log^2(2n)$ the preceding sample already covered the
label except with exponentially small probability, and below
it use the binomial upper tail. Fix choices satisfying these
bounds and the total charge by averaging. Pad parallel parts
with empty rounds. Between peels refine by the bins and signatures
at $k^{B-y-\eta}$, shortening a step at every scheduled end.
Every bin refinement has series fanout at most $Pk^\eta$ and
every other series fanout is polylogarithmic. A switch starts
a fresh full peel at the same depth without a bin between.
A singleton keeps the weight at its last refinement.

Enumerate all complete schedules and those terminating after
the last permitted peel of each index with each allowed switch
history. Fix a common concatenation on shared portions, using
independent uniform sibling permutations at parallel nodes.
At a series node an allowed proposal consists of preceding
children whole, one child proposal, and later children empty.
At a parallel node independent child proposals may be united.
Always offer empty and full. At a series node also offer a
uniform child with just its preceding prefix, and a uniform
child with prefix and proposal. At a parallel node offer a
fair mask and the union of independent proposals each toggled
to empty with probability half. Mix the options uniformly.
Each proposal is one subset. Read it with the preceding layer
prefix and include endpoint readings. Use independent logarithmic
powers of trials per layer. A terminating score uses the
resolution of its own stop.

\paragraph{Estimates before pruning.}
Let $D_1$ exceed the bounded tree depth, $d_{\max}=Pk^\eta$
bound the bin fanout and $P_0$ be a sufficiently large
logarithmic power dominating the other fanouts and constants.
At threshold $R$ set $T=R\lceil k^\eta\rceil P_0^{10D_1}$.
For a node minor reading $b'$ clip its squared ratio at one,
using the indicator of nonzero at $R=0$. Its expectation under
the proposal is denoted $q_v$ at node $v$. Compute a lower
estimate $e_v$ as the maximum of the clipped squared total,
the clipped squared largest absolute parallel prefix with an
extra logarithmic divisor, and the child expression, all
divided by $P_0$. Round absolute ratios down dyadically before
squaring and set ratios below $n^{-20}$ to zero. Use zero for
absent terms. The child expression is the average for series
and $\min(1,\sum e_i)$ for parallel. Compute all estimates
by the fixed chains in the combined probe before choosing any
pruning.

Indeed $e_v\le q_v$ by induction. Prefix subtraction and the
clipped squared triangle inequality give the series bound.
At a parallel node the fair and endpoint options control the
clipped squared width as proved above. Conditional on the proposed
child readings $b_i$, toggling gives magnitude at least
$\|b\|_2/4$ with constant probability by the fourth moment
bound and symmetry about the mean. The assembly inequality of
Section~\ref{sec:zhu-imports} loses at most $Pw_*$, paid by
the width option. Thus $Pq_v$ dominates
$\E\min(1,\sum b_i^2/T^2)\ge1-\prod(1-q_i)$, which dominates
a constant times $\min(1,\sum q_i)$. For the prefix term
condition on the ancestor sets, then on each child's uniform
priority. Earlier indicators of the other children are independent
with common mean. Hoeffding and a union bound bound every prefix
by $P(\|g_*\|_2+|g_*(L)|+w_*)$ on the virtual check. The fair
and endpoint options detect a constant fraction of this sum
before the logarithmic loss. This proves the induction also
at zero by the indicator convention.

A nonhit has all layer root estimates at most $P_0^{-10D_1}$
virtually. Otherwise a proposal exceeds $2R$ in minor magnitude
with probability at least half this bound, forcing detection
by the prefix and proposal. At each piece test all permitted
schedules sharing the path. If any estimate exceeds
$\lambda_0=P_0^{-3D_1}/d_{\max}$, use a voluntary switch or
the stopping rule below. At the last allowed depth switch
compulsorily. At the final index prune on first excess and
tie final leaves. Between two small estimates even successive
switches entail at most one bin refinement. Propagating the
child inequalities downwards thus keeps every reached estimate
below $1/(2P_0)$, with at most $P_0^{2D_1}$ logarithmic loss
besides the one fanout. Parallel sums are unsaturated.
Consequently at depth $y$ in one layer the estimate sum is
at most $Pk^y$ by multiplying the intervening bin fanouts,
and the squared totals sum to at most $Pk^{y+2\eta}R^2$.
Charge an incoming total to the schedule terminating at that
index, using the next schedule only below it. Changing a
subtree preserves its two endpoint sets. Along one path every
parallel prefix costs $Pk^{2\eta}R$, and series prefixes cost
at most another fanout factor. The entire prefix before a
stopping piece therefore costs at most $Pk^{0.00001s}R$
including the layer start. Here enlarge $R$ to include the
applicable endpoint thresholds.

At fixed index, depth and triggering schedule the first stopping
pieces form an antichain. Each has proposal probability at least
$k^{-\eta}/P$ of exceeding $P_0^{4D_1}R$, since smaller readings
contribute at most $k^{-2\eta}$ to the clipped estimate.
Propagate this lower bound upwards, dividing by $P_0$ per edge
and lowering the detection threshold by $P_0^2$. At series nodes
use the average by prefix subtraction. At parallel nodes use
the sum. Either the width option detects the threshold or the
assembly error is below a quarter of the child threshold and
toggling one excessive child suffices with probability at least
half conditional on the others. Independence gives the capped
sum, and no saturation is needed for the propagated lower bounds
since they start below the estimates and remain below them.
For $b_y$ assigned pieces this gives detection probability
$b_y k^{-y-\eta}/P$ in the layer. Independent trials over layers
give at most $Pk^{y+0.000001s}$ stops in the slab. Count voluntary
switches and first prunings separately, assigning each to one
triggering schedule. Forced switches need no count. All assertions
hold simultaneously because dyadic ratios change at polynomially many
thresholds per tree, and the products over logarithmically many
bands have size $n^{O_s(\log n)}$. Include the left limits and
zero and increase the logarithmic powers of repetitions.

\paragraph{Pattern transfer and anchors.}
For a selected probe of ordinary charge $J'$ use the birth
pattern through $Pk^{1-j+\eta}/n$ for all possible predecessor
trees, raising to the birth floor if necessary and stopping on
singletons. Start the watches at birth. Expose on squared
root-distance change above $k^{1-j+0.000002s}/n$. The multiplicity
calculation for disjoint nodes in Section~\ref{sec:p2-birth}
applies to the whole pattern, since a nonzero pattern has a
witness edge. Its power after the common $Ln$ is at most
$2(1-j+\eta)-(1-j+0.000002s)\le1$, with logarithmic losses.
For any statistic $0\le Z'\le1$ specified by the combined
probe on this pattern, including a clipped sum, we thus have
\begin{equation}\label{prices:pattern}
 Q[Z']\le P\mu_0[Z']+
          Pk^{1-j+0.000002s}(1+J')/n.
\end{equation}
Use the same coin of bias $Z'$ under the three laws, applying the
square-root inequality first from birth to live and then to the
probe. The data in the birth expectation are held fixed. The
additive term is paid once on a union. For a single selected edge
of birth distance $d^0_{ij}$ we also have the direct bound
$Pd^0_{ij}(1+J')/n$ by ordinary comparability and projection.
In applying either bound to an earlier miss of sampling power
$j$, the selected count is at most $Pk^{j+0.000001s}$ and
the summed $1+J'$ costs $Pk^{j+0.000001s+5t}$ in expectation.
Thus a clipped statistic of birth mean at most $Pk^{1-j}/n$
costs at most $Pk^{1+0.000003s+5t}/n$ in total. A direct bound
with distance power $z$ costs $Pk^{z+j+0.000001s+5t}/n$.
The $5t$ is paid once in the sum, also when Cauchy--Schwarz
combines two estimates each linear in $1+J'$.

At a voluntary switch or first pruning with upstream bit $B_Q$
on a nonsingleton piece $Q$, exclude the event that at least
$B_*/2$ members of its parent differ from that bit. For clarity
$Q$ here denotes a piece, and posterior probabilities in this
paragraph refer to the combined probe. By Markov, the parent
size divided by $B_*$ is at most $2k^\eta$, so the summed
cost at depth $y$ is at most
$Pk^{y+0.000001s+\eta+B-y+\eta}(1+J')/n$.
When the parent passes, put
\[
 V_i=\1_{\{B_Q=1,X_i=0\}}+
 B_*^{-1}\sum_{j'\ {\rm specified\ successor\ of}\ i}
                \1_{\{X_i=1,X_{j'}=0\}}.
\]
Then $\1_{\{X_i\ne B_Q\}}\le2V_i$ since for center zero and member
one at least half its successors must be zero. The birth mean
of $V_i$ is at most $P(u_0+\alpha k^{B-y+\eta})/n$ by the
two directed arc bounds. Parent failures are counted separately.
At final bins impose equality by a star from one member to all
others, using the direct diameter estimate.

For accounting choose a uniform analytical anchor in each node,
after imposing these flag conditions. On a fixed traversal the
total of each node is the sum of its children's totals. Expanding
from the atom representative through signatures and pieces gives
one term per child, its total times the difference of child and
parent anchor bits. Intermediate peel nodes may be omitted by
addition. For a sign block $Q$ stopped before final tying, take
the actual sign base $g_Q$ of the traversal minor. Its prefix
above $\min f$ is at most $\Gamma+A_\sigma^\circ+Pk^{0.00001s}R$
by the prefix estimate, and the same bound holds at its end.
The sign formula, subtracting twice the best intermediate value,
gives
\begin{equation}\label{prices:block}
 \|g_Q\|_1\le P(\Gamma+A_\sigma^\circ+k^{0.00001s}R).
\end{equation}
If the largest $\lceil k^{a-y}\rceil$ absolute entries (all if
fewer) are required to agree with $B_Q$ and $d_Q$ others deviate,
the averaged absolute error of using a uniform anchor is at most
$2d_Q k^{y-a}\|g_Q\|_1$. Each deviating entry is bounded by the
norm divided by the prescribed count, and $d_Q/|Q|$ bounds the
anchor probability. With all entries selected the error is zero.
For a weighted version, on passing parents put
\[
 Z_*=\sum_Q\sum_{i\in Q}
 \left(\frac{|g_{Q,i}|}{\|g_Q\|_1}
       +\frac{\1_{\{i\in A_Q\}}}{|A_Q|}\right)
          \1_{\{X_i\ne B_Q\}},
\]
where $A_Q$ is the nonempty set of eligible uniform anchors
(the whole block for the foregoing choice). Skip zero norms,
empty blocks and singletons. Set the statistic to zero on parent
failure. By the triangle inequality through $B_Q$ the error
is also at most $Z_*\max_Q\|g_Q\|_1$. These statistics precede
the anchor draw. One may round normalized absolute entries upward
dyadically with floor $n^{-5}$, at most tripling the mass bound.

\paragraph{Primary prescriptions.}
Use margin $\alpha=k^{-g}$, fair layers down to $B=1-c$ and
then the peeling tree with radius $k^{l-c}$. Set
\[
 \begin{gathered}
 l=2/3-0.010s,\qquad Y=1/3-0.014s,\qquad
 \Delta_l=0.00001s,\\
 l_i=1/3+0.004s-i\Delta_l,\quad
 Y_i=Y+(i+4)\Delta_l,\quad a_i=1-0.00001s-l_i.
 \end{gathered}
\]
Start at $i=0$ after the initial index. End exactly at
$l_i=4\Delta_l$. Shorten the last step and increase $Y_i$ by
the actual decrease in $l_i$, keeping $l_i+Y_i$ constant.
Use this shortened $l_i$ also in $a_i$.
Append $2\Delta_l,\Delta_l,0.000005s,0.0000045s$, then bin
at $0.000004s$. The depth mesh is $\eta$.
At nonfinal indices force a switch by depth $1-l$ for the current
$l$. Before $Y$ at the initial index or $Y_i$ at a displayed
index, stop a voluntary switch with a sign block. Omit these early
switches from the list of permitted continuations, retaining the
terminating schedule. At or above the indicated depth switch
normally. The appended indices have no exceptional stop.
At the final index tie first prunings and the final bins.
The margin times the incoming diameter has power at most
$1-g+\eta-c$ less the preceding required depth. Initially this
fits $l-c$, thereafter $1-g+\eta-Y<l_0$, and each further
required depth increases by the decrease in $l_i$. At the ending
the last required depth leaves at most $4\Delta_l-0.0009s$
before subtracting $c$. Thus every $V_i$ costs $Pk^{l-c}/n$
at the current index, including the last.

For each nonfinal index sum these violation majorants over its
possible peels (bounded multiplicity per label on each schedule),
clip after dividing by $k^l$ and exclude sums above the cap.
On passing, the number of deviations in voluntary pieces is at
most $2k^l$. Use \eqref{prices:pattern} also on the clipped
count with passing indicators. Exclude if the sum of surviving
counts across selected slabs exceeds $2k^l$ at that index.
Markov and the combined allowance $Pk^{c+0.000001s+5t}$ give
$Pk^{1+0.000003s+5t}/n$ for these exclusions. At displayed early
stops require the largest $\lceil k^{a_i-y}\rceil$ coordinates
as above, enforcing the center and successor tests on their
union. Its birth cost has power at most
$a_i+0.000001s+l_i-c<1-c$ before division by $n$.
At the first index use no such requirement. Instead apply
\eqref{prices:pattern} to $\min(1,k^{0.010s}Z_*)$.
The birth term has power at most
$l+Y+0.000001s+0.010s-c<1-0.013s-c$, by the antichain bound
and total weight at most two per piece before rounding. Exclude
sums at least one across selected slabs. This costs at most
$Pk^{1+0.000003s+5t}/n$. It leaves $Pk^{-0.010s}\Gamma$ in
\eqref{prices:block}. For the other terms use the clipped mean
times $k^{-0.010s}$.

Specifically at coarse resolution $k^z$ use threshold power
$e_i=\max(F,C-1-0.000026s-c-z)$. At a fine stop define effective
resolution by $k^z=k/(k^c+m k^{c-l})$, using the terminal bin
index on a complete schedule. This covers all earlier charges
by the reciprocal integrations. Include each threshold separately
in $\Theta$ with dyadic weight $\gamma_i\in[k^{-e_i},2k^{-e_i}]$.
In particular $R/\Theta\le Pk^{C-1-0.000026s}$ in
\eqref{prices:block}. The normalized weighted error power is at most
$0.000003s+5t-0.010s+0.00001s-0.000026s<0$.
At the other exceptional stops the gap coefficient costs
$Pk^{l_i+Y_i-a_i}$, where
\[
 l_i+Y_i-a_i=2l_i+Y_i-(1-0.00001s)
 \le -0.00595s.
\]
The maximum is at zero. For the mean add
$(0.000003+0.00001-0.000026)s+5t$ to this exponent using the
clipped count. At final pruning exclude all center and successor
violations, at cost power $1-c+0.0000045s$. Final stars have
diameter power $0.000004s-c+\eta$ and at most $k$ edges.
Parent failures have power at most $1-c+0.000001s+2\eta$.
Thus the maximum after summation, before division by $n$, is
\[
 1+\max(0.0000045s,0.000004s+\eta,0.000002s)
       +0.000001s+5t=1+0.0000055s+5t.
\]
Even allowing $\rho^6$ for the original split record gives
$1+0.0000055s+11t<x$, with gap $0.0000011s-11t>0$.

Here and below pairing powers precede division by $n=k^C$.
For primary coarse readings the parent diameter power is at most
$z+0.000004s$, and the fair bound costs
$(1+(1-z)_+)/2$ by summing over layers. Adding
$p+5t\le c+0.000001s+5t$ and $e_i$ gives less than $C$ by
using $z\ge1-c$ on the weight arm and $z\le1+b$, $c<c_*$
on the floor arm. For fine terms
at depth $y$ the absolute sum per layer is at most
$Pk^{y/2+\eta}\sqrt m R$ by the squared estimate.
The weight arm is bounded by
$Pk^{C-2-0.000026s}(1+mk^{-l})$. For the first term use
$\sum\sqrt m\le Pk^{(1+c)/2}$, for the second use
$\sum m^{3/2}\le Pk^{1.5}$ and diameter $Pk^{1-c-y+0.000004s}$.
The second power is at most $C-0.00002s+5t+0.5-l-y/2$,
which fits initially and after a forced change from $l_{\rm old}$
since $y\ge1-l_{\rm old}$ and $l_{\rm old}/2-l\le\eta$.
Below a voluntary change compare both anchors to its upstream bit.
At one depth the sum of child mismatch probabilities is bounded
by the expected number of deviating members. Repeated parents
cost at most the same since the number of children is at most
the parent size and its anchor is uniform. Thus the sum is
$Pk^{1-c+0.000002s+l_{\rm old}}(1+J')/n$ by the clipped count.
Use Cauchy--Schwarz with the Euclidean totals and the square
root of this sum times the maximum single-edge probability.
The factor $k^{y/2}$ cancels and $\sum m\le k$ gives power at
most $C-0.000018s+5t+l_{\rm old}/2-l<C$. At successive switches
the same uniform anchor works in both comparisons. The fine
floor arm costs at most $F+1+0.000008s+5t+(1+c)/2<C$.

\paragraph{Secondary prescriptions.}
Use $t'=1-E$, $M=t'+0.000002s$ and
$\delta=\min(g,1+0.015s-E)$. First use fair refinement with
constant margin $0.01$ through exponent $\min(t',b)$.
Continue directly to singleton resolution for $b\le E-0.000002s$.
Otherwise at successive widths $k^B$ from $\min(t',b)$ down
to zero by steps at most $0.000001s$ stop layers of size at most
$k^M$ for fine tests. Continue larger layers by fair refinement.
At zero continue to width less than the minimum positive birth
distance divided by 20, identifying equal labels. The extra
factor $k^{O(t)}$ fits the slack since after each decrease at most
$k^{1-M}$ parents have $Pk^{0.000001s}$ children each, and
on the shortcut the span costs $Pk^{b+O(t)}$. In particular
$B\le t'$, $B+j\le1$. Use a single maximum through $E=1-0.029s$
and alternatives above it. On singles put
$\sigma_{\rm h}=\max(0,2E-1-0.01s)$. When positive also continue fairly
to singletons on every would-be stopped layer with
$W_L>k^{1-B-\sigma_{\rm h}}$. The shared weight sum bounds their number
by $Pk^{\sigma_{\rm h}}$, so this costs $Pk^{\sigma_{\rm h}+M}<k^E$.

On each remaining layer use margin $k^{-\delta}$ within its
incoming signatures. Set $Q_0=E$ on singles and $Q_0=2B$ on
alternatives. At depth $y$ use radius $k^{l-E}$ with
\[
 l=\max(0.0000045s,Q_0+B-y/2-t'/2-0.015s).
\]
Change compulsorily at the next depth while the second arm
binds, pruning on the first excess for any continuing schedule.
At the last index finish with bin $k^{0.000004s-E}$ at depth
$B+E-0.000004s$, stopping singletons immediately. For a
nonsingleton $y\le B+0.00001s$ by the floor, so
$y+0.000001s+l<B+E$ on the nonconstant arm, by $Q_0\le E$
and $B\le t'$. A schedule already reduced to singletons retains
its last actual resolution. Give each terminating and complete
schedule its own scores. On singles take the maximum over layers
in a band. On alternatives preassign the fair continuation to
singletons with common grids, and use the
$K_0=\lceil k^{E-B-0.0000005s}\rceil$-th largest proposal
maximum, zero if absent. Inspect that continuation on the first
$K_0$ layers or all if fewer, using separate fair maxima per band.
The inspection costs $PK_0 k^{B+O(t)}\le Pk^E$. At classification
use the fair continuation wherever all its tests pass, checking
all layers for $Pk$ by disjointness. On the remaining layers
every proposal must pass, since an excessive layer would have
been inspected or forced the order statistic above threshold.
Fix the alternative masks first and union bound over all their
threshold subcollections as in the antichain argument.

Use the following cut weight $W'$ and threshold exponent,
where $F'$ denotes the applicable ordinary, raised or refined floor.
\[
 \begin{split}
 W'&=\begin{cases}
 W_L &\text{fair},\\
 W_L+m k^{E-l}&\text{single maximum},\\
 k^{B+0.0000005s}W_L+m k^{2B+0.0000015s-l}
                  &\text{alternative proposal},
 \end{cases}\\
 e_i&=\max(F',C+0.000015s-h+\log_k W').
 \end{split}
\]
Here $W_L$ and $m$ denote dyadic upper endpoints. Use the last
bin power in $l$ when needed. On a complete schedule ending
earlier use the last actual peel or bin. The fine internal
weight is at most $Pm k^{E-l}$ by integration. To check the
pairing sum, multiply the layer absolute bound
$Pk^{y/2+\eta}\sqrt m R$ by diameter $Pk^{B-y+0.000004s}$.
Use $\sum W_L\le Pk^{1-B}$, $\sum m\le k$, and $m\le k^M$.
Beyond $1+0.000008s$ the first term costs at most $M/2$
on singles or $B+M/2$ on alternatives. Both are at most
$t'+0.01451s$ since alternatives have $t'<0.029s$.
The second costs
$B+Q_0+M/2-l-y/2\le t'+0.015003s$ including the last bin
rounding. Adding $p+5t+C+0.000015s-h$ fits below $C$ because
$p\le j+0.000001s$ and
$H_s>2+0.015027s+5t$. Fair terms use $1+0.000004s+\pi$
instead by the shared weight sum. Indeed
$1+0.00002s+5t+\pi<H_s-1+t'$ since $t'\ge0.6$ through
$E=0.4$, and afterwards $t'-\pi=(t'-0.00001s)/2$.
The packet work itself fits even on the birth domain at an
initial secondary test since $E=j$ and
$C-1+5t+E-0.00001s-j<C-1$. On conditional tests use the
incoming count bound above.

\paragraph{Secondary agreement.}
On singles add an independent test of the size of the first
prunings. For each schedule, step and stopped layer draw a uniform
member and follow its path in the full tree. At the piece containing
it at that step, if present, take a fresh recursive proposal and
read it with its preceding prefix and the prefix alone. Earlier
siblings are whole, later ones empty. Include these in the maximum,
repeating logarithmically, also for every possible triggering schedule.
This takes $Pk^E$ queries since layers number at most $Pk^E$.
No pruning decisions are needed. Conditional on entering a piece
of estimate above $\lambda_0$, detection probability is at least
$k^{-0.000001s}/P$ by the clipped bound, also at zero. If these
pieces contain more than $k^{M+0.000002s}$ members in all, then
since each layer has size at most $k^M$, the chance of missing
all is at most $\exp(-k^{0.000001s}/P)$ by independence.
Use the finite threshold union bound. This gives a participating
size bound as well as the antichain count.

Put
\[
 w=\max(l,B-y+j-\delta+0.000002s),\qquad
 a=1-0.00001s-w,\qquad m_*=(w-E+0.00002s)_+.
\]
Each member costs $Pk^{w-j}/n$ in violation probability since
$j\le E$. On singles tie the piece fully if $w<E-0.00001s$ since
the participating size then gives power at most
$M+0.000002s+w-j<1-j$. On alternatives use the old count
$Pk^{M+y+0.000001s}$ instead. Indeed $2B<E$ and
$y+l\le\max(t'+0.0000145s,3t'-0.015s+0.000005s)$ by
$y\le B+0.00001s$. The second arm is below $E-0.00001s$
since $t'<0.029s$. The margin arm gives
$y+w\le E-0.014998s$ when it binds, from $B+j\le1$ and
$\delta=1+0.015s-E$ there. Hence alternatives tie fully.
Use the final star estimate at diameter power $0.000004s-E+\eta$.
If the final peel itself has the margin arm active, use the same
pruning test there. Using $B+j\le1$, parent failures cost at
most $B+j+0.000004s+0.000001s+5t$ after summation. The star
power is at most $1+j-E+0.000004s+\eta+0.000001s+5t$.
Both fit $1+0.0000055s+5t$ since $j\le E$.

For a remaining single maximum $w\ge E-0.00001s$. Use a sign
block and select the largest $\lceil k^{a-y}\rceil$ entries as
in \eqref{prices:block}. On the margin arm the decreasing choice
of $\delta$ would give $w\le E-0.014998s$, so $\delta=g$.
Consequently
\[
 \begin{aligned}
 B-y&\ge g-0.000012s, & E&\le1-g+0.000012s,\\
 y+w&\le1-g+0.000002s, &
 y+w+m_*+E&\le2-2g+0.000024s.
 \end{aligned}
\]
The last bound uses $m_*=w-E+0.00002s$ and $B+j\le1$.
On the radius arm $w=l$ and the partial condition gives
$B-y/2\ge t'/2+0.01499s$. Thus $E\le1-0.02998s$.
Using this same $B-y/2$ constraint and $B\le t'$ gives
$y+l\le1-0.0299s$ and
$y+w+m_*=y+2l-E+0.00002s\le1-0.0299s$.
In particular $a>y$ in both cases. By the antichain count
the selected coordinates cost power at most
$a+0.000001s+w-j<1-j$ before transfer.

Count deviations on the larger passing events. The participating
size times the violation mean is at most $Pk^{1-j+m_*}/n$.
Clip the majorant after division by $k^{m_*}$ and apply
\eqref{prices:pattern}. Exclude local excess and also total
surviving count above $2k^{m_*}$ over selected slabs. The
posterior first moment with the passing indicator is at most
$Pk^{1-j+0.000002s+m_*}(1+J')/n$ by undoing the clipping.
In particular the additive term of \eqref{prices:pattern}
is paid once per clipped sum, regardless of the packet size.
Both exclusions thus cost $Pk^{1+0.000003s+5t}/n$ after summation.
On the radius arm $y-a+m_*\le-0.02989s$ pays the gap term.
On the margin arm add a second flag test using the pre-anchor
increments after the top-coordinate rule. By \eqref{prices:pattern}
the mean of $\min(1,k^{0.06}Z_*)$ is at most
\[
 P\{k^{y+0.000001s+0.06+w-j}
       +k^{1-j+0.000002s}(1+J')\}/n.
\]
Exclude sums at least one. Since $1-g+0.000003s+0.06<1$,
this fits $Pk^{1+0.000003s+5t}/n$ and leaves $Pk^{-0.06}\Gamma$.
Use the smaller of the two bounds on error divided by the
largest block norm, zero for zero norm, before distributing
\eqref{prices:block}. Thus the count estimate still applies
to its other terms.

Indeed $W_L\le Pk^{1-B-\sigma_{\rm h}}$ on these stops and
$m k^{E-l}\le Pk^{1+0.000002s-l}$. The mean power after
normalization is bounded by
\[
 1+0.00008s+5t+y-a+m_*-H_s+E+\max(1-B-\sigma_{\rm h},1-l).
\]
To check it use $l\ge1.5E+B-0.5-0.015s-y/2$.
On the margin arm
\[
 \begin{split}
 y+2w-l&\le B+2j-1.5E+0.5+0.015004s-2g<0.84,\\
 y+2w-B-\sigma_{\rm h}&\le B+2E-2g+0.000004s-\sigma_{\rm h}<0.84.
 \end{split}
\]
Here $B\le1-E$, $j\le E$ and $E-\sigma_{\rm h}\le0.5+0.005s$.
On the radius arm $y+l\le1-0.0299s$ and
$y+2l-B-\sigma_{\rm h}\le2E-0.030s-\sigma_{\rm h}\le1-0.020s$.
It follows that $y+w+m_*+E-\min(B+\sigma_{\rm h},l)<1$ as required.
The ordinary floor and $A_\sigma^\circ$ terms fit by the same
count bound with power at most $1+0.000033s-b$ in place of the
terminating threshold. At zero scale only the pointwise gap
terms remain.

\paragraph{Pressure of a high threshold.}
Here are the experiments justifying the inverse weights in the
scale. Record the ratio $R_i/\Theta$ on positive scale. Below
$k^{e_i-0.000005s}$ its weighted contribution is at most
$2k^{-0.000005s}$. Otherwise a positive threshold has at least
$k^h$ reaching members. Test a uniform member of the original
domain of size $M'$, reading the path and continuing on reaching,
including equality. Keep the enlarged path events even if a
higher priority branch would use another prescription. The
number of improvements is negligible compared with $k^h$.
On primary and initial secondary tests use $Pk^{a_0}$ from
birth. On conditional secondary tests the last effective power
$h'$ satisfies $h'\le h+0.000001s$ at a crossing, even after
pass-all steps. Its solve leaves at most $Pk^{h'-f_0}$,
unchanged on conditional misses. Thus the saving is at least
$f_0-0.000001s>0$ there. The discarded counts above
are negligible at their applicable ranks. Check nonimprovement
and the recorded norm and width bounds in the full continuation.
Thus success probability is at least $k^h/(PM')$ on the valid
lists and the continuation probability is within a constant
factor of success up to negligible tails. Equivalently run on
a fixed ratio band with the ratio test first, charging the path
only on that band. Conditional on the recorded starting data
the summed cost bound gives mean divergence divided by success
probability at most
\[
 P(k^{J_c-C}+k^{1+j-h+5t}).
\]
Indeed multiplying the unthinned path bound by $k/n$ and dividing
by the reaching count gives $Pk^{j-h+5t}$, which we enlarge
by a factor $k$ in the second term. On primary its power is $-1-0.000038s+5t<-g$.
On secondary it is $E-(H_s-1)+5t$. With the secondary margin
$\delta=\min(g,1+0.015s-E)$ we have
\[
 J_c-C=-d_0-0.00002s<-g,\qquad
 H_s-1-E-5t\ge\delta+0.000245s+\delta_0-5t>\delta.
\]
This includes the path experiment through $j=0.67$. No path
is revealed to the posterior for free.

For the orientation checks take dyadic birth distances in probability
units. On primary up through $10k/n$ disqualify at squared
root-distance change above $10^{-6}k^{-g}$ times the bin length
on the ordinary signed pattern, or the same rejected nonzero
mass. The disjoint-node pattern argument gives count powers at
most $1+g,x+10t+g$ up to the common budget factors, fitting
the cap $2+0.00002s$. Longer pairs have both orientations
comparable to distance by the slab mean span and ordinary
comparability. On secondary fine tests use $\delta$ in place
of $g$ and cap $\max(1,x+10t)+\delta+0.00002s<h$.
On fair cuts use constant tolerance sufficiently below $0.01$
times length, of count power at most $x+0.00002s$.
These tests preserve the required ordinary orientations to
constant factors. For a selected pair at the end, projection
of the ordinary divergence to either orientation at scale
comparable to its distance and Markov preserve them simultaneously
except on a vanishing fraction of successes. For rejection choose
one offending witness per disjoint slab and bin, taking the
conditional expectation of the maximum first as in
Lemma~\ref{lem:p2-align}. Dividing by the required mass and
success probability costs $Pk^{x+10t+\delta-h}$ on secondary,
with $g$ on primary and zero at constant margin. Thus a constant
fraction of the orientation survives jointly with $G$.

We give the residual certificate. On a grouped nonimprovement
subtract the reference sign bases in the actual atom contexts.
The resulting sum of atom residuals is nonnegative with zero ends.
At a reaching cut it is at least $0.9R_i$ since a negative reading
has magnitude at most the initial prefix excess, and assembly
and sign norms cost $P A_\sigma^\circ=o(R_i)$ by the floor.
For a fine layer use either endpoint alone if its residual is at
least $0.1R_i$. Otherwise forcing the indicated cut inside the
layer costs at least $0.7R_i$. Indeed, intersect a minimizing set with
the prefix through the layer and adjoin the preceding prefix.
Nonnegativity and submodularity increase the cost by at most
the two endpoint values.

For disjoint row and column sets in an atom define capacity as
minimum residual forcing all rows in and all columns out.
An empty side costs zero. Capacities are subadditive under
splitting rows by union of optimizers and under splitting columns
by intersection. Sum the root capacities on the atoms. Bisect
the list of incoming signatures within each atom, separating
the two cross rectangles and the two within-half rectangles.
Charge cross rectangles the incoming weights in both directions
and within a signature the peel weights. Each label is used at
most twice per depth besides its internal charge. Give a parent
the total descendant weight. Choose a root and then a child
of largest capacity to weight ratio. The ratio cannot decrease.
Root capacities on all atoms use disjoint solves, and at each
of logarithmically many levels only constantly many children
of the chosen root need solving.

At a terminal rectangle group both sides by dyadic weight.
Give each subrectangle the sum of weights on the side with
larger per-member upper endpoint and call this the row side,
reversing the required bits if needed. The total actual
weight is inflated only logarithmically. Descend by ratio,
bisecting the row side to a single $i$. For subsets of columns
take the minimum with the row fixed and just those columns
forced. This function is increasing, zero at empty, and
submodular by intersecting and uniting optimizers (reversing
their roles for forced zeros). Its greedy increments along
one column order are nonnegative and sum to the chosen
capacity. Read them by nested minimization and record them
in units of $R_i$, clipping above $n^{20}$ and using a
negligible mesh. The clip alone suffices since weights are
polynomially bounded by the reciprocal truncations. On every
consistent table the residual dominates the sum of increments
whose two required bits occur by feasibility on the
satisfied columns when the row holds, and nonnegativity
otherwise. Each such orientation has joint probability at
least $1/(Pnw_i)$ by \eqref{prices:cut}. Thus for total
weight $W'$ this gives expected payment $R_i/(PnW')$
on good transcripts. On primary use $W'=k^{1-z}$.
Endpoint choices use the incoming weights alone.

For alternatives with $j\le0.67$ draw a uniform layer among
the first $K_0$ after reading the path. Discount the internal
weights by $\lambda_1=k^{B+0.000001s}/K_0$. The total becomes
at most $P(W_L+\lambda_1 m k^{E-l})\le PW'$.
The internal lower bound has the extra factor $\lambda_1$,
but is supported on an actual within-signature disagreement.
There are at most $Pk^{B+\eta}$ layers witnessing one on any
retained table, by a matching with one edge per disjoint layer.
Thus dividing these charges by $\lambda_1$ costs at most $P$
after averaging. For $j>0.67$ on alternatives sample a uniform
one of $\lceil P_1 k^E\rceil=N_*$ padded slots in a uniform
original slab, with $P_1$ a fixed logarithmic upper bound.
Read just that layer's public proposal score, zero on padding.
Continue on any reach without testing the path. There are at
least $k^hK_0$ reaching pairs before deletions, and the effective
rank is at least $h-B-0.0000005s\ge H_e+j$. We use $0.67$ here because
$H_e+0.67-a_0=1/300+0.01223s>0$. Deleting a slab removes
at most $N_*$ pairs. Thus even discarding all improving slabs
by the birth tail leaves the required lower bound on successful
pairs. The effective rank exceeds $P_e$, $1.5+0.001s$ and
$x+10t+\delta+0.00002s$ since $\delta<0.044s$. Also
$H_e+j+b>2+0.00003s$ by $b>E-0.000002s$ and $E>1-0.029s$,
so the geometric deletions remain negligible. This choice concerns the
path-free test only. Replace $\lambda_1$ by
$k^{B+0.000001s}/N_*$. The factor $N_*/K_0$ in the success
bound now makes the effective weight at most
\[
 P(N_*/K_0)(W_L+k^{B+0.000001s}m k^{E-l}/N_*)\le PW'.
\]
Only a $P$-query initial reading was made. The success
probability is at least $k^{H_e+j}/(PM')$ and
$M'\le Pk^{C-1+5t}$. Dividing the initial $Pk/n$ charge by
this probability gives at most $Pk^{-H_e-j+5t}$. Even with
the same enlargement the second information power is at most
$1-H_e-j+5t$ and the rejected loss power is at
most $x+10t+\delta-H_e-j$. Both are below $-\delta$ since
$j>0.67$ and $\delta<0.044s$ on alternatives. The factor
$N_*/K_0$ has already been included in $W'$, so the outer
pressure inequality still uses $h$.

\paragraph{Passive cuts and the raised floor.}
For an unchanged passive expansion let $g'$ be its prefix greedy
increments, and use the nonnegative residual $H=f_{\rm slab}-g'$.
If $H(Y)\ge R_i/2$ at the reaching set $Y$, use its forward cut.
Otherwise $g'(Y)\ge R_i/2$, since nonimprovement and the initial
excess rule out a large negative reading. Let $W_0$ upper bound
the total actual cut weight including rounding. Bin the birth
means at width $1/(4W_0)$ with uniform shift. The expected sum
of bin-end excesses except the last, skipping empty bins, is at
most $5nW_0$ times the slab prefix integral in $I_+$ by integrating
over the shift. One may discard shifts meeting gaps shorter than
$n^{-20}$ and round remaining gaps down at mesh $n^{-30}$,
increasing the constant, since the weight sums have polynomial
bounds from the construction. If the integral is at least
$R_i/(100nW_0)$ take this credit. Otherwise fix a shift with sum
at most $0.05R_i$. The final excess is $o(R_i)$. In the contiguous
minor at bin $D'$ subtract its greedy increments and call the
residual $H_{D'}$. Nonimprovement at the preceding prefix with
$D'\setminus Y$ adjoined gives
\[
 H_{D'}(D'\setminus Y)\ge g'(D'\cap Y)
            -(f(\text{prefix through }D')-U).
\]
The reverse cuts thus have residual sum at least $0.4R_i$.
On internal pairs their oriented masses are at least three
quarters of the forward ones by \eqref{prices:cut} and the
bin width.

To obtain atom roots for either direction, let $D$ denote the
bin or the full slab and $A$ an atom intersected with $D$.
A residual on a subset of $A$ exceeds the minimum with the
same bits prescribed in $A$ by at most the symmetric width at
$A$, by intersecting an optimizer with $A$ and using submodularity and
nonnegativity. Subadditivity therefore gives the sum of the
root lower bounds by subtracting these widths. Over disjoint
contiguous bins their sum for one atom is at most $L_\sigma$.
Indeed replacing preceding full bins by just their intersections
with the atom increases each marginal, and the same holds for
the complement. Add the two telescoping sums. The ordinary
subtraction $kL_\sigma$ fits the raised floor because
$L_\sigma/\Theta\le Pk^{1+0.00001s-b}$. Evaluate the root
lower bounds by subset readings, then use constrained solves
only on the selected root and its descent. The residuals on
the actual bits sum over bins to at most the slab residual by
diminishing returns.

For $z>b$ and $b\le0.61$ lower the raised fair floor to
\begin{equation}\label{prices:lowered}
 2+0.00004s-b+
       \max(-1+0.00001s,\min(0,2b+0.000003s-z)).
\end{equation}
Indeed every edge of a merging tree has birth length at most
$Pk^{2b+0.000003s}$ in birth units, using the short rule when
$b\le0.5+0.00000005s$ and the ordinary cutoff otherwise.
The chance it separates at this or an earlier width is at most
$P$ times its length divided by $k^z$. For the common bin shift
integrate over the separating interval. For signatures condition
on the common part and use the directed triangle inequality on
the bounded number of candidate parts to bound the separating
radius interval. Impose the resulting count by averaging jointly
with the weight bounds on the full trees. A tree cut at $m>0$
edges has at most $2m$ incident parts. Thus at most
$Pk^{\min(1,1+2b+0.000003s-z)}$ atoms split. Use one subtraction
per split atom. For all other included atoms take their fixed
union and its intersection with each bin. This costs one further
symmetric width over the bins by the preceding telescoping
argument, and use the excluded union for the reverse direction.
These subtractions fit \eqref{prices:lowered}, which still
dominates $F$. A negative merging count exponent leaves no split
for large $k$, so keep the identical anchor along the unary path.

Returning to the threshold charge, on the high event the uniform
experiment and the recorded ratio give, up to negligible errors,
\[
 \frac{k^h}{PnW'}\Nav{R_i\1_{\rm high}}
       \le P(\Lambda+\Nav{I_+}).
\]
Indeed multiply the conditional certificate by the ratio, sum
over the uniform domain and condition back on the sampled table.
Sum the residuals on disjoint selected intervals of the same
reference, or use the original-reference substitution of
Lemma~\ref{lem:p2-passage} on the full list with its
$o(1)(1+\Lambda)$ error. The alternative discount was accounted
for before this sum. The gain $h+e_i-C-\log_k W'$ is at least
$0.000012s$ on primary and $0.000015s$ on secondary.
Together with the low case this proves the threshold assertion.

\paragraph{Floor contributions to the pairing.}
At a secondary miss $p\le j+0.000001s$ and
$p\le h-H_s+1+0.000001s$. A fine layer has $b>E-0.000002s$,
so $h+b>H_e+1$. Its floor costs at most $F+2+0.000021s+5t$
by the depth estimate, $\sum\sqrt m\le k$, $B+j\le1$.
For fair layers at $z\le b$ the absolute bound by
Cauchy--Schwarz costs at most $F+p+5t+1+0.000004s+z/2$ by
multiplying diameter $Pk^{z+0.000004s}$ by the square root of
$k$ times the number of layers, at most $Pk^{b-z}$.
In particular the preceding power is at most
$3+0.000038s+5t<C$ since $z\le b$ and $p\le1+0.000001s$.
At $z>b$ there are only $P$ layers. For a signed pairing
the two powers in addition to the floor and $\pi$ are bounded by
\[
 p+5t+b+0.5+0.00003s,\qquad x+\min(p,b+0.5+0.00001s)+10t.
\]
For the first apply the last-radius bound following
\eqref{prices:linear} in each combined probe. Use
$\sqrt{J'}\le1+J'$ and sum with $Pk^{p+5t}$. The birth mean
span is $O(v)$, and ordinary initial displacement on the original
atoms, including those on installed slots, fits
$Pk^{0.5+0.00001s}v$. For the second use either the pointwise
improving count times $D$ on rejected inputs, or choose one
disagreeing merging edge per split slab and apply the disjoint
birth matching bound at $k^{0.5+0.00001s}v$. For initial rejected
means use an independent rejected draw and the same bounds.
These estimates are applied to the full selected differences
before priority restrictions when using absolute majorants.
With $F=1+0.000033s-b$ these fit below $C$. For the
ordinary arm use $p\le1+0.000001s$ and $\pi\le0.5$, giving
at most $3+0.000064s+5t$. For rejection use the distance,
giving $1+0.000033s+1+0.00001s+x+10t$.

At raised secondary ranks only fair layers occur. From the rank
and $h+b\le2+0.00003s$ we obtain
$p+b\le1-0.015s$ and $E\ge p+b+0.015s-0.00001s$.
For $z\le b$ sum the packet bounds directly over
$Pk^{b-z}$ layers with diameter $Pk^{z+0.000004s}$.
Including the final mesh this costs $2+0.00007s+p+5t+\pi$.
For $z>b$, $b\le0.61$ use direct diameter and
\eqref{prices:lowered}. When the count exponent is nonnegative,
$z+\min(0,2b+0.000003s-z)\le2b+0.000003s$,
with the lower cap costing at most another $0.00001s$.
Thus both ranges fit $2+0.00007s+p+b+5t+\pi$.
Through $E=0.4$ use $p+b\le0.4$, $\pi=0.5$, giving
$2.9+0.00007s+5t<C$.
Later use
\[
 p+b+\pi\le E-0.015s+0.00001s+(1-E+0.00001s)/2 ,
\]
maximal at one, giving $3-0.014915s+5t<C$.
For $z>b$, $b>0.61$ keep $\pi\le(1-p-b)/2$.
The signed estimate with the raised floor satisfies
\[
 \begin{aligned}
 &2+0.00004s-b+\pi\\
 &\quad+\max(p+b+0.5+0.00003s+5t,x+p+10t)\\
 &\le\max(3.5+0.00007s-b+5t,\ 3+0.00004s+x-2b+10t)<2.9
 \end{aligned}
\]
by $p\le1-b$. This establishes both switches without a fixed
upper estimate on the later packet size.

\paragraph{Refined sites and restrictions.}
For this paragraph $c$ indexes a passage row. Ignore its sites
for pressure above the padded count $Pk^{N_c}$, since a power
gap makes them negligible. Otherwise include the additional
floor $Q_c-b$ where $Q_c$ is the numerator power of
Lemma~\ref{lem:p2-passage}. This covers piece-total subtraction
and stable sorting, since the allowance there before the rounding
reserve is $Pk^{Q_c-0.000025s-b}\Theta$. Use actual pieces as
roots with the same cut weights. We have $j\le N_c-H_e$ on
secondary and $b>H_e+1-N_c$ for fine layers. Thus the fine cost
is at most $2+0.000021s+5t+Q_c-b<C$. For fair layers the required
inequality is
\[
 \begin{aligned}
 &Q_c-b+N_c-H_e+0.00001s+5t\\
 &\qquad +\max\{1+0.000004s+b/2,
       \pi+\max(b+0.5+0.00003s,x)\}<C.
 \end{aligned}
\]
Here are explicit endpoint checks. Use
$N_{0.470}=1.5+0.001s$, $Q_{0.470}=1.3105-0.006675s$
for the first row and
$N_c=1+c+0.0011s$, $Q_c=2-1.5c-0.006625s$ afterwards.
The fine expression is bounded by
$1+0.000021s+5t+Q_c+N_c-H_e$, maximal on the later rows at
$c=0.015s$. For fair terms the coefficients of $b$ after
subtracting $b$ are nonpositive. Set $b=c$. On later rows below
$0.35$, $E\ge H_s-N_c\ge1+0.01414s-c$ implies
$\pi\le(c-0.014s)/2$. Use $0.5$ above this switch and on
the first row. The three arms after setting $b=c$ are
\[
 Q_c+N_c-H_e+0.00001s+5t+
 \max\{1+0.000004s-c/2,\ \pi+0.5+0.00003s,\ \pi+x-c\}.
\]
On the first row the maximum is at most $1.03+0.00003s$.
On later rows the prefactor is $2-0.5c-0.020745s-\delta_0+5t$.
On $[0.015s,0.35]$ the three arms are at most
$1+0.000004s,0.675+0.00003s,1+0.0000066s$.
On $[0.35,0.470]$ they are at most
$0.825+0.000004s,1+0.00003s,1.15+0.0000066s$.
All sums are strictly below $C$, including either choice at
$0.35$. This also checks the separate first-row fine bound.

For the additional term in \eqref{prices:block} the later row
formula gives $Q_c-b\le2-0.044125s<2-0.04s$, also true on
the first row. On the radius arm $y-a+m_*<0$. On the margin
arm $b\ge B\ge g-0.000012s$ gives $Q_c-b<2-g$, and
\[
 1+0.00008s+5t+y-a+m_*+2-g
 \le 1+0.00008s+5t+2-2g+0.000024s-(1-0.00001s)+2-g<C.
\]
This proves the signed norm estimate including the refinement.

Finally restrict each prescribed traversal to successive pieces,
concatenating in component order. Full proper ties stay intact.
Indeed the initial full peel puts a piece inside a common directed
ball. An arc of radius $r$ there has
$(1-2\alpha)d^0_{ij}\le 2r+|p_i^0-p_j^0|$.
The mean gap is at most $O(k^b)$. On a secondary single the
nonconstant radius exponent satisfies
$l-E\le B-t'/2-0.015s\le b/2-0.015s$.
The constant arm is at most $0.0000045s-E$, and alternatives
use $3t'-0.015s-E$. All fit $b+c-0.00001s$ for the applicable
passage rows, as do primary final peels and bins. For the upper
exchange record on untagged slabs the same bounds fit
$b+1/3-0.001s$ in birth units since $b>b_*$.
An early sign block may cross a component. Split it in the
induced order with preceding parts contracted and apply the
same sign rule separately. The top-coordinate condition is
an exclusion on the original bits and imposes no additional
tie on the split rule. Whole-atom agreement at first eligibility
allows any contiguous completion since its internal difference
pairs to zero. At each stable identifier pass the promoted
coordinates increase and delayed coordinates decrease by the
sign-chain comparison. Their absolute change is twice the
exchanged mass, at most twice the symmetric width in the
current bin. These widths sum over disjoint bins by the
complementary telescoping argument. On original atoms the
sorting error therefore costs $PL_\sigma$ in norm, and its
signed pairing fits the preceding two signed powers with
floor $1+0.00001s-b$ and no packet factor. On the installed
pieces use both residuals in Lemma~\ref{lem:p2-passage} for
the consecutive changes. A blocked increment is used only
on unions respecting its ties, with contiguous completion
for the feasibility calculation. All prescribed choices are
the same at the two exchange ends. This completes the rank
and exclusion estimates.
\end{proof}

\section{Gaussian Cutting Planes on Greedy Orders}\label{sec:cuts}

A greedy reading on a slab costs only linearly many value queries. We
use several such readings to find a base of small transport cost.
There are two difficulties. Once a reading treats a block as indivisible,
its increments need only satisfy the base inequalities on unions of
blocks. Also, a sequence of cuts can force two coordinates so close
together that their order is sensitive to rounding. We use a certificate
for each merge that addresses both issues. It proves the missing base
inequalities and, in the comparison argument, provides a direction of
motion if a proposed merge fails.

\subsection{The score and its certificates}

Let $f$ be the normalized submodular function on $[n]$.
For input query exponent $a_0=5/3+s$, where
$0<s\le999997/3000000$, use $\delta_0=0.997s$,
$C=3+0.01527s+\delta_0$, $k=n^{1/C}$ and $\rho=k^{10^{-13}s}$.
Here $P$ denotes a fixed polylogarithmic factor that may increase from
line to line. We work at a fixed history. All choices among ties use
the first option in a fixed public order.

\paragraph{Birth labels and units.}
Write $X_i$ for a membership bit of the least minimizer, including
$X_\bot=0$ and $X_\top=1$. For the ordinary posterior $\mu$ write
$d^\mu_{ij}=\mu[X_i\ne X_j]$. At birth, with ordinary law $\mu_0$,
we use birth units
\[
 p_i^0=n\mu_0[X_i],\qquad d^0_{ij}=n\mu_0[X_i\ne X_j].
\]
Thus the ordinary identification floor $1/(n\rho)$ in probability
units gives $1/\rho$ in birth units on distinct surviving labels.
First resolve all exact zero classes of the ordinary law, taking the
fixed bit as representative when present. Equality holds simultaneously
on the support by transitivity along zero edges. Complete the ordinary
identifications of Section~\ref{sec:framework} before fixing the birth
order and the original minors. An oracle set containing a free birth
label includes its entire class, and fixed classes are placed on their
prescribed sides. Union and intersection commute with this expansion,
so the resulting minors are submodular.

Choose a constant $B>100$ so that $r_{\min}=k^{-B+20}$ is below the
ordinary birth floor, all positive dummy caps and all box radii.
Here $B$ is a local precision exponent. The ordinary floor suffices
for our construction. To spell out the accounting if a further
short-edge identification is used, take, within the intended common
contexts, the components of the graph of the actual edges with
$d^0_{ij}<r_{\min}$. Write $\mathcal E$ for these distinct unordered
pairs. A failure of equality in any component requires disagreement
on one of its edges. For the union $E$ of the edge disagreements,
\[
 n\mu_0(E)\le\sum_{\{i,j\}\in\mathcal E}d^0_{ij}
       \le n^2 k^{-B+20}.
\]
Thus the probability charged to rejection is at most
$n^2 k^{-B+20}/n$. Use the equalities only on passing worlds.
The same public choices and expanded oracle sets define the procedure
on rejected worlds. No decision tests the hidden retention flag $G$.
In particular we never identify coordinates across original atoms
because a later conditional law makes their distance zero.

\paragraph{Original minors.}
Let $J$ be the set of $m\le\lfloor k\rfloor$ labels of the slab,
$Q$ its actual outside prefix and $\mathcal I$ its ordered partition
into original atoms. Write $Q_I$ for $Q$ together with the atoms
preceding $I$. The normalized slab minor $h$, reference minors $f_I$
and their direct sum $h_\oplus$ are
\[
 \begin{aligned}
 h(S)&=f(Q\cup S)-f(Q) &&(S\subseteq J),\\
 f_I(S)&=f(Q_I\cup S)-f(Q_I) &&(S\subseteq I),\\
 h_\oplus(S)&=\sum_{I\in\mathcal I}f_I(S\cap I) &&(S\subseteq J).
 \end{aligned}
\]
In particular
$h_\oplus(J)=h(J)$. For a vector $v$ write $v(S)=\sum_{i\in S}v_i$.
A base of $h_\oplus$ has $v(I)=f_I(I)$ and $v(S)\le f_I(S)$ for all
$S\subseteq I$, for every $I$. Indeed, these inequalities add over
atoms, and conversely the total equality forces equality on each atom.

\paragraph{Transport.}
Let $b$ be the slab length exponent, so its length in birth units is
comparable to $k^b$. Use coordinates relative to its midpoint in these
units. For the moving and undeleted scores use the full birth distance
within each atom and the dummy cap
\[
                     c_{\rm full}=k^{b+1+0.00002s}.
\]
For a specified cap $c_\star$ adjoin a separate dummy $\star$ to each
atom, with edges of length $c_\star$ to its labels. Take shortest-path
closure $\bar d$ of these edges and the prescribed real edges.
For full birth edges this gives $\min(d^0_{ij},2c_\star)$ between
real labels. If a test also truncates real edges at its cap, take that
minimum before closure. Balance $v|_I$ by $-v(I)$ at its dummy, calling
the resulting vector $\tilde v_I$. Our objective is
\[
 \mathcal W(v)=\sum_{I\in\mathcal I}\mathcal W_{\bar d}(\tilde v_I).
\]
Explicitly, minimize the sum of edge lengths times nonnegative directed
flows with outflow minus inflow $\tilde v_I$ at each vertex. Every
nonzero edge length is at least $r_{\min}$. This is a norm since flows
add, reverse under negation, and moving positive mass costs at least
$r_{\min}$ per unit. By the transport identity of
Section~\ref{sec:zhu-imports} its dual unit ball consists of fields
$w$ with $w_\star=0$ in each atom and
$|w_i-w_j|\le\bar d_{ij}$, including the dummy constraints
$|w_i|\le c_\star$.

The cap belongs to the score being evaluated. The low-count Gaussian
test uses the birth geometry above. In particular, its box radius is
a separate parameter. For clarity, in the grouped range of
Section~\ref{sec:closing} above count exponent $1+0.00002s$ the
original enlarged cap and the cap restored in the lower test with
improvement count bound $Pk^q$ are, respectively, $k^{b_{\rm orig}}$
and $k^{b_{\rm low}}$. With $x=1+0.0000066s$ their exponents are
\[
 \begin{aligned}
 b_{\rm orig}&=\max\{x,b+1/2+0.000032s\},\\
 b_{\rm low}&=\max\{b+1/2+0.000032s,\,
           x+\min(0,b+1/2+0.00001s-q)\}.
 \end{aligned}
\]
The restored cap can be smaller. A fresh lower test uses its own metric
and dummy constraints throughout. It never changes the objective of
a recorded moving score. All price bounds from a score apply to its
own dual ball. For example, on full birth edges the field
$p_i^0-p_{r(I)}^0$ grounded at a label $r(I)\in I$ has slope at most
one since $|\mu_0[X_i-X_j]|\le\mu_0[X_i\ne X_j]$. Its magnitude
is at most the slab length in birth units, hence below $c_{\rm full}$.

\paragraph{Procedure.}
Fix a positive integer cut budget $T\le\poly(n)$, a box radius
$U_{\mathrm{box}}$ and a cutting law $\mathsf P$ as specified below.
The merge power $M=k^{B_M}$ will be chosen in
Lemma~\ref{lem:p2-cuts-depth} with $B_M\ge 10B$. Put
$\theta_M=M^{-3}$ and $\epsilon_M=M^{-6}$. For an empty slab return
zero and the empty vector. Otherwise initialize
$K=K_0=[-U_{\mathrm{box}},U_{\mathrm{box}}]^m$, the list
$\mathcal G$ of readings to empty, and the blocks in each atom to
singletons. Each block has one representative.
\begin{enumerate}[leftmargin=*]
\item Before a reading check that $K$ contains a closed axis-parallel
cube of half-side $\epsilon_M$. For every inequality $a\cdot z\le t'$
of $K$, including box faces, impose
$a\cdot z_c\le t'-\epsilon_M\|a\|_1$ on a common center $z_c$.
This is exact since the maximum increment on the cube is
$\epsilon_M\|a\|_1$. Stop on infeasibility. The initial box passes.
\item If a reading has already been made, scan pairs of different
blocks in the same atom $I$. For representatives $i,j$, maximize
both $z_i-z_j$ and $z_j-z_i$ over $K$. Propose a merge if both
maxima are at most $\theta_M$. Require
\begin{equation}\label{eq:cuts-merge}
       \max_{g\in\mathcal G}g(S)>MR
\end{equation}
for every union $S$ of current blocks in $I$ containing exactly one
of $i,j$, in either orientation. Here $R$ is the score of the
linear program~\eqref{eq:cuts-lp} on the readings so far.
Stop on the first failure, retaining the pair and the failing $S$.
On success unite the blocks, keep the earlier representative and
restart the scan. Each success decreases the number of blocks.
End the scan when no pair qualifies.
\item Choose a point $y\in K$ such that every closed halfspace
through $y$ has conditional probability at least $0.09$ given $K$,
with gaps at least $\theta_M/(2M)$ on the remaining
intra-atom representative pairs, as constructed below. In each atom
order the blocks by decreasing representative coordinate of $y$.
For successive prefixes $S_0=\emptyset,S_1,\ldots,S_l=I$ place
$f_I(S_j)-f_I(S_{j-1})$ on the representative of the added block
and zero on its other labels. Append the combined vector $g$ to
$\mathcal G$ and retain its point $y$.

For each atom select the least-value prefix, including the empty
prefix in the comparison. Query the union of these selections
adjoined to $Q$, and also $Q$ together with the union of all atoms
with $f_I(I)<0$. Record both as incumbent candidates. When scoring
against a frozen incumbent keep that comparison fixed. On the
designated fresh sample include the candidates in the incumbent
minimum. If a candidate on a putative miss beats the updated common
incumbent, treat that member as an exceptional hit and use the local
solve on the hit branch. These comparisons use the recorded values.
\item Compute the joint score and save a minimizing vector by the
linear program
\begin{equation}\label{eq:cuts-lp}
 R=\min_{v\in\R^J}\left\{\mathcal W(v)\ \middle|\quad
 \begin{aligned}
 v(I)&=f_I(I) &&(I\in\mathcal I),\\
 v(S)&\le\max_{g'\in\mathcal G}g'(S)
       &&(I\in\mathcal I,\ S\subseteq I)
 \end{aligned}\right\}.
\end{equation}
The rows are indexed once by the original subsets. A merge changes
neither the variables nor the rows. If $R=0$, stop.
\item Round $g/\|g\|_1$ to a nonzero normal $\widehat g$ as below
and intersect $K$ with
$\{z:\widehat g\cdot z\le\widehat g\cdot y\}$.
Repeat the cube check immediately, including after cut $T$. Stop on
a failed check. If $T$ cuts have been made, finish. Otherwise return
to the scan with this checked region.
\end{enumerate}
At every exit return the latest $R,v$, the region, readings, final
blocks and stopping reason. Only the prefix values and the two
auxiliary candidates require oracle calls, in total $O(k)$ per reading.

The next lemma explains why the original-coordinate relaxation
suffices even if a later reading places an entire increment on one
member of a large block.
\begin{lemma}[Validity of the score]\label{lem:p2-cuts-lp}
The scores are weakly decreasing. At each positive score there is
one dual unit field $w$ with $g\cdot w\ge R$ for every reading so far.
At every exit the optimizer is a base of $h_\oplus$ and
$\|v\|_1\le 2k^{B-20}R$. It can be prescribed at the reference
contexts by a monotone sign rule on every restriction. The sign
chains in a combined probe cost $Pk^{a_0}$ queries.
\end{lemma}

\begin{proof}
Each read has the required totals by telescoping and satisfies every
row by the maximum in that row. Thus the program is feasible and
contains the convex hull of the reads. Positive edge costs bound
every flow on a cost sublevel set, so the minimum is attained.
Adding a reading can only raise the right sides. In particular a zero
read forces score zero before normalization. At $R>0$ separate the
compact hull from the open norm ball of radius $R$ by a nonzero
linear functional. Orient it toward the hull and divide by its dual
norm. Its supremum on the open ball is $R$, so its value on every
read is at least $R$. This gives the asserted common field.

In any flow the sum of the absolute divergences on real vertices is
at most twice the total flow, by counting its endpoints. Consequently
\[
             \|v\|_1\le 2r_{\min}^{-1}\mathcal W(v)
                        =2k^{B-20}R.
\]
Fix $S\subseteq I$. At a reading for which $S$ is a union of blocks,
sum just the increments for blocks in $S$. Deleting preceding blocks
outside $S$ weakly increases each of these increments by diminishing
returns, and the new sum telescopes to $f_I(S)$. Hence $g(S)\le f_I(S)$
for that reading. If $S$ is a final union this applies to every read,
so the row in~\eqref{eq:cuts-lp} proves $v(S)\le f_I(S)$.
Otherwise consider the first merge whose result meets both $S$ and
$I\setminus S$. Just before it, $S$ was a union separating the pair.
For the list $\mathcal G_{\rm then}$ and score $R_{\rm then}$ just
before that merge, the preceding bound and~\eqref{eq:cuts-merge} give
\[
 f_I(S)\ge\max_{g\in\mathcal G_{\rm then}}g(S)
         > M R_{\rm then}\ge M R.
\]
For $R>0$ this exceeds $\|v\|_1$. At zero the flow bound forces
$v=0$, all totals vanish, each split set has strictly positive value,
and every final union has nonnegative value by its row. This proves
feasibility also at zero, without a strict comparison between two
multiples of zero. The argument applies unchanged at a failed scan
or cube check. For any field $u$ of dual norm at most $a$ it gives
$|v\cdot u|\le aR$, also by summing flow times field differences.

\paragraph{Keeping the optimizer under restriction.}
On a piece $A$ in outside context $Q'$ let
$h'(S)=f(Q'\cup S)-f(Q')$ for $S\subseteq A$ and put
$r(S)=h'(S)-v(S)$. Keep exactly the original entries of $v$ on $A$.
For the fixed inherited order take greedy increments of
\[
 r_-(S)+r_+(S)-r_*,\qquad
 r_-(S)=\min_{D\subseteq S}r(D),\quad
 r_+(S)=\min_{S\subseteq D\subseteq A}r(D),\quad
 r_*=\min_{D\subseteq A}r(D),
\]
and add back $v|_A$. Each minimum function is submodular since
intersection and union of two optimizers are feasible for the
intersection and union of the constraints. Uncrossing $S$ with a
global minimizer gives $r(S)+r_*\ge r_-(S)+r_+(S)$. The displayed
sum less $r_*$ is normalized and agrees with $r$ on $A$. Its greedy
vector is therefore a base of $r$ by the same prefix argument.
At the reference on $I$, $r\ge0$ and both ends minimize it, so
both minimum functions vanish identically and the output is $v|_I$.

For precision about monotonicity, each increment of a minimum is
the change in optimum when a single label passes from forbidden to
free, or from free to required. Regard the other labels as forbidden,
free or required, in that increasing order, including outside labels.
Compare a lower and an upper choice of these statuses. Intersect an
optimizer after the change in the lower problem with one before the
change in the upper problem, and take their union. The intersection
is feasible before the change below, the union after it above.
Submodularity gives that the lower increment is at least the upper
one. Context-dependent additive constants cancel. This argument uses
one function with the same modular subtraction throughout, since
restricting it subtracts exactly $v(S)$ in the new minor. Restoring
$v_i$ preserves the comparison. In particular a split with the other
piece absent weakly increases entries on the first piece, and with
the first present weakly decreases entries on the second. If a piece
$A$ splits into $A_1,A_2$ in that order, the increase on $A_1$ is
$h'(A_1)$ minus its old base sum, at most
$h'(A_1)+h'(A_2)-h'(A)$ by feasibility on $A_2$. The decrease on
$A_2$ is equal to the increase. Along nested contexts the absolute
changes telescope coordinatewise. Thus the modular choice preserves
both the width bound and the chain variation.

For either minimum chain the least optimizers nest, by intersecting
and uniting optimizers at two ordered constraints and using leastness.
Compute the ends and bisect the prefix indices, rounding down.
Copy a common endpoint optimizer when the two coincide.
At a midpoint with unequal endpoint optimizers fix
the lower optimizer in and the complement of the upper optimizer out,
then impose the midpoint constraint and solve on the remaining free
difference. Query the resulting value and recurse on the two
intervals until adjacent. Use the fixed set directly when no free
label remains. Abort the probe on inconsistent constraints, failure
of nesting or exhaustion of the prescribed work budget. With correct
least optimizers the midpoint least optimizer survives the restriction,
and the two child differences are disjoint.
At each depth their sizes over disjoint pieces sum to at most $k$,
so their $a_0$ powers sum to at most $k^{a_0}$ since $a_0\ge1$.
There are $O(k)$ nodes and logarithmically many depths. The input
solver on $j$ free labels costs $P(1+j^{a_0})$ queries for a least
minimizer, including amplification as in Lemma~\ref{lem:p2-sign-solve}.
Indeed one breaks ties by an infinitesimal positive cardinality
perturbation, since the intersection of minimizers is a minimizer.
For failure budget $n^{-c'}$ per call, take
$\lceil c'\log n/\log 3\rceil$ independent trials of success at
least $2/3$ each, read their outputs and minimize first by value
then by size. The probability of missing the least minimizer is at
most $n^{-c'}$ conditionally at each start. Choose $c'$ above the
polynomial call count exponent plus the desired failure exponent.
The combined probe therefore costs $Pk^{a_0}$ queries. The score
itself uses none of these solves.
\end{proof}

\subsection{Depth, separation and finite precision}

The cutting law is fixed for the duration of a test. We allow a
nonsingular Gaussian translated by an independent linear image of
Laplace variables. This includes the law used for adaptive orders in
Section~\ref{sec:p2-tournament}. We need a depth guarantee for the
actual translated law, including when its mass in $K$ is very small.

\begin{lemma}[Separated deep points]\label{lem:p2-cuts-depth}
Let $\mathsf P$ be the law of $a+Z_\Sigma+LY$, where $Z_\Sigma$ is
centered Gaussian with positive definite covariance $\Sigma$ and
$Y$ has independent coordinates of density $e^{-|t'|}/2$, independent
of $Z_\Sigma$. Allow zero Laplace coordinates. Assume their number,
$\|a\|_2,\|L\|_{\op},\|\Sigma\|_{\op},\|\Sigma^{-1}\|_{\op}$ and
$U_{\mathrm{box}}$ are polynomially bounded, with the public data
given to polynomial-bit precision. Write $\mathsf P_K$ for the
conditional law on $K$. Depth at $y$ is the infimum of
$\mathsf P_K(H')$ over closed halfspaces $H'$ containing $y$.

Fix the metric and ridge floors first. From the resulting density
bounds one can choose a strip exponent $D_1$, and then $B_M\ge10B$,
so that at every reading a polynomial-bit point $y\in K$ can be
found with depth at least $0.09$ and
\[
             |y_i-y_j|\ge\theta_M/(2M)
\]
for every distinct pair of current representatives in one atom.
Each rounded cut retains at most $0.92$ of the preceding mass.
\end{lemma}

\begin{proof}
We give the measure argument first and then a finite search. Throughout,
the box, law and dimension bounds are fixed before the choice of $M$.

\paragraph{Integration and the centroid.}
Here is the one-coordinate proof of Pr\'ekopa's integration property.
A nonnegative function is log-concave if its value at each convex
combination dominates the corresponding weighted geometric mean.
Let $f_1,f_2$ be two one-dimensional slices of a jointly log-concave
function, with finite positive integrals $A_1,A_2$. Zero integral
on either side makes the assertion immediate. Write $x_i(t')$ for
the quantile of $f_i/A_i$ at $0<t'<1$. On the interiors of their
support intervals the densities are positive and continuous, so
$x_i'=A_i/f_i(x_i)$. For $0<r<1$ let $f_r^*$ be the slice at the
interpolated parameters and $x=(1-r)x_1+rx_2$. Log-concavity and
the inequality of arithmetic and geometric means give
\[
 \begin{aligned}
 f_r^*(x)x'
 &\ge f_1(x_1)^{1-r}f_2(x_2)^r
      \left((1-r)\frac{A_1}{f_1(x_1)}
                      +r\frac{A_2}{f_2(x_2)}\right)\\
 &\ge A_1^{1-r}A_2^r.
 \end{aligned}
\]
Integrating along the increasing $x$, first on compact subintervals
and then up to both ends, proves $\int f_r^*\ge A_1^{1-r}A_2^r$.
Iterate to integrate any number of coordinates. Multiplication by
the indicator of a convex set preserves log-concavity.

Write $\phi_\Sigma$ for the centered Gaussian density and $l_Y$ for
the product Laplace density. The integrand
$\phi_\Sigma(z-a-Ly')l_Y(y')$ is jointly log-concave, so its integral
$p(z)$ and the restricted density on $K$ are log-concave. Rotate
coordinates and integrate to obtain the same property for any
one-dimensional projection onto a unit vector. Its left and right
tails are log-concave functions of the threshold by adjoining the
corresponding halfspace constraint before integration. For either
tail $S$ of a projected variable $X'$, the variable $S(X')$ is
uniform on $[0,1]$ by continuity of its distribution. Hence
\[
 \log S(\E X')\ge \E\log S(X')=\int_0^1\log t'\,dt'=-1.
\]
This proves Gr\"unbaum's depth bound $1/e$ at the centroid
$c=\E_{\mathsf P_K}z$, which belongs to $K$ by convexity.

\paragraph{Uniform density bounds.}
Let $r_Y$ be the dimension of $Y$. On $K_0$ restrict the integral
for $p$ to $[-1,1]^{r_Y}$, of probability $(1-e^{-1})^{r_Y}$.
There $\|z-a-Ly'\|_2$ is at most
$H_0'=\sqrt m U_{\mathrm{box}}+\|a\|_2+\sqrt{r_Y}\|L\|_{\op}$.
It follows that
\[
 p(z)\ge (1-e^{-1})^{r_Y}(2\pi)^{-m/2}(\det\Sigma)^{-1/2}
       \exp\bigl(-\|\Sigma^{-1}\|_{\op}(H_0')^2/2\bigr)
       \ge e^{-Q_1(n)}
\]
for a fixed polynomial $Q_1$. Indeed the absolute log determinant is
bounded by $m$ times the largest absolute log eigenvalue.
Uniformly on all of $\R^m$, both $\phi_\Sigma$ and its gradient
have norm at most $e^{Q_2(n)}$ for a polynomial $Q_2$. For the
gradient use $\nabla\phi_\Sigma(x')=-\Sigma^{-1}x'\phi_\Sigma(x')$
and $t'e^{-(t')^2/2}\le1$ for $t'\ge0$ in whitened coordinates.
This also justifies differentiation under the integral.

Choose a polynomial $H_Y$ large enough that
$r_Y e^{-H_Y+Q_2(n)}\le e^{-Q_1(n)}/2$. The left side bounds the
absolute integral of the gradient omitted on
$\|y'\|_\infty>H_Y$ by the union bound. On the rest the Gaussian
log gradient is at most
\[
 G_0=\|\Sigma^{-1}\|_{\op}
       \bigl(\sqrt m U_{\mathrm{box}}+\|a\|_2+
                  \|L\|_{\op}\sqrt{r_Y}H_Y\bigr).
\]
Consequently $\|\nabla p(z)\|_2\le G_0p(z)+e^{-Q_1(n)}/2$.
Dividing now gives a uniform log-gradient bound $G_0+1$ on the
whole box.

\paragraph{Contraction and strips.}
Set $D_{\log}=2\sqrt m U_{\mathrm{box}}(G_0+1)$ and choose a dyadic
$\lambda$ between $1/[200(2m+D_{\log}+1)]$ and twice this value.
For $z_*\in K$ and $0\le r\le\lambda$ the map
$z\mapsto(1-r)z+rz_*$ takes $K$ into itself. Its Jacobian times
the density ratio is at least
\[
 (1-\lambda)^m e^{-\lambda D_{\log}}
 \ge \exp\bigl(-\lambda(2m+D_{\log})\bigr)\ge0.9
\]
by $\log(1-\lambda)\ge-2\lambda$. Thus the image of any measurable
subset has at least $0.9$ times its conditional mass. For
$z\sim\mathsf P_K$ put $y_*=(1-\lambda)c+\lambda z$. In every
direction the halfspace through $y_*$ contains the contraction
toward $z$ of the parallel halfspace through $c$ intersected with
$K$. Every such $y_*$ has depth at least $0.9/e$.

Fix a remaining intra-atom difference $\ell(z)=z_i-z_j$.
The scan gives $\max_K|\ell|>\theta_M$, also true on the initial
box. The coincidence in the random coordinate is
$\alpha=-(1-\lambda)\ell(c)/\lambda$. There is a point $p_*\in K$
with $|\ell(p_*)-\alpha|\ge\theta_M/2$. Otherwise applying the
strict opposite inequality at $c$ gives
$|\ell(c)|<\lambda\theta_M/2$, hence
$|\alpha|<(1-\lambda)\theta_M/2$, forcing $|\ell|<\theta_M$
throughout $K$.

Contract the strip $|\ell(z)-\alpha|\le\theta_M/k^{D_1}$ in $K$
toward $p_*$ at fractions $8j/k^{D_1}$ for integers $j\ge0$ up
to fraction $\lambda$. The projected intervals have radii at most
$\theta_M/k^{D_1}$ and successive centers are separated by at least
$4\theta_M/k^{D_1}$. The images are disjoint, so the original strip
has probability at most
\[
 \frac{1}{0.9(1+\lfloor\lambda k^{D_1}/8\rfloor)}<k^{-4}
\]
upon choosing $D_1$ sufficiently large, since $\lambda$ has an
inverse-polynomial lower bound independent of $M$. Now choose
$B_M\ge10B$ large enough that $\lambda M>10k^{D_1+2}$.
The union bound over at most $k^2$ strips leaves a choice with
$|\ell(y_*)|=\lambda|\ell(z)-\alpha|>2\theta_M/M$ for all required
pairs. No comparison between atoms enters this argument.

\paragraph{A finite depth test.}
The cube check provides a Euclidean ball of radius $\epsilon_M$
inside $K$. For any unit direction $u$, the density of $u\cdot z$
under $\mathsf P_K$ is at most
$H_{\rm pr}=1/(0.9\lambda\epsilon_M)$. To see this, take a section
perpendicular to $u$ at height $t'$. One of the two endpoints of
the ball diameter parallel to $u$ has height at distance at least
$\epsilon_M$ from $t'$. Contract the section toward that endpoint
at fractions $r\in[0,\lambda]$. The height changes at speed at least
$\epsilon_M$ and the section area scales by $(1-r)^{m-1}$.
The density times this latter factor is at least $0.9$ times the
original density. Integration over the distinct heights gives at
least $0.9\lambda\epsilon_M$ times the original normalized section
integral, and at most one. This proves the bound, including in
dimension one with counting measure on a point.

Choose a dyadic $\tau>0$ with
$\tau<\min\{\theta_M/(100M),1/(1000H_{\rm pr})\}$, within a
factor two of this upper bound. An interior grid point within
$\tau$ of $y_*$ exists. Indeed move $y_*$ toward the checked cube
center by a dyadic fraction between
$\tau/[8(1+\sqrt m U_{\mathrm{box}})]$ and twice that amount.
This moves it by at most $\tau/2$ and places a cube of the same
fraction of the original half-side around the result in $K$.
Take a dyadic grid with spacing below this new half-side and below
$\tau/(2\sqrt m)$. Rounding to that grid preserves membership and
gives the stated distance. Every tail probability through the point
changes by at most $H_{\rm pr}\tau$, and each gap by at most $2\tau$.

Enumerate grid points in $K$ satisfying the required gap test.
For the directions use a Euclidean net of the unit sphere of radius
$\xi'=\tau/[4(1+\sqrt m U_{\mathrm{box}})]$. Round coordinates of
unit vectors at mesh at most $\xi'/(2\sqrt m)$ and normalize the
nonzero results. The triangle inequality bounds the normalization
error by the initial rounding error, so enumeration in $[-2,2]^m$
suffices. The raw rational directions give the same halfspaces.
Changing direction by $\xi'$ changes a signed projection relative
to a proposed point by at most $2\sqrt m U_{\mathrm{box}}\xi'$.
The two halfspaces differ only in a strip of twice this width, of
probability at most $H_{\rm pr}\tau$. Estimate each net halfspace
probability to absolute error $0.005$ and accept the first point
whose estimates are all at least $0.12$. The grid point just proved
to exist passes, and any accepted point has depth greater than
$0.09$. This search needs no exact centroid.

\paragraph{Integration and arithmetic.}
For the conditional probabilities we have the absolute lower bound
\[
 \mathsf P(K)\ge e^{-Q_1(n)}
       (2\epsilon_M/\sqrt m)^m\ge 2^{-\poly(n)}.
\]
Indeed the ball contains a cube of half-side $\epsilon_M/\sqrt m$.
Fix a dyadic lower bound $p_{\min}$ of this order. For desired
conditional error $0<\delta<1/2$ compute numerator and denominator
to absolute error at most $\delta p_{\min}/8$. Since the numerator
is at most the denominator, division then costs less than $\delta$.
For bounded signed integrands divide the absolute tolerance also by
one plus the integrand bound.

Here are explicit precision rules for these integrals. Enlarge the
Laplace cutoff until $r_Y e^{-H_Y}<\delta p_{\min}/32$ for probability
integrals. Integrate the joint density over the resulting product
box in dimension $m+r_Y$. A grid cell of side $h'$ touching a
boundary hyperplane is within $\sqrt{m+r_Y}\,h'$ of it. In a box
of side at most $2H'$ with $H'\ge1$ in dimension $j'$, the volume
of a strip of half-width $a'$ is at most
$2a'\sqrt{j'}(2H')^{j'-1}$ by slicing along a largest coordinate
of the unit normal. There are at most $T+O(m+r_Y+1)$ faces and
test planes, including coordinate planes for the Laplace factors.
Multiply the summed strip volume by a supremum bound for the joint
density. On the other cells the error is bounded by the box volume
times $\sqrt{m+r_Y}\,h'$ times a gradient bound. Both bounds on the
integrand are at most $2^{\poly(n)}$ by the Gaussian estimates and
the product formula. Thus choose $h'=2^{-\poly(n)}$ by halving
until each error is below $\delta p_{\min}/64$. Shorten the last
cell in each coordinate. Evaluate the density at cell centers to
error below $\delta p_{\min}/[64(1+\mathcal V)]$, where $\mathcal V$
is the box volume. Common normalization constants cancel in ratios.
For an exponential with argument $t'$ divide by $2^j$ until
$|t'|/2^j\le1/2$, use the power series through degree $l$ with
tail at most $2^{-l}$, and square $j$ times. The arguments are
polynomially bounded, so $2^j$ and the log of the error amplification
are polynomially bounded. Increasing $l$ and the working bit precision
by these bounds suffices. Rational determinants and bisection for
square roots give the remaining factors. For conditional first moments
of latent standard normals one can instead integrate in the original
independent coordinates, pulling each halfspace back linearly.
Truncate also the normal coordinates, using
$\E[|Z_1|\1_{\{|Z_1|>a'\}}]=\sqrt{2/\pi}e^{-(a')^2/2}$
for a standard normal $Z_1$ and independence for the other tails.
A polynomial cutoff suffices, and the bounded integrand rule above
then applies. These computations use public data only.

Use fixed rational grids throughout. For rational step parameters one
may take $B_M$ a sufficiently large integer multiple of the numerator
of $C$ in lowest terms, so $M$ is integral. Round positive metric
edges up on a dyadic mesh below $r_{\min}n^{-c'}$ before closure,
preserving zeros. Every path cost then increases by a factor at most
$1+n^{-c'}$. Take $c'$ larger than the fixed precision losses.
Round box radii outward and upper bounds upward with the same relative
accuracy, using the resulting public values throughout the test.
The powers displayed for these data specify the nominal choices.
For a nonzero read use a dyadic mesh strictly below
$\min(1,\epsilon_M/U_{\mathrm{box}})/(400m)$ and round each
normalized entry to the nearest grid point. Thus
\[
 \|\widehat g-g/\|g\|_1\|_1
       <\epsilon_M/(200U_{\mathrm{box}}).
\]
The normal stays nonzero and the error in a normalized inequality
between any two box points is below $\epsilon_M/100$. The rounded
plane passes through the accepted point. Its opposite halfspace has
conditional mass at least $0.09$ and the plane has zero mass.
The retained fraction is therefore at most $0.91\le0.92$.

Finally, after the maximizing read in each row is chosen, the right
sides of~\eqref{eq:cuts-lp} are linear in the readings. There are
only polynomially many variables using flows. Eliminate the real
divergences or impose them as equalities. Nonnegative flows give a
pointed feasible polyhedron, and the optimal face is bounded.
Enumerate independent tight rows defining vertices and compare
feasibility and cost, taking the first optimum. Determinants of
polynomial order in public polynomial-bit coefficients have polynomial
bit length after clearing denominators. Hence the selected vector
and score are linear forms with polynomial-bit coefficients on
each branch. Compute $\|g\|_1$ by signs, then compare each entry to
public grid multiples of this positive form for normalization.
Merge tests, candidate comparisons and the modular subtractions
likewise need only homogeneous linear signs. The new cut stores
only a grid normal and a grid point. Consequently the number of
iterations does not increase the precision needed for the next
normal. This establishes the finite construction.
\end{proof}

\subsection{A conditional lower bound on the remaining mass}

We now fix the readings, including their order and stopping reason.
The random variables in the comparison below are fresh. In particular
a single field separates all the readings, even when the comparison
law is chosen after the test.

\paragraph{Nonimprovement and assembly.}
Let $U$ be the incumbent value, at most both endpoint values
$f(Q),f(Q\cup J)$. A slab is nonimproving if
$f(Q\cup S)\ge U$ for all $S\subseteq J$. Use the original allowance
\[
 A_s=f(Q)+f(Q\cup J)-2U,\qquad
 A_s^\circ=A_s+2\lceil\log_2(2n)\rceil L_s ,
\]
where $L_s$ bounds the maximum symmetric width of the slab quotient
on unions of atoms, on the valid calibration event. Here the subscript
$s$ in the allowance indexes the slab. The symmetric width at a union
$D'$ is $h(D')+h(J\setminus D')-h(J)$.
For selections $S_I\subseteq I$, the assembly inequality in
Section~\ref{sec:zhu-imports} (Zhu~\cite{Zhu26}) gives
\[
 0\le h\left(\bigcup_I S_I\right)-\sum_I f_I(S_I)
       \le \lceil\log_2(2n)\rceil L_s.
\]
Indeed we use one slab minor, its fixed ordered atoms and exactly the
preceding whole atoms as contexts. To see the width accounting,
bisect consecutive atom lists recursively until singletons. At a
split into consecutive sides $A_1,A_2$ with preceding atoms $D'$,
write $h_{D'}(S)=h(D'\cup S)-h(D')$ and let $S_i$ be the selection
on $A_i$. The error from concatenating the child values is
\[
 h_{D'\cup S_1}(S_2)-h_{D'\cup A_1}(S_2)
 \ \in\
 [0,h_{D'}(A_1)+h_{D'}(A_2)-h_{D'}(A_1\cup A_2)].
\]
The lower bound follows from diminishing returns. For the upper
bound remove $S_1$ from the first context, then enlarge $S_2$ to
$A_2$, which only increases the difference by diminishing returns.
At one depth concatenate the right sides into a union $D''$.
The sum of the right-side marginals with the left sides absent is
at most $h(D'')$, by discarding earlier left sides. Their sum with
the left sides present is at least $h(J)-h(J\setminus D'')$, by
adding all remaining labels outside $D''$ to the contexts. Thus the
errors sum to at most $L_s$ at that depth, proving the estimate.

For each reading put $a_I=-\min_j f_I(S_j)$, including $j=0$, and
$t_I=f_I(I)$. The first auxiliary candidate and assembly give
$\sum_I a_I\le f(Q)-U+\lceil\log_2(2n)\rceil L_s$.
The second gives the same bound on $\sum_I(-t_I)_+$, where
$x'_+=\max(x',0)$. Since $\sum_I t_I=f(Q\cup J)-f(Q)$,
\[
       \sum_I|t_I|=\sum_I t_I+2\sum_I(-t_I)_+\le A_s^\circ.
\]
These two estimates require only that the auxiliary candidates do
not beat $U$. On nonimprovements we can also select actual minimizers
in all atoms. The first bound then holds with $a_I=-\min f_I$.

\paragraph{The sign residual.}
For each $I$ let $\sigma_I$ be the sign base of $f_I$ in a fixed
order, given by the two minima in Lemma~\ref{lem:p2-cuts-lp} with
zero modular subtraction. Write $\sigma$ for their concatenation.
The increments of the subset minimum are nonpositive and sum to
$\min f_I$, and those of the superset minimum are nonnegative and
sum to $t_I-\min f_I$. Thus
$\|\sigma\|_1\le\sum_I(t_I-2\min f_I)\le A_s^\circ$.
Put $H_I(S)=f_I(S)-\sigma_I(S)$ and let $H$ be their direct sum.
Each $H_I$ is submodular, nonnegative and zero at both ends.

For a penalty $\Pi>0$ define the Hamming-penalized minor and its
direct sum by
\[
 H_{I,\Pi}(S)=\min_{D'\subseteq I}
             \bigl(H_I(D')+\Pi|S\triangle D'|\bigr),\qquad
 H_\Pi(S)=\sum_I H_{I,\Pi}(S\cap I).
\]
For a single coordinate the cost of disagreement on two bits has
values $0,1,1,0$ on $00,01,10,11$. The sum at the two incomparable
points dominates the sum at their meet and join. Thus the cost is
jointly submodular in the two copies of the label set, as is the
objective after adding $H_I(D')$. For two arguments take optimizers,
intersect and unite both pairs of sets, and bound the resulting two
objective values below by the minima at the intersection and union.
This is the submodular inequality for $H_{I,\Pi}$. It remains
nonnegative and zero at both ends. At an altered argument, meaning
$H_{I,\Pi}(S)<H_I(S)$, every optimizer changes at least one label,
so $H_{I,\Pi}(S)\ge\Pi$.

For a zero-ended function $H'$ write its Lov\'asz extension as
\[
 F_{H'}(z)=\int_{\R} H'(\{i:z_i\ge t'\})\,dt'.
\]
The integrand vanishes outside the range of coordinates. This
definition also permits choosing the penalized option separately
on each atom.

\paragraph{Thresholds.}
We use a positive lower bound $R_0$ on the terminal score and a
shift size $\eta$. The comparison requires $\eta R_0$ to dominate
$P A_s^\circ U_{\mathrm{box}}$ by a power of $k$. Here are the two
uses on positive common scale $\Theta$, with the reservation estimate
$A_s^\circ/\Theta\le Pk^{1+0.00001s-b}$ of
Lemma~\ref{lem:p2-birth-res}.
\begin{itemize}[leftmargin=*]
\item In moving tests take $\eta=k^{-5}$ and $U_{\mathrm{box}}=k^4$.
At the original high threshold $R_0/\Theta\ge k^{20}$ the left side
in scale units is at least $k^{15}$, whereas the cost is at most
$Pk^{5+0.00001s-b}$. Here $0\le b\le1$ up to constant factors
in the slab length.
\item For the low grouped range let $m_{\rm in}$ be the incoming
count exponent,
$1/3+0.01192s\le m_{\rm in}\le2/3-0.005s$, and put
$A=1+0.00002s-m_{\rm in}$ and $F=1+0.000033s-b$.
Use $T=\lceil k^{A+0.012s}\rceil$,
$\eta=k^{-1/3-0.003s}$ and
$U_{\mathrm{box}}=k^{b+4/3+0.001s}$. The floor
$R_0/\Theta\ge k^{F+b+5/3+0.005s}$ gives
$\eta R_0/\Theta\ge k^{F+b+4/3+0.002s}$.
The cost in scale units is at most $Pk^{F+b+4/3+0.001s}$,
leaving a strict power gap.
\end{itemize}
Both choices have $\eta c_{\rm full}\le U_{\mathrm{box}}/4$ for
large $n$. Lower ratios are accounted for separately by bounding
the signed pairing by the score times the dual norm of its field,
using the recorded minimizing prescription. In particular if
$R/\Theta<k^e$ and the dual norm is at most $a$, the normalized
charge is at most $ak^e$, or $ak^e/n$ when converting a birth-unit
field to probability units. Zero score gives zero charge. No mass
conclusion is needed for this estimate.

\begin{theorem}[High-score comparison]\label{thm:p2-cuts-mass}
Consider a nonimproving slab with the stated width bound. Suppose
the terminal score and shift satisfy
\[
 R\ge R_0>0,\qquad M^{-1}\le\eta\le1,\qquad
 \eta c_\star\le U_{\mathrm{box}}/4,\qquad
 \eta R_0\ge k^{c_0}P A_s^\circ U_{\mathrm{box}}
\]
for some fixed $c_0>0$. Let $Z$ be a standard Gaussian vector and
$z=z_0+VZ$ a comparison vector, possibly singular. Assume
$\Prb(z\in\frac12 K_0)\ge0.99$. Every point
\[
       z'=z_0+(100\log n)Vu,\qquad \|u\|_2\le1 ,
\]
including the center, must lie in $K_0$ and be constant on each
final block. Suppose throughout this deterministic set that
$F_H(z')\le\eta R_0/100$, or that the same bound holds for
$F_{H_\Pi}$ with $\Pi\ge M^{12}R_0$.

Then all $T$ cuts and the final cube check succeed. Let $w$ be the
common terminal dual field of Lemma~\ref{lem:p2-cuts-lp} and let $e'$
be any additional noise with
$\Prb(\|e'\|_\infty\le2k\epsilon_M)\ge0.99$. With probability
at least $0.97$ the entire cube of half-side $\epsilon_M$ centered
at $z-\eta w+e'$ lies in the returned region $K$.
For a target law $\mathsf Q$ put
$D'=\DKL(\mathcal L(z-\eta w+e')\,\|\,\mathsf Q)$, using natural
logarithms and writing $\mathcal L$ for distribution. Then
\begin{equation}\label{eq:cuts-mass}
 \mathsf Q(K)\ge\exp(-2D'-2).
\end{equation}
For $\mathsf Q=\mathsf P$ the same mass is at most $0.92^T$.
\end{theorem}

\begin{proof}
\emph{Slack from a greedy reading.}
Fix one read $g$ at $y$. Within one atom use $y_j$ for the
representative values in read order and $s_j=f_I(S_j)$ for the
prefix values, with $s_0=0$ and $s_l=t_I$. Put
$\Delta_j=y_j-y_{j+1}$ for $j<l$ and
$\omega=\theta_M/(2M)=M^{-4}/2$. Abel summation gives
\[
 g|_I\cdot y|_I=\sum_{j<l}\Delta_j s_j+y_l t_I,\qquad
 \sum_{j=1}^l|s_j-s_{j-1}|\le2\sum_{j<l}|s_j|+|t_I|.
\]
For $s_j\ge0$ we have $\Delta_j s_j\ge\omega|s_j|$.
For $s_j<0$ the deficit from this bound is at most
$(\Delta_j+\omega)a_I\le2\Delta_j a_I$. Since
$\sum_{j<l}\Delta_j\le2U_{\mathrm{box}}$, the loss is at most
$4U_{\mathrm{box}}a_I$ per atom. The endpoint costs at most
$(U_{\mathrm{box}}+\omega/2)|t_I|$ after using the second inequality.
This includes $l=1$. Summing and using the auxiliary estimates yields
\begin{equation}\label{eq:cuts-abel}
 g\cdot y\ge \tfrac14 M^{-4}\|g\|_1-O(PA_s^\circ U_{\mathrm{box}})
          \ge M^{-5}\|g\|_1-O(PA_s^\circ U_{\mathrm{box}}).
\end{equation}

\paragraph{Comparison on block unions.}
For a deterministic $z'$ as in the theorem write
$S(t')=\{i:z'_i\ge t'\}$. Its intersection with every atom is a
final union. Thus $g(S(t'))\le h_\oplus(S(t'))$ for every read,
even one made before several merges. Write $H'$ for the residual
used in the hypothesis. For each penalized atom mark the thresholds
where its value changes, and let $E'$ be their union. At a marked
threshold that atom pays at least $\Pi$. Nonnegativity gives
\[
 |E'|\le\sum_I|\{t':\text{the value in } I\text{ changes}\}|
 \le F_{H'}(z')/\Pi\le M^{-12},
\]
where $|\cdot|$ on thresholds denotes length. For the unpenalized
option $E'$ is empty. Off $E'$ we have
$(g-\sigma)(S(t'))\le H'(S(t'))$. On $E'$ the absolute read sum
is at most $\|g\|_1$. The vector $g-\sigma$ has zero total on
every atom, so integration on $[-U_{\mathrm{box}},U_{\mathrm{box}}]$
gives its exact pairing, with no lower endpoint term. Restoring the
sign contribution gives
\[
 \begin{aligned}
 g\cdot z'
 &\le F_{H'}(z')+|E'|(\|g\|_1+\|\sigma\|_1)
                       +U_{\mathrm{box}}\|\sigma\|_1\\
 &\le \eta R_0/80+M^{-12}\|g\|_1.
 \end{aligned}
\]
Indeed the terms containing $\|\sigma\|_1$ are at most
$\eta R_0/400$ for large $n$ by the power gap. Also, on any set
splitting a final block, the first-split proof gives
$H_I(S)>MR-\|\sigma\|_1$. A changed value pays $\Pi$ instead.
In either case the residual there is at least $MR_0/2$.

The rest of the proof uses only the weaker recorded inequalities
\begin{equation}\label{eq:cuts-linear}
 g\cdot z'\le\eta R_0/80+2M^{-10}\|g\|_1
                  \qquad(g\in\mathcal G).
\end{equation}
In particular one may test these linear forms directly in grouped
recovery. For each nonzero $g$ maximize $g\cdot z'$ over a finite
net in the parameter ball. In dimension $j>0$ take a dyadic mesh
$h'$ with $100\log n\,\|V\|_{\op}\sqrt j\,h'<M^{-11}/2$.
Rounding toward zero preserves membership in the ball and moves
the image by less than $M^{-11}/2$. Include the center also in
dimension zero. Round the public image points to sup error below
$M^{-11}/2$. The maximum changes by at most $M^{-11}\|g\|_1$.
Use the public dyadic choice of $\eta$ rounded down to relative
error below $n^{-2}$ throughout this test and its comparison,
which preserves the strict power gaps. Compare the value with
$\eta R_0/80+M^{-10}\|g\|_1$ by homogeneous signs using the recorded
threshold. A passing test implies~\eqref{eq:cuts-linear}.
A failure supplies a point of the exact ball exceeding the stronger
bound just proved, since $M^{-10}-M^{-11}>M^{-12}$.

\paragraph{From deterministic inequalities to a surviving cube.}
For a fixed read the maximum of $g\cdot z'$ on the deterministic
set is $g\cdot z_0+(100\log n)\|V\T g\|_2$. If $V\T g=0$ the
random form equals its center. Otherwise the excess over the center
divided by $\|V\T g\|_2$ is standard normal. Its upper tail at
$100\log n$ is at most $\exp(-(100\log n)^2/2)$ by the Gaussian
exponential moment. Union bounding over at most $T$ forms costs
less than $0.01$. Together with the half-box event this gives
probability at least $0.98$ that $z\in\frac12 K_0$ and that
every read satisfies~\eqref{eq:cuts-linear} at $z$.

Work on this event and put $\tilde z=z-\eta w$. The common field
gives $g\cdot w\ge R$, with the terminal $R$ in every inequality.
By~\eqref{eq:cuts-abel} and~\eqref{eq:cuts-linear},
\[
 \begin{aligned}
 g\cdot(y-\tilde z)
 &\ge \eta R-\eta R_0/80-O(PA_s^\circ U_{\mathrm{box}})
                +(M^{-5}-2M^{-10})\|g\|_1\\
 &\ge \eta R/2+M^{-5}\|g\|_1/2.
 \end{aligned}
\]
The dummy constraints put $\tilde z$ inside $\frac34 K_0$.
A perturbation of sup norm at most $(2k+1)\epsilon_M$ preserves
box membership and costs at most $(2k+1)\epsilon_M\|g\|_1$ in
each inequality. Normal rounding costs less than
$\epsilon_M\|g\|_1/100$ in the same units. Their sum is less than
$M^{-5}\|g\|_1/4$ since $M\ge k^{10B}$. Thus all these points
belong to every rounded halfspace. In particular the cube check
could not have failed, even immediately after the final cut.

Suppose instead that a merge failed. At termination its witness
$S$ satisfies $g(S)\le MR$ for every reading, and the proposed
representatives $i,j$ satisfy $|z_i'-z_j'|\le\theta_M$ for every
$z'\in K$. Consider also
\[
                 \tilde z+\frac{\eta}{4M}\1_S.
\]
This is still in the box since $\eta/(4M)<U_{\mathrm{box}}/4$.
The additional cost is at most $\eta R/4$ in each unrounded
inequality. The same uniform rounding estimate applies at the
new point, so it too belongs to $K$. Since $S$ separates $i,j$,
the absolute gap there is at least
$\eta/(4M)-\theta_M>\theta_M$ by $\eta\ge M^{-1}$ and $M>8$.
This contradicts the scan. Positive terminal score also excludes
the zero stop. The event just used has positive probability for
the fixed transcript, ruling out every early exit. Intersecting it
with the noise event leaves probability at least $0.97$, without
any independence requirement. The perturbation bound already
includes the extra $\epsilon_M$ for the entire cube about the noisy
point.

\paragraph{Entropy comparison.}
Let $p'$ be the probability that the noisy point is in $K$ and
$q'=\mathsf Q(K)$. If $D'$ is infinite the lower bound is trivial.
Otherwise project onto membership in $K$. Jensen's inequality for
$r\log r$ applied to the density ratio on $K$ and its complement
gives, with endpoint values by continuity,
\[
 D'\ge p'\log\frac{p'}{q'}+
       (1-p')\log\frac{1-p'}{1-q'}
 \ge p'\log(1/q')-\log 2
 \ge \tfrac12\log(1/q')-1.
\]
This proves~\eqref{eq:cuts-mass}. For the cutting law, multiply
the conditional bounds of Lemma~\ref{lem:p2-cuts-depth} over the
$T$ cuts, starting with box mass at most one. Hence
$\exp(-2D'-2)\le0.92^T$, or
$2D'+2\ge T\log(1/0.92)$. A different target law retains the
lower bound without this last upper bound.
\end{proof}

\section{Exposure Classification, Adaptive Laplace Learning, and Tuple Contraction}
\label{sec:learning}

An original positive rank serves two purposes. A miss must supply a base
in the original prefix context, even on a table on which that prefix
can be improved. A high threshold must give a lower bound on measured
widths or on the slack of an available reference order. We call the
latter bound \emph{pressure}. The algorithm fixes its bases at birth.
The proof of pressure may choose a comparison separately at each live
check. Our main difficulty is that the comparison can depend on the
entire transcript, including the examples used to choose the bases.

\subsection{Exposure classification and original-domain sampling}
\label{sec:p2-exposures}

We recall the parameters from Table~\ref{tab:p2-params} used in the score tests.
\[
\begin{gathered}
 0<s=a_0-5/3\le 999997/3000000,\qquad \delta_0=0.997s,\qquad
 C=3+0.01527s+\delta_0,\qquad k=n^{1/C},\\
 f_0=1/3+0.012s,\qquad x=1+0.0000066s,\qquad
 t=10^{-13}s,\quad \rho=k^t,\quad \xi=\rho^{-1},\quad D=k^{x+10t}/n.
\end{gathered}
\]
All counts are rounded up unless specified otherwise. A mesh bound is
an upper bound on the step. Insert all specified ends and transition
points, shortening the adjacent steps. Write $P$ for variable fixed
polylogarithmic factors and $L$ for $n^{o(1)}$. All power savings are
for fixed $s$. We work at one depth and length band, on disjoint slabs
$\sigma$ with at most $\lfloor k\rfloor$ labels each and length $v$
in probability units, $nv\asymp k^b$, $0\le b\le1$. Use fixed public
orders for all ties, and put $r_+=\max(r,0)$ for real $r$.
An improvement is a subset of the slab which,
adjoined to its full preceding birth prefix, beats the specified incumbent.

For the ordinary birth and live laws $\mu_0,\mu$, put
$p^0=n\mu_0[X]$, $d^0_{il}=n\mu_0[X_i\ne X_l]$ and
$p^\mu=\mu[X]$, $d^\mu_{il}=\mu[X_i\ne X_l]$. For the decreasing
retention flag $G$ put $\omega=\Prb(G)\ge1-D$,
$a=np^G=n\E[X\mid G]$, $d^G_{il}=\Prb(X_i\ne X_l\mid G)$ and
$g^{\mathrm{joint}}_{il}=\omega d^G_{il}$. Write
$d=d^0_{il}$ and $\widehat d=n d^G_{il}$ on a pair, including pairs
with the fixed bits $X_\bot=0,X_\top=1$. Scalar coordinates on a slab
are in birth units relative to its midpoint unless a common origin is
specified. In particular a change of $p^\mu$ by $D$ costs $nD$.
The ordinary watch and the retained cover $\mathcal C$ of
Lemma~\ref{lem:p2-centers} give
\begin{equation}\label{eq:learning-distance}
 \widehat d\le Pd,\qquad d\le P(\widehat d+nD),\qquad
 d\le P\widehat d\quad\text{off }\mathcal C.
\end{equation}
Indeed $n d^\mu_{il}\asymp d$ up to the watch factors, and
$n d^\mu_{il}=\omega\widehat d+n\Prb(G^c,X_i\ne X_l)$.
The cover includes an endpoint of every pair losing half its birth
mass, with real endpoints used against fixed bits. Keep permanent birth
labels even when live positions coincide.

\paragraph{The score and the prescription on a miss.}
A rank $h$ with thinning exponent $0\le j\le1$ has sample exponent
$u=h-j$. Put $\delta=0.000002s$ and $H_s=2+0.015245s+\delta_0$.
We treat both positive descents of Lemma~\ref{lem:p2-ranks}, from
$H_s-1+j$ conditionally and from $C-1+5t$ at $j=1$ unconditionally,
down to $u=f_0$. The stationary estimates and moving discards
apply throughout. We use moving comparisons for the tournament
and tuple tests only when $h+b\le2+0.00003s$ and $u\le1+0.00001s$.
The change of score at $h=2+0.0008s$ is specified in
Lemma~\ref{lem:p2-prelim-pass}.
Write $U=0.70055$ for the tournament endpoint and $U_{\rm inc}$ for
the incumbent value. The full metric has real edges
$\min(d,k^{b+1+0.00002s})$ and distance $k^{b+1+0.00002s}$ to a zero
dummy in each original atom. For a price vector $g'$ on free labels
write $\mathcal W_{\rm full}(g')$ for the sum of the transports
$\mathcal W_{\bar d}(\tilde g')$ in these metrics, balancing at the
dummy separately in each atom and taking shortest paths. A transport
potential is zero at its dummy. A flow can always be taken directly
from sources to sinks by shortcutting paths. Throughout, the score is
the minimum of the applicable full costs, including the undeleted
birth-order cost. For a cut test include its final linear-program
value. Include the original grouped test of Section~\ref{sec:closing}
where required, with its own cap. The training grid below needs only
the exposed tests. All evaluations use the entire original list
before any priority restriction. Freeze the actual minimizing order
and its deleted-coordinate prescription, including all tie choices,
even at score zero. Unless the pass-all rule applies, zero is a rank
nonhit since it cannot strictly exceed a nonnegative threshold.
The two sets of missed training indices below concern only weight
updates.

Here are the details for an iteration deleting a temporary set $Z_0$.
For free set $Y$ and deleted set $T'$ write $F_Y(T')$ for the minor
in the specified prefix, with its initial constant removed, and
$m_Y=\min_{T'\subseteq Z_0}F_Y(T')$. Let $F$ denote the set of free
labels. Take greedy increments of $m_Y$ on $F$ in decreasing birth
order, obtaining $g'$. On $Z_0$ add the greedy increments in fixed
order of the two functions
\[
 S\longmapsto\min_{T'\subseteq S}F_\emptyset(T'),\qquad
 S\longmapsto\min_{T'\supseteq S}F_F(T').
\]
Use $\mathcal W_{\rm full}(g')$ for the score, even when a different
metric chooses the deletions. These three functions are submodular
by intersection and union of optimizers. For a fixed $Y$ the two
restricted minima at $S$ sum to at most $F_Y(S)+m_Y$ by uncrossing
$S$ with a minimizer. The subset minimum minus $m_Y$ is nondecreasing
in $Y$, and the superset minimum minus $m_Y$ is nonincreasing.
For the first assertion intersect an unrestricted optimizer at the
smaller context with a restricted optimizer at the larger one,
using their union at the larger context. For the second interchange
the restrictions. Thus the deleted coordinates on $S$ sum to at most
$F_Y(S)-m_Y+m_\emptyset$, and the free coordinates on $Y$ sum to at
most $m_Y-m_\emptyset$. Equality holds on the whole set. This proves
base feasibility. Each marginal decreases when the outside context
increases by the same uncrossing with that context included.

In a lift apply this rule within each atom with the earlier atoms
present. To compare with the original vector, bisect the target atom
order, forcing the other half absent for the first half and present
for the second. Coordinates increase on the first half and decrease
on the second. Indeed the free context and the allowed lower and upper
sets for deleted labels in the other half move in the indicated
direction, so intersection gives the smaller-context optimizer
inequality for each marginal. The change in one-norm is twice the
change of the first total, at most twice the symmetric width of the
split by feasibility. At one depth the splits are contiguous in the
quotient order, so their widths sum to at most the original quotient
width $L_\sigma$ by diminishing returns applied to both orders.
The total change is at most $P L_\sigma$.

Read the projected prefix optima by solving at both ends, then
bisecting. The least optimizers grow by inclusion, since intersection
and union of two optimizers in nested contexts again optimize.
Fix their common bits at a midpoint and solve only on the difference.
These differences are disjoint per depth. The two restricted chains
have the same property by intersection and union with their nested
constraints. Thus the query cost, including the empty deletion, is
$P(k+|Z_0|^{a_0})$ by Lemmas~\ref{lem:p2-local-interface} and~\ref{lem:p2-sign-solve}.
Read the projected candidates and the union of atoms with negative
total in the actual prefix. Include them in subsequent incumbent
updates. On a nonimprovement write $A_\sigma$ for the sum of the two
endpoint excesses over the incumbent and put
$A_\sigma^\circ=A_\sigma+2\lceil\log_2(2n)\rceil L_\sigma$.
The absolute deleted mass is at most $A_\sigma$ by telescoping the
decreasing and increasing chains at the two ends. On the normalized
slab function $f_s$ with quotient base $y$, negative-total atom union
$N$, and initial outside value $F_-$, complementary feasibility and
the nonimprovement test on $N$ give
$y(N) \ge f_s(E) - f_s(E\setminus N) = f_s(N) - D_{f_s}(N) \ge U_{\rm inc} - F_- - L_\sigma$;
combining with the signed total $f_s(E)$ bounds $\|y\|_1 \le A_\sigma + 2L_\sigma \le A_\sigma^\circ$.
Integrating the projected prefixes, all of which are
above the incumbent, gives
\begin{equation}\label{eq:learning-prefix}
                 g'\cdot p^0\ge-Pk^b A_\sigma^\circ.
\end{equation}
Indeed the starting minimum lies between the incumbent and the first
endpoint, the final minimum between the incumbent and the last
endpoint, and the integration interval has length $O(k^b)$.
The same bound holds at half the coordinates.

\paragraph{Payment convention.}
Let $\Gamma$ bound the incumbent excess over the true minimum.
Use the pre-probe incumbent $U_{\rm inc}$ in the integrals of
comparison~(II) in Lemma~\ref{lem:p2-comp2}. Write $c_i$ for the
unrounded individual center in probability units, before any
midpoint substitution, and $P(t')=\{i:c_i\ge t'\}$ on the original
labels. Reserve $I_+$ for positive prefix excess on unchanged
passive expansions. On the union $\mathcal M$ of the moving
intervals specified below use instead
\[
 I_{\mathrm{mov}}=\int_{\mathcal M}
       [f(P(t'))-U_{\rm inc}]_+\,dt'.
\]
Use the common scale $\Theta$, measured widths $B,B_{\rm sl}$,
normalized expectation
$\Nav{Y}=\E[Y\1_{\Theta>0}/\Theta\mid G]$ and reference maximum
$\Lambda$ of Section~\ref{sec:framework}. A high comparison in the
range $h\le2+0.0008s$ has a common lower score $R_0>0$ with the
original threshold exponent $20$. We only need
$R_0/\Theta\ge k^{19}$ on the positive scale,
allowing for the ratio bands.
Here $R_0$ denotes a score, and we write $k^{1+0.000014s}$ explicitly
for the geometric span. Write $G_\sigma$ for the sum of the
Lov\'asz extensions of the original atom minors in fixed successive
birth contexts, each with its initial constant subtracted. At every
threshold the sum of their increments is at most the slab increment
by diminishing returns and at least $-P(A_\sigma^\circ+\Gamma)$ by
partial-selection assembly in Section~\ref{sec:zhu-imports}.
The endpoint total has absolute value at most $A_\sigma$.

A stationary or moving payment with loss $\alpha$ gives a field $Y$
at the unrounded individual center with
\begin{equation}\label{eq:learning-payment}
 G_\sigma(Y)\ge k^{-\alpha}R_0/P
                 -Pk^{1+0.000014s}(A_\sigma^\circ+\Gamma).
\end{equation}
For stationary tests the last term may be taken as $Pk^b A_\sigma^\circ$.
The field increment must be small enough for the common width
comparison below. We give its precise construction in each case.
A lower bound on a collection of $m$ payments loses a further factor
$k^h/m$ when expressed per $k^h$ members of the rank.

\begin{lemma}[Exposure and sampling]\label{lem:p2-sampling}
Throughout both descents, including the unconditional entrance
$h=C-1+5t$, stationary exposures admit loss $4$, with the averaged
test below on mild short transients. If $h+b>2+0.00003s$ or
$u>1+0.00001s$, the moving contribution can be discarded at cost
$o(k^h)$ members. Except on the predecessor tails, at most $Pk^p$
incoming members improve before a fresh effective positive test,
where $p=h-f_0+\delta$. On a training branch one can expose the
sample with at most $Pk^{u+0.000002s+1+0.0000108s}$ additional sites
and at most $P$ examples in any remaining grid interval.
Except on the virtual sampling tails, a short sample passes at most
$2k^h$ members and a full sample contains at most
$P(1+k^{u-f_0+0.000002s})$ improvements. For $f_0\le u\le U$ the
least batch winner and its saved policy leave at most $Pk^h$ strict
hits. With $\Omega(k^{u-0.000006s})$ ordinary payments the grid loss
is at most $4+j+0.01<10$.
\end{lemma}

\begin{proof}
\emph{Incoming counts and improvements.}
For the fresh hit solves of Section~\ref{sec:p2-process} on the
paths of Lemma~\ref{lem:p2-ranks}, distinguish the outgoing solve
power from the incoming allowance $p$. Carry a count bound
$Pk^{r_{\rm in}}$ together with the bound $Pk^{r_{\rm in}-f_0}$
on improving members. Initially Lemma~\ref{lem:p2-birth-res} gives
\[
 r_{\rm in}=C-1+5t,\qquad
 Pk^{a_0}\le Pk^{r_{\rm in}-f_0}
\]
for the birth improvement bound, since $a_0+f_0=C-1-0.00027s$.
Restricting a list and lowering the incumbent preserve both bounds.

At an effective predecessor rank $h'$ with thinning power $j'$,
there are at most $Pk^{h'}$ outgoing hits outside the rank tails.
Use the outgoing power and total solve rate
\[
 p_{\mathrm{out}}=h'-f_0,\qquad
 k^{-p_{\mathrm{out}}}\le\pi_{\mathrm{out}}
     \le\min(1,4k^{-p_{\mathrm{out}}}).
\]
Indeed $h'-f_0\ge j'$ on the primary, secondary and positive
schedules. Use fresh membership coins of rate $k^{-j'}$ and
further thinning of rate $k^{j'-p_{\mathrm{out}}}$, rounding
both up to powers of two and clipping at one. Their product
is $\pi_{\mathrm{out}}$. Fix the table, hit predicate and incumbent
before these independent draws. Order the improving hits by
increasing true minimum. If more than $m=\lceil Pk^{p_{\mathrm{out}}}\rceil$
still improve after the update, all of the first $m$ were missed.
This costs at most $(1-\pi_{\mathrm{out}})^m\le\exp(-P)$, since a
single solve there lowers the incumbent to at most the $m$th
minimum. Thus a hit passes on
count power $h'$ and improvement power $h'-f_0$. The expected
solve count is at most $Pk^{f_0}$, or $Pk^{f_0+\delta}$ even if
charged on a list of power $h'+\delta$. Both fit since
$f_0+\delta+a_0<C-1$.

First check for the finish. If $r_{\rm in}\le f_0+j$ on the
positive descent, finish all members with solve power $p=j$.
Otherwise pass all when $r_{\rm in}\le h$, retaining the previous
bounds. For an ordinary rank next pass all if the entire domain
has fewer than $4\lceil k^h\rceil$ entries. Whenever a pass-all
step reduces the carried power to $h$, apply the outgoing solve
to that whole hit predicate, including on a trained short pass.
A smaller list size alone gives no new improvement exponent.

An initial miss advances the cost on a sublist of the birth
domain, so the birth bounds still apply. After a primary hit at
cost $c<c_*=0.015s$ the secondary target
$H_s-c_*+c$ exceeds $2+0.000038s+c$. Pass-all steps can therefore
retain the primary bounds until the target crosses the carried
power. An initial secondary hit at $E=j$ gives count power
$H_s$ directly. Subsequent secondary hits lower the target
$H_s-E+j$ by at most $0.000001s$ and a
conditional miss increases $E,j$ equally, preserving the target
and the incoming bounds on its sublist. At $E=1$ this same target
is $H_s-1+j$. The unconditional target starts at the birth ceiling
with $j=1$. In either descent a positive step is at most $\delta$.
Thus at the first effective positive test and every subsequent one
$r_{\rm in}\le h+\delta$, including a shortened crossing after
several pass-all steps. With $h'=r_{\rm in}$ the inherited bound is
\[
 Pk^{h'-f_0}\le Pk^{h-f_0+\delta}=Pk^p
\]
before the fresh pass at $h$. At the last tested rank $h=f_0+j$
this still bounds the input, while the final hits use
$p_{\mathrm{out}}=j$. In either finish the solve tail leaves at
most $Pk^j$ improvements, none when $j=0$.

\paragraph{Classification and counts.}
We use the stopped counting convention of Lemma~\ref{lem:p2-stop-ledger}.
At a live use $z_G=\omega$ satisfies $1-z_G\le D$. The probability
$\delta_e$ at birth of exclusion by the stopped end of epoch $e$
includes the last removal, even if it forces expiration. It can
exceed $D$. Put $\mathcal B=\E\sum_e\delta_e$. Until the stopping
inequalities have been solved, multiply every global expected
count in units $Ln$ involving rejection by $1+\mathcal B/(nD)$.
Indeed $\mathcal B\le nD(1+\mathcal B/(nD))$. After solving them
this factor is bounded by two. The local caps are unchanged.
Write $nV=k^{1+0.0000108s}$ for the sector spacing. Classify in
the first system of Section~\ref{sec:geometry}. Put every slab within
two spacings of nonzero motion in the moving case, including
identifications and grid exposures there. Extend the plateau through
three spacings, taper over one more and expose through $12V$, always
including whole intersected slabs. For each length-$V$ birth cell
$Q$ containing a moving slab midpoint take
\[
 J_Q=\{t'\in[0,1]:\operatorname{dist}(t',Q)\le3V\},
 \qquad \mathcal M=\bigcup_Q J_Q.
\]
Use the common lattice and count a cell only once. Retain a
stationary field on the fringe. Omit the two end neighborhoods of
radius $20V$ as a bounded number of sectors. Elsewhere an individual
exposure with unchanged outside prefix uses its birth positions,
or their half mixture with
the midpoint while transient. On a full stationary repair give the
whole interval a plateau, with a linear taper in the margin of width
$k^{1-0.00004s}/n$ and field cap $k^{1-0.00009s}$. On a transient
with $b>1/2-0.00009s$ give the middle three quarters a plateau and
taper linearly to zero at the ends, with cap $k^{b-0.00003s}$.
The mixed positions are in the middle half. Keep maxima of the
installed tapers until full repair. A grid interval has a full
plateau with two spacings of buffer and a taper over the next
spacing. In each case height divided by taper length in birth units
is power-small, so a window with variation comparable to its period
lies within individual exposure.

On shorter transients retain the matching test of
Lemma~\ref{lem:p2-centers}. For the posterior comparison strengthen
it as follows. For every dyadic birth band $(r/2,r]$ inside
atoms form the maximum matching size among edges in the band whose
bits differ on a world. Test the ordinary expectation of this size
times $\1_{G^c}$ against $k^{-0.000003s}r/n$ at exposure and before
use. This also tests the sum on any particular matching in the band,
since that sum is bounded by the expectation of the maximum.
On first excess retain a severe mark and make the full repair
with margin in the third system. All other short transients are
\emph{mild}. For disjoint slabs the disagreeing matchings unite to
a matching. Charging at first excess, replacing current rejection
by eventual rejection and summing the birth matching bound gives
at most $Ln k^{x+0.000003s+20t}$ starts, within the full repair
allowance. This argument counts each original slab only once.

Individual transients number at most $Pk^{P_e}$, where
$P_e=C-(2+0.00003s)=1+0.01524s+\delta_0$. Discard these when
$h>P_e$. Full neighborhoods are counted by length. The
$Pk^{1+0.000018s}$ stationary starts meet at most
$Pk^{1+0.000018s+1+0.0000108s-b}$ members by packing, endpoints
included. For $h+b>2+0.00003s$ this power is $2+0.0000288s-b$.
It and the grid and motion powers $2+0.0000228s-b$ and
$2+0.0000188s-b$ are strictly below $h$, all the way up to the
birth ceiling. In particular raw packing discards the moving
neighborhoods without a grid test there. For $h+b\le2+0.00003s$
use the ordinary rank grid of Section~\ref{sec:p2-ranks}. In each
interval of length $V$ test an independent $k^{-j}$ thinning of
incoming midpoints,
selecting at count $\lceil k^{(u-1-0.00001s)_+}\rceil$.
Expose selected intervals with buffers and omit just their cores
on this branch. The incoming bound
$Pk^{h+0.000002s}$ and the upper tail give at most
$Pk^{1+0.000012s}$ selected intervals, yielding the first grid
power by length packing. The motion count uses the
$Pk^{1+0.000008s}$ active sectors times the same length ratio.
The lower tail gives at most $Pk^{j+(u-1-0.00001s)_+}$ incoming
members per remaining interval. If $u>1+0.00001s$ the active
count times this bound is at most $Pk^{h-0.000002s}=o(k^h)$.
Otherwise a discarded sector costs $Pk^j$ members before training.
End intervals obey the same estimates.

\paragraph{Stationary comparison.}
Set $\nu=0.0000001s$ and define the active transform
\[
 D_a(d)=\min\{k^{-0.00004s}d,\ k^{-\nu}\sqrt d,\ k^{1-0.0001s}\}.
\]
Use it on $\widehat d$ with the stationary cap just specified on
the plateau. Stationary labels compare off the cover since a cover
entry activates the moving neighborhood. For clarity, the internal
comparison can pass through the intermediate cap $k^{b_c}$ with
$b_c=\max(1+0.000009s,b+0.5+0.000032s)$. The full to intermediate
ratio on a real or dummy edge is at most
$k^{(b+1+0.00002s-b_c)_+}\le k^{1+0.00002s}$.
The forest construction bounds the probability of any internal
split by $(k-1)\rho^6 v$ by summing the number of merges times
$\rho^6v$. Thus within atoms $d\le Pk^{b+1+0.00001s}$.
The intermediate cost divided by the linear and square-root arms
is at most $Pk^{0.00004s}$ and $Pk^{b_c/2+\nu}$, respectively.
For a cap $k^\beta$ the ratio is at most $k^{(b_c-\beta)_+}$,
also on dummy edges. This is below $k^2$ for either stationary cap,
the active cap, and dummy powers $1$ or $\max(1-0.014s,b)$ used
below. Even a dummy capped at $k^{\max(0.833,b)}$ satisfies
$b_c-\max(0.833,b)<2$. These comparisons persist on taking shortest paths by
summing along a minimizing path. In particular loss $4$ suffices
even after logarithmic rescaling. We use the internal metric itself
for all relative errors before this transfer.

Take a maximizing potential for the undeleted vector in the
stationary metric, divide by a sufficiently large logarithmic power
and add to the center. Its amplitude is $O(k^b)$ on mixed transients.
On full intervals where the cap exceeds $k^b$, we can further cap
at $k^b$ by the same ratio bound. Feasibility in successive atom
contexts, the sorting estimate and \eqref{eq:learning-prefix}
give \eqref{eq:learning-payment} with the stationary error. These
fields can be compared within atoms, since symmetric widths there
are invariant under atom constants.

\paragraph{Summing the fields.}
Here and below an admissible increment has arbitrarily small fixed
inverse logarithmic slope in the actual direct metric within atoms
and amplitude $o(nV/P)$ for any fixed $P$. For the moving comparison,
truncate that metric at $nV/10$. At each dyadic scale take padded
partitions of diameter $P$ times the radius, color parts by fair bits
and use distance to the other color, zero on that color and clipped
at the radius. A pair is separated by its radius when one ball is
padded and the other point is in a different color. Choosing radius
within a logarithmic factor below the pair distance and repeating
$P$ times gives simultaneous separation up to $P$ by a union bound.
Work on the metric quotient. Multiply by a taper equal to one on
each chosen midpoint cell enlarged by half a spacing and zero beyond
one further spacing. Its product has slope $P$ by the scalar part
of the direct metric. Divide the directions by a logarithmic power,
choosing the increment tolerance smaller still. The finite-list
width comparison of Section~\ref{sec:zhu-imports} bounds each
increment's symmetric width by the sum on these common directions.
Their summed centered widths cost $Pn(B+B_{\rm sl})$ by the sector
measurements of Section~\ref{sec:geometry}. For unrounded centers
the same estimate follows by convexity, writing each displaced
point as the midpoint of the doubled rounding displacement and
the doubled direction at the measured center, and using a maximizing
base there for the subtracted center. The rounding directions are
included in the measured widths.

To identify the center term, color the cells $Q$ by their indices
modulo twenty. The intervals $J_Q$ have length at most $7V$ and are
disjoint within a color. They lie inside the individual exposure.
Indeed the midpoint is within $2V+o(V)$ of motion, every level of
$J_Q$ is within $4V$ of the midpoint, and the motion is supported
within one hat spacing of an active site up to $3D$. Both $3D$
and the maximum slab length $O(k/n)$ are $o(V)$. Thus even a slab
touching the boundary of $J_Q$, or moved across it, lies inside
the $12V$ buffer of Lemma~\ref{lem:p2-centers} and is fully exposed
in the old system as well. A surviving grouped slab outside this
buffer lies wholly on one side of the level. Replacing its positions
by its midpoint on an improvement cannot change that side.
Expanding an old whole atom in its actual preceding context also
leaves its membership unchanged. Identified labels have equal
centers, so a level takes the entire class or none of it.

Consequently at almost every level of $\mathcal M$ the first
choice in comparison~(II) takes exactly $P(t')$. There is no
partial grouped atom at that level. Replacing this competitor
by the incumbent when cheaper saves exactly
$[f(P(t'))-U_{\rm inc}]_+$, since either value bounds $\min f$
from above. Integrate once on the union. Average this bound with
the bounds for the eligible-window integral $I$ and the passive
integral $I_+$ of Lemma~\ref{lem:p2-comp2}. Even on overlaps each
saving retains weight $1/3$ in the first choice and $1/6$ after
averaging the two choices. Thus (II) holds with the additional
term $c\Nav{I_{\mathrm{mov}}}$ on the left for a sufficiently small
absolute $c>0$. This term is independent of the order setting.
Keeping it on the left through the maximum and absorption in
Section~\ref{sec:p2-replay} gives $\Nav{I_{\mathrm{mov}}}=o(1)$
with the same power saving as for $\Nav{I_+}$.

Within one color integrate the common perturbations over the
selected $J_Q$. Outside them no threshold set changes, by the
taper support and the $o(nV)$ amplitude in birth units. At each
level inside one interval split the threshold set in birth order
into the selected slabs and intervening runs. By diminishing
returns the global value is
at least the sum of their increments with full preceding prefixes,
plus the initial constant. The first run including that constant
is worth at least the global minimum. Each later run costs at most
the preceding endpoint excess plus $\Gamma$ in the lower bound.
Consequently the selected increments are bounded above by the
global excess over $U_{\rm inc}$ plus
$P\sum_\sigma(A_\sigma^\circ+\Gamma)$ in this cell. This works on
the original labels even if some have since been identified.
Changing integration origins costs $O(nV A_\sigma^\circ)$ per slab.
The atom sum at the center is bounded below by
$-PnV(A_\sigma^\circ+\Gamma)$ by partial assembly. Apply the width
comparison to the two signs, bounding the negative displacement
at the proposed field by this same lower bound. For the two
perturbed prefixes $P^+(t'),P^-(t')$ the sum of their excesses
over $U_{\rm inc}$ is
\[
 f(P^+(t'))+f(P^-(t'))-2f(P(t'))
       +2(f(P(t'))-U_{\rm inc}).
\]
The first three terms integrate to the centered width on this
color. The last term integrates to at most $2I_{\mathrm{mov}}$,
or $2nI_{\mathrm{mov}}$ in birth units. Summing over the twenty
colors costs only a constant factor. For stationary slabs the
outside prefix is unchanged. Integrate on the individual slab
using the centered slab widths and its passive integral in $I_+$.
At the center the difference from the atom sum is at most
$Pk^b L_\sigma$ by stable sorting, also at half positions.
This gives, for payments with losses $\alpha_\sigma$,
\begin{equation}\label{eq:learning-sum}
 \begin{split}
 \sum_\sigma k^{-\alpha_\sigma}R_0/P
 &\le Pn(B+B_{\rm sl}+I_++I_{\mathrm{mov}})\\
 &\quad+P\sum_{\rm stationary} k^b A_\sigma^\circ
 +Pk^{1+0.000014s}\sum_{\rm moving}(A_\sigma^\circ+\Gamma).
 \end{split}
\end{equation}
For the stationary lower displacement use nonimprovement in
the actual slab prefix. Every subset there has value at least
$U_{\rm inc}$. Partial assembly therefore bounds its atom
increment sum below by $-PA_\sigma^\circ$ without a gap term.
Integration over the $O(k^b)$ span of the proposed point and
its reflection gives the stationary error in the display.
On the moving branch there are at most $Pk^{h+\delta}$ incoming
members. Even with this allowance the gap coefficient after
division by $n$ is $o(k^{-\gamma})$ for $\gamma=0.00008s$, since
$1+0.000014s+2+0.00003s+\delta+\gamma<C$.
The reservation bound
$A_\sigma^\circ/\Theta\le Pk^{1+0.00001s-b}$ absorbs the endpoint
errors on the high comparison.

\paragraph{Mild short transients.}
Use the public list $\mathcal L$ of all such stationary transients
in the band whose undeleted cost is at least $R_0$, irrespective
of the path or improvement test. The exposure readings supply the
individual greedy vector $g'$ and its expansion $g_1$ in contiguous
old atom order. The residual with extension
$F_\sigma=G_\sigma-g_1$ (subtracting the linear form) is
nonnegative and zero-ended on each atom. Its values at $X$ sum to
at most the old reference slack by successive conditioning on full
preceding atoms and diminishing returns. Write $v^\circ$ for
subtraction of the value at a fixed representative in each atom.
Use the mixed center $q=p^0/2$, put $\Delta=(a-p^0)^\circ$, and set
\[
 J_\sigma=G_\sigma(q+\Delta)+G_\sigma(q-\Delta)-2G_\sigma(q),
 \qquad y=a^\circ-k^{-1.1}w ,
\]
where $w$ maximizes the undeleted full pairing. The stationary
center residual estimate gives slope $P\xi$ for $\Delta$ within
atoms in the full direct metric. The mixed scalar gap is half
the original gap. Use full separating coordinates here, including
the long measurements, with no taper beyond the slab. The
stationary center comparison above gives
$\sum J_\sigma\le Pn(B+B_{\rm sl})+P\sum k^b A_\sigma^\circ$.
The full diameter watch gives $\|a^\circ\|_\infty\le Pk^{1+0.00011s}$
and $k^{-1.1}\|w\|_\infty\le k^{b-0.1+0.00002s}<k^{0.401}$.

Write $I_{+,\sigma}$ for the individual positive prefix integral.
Tightness of $g_1$ at $q$, stable sorting and the negative-total
reading give
\[
 \begin{split}
 g_1\cdot(p^0)^\circ&\le P(n I_{+,\sigma}+k^b A_\sigma^\circ),\\
 g_1\cdot\Delta&\le J_\sigma+G_\sigma(q)-G_\sigma(q-\Delta)\\
 &\le J_\sigma+Pn I_{+,\sigma}
             +Pk^{1+0.00011s}(A_\sigma^\circ+\Gamma).
 \end{split}
\]
Indeed the first inequality integrates the birth prefixes before
subtracting representative values, whose cost is bounded by the
absolute atom totals times the span. For the second, use partial
assembly at each threshold of $q-\Delta$ and the endpoint total.
The same lower bound applies to $G_\sigma(y)$. Since
$\|g_1-g'\|_1\le PL_\sigma$, subtracting $g_1\cdot y$ yields
\begin{equation}\label{eq:learning-mild}
 F_\sigma(y)\ge k^{-1.1}R_0/2-P(J_\sigma+n I_{+,\sigma})
                   -Pk^{1+0.00011s}(A_\sigma^\circ+\Gamma).
\end{equation}

For $m=|\mathcal L|>0$ draw uniformly from this list with fresh
coins. We detail the inputs to the aligned Gaussian test of
Section~\ref{sec:prices}. In probability units the displacement
modulo atom constants is $p^G-p^\mu-k^{-1.1}w/n$.
For each distance band consider the ratios
$\Prb(G^c,X_i\ne X_l)/d^\mu_{il}$. On edges of ratio above
$\lambda$ any matching has at most $Pk^{-0.000003s}/\lambda$
edges by the mild test. Thus the largest ratio is at most
$Pk^{-0.000003s}$. Assign weight $2\lambda$ to both ends of a
maximal matching at each dyadic $\lambda$, adding the smallest
tolerance uniformly below an inverse polynomial floor. Maximality
covers every violating edge. Summing the norms
$P\sqrt{\lambda k^{-0.000003s}}$ from the largest level down
gives norm $Pk^{-0.000003s}$. Division by $\omega$ adds at most
$P\sqrt{k}D$ for the normalization. These weights dominate the
shift contrasts after multiplication by $d^\mu_{il}$. If the
weight vector is nonzero, normalize it to unit length, calling
the result $\lambda_i$ on label $i$. Concatenate the blocks
$\lambda_i(2X_i-1)$ and $(2X_i-1)/\sqrt{k}$, omitting a zero
block, and divide by two to form a vector $U_X$ of norm at most
one. In $\mu[XU_X\T]$ the two endpoint columns give row separation
at least $d^\mu_{il}(\lambda_i+\lambda_l)/4$, and the uniform
block gives at least $d^\mu_{il}/(2\sqrt{k})$. Hence the displacement
fits every fixed inverse logarithmic radius, since the uniform
block costs only $Pk^{1/2-1.1}$.

Use the residual divided by $R_0$, evaluated at $y/n$, up to
the cap $k^{-1.1}/(2n)$. Round positive ordered gaps upward on
a sufficiently fine inverse polynomial mesh, retaining ties.
This only increases the integral of a nonnegative zero-ended
residual and costs less than the unused row radius by the ordinary
floor. Replace its set value $H(S)$ by
$\min_T(H(T)+\Pi|T\triangle S|)$ separately in each atom,
with polynomial $\Pi$ larger than the cap divided by the mesh.
Joint submodularity and minimization give submodularity, and an
altered threshold now pays the cap on its entire mesh interval.
The bounded greedy chains cost $Pk^{a_0}$ by bisection on nested
optimizers. Multiplying comparisons by $R_0$ keeps them homogeneous.

For this use of alignment take the continuation growth power
$0.0000001s$ and incident norm allowance $k^{0.0000004s}$.
To see the permitted tightening, for a read base $g''$ of value
$Y'$ at radius $\tau$ put
$M'=\max(M_{d^\mu}(g''),\mu|g''X|)$. The two continuation
directions in Section~\ref{sec:prices} give value at least
$(g''p^\mu+\tau(100\log n)^4 M'/8)/7$ up to negligible error
with constant probability, whereas
$|Y'-g''p^\mu|\le100\tau\log n\, M'$ by clipping the normal
projections. Thus if $M'>k^{0.0000004s}Y'$ the required growth
occurs on that event. Only a constant number of increases is
possible from the inverse polynomial target to the polynomial
cap. Start with inverse logarithmic radius small enough for that
many increases by $(100\log n)^5$. The ordinary transfer failure
is $o(1)$ by the full-probe information bound
$Lk^{-d_0}$, $d_0=1/3+0.01225s$, even with the factor $k^{0.26}$.
Use $k^{-0.000001s}$ for the posterior rejected matching cutoff.
The conditional expectation of the maximum matching size has
its starting expectation by the tower property. Markov's inequality
and the union over bands cost $Pk^{-0.000002s}$. On success the
same endpoint construction charges rejection at most
$Pk^{-0.000001s}M'=o(Y')$, by pairing the weights with the
minimizing incident flow. These estimates apply to the joint
transcript of the draw and readings.

Let $r_*$ be the recorded lower end of a factor-two band for
$R_0/\Theta$ on the flag. By Lemmas~\ref{lem:p2-align} and~\ref{lem:p2-stars}, with the
growth and rejection bounds just proved, the aligned reading on
its constant-probability success event bounds the clipped target
by $P$ times the posterior joint residual expectation, apart from the preceding failures and
arbitrarily small numerical floors. Multiply by $r_*$ before
averaging. On a successful transcript $r_*/R_0\le1/\Theta$ on
the flag, so the tower property charges the old reference slack.
Failures cost $o(r_* k^{-1.1}/n)$ per draw by the cap and are
absorbed on the left. Substituting \eqref{eq:learning-mild} and
multiplying by $m$ gives
\[
 \begin{split}
 \frac{m k^{-1.1}r_*}{n}
 &\le P\Lambda+P\Nav{B+B_{\rm sl}+I_+}\\
 &\quad+\frac{Pk^{1+0.00011s}}n
       \Nav{\sum_{\sigma\in\mathcal L} A_\sigma^\circ+m\Gamma}
 +n^{-10}.
 \end{split}
\]
Here the clipped lower bound follows from \eqref{eq:learning-mild}
because its positive term divided by $nR_0$ equals the cap.
The endpoint errors absorb at exponent $20$ and
$1+0.00011s+P_e<C$. A list too short to supply the required
fraction of witnesses loses at most its size. This test requires
no conditioning on success of a rank path.

\paragraph{The permutation experiment.}
Fix the table for analysis, the starting history, incumbent,
membership predicate including all earlier omissions, birth data
and tie rules. Write $\mathcal S$ for the resulting family in the
original domain of size $N_0$. Freeze the policy update rule and
use the exact local outcomes, charging amplified solver failures
separately. In a fresh uniform permutation of the original domain
examine $\lceil N_0 k^{-j}\rceil$ entries, testing membership.
Use the first $M=\lceil k^u\rceil$ qualifiers. If fewer qualify,
set the hit predicate equal to membership in the entire frozen
$\mathcal S$, with no positive threshold or payment claim. Test
this predicate lazily on later visits, including for the fresh
outgoing solve. Unexamined members are never declared misses.
For $|\mathcal S|>2k^h$ the mean number reached exceeds $2k^u$,
so the short case costs $\exp(-\Omega(k^u))$ by the hypergeometric
lower tail of Section~\ref{sec:p2-process}. Conditional
on the number reached, symmetry gives a uniform order without
replacement from $\mathcal S$. Only the used prefix is disclosed
to a policy. In particular neither later qualifiers, changes of
the posterior or incumbent, nor the extra grid determine its scores.

We spell out the hypergeometric tail calculation for the permutation
rule of Section~\ref{sec:p2-process}, including the positive counts
used on the grid. For $Z$ marks in $l$ draws from $N$
slots with $K$ marks, expand $z^Z$ in $z-1$ for $z\ge1$.
The expected coefficient of degree $i$ is
$\binom li (K)_i/(N)_i\le\binom li(K/N)^i$ with falling factorials.
Indeed each specified set of $i$ draws must consist entirely of
marks. Thus $\E z^Z\le(1+(z-1)K/N)^l$. For $0<z<1$ apply the bound to
$l-Z$ at $1/z$ and multiply by $z^l$. Thus for $\mu_Z=lK/N$
we have $\E z^Z\le e^{(z-1)\mu_Z}$. Markov's inequality at
$1/2$ and $2$ gives respectively
\[
 \Prb(Z\le\mu_Z/2)\le e^{-(1-\log 2)\mu_Z/2},\qquad
 \Prb(Z\ge2\mu_Z+a')\le e^{-(2\log 2-1)\mu_Z}2^{-a'}
\]
for $a'\ge0$. Take a sufficiently large logarithmic allowance
in the upper tail.

By the predecessor solve at power $p_{\mathrm{out}}=h'-f_0$
or the birth bound above, at most $Pk^p$ members of $\mathcal S$
improve the frozen incumbent before this permutation. In the
entire examined prefix, before conditioning on the number reached,
their expected count is at most $1+Pk^{p-j}$, including rounding.
The upper tail bounds it by $P(1+k^{u-f_0+\delta})$ since
$p-j=u-f_0+\delta$. This controls every adaptive choice of
winners on that prefix. Include the auxiliary candidates of every
training reading in the next incumbent. Use fresh coins for later passes.
In particular if a frozen prescription on a later member supplies
an auxiliary value below the updated incumbent, treat it as a
final hit. A fresh thinning misses the first $Pk^j$ such candidates
in the fixed order of auxiliary minima with probability at most
$\exp(-P)$, so the exceptions cost $Pk^j$ (none at $j=0$).
Test them with solve parameter $j$. On ordinary outgoing hits
use the fresh solve above at $p_{\mathrm{out}}=h-f_0$, with
further fraction $k^{j-p_{\mathrm{out}}}$ rounded up. At the
finish this fraction is one.

On the training sample install the additional grid through $12V$
with the full grid field, retaining every example. The lattice
mesh is comparable to $1/(n\rho^5)$. The entire thinning has
at most $Pk^{u+0.000002s}$ qualifiers by the upper tail. For
the first $M$ the site count is at most
$PM nV\rho^5\le Pk^{u+0.000002s+1+0.0000108s}$.
The site exponent is below $C-1$ even at $u=1-0.01s$,
since $0.000002+0.0000108<0.01$. Each unselected interval
had at most $Pk^j$ incoming members,
so a further hypergeometric upper tail gives at most $P$ examples
there. A bounded enlargement meets only a bounded number of these
intervals. This installation uses the sample only for pressure.
Even if made before the readings, its data are withheld from
every training policy.

For $f_0\le u\le U$ form complete consecutive batches of size
$\lceil k^{0.000006s}\rceil$, ignoring a final incomplete batch
for updates. Freeze one policy before each batch and update only
on a highest-scoring member. Save the pre-update policy of a least
winner and use its winning score as threshold. Conditional on the
number reached and earlier batches, missing the top
$k^{-0.0000035s}$ fraction of remaining scores, rounded up with
fixed ties, costs at most $\exp(-k^{0.0000025s})$ per batch by
multiplying the avoidance probabilities. Thus restoring all
earlier members leaves at most
$Pk^{h+0.000002s-0.0000035s}+M\le Pk^h$ strict hits for that
policy. There are $\Omega(k^{u-0.000006s})$ winners, giving the
stated conversion to rank units. All tails here are taken on a
virtual completion ignoring interruptions. Bound failure jointly
with reaching each start with its incoming bounds, then sum over
the bounded horizon. No count cap or later acceptance is included
in the conditioning. Use exact uniform permutations by successive
uniform indices, or truncate rejection of unused binary codes
after $\lceil\log^2(2n)\rceil$ trials per index and charge the
resulting negligible failure.
\end{proof}

\subsection{Smoothed tree comparison and adaptive Laplace tournament}
\label{sec:p2-tournament}

We first construct a comparison at one live check. We use a common
Gaussian coordinate system even though slabs can have different
atom partitions. Put
\[
\begin{gathered}
 L_0L_0\T=n\mu_0[XX\T]+\epsilon_0 I,\qquad
 D_*(d)=\min(d,\sqrt d,k^{1-0.0002s}),\\
 b_{\rm shift}=a-np^\mu,\qquad f_{\rm ord}=p^0-np^\mu,
 \end{gathered}
\]
where $\epsilon_0$ is an inverse polynomial smaller than the birth
floor. The subscript on $f_{\rm ord}$ distinguishes this field from
the input function. Fix one representative per atom. Use the public
quadratic majorant $B_{D_*}$ of Lemma~\ref{lem:e2-quad}, grounding
both sides of the seminorm comparison by adding the sum of squared
representative values divided by $k^{2-0.0004s}$ to the squares.
Choose the inverse square root $N$ of its matrix, so
$B_{D_*}(Ny)=\|y\|$. Both maps have polynomial norms and inverse
bounds by the floors and the grounding.

Use the cuts of Section~\ref{sec:cuts} on the original coordinates,
in the box of radius $k^4$. In the cut and collapse
calculations only, write $B>100$ for the floor exponent of
Section~\ref{sec:cuts}, with all distinct
birth distances at least $k^{-B+20}$. Exact birth duplicates
are resolved before testing. Take the merge multiplier
$M_{\rm c}=k^{B_M}$ with $B_M\ge10B$ chosen after the
density and strip bounds. In this subsection $H_\sigma$ denotes the
direct sum of the atom minors minus their reference sign bases.
Each summand is nonnegative and zero at both ends. Write
$F_{H_\sigma}$ for its extension. A moving nonimprovement pays if at
a comparison point described below
$F_{H_\sigma}\ge k^{-5}R_0/100$. Indeed the sign bases have total
one-norm $O(PA_\sigma^\circ)$ by partial assembly and the negative
total bound. Restoring them at the actual coordinates costs at most
$Pk^{1+0.000014s}A_\sigma^\circ$, giving \eqref{eq:learning-payment}
with loss $5$.

\begin{lemma}[Smoothing and inversion of the collapse]
\label{lem:p2-smooth-collapse}
For $f_0\le u\le U$ there is a birth interpolation $S$ on each
slab. Define $(S_0v)_i=(Sv)_i-(Sv)_{r(I)}$ for $i$ in atom $I$
with representative $r(I)$. After at most $Pk^{0.01s}$ sector exclusions on the
training grid, the moving comparison allows every point
\[
 p^0+b_{\rm shift}+c+v,\qquad
 \Lip_{D_a(\widehat d)}(v)\le k^{-0.001s},\qquad
 \|v\|_\infty\le k^{1-0.001s},
\]
where slopes are within atoms. The corrections $c$ satisfy
\begin{equation}\label{eq:learning-errors}
 \begin{split}
 \sum_{\rm winners}E_{2,D_*}(b_{\rm shift}-Sb_{\rm shift})^2
     &\le Lk^{x+0.0002s},\\
 \sum_{\rm winners}E_{2,D_*}(c)^2&\le Lk^{x+0.0005s}.
 \end{split}
\end{equation}
At a nonpaying moving winner the grounded comparison can be made
constant on the final blocks. For noise with map
$k^{-0.002s}(S_0L_0 A',N)$, $\|A'\|_{\op}\le P$, a projection of
total codimension at most $Lk^{x+0.0002s}$ over these winners gives
the deterministic ball and half-box conditions of the cut mass
bound.
\end{lemma}

\begin{proof}
\emph{Interpolation.}
At dyadic radii $R$ from below the birth floor to one, work
separately in each atom. Take $P$ padded partitions of diameter
$PR$ such that every $R$-ball is contained in some part, by
repetition and a union bound. At the first radius use singletons.
For each part $I$ let $l_I(i)$ be distance to its complement
truncated at $R$, using $R$ for empty complement, and put
$\lambda_I(i)=l_I(i)/\sum_J l_J(i)$. The denominator is at least
$R$. Each numerator is one-Lipschitz and only $P$ parts are
nonzero at either endpoint. Subtracting the normalized rows,
first changing numerators and then denominators, gives
$\sum_I|\lambda_I(i)-\lambda_I(l)|\le Pd/R$.
Interpolate a field by $\sum_I\lambda_I(i)\operatorname{avg}_I$,
using uniform part averages. Each contributing point is within
$PR$. The scale-one operator is $S$.

The rows of $L_0$ differ in norm by $\sqrt{d+2\epsilon_0}$ on
distinct labels. Smoothing changes each by at most $P$. For
$d<1$ subtract one common row before taking the weighted
difference, since all contributing rows then lie within $P$
of it. This proves the linear arm, and for $d\ge1$ the original
difference plus $P$ proves the square-root arm. The cap costs
at most $Pk^{0.0003s}$ since
$(2+0.00001s)/2-(1-0.0002s)<0.0003s$. Grounding gives the same
row bound relative to the cap. For $N$ use the endpoint
inequality on each unit vector and the representative square.
Thus the row and within-atom difference bounds on both maps are
$Pk^{0.0003s}$ times the cap and $D_*$, respectively.

\paragraph{Marking a scale difference.}
For parts $I,J$ at consecutive scales $R,2R$ the fine minus
coarse interpolant of a field $b'$ is the sum of
\[
 \lambda_I\lambda_J(\operatorname{avg}_I b'-\operatorname{avg}_J b')
 \quad\text{over }I\cap J\ne\emptyset.
\]
This identity follows by multiplying each sum by the other
partition of unity. Let $\pi_I,\pi_J$ denote the averaging laws
and define
\[
 v_{IJ}=n\sum_{i,l}\pi_I(i)\pi_J(l)\Prb(G^c,X_i\ne X_l).
\]
We shall also use the construction on whole working regions, with
a part containing a fixed bit averaged at that bit alone. On all
scales where marks are needed the two bits are separated. The
sum of product laws weighted by $|I\cap J|$ has marginal degrees
at most $P$ at real vertices. Indeed $\sum_J|I\cap J|\le P|I|$,
and the reverse bound uses the same overlap. A bit average sends
no mass to real vertices on that side.

At levels $0\le y\le1$ of mesh $0.00001s$ mark the real intersection
permanently when $v_{IJ}>\xi k^{-y}R/10$. The expected total
multiplicity at one level is at most $Ln k^{x+y+20t}$.
To see this, on a surviving birth world cover the disagreeing
real edges of length at most $PR$ by the endpoints of a maximal
matching. The simultaneous birth matching bound gives at most
$PR$ such endpoints, so the degree bound charges $PR$ total
weight. Edges to fixed bits use the separate fixed-bit bound.
At each first crossing multiply the test by its intersection
size and take expectations. The crossing is known at that history,
and current rejection implies eventual rejection in the epoch.
Thus one can sum on each world before averaging with the terminal
rejection indicator. Dividing by the test threshold gives
$Pn k^y\rho\,\mathcal B$ with $\mathcal B=\E\sum_e\delta_e$.
The stopped budget $\mathcal B\le k^{x+6t}$ of
Lemma~\ref{lem:p2-stop-ledger} yields $Ln k^{x+y+20t}$.
This uses the whole fixed family with bounded overlap, including
copies registered late. Only the following live coefficient
estimate uses $1-z_G\le D$.
For $b'=b_{\rm shift}$ the coefficient has absolute value at most
$(v_{IJ}+PD R)/\omega$ by expanding the conditioning. The second
term is below the last tolerance. A first mark at $y$ therefore
gives amplitude $Pk^{-y+0.00001s}R$ and slope
$Pk^{-y+0.00001s}$ by the preceding test and the row variation.
At zero use ordinary comparison. Since $R\le1$, the amplitude
also bounds variation for $d\ge1$ in $D_*$. Give this slope
weight to vertices of the intersection, zero elsewhere. The
field vanishes outside it. Unmarked terms use weight $Pk^{-1}$.

\paragraph{Stopped lists and sector extensions.}
We specify the other lists used throughout the section. At coefficient
$r=k^{-y}$ greedily take both as yet unselected endpoints of
violations of
\[
 |f_{{\rm ord},i}-f_{{\rm ord},l}|\le\xi r d,\qquad
 n\Prb(G^c,X_i\ne X_l)\le\xi r d
\]
in separate ordinary and rejection lists, taking just the real
endpoint against a bit. Propagate entries to all smaller coefficients.
These are the second and third lists of the center construction.
The ordinary stopped matching estimate costs $Ln k^{2y+2t}$,
and the rejection estimate costs $Ln k^{x+y+20t}$ by the
preceding charge on single edges. For an ordinary comparison to
a bit the tangent deficit of $-\log(d^\mu_{il}+n^{-3})$ at the
stopping observation is $\Omega((\xi r)^2)$ by the ordinary
floor, and the expected deficits telescope to $O(\log n)$ per
label. The cover, including the endpoints of the short crossing
matchings used to maintain it, costs $Ln k^{x+20t}$ by
Section~\ref{sec:zhu-imports}. The ordinary clock factor $\rho^2$ is retained in the
first-crossing division.

For this lemma expire before use if total epoch intersection,
ordinary second-list or cover counts exceed, respectively,
\[
 k^{x+y+20t+0.0001s},\qquad k^{2y+0.0001s},\qquad
 k^{x+20t+0.0001s}
\]
at the relevant levels. First-crossing division gives at most
$Ln$ additional expirations. This division uses no local population
factor. By disjointness of winners and polylogarithmic overlap,
squaring the summed interpolation weights costs at most
$Lk^{x+y+20t+0.0001s-2y+0.00002s}$ per level, plus
$Pk^{1+u-2}$ for unmarked terms. This proves the first bound
of \eqref{eq:learning-errors}, simultaneously for all choices of
winners.

For clarity we describe the extension operation on a containing
sector. The working region includes the fixed bits. For intervals
$[l_i,u_i]$ and a pseudometric $d'$ a field of slope $A'$ exists
if $l_i\le u_l+A'd'_{il}$ for every ordered pair. Indeed the
minimum of the upper cones $u_l+A'd'_{il}$ lies in the intervals,
as does the maximum of the lower cones $l_l-A'd'_{il}$. Either
retains prescribed singleton values. For data prescribed just on
an exterior use these cones over the exterior, taking their average
and clamping to the data range enlarged to contain zero. Use zero
for empty data. Write $[w]_a$ for clipping a scalar to $[-a,a]$.

For a support $S'$ the contraction by its exterior of a length
metric $l$ is
\[
 l^{S'}_{ij}=\min(l_{ij},h_i+h_j),\qquad
 h_i=\min_{v\notin S'}l_{iv},
\]
with infinite depth for empty exterior. It is the shortest-path
metric after identifying the exterior. A field zero on the exterior
of slope $A'$ in $l$ has the same slope in $l^{S'}$, by the two
bounds through zero. For a nested sequence of lists extend from
successive shrinking exteriors. The difference of consecutive
extensions vanishes on the smaller exterior and has slope bounded
by the sum of their slopes. Install the corresponding contraction
on the larger list, with fixed bits exterior. Use dyadic coefficients
for the continuation to the raw arm, inserting any prescribed
starting coefficient. Thus the preceding coefficient costs at most
twice the next one. The final extension is paid by the uncontracted
raw arm at the bottom coefficient $k^{-1-0.000019s}$ through
retained distance $k^{2+0.000036s}$ in birth units, by
Lemma~\ref{lem:p2-centers}. This is the sector construction
of Section~\ref{sec:geometry}, applied to additional supports solely
for width comparison.

Here are the details linking this construction to the unrounded
individual center $q$. Denote the direct metric before dummy closure
by $D_{\rm dir}$, in birth units. On routes of cost at most
$nD\rho^{20}$ use the snapshot contraction either directly or
through the two present exterior witnesses. They were exterior
at the snapshot since the lists only grow, and the stored and
current distances compare up to the local restart factor.
Write $d^{\rm snap}$ for the stored distance in birth units.
By the incremental watches of Lemma~\ref{lem:p2-centers}, the
conditional increment since the snapshot extends from each
successive exterior with slope $20\xi$ in $rd$ on passive
sectors and in $\max\{r d^{\rm snap},D_a(d^{\rm snap})\}$ on
active sectors. On the latter, if the two depths win for the
linear term, each witness leg before multiplication by $r$ has
length at most the direct unscaled distance, up to the restart
factor. By monotonicity and concavity the two extra terms then
cost at most $P D_a(\widehat d)$, already included up to this
factor on the active region. When the direct term wins use the
extension inequality on the pair itself. The bottom extension
uses the raw arm and, on active sectors, the same $D_a$ term.
Subtracting consecutive extensions and summing now bounds the
increment contrast by $P\xi D_{\rm dir}$. The old snapshot residual costs at most
$P\xi(D_{\rm dir}+|x_i^j-x_l^j|)$ for snapshot positions $x^j$,
since the only additional argument is the snapshot scalar gap.
Absorb its residual part, then average with the piecewise linear
hats of radius $nV$. Subtracting the birth coordinate in the
change of weights costs $O(D/V)|q_i-q_l|$, since the snapshot
displacements are $O(nD)$. Now $|q_i-q_l|\le16D_{\rm dir}$
and $D/V=o(\xi)$. Absorbing the residual once more gives
$|(a-q)_i-(a-q)_l|\le P\xi D_{\rm dir}$. At disagreements
beyond the short-route range the raw arm already exceeds
$nD\rho^{20}$, and at that cost the combined clip at $K_1 nD$
for a fixed sufficiently large logarithmic power $K_1$ has
slope at most $2K_1\rho^{-20}$. On the short routes truncation
above $nD\rho^{20}$ cannot affect either minimizing route.
The same argument against the bits handles endpoints, and zero
direct distance forces identical positions. These checks also
apply when the first extension is any field on the whole region
agreeing with the prescribed exterior and having the stated slope.

\paragraph{Correcting the ordinary displacement.}
Discard sectors with any ordinary second entry through $y_0=0.001s$.
Put $y_{\rm end}=1/2+0.001s$. At levels from $y_0$ to $y_{\rm end}$
of mesh $0.0001s$ extend $f_{\rm ord}$ in birth distance from the
complement of the ordinary list through $y$, with slope
$P\xi k^{-y}$, clamped at the absolute watch bound $PnD$.
Call the extension $f_y$. Thus $f_{y_0}=f_{\rm ord}$.
For consecutive levels $y,y'$ put $g_y=f_y-f_{y'}$.
It vanishes off the list through $y'$. Subtract
$[g_y]_{C_1 k^{-y}nD}$ for a sufficiently large logarithmic
power $C_1$. Give the remainder intervals of radius
$Pk^{-y}nD$ on the list, zero off it. On the list the intervals
are compatible at retained slope $Pk^{-y}$ by
\eqref{eq:learning-distance} and nonexpansion of the remainder
map. Against an exterior point the absolute remainder is at most
$(Pk^{-y}d-C_1 k^{-y}nD)_+\le P'k^{-y}\widehat d$,
where $P'$ is another logarithmic factor. Use the upper cones.
The resulting difference vanishes off the list and is paid by
its separate contraction at coefficient $k^{-y+0.0001s}$,
with power-small relative slope.

At $y_{\rm end}$ give $f_{y_{\rm end}}$ intervals of radius
$P\xi k^{-y_{\rm end}}nD$ on the cover only. Equation
\eqref{eq:learning-distance} gives compatibility at retained slope
$P\xi k^{-y_{\rm end}}$ on all pairs, including prescribed
off-cover pairs. Continue this corrected field from the exteriors
of the ordinary lists enlarged by the cover through the raw arm.
The prescribed values there are $f_{\rm ord}$. The sum of the
corrected differences and the corrected last field is
$f_{\rm ord}+c$. Each change contributing to $c$ is supported on
the indicated list, has amplitude $Pk^{-y}nD$ and birth slope
$Pk^{-y}$ since $\widehat d\le Pd$. Consequently its $D_*$ slope
is at most $Pk^{x/2-y+10t}$ by the linear bound,
$\min(d,nD)\le\sqrt{d nD}$, and the cap bound
$nD/k^{1-0.0002s}\le k^{x/2+10t}$. Assign this weight on its
support. The squared sums per ordinary step and at the cover are
at most
\[
 Lk^{2y'+0.0001s+x-2y+20t},\qquad
 Lk^{x+20t+0.0001s+x-2y_{\rm end}+20t},
\]
respectively. Since $2y_{\rm end}>x+20t$, these prove the second
bound of \eqref{eq:learning-errors}.

Stop an additional local copy on exceeding its contraction cap
$\rho^{-1}k^{2(y-0.0001s)}$ for the separate differences, and
$\rho^{-1}k^{2y}$ in the continuation. Retain installed fields
and count the sector once. Division of the ordinary count at $y'$
by the first cap costs power $2(y'-y)+0.0002s+3t<0.001s$
in units $Ln$. The second division costs at most
$\max(2y+2t,x+20t)-2y+t<0.001s$. Initial discards cost
$2y_0+2t$. Expire at $k^{0.01s}$ such sectors. The sample grid
then loses at most $Pk^{0.01s}$ examples. These local counts
are separate from the epoch totals in \eqref{eq:learning-errors}.

It follows that $[a-q+f_{\rm ord}+c]_{K_1 nD}$ is admissible.
On the slab $|q-p^0|,|b_{\rm shift}|=O(nD)$ and the correction
has amplitude $PnD$, so the clip is inactive. Adding back $q$
gives $p^0+b_{\rm shift}+c$. The extra field in the statement
fits by the direct active transform on the plateau and its
amplitude is $o(nV/P)$. The residual ignores atom constants,
which must be restored before applying \eqref{eq:learning-payment}.

\paragraph{Inverting a collapse.}
Fix a nonpaying moving winner, with final cut score at least
$R_0$. Any separating set of a pair in a final block splits
some merge for the first time. At that merge it was a union
of current blocks. The certificate and sign norm imply
$H_\sigma(S)>M_{\rm c}R_{\rm then}-O(PA_\sigma^\circ)$ on the
corresponding atom, where $R_{\rm then}\ge R_0$. Integrating
on the interval separating the pair at the unperturbed point
bounds the gap by $k^{-6B}$, since a longer interval
alone would pay. Apply the same argument after both signs of
$k^{-2}D_a(\widehat d_{i,\cdot})$ on its atom. These are
admissible by the triangle inequality. The larger absolute gap
is at least $k^{-2}D_a(\widehat d_{il})$. If
$\widehat d_{il}\ge k^{-6B}$, this is at least
$k^{-2-0.00004s-6B}$, again enough to pay by
$B_M\ge10B$. Thus the retained distance is smaller
than $k^{-6B}$ as well.

Designate the cover labels in the slab and each off-cover label
within retained distance $k^{-2B}$ of a covered label
in the same atom. Two such off-cover neighbors of one vertex
would be at distance at most $2k^{-2B}$, contrary to
\eqref{eq:learning-distance} and the distinct birth floor.
Every nonsingleton block is designated. Every distinct pair
touching an undesignated vertex has distance at least
$k^{-2B}$, by the same comparison if both are off cover.
Translate the comparison separately in each atom so its
representative equals the birth value, obtaining $p'$. In each
atom let $E$ be the union of the closed intervals spanned by
the $p'$ values of each block. Its length is at most
$k^{1-6B}$. Set
\[
        \chi(r)=r-|E\cap(-\infty,r]|,\qquad z_0=\chi(p')
\]
coordinatewise within that atom. This continuous nondecreasing
surjection is constant on every block interval.

In the joint standard coordinates of the noise impose zero output
at each designated label and at a nearest undesignated label
in its atom in retained distance, if one exists. Project
orthogonally onto the joint kernel. The number of equations is
at most four times the cover count. For two undesignated rows
use \eqref{eq:learning-distance} and
$D_*(d)\le Pk^{0.00004s}D_a(\widehat d)$. For a mixed pair the
nearest exterior row is zero and its distance to the exterior
endpoint is at most twice the pair distance. Designated pairs
have zero noise. Thus the projected map on the unit ball has
amplitude at most $Pk^{1-0.0002s+0.0003s-0.002s}$ and slope
at most $Pk^{0.0003s-0.002s+0.00004s}$ in $D_a(\widehat d)$.

Let $v'$ be any output on the ball of radius $100\log n$.
At designated labels keep $p'$ unchanged. Elsewhere choose a
preimage of $z_{0,i}+v'_i$ under $\chi$, taking the least one
at a flat interval. Its displacement from $p'_i+v'_i$ is at
most $2k^{1-6B}$ since $|\chi(r)-r|\le |E|$.
The floor on every affected pair absorbs this error even after
division by $D_a(\widehat d)$. Thus after restoring constants
the preimage meets both field bounds in the statement.
For a nonnegative zero-ended residual, threshold integration
under $\chi$ simply omits the intervals in $E$. The extension
cannot increase. Nonpayment therefore gives the deterministic
extension bound at $z_0+v'$. These points are constant on the
blocks and inside the box by the amplitude bounds, and scalar
Gaussian tails followed by a union bound put the random point
inside half the box with probability at least $0.99$. This proves
the lemma.
\end{proof}

\begin{theorem}[Adaptive Laplace tournament]\label{thm:p2-laplace-learning}
For $h+b\le2+0.00003s$ and $f_0\le u\le U=0.70055$, on a
successful nonshort training pass with high least winning score
$R_0$, at least $k^{0.02}$ winners pay. The test costs at most
$Pk^{a_0}$ queries separately
and $Pk^{C-1}$ over the sampled pass.
\end{theorem}

\begin{proof}
Set $T=\lceil k^{x-u+0.010s}\rceil$ and $R_b=k^{(x+0.006s)/2}$.
Start with prediction $z_1=0$ in the common ground coordinates.
Each previous winner $l$ has supplied a vector $q_l$ of norm at
most one, defined below. Here $q_l$ denotes an update vector,
distinct from a sector center. In this proof $V$ denotes a matrix.

\paragraph{Choosing the law before batch $i$.}
Start afresh with residuals $r_l=q_l$ for $l<i$. While some unit
direction has absolute projection at least $k^{-0.035}$ on
$\lceil k^{0.329}\rceil$ or more residuals, append it to $V$
and subtract its projection from each qualifying residual.
Each subtraction decreases the squared norm by the squared
coefficient. The initial sum is at most $M$, so there are
$O(k^{u-0.329+0.070})$ columns. For every earlier vector,
\[
 q_l=r_l+Vc_l,\qquad \|c_l\|_1\le k^{0.035},
\]
since $|\alpha|\le k^{0.035}\alpha^2$ on the nonzero coefficients
and their squares sum to at most one. Append also $z_i/\|z_i\|$
if $z_i\ne0$, with coefficient zero in these decompositions.
Let $U_1$ consist of the orthonormal left singular directions of
$V$ of squared singular value above $k^{0.150}$. Write $r_1'$
for their number and $V_1=(I-U_1U_1\T)V$. The Frobenius norm gives
\[
 r_1'\le k^{-0.150}\|V\|_F^2=O(k^{u-0.409})
       =O(k^{0.29155}),\qquad \|V_1\|_{\op}\le k^{0.075}.
\]

Use independent standard normals $Z,Z'$ in the ground and slab
dimensions and independent vectors $Y,Y'$ with density
$e^{-|y|}/2$ in each coordinate, one per column of $V,U_1$,
respectively. The cutting law at translation $z$ is
\begin{equation}\label{eq:learning-law}
 p^0+k^{-0.002s}\bigl\{
 S_0L_0(Z+z+k^{-0.075}V_1Y+k^4U_1Y')+NZ'\bigr\}.
\end{equation}
Use $z=z_i$ for the entire batch. Apply the procedure of
Lemma~\ref{lem:p2-cuts-lp} with full metric, including its
auxiliary candidates. Test for
a cube of half-side $M_{\rm c}^{-6}$ before each read and after
the last cut. Start with singletons, merge only certified
intra-atom pairs at gap $M_{\rm c}^{-3}$ throughout the current
region, and stop on failed certification, thin region, zero
score or completion of $T$ cuts. Keep the immutable-coordinate
optimum even at early stopping. On a miss use the sign rule after
subtracting that optimum as a modular vector, restoring the same
coordinates on each restriction. Each cut takes $O(k)$ queries.
The separate and sampled bounds follow from
$1+x-f_0+0.010s<a_0$ and $1+x+0.010002s<C-1$.

The joint law is log-concave, hence so is the image by
Pr\'ekopa's theorem. The nonsingular Gaussian component has
polynomial covariance and inverse bounds from $N$ and the birth
floors. On the entire box the density is at least
$\exp(-\poly(n))$ by restricting the extra coordinates to
$[-1,1]$. For the derivative integral truncate those coordinates
at a sufficiently large polynomial. Their omitted exponential
tails times the supremum of the Gaussian derivative are negligible
even divided by this density floor. On the retained box the
Gaussian log gradient is polynomially bounded. These estimates
precede the choice of $B_M$, and verify the density hypotheses
for Lemma~\ref{lem:p2-cuts-depth}.
Thus each cut retains at most $0.92$ of the preceding mass.

\paragraph{The frozen loss.}
When the winner makes all cuts and passes the final cube test,
denote its final region by $K_i$ and set
$L_i(z)=-\log\Prb_z(K_i)$ under \eqref{eq:learning-law}.
Hold every cut and both matrices fixed. The indicator of the
convex inverse image is log-concave jointly with the translation,
so integration gives convexity of $L_i$. Moreover,
\[
 \begin{gathered}
 L_i(z_i)\ge T\log(1/0.92)>0.08T,\\
 \nabla L_i(z)=-\E_z[Z\mid K_i],\qquad
 \|\nabla L_i(z)\|\le\sqrt{2L_i(z)}.
 \end{gathered}
\]
For the identity differentiate in the translated coordinate
$Z+z$, with a Gaussian times a linear factor as a local integrable
majorant. For the bound the conditional exponential moment in
any unit direction at parameter $a'>0$ is at most
$\exp((a')^2/2+L_i(z))$. Apply Jensen's inequality, divide by
$a'$ and minimize, using both signs. For each column $v$ of $V$,
\begin{equation}\label{eq:learning-direction}
       |\langle v,\nabla L_i(z)\rangle|
                \le k^{0.075}+k^{-4}\sqrt{r_1'}.
\end{equation}
Indeed translation by $a'v$ is reproduced by translating its
coordinate of $Y$ by $a' k^{0.075}$ and $Y'$ by
$a' k^{-4}U_1\T v$. The absolute log density ratio is bounded by
the sum of the absolute translations. Integrating over the fixed
event and dividing by $|a'|$ proves the claim in the limit.

\paragraph{One vector for the live check.}
Let $B_0=L_0L_0\T$, $B_\mu=n\mu[XX\T]+\epsilon_0 I$. Expire
before use if the realized charge
\[
 \tr(B_0^{-1}B_\mu)-n-\log\det B_\mu+\log\det B_0
\]
exceeds $k^{0.000001s}$. This is the tangent deficit of the
positive log determinant in the potential. At the bounded end of
the epoch, including a horizon stop, posterior averaging conditional
on birth gives $\E[B_\mu\mid\text{birth}]=B_0$. Thus only the
trace minus dimension cancels in expectation, before selecting
expired epochs. The determinant differences telescope and cost
$O(n\log n)$ by the ridge. Nonnegativity follows by summing
$\lambda-1-\log\lambda$ over relative eigenvalues, so the extra
expirations cost at most $Ln$. At use this same scalar inequality
bounds every eigenvalue by $O(k^{0.000001s})$.
The flag density minus one has second moment at most
$D/(1-D)$ under the ordinary law, by conditioning $\1_G/\omega-1$
on $X$. Cauchy--Schwarz in each linear form gives
$b_{\rm shift}b_{\rm shift}\T\preceq O(nD)B_\mu$. Consequently
\[
 z_*=k^{0.002s}L_0^{-1}b_{\rm shift},\qquad
 \|z_*\|^2\le Pk^{x+10t+0.000001s+0.004s}<R_b^2.
\]
This comparison is made at one check for all winners. The
translation in the target law already gives the center
$p^0+S_0 b_{\rm shift}$.

\paragraph{Comparison mass.}
A unit Laplace variable has distribution $\mathcal N(0,2E)$
conditionally on an exponential variable $E$ of mean one, since
the mixture has characteristic function
$\int_0^\infty e^{-(a')^2r-r}\,dr=(1+(a')^2)^{-1}$.
Use independent multipliers. Restrict $E\le100\log n$ for $Y$
and $E\le k^{-10}$ for $Y'$. The cost in negative log probability
is $O(1+r_1'\log k)$ per example, by $1-e^{-k^{-10}}\ge k^{-10}/2$
and the polynomial number of ordinary columns. For every fixed
choice in these ranges the map $A'$ from joint standard normals
to the common noise before $S_0L_0$ has norm $O(\sqrt{\log n})$.
The squared contributions are bounded by $1$,
$200k^{-0.150}\|V_1\|_{\op}^2\log n$ and $2k^{-2}$.

On a nonpaying moving winner apply Lemma~\ref{lem:p2-smooth-collapse}.
The hypotheses of Theorem~\ref{thm:p2-cuts-mass} hold with $\eta=k^{-5}$, since
$\eta R_0\gg Pk^4A_\sigma^\circ$ by a power and the full dummy
bound times $\eta$ is $o(k^4)$. In particular all $T$ cuts and
the final cube test succeed. To spell out the slack, the comparison
ball bounds each read linear form by $\eta R_0/80$ up to
$M_{\rm c}^{-10}$ times its one-norm, by integration on block
unions and restoration of the sign base. Maximizing each form on
the ball and taking scalar tails gives these inequalities jointly
with probability at least $0.98$. A common dual witness $w$ with
read pairings at least the final score $R$ exists by separating
the convex hull of reads from the open full transport ball of
radius $R$. Subtracting $\eta w$ leaves slack at least
$\eta R/2+M_{\rm c}^{-5}\|g''\|_1/2$ for each read $g''$ by the
deep-point prefix estimate. This absorbs cut rounding and a cube
of radius $2kM_{\rm c}^{-6}$. At a failed merge its separating
union $S'$ would also allow displacement
$\eta\1_{S'}/(4M_{\rm c})$ since every read sum there is at most
$M_{\rm c}R$. The representative gap would change by more than
$2M_{\rm c}^{-3}$, a contradiction.

Pay for the remaining mean shift entirely in $Z'$ by translating
it by $k^{0.002s}N^{-1}(z_0-\eta w-p^0-S_0b_{\rm shift})$.
Before collapse the representative mismatch is zero. The other
differences are those of $b_{\rm shift}-Sb_{\rm shift}+c$.
The collapse costs $o(1)$ in grounded norm by the birth floor.
Also $B_{D_*}(w)\le k^3$ since $|w_i|\le k^{b+1+0.00002s}$,
the real slopes in $d$ are at most one, and there are at most
$k$ labels. Thus the squared mean cost is at most
\[
 Pk^{0.004s}\bigl(1+E_{2,D_*}(b_{\rm shift}-Sb_{\rm shift})^2+
                         E_{2,D_*}(c)^2\bigr).
\]
Restore variance $\tau^2$ on the directions removed by projection,
choosing $\tau=M_{\rm c}^{-20}$ or a smaller inverse polynomial
so the added slab noise is at most $2kM_{\rm c}^{-6}$ in sup
norm with probability $0.99$ by the row bounds. Integrating the
Gaussian log density ratio in an orthonormal basis gives half
the squared mean shift plus
$(\tau^2-1-\log\tau^2)/2=O(\log k)$ per restored direction.
Let $D'$ be this divergence. Passing to slab coordinates cannot
increase it by conditional Jensen applied to $r\log r$. Binary
projection on $K_i$, of comparison probability at least $0.97$,
therefore gives target mass at least $\exp(-2D'-2)$.
The lower bound is uniform in the restricted multipliers, so we
may integrate first and then take negative logarithms. By
\eqref{eq:learning-errors}, the codimension bound and
$U+0.29155=0.99210<1$, this proves
\begin{equation}\label{eq:learning-loss}
 \sum_{\rm nonpaying\ moving} L_i(z_*)
 \le L\bigl(k^{x+0.0045s}+k^{x+0.0002s}+k^{u+0.29155}\bigr)
 \le k^{x+0.007s}.
\end{equation}

\paragraph{Updates and exceptional winners.}
Use $q_i=\nabla L_i(z_i)/(10\sqrt{L_i(z_i)})$ on a complete
cut test with final cube, zero if absent or unsuccessful, and set
$z_{i+1}=\proj_{R_b}(z_i-\sqrt T q_i)$, using Euclidean projection
on the closed ball about zero. The norm squared of $q_i$ is at
most $0.02$. On each nonpaying moving winner, convexity and
nonexpansion of projection give
\[
 \begin{split}
 \|z_i-z_*\|^2-\|z_{i+1}-z_*\|^2
 &\ge 0.2\sqrt{T/L_i(z_i)}(L_i(z_i)-L_i(z_*))-0.02T\\
 &\ge 0.03T-L_i(z_*),
 \end{split}
\]
since $0.2\sqrt{0.08}-0.02>0.03$ and $0.2/\sqrt{0.08}<1$.

At the later index $i$, \eqref{eq:learning-direction} bounds every
column projection of $q_i$ by $O(k^{-0.0747})$, using
$(1-U)/2-0.075=0.074725$. In direction $q_i/\|q_i\|$ fewer
than $\lceil k^{0.329}\rceil$ earlier residuals have projection
above $2k^{-0.035}$ in absolute value. The earlier coefficient
bound adds at most $O(k^{0.035-0.0747})$ to each inner product.
For $q_i=0$ none is exceptional. Expanding the square and grouping
by the later index counts the exceptions anew for each $i$.
The appended column bounds the prediction term. Thus simultaneously
for every hindsight subset $I$ of size $B'$,
\begin{equation}\label{eq:learning-hindsight}
 \begin{split}
 \left\|\sum_{i\in I}q_i\right\|^2&\lesssim B'k^{0.329}+B'^2k^{-0.035},\\
 \sum_{i\in I}|\langle z_i,q_i\rangle|
                      &\lesssim B'R_b k^{-0.0747}.
 \end{split}
\end{equation}

Suppose fewer than $k^{0.02}$ winners pay. The training grid
is fully exposed, so all stationary nonimprovements there pay.
Put all winners except the nonpaying moving nonimprovements
in $I$. By Lemma~\ref{lem:p2-sampling}, the predecessor solve
at power $p_{\mathrm{out}}=h'-f_0$ gives the pre-pass bound
$Pk^{h'-f_0}\le Pk^p$. Thus at most $P(1+k^{u-f_0+\delta})$
winners improve, by the tail on the whole examined prefix before
conditioning on its qualifying count. The $Pk^{0.01s}$ excluded
sectors cost at most $Pk^{0.01s}$ examples by the grid. Adding
the payments and using $f_0\ge1/3$ gives
$B'\le P(k^{0.02}+k^{u-1/3+0.000002s})$. Summing the linear
terms \emph{before} bounding the pairing with $z_*$ gives
$2\sqrt T(\langle z_*,\sum_I q_i\rangle-\sum_I\langle z_i,q_i\rangle)$.
Thus the total increase on $I$ is at most
\[
 B'T+O(\sqrt T R_b)
       \left(B'k^{-0.0747}+\sqrt{B'k^{0.329}+B'^2k^{-0.035}}\right).
\]
For the $k^{0.02}$ part use the triangle bound $Pk^{0.02}$ in
place of the square root. For the other part both powers under
the square root are below $u-0.001$, since
$0.329+0.000002s<1/3-0.001$ and
$U-2/3+0.000004s-0.035<-0.001$. Also
$U/2-1/3+0.000002s-0.0747<-0.0005$.
Divide by $k^{u-0.000006s}T$. The result tends to zero by
$R_b/\sqrt T\le k^{u/2}$ and $f_0/2>0.02+0.000006s$.
The initial squared radius and \eqref{eq:learning-loss} divided
by this same quantity tend to zero since $0.010s-0.000006s>0.007s$.
Telescoping over the complete batches contradicts nonnegativity
of the final squared distance. The rank loss even at the resulting
payment count is at most $5+j+u+0.01<10$.

\paragraph{Finite implementation.}
Enumerate a rational cube grid of Euclidean mesh $k^{-3}$, projecting
to the current subspace and normalizing projections of norm at least
$1/2$. For column extraction accept at a rational threshold between
$k^{-0.035}$ and $1.5k^{-0.035}$. Since residual norms never exceed
one, a direction exceeding $2k^{-0.035}$ on the required number
would be found. Use rank-one projectors on the unnormalized rational
directions. For the singular split one can instead extract orthogonal
directions of squared row norm at least $k^{0.150}/2$ until none
is found. Net error in row norm is $O(k^{-3}\|V\|_{\op})$,
negligible by the Frobenius bound. Each extraction removes its
squared row norm, leaving squared operator norm at most $2k^{0.150}$.
The orthogonal complement can be computed from the original grid
vectors by rational elimination. This gives polynomial bit lengths
by determinants, and successive residual projections have at most
additive denominator bit growth per step.

Compute the loss and first moments by the finite integration of
Section~\ref{sec:cuts}, including the translated Gaussian variables.
The final cube and density floor give mass $\exp(-\poly(n))$ or
larger. Truncate tails below this bound times the desired error,
then refine the integration grid until boundary strips and variation
of the integrands, including the linear moment factors, cost less
than that product. All cut normals are normalized before rounding.
Polynomial truncation radii and mesh $2^{-\poly(n)}$ suffice.
Round updates on an inverse polynomial grid, projecting inward
with one extra mesh of radial slack. For Euclidean errors at most
$\varepsilon'$ per vector the squared-distance calculation changes
by $O((1+R_b+\sqrt T)^2\varepsilon')$ per step and the inner
product sums by at most $O(M^2(1+R_b)\varepsilon')$. Take
$\varepsilon'\le n^{-20}(1+R_b+T+M)^{-10}$, decreasing it further
for the cut precision. The strict exponent margins absorb these
errors. All estimates concern the actual frozen rounded policies,
so no continuity of the returned score in the policy is required.
\end{proof}

\subsection{Trained tuple contraction ladder and upper tuple range}
\label{sec:p2-tuples}

A tuple records nested exceptional sets, one at each precision.
The algorithm predicts only these sets. The values of the fields
used to justify them may depend on the live law. We first describe
a rule common to both tuple ranges.

\paragraph{From a flow to a payment.}
Let $D_m$ be an internal birth metric containing the absolute
birth gap and having dummy distance $K_b\ge k^b$, to be specified
in each range. Fix the length convention so the slab span is at
most $k^b$, or enlarge the dummy and the clips by the same constant
for length rounding. In an iteration use the projected vector
$g'$ of the free labels and an optimal $D_m$ flow of cost $W'$.
Take a maximizing potential $w_0$ with zero dummy values.
A corrected scalar $z^*$ will equal $p^0$ on good labels, namely
the exterior of the specified exceptions. We construct it together
with an admissible increment $v$ such that $q+v=z^*$ on the slab.
Extend $w_0$ from good free labels in each atom by upper cones
with the indicated actual metric and slope $P$, clamping to
$[-K_b,K_b]$ and using zero for empty data. Call the extension
$w_1$. The metric includes the absolute gap of $[z^*]_{20K_b}$.
For a sufficiently small inverse logarithmic $\lambda>0$ put
\[
 Y=q+v+\lambda w_1,\qquad
 \widehat Y=[Y]_{10K_b},\qquad
 \Delta=\widehat Y-p^0-\lambda w_0
\]
on free labels, with $\Delta_\star=0$. The outer scalar and
field clips agree with those obtained before the inner clip
$[\,\cdot\,]_{K_1nD}$ defining $v$. If that clip acts, both
arguments are beyond $20K_b$ on the same side by
$|q-p^0|=O(nD)$ and $K_b=o(nD)$. Thus $\Delta=0$ on good free
labels. If the actual metric is dominated by $P D_{\rm dir}$
and $|g'\cdot\Delta|=o(\lambda W')$, then
\[
 g'\cdot\widehat Y\ge\lambda W'/2-Pk^b A_\sigma^\circ
\]
by \eqref{eq:learning-prefix}. Restoring deleted coordinates
and sorting costs $PK_b A_\sigma^\circ$. Integrating the two
tails removed by the clip costs at most
$Pk^{1+0.000014s}(A_\sigma^\circ+\Gamma)$ by partial assembly
at every threshold and the endpoint bound. Thus
\eqref{eq:learning-payment} follows with loss $4$ from the
metric comparison of Lemma~\ref{lem:p2-sampling}, provided the
iteration's full score is at least $R_0$. We will use the minimum
over all iterations and possible containing copies, so any
successful iteration suffices. If $W'=0$ the free full score
is zero by the birth floor and dummy edges. Stop the test with
score zero, retaining the minimizing order and the prescription
on the deleted coordinates. For training return two empty index
miss sets for this example, even if an earlier iteration or copy
reported failures. The ordinary rank rule still applies to zero.

\begin{theorem}[Trained tuples at every rank]\label{thm:p2-trained-tuples}
For every $h$ satisfying $h+b\le2+0.00003s$ with
$0.70055<u\le1-0.01s$, put $H=x-u+0.000015s<0.299472$.
There is a training rule leaving at most $Pk^h$ strict hits outside
the sampling tails. On a successful high nonshort pass it gives
$\Omega(k^{u-0.0000032s})$ payments on the training grid.
Its separate and sampled costs are at most $Pk^{a_0}$ and
$Pk^{C-1}$, respectively.
\end{theorem}

\begin{proof}
\emph{The scalar and its supports.}
Make the padded interpolants of Lemma~\ref{lem:p2-smooth-collapse}
on the entire birth population with fixed bits. Use scales from
singletons to a trivial partition above the diameter, and a fixed
choice of bit for a part containing both. Restrict the same
intersections to every containing working region, counting only
bounded multiplicity. Put
$b_i^-=n\E[\1_{G^c}X_i]/\omega$. Then
$a=np^\mu/\omega-b^-$.
For each coefficient $c_{IJ}=\operatorname{avg}_I b^- -
\operatorname{avg}_J b^-$ use $v_{IJ}$ as in the interpolation proof.
We have $|c_{IJ}|\le v_{IJ}/\omega\le P\min(R,nD)$.
At scale $R=k^z$ through $z=x+H+0.00001s$ replace the coefficient by
\[
 \operatorname{sign}(c_{IJ})(|c_{IJ}|-2\xi k^{-H}R)_+.
\]
Let $s_{\rm field}$ be the sum of these coefficients times their
two partition weights, using zero at larger scales. These are
analytical values. Every nonzero term is supported on an
intersection marked by level $H$ at threshold $\xi k^{-H}R/10$.
At the fixed bits it vanishes since the two averages there agree.
The remaining field $b^- -s_{\rm field}$ has slope $P\xi k^{-H}$
in birth distance. Indeed the discarded part at each used scale
has magnitude at most $2\xi k^{-H}R$ before interpolation, and
above the cutoff $PnD/R\le P\xi k^{-H}$. The final constant
does not affect slopes.

Take levels from zero to $H$ of mesh $0.000002s$, inserting the
truncations below. Keep all earlier marks in each union. Count
also at thresholds one fourth as large, or insert a counting
level $0.0000002s$ later, which is more conservative for large
$k$. In each region allow $Pk^{H+y+0.0000004s}$ marked labels
through $y$, $Pk^H$ cover labels, and no ordinary second-list
entry through $H$. Count as overflow any violation, or failure
of the local support cap $\rho^{-1}k^{2y}$ in the continuation
from $H$. Put the actual marks at $H$, ordinary and rejection
lists, cover and short crossing endpoints in the initial support
and propagate them to smaller coefficients. The first-crossing
counts proved above, divided by the respective caps, cost at
most the larger of $2H+2t$ and $x-H+20t$ up to the clock
factor for contraction caps (absorbed by the slack in $20t$
using $\mathcal B\le k^{x+6t}$). Indeed the three list counts
have powers $2y+2t,x+y+20t,x+20t$ in units $Ln$, and the
intersection estimate applies also to the extra counting levels.
Here $2H+2t<u-0.000014s$ and
$x-H+20t=u-0.000015s+20t<u-0.000014s$.
Stop copies on overflow and expire at $k^{u-0.00001s}$ affected
sectors. By the grid this removes at most $Pk^{u-0.00001s}$
examples.

On a surviving region put $e_0=p^0-a-s_{\rm field}$.
It has birth slope $P\xi k^{-H}$ by absence of second entries,
the preceding residual estimate and $D=o(\xi k^{-H})$ for
normalization. Give it intervals of radius $P\xi k^{-H}nD$
on $\mathcal C$ and zero elsewhere. By \eqref{eq:learning-distance}
extend by upper cones at retained slope $P\xi k^{-H}$ to
$e=e_0+c$. Then $c$ has that order of birth slope and is supported
on the cover. The starting exterior has $e=p^0-a$ and the
fixed bits have value zero. Continue using the nested exteriors
and raw arm as in Lemma~\ref{lem:p2-smooth-collapse}. This proves
admissibility of $[a-q+e]_{K_1nD}$ with
$a+e=p^0-s_{\rm field}+c$ on the slab.

\paragraph{Constructing the lists at birth.}
Use the permanent ordinary record of signed differences through
birth distance $PR$ in birth units, at the next dyadic probability
radius above $PR/n$ or the top radius. It contains the differences
needed for all the products at this scale, by summing on the
stored paths. Expire before use if the ordinary divergence from
birth on any such record at probability radius $v'$ exceeds
$k^{0.000001s}v'$. Conditional on the starting history the expected
stopped divergence is the entropy drop of that fixed record, by
expanding the log ratio and averaging its birth term. Summing
the drops divided by $v'$ costs $Ln$ by the permanent record
budget in Section~\ref{sec:framework}, including insertions.
Thus these expirations fit the stopped budget.

For each $(z,y)$ draw a record conditional on rejection with
probability $\Prb(G^c)/D$, and a dummy otherwise. At zero
rejection probability use just the dummy. On a record take
the product average of the unsigned disagreements times $nD$,
zero on a dummy. This variable lies in $[0,nD]$ with mean
$v_{IJ}$, without division by $\omega$. With
\[
 m_{zy}=\left\lceil k^{0.00002s+(x-z+y)_+}\right\rceil,\qquad
 a_{zy}=\xi k^{-y}R/10 ,
\]
test whether the average of $m_{zy}$ independent variables
exceeds $a_{zy}/2$. Demand a mark above $a_{zy}$ and none
below $a_{zy}/4$. For either error the multiplicative bound
is $\exp(-\Omega(m_{zy}a_{zy}/(nD)))$, by the lower tail
above the threshold and the upper exponential moment evaluated
at mean $a_{zy}/4$ below it. This exponent dominates every
fixed logarithmic power since $0.00002s>11t$. Thus all entries
are accurate with probability at least half.

For the public reference take half dummy and half birth record.
Write $\mu_{0,\rm rec}$ and $\mu_{\rm rec}$ for the birth
and ordinary record laws, $p_-=\Prb(G^c)$, and $Q_-$ for the
rejected record law (arbitrary at $p_-=0$). The chain rule gives
\[
 p_-\DKL(Q_-\|\mu_{0,\rm rec})
 \le \DKL(\mu_{\rm rec}\|\mu_{0,\rm rec})+
          [-p_-\log p_- -(1-p_-)\log(1-p_-)].
\]
Indeed the extra information about the record in the flag is
at most the flag entropy. The dummy mixing cost is at most
$\log 2$ and the bracket divided by $D$ is $O(\log n)$.
The divergence per draw is therefore at most
$P(1+k^{0.000001s+z-x})$. For an accuracy event of probability
at least half, binary projection gives reference probability
at least $\exp(-2D_{\rm prod}-2)$, where $D_{\rm prod}$ is
$m_{zy}$ times this bound. To make a finite list, enumerate
the masks of mandatory and forbidden entries, all intersecting
parts, and rounded threshold comparisons. One can use the
interior cutoffs $0.45a_{zy},0.55a_{zy}$ for the accuracy
event, so rounding by less than $0.01a_{zy}$ preserves the
factor-four conclusions. There are at most $\exp(n^{O(1)})$
such events. Taking a polynomial times the reciprocal lower
probability independent reference batches misses none with
positive probability by the union bound. Equivalently enumerate
lists and take the first hitting every mask of at least that
reference probability, rounding the required probability down
by a factor two. This search involves birth data alone. The
logarithmic size has power at most
\begin{equation}\label{eq:learning-lists}
 0.00003s+(z-x)_++(x-z+y)_+
 =0.00003s+\max\{(z-x)_+,y,x-z+y\}.
\end{equation}
The middle arm applies in particular when $0<z-x<y$.
Use products across scales and levels, so a single index works
simultaneously on the entire population for the current check.

Split the descriptions as follows. A log size bound of power
$\beta$ means at most $k^\beta$ bits for an index.
\begin{itemize}
\item The large list uses $0.59950\le z\le x+H+0.00001s$
through $y=H$. Its log size power is at most $0.7004$ since
$x-0.59950+H+0.0003s<0.7004$ and the other two arms are at most
$H+0.00001s$ before overhead.
\item The common small list starts at $z=0.00006s$. Through
$z=0.301$ stop at
\[
 y=\min(H,\max(0.000042s,z/2+0.000003s)).
\]
Above this range use $H$ up to the large list. Here
$y-z\le-0.000018s$, using
$H-0.301<-0.0015$ on the upper range. Thus
$x-0.000018s+0.00003s<1+0.00002s$ gives the log size power
$1+0.00002s$.
\item Below $0.00006s$ enumerate local actual marks through
$0.000042s$ and the local cover. For each marked intersection
store its part indices. Every real member belongs to at most
$P$ intersections per scale. The actual count bound and
$0.000042s+0.0000004s<0.000044s$ give local log size power
$H+0.000044s$.
\end{itemize}
Restrict predictions to each copy. Keep nested cumulative unions,
discarding a prediction locally by replacing its entire sequence
by empty sets if any size exceeds $Pk^{H+y+0.00004s}$. The
extra counting levels preserve a correct index on every surviving
copy. Use local cover size at most $Pk^H$.

\paragraph{Truncated coefficients.}
At a scale stopped at $v'<H$, collect the terms unmarked there
in $s_0$ for a correct prediction. Their contrast is at most
$Pk^{-v'}\min(d,k^z)$ by the coefficient bound and the weight
slopes. Since $v'\ge0.000042s$ and $v'\ge z/2+0.000003s$,
division by the linear and square-root arms costs at most
$Pk^{-0.000002s}$ and $Pk^{-0.000003s+\nu}$. The amplitude
is at most $Pk^{0.1505}$, also sufficient on the cap arm.
Extend $s_0$ from off the cover in $D_a(\widehat d)$, with
slope $Pk^{-0.000001s}$ and clamped to this amplitude, obtaining
$t_0$. This is possible by \eqref{eq:learning-distance}.
Write $s_{\rm large},s_{\rm small}$ for the remaining two sums.
The scalar used in the flow comparison is
\[
 z^*=a+e+t_0=p^0-s_{\rm large}-s_{\rm small}+c+t_0-s_0.
\]
It agrees with $p^0$ off both final unions and the cover, and
$v=[a-q+e]_{K_1nD}+t_0$ is admissible. The correction $t_0-s_0$
vanishes off the cover and has $D_a(d)$ slope at most $P$ on
all pairs. The amplitude $0.1505$ here concerns only omitted
terms.

\paragraph{Supports fixed before testing.}
The saved policy consists of a distribution on large indices and
one on common small indices, initially uniform. Freeze the large
distribution throughout an example. Before its readings, for
every possible central copy take the real labels within $3V$
of the sector center in birth position. Let $p_i(y)$ be the
probability under the frozen law that $i$ is in the cumulative
large union through $y$ in this region. Let $R_1,\ldots,R_{13}$
be the successive contraction exponents given by
\[
\begin{split}
 (R_1,\ldots,R_7)&=(0.29975,0.29985,0.3001,0.3006,0.3015,0.303,0.306),\\
 (R_8,\ldots,R_{13})&=(0.312,0.324,0.347,0.392,0.480,0.495).
\end{split}
\]
For $j'=1,\ldots,12$ put $i$ in $S_{j'}$ if for some level $y$,
$p_i(y)\ge k^{-R_{j'+1}+y-0.00002s}$. For $S_{13}$ use
$p_i(y)\ge k^{-(x-y)/2-0.00002s}$. These sets are nested since
$R_{13}<x/2$ and $y\ge0$. Divide the expected count at each
level by its threshold and sum. Including the cover in the
actual copies gives size powers at most
\[
 H+R_{j'+1}+0.00008s<2R_{j'}\quad(j'<13),\qquad
 1.5H+x/2+0.00008s<0.951<2R_{13}.
\]
Indeed the minimum of the twelve numbers $2R_{j'}-R_{j'+1}$
is $0.29960$, above $H+0.00008s$. Put
$l_{j'}(d)=\min(k^{-R_{j'}}d,k^{1-0.0001s})$ and use
\[
 D_m(i,l)=\max\left\{D_a(d),|p^0_i-p^0_l|,
         \max_{1\le j'\le13}l_{j'}^{S_{j'}}(i,l)\right\},
             \qquad K_b=k.
\]
The contracted quantities are computed in the region before
restriction to the atom. On the actual side use $\widehat d$,
$S_{j'}\cup\mathcal C$ and the gap of $[z^*]_{20k}$.

Only training examples require actual installations. Use the
central copy containing the slab within $2V$, tapering its sparse
coordinates linearly from one at $2.3V$ to zero at $2.8V$ in
angular position. Their extra slope is
$O(Pk^{1-0.0001s}/(nV))=o(1)$ by a power. Positions move by
$o(V)$ and the padded windows fit the $12V$ exposure. In a
window of period $r$ in birth units where the field changes
by $r/P$, the maximum taper is at least
$r/(Pk^{1-0.0001s})$ and its variation is $O(Pr/(nV))$,
negligible relative to that maximum. Thus the direct length
and depth give separation at least $rk^{R_{j'}}/P$ and the
equal-slot moving diameter is smaller by the slot precision.
The one-sided contact estimate of Section~\ref{sec:geometry}
costs $P\sqrt{|S_{j'}\cup\mathcal C|}\,k^{-R_{j'}}=o(1)$,
using the displayed strict inequalities. To implement a growing
support use the padded cells of Lemma~\ref{lem:p2-density} at
each dyadic length in the stored direct metric. Start a bundle
when a cell first lies entirely inside the support, then merge
equal-size bundles in binary order. On each bundle use its own
exterior. For contracted distance $a'>0$ one endpoint has depth
at least $a'/2$. At a scale in $[a'/4,a'/2]$ a padded cell of
diameter at most $a'/4$ contains a ball of radius $a'/P$ about
that endpoint. It has been activated, and its containing bundle
retains at least this depth. The direct length is at least $a'$.
Thus the maximum of bundle contractions recovers the required
distance up to $P$, and containment gives the reverse bound.
Rebuild on local distance restart. Size doubling charges each
entry only logarithmically many times between restarts.
The sample grid gives
polylogarithmic overlap. Initial installations and local restarts
cost at most $Pk^{0.951}$ each, with count power $1+0.0018s$
in units $Ln$, and $1+0.0018s+0.951<C-1$. Cover insertions use
the stopped cover bound. None of these copies enters a center
solve or changes a training score.

\paragraph{Temporary deletions and interval repair.}
For each copy start the second distribution at the current common
small prior times the uniform local law. In every iteration delete
a vertex if either cumulative mark probability at some $y$ in
its own distribution is at least $k^{-0.29975+y-0.00002s}$.
Delete also at cover probability at least $k^{-B_*-0.00002s}$
in the second distribution, where
$B_*=\max(0.201,x/2-H+0.001)$. The size bounds divided by the
thresholds give powers
$H+0.29975+0.0001s<0.5994$ and $H+B_*+0.00002s<0.502$.
Compute the free vector and the $D_m$ flow anew.

First extend $w_0$ from good free vertices to the entire atom,
including the cover, in the intermediate maximum using the actual
scalar and active terms but the birth contractions. The prescribed
data fit by off-cover comparability and $z^*=p^0$ there. Call
the clamped extension $w_2$. Off the cover this intermediate metric
is bounded by $P$ times the actual metric. Indeed every actual
exterior witness is off cover and available for the birth
contraction. Compare the direct route or both exterior routes.
On arbitrary pairs the same proof using $d\le P(\widehat d+nD)$
adds at most $Pk^{x+10t-R_1}$, since taking minima and maxima
preserves a uniform additive error. Give $w_2$ intervals of this
radius on the cover and radius zero outside it. Every lower
endpoint lies below the other upper endpoint plus $P$ times
the actual distance. Take the minimum of upper cones and clamp
to obtain $w_1$. This preserves $w_2$ off cover and is admissible
after multiplication by $\lambda$.

For a real edge write $D_e=D_m(i,l)$. Charge $P D_e$ on incidence
with either list, including cover in the small list, once to each
incident list. A dummy edge uses only its real endpoint and needs
only this charge by clamping. On a real edge, the contrast of
$w_2$ is bounded by $P$ times $D_e$ plus the contrasts of
$z^*-p^0$, using $\widehat d\le Pd$ and nonexpansion of clipping.
For $w_1-w_2$ take the smaller of twice the interval radius and
the sum of the two variations. The scalar and active terms are
already bounded as for $w_2$. For the additional contractions the
direct route costs $Pk^{-R_1}d$, leaving on cover incidence only
\[
 P\min(k^{-R_1}d,k^{x+10t-R_1})\le Pk^{0.201}D_a(d).
\]
The three ratios have powers $0.00004s-R_1$,
$x/2+5t+\nu-R_1$ and $x+10t-R_1-1+0.0001s$, all below $0.201$.
The amplitude and slope of $c$ give ratio at most
$Pk^{x/2-H+0.001}$ by the same three arms. Hence add
$Pk^{B_*}D_e$ on cover incidence to the small charge. The only
unpaid terms in $|\Delta_i-\Delta_l|$ are now the two contrasts
of $s_{\rm small}$ and $s_{\rm large}$, by the two scalar clips
and the identity on good labels.

\paragraph{Charging first incidence and the last exit.}
All routes below are chosen from the birth data and the frozen
supports before inspecting any individual prediction. On an
edge first meeting a list at $y'$ let $y$ be the preceding mesh
point, zero initially. Charge zero if there is no incidence.
For either endpoint every contributing coefficient was below
the preceding cutoff, or uses the ordinary bound at zero.
If a scale stopped earlier, its retained terms vanish at both
endpoints unless already marked. Multiplying by the weight slopes
and using bounded overlap gives on the small list the bound
\[
 Pk^{-y}\min(d,k^{0.59950})\le Pk^{0.29975-y+\nu}D_e.
\]
The amplitude arm uses the preceding cutoff at \emph{both}
endpoints. The square-root estimate uses $0.59950/2=0.29975$,
and the linear and cap ratios are smaller. Charge the right
side to this prediction. Its probability at $y'$ is bounded
by twice the deletion threshold on free endpoints.

For the large list the corresponding contrast is bounded by
\[
 P\min(k^{-y}d,nD)\le Pk^{10t}\min(k^{-y}d,k^x).
\]
We keep the $10t$ allowance in the incidence estimate. Start with the
original edge and budget $D_e$. At step $j'$ every remaining
contracted distance on the current edge is at most the budget.
If the direct length $l_{j'}$ fits, pay the direct edge and
finish. Otherwise take the two direct edges to minimizing
exterior witnesses. Their sum fits and is strictly below the
direct length and the cap. Pay them and pass the middle edge
between the witnesses to the next step with triple budget.
For every remaining contraction the middle distance is at most
the old distance plus the two new outer direct lengths, by the
triangle inequality and decreasing direct lengths. This proves
the budget invariant. The ordinary birth length of each outer
edge is at most the incoming ordinary length since neither outer
length is capped. Hence the middle ordinary length grows by at
most three at a step, including the thirteenth.

On every paid direct edge test first incidence on that edge
and charge $P3^{13}k^{R_{j'}-y}D_e$ if incident. This dominates
the contrast by the direct linear arm and
$x+10t-1+0.0001s<R_1-H$ for the cap. At step one the original
endpoints satisfy the deletion cutoff, and at later steps the
incoming endpoints were outside $S_{j'-1}$. The new witnesses
are outside $S_{j'}$. Thus both endpoints have mark probabilities
below $k^{-R_{j'}+y'-0.00002s}$ at $y'$, including the last
step since $(x-y')/2\ge R_{13}-y'$. If a middle edge remains
after step thirteen, its ordinary length $d'$ is at most
$3^{13}d$. Now
\[
 \min(k^{-y}d',k^{x+10t})
 \le k^{(x-y)/2+\nu+5t}D_a(d')
 \le 3^{13}k^{(x-y)/2+\nu+5t}D_e.
\]
For the linear arm use $0.00004s-y\le(x-y)/2$, for the square
root take the geometric mean, and for the cap use
$(x+H)/2+5t<1-0.0001s$. Both endpoints exited $S_{13}$,
so their probabilities are below $k^{-(x-y')/2-0.00002s}$.
Charge this last edge as well. Summing the contrasts on the
route bounds the original contrast by telescoping. A vertex
visited more than once is charged at each actual exit.

Multiply all these charges by the respective flow amounts and
sum. Each list can compute its own charge from its own prediction
and the public flow. For a correct pair the sum bounds
$|g'\cdot\Delta|$ by flow conservation. For either list its own
expected charge is at most $k^{-0.000016s}W'$. Indeed the
incidence probabilities cancel the direct, small and last-exit
powers, with
$0.00002s-0.000002s-\nu-10t>0.000016s$ left before logarithms
and the constant route factor. For the basic incidence charge
use $H<R_1$ and for the cover cancel $B_*$. These bounds apply
to every iteration even though the flow can change.

\paragraph{Two weight updates.}
A zero-cost stop leaves both priors unchanged for the next
example. The following failure counts and unions over copies
apply only if all iterations have positive cost. Declare failure
of an index if its charge exceeds $k^{-0.000002s}W'$. The total
mass of failing indices in each law is at most
$k^{-0.000014s}$ by Markov's inequality. Run
$J=\lceil k^{H+0.00008s}\rceil$ iterations. After each double
the failing second weights and normalize. Do not change the
large distribution. Report a large index missed if it fails
at least $J/5$ times, and a common small index missed if
\emph{some} local completion fails that often. Outside the two
miss sets there is an iteration where neither true description
fails, since fewer than $2J/5$ iterations are excluded. There
$2k^{-0.000002s}W'=o(\lambda W')$, as required.

The missed large mass is at most $5k^{-0.000014s}$ by averaging.
In the second law total unnormalized growth is at most
$(1+k^{-0.000014s})^J$. Every missed common index has a completion
of initial conditional mass at least $2^{-k^{H+0.000044s}}$
whose weight grows by $2^{J/5}$ or more. Summing one such
completion per index gives missed prior mass at most
$2^{k^{H+0.000044s}-0.19J}$. Take unions over the possible
containing copies. The number is bounded up to logarithmic
factors. Between examples double missed large weights and
multiply missed common small weights by $2^K$, where
$K=\lceil k^{1+0.00006s-u}\rceil$, then renormalize each law.
Since $H+0.00008s>1+0.00006s-u$, the two unnormalized totals
grow by factors at most $1+Pk^{-0.000014s}$ and $1+O(2^{-K})$.
Starting uniformly and comparing any single weight with its
total bounds the two miss counts by
\[
 k^{0.7004}+PMk^{-0.000014s},\qquad
 \bigl(k^{1+0.00002s}+O(M2^{-K})\bigr)/K.
\]
Both are $O(k^{u-0.00001s})$ since $u>0.70055$. The bounds
are deterministic and simultaneous, including for the common
indices chosen at the eventual live check. Local completions
can be chosen separately there.

\paragraph{Saving policies.}
Use the permutation experiment of Lemma~\ref{lem:p2-sampling}.
Save the two priors immediately before each draw. On a new
member a saved policy executes the whole within-example rule,
without changing the saved priors. Take the
$\lceil k^{u-0.0000032s}\rceil$-th largest original training
score for the threshold. Retain zero scores in this statistic
and in the saved policies. Even with empty index miss sets,
zero is a rank nonhit unless all members pass. For pressure keep
the original scores. Lemma~\ref{lem:p2-sampling} uses the
predecessor solve power $p_{\mathrm{out}}=h'-f_0$ to bound the
improving population by $Pk^{h'-f_0}\le Pk^p$ before training.
Its unconditional permutation tail therefore costs at most
$P(1+k^{u-f_0+\delta})$ examples. Adding the simultaneous index
misses and overflow exclusions costs in total
\[
 P(1+k^{u-f_0+\delta}+k^{u-0.00001s})=o(k^{u-0.0000032s}).
\]
The extra grid makes the other high examples stationary payments
or successful moving comparisons, giving the asserted count
independently of $h$.

Condition on the number reached on the nonshort branch. Before
each draw mark the top $\delta_*=k^{-0.0000025s}$ fraction of
remaining scores under that draw's frozen policy, rounding up.
The indicator $X'$ that the draw is marked has conditional mean
$p'\ge\delta_*$, so
\[
 \E[\exp((1-1/e)p'-X')\mid\text{past}]
 =e^{(1-1/e)p'}(1-(1-1/e)p')\le1.
\]
Iterating and applying Markov gives probability at most
$\exp(-(1/2-1/e)M\delta_*)$ of fewer than $M\delta_*/2$ marked
draws. Fewer than $\lceil k^{u-0.0000032s}\rceil$ scores strictly
exceed the threshold. A marked draw at or below it certifies
that at most a $\delta_*$ fraction of its then remaining family
strictly exceeds it. Thus at least $M\delta_*/3$ saved policies
counted with repetitions have this property. Draw
$\lceil k^{0.0000033s}\rceil$ policies uniformly with replacement
from the entire saved sequence and use their minimum score.
The probability of missing all certified policies is at most
$\exp(-k^{0.0000008s}/3)$. Restoring at most $M$ earlier members
leaves at most $Pk^{h+0.000002s}\delta_*+M\le Pk^h$ strict hits.
This argument never conditions the draw on the ultimate threshold.

For implementation the weights are powers of two with polynomial
exponents and only exponentially many summands in polynomial
dimension. The probabilities and all membership comparisons are
therefore finite with polynomial bit lengths. Round metric edges
up on a common dyadic grid, then close by shortest paths. At a
positive floor this gives arbitrarily small relative error.
Enumerate transport bases and compare their feasible costs by
homogeneous signs. Use upper dyadic coefficients in the charges
and lower dyadic failure thresholds, with relative errors at most
$n^{-10}$, absorbed by the strict incidence margins. Zero costs
are tested exactly. This procedure makes no oracle calls for
enumerating descriptions.

Finally a single iteration costs $P(k+k^{0.5994a_0})$.
The saved-policy factor fits even separately, and adding
$u+0.000002s$ for sampled work gives the required estimates since
\[
 \begin{split}
 H+0.00008s+\max(1,0.5994a_0)&<a_0,\\
 1+0.00012s+\max(1,0.5994a_0)&<C-1.
 \end{split}
\]
Indeed the separate overhead including saved policies is below
$0.300$, whereas $\min(a_0-1,0.4006a_0)>0.66$.
The joint overhead is bounded by
$x+(0.000015+0.00008+0.0000033+0.000002)s<1+0.00012s$.
On the solver arm $0.5994(5/3)=0.999$ and
$0.5994+0.00012<1.01227$. On the linear arm use
$0.00012<1.01227$.
\end{proof}

\begin{lemma}[Last tuple range]\label{lem:p2-last-tuples}
Suppose $1-0.01s<u\le1+0.00001s$ and $h+b\le2+0.00003s$.
Set $H=\max(0.0000001s,x-u+0.0000001s)$ and define
\[
 \begin{split}
 N_{\rm del}&=\max(0.5-0.007s+1.5H,\ 0.5+0.00003s+H)
                                      +0.0000004s,\\
 Q_{\rm last}&=2H+0.000003s+\max(1,a_0N_{\rm del}).
 \end{split}
\]
There is an untrained tuple test with loss $4$ on surviving
moving nonimprovements. Its separate and sampled query powers
are bounded by $Q_{\rm last}<a_0$ and $u+Q_{\rm last}<C-1$.
\end{lemma}

\begin{proof}
Here $H\le0.0100067s$. Write
\[
 b_s=1-0.014s,\quad B_b=\max(b_s,b),\quad
 K_b=k^{B_b},\quad r_c=0.5+0.008s,\quad r_l=0.5+0.00003s.
\]
Call $b\le b_s$ short and $b>b_s$ long. We give the extra
geometric construction for long slabs first, since the test
must be specified on the birth data.

\paragraph{Local population and linear field.}
In the birth subdivision split a long node also if more than
$k^{1+0.00002s}$ labels are within $30k^b$ of its interval
in birth units, or more than $k^{2+0.00004s-b}$ are within
$k^{1+0.00002s}$ of it. At a fixed depth and band disjoint
intervals charge a label at most $P$ and
$Pk^{1+0.00002s-b}$ times, respectively. Thus the combined
count is at most $Pn k^{-1-0.00002s}$. Both tests stop on
leaving the long range, before terminal size. Keep the ordinary
reservations on visited nodes. Since $nV=k^{1+0.0000108s}$
and positions move by $O(nD+k)$, every fixed enlargement of
a sector meeting a surviving long interval contains at most
$Pk^{1+0.0141s}$ labels, using
$2+0.00004s-b<1+0.0141s$. This includes labels of other bands.

On activation within $100V$ of any such slab install the extra
linear arm $\min(k^{-r_c}\widehat d,k^{1-0.0001s})$ by maximum
with the active metric, extending the plateau to the neighboring
working regions. Include it also on grid and stationary exposures
with the corresponding stationary cap and taper. At period $r$
a contributing gap of size $r/P$ forces separation at least
$rk^{r_c}/P$ after the scalar taper error. For taper value
$\lambda'<1$ divide the separation by $\lambda'$. The height
times the taper slope is power-small, so the multiplier varies
by a negligible fraction wherever this gap is present. Equal
slots give negligible moving diameter relative to that separation.
The one-sided contact factor is at most
$Pk^{(1+0.0141s)/2-r_c}=o(1)$. This is a width measurement
only. Its cap is below the active span and it requires no new
center or clock.

\paragraph{Exceptional sets and angular gaps.}
At levels $0<y\le H$ with step at most $0.00000001s$ take
the permanent ordinary second and rejected third lists through
coefficient $k^{-y}$, the cover and short crossing endpoints,
and the ordinary high supports through that level. Use their
nested unions $S_y$ over the relevant sectors, with smaller
coefficients inheriting all earlier entries. Include the starting
support of the additional comparison copy at $H$. Count also
at $y_e=0.5-0.000005s$ for the long construction. Allow
$Pk^{H+y}$ labels through $y\le H$ and $Pk^{1-0.00001s}$ at
$y_e$. On overflow discontinue the copy, retaining installed
fields and charging a local rebuild. The ordinary supports
fit the latter count by $2y_e=1-0.00001s$. Division of the
ordinary, rejected and cover totals by the first caps costs
power at most $\max(0,x-H)+20t$ in units $Ln$, and the
continuation caps $\rho^{-1}k^{2y}$ for $y\ge H$ give the same
bound with at most another $t$. For the exceptional count use
\[
 x+y_e-(1-0.00001s)+20t<u-0.00001s.
\]
Expire at $k^{u-0.00000004s}$ affected sectors, since
$x-H\le u-0.0000001s$. The ordinary grid therefore loses
$o(k^h)$ members after multiplying by $Pk^j$.

On pairs exterior to $S_y$ the two list tests and normalization
give
\begin{equation}\label{eq:learning-last-exterior}
 |(a-p^0)_i-(a-p^0)_l|\le P\xi k^{-y}d.
\end{equation}
Use $Pd$ everywhere at level zero. For the unrounded angular
positions $q$ we also need, with $A=C/2-0.5-0.0000001s$,
\begin{equation}\label{eq:learning-angle}
 |(q-p^0)_i-(q-p^0)_l|
 \le o(1)|p_i^0-p_l^0|+Pk^{-y}d+Pk^{-A}nD.
\end{equation}
Indeed at each contributing snapshot the permanent lists give
\eqref{eq:learning-last-exterior} there. High supports above
this coefficient vanish on the pair by exterior contraction.
Lower coefficients cost $Pk^{-y}d$ by their direct routes and
off-cover comparison. The raw coefficient is smaller than
$k^{-y}$, and the density term costs $Pk^{-A}(d+nD)$ apart
from the small scalar slope by the density bound of
Section~\ref{sec:geometry}. The snapshot residual has slope
$P\xi$ in this maximum. Move the small multiple of the snapshot
gap to the left and average with the hats, absorbing also
$O(D/V)|q_i-q_l|$. Passive snapshot positions equal birth.
This proves \eqref{eq:learning-angle}, retaining the additive
density error even at intermediate levels. On arbitrary pairs
$|q_i-q_l|\le Pd$ by the full direct routes and the center
residual estimate, absorbing the scalar slope. We use this
last bound at $d<1$ when estimating contracted errors below.

\paragraph{An extra long-slab contraction.}
In the central region of radius $3V$ include all real birth
labels within $5k^b$ of any surviving long interval of this
band, and adjoin $S_{y_e}$ in that region. Denote the union
by $S_{\rm long}$. Keep real labels identified with bits in the
union, using only real exterior witnesses for this contraction.
On the actual side contract by its exterior the direct length
\[
 \min\{ k^{b+H-r_l},\ k^{-r_l}\widehat d+|q_i-q_l|/16\}.
\]
Use a central sector containing the slab within $2V$ and the
coarse plateau through $4V$. Exterior beyond the region costs
the cap by angular separation. For a slab label outside $S_H$,
every interior exterior witness is also outside $S_H$ and has
birth gap greater than $k^b$. By \eqref{eq:learning-angle}
at $H$ either its angular gap is $\Omega(k^b)$ or
$\widehat d\ge k^{b+H}/P$, since $Pk^{-A}nD=o(k^b)$.
Thus on good pairs the actual contraction dominates
\begin{equation}\label{eq:learning-long}
              P^{-1}\min(k^{-r_l}d,k^{b+H-r_l})
\end{equation}
by both direct and exterior routes. On all pairs the direct
route is an upper bound.

Use the padded bundle construction proved above on the growing
union, restarting
also on nearby angular changes and local metric restarts.
Keep the angular summand fixed between restarts, storing
unrounded centers or their fine rational approximations.
Rounding at mesh $\zeta$ changes a direct length, hence also
a depth, by $O(n\zeta)$ and a contracted length by at most
twice that amount. At very small direct distances use just
the unchanged disagreement term for the lower bound. The
exterior depths in \eqref{eq:learning-long} exceed this rounding
error by a power. For growing supports maintain the padded
coordinates in the binary insertion lists of
Section~\ref{sec:geometry}, rebuilding a list when its size
doubles and using the bundle exterior in each depth test.
Each insertion participates in $P$ rebuild work up to the
per-entry cost. The initial lists and full restarts cost
$Pk^{1+0.0141s}$ each. Their power $1+0.000018s$ in units
$Ln$ gives $2+0.014118s<C-1$. Between restarts the insertion
power is at most $\max(1-0.00001s,x+y_e)+20t<C-1$.

We verify the contact estimate for this contraction, where
the whole population bound alone would be too large. At a
crossing of period $r$ the direct and depth tests give moving
diameter negligible relative to separation
$s_*=rk^{r_l}/P$, after subtracting the angular slot variation.
The opposite diameter is at most $Prk^{r_c}$ by the coarse
slots, since $r\le Pk^{b+H-r_l}$ is below the coarse cap.
Put $t'=k^{b+0.5-0.00001s}$ and $r'_0=k^{b+0.299}$.
The latter exceeds both diameters and $s_*$ by powers since
$H+r_c-r_l<0.299$ and $H<0.299$.

A retained ball of radius $4t'$ contains at most
$Pk^{1+0.00002s}$ moving anchors of this crossing. Remove
the $Pk^{1-0.00001s}$ exceptional labels first. The others
are close to surviving intervals and have angular gaps $O(Pr)$.
Their birth distances are at most $Pt'$ off cover. In
\eqref{eq:learning-angle} the term $Pk^{-y_e}t'$ is $o(k^b)$
since $0.5-0.00001s<y_e$. The additive error is also $o(k^b)$.
The birth gaps are therefore $o(k^b)$, so the first population
test at the interval of any one of them bounds all of them.

Partition the anchors at a random radius in $[t',2t']$ in
random center order. Bin by distance to the complement, pooling
the bottom through $r'_0$. With $N'=Pk^{1+0.0141s}$, the
number of moving anchors of depth at most $r'$ is at most
$PN'r'/t'$ simultaneously on the dyadic bins for some partition.
Indeed for a fixed anchor a center that cuts its radius-$r'$ ball
must be in a shell of width $2r'$ and precede every closer
center. Summing inverse ranks in order of distance bounds the
probability by $P r'/t'$. Markov and a union over bins yield
the claim. Cross the two bin lists and bisect the part order,
retaining the original moving side and whole opposite tiles.
Each pair of distinct parts is separated at its first bisection,
with disjoint subproblems at each depth. Diagonal leaves use the
local ball count. Off the diagonal a larger depth $r'>r'_0$
gives separation $\Omega(r')$ even after subtracting the two
diameters. For two bottom bins use $s_*$. Thus multiplying the
one-sided factors by $r$ costs at most
\[
 Pk^{(1+0.00002s)/2-r_l},\qquad
 Pk^{(1+0.0141s+0.299-(0.5-0.00001s))/2-r_l}
\]
on diagonal and bottom pairs, respectively. The other pairs
cost no more since $\sqrt{N'r'/t'}/r'$ decreases and
$r'_0\ge s_*$. Both exponents are negative. Within a bisection
depth and orientation the rectangles are disjoint, so summing
their masses before conditioning preserves the contact bound.
There are only logarithmically many depths and bin pairs.

\paragraph{Halving the tuple family.}
Use the maximum of $\min(D_a(d),K_b)$ and the absolute birth
gap in $D_m$. On long slabs include also the coarse linear
arm on $d$ with its cap and the minimum in
\eqref{eq:learning-long} without the logarithmic divisor.
Cap the real terms at $K_b$ and use dummy distance $K_b$.
Extend $p^0-a$ from outside $S_H$ on the containing working
region, at slope $P\xi k^{-H}$ in $\widehat d$ by
\eqref{eq:learning-last-exterior} and off-cover comparison.
Use zero for an empty exterior. Continue the exterior chain
to the raw arm. With this extension $e$, take
$v=[a-q+e]_{K_1 nD}$ and $z^*=a+e$. Clamp the initial
extension at the absolute displacement bound so the inner
clip is inactive on the slab. Extend $w_0$ as in the common
flow rule with the actual active and scalar terms and, on
long slabs, the actual coarse and contracted terms. The
prescriptions fit by \eqref{eq:learning-long} and $z^*=p^0$
off $S_H$.

On short slabs, and on long slabs at $d\ge1$, an edge exterior
to $S_y$ (any edge at zero) satisfies
\[
 |\Delta_i-\Delta_l|\le
 P\min\{K_b,D_m(i,l)+k^{-y}d\}.
\]
For the scalar use \eqref{eq:learning-last-exterior}, the slope
of $e$ and the absolute birth gap. For the active and coarse
terms use $\widehat d\le Pd$. For the extra contraction the
direct bound uses $k^{-r_l}\widehat d$ and the angular gap
in \eqref{eq:learning-angle}. At $d\ge1$ its additive error
$Pk^{-A}nD$ is absorbed by $D_a(d)$ since
$A-x-10t>0.00004s$. Nonexpansion of both clips and the amplitude
bound give the display. On long slabs at $d<1$, bound the
angular gap directly by $Pd$. Both scalar contrasts are then
at most $Pd$, as are the direct lengths, so the error is at
most $Pd\le Pk^{0.00004s}D_a(d)$.

For a first incidence at $y'$ use the preceding $y$, initially
zero. On short slabs the ratio of the error to $D_m$ is at most
$Pk^{0.5-0.007s-y/2+\nu}$, since
$\min(K_b,k^{-y}d)\le k^{(b_s-y)/2}\sqrt d$ and the
linear ratio is $k^{0.00004s-y}$. The cap at $K_b$ costs a
constant. On long slabs the ratio is at most $Pk^{r_l-y}$.
Through $d=k^{b+H}$ divide by the linear part of
\eqref{eq:learning-long}, and above it divide $K_b=k^b$ by
the cap, giving $k^{r_l-H}$. At $d<1$ the weaker angular
ratio $Pk^{0.00004s}$ also fits because $r_l-H>0.00004s$.
On dummy edges the ratio is bounded by an absolute constant.

Enumerate all tuples of subsets of slab labels with sizes at
most $\lceil k^{H+y'+0.00000002s}\rceil$ at each positive
level $y'$. This contains the actual tuple on surviving sectors,
and its log size is at most $Pk^{2H+0.00000002s}$. Start with
all tuples. At each iteration delete every label in at least
a fraction $\tau_{y'}$ of the remaining sets in some coordinate
$y'$, where
\[
 \tau_{y'}=
 \begin{cases}
 k^{-(0.5-0.007s)+y'/2-0.0000003s},& b\le b_s,\\
 k^{-r_l+y'-0.0000003s},& b>b_s.
 \end{cases}
\]
Dividing the size limits by these fractions and summing gives
at most $k^{N_{\rm del}}$ deletions for sufficiently large $k$.
Recompute the projected base and the flow. With $N_y$ levels
discard every tuple whose incident flow cost in each coordinate
is at most $4N_y\tau_{y'}W'$. The mean in that coordinate
is at most $2\tau_{y'}W'$ since both free endpoints have
frequency below the cutoff. Count dummies only at their real
endpoint. Markov and the union bound discard at least half.
At zero cost stop with the minimizing prescription and score
zero. Otherwise repeat until empty, resetting deletions at each
iteration. For the iteration discarding the
actual tuple, charge each edge at first incidence only. The
preceding ratios times the cutoffs save a power since
$0.0000003s>\nu+0.00000001s$. Edges with no incidence have
zero error. This proves $|g'\cdot\Delta|=o(\lambda W')$ and
hence the payment by the common flow rule.

Use the ordinary frozen rank statistic on this range. After
the finish check first pass all if $r_{\rm in}\le h$, then if
the original domain has fewer than $4\lceil k^h\rceil$ entries.
Otherwise with dyadic inclusion rate
$\pi\in[k^{-j},\min(1,2k^{-j})]$ take the
$\lceil2\pi k^h\rceil$-th qualifying sampled score in decreasing
order, zero when absent. On a fixed table the upper tail on the
first $\lceil k^h\rceil$ members
and the lower tail on the first $\lceil4k^h\rceil$ members
give the positive-threshold witness count and strict-hit upper
bound, respectively, with error $\exp(-\Omega(k^u))$. If the
larger list is absent the upper count is automatic. Use fresh
coins for subsequent evaluation and the auxiliary exceptions
of Lemma~\ref{lem:p2-sampling}.

\paragraph{Checking both query bounds.}
The halving count is at most one plus the binary log size, and
each iteration costs $P(k+k^{a_0 N_{\rm del}})$. Including the
incoming $0.000002s$ allowance gives the asserted upper power
\[
 2H+0.000003s+
 \max\left(1,a_0\left(\max(0.5-0.007s+1.5H,\
                         0.5+0.00003s+H)+0.0000004s\right)\right).
\]
To check it explicitly let $u=1+cs$ and $H=ls$. The two solver
arguments are $1/2+ms$. The values of $m$ at the three
breakpoints are given in the last two columns.
\[
\begin{array}{c|c|rr}
 c&l&m_{\rm short}&m_{\rm long}\\ \hline
 -0.01&0.0100067&0.00801045&0.0100371\\
 0.0000066&0.0000001&-0.00699945&0.0000305\\
 0.00001&0.0000001&-0.00699945&0.0000305
\end{array}
\]
These are the two ends and the bend $u=x$. Each arm with or
without $u$ added is affine on the two intervals. On the linear
arm the separate cost is at most $1+0.0200164s<a_0$ and the
joint cost at most $2+0.0200264s<C-1$. On either solver arm
use $a_0\le2$ on the $ms$ term when positive, and drop that
term when negative. The separate cost is at most
$a_0/2+(0.0200164+2\cdot0.0100371)s<a_0$.
Adding $u$ gives at most
$1+5/6+(0.5+0.0200264+2\cdot0.0100371)s<C-1$.
This retains both solver arms throughout the allowed interval.
\end{proof}

Above $u=1+0.00001s$ use the moving discard of
Lemma~\ref{lem:p2-sampling}. The conditional entrance has
$u=H_s-1=1+0.015245s+\delta_0$ before the incoming mesh allowance.
At unconditional entrance $j=1$ pass all at $u=C-2+5t$ and
retain the birth ceiling
\[
 Pn\rho^5/k=Pk^{C-1+5t}
\]
until a tested tail or an actual size bound takes over. A full
first step gives $h=C-1+5t-\delta=2+1.012268s+5t$.
The initial unthinned path costs at most $Pk^{C-1+j+5t}$,
hence its summed information allowance after multiplication by
$k/n$ is $Pk^{j+5t}$. This charge does not enlarge the improving
population bound, including at the $p=j$ finish. Neither entrance
requires another tuple rule.

\section{Closing Comparisons, Grouped Recovery, Replay, and Contradiction}
\label{sec:closing}

\subsection{Common scale and the two closing comparisons}
\label{sec:p2-comparisons}

Fix a live visit of Section~\ref{sec:p2-process} and freeze its flag $G$.
A probe includes its selection coins and all observations up to its
specified stop. Throughout the proof suppose that no positive-cost probe
has expected gain at least $k/n$ times its expected charge. Thus a probe
of cost $P k^z$ spends at most $P k^{1+z-C}$ in expected potential
decrease. We use this inequality also for a continuation multiplied by
the probability of reaching it. The constants in $P$ (polylogarithmic)
and $L$ (subpolynomial) can depend on the fixed step. In particular,
with $s=a_0-5/3$, $\delta_0=0.997s$ and $C=3+0.01527s+\delta_0$,
\[
 n=k^C,\quad J_c=1+a_0,\quad C-J_c=d_0+0.00002s,\qquad
 d_0=1/3+0.01225s.
\]
We use the parameters of Table~\ref{tab:p2-params}. Every $o(1)$ in a
normalized estimate below saves a power of $k$ for fixed $s$.

\paragraph{Measurements and orders.}
Use probability units until Section~\ref{sec:p2-grouped}. For a prefix
$Z$ write $f_Z(S)=f(Z\cup S)-f(Z)$ on the remaining labels and put
$\Delta^Z(A,B)=f_Z(A)+f_Z(B)-f_Z(A\cup B)$ for disjoint $A,B$.
For an order $\pi$ of the current atoms let $P_C^\pi$ be the union
before $C$, $h_C^\pi=f_{P_C^\pi}|_C$, and $g_C^\pi=h_C^\pi(C)$.
Write $b^\pi$ for the concatenation of the prescribed bases of these
minors. For a tied increment complete its block contiguously in its
fixed order. On retained inputs this does not change its bit pairing.
The base inequalities on the successive minors sum to a base inequality
on the original labels by diminishing returns.

Let $F_{\rm quot}$ be the Lov\'asz extension on unions of atoms, $q$
the rounded positions and $\sigma_q$ the decreasing reference order
with the prescribed tie rule. In each system define
\[
 \Gamma=F_{\rm quot}(q)-\min f,\quad
 \ell(q,\pi)=F_{\rm quot}(q)-g^\pi q,\quad
 \Delta_\pi=f(X)-b^\pi X,\quad
 T_\pi=\mathcal W_{\bar D_*}(\widetilde{g^\pi}).
\]
Here $X$ is the indicator of the minimizing set, juxtaposition denotes
pairing, and $\bar D_*$ is the full payment metric with the dummy and
shortest-path closure. The dummy carries the balancing mass. We specify
the argument when using the truncated birth distance $D_*(d)$ instead.
All four quantities are nonnegative. In a system with a transient
expansion use the same mixed position in the reference loss and in the
transport comparison. In an old order use the corresponding contiguous
expansion at its actual outside prefix.

For a slab indexed by $s'$ with preceding and ending prefixes
$P_{s',-},P_{s',+}$ write $v_{s'}$ for its length, $L_{s'}$ for its
calibrated quotient width and
\[
 A_{s'}=f(P_{s',-})+f(P_{s',+})-2U,\qquad
 A_{s'}^\circ=A_{s'}+2\lceil\log_2(2n)\rceil L_{s'}.
\]
Here $U$ is the least value queried so far. A test for improvement
compares the minimum with the outside prefix included to the incumbent
specified at the start of that test. We keep that result when $U$
decreases. In particular a certified nonimprovement remains one.

Index the width lists by depth, length band and partition. Use the
original atom list and, independently, every eligible provisional
component list of Lemma~\ref{lem:p2-passage}. For a list $\mathcal L$
write $L_{\sigma,\mathcal L}$ for its measured upper width,
$L_{*,\mathcal L}$ for its $H_1$-th largest entry (zero on a short
list), and $\omega_{\mathcal L}=1$ on original lists. On row $c$
round $k^{-d_c}$ up to a power of two for $\omega_{\mathcal L}$,
where $d_c=1-2c+0.0002s$. With $v'_\sigma$ the dyadic length
rounded down, post
\[
 B_{\rm sl}=\sum_{\mathcal L}\omega_{\mathcal L}
     \sum_{\sigma\in\mathcal L}v'_\sigma
                 \min(L_{\sigma,\mathcal L},L_{*,\mathcal L}).
\]
Retain ancestors and use the original endpoint lists for
$T_{\rm end}$ as in Lemma~\ref{lem:p2-birth-res}.

Throughout, $B$ is the single measured sum specified in the proof
of (I). Its window entries are the selected $\omega_I b_I$ with the
strip, omission and terminal allowances below. Use both reference
laws and all copies, counting shared entries once. Post the list
measurements before selection. Construct the candidate profiles,
read each mass before the corresponding piece draw and prepare
the grid and exchange pilots. Select by the unnormalized comparison
below. Post $B$ on the selected profiles and the minimizing bank
caps including corrections. Include every new reading in $U$, update
endpoint sums and complete the live checks. Freeze the resulting
$\Theta$ with the available original thresholds before any draw
priced by it. Repeat this order on replacement. Neither trial
selection nor a later activation recomputes a theoretical width.
Write $g=g^{\sigma_q}$ locally.
At exposure read the old quotient prefixes, their contiguous expansion,
the individual prefixes and the negative set of the old increments,
all at the same outside prefix. On the actual labels denote the old
totals concentrated at their representatives by $g_0$ and the contiguous
increments by $g_1$. Let $M_0$ be the measured old bank cap and $M_c$
the sum of the measured within-slab forest costs of $g_1-g$ and $g_0-g$.
Both differences have zero sum there. Retain the metric entries on the
noncover and add activated coordinates by maxima. Use separate depth
coordinates in different cells, since their codes separate the larger
depth. A cover touch or a change of a retained entry starts a new
measurement. Let $I_q$ integrate the prefix excess over $U$ on the
rounded mixed spans of the transients, with multiplicities given by
their disjoint intervals.

For each original schedule, rank and band let $R_i$ be its threshold,
zero if absent, and $e_i$ its public exponent. Choose dyadics
$k^{-e_i}\le\gamma_i\le2k^{-e_i}$. Put $\epsilon=t/1000$,
$\theta=k^{-3\epsilon}$, $\kappa\asymp k^{-4\epsilon}$ and
$\gamma=0.00008s$. We use one denominator throughout,
\[
 \Theta=B+B_{\rm sl}+k^{-\epsilon}T_{\rm end}
          +\kappa(M_0+M_c+I_q)+\sum_i\gamma_i R_i,\qquad
 \Nav{Y}=\E\left[\left.\frac{\1_{\Theta>0}Y}{\Theta}\right|G\right].
\]
Set the quotient to zero at zero. Replay introduces no new summand.
Brackets average independent activations on a fixed table. Define
\[
 \Lambda=\max\left(n^{-20},
      \max_{\text{family, fixed setting}}\Nav{\langle\Delta_\pi\rangle}\right).
\]
Include both actual systems, their old orders, all intermediate
expansions, references, comparison orders and auxiliary orders, and
every phase, permutation, insertion and tile choice used below.
An insertion may be specified separately in each disjoint window.
The maximum is taken after both expectations.

\paragraph{Zero and precision.}
All distinct sites of $q$ have queried threshold prefixes, including
the two ends. Integration gives $\min f\le U\le F_{\rm quot}(q)$.
Write $x_C=X_{i_C}$ for the representative bit and
$(\mathcal R z)_i=z_i-z_{i_C}$ on $C$. For the reference order,
\[
 0\le\Gamma+\Delta_{\sigma_q}
     =g(q-x)-b^{\sigma_q}\mathcal R X.
\]
The positive distance floor bounds $\|g\|_1$ by $P(M_0+M_c)/d_*$
by charging both endpoints of each transported unit. Here we use
the lower transport bound in Lemma~\ref{lem:p2-bank-sampler},
including the signed correction for known labels. The same
argument applies to $g_1$. On a nonimproving
slab the negative sign mass is the negative minimum of the normalized
minor. Summing these minima costs at most the true slab minimum
in absolute negative mass plus $\lceil\log_2(2n)\rceil L_{s'}$
by assembly. Hence the original sign norm is at most $A_{s'}^\circ$.
For current pieces replace $L_{s'}$ by $L'_c$ and the norm bound
by $P A'_c$ as proved below. Both vanish at zero by reservation.
On improvements a whole-atom agreement gives zero internal pairing.
For a proper tie use its aggregate before completion. Each prescribed
absolute increment is bounded by the corresponding nonhit reading plus
the endpoint and width allowance, by Lemma~\ref{lem:p2-ranks} and the
score bounds below. A zero reading uses the zero-discrepancy order.
Thus for $N_0\le Pk^{a_0}$ improving leaves the extra absolute sum
on admissible blocks is at most
$PkN_0(\sum_i R_i+\poly(k)\Theta)$. In particular this bound does
not require a bound on a canceling pair inside a unanimous block.
Each surviving grouped slab, including one subsequently exposed
as a transient, lies outside the first $H_0$ of its original
endpoint list. Hence $T_{\rm end}$ retains its full $A_{s'}$
with weight at least $v_{s'}/2$.
Since $v_{s'}\gtrsim1/n$, the endpoint sum costs at most
$PnT_{\rm end}\le Pn k^\epsilon\Theta$. All these bounds vanish
at zero. A retained gap debit from the exclusion estimate adds at most
$Pk^{x+2t}\Gamma/n$ and is absorbed on the left. Consequently
$\Theta=0$ implies $U=\min f$ on $G$.

At positive scale the same bounds are polynomial after division.
A change of order costs twice the transported exchange mass in lifted
norm, by coordinate monotonicity. The measured caps and the positive
floor therefore give polynomial ratios also for the averaged orders,
losses and slacks. Record zeros separately. For each positive ratio
use homogeneous comparisons with dyadic multiples of the denominator.
With amplification at most $n^b$ over at most $n^{b'}$ uses take
mesh at most $n^{-b-b'-100}$ and tails at most this small, increasing
the exponents for any further polynomial factors. Zero choices are
always exact. At conditional zero mass greater than $19/20$ return
the incumbent. In all other cases
\[
 \Nav{\Theta}=\Prb(\Theta>0\mid G)\ge 1/20.
\]

\paragraph{Motion on representative readings.}
We give the estimate for both reference laws before using any slack
bound. A draw of logarithmic cost has expected joint divergence rate
$Pk/n$ by Lemma~\ref{lem:p2-potentials}. For retained disagreement
$h$, the two orientations of a signed difference have initial mass
at most $h$ and are in the joint record through radius $O(h+D)$.
On weighting by final flag mass, the expected absolute change of
their contrast is at most
\[
 L\left(\sqrt{h(h+D)k/n}+(h+D)k/n+Dh\right).
\]
Indeed for each mass $a$ changing to $a'$ expand the difference as
$2\sqrt a(\sqrt{a'}-\sqrt a)+(\sqrt{a'}-\sqrt a)^2$ and use
Cauchy--Schwarz. Normalizing costs at most the initial retained
contrast times the expected absolute change of flag mass, at most
$2D$. Retained zero links stay zero.

Write $A$ here for the maximum coefficient exponent of
Lemma~\ref{lem:p2-ramps}. Through $k^{1-0.01s}/n$ divide by the
positive floor $d_*$. From there through $100D$ divide by $h$
and multiply by at most $Pk^{1+0.0000001s}$ from the raw linear
arm. The two square-root powers up to $O(t)$ are
\[
 \frac{1-0.01s+x+1-C}{2},\qquad
 \frac{x-(1-0.01s)+1-C}{2}+1+0.0000001s.
\]
The linear powers are at most $x+1-C$ and
$x+1-C+0.01s+0.0000001s$ up to the same loss. All are negative.
Above $100D$ and through $k^{-1-0.00005s}$ the relative
square-root error is $L\sqrt{k/n}$. The two raw multipliers
give powers $1+0.0000001s+(1-C)/2$ and
$-0.000025s+0.00000001s$ by taking the largest disagreement
in the square-root arm. The clip is inactive here since
$(C+1+0.00005s)/2>2+0.00004s$. The linear and normalization
terms are smaller since $k/n+D=o(\sqrt{k/n})$.

On larger links replace by ordinary motion, at expected absolute
cost at most $O(D)$ by conditioning at the reading. Relative to
the raw distance this costs power
$x-C+(C+1+0.00005s)/2+0.00000001s+10t$,
and at the clip at most $x-C+2+0.00004s+10t$.
Use here the permanent weighted Huber arrays of
Lemma~\ref{lem:p2-potentials}. For each calendar test and dyadic
enlargement register an ordered pair once at first entry before
freezing the experiment, with $T_0=\min(1,2T)$ for its entry
threshold $T$ and weight $1/(nT_0)$. Keep the negative convex
term in $\Phi$ across resets and its nonnegative tangent deficit
in $J_{\rm ord},J^+$ and $J$. Indeed $\phi_b(b_{ij})\le d^\mu_{ij}$
and the ordinary disagreement martingale bounds the expected
remaining unweighted deficits from entry by $T_0$. Thus $n^2$
pairs cost at most $n$ per array, with just $P$ choices of test,
scale and enlargement. In particular the witness bound at curvature
scale $b_S$ and multiplicity $m'$ is
$O(\sqrt{b_S nT_0J/m'}+nT_0J/m')$.
For ordinary motion a maximal coefficient or a successful depth
at the comparable scale costs power $(1-C)/2+A=-0.0000001s$.
If neither pays, the two endpoints have the witnesses of the
last failed list in Lemmas~\ref{lem:p2-density} and~\ref{lem:p2-ramps}.
Use their ordinary estimate at that scale, including the final
scalar list on a clipped edge. The tests include the two fixed
bits, hence also the dummy edges. Taking maxima over the recorded
levels costs a logarithmic factor. These bounds apply separately
on the two systems since each uses its own live positions.

On the old quotient use Lemma~\ref{lem:p2-bank-sampler} at
the current installation. On an intersection $E$ of successive
signatures the displacement $v_E$ is the finer image minus
the coarser image in unit vectors, zero on known-only intersections.
The collected price $y(E)$ is corrected to $g_0(E)$ by the
actual-prefix sort paths. A difference $\lambda(e_i-e_j)$
pays $\lambda(v_{E(i)}-v_{E(j)})$ by doubling a fair signed
endpoint. Subtract the known coefficients sent in mixed
intersections and add their required balanced demands. Thus the
draw uses the old price even after repairs. The lemma's inverse
length error bound and null rule apply before taking fresh draws.
Add $g_1-g_0=(g_1-g)-(g_0-g)$ in the actual metric. On the
actual system start with $g$. The normalized costs of
the draws are bounded by $P/\kappa$ by the measured forests.
On a contiguous expansion each context change has one sign in
each atom. Bisect prefix sums to sample its mass, then bisect
within the selected atom, using $P$ readings. If $Z_*$ is its
incident weight per unit scale, the distance floor and the
first moment of Lemma~\ref{lem:p2-two-samplers} give
$Z_*\le Pn\rho^{O(1)}$, $v_s Z_*\le Pk\rho^{O(1)}$ and
$\E_G[v_s Z_*]\le P\rho^{O(1)}$. Use the path variance bound
at $Pk^{1+0.00001s}v_s$ and the relative threshold
$k^{-0.5+0.000025s}$. Cauchy--Schwarz, bounding the second
moment of $v_sZ_*$ by its maximum times its first moment, gives
the ordinary and rejected square-root costs at most
\[
 P\rho^{O(1)}\left(
 k^{1+0.00001s-(0.5-0.000025s)}\sqrt{k^2/n}
       +\sqrt{nD k^{1+0.00005s} k/n}\right).
\]
For the second term use rejected mass at most $D$ and
$D\le Pk^{1+0.00005s}v_s$. The linear terms are at most
$P\rho^{O(1)} k^{2+0.00005s}(k/n+D)$. These vanish since
$1+0.00001s-(0.5-0.000025s)+1<C/2$ and
$x+1+0.00005s+1<C$ with room for the displayed losses.
In particular the motion costs above are power-small even
after the normalized draw multipliers.

We first bound the measured widths by the largest expected order slack.
The argument uses the order and threshold constructions of
Zhu~\cite{Zhu26}. We give the comparisons for the present probes.

\begin{lemma}[First closing comparison]\label{lem:p2-comp1}
At a live no-gain visit,
\[
             \Nav{B+B_{\rm sl}}\le P\rho^{-1/2}\Lambda+o(1).
             \tag{I}
\]
\end{lemma}
\begin{proof}
\textbf{Original widths.}
Work at one depth and length band. For each node clip its measured
width at the last of the $H_1$ winners. The sum with the
dyadic length weights $v'$ is the corresponding payment. A node's fraction is at
most $1/H_1$ even when all positive widths are equal. A short list
pays zero. Omit disturbed nodes, both transient lists, nodes with an
improving descendant, and failures of the relative and alignment
watches. By length packing, the birth tail and the watches of
Lemmas~\ref{lem:p2-birth-res} and~\ref{lem:p2-align} the deleted
counts have powers at most $2+0.00003s,a_0,1.6$, all strictly below
$C-1-0.00001s$. Use the original clipping denominator throughout.
On each original and component quotient store an actual witness
$Y_0$ and its complement from independent fair masks. For maximum
symmetric width $D'$ the fair width $Z$ has mean at least $D'/4$:
pair complementary halves of a maximizing set, then complementary
halves of its complement, using submodularity of the symmetric
cut and nonnegativity at each step. Since $Z\le D'$,
$\Prb(Z\ge D'/8)\ge1/7$ for $D'>0$. Keep the largest of $P$
trials. On simultaneous success its width is at least $1/32$ of
the upper pilot, which is at most $4D'$. Skip zero width. On a
remaining node subtract the reference lift. One of the stored
sides has residual at least $1/64$ of the pilot. Use the bounded
residual in width units of Lemma~\ref{lem:p2-align},
with forest target $\tau=\rho^6v'/P$, $v/2\le v'\le v$.
In particular if $W_1$ is its support on the unit ordinary Lipschitz
ball, the two aligned lower bounds before subtracting the negative
extension are $\tau$ and $W_1/(P\sqrt k)$. The subtracted term is
$O(v)+Pk^{-0.60}W_1$ by the ordinary contrast watch. The maximum
pays $\rho^6v/P$ after this subtraction.

Draw proportionally to the clipped payments divided by $\Theta$,
padding by a null outcome and enforcing the $P/H_1$ path cap.
The signed endpoint and joint posterior estimates in
Lemmas~\ref{lem:p2-stars} and~\ref{lem:p2-align} apply at the fresh
start. For removal of rejection choose in each disjoint node the
worst pair in each distance bin. These pairs form a matching on
each table, so the expected rejected fraction on the draw is at
most $PnD/H_1$ by summing the rejected mismatch indicators divided
by distance before averaging. After observations use the expectation
of the maximum to bound the maximum of the expectations. Since
$x+10t+1+0.00001s-C<-1-0.015s$, Markov at $k^{-0.55}$ leaves a
power-small failure and $k^{-0.55}\sqrt k\,k^{0.0001s}=o(1)$ on
success. Undo the normalization by the width. The clipped-to-actual
ratio is at most one and the successful charge is at most $P\rho^{-6}$
times normalized reference residual. On disjoint nodes those residuals
sum to at most the reference slack by prefix tightness and diminishing
returns. This pays the original lists.

\paragraph{Component lists and installed pieces.}
Fix a row and one disjoint list. Charge a touched boundary, an
improving descendant or a failed component contrast watch at its
clipped share, at most $P/H_1$ after normalization. The counts
above and $1+2c\le1.94<C-1-0.00001s$ make their sum power-small.
Use the forced rectangle of Lemma~\ref{lem:p2-passage} on the
stored side of $Y_0$ with larger residual. Draw before deleting
exceptions with the discounted clipped weights. The information
and rejection failures cost at most
$Lk^{0.26-d_0}+Pk^{0.55}nD/H_1=o(1)$ on this law.
The successful retained residual pays
$v_\sigma L_{\sigma,\mathcal L} k^{-1+2c-0.0001s}/P$.
Multiplication by the clipped-to-actual ratio and the discount
therefore costs at most $Pk^{-0.0001s}$ times that residual.
The ratio is zero at zero width. The disjoint residuals sum to
at most the corresponding reference slack by contracting all
earlier blocks before evaluating each increment. Sum separately
over depths, rows and bands. This gives
$\Nav{B_{\rm sl}}\le P\rho^{-6}\Lambda+o(1)$.

For installed intersections use $L'_c$ of
Lemma~\ref{lem:p2-passage}. Sorting by the two identifier strings
takes any piece order to a common order. Each stable bit promotion
changes the price in one-norm by at most twice the corresponding
original or component width. Comparing the orders placing a
tested union first and last proves the piece width bound. On
nonimprovements split a single sign block by the bits of the
target piece order. Its initial norm is at most $A_\sigma$.
At a depth the split widths sum to at most $L'_c$ by testing
the union of the promoted halves and its complement. Thus the
sign norm is at most $P A'_c$, where $A'_c=A_\sigma+P L'_c$.
For each installation the losing reservations give
\[
 v_\sigma A'_c/\Theta\le
 P(k^\epsilon/H_0+(1+k^{d_c})/H_1)\le Pk^{a_c-C},
 \qquad a_c=2-2c+0.0003s.
\]
Use the installation slot also for a copied field, charging the
partition on which its arguments were fixed. The $P$ folds,
copies and incident periods give only logarithmic multiplicity.
Here $N_c+a_c=2.56+0.0013s$ on the first row and
$3-c+0.0014s<C$ later. In particular all current-piece charges
of size $Pv_\sigma A'_c$ sum to $o(\Theta)$ by a power.
Original reservations alone are used for the old quotient,
the birth scores and the contiguous transient comparison.

\paragraph{From fields to consecutive lists.}
For a field $z$ use the centered width
$J_q(z)=F_{\rm quot}(q+z)+F_{\rm quot}(q-z)-2F_{\rm quot}(q)$.
A common translation of $z$ cancels. On a dyadic span $a$ center the
field at $a/2$, obtaining $\phi$, and continue with $|\phi|$ on the
half span. Put $R=2a$. At level $t'$ form the masks
$T^\pm=\{q\pm\phi\ge t'\}$, $K=T^+\cap T^-$ and $V_\pm=T^\pm\setminus K$.
Integration of the four sets gives
\[
 J_q(\phi)-J_q(|\phi|)
       =\int_{\R}\Delta^K(V_+,V_-)\,dt'.
\]
Use this identity after scaling the successive signed folds by
$c_j=1+j\eta_0$, starting at $j=0$, with dyadic
$\eta_0\asymp\log^{-2}(2n)$. Write $v=c_j\phi$ locally.
Then $|v|\le0.26R$, and the next field up to sign and translation
is $(c_{j+1}/c_j)|v|$. Convexity makes its width at least that
of $|v|$. Include the scaled terminal field. At the final lattice
span $a'=\zeta$, $R=2\zeta$, the absolute value is constant
but the signed fold can still contribute. Sweep it exactly
on every kept window.
The enlargement has boundedly many position sites even on the
half mesh, and the centered fold takes only the two possible
values $\pm\zeta/2$ before scaling, regardless of ties. Thus
there are boundedly many score changes and no raw collar
separation is required. At an earlier stop charge the residual to the
separating list of Lemma~\ref{lem:p2-ramps}. In detail, on a
persistent stop the amplitude above $K$ is $O(K')=o(K/P)$,
and below $K$ the scaled direct Lipschitz bound applies.
On a short stop use the base list. Absolute value preserves
the bound, $c_j\le2$, and rounding costs $O(\zeta/d_*)$.
Choose the initial sparse multiplier small enough for the
width comparison of Proposition~\ref{prop:zhu-imports}(4)
even after these factors. Thus the terminal charge runs from
persistent to short to base, with no reverse dependence.

Divide the level line into $[jR,(j+1)R)$, separating the two parities.
Enlarge each by $R/3$ at both ends. Outside the enlargement both
masks agree with the exterior reference prefix. Inside it take $K$
first, then $V_+,V_-$ consecutively, then the rest. A window meeting
a grouped slab of length $v$ at $R<v/\rho$ sees only that slab by
midpoint separation. Post $R L_{s'}$ there on the original
system and $R L'_c$ on installed pieces. These bound the omitted
integrals by complement feasibility. Let $\omega_I$ be the public
list multiplier rounded up to a dyadic, one on unweighted lists.
Write $O_{\rm win}$ for the sum of these entries with weights
$\omega_I$, counting at most a constant number per fold and site.
Indeed the two identifier passes give
$vL'_c\le P(1+k^{d_c})B_{\rm sl}/H_1$ independently of
endpoint allowances. Thus $O_{\rm win}\le P B_{\rm sl}/\rho+
P B_{\rm sl}\sum_c k^{N_c+a_c-C}/\rho$.

\paragraph{Profiles on short supports.}
Use an exact sweep when both the elementary pieces and the
occupied sites fit the budget, in particular for the binary
floor fields. Here is a strip option
for an unscaled supported fold with exterior value at an extreme
(use $c_j=1$ throughout a family measured only by these strips
and exact pieces). Orient the exterior at $c'=R/4$ by reflection.
In the enlargement minor let $e$ be its value minus its
reference greedy base, and write
\[
 A_y=\{q+\phi\ge y\},\qquad B_z=\{q-\phi\ge z\},\qquad
 e_+(y)=e(A_y),\quad e_-(z)=e(B_z).
\]
Split $I$ in halves and at $q_i\pm\phi_i,q_i\pm c'$ on
the support. In a resulting run $[a',b']$ the first mask
deletes a fixed subset from the tight prefix at $y-c'$
and the second adds a fixed subset to the prefix at $z+c'$.
The residual of a deletion $D'$ from a prefix $P'$ is its
greedy price less $f(P')-f(P'\setminus D')$ in this minor.
It decreases on shrinking $P'$ by diminishing returns.
For additions the inequality reverses. Thus $e_+$ decreases
and $e_-$ increases, both weakly.

On a strip $[l,t']$ in the run take the two masks
$A_{t'-},B_{l+}$, using interior limits. Write $H$ for
their four-corner mass and $H^0(y)$ for the mass with both
thresholds $y$. For $l<y<t'$,
\[
 0\le H^0(y)-H
 \le e_+(y)-e_+(t'-)+e_-(y)-e_-(l+).
\]
Indeed $B_z\setminus A_{y'}$ is fixed throughout the run
for arbitrary $z,y'$ in it. On the exterior this follows
from the half length $2c'$ and on the support from the
breakpoints. The mass is the marginal of this fixed set
at the intersection less its marginal at $A_{y'}$, minimized
by these endpoint choices. On passing to the endpoints the
union is a prefix with fixed deletions and the intersection
a prefix with fixed additions. Both residuals can only
decrease, proving the upper bound by subtraction. The two
sides still have opposite signs of $\phi$ because on the
support they are unchanged and exterior entries can occur
only on the positive side.

Choose a sufficiently small inverse logarithmic power $\eta'$.
Subdivide dyadic shells from each end of the run into
$O(1/\eta')$ strips on the score lattice so that each strip
is a single cell or
$t'-l\le\eta'\min(l-a',b'-t')$. Single cells are exact.
A downward jump of $e_+$ at $y$ contributes at most its size
times $\eta'(y-a')$ to the integrated error. For $e_-$ use
$\eta'(b'-y)$. By nonnegativity the sum is at most $\eta'$
times the integral of the two residuals, bounded by the
centered width of the fold in the enlargement minor.
This uses only $P$ strips per support breakpoint. In either
measurement the integrated sum of the two actual mask residuals
is at most that of the two original ones, and all positive
piece lengths are at least $R/n^{O(1)}$. The total error over
the folds and parities will be absorbed below.

\paragraph{Profiles for stopped trees.}
In families requiring stopped profiles use the following rule
where an exact sweep exceeds the budget. This excludes the
final lattice fold.
Use a dyadic piece fraction $\tau$ equal to a sufficiently small
inverse logarithmic power. Write $\mathcal J_I$ for the sum
of the ordinary centered widths in the enlargement minor,
including the scaled folds, the separating fields and grid
fields. We need a comparison uniform in the offset.

On the raw line before flattening take the two domains giving
strict positive and negative $v$ after rounding. They are
separated by $R/P$ by the flat intervals of
Lemma~\ref{lem:p2-ramps}, since at these earlier folds rounding
preserves the flattened midpoint. Use collars of radius one
quarter this lower bound.
Define $z$ to be the corresponding sign through the inner half
of either collar and decrease its magnitude linearly to zero
on the outer half. Let $b$ increase linearly from zero on
the domains to one at the inner half-radius and stay one
elsewhere. Omit empty collars. Thus $b$ is supported on
$v=0$, and $|z|=1$ wherever $b<1$. The functions $Rb,Rz,R|z|$
have Lipschitz constants at most $P$ in the payment distance
by the raw comparison, including the scalar taper. Include the
exterior argument for a support. All exterior scores then have
a common offset from $q$.

Divide $I$ into $1/\tau$ pieces of length $\tau R$. Take a
common uniform offset in a piece and let $y$ run over the
resulting points. Use masks
\[
 T_y^\pm=\{q\pm(v+2\tau Rz)\ge y\}
\]
with intersection $K_y$, union $U_y$ and four-corner mass
$H_y$. The enlargement still contains every change. Uniform
origins here and on the grids can use midpoints of a common
dyadic subdivision: round collar values on a sufficiently fine
inverse-polynomial lattice, preserving the plateaus and strict
domains, and include all score breakpoints as cell boundaries.
The induced error in Lipschitz constants is bounded by twice
the rounding mesh divided by $d_*$. Thus integrals of the
step functions are exact. Use the same discretization for
stopping tests, with mesh smaller than the least tested length.

Let $H^0$ use the unmodified pair $q\pm v$. For every offset,
\[
 \int_I H^0(t')\,dt'\le\sum_y\tau R H_y+P\tau\mathcal J_I.
\]
Indeed at a level $t'$ in the piece of $y$ first replace $q$
by $q+(t'-y)b$. At $b_i=1$ membership now tests $q_i\ge y$
before adding the bump. Elsewhere the shift left to cover is
at most $\tau R(1-b_i)$, and the bump has magnitude $2\tau R$
and the prescribed sign. Both old sides survive. Common
members and nonmembers can enter a side, but cannot pass
directly to the opposite common status. Putting the former
members first on their respective sides, then the old sides,
then the former nonmembers, exhibits the old rectangle with
its true prefix inside the new one.

For the cost of the replacement integrate total variation as
$q$ runs through $q+ub$, $|u|\le\tau R$. Only neutral labels
move. At entry the absolute change in mass is at most the
marginal at the intersection less that at the union, since
the other two marginals are between them. Order simultaneous
entries consistently. Substitute $t'=q_i+ub_i$ for each entry,
extending the nonnegative bound to the whole line. Its integral
is at most
\[
 \int_{-\tau R}^{\tau R} b\cdot(g_-(u)-g_+(u))\,du,
 \qquad g_\pm(u)\text{ greedy at }q+ub\pm|v|.
\]
Persistent ties use the entry order. For the local extension
residual $E=F_I-g_I$ at the reference greedy base, convexity
gives $E(q+ub\pm|v|\pm\eta Rb)\le P\mathcal J_I$ with either
sign independently. Use weight $c_j/c_{j+1}$ on the next
field and the remaining weight on the bump, choosing $\eta$
an inverse logarithmic power small enough for the separating
list comparison after division by this remaining weight, then
$\tau\ll\eta$. The subgradient inequality bounds
$R|b\cdot(g_\pm(u)-g_I)|\le P\mathcal J_I$, proving the claim.
The identical convex combination with $2\tau R|z|$ gives
\[
 \E\sum_y\tau R(e(K_y)+e(U_y))\le P\mathcal J_I
\]
by integrating the residuals at $q\pm(|v|+2\tau R|z|)$.
The constants in the two error bounds are independent of
$1/\tau$. The mass $H_y$ itself is paid explicitly.

For either construction denote the actual masks by $T^\pm$.
Write $b_I$ for the sum of piece lengths times their four-corner
masses. If positive, choose a piece proportionally to these products,
reject when $RH_I<b_I/2$, and otherwise take the largest dyadic power
of two $p_I\le b_I/(2RH_I)$. Here $H_I=\Delta^{Z_I}(U_I,V_I)$ for the
resulting sides and $Z_I$ includes the entire preceding exterior
and the intersection. Rejection has probability at most $1/2$
by summing the rejected piece lengths times $b_I/(2R)$.
The minimum piece length implies $p_I\ge n^{-O(1)}$, and
$b_I/2\le 2Rp_IH_I\le b_I$. A zero profile sets $p_I=0$ and keeps the reference order.
For signed slots use upper masks of $q\pm z$ with uniform
grid origins independent across slots, including a plain grid. These grids
are separate from the exchange paths below. If the mesh is $u$ and
there are $m_z$ gridded fields, the count $C_i$ satisfies
$|uC_i-2m_z q_i-\mathrm{const}|\le2m_z u$ by cancellation.
Sort stably by decreasing mask key $2\1_{T^+}+\1_{T^-}$ and then
by decreasing count, reversing the sign priority for the other
direction. Equal counts on a side form a group. Within a group
collect equal slot signatures into tiles in fixed interior order.
For a mesh fraction $0<\chi\le1$ there are at most $P/\chi$
groups for $u=R\chi/P$.
Take $\chi=1$ for full grids. Keep the original signature tiles
for calibration. Permute whole tiles within a free group, with
the reference order inside each tile, and insert the opposite
list at any such boundary, including both ends. A fixed list
keeps its internal order. Every pair of resulting orders agrees
on the restriction to each tile, also after interleaving.
Inactive windows retain their original order.

For clarity, the energy controlling these choices is the sum of
$R$ times the two mask residuals and $u$ times all grid residuals
against the local reference base. The first two residuals sum to
$H_I$ plus the residuals on the intersection and union. Integrating
the grid shifts gives the centered widths of the gridded fields
since a boundary has intensity $1/u$. For exact and strip
profiles $b_I\le\mathcal J_I$ by dropping the intersection
and union residuals. On stopped profiles keep the $H_I$
part separate and use the preceding offset estimate.
Conditional on a positive profile, summing any nonnegative
trial cost $V$ over pieces of length $l'$ gives
\[
 \E[\1_{\rm accept}p_I V]\le
 \sum_{\rm pieces}\frac{l'H_I}{b_I}\frac{b_I}{2RH_I}
                  \E[V\mid\text{piece}]
 \le\tfrac12\E_{\rm uniform}V,
\]
omitting zero masses on the left of the last inequality.
Here the uniform average weights pieces by $l'/R$. On a strip
the two endpoint residuals are bounded by the corresponding
residuals at every interior level by deletion and addition
monotonicity. Thus their length weights give the integral bound
without randomizing the endpoints. Apart from $p_IRH_I\le b_I/2$
the expected accepted activated energy is at most $P\mathcal J_I$.
This cancellation is used only for energy.

\paragraph{Loss and sampling caps in a window.}
Write $E'$ for the energy. We add a stopped-block charge $D_I^*$
defined below and put $V'=\mathcal J_I+E'+RH_I+D_I^*$. Use full
grids ($\chi=1$) in the following construction. We keep
$1/\chi$ in the permutation bound to exhibit its dependence
on the number of ordered groups. Encode the keys by
$u(C_i+\beta Y_i)$ with $Y_i$ the mask key and $\beta$ the
first integer strictly above the public upper bound on
$\max C_i-\min C_i$ plus $R/u$. Fix this bound over all
allowed batches of the window by the count estimate above,
reserving zero entries for absent fields.
The residual sum for these masks with their coefficients in
the score is at most $PE'$ initially and falls by the gain
in the score, since the set values are fixed.

Align a binary interval of length $O(R)$ with the enlargement
and bisect the position line, suppressing empty nodes. Descend
to every occupied site only for an affordable exact sweep or
by reusing a common tree already stored to that depth. At a
single occupied site always stop and sort on the tied minor
with zero position loss. Otherwise stop on a block of length
$l$ when every signed score is farther than $8l$ from every
relevant boundary, including the two chosen masks.

For sparse strips start with the common tree stopped for the
grid slots. After choosing the strip trace only the supported
sites and its two exterior boundary paths, including their
$8l$ neighborhoods at each depth. Prepare newly exposed siblings
with their actual preceding sets. On the remaining multisite
blocks both added masks are constant. Reuse the stored bound
for the old grid cuts, which persists under subdivision as
shown below for support changes.

Here are the bounds on the multisite stopped blocks $A$. Use the
joint signature of all grid slots and the two prescribed bits.
Let $d_A$ be maximum symmetric width on unions of these tiles
in the actual prefix minor, and put $D_I^*=R\sum_A d_A$.
For a mask at $y$ on score $q+w$, the same cut and its complement
inside $A$ are upper cuts on $q+w/2,q-w/2$ at $(q_A+y)/2$
and $(3q_A-y)/2$ for block center $q_A$. Twice the two gaps
are the old gap plus $q-q_A$ and its negative plus $3(q-q_A)$,
so the margin suffices. Sum the two nonnegative residuals over
all candidate blocks at a fixed depth, dropping the stopping
condition after this substitution. The Jacobian in absolute
value is $1/2$. The grid has boundary intensity $1/u$. Only
for the random offset of a stopped profile do we use intensity
$1/(\tau R)$ for the prescribed masks over \emph{all} pieces.
The two deterministic strip endpoint masks contribute zero
on these blocks and use no uniform-origin estimate.
The half fields are controlled by convexity,
using half the original field and half the small collar bump.
Disjoint local residuals sum to at most the full residual by
diminishing returns at reference prefixes. Thus after summing
depths the expected $R$ times the sum of these symmetric cuts
is at most $P\mathcal J_I$. A digit of a slot is a symmetric
difference of boundary masks. Uncrossing a cut and a complement
bounds the sum of widths of the two differences by the sum of
the two widths, hence symmetric difference is subadditive.
Stable sorting on the digits coalesces any two tile orders,
at one-norm cost at most twice the cut width per pass. Testing
a union first and last proves $\E D_I^*\le P\mathcal J_I$
even for a piece selected after seeing all masses.

Sort a stopped block stably by the key in one comparison on
its signature quotient, preserving all tile interiors. In fact
the change in position pairing is at most $P R d_A$ by the
same digit sorts (compare to a common sorted order), and the
transport cap follows from the representative argument below
with this loss. For the measured loss use $PR$ times the
width pilot on the signature quotient, which upper bounds
$d_A$ and is at most $4d_A$ on success. Even initially
interleaved tiles have identical internal subsequences in
the two orders. The key residual decreases. At a node with
sorted runs $G_1,\ldots,G_b$ and $H_1,\ldots,H_{b'}$ of
constant key exchange strictly inverted pairs $G_i,H_j$
at round $b-i+j$. At that round $H_j$ has already passed
the intervening later left runs and $G_i$ the intervening
earlier right runs, by the sorted order of the children.
The pairs are adjacent and disjoint. Work at one tree depth
in parallel. For an exchanged pair of mass $c_D$ put $t_D=R$
if its mask keys differ and $t_D=u$ otherwise. The gain is
at least $t_D c_D$. The span is $O(t_D)$, since for equal
mask keys the original position order is opposite to the
strict count order, and the counts approximate the positions.
Thus $O(\sum_D t_D c_D)$ is a measured upper bound on the
position loss at every merge boundary, at most $PE'$.

On any disjoint constant-key runs the sum of the local grid
residuals times $u$ is at most the remaining weighted residual
by diminishing returns. In one run let $e'$ be its sum without
the factor $u$. It is invariant under internal reordering since
the counts are constant and the total price is fixed. Couple
two orders agreeing inside each signature tile. For $m'$ grid
masks promote the same independent uniform mask stably in both
orders at each of $\lceil4m'\log(2n)\rceil$ steps. For zero masks
there is only one tile. Each step changes each price vector by
expected one-norm $2e'/m'$ by the grid identity. Each pair of
distinct signatures separates at a step with probability at least
$1/m'$. With probability at least half all such pairs separate
and the two resulting orders agree. The triangle inequality
therefore bounds the original distance by $Pe'$. Testing a union
of tiles first and last shows that the maximum symmetric width
$d_G$ on tile unions satisfies $u\sum_G d_G\le PE'$.

Use the augmented payment distance $D_+$ on representatives plus
twice the common tile diameter bound $r_G=Pu$ on distinct tiles.
For a unit potential $p_C$ in this enlarged distance, the function
$\min_C(p_C+D_+(i,i_C))$ is unit Lipschitz on labels and differs
from $p_C$ on tile $C$ by at most $3r_G$, by the triangle
inequality. Any tile order can be obtained by stable promotion
of its rank bits from low to high, costing at most $2d_G$ in
one-norm per pass. Thus the potential replacement error costs
$P r_G d_G$. Collecting tiles costs position loss at most
$P u d_G$ by the span bound. The two orders attaining each
local transport diameter can be realized simultaneously in
disjoint runs. The layered bound of Section~\ref{sec:zhu-imports}
applied to these concatenations now bounds the sum of the
diameters by $PV'$. On initial position ties use individual
labels, zero diameter error and zero position span.

For a merge pair use the joint tile quotient of its runs.
Its width is at most $d_G+d_{G'}+2c_D$, since restoring the
two sides stably from either extreme order changes the tested
price by at most $c_D$. To realize either extreme, first
order within each run and then interleave. This last operation
costs $O(t_D c_D)$ in position loss. For the final crossing
use the same diagonal rounds on the two side lists, now with
$t_D=R$ and $\sum_D c_D=H_I$. At each layer the position
loss and remaining weighted residual are at most $PV'$,
including changes of score at most $PRH_I$ during this last
crossing. Hence the same diameter proof applies on the joint
quotients. There are only logarithmically many layers up to
fixed logarithmic powers.

For each such minor and quotient install the actual grid cap of
Lemma~\ref{lem:p2-two-samplers}. Contract zero distances, retain
the prescribed interiors and skip quotients of size at most one.
Locally write $D$ for the quotient payment metric, $\mathcal D$
for the transport diameter of the quotient greedy bases and
$U$ for the first dyadic scale above the $D$-diameter. For the
$1$-Lipschitz coordinates of Proposition~\ref{prop:zhu-imports}(7)
with $D_{ij}\le C_v\max_a|v_i^a-v_j^a|$, draw one uniform phase
$X_a\in[0,U)$ per coordinate per trial, independently across
coordinates. On both paths use
$\lfloor(v_i^a+X_a)/u\rfloor\bmod 2$ at every scale $u$, halving
from $U$ through the first scale below $\min_{D_{ij}>0}D_{ij}/C_v$.
Pass through the coordinates in fixed order at each scale,
stably placing zeros before ones inside each current parent.

At $U$ each span is less than one period, so equal parity forces
equal strip indices. A strip of index $r$ at $2u$ has just the
children $2r,2r+1$ at $u$ with this same phase. Parity separates
them and intervening refinements preserve containment. Thus each
pass parent lies in one strip of width $2u$ per coordinate
below the top scale and has diameter at most $2C_vu$ at every
scale. The final spans are below the least positive separation
divided by $C_v$, so each last parent is a singleton. The common bits
and fixed interiors give identical terminal orders.

For the ideal phases, $X_a\bmod u$ is uniform on $[0,u)$ since
$U/u$ is integral. Removing the integer periods can only
complement the bit, preserving the full symmetric cut $D_f$.
Integrating over one period counts each threshold once, so
subadditivity under symmetric difference of threshold masks
and transport duality give
\[
 \E[uD_f(\mathrm{bit})]\le
 \int_{\R}D_f(\{v^a\ge y\})\,dy=F(v^a)+F(-v^a)\le\mathcal D.
\]
For $m\le P$ passes put $H_l=D_f(\mathrm{bit}_l)$ and
$H=\sum_l u_lH_l$. Linearity gives $\E H\le m\mathcal D$.
Keep the least measured $H$ and its bits over $P$ independent
whole trials. Markov bounds the probability of exceeding
$2m\mathcal D$ in one trial by $1/2$, with $H=0$ almost surely
at zero diameter. Thus the diameter bounds give total cap at
most $PV'$ outside the amplified tail.

For each coordinate partition $[0,U)$ at all $ru-v_i^a$ in
range over $r\in\Z$, labels and scales. The $O(n\sum_u U/u)$
public breakpoints are polynomially many by the aspect bound.
All bits are constant on each open interval. Choose by length,
rounding the cumulative law once per coordinate per trial, and
use one interior phase throughout. The sum of endpoint errors
fits the mesh reserve. Every rounded choice preserves nesting,
the parent bound and the common terminal order. Each calibration
uses $P$ four-corner calls and homogeneous comparisons.

Use this very $H$ in the enclosing mixture. Include activation
and outer weights in $\alpha_i$ and sample proportionally to
$\alpha_i H_i$, so the cap ratio is one. Zero cuts have only
zero cells. Check the full cut and its share before restricting
the installed grid to an inversion or sampling an endpoint. The
identity in Lemma~\ref{lem:p2-two-samplers} therefore loses no
coefficient on a valid trial, even for a partial crossing.
The endpoint prefix includes earlier members inside its tile.
There are $P$ runs and run pairs per visited tree node, each
with $P$ readings irrespective of the number of labels. For
sparse strips only traced nodes and newly exposed siblings
need preparation below the root.
For a partial crossing use the full-crossing prefix of each
pair of groups. Its inverted cells have the same two strict
prefixes in the partial order and in this pairwise calculation.
Thus the signed samples add to the actual change, with the
correct outside sets. The measured loss includes the merge
bound, sixteen times the collection caps since
$|q_i-q_j|\le16D_+(i,j)$, and $O(RH_I)$.

\paragraph{Work before activation.}
At a full construction of a stopped profile, for each fresh choice
of grid origins and profile offset count the union of the paths for
\emph{all} candidate pieces before drawing one. The count is
public. At length $l$ each exceptional label is near a grid or
profile boundary with probability at most $Pl/R$ by the two
intensities above. If there are $N$ exceptional labels, counting
the children of nonstopped parents therefore costs in expectation
at most
\[
 P\min(1+R/l,1+Nl/R)\le P(1+\sqrt N)
\]
per depth apart from the plateaus. Each plateau contributes $P$
nodes per depth, since its score has slope between $1/2$ and
$3/2$ up to lattice error, and each boundary has preimage of
length $O(l)$ through lattice resolution. On a plain exterior
there is just one such term per score. The deterministic lattice
bound is $P(1+R/\zeta)$. The slope assertion uses the plateau
spacing of Lemma~\ref{lem:p2-ramps}. Only the scalar tent
varies there, and the logarithmic spacing dominates the
fold factor and the slopes of $Rz,Rb$ on the collars.
Discard a choice above sixteen times
the resulting public bound, increasing the constant for all
depths. This costs probability at most $1/16$ under the original
offset law. No density bound is being asserted after selection
by mass. For the common strip tree use only the grid intensity
in this work test. Each selected exterior boundary adds boundedly
many nodes per depth including siblings and margins, uniformly
in the strip, since its exterior score is a translate of $q$.

Read the four corners for every piece before sampling, hence
$O(1/\tau)$ calls in a stopped profile, or $P$ per breakpoint
in a strip sweep. Form partial sums of length times mass. A
binary descent by homogeneous ratio coins draws the required
piece, with no further value queries. Comparisons to $b_I/2$
and the dyadic tests for $p_I$ take $P$ signs. A rejected draw
is charged the whole preparation cost. On acceptance let $C_I$
sum the measured transport and loss bounds. In $p_I C_I$
the explicit $p_I RH_I$ terms are at most $P_0 b_I$ for a
fixed public logarithmic power $P_0$. The remaining upper
bound has expectation at most $P\mathcal J_I$ by the grid,
block and activation estimates. With probability at least
$1-1/2-1/16-1/4$ a trial is accepted within the size bound
and has this remainder at most four times its expectation,
apart from pilot tails. Include the identity for a zero profile.
Repeat independently $P$ times and minimize
$p_I C_I-P_0 b_I$ among admissible trials. Thus the selected
trial satisfies $p_I C_I\le P(\mathcal J_I+b_I)$.
Use the same precision for the ratio coins as above, coupling
each to its ideal coin outside the allocated tail.

\paragraph{The posted sum and its comparison.}
Let $\mathcal J$ sum the ordinary centered widths on all systems
and copies, including the scaled folds and grid lists. Let $d$
bound the number of fold levels plus one, $m$ the number of
families counting copies and grids and $A\ge2$ a power of two
bounding the terminal and auxiliary comparison factors. Before
fixing the quadrature meshes take $K_{\rm win}$ the next power
of two above $(4Adm)^6$. Count shared measurements once and put
\[
 S_{\rm win}=\sum_{I\ {\rm kept}}\omega_I b_I,\qquad
 S=S_{\rm win}+O_{\rm win},\qquad B=S+S+2K_{\rm win}S.
\]
Use dyadic piece lengths. The same outer list weights apply
to $\mathcal J$, both width comparisons, $O_{\rm win}$ and
the error sum. They leave the raw $b_I$ in the piece law and
trial comparison unchanged. Each selected branch gives one
linear form. For exact fold integral $Q_I$ on $I$ put
$E_{\rm err}=\sum_{I\ {\rm kept}}\omega_I[Q_I-b_I]_+$. Then
\[
 \mathcal J\le K_{\rm win}(S+E_{\rm err}),\qquad
 E_{\rm err}\le \mathcal J/(2K_{\rm win}).
\]
Indeed summing from each starting fold repeats each integral
or terminal at most $d$ times. The base list ends at zero.
Substitute the terminal bounds successively on the short,
persistent and auxiliary lists, each substitution costing at
most $Adm$ including multiplicities. This gives the first
inequality since $d(1+Adm)^3\le K_{\rm win}$. For the second,
disjoint enlargements at each parity sum their local widths
to at most the global widths by the minor inequality. Choose
$\eta',\tau$ so each error coefficient after summing all layers
is at most $1/(4K_{\rm win})$. The error constants precede
this choice. Thus $\mathcal J\le2K_{\rm win}S$ and
$E_{\rm err}\le S$, verifying the posted allowances.

For the reverse bound include the actual selected window fields.
On each piece of length $l'$ take the minor on the two sides
after the intersection and exterior, with its actual center $q$,
and the field $2R\1_{V_+}$. Write $\mathcal J_{\rm win}$ for
the sum of these widths with weights $\omega_I l'/R$. The two perturbed
orders put the positive side first and last, with the same
orders within sides. Their difference on that side is the
piece mass $H_y$. Their two losses at $q$ sum to at most
$\operatorname{span}(q)H_y$, since the reference interleaving
partitions the full grid into its two inversion sets. Thus the
width lies between $RH_y/3$ and $2RH_y$ since the span is at
most $5R/3$. Empty sides contribute zero. These comparison
fields require no further folding. Consequently
$S_{\rm win}/3\le\mathcal J_{\rm win}\le2S_{\rm win}$, and
pointwise on valid measurements
\[
 B/P\le\mathcal J+\mathcal J_{\rm win}+O_{\rm win}\le PB.
\]
The selected directions matter because a collar can enlarge
a mask. At zero all the nonnegative summands vanish together.
Summing the selected cap bounds with the same $\omega_I$ gives
$\langle\ell(q,\pi)\rangle\le PB$ and the same bound for
activated exchange caps. It remains to bound $S_{\rm win}$.

\paragraph{The local residual and its jump.}
Fix every public setting, including the band, direction and phase.
For an active interval with rectangle union $Y$, exterior prefix $Z$
and parent activation $p_I$, put
\[
 D_I=\frac{p_I}{\Theta}
   \left(f_Z(X\cap Y)-\sum_{C\subseteq Y}h_C^\pi(X\cap C)\right),
 \qquad \sum_I\E[D_I\mid G]\le\Lambda.
\]
Indeed the bracket is nonnegative by diminishing returns. Make each
active interval a single block and leave the other atoms separate.
Replacing the local values by their bases only increases the total
slack. Average the resulting inequality over activations. The prefix
of a block depends on the sets of earlier blocks alone. We may
therefore maximize each local \emph{mean} over insertion cuts separately
in this inequality. The proof still holds on replacing the inner
sum by the actual lifted price on the rectangle.

For a cell $(C,D')$ use the prefix $Z'$ consisting of $Z$ and the
two strict side prefixes. Put $c_{CD'}=\Delta^{Z'}(C,D')$ and
$w_{CD'}=p_I c_{CD'}/\Theta$. Moving $C$ behind $D'$ increases
the first residual by $w_{CD'} j_{CD'}$, where
\[
 j_{CD'}=
 \frac{\Delta^{Z'}(X\cap C,D')-\Delta^{Z'}(C,X\cap D')}{c_{CD'}}.
\]
The ratio is zero for zero mass. Both numerator terms lie between
zero and the denominator by diminishing returns. With the lifted
residual the jump is the difference of two weighted bit averages.
Indeed the decreases on $C$ and increases on $D'$ have one sign
on each side by monotonicity, and each sums to $c_{CD'}$.
This uses the same internal rule in the two contexts. Each jump
depends only on the two strict prefix sets and the current cell.
Reversal negates it. Summing the masses first along one side and
then the other telescopes to $H_I$, independently of either order.

\paragraph{Splitting the rectangles.}
Use $s_d$ for a lower bound on opposite distances $d^G_{ij}$ and
$\delta=s_d/\log^4(2n)$ for the moving tile diameter bound. We explain
the localization used for a population $N$ with at most $M'$ points
in any ball of radius $4t'$ and $t'\ge s_d$. Cross the ordered
groups by the grid of their pairs. When grouping is needed on only
one side, leave the other list fixed. Singleton indices on that
list locate consecutive subrectangles by prefix readings only.
Neither a bisection nor its conditioning permutes the indexed
entries. Even if the cut goes through a tile, restricting either
interleaving to that tile gives the fixed subsequence, so no
singleton refinement is calibrated or priced by a tile width.
For two freely orderable groups
choose a random ordering of their anchors and a common radius uniform
in $[t',2t']$. Assign each anchor to its first covering center. For a
ball of radius $2r$ to be split the first relevant center must be
within $2r$ of the radius. Sorting centers by distance from the ball
center, the one of rank $i$ must precede all earlier centers. Thus
the split probability is at most $4r(1+\log n)/t'$. Bin the distances
to the complement of the resulting part dyadically from $s_d$ to $t'$,
pooling the tails. By Markov and a union bound choose a partition
with at most $PNr/t'$ anchors per bin of radius $r$. Public search
over the finitely many orders and critical radii suffices.

Cross pairs of bins, ordering both sides by part. Bisect the part
index. From $A_1 A_2 B_1 B_2$ cross $A_2,B_1$, recurse in parallel
on $A_1,B_1$ and $A_2,B_2$, then cross $A_1,B_2$. A diagonal leaf
uses at most $M'$ movers. An off-diagonal rectangle with larger bin
radius $r$ has separation $\gtrsim r$ and size at most $PNr/t'$,
using the original separation in the bottom bin. Repartition its
two sides afresh before crossing them. This preserves the exterior
prefix and total mass. A second off-diagonal rectangle of larger
radius $r'$ has both separations, and hence
\[
 \frac{P\sqrt{Nrr'}}{t'\max(r,r')}\le\frac{P\sqrt N}{t'}.
\]
Use separate phases for the two successive bin pairs, depths,
directions and diagonal stops. In a phase the intervals are disjoint.
The two recursive descents take logarithmically many four-corner
readings, selecting each child proportionally to mass. This proves
the localization factor $P(\sqrt{M'}/s_d+\sqrt N/t')$ once the
one-sided estimate below is proved.

\paragraph{One draw and the rank identity.}
Write $m_I=p_IH_I/\Theta$, $m=\sum_I m_I$ and
$\bar m=\E[m\mid G]$. Skip zero masses. Draw a window proportionally
to $p_IH_I$ and descend its actual grid, bisecting consecutive
rows and columns proportionally to the four-corner masses. The
probability of a cell for fixed orders and table is $w_{CD'}/m$.
No knowledge of $X$ is used. Use homogeneous ratio coins with the
precision specified above, including the descent decisions in the
transcript. The original $m$ alone needs a recorded oscillation bound.
Errors in its replacement by $\bar m$ are at most twice this oscillation
for tests bounded by two. Reduce the mesh also by the largest reciprocal
separation and number of phases before using this estimate.

Choose uniform independent tile permutations in each free group. Fix the
table and numbers $U_a$ on the tile anchors before these permutations,
with $|U_a|\le1$ and $\sum_a U_a^2\le K_1^2$ in each group.
In a group of length $l$ let $D_j$ be the local residual with the
opposite list inserted after tile $j$, including $j=0$.
For permutation $\pi$, $F_j=D_{j-1}-D_j$ is the sum of the weighted
jumps in tile $\pi_j$. Thus $F_j$ depends only on $\pi_j$ and its
unordered predecessor set. Put
\[
 c_{jh}=\begin{cases}
  2h/j-1&h\le j,\\
  2(l+1-h)/(l+1-j)-1&h>j,
 \end{cases}
 \qquad R_j'=\sum_{h=1}^l c_{jh}U_{\pi_h}.
\]
The diagonal is one and the entries strictly on either side sum
separately to zero. Conditional on the indicated tile and set, each
side is uniform. Consequently $\E F_j U_{\pi_j}=\E F_j R_j'$.
The end rows have sup norm at most one and the difference of successive
rows has sup norm at most $b_j=\max(2/(j+1),2/(l+1-j))$, by subtracting
the two fractions.

For a row of sup norm $b$ let $Y$ be the centered sum, $Y'$ the
sum after interchanging two independent uniform positions, allowing
a repeat. Direct averaging gives
$\E[Y-Y'\mid\pi]=2Y/l$ and
$\E[(Y-Y')^2\mid\pi]\le8b^2K_1^2/l$.
By exchangeability, for an integer $p\ge1$,
\[
 \E Y^{2p}=\tfrac l4\E[(Y-Y')(Y^{2p-1}-(Y')^{2p-1})]
 \le4(2p-1)b^2K_1^2\E Y^{2p-2}.
\]
The inequality uses the derivative bound at the larger absolute
endpoint. Iteration and Markov give tail at most $2^{-p}$ at
$4pbK_1$. The end means are bounded by $K_1$ and difference means
vanish. Take a sufficiently large multiple of $\log_2(2n)$ for $p$.
Outside an arbitrarily small inverse-polynomial tail we have end
bounds $PK_1$ and successive bounds $PK_1 b_j$.

Apply the rank identity before restricting the permutations or
conditioning on the draw. Sum by parts,
\[
 \sum_j F_jR_j'=D_0R_1'-D_lR_l'
                       +\sum_{j<l}D_j(R_{j+1}'-R_j').
\]
On the tail bound the left side by $nm_I$ summed over groups.
Otherwise use the right side and remove the restriction by
nonnegativity of the $D_j$. At fixed permutations use the simultaneous
maximum of the local means. Since $2+\sum b_j=O(\log(2l))$, for the
sampled jump $j_{CD'}$ put $Z_1=j_{CD'}U_a$ on one side or
$Z_1=j_{CD'}(U_a-U_b)$ on two sides, with $a,b$ the respective
anchors. Reversing the grid gives the second term with its minus sign.
Averaging over the retained table, draw and permutations gives
\[
 \bar m\,\E Z_1\le(PK_1/\chi)\Lambda+n^{-50}\bar m.
\]
The absolute mesh error is absorbed using $\Lambda\ge n^{-20}$ and
$K_1\ge n^{-1}$, enlarging $K_1$ if necessary. For localized phases
divide the jump test by its phase separation and sum on the same
draw law. This uses the original mass even when the masses of the
children were learned in the probe.

\paragraph{Posterior lower bounds.}
For the cheap probe Lemma~\ref{lem:p2-potentials} gives simultaneous
relative disagreement error $\omega$ with retained mean at most
$P(\sqrt{k^{x+13t}k/n}+k^{x+13t}k/n+D)=o(1)$.
The ordinary signed record on paths through radius
$Pk^{0.5+0.00001s}v$ determines the event of a split of a whole
participating atom. Indeed the signed differences on its connecting
paths recover every difference from its representative. At birth
the forest estimate and the live split watch give probability at most
$Pk\rho^6v$. Projecting the ordinary divergence $J$ onto this one
event, the inequality $(p'-p)^2\le2\max(p,p')uJ$ at registration
radius $u$ gives
\[
 p'\le 2p+O(uJ)\le P(k\rho^6v+k^{0.5+0.00001s}vJ).
\]
At posterior flag mass at least $1/2$ double this bound. On smaller
flag mass the flag charge is $\gtrsim1/D$, so the probability costs
$PD\,\E J^+$ for joint charge $J^+$. Even divided by the conditional
floor this is negligible for a cheap probe. This calculation uses
one split event, with no factor for the number of path edges.

On lists with $Pk\rho^6v=o(s_d)$ the jump differs from $X_i-X_j$
by at most twice the split indicators for the two atoms, for
representatives $i,j$. On a singleton moving side its product with
$2X_i-1$ is nonnegative, since the opposite term lies in $[0,1]$.
When an opposite nonsingleton has split bound $o(d^G_{ij})$, restrict
to $\omega\le1/4$ and a small ordinary charge. There the product
has conditional mean at least $d^G_{ij}/2$. Elsewhere use zero as
lower bound. Moving from the representative to the anchor costs
at most $2(1+\omega)\delta$ in conditional mean. Taking
$U_a=2X_a-1$ therefore gives $\E Z_1\gtrsim s_d$ and $K_1=\sqrt N$.

For two sides, at each scale $t'=s_d,2s_d,\ldots$ through one
partition all anchors of a rectangle together by the preceding random
center rule at radius uniform in $[t'\log^2(2n),2t'\log^2(2n)]$,
independently of the probe. Put $U_a$ equal to $X_a$ less its part
mean. Its square sum is at most the sum of minority counts.
Match the minority injectively into the majority in every part.
The retained matching bound starting at $4s_d\log^2(2n)$ gives
$K_1=P\sqrt{nt'}$, using the trivial count above radius one.
The product $(X_a-X_b)(U_a-U_b)$ is always nonnegative and equals
the disagreement indicator in a common part. For
$t'\le d^G_{ab}<2t'$ the separating probability is at most
$2(1+\log n)/\log^2(2n)<1/2$. Replace the jump by $X_a-X_b$,
paying twice each split and within-tile mismatch. Divide by $t'$
and sum. The distance bands partition the same transcript space,
so the relative losses on those bands sum to at most $\E\omega$.
The additive errors sum geometrically to $o(1)$ after division by
$s_d$. For each class $\mathcal C$ within one list multiply
the resulting estimate by its common outer weight
$\omega_{\mathcal C}=\omega_I$, obtaining
\[
 \Nav{\sum_{I\in\mathcal C}\omega_I b_I}\le \omega_{\mathcal C}
 \begin{cases}
 PR\sqrt N\,\Lambda/(\chi s_d)&\text{one moving side},\\
 PR\sqrt{n/s_d}\,\Lambda/\chi&\text{two moving sides}.
 \end{cases}
\]

\paragraph{Short mixed contacts.}
For a lifted crossing let $s_d$ separate all opposite individuals
and take moving diameter at most $s_d/\log^{10}(2n)$.
On long exact contacts $ns_d\ge k^{2/3-0.01101s}$ the registration
factor is at most $P(1+nD/k^{2/3-0.01101s})$. The full reading
costs $Pk^{a_0}$ including classification and the two sign chains,
and
$x-(2/3-0.01101s)+J_c<C$ even with $10t$ added.
Thus the simultaneous comparison works after this reading.
Use the same argument with the cheap cost on contiguous lifts.

For shorter contacts first use the moving anchor $i$ alone.
Bisect an opposite contiguous expansion into consecutive pieces.
The difference between the two prefix marginals, before and after
the moving block, is the sum of the changes up to that prefix by
tightness. These changes have one sign. Select a piece by their
masses, skipping zeros. Within a selected exact piece $B'$ retain
its conditional actual jump law. For a contiguous individual lift
sample the individual by these known jump weights first and take its
singleton as a conditional index in that order. The two prefix
readings do not install a new order. On the moving side use
the full marginal jump law.
The product of these two laws is an admissible coupling, since only
the difference of their means enters. In particular there is no
conditioning of the moving marginal on an opposite bit.

When an exact grouped lift occurs, the activation margin puts the
short contact off the cover. Indeed a covered site within the local
height cap would have exposed the grouped site, and separation by
the global margin puts the contact in the preceding long case.
Consequently ordinary and retained distances compare within constants.
Let $j_0$ minimize $d^\mu_{ij}$ in $B'$ and set $d'=d^\mu_{ij_0}$.
The initial rejected disagreement there is at most $(1-c_0)d'$
for an absolute $c_0>0$. The rejected opposite split is $o(d')$
by the piece watch and $d'\gtrsim v/(P\rho)$.
Apply the joint square-root bound to these events on the first
reading at radii $P(d'+D)$ and $P(k^{0.5+0.00001s}v+D)$.
The linear cost divided by $d'$ has mean at most
$P\rho(k^{0.5+0.00001s}+nD)k/n=o(1)$ and the square-root cost
is bounded by its square root up to constants. Thus except on a
vanishing fraction their sum is at most $(1-c_0/2)d'$.
The comparisons hold simultaneously before choosing the cell.

Read the exact weights now. By the tower property and Markov,
with conditional probability at least $1-(1-c_0/2)/(1-c_0/4)$
the two rejected masses still sum to at most $(1-c_0/4)d'$.
This bounds the rejected disagreement to \emph{every} opposite
member. The ordinary simultaneous lower estimates
$(1-c_0/8)d^\mu_{ij}$ fail with probability $o(1)$ by
$Pk^{J_c-C}=o(1)$. On the intersection the retained disagreement
mass is $\Omega(s_d)$ for every such $j$. On the complement the
anchor product is nonnegative. Finally the replacement of the
moving anchor by its jump costs at most twice the maximum posterior
moving mismatch, of mean at most
$P\E(1+J)s_d/\log^{10}(2n)$, with the diameter chosen smaller by
any additional slot logarithms. Equivalently apply the ordinary
relative bound $O(1+\sqrt J+J)$ before dividing by the initial
flag mass. This proves the one-sided estimate without a split
hypothesis on the moving tile.

\paragraph{Substitution of the contact parameters.}
For the stopped masks opposite sides require opposite signs
of $v+2\tau Rz$. Hence their arguments lie in opposite
domains or their collars. The two collars together use at
most half the strict-domain gap. Thus the same pre-flattening
separation, up to a factor two, applies to the measured
rectangles. In the sparse case the exterior argument stays
in its own sign class and an opposite argument differs from
it by $\Omega(R)$ before the small sparse multiplier, using
the exterior extreme and the slope bound. The two threshold
inequalities allow an extra $4\tau R$ in the scalar gap,
absorbed by choosing $\tau$ below the separation tolerance.
Before the final lattice fold, opposite signs straddle a dyadic
midpoint of the original coordinate. The flat interval at each subdivision has
relative length $1/(100(1+\log_2(a_{\rm initial}/\zeta)))$.
The product of the remaining fractions is bounded below by a
constant, so before flattening the gap is at least $R/P$. At
$R=2\zeta$ use the exact sweep and the positive distance floor
in (i) below, without a raw gap assumption. Equal signed slots,
by subtraction, have payment diameter $Pu$. Choose the logarithmic
mesh divisor larger than the separation losses times $\log^{12}(2n)$.
The following checks specify which of the preceding tests is used.

\begin{enumerate}[label=(\roman*)]
\item At $R\le8d_f$, $d_*\le d_f\le2d_*$ the binary slots separate
distinct sites. Only singletons remain by the omission rule.
Use $s_d\gtrsim1/(n\rho^2)$, giving $PR\sqrt{n/s_d}\le P\rho^{-2}$.
For a raw contact invert the increasing raw bound at $R/P$,
rounding the inverse down dyadically. The square-root arm gives
$R\le Pk^{-0.00000001s}\sqrt{s_d/n}$ and the linear arm gives
$s_d\ge k^{1+0.0000001s}R/P$. Thus $Pk\rho^6v=o(s_d)$
by $v\le\rho R$. The same inverse comparison controls tile diameter
since decreasing the argument by a factor $\lambda\le1$ retains
at least $\lambda$ times either arm. A clipped raw coordinate is
bounded by the raw arm. Below its cap the same inverse works, and
at a plateau use the inverse at the attained height. A taper alone
cannot supply the pre-fold gap since its scalar slope times $O(R)$
is $o(R/P)$. This gives the two-sided saving also for the clipped
fields and their sector copies.

For an active sector write
\[
 D_a(d)=\min(k^{-0.00004s}d,k^{-\nu}\sqrt d,k^{1-0.0001s}),
 \qquad \nu=0.0000001s.
\]
Its unscaled height is at most $L_a=k^{1-0.0001s}/n$.
The working plateau and the following taper of length $V$
lie inside the $12V$ exposure with a buffer of order $V$.
Since $L_a/V$ is power-small, variation of the multiplier
across the enlargement contributes $O(R L_a/V)=o(R/P)$.
A supplying gap therefore requires $R\le P\lambda L_a$,
where $\lambda$ is the larger incident multiplier. The whole
window lies in the individual region, and the multipliers
differ by $O(R/V)=o(\lambda/P)$. For the actual stationary
copies use the same test with their own caps and taper lengths:
$k^{b-0.00003s}/n$ against a constant fraction of $v$ on a
long transient and $k^{1-0.00009s}/n$ against
$k^{1-0.00004s}/n$ on a repaired interval. On the former the
mixed sites lie in the middle half, so any supplying contact
is internal. On the latter let $W$ be the taper length and
$H$ the cap. If the window met the exterior of the exposed
enlargement then $\lambda=O(R/W)$, contradicting
$R\le P\lambda H$ since $PH/W=o(1)$. Thus the single
enlargement including its incident slabs suffices, also at a
clipped domain end. The old midpoint copy has no such
individual field. A replicated old slot crossing a current
piece uses the mixed reading below, with separation to every
opposite individual as in Lemma~\ref{lem:p2-passage}.

Bin by dyadic multiplier and take $s_d$ at the first height
$R/(P\lambda)$ of $D_a(nd)/n$, rounding the inverse down.
At the cap use its first attainment. The supplying gap gives
this lower bound for cross distances. On either side equal
slots bound the same transform times the same multiplier by
$Pu+o(R/P)$ by separation and the variation estimate.
For $0<\alpha<1$ the transform at $\alpha s_d$ is at least
$\alpha$ times that at $s_d$. Thus choosing the slot divisor
large enough gives the required logarithmically smaller
diameter, also on the capped arm. There is no atom split on
the individual lists. We get
\[
 R\le P\lambda k^{-\nu}\sqrt{s_d/n},\qquad
 PR\sqrt{n/s_d}\le P k^{-\nu}.
\]
For the crowded correction use instead
$\min(k^{-c_{\rm lin}}nd,k^{c_{\rm cap}})/n$ of
Lemma~\ref{lem:p2-ramps}. Its $20V$ plateau and $V$ taper
are inside the $100V$ individual exposure. The same inversion
gives $s_d\ge Rk^{c_{\rm lin}}/(P\lambda)$ and
$nR\le P\lambda k^{c_{\rm cap}}$, hence factor at most
$Pk^{(c_{\rm cap}-c_{\rm lin})/2}$.

\item For a density scale $S_{\rm dist}$ write
$A=C/2-0.5-0.0000001s$ and let $d_i$ denote its reduction index.
A coefficient of size $c'\le k^{-A-d_i}$ gives
$R\le Pc'\min(d^G_{ij},S_{\rm dist})$ on a basic contact.
For an extended truncation use its extended span in this bound.
Indeed the angular gap is $O(R)$, and the additive error
$Pk^{-A}D=o(\zeta)$ since $A>x+15t$. Bin tiles by maximum
coefficient and use the larger class as mover. At a comparable
coefficient, the separating coordinate and the coefficient coordinate
together control $c'\min(d^G_{ij},S_{\rm dist})$ within logarithms
by subtracting their products. This proves the tile condition at
$s_d=R/(Pc')$ and also $s_d\gg k\rho^6v$. At the minimum coefficient
use the raw inverse whenever raw dominates. In particular
$2A>2+0.01525s$ gives raw dominance through that birth power
on the untruncated square-root arm.

The local product population is $\lceil n/k^{1+0.000001s-2d_i}\rceil$.
The one-sided factor on a diagonal is therefore at most
$Pk^{C/2-A-d_i-(1+0.000001s-2d_i)/2}=Pk^{-0.0000004s}$.
For the scalar terminal population $\lceil n/k^u\rceil$ the
last index is $0.5+0.0000003s-u/2$, or the starting index if
larger. The exponent is at most $-0.0000002s$. This covers a
scalar-only list and a product radius above one.

\item For consecutive radii let $q_{\rm in}$ be the list's first
index, $z$ the preceding radius power and $d_{\rm next}$ the next
transition index. Use the two partitions at
$t'=k^z S_{\rm dist}/10^5$ within the next population, processing
the largest radius first. The suffix minimum supplies the next
coefficient at the same endpoint, at least the incoming coefficient
times $k^{d_i-d_{\rm next}}$ up to constants. Write $d_j=d_{\rm next}$.
Dividing the incoming slot tolerance by this lower bound gives
at most
\[
 Pk^{d_{\rm next}-q_{\rm in}+\eta_i}S_{\rm dist},
\]
with $\eta_i=0$ on the ordinary arm. On the extended arm the
incoming span includes $k^{\eta_i}$. At a radius transition
$\eta_j>\eta_i$, so the bound lies below the next truncation
$k^{d_j-q_{\rm in}+\eta_j}S_{\rm dist}$ by a power and bounds
the actual tile diameter. For unequal classes first separate smaller tiles
having no individual near a larger anchor within $t'/P$.
They use the larger movers at separation $t'/P$. For each remaining
tile choose a near individual as anchor. The next coefficient there
is comparable by the logarithmic taper and scalar bound, so the
same diameter estimate holds on both sides. Apply the two
partitions with the preceding separation at the bottom. At the
next diagonal repeat on the smaller radius. The off-diagonal and
far factors are bounded by
\[
 Pk^{C/2-A-q_{\rm in}-z-(1+0.0000006s-2d_{\rm next})/2+\eta_i}
\]
including the incoming padding. At a jump
$d_{\rm next}-q_{\rm in}=z-0.0005s$. The offset is no larger
at a shortened scalar end or on the ordinary steps through
$0.0054s$ with $z=0.006s$. Since $\eta_i\le0.000003s$, the
radius slack $z-(d_{\rm next}-q_{\rm in}+\eta_i)$ is at least
$(0.0005-0.000003)s$. The displayed exponent is the negative
of this slack minus $0.0000002s$, leaving room for $P\rho^{1/2}$.
This also covers an early row whose opposite separation is
certified only at an outer radius.

\item For a supported coordinate of slope $r$ the exterior contraction
uses $\min(l_{ij},h_i+h_j)$ with
$l_{ij}=r\widehat d_{ij}+|c_i-c_j|/16$ and $h_i$ the distance to
the exterior in this length. Here $\widehat d$ is the stored
representative distance. Split by depth and use a side supplying
depth $\Omega(R/P)$ as mover. Equal slots on that side force the
direct short route. A shallow opposite vertex can be replaced
by its exterior witness within the depth error. Absorbing the
scalar part gives $s_d=R/(Pr)$ for the resulting crossing.
Apply the overflow test of Lemma~\ref{lem:p2-centers}
before use also to each passive copy, on the union including
all propagated ordinary and rejected entries. At the first
size above $\lfloor K_r\rfloor$, $K_r=\rho^{-1}r^{-2}$,
activate and take a fresh snapshot, clearing the lists before
rebuilding. Charge the first excess with the cleared entries.
These sets of insertions are disjoint between resets at that
sector and scale, with bounded sector overlap and $P$ propagated
scales. A passive copy is made only until activation.
When $K_r<1$ even one entry triggers and no mover is allowed.
A local contact meets only constantly many supports of that
spacing by the taper and height test. Separate supplying
supports by sector color, using the global list cap directly
for global supports. Thus there are at most $PK_r$ movers
and the factor is at most $Pr\sqrt{K_r}=P\rho^{-1/2}$.

For successive ramp differences apply this argument to a supplying
difference, since two shallow ends contribute less than its required
gap. On a preceding support of fraction $k^{-r_1}$ the path to
the first exterior has length at most
$P(k^{1+0.000003s-r_1}+k^{0.5+0.000001s})v$ by Cauchy--Schwarz
on the weighted squared path, including its last edge.
If there is no such exterior, the same bound controls diameter.
The inverse slope in Lemma~\ref{lem:p2-ramps} exceeds both powers
and $C-L_1$, where $k^{-L_1}$ is the step. Thus a deep tile
has the required individual diameter, and in a shallow tile the
exterior substitution works for every individual. For these contacts we need
the factor $PR\sqrt{n/s_d}$ even when only the deep side moves.
Here is the one-sided version of the matching argument.

At dyadic radii $z$ from $s_d$ up to twice the diameter, use the
random center partitions above with radius in
$[z\log^2(2n),2z\log^2(2n)]$ on moving anchors and opposite
individuals together. Fix $P$ copies so that each pair at distance
at most $z$ is together in at least one copy, by the separating
probability bound. In each part containing both bits give the
moving anchors their sign divided by $z$, zero elsewhere. Put the
majority sign divided by $z$ on the part and the remaining difference
on each anchor. In each partition the number of mixed parts and total
minority count are at most $Pnz$ by matching. Summing the contributions
gives multipliers $U_i=u_i+\sum_{A\ni i}v_A$ with
$\sum u_i^2+\sum v_A^2\le Pn/s_d$ by geometric summation and
Cauchy--Schwarz. Their product with an anchor minus an opposite bit
is nonnegative and on disagreement is at least the reciprocal of
twice their distance. Thus the preceding lower proof applies, since
the rejected upper bound on the good transcripts is a fixed fraction
of each individual distance. The moving error costs at most $P/s_d$
times the diameter, made negligible by the choice of slots.

To obtain the upper bound for these multipliers give each anchor and
each part an independent pair of standard normals truncated to the
disk of radius $L'=100\log(2n)$. Write $G_j(y)=A_j\cos y+B_j\sin y$
for the pair indexed by $j$. If $J(i)$ consists of $i$ and its
incident parts, put $\eta=(2L'\max_i|J(i)|)^{-1}$. Conditional on
the pairs, sort independent priorities with distribution functions
\[
 F_i(y)=(1+\exp(-y-\eta\sum_{j\in J(i)}G_j(y)))^{-1}.
\]
The argument of the logistic function has derivative at least $1/2$.
For coefficients $a_j=u_j$ on anchors and $a_j=v_j$ on parts use
$R'(y)=\eta^{-1}\sum_j a_jG_j'(y)$ in place of the row sum.
At fixed $y$ condition on all $G_j(y)$. The predecessor indicators
for the other tiles depend in law only on these values. By rotation
the derivatives are independent and centered with variances within
$n^{-200}$ of one when the values have magnitude at most $L'/2$.
Multiplying the density
$F_i(1-F_i)(1+\eta\sum_{j\in J(i)}G_j')$ by $R'(y)$ and integrating
out the derivatives therefore inserts precisely $U_i$ up to negligible
error. Gaussian tails and $F_i(1-F_i)\le2e^{-|y|}$ pay for the
exception in this integral. Both coefficients of $R'$ have magnitude
at most $P\sqrt{n/s_d}$ and all priorities lie in
$[-200\log(2n),200\log(2n)]$ except with inverse-polynomial tails
of arbitrarily high order by increasing the constants. Consecutive
differences are bounded by this coefficient bound times twice the
priority gap. The sum of gaps is bounded independently of the table.
The same summation by parts proves the claimed factor. Only the finite
order law is needed. It may be rounded with total variation below
the ratio mesh by rounding each permutation probability down on
a dyadic mesh finer by the number of permutations and assigning
the remainder to one order.

If $k^{-I'}$ is the installed slope, $R\le Pk^{-L_1}$ and
$s_d\gtrsim Rk^{I'}/P$. The resulting exponent is at most
$(C-L_1-I')/2<0$. For larger spans the difference has amplitude
$O(k^{-L_1})$ and the original contact supplies the gap. For a coarse
copy use $Pk^{(1+0.0141s)/2-(0.5+0.008s)}$. On copied slots
the original exterior neighbors remain available until replacement,
and opposite pieces are sampled as above. If the mover is a
singleton use the oriented test, with the opposite split negligible
at its own distance, or the short mixed reading when that test
does not apply.
\end{enumerate}
All powers save at least $\rho^{1/2}$ before logarithms. There are
only $P$ phases for fixed $s$. Summing the payments and restoring
the omitted terms gives (I), since the piece omission costs
$o(1)$ after normalization, the original omission costs
$P\Nav{B_{\rm sl}}/\rho$ and $B\le P(S_{\rm win}+O_{\rm win})$.
\end{proof}

\paragraph{Savings and the outstanding signed term.}
Let $c^{\rm orig}_i$ be the unrounded individual position,
$m_{s'}$ the geometric midpoint of a slab and
$P(t')=\{i:c^{\rm orig}_i\ge t'\}$ on the original labels.
Use the union of unchanged eligible
windows missing improving grouped leaves. In this union let $I$ be
the integral of $[f(P(t'))-U]_+$ outside grouped leaves and of
\[
 [f(P_{s',-})+b_{s'}(Y)-U]_+
\]
inside such a leaf, where $Y$ is its individual birth prefix and
$b_{s'}$ the actual reference sign lift in the slab. Let $I_+$ integrate
$[f(P(t'))-U]_+$ between successive unrounded positions on unchanged
passive expansions, including all transient spans and arbitrarily
small gaps. On each transient use the individual birth order
with the same outside prefix as for $I_q$. Use the pre-probe
$U$ in both integrals, freezing the classification of improvements
separately.

In the first system mark every length-$V$ birth cell $Q$
containing a moving midpoint as in Lemma~\ref{lem:p2-sampling},
including identification and grid exposures in the moving region.
Use the actual intervals and their union
\[
 J_Q=\{t'\in[0,1]:\operatorname{dist}(t',Q)\le3V\},
 \quad \mathcal M=\bigcup_Q J_Q,\qquad
 I_{\rm mov}=\int_{\mathcal M}[f(P(t'))-U]_+\,dt'.
\]
Mark each cell once. Indices modulo twenty give disjoint intervals
within a color and multiplicity at most eight even at endpoints.
Charge this integral in the system of the moving comparison.
In any other system restrict $\mathcal M$ in this definition
to the intervals on which the expanded first choice equals
$P(t')$ for every permitted order. The restricted credit
may be zero. Use (II) in the first system for the full credit.

On a selected improvement the price comparison may leave a difference
between a prescribed lift and a bounded predictor on the same atom
totals. We denote by $\mathcal E_{\rm miss}$ an upper bound on the
sum of the normalized expectations of the outstanding signed pairings
on positive misses, including the factor $1+k^{-\gamma}$. In taking
this sum use the original selected event before priority restrictions
for each probe bound. The subtraction is made on the actual event.
Sections~\ref{sec:p2-grouped}--\ref{sec:p2-replay} supply successively
smaller bounds on this quantity.

\begin{lemma}[Second closing comparison]\label{lem:p2-comp2}
For every fixed setting and an absolute constant $c>0$,
\begin{align*}
 &\Nav{\langle\Delta_\pi\rangle}
  +c\Nav{I+I_++I_{\rm mov}+k^{-\gamma}\Gamma}
  +\tfrac14\kappa\Nav{\langle T_\pi\rangle}\\
 &\hspace{12mm}\le P\Nav{B+B_{\rm sl}}+o(1)(1+\Lambda)
                       +\mathcal E_{\rm miss}. \tag{II}
\end{align*}
\end{lemma}
\begin{proof}
\textbf{Partial choices and assembly.}
For individual positions $c'$ and a shift $v_C$ constant on each atom,
write $a_C=\min_{i\in C}c_i'$, $a_C^+=\max_{i\in C}c_i'$.
Use a single uniform level in $[0,1]$. Take the full atom below
$a_C+v_C$, the empty set above $a_C^++v_C$, and a minimizing set
of $h_C^\pi$ between. With $y=g^\pi$ and $m_C=\min h_C^\pi$,
the expected local value is
\[
 (y_C-m_C)a_C+m_C a_C^++y_Cv_C
             \le b_C^\pi c'|_C+y_Cv_C.
\]
Indeed the positive and negative sign masses are $y_C-m_C$ and
$m_C$. For an arbitrary prescribed base its negative sum is at most
$m_C$, so on an improving slab we use the displayed formula only
with equal endpoints. Singleton and contiguous expansions either have
equal endpoints per atom or use a sign base on the partial atom.

At fixed level let $J$ be the forced full atoms, $W$ the atoms
which may be nonempty and $Z_C$ the chosen sets. Subtract $b^\pi$
from $f$ to get the nonnegative residual $H$, with restriction $h$
to whole atoms. For an optional atom with preceding union $P$ the
set $P\cup Z_C$ is tight. Put $T=Z_C$ there and $T=\emptyset$
otherwise. Diminishing returns and intersection with the tight set
give
\[
 H(J\cup(P\cap W)\cup T)-H(J\cup(P\cap W))
 \le H((P\cap W)\cup T)-H(P\cap W)
 \le H((P\cup C)\cap W)-H(P\cap W).
\]
The last terms telescope to $h(W)$. Assemble the optional parts
in order at prefix $J$. In a balanced merge of two consecutive
blocks the excess over their separate increments is a subrectangle
of the crossing of the two whole blocks. At a depth the crossing
masses sum to at most the symmetric width between $J$ and $W$,
by taking the union of all left blocks and its complement and
applying diminishing returns in their preceding contexts.
Hence the assembled residual is at most $h(J)+h(W)$ plus
$\lceil\log_2(2n)\rceil$ times this width.

Choose independently one of the two endpoints of each atom with
equal chances, writing the resulting vector as $r$. At the level
in question the resulting whole set is uniform between $J$ and $W$.
For any fixed intermediate set $Y$, its uniform random half above
$J$ has expected residual at least $(h(J)+h(Y))/2$ by pairing
complements. Adding a random half of the rest retains at least
half of this lower bound by the same inequality and nonnegativity.
Thus its mean bounds every $h(Y)/4$, including the two sets
attaining the width. On integration the total assembly cost is at
most $P\max_r(F_{\rm quot}-y)(r+v)$.

\paragraph{The two choices.}
Let $c^{\rm sub}$ agree with $c^{\rm orig}$ except that it is
constant at the midpoint on every improving grouped slab.
In the first choice use $c^{\rm sub}$ and $v=0$. In the second
move each remaining grouped slab and transient a fraction $\theta$
toward its midpoint. For representative $i_C$ put
$u_C=p^G_{i_C}-c^{\rm orig}_{i_C}$, set $u_\star=0$, and let
\[
 u_C^-=\min_{C'}(u_{C'}+P_0\xi\bar D_*(C,C')),\qquad
 v_C=2u_C^--\kappa z_C,
\]
where $P_0$ is a sufficiently large fixed polylogarithm,
$\xi=\rho^{-1}$ and $z$ is a unit Lipschitz maximizer for $T_\pi$
vanishing at the dummy. By Lemma~\ref{lem:p2-centers} only a
representative in the same grouped slab can lower $u_C$, with error
at most the internal residual variation. The dummy comparisons give
$u_\star^-=0$. The shift has seminorm $O(P\xi+\kappa)$. Its absolute
size is at most this times the distance to the dummy, bounded by the
nearer endpoint distance up to constants by clearance on interior
slabs and by the endpoint floor on singletons. Thus both shifted
endpoints are legal.

For the sorting bound let $q^\circ$ be the unrounded mixed vector.
On a grouped slab it is the midpoint, on a transient it is the
half mixture of individual position and midpoint, elsewhere it is
the individual position. Rounding changes the seminorm by
$O(\zeta/d_*)$. In particular an order sorting $q^\circ$ may reverse
only pairs whose $q$ gap is this small times their distance. The
layered sorting and support estimates of Section~\ref{sec:zhu-imports}
apply since the separating list has polylogarithmic distortion,
the seminorm error is below its inverse-polylogarithmic tolerance
and the orders compared use the same atoms. They give
\[
 \mathcal W_{D_*}(g^\omega-g)\le P(B+B_{\rm sl}+\ell(q,\omega)),
 \qquad (F_{\rm quot}-y)(q^\circ)\le P(B+B_{\rm sl}+\ell(q,\pi)).
\]
For the second inequality expand at $q$ using the maximizing order
at $q^\circ$ and charge both differences paired with $q^\circ-q$
by the first inequality.

Stably sort into slab order. Before the shift the endpoint gaps
across slabs are at most a constant times the $q^\circ$ gaps,
since a midpoint contributes at least half the distance to its
boundary in the mixture. Inside transients the factor is at most
two. Each adjacent exchange earns its four-corner mass times the
gap, so the sum of these gains is at most a constant times the
loss at $q^\circ$. Inside grouped slabs the remaining gain is
at most $Pv_{s'}L_{s'}$ by integrating the symmetric cut bound.
In the second choice every cross-slab gap and every transient gap
before shifting is at least $\theta/2$ times its mixed gap.
For a fully moved slab use the half length to its boundary.
Within a grouped slab $q$ is constant. Hence every changed pair
in a sort at $r+v$ has reversed $q$ gap at most
\[
 O((P\xi+\kappa)/\theta+\zeta/d_*)D_*(C,C').
\]
This too is below the sorting tolerance. For an order $\omega$
sorting $r+v$ use
$(F_{\rm quot}-y)(r+v)\le(F_{\rm quot}-y)(r)+(g^\omega-y)v$.
The last term is paid by the first transport estimate for the
two orders. Thus both assembly costs are $P(B+B_{\rm sl}+\ell(q,\pi))$.

In the first choice replace a prefix by the incumbent whenever it
costs more. Within an unchanged nonimproving grouped slab the sum
of the local minima and full increments is at most the lifted
price of the individual prefix by base feasibility. This upper
bound can be capped at $U$ while keeping the nonnegative assembly
error, since both the competitor and $U$ bound $\min f$ above.
To use reference prefixes charge the deficit on preceding whole
slabs by the preceding endpoint estimate with all lower endpoints.
On the current partial slab a cross-slab exchange of mass $a$
changes its lifted price in norm by $a$ and earns $\Omega(av_{s'})$
in mixed order gain. For internal changes stably move each target
left half in front of its right half, recursively. At a node the
moved mass is at most its symmetric width by testing the left half.
Widths on disjoint consecutive nodes sum to at most $L_{s'}$ by
testing the union of their maximizing sets and the complementary
union. Thus the integrated change is at most $Pv_{s'}L_{s'}$.
In these two sorting arguments use $L'_c$ and $P A'_c$ on
a current piece list, with the corresponding $v_{s'}L'_c$
sum at most $PB_{\rm sl}$ by the losing width bounds in (I).
On the old list the original $L_{s'}$ suffices.
This proves the saving $I$. Passive individual intervals give
literal prefixes and save $I_+$ by taking the positive part.
For the moving credit fix $t'\in J_Q$. The triggering midpoint
is within $2V$ of motion, so $t'$ is within $6V$ of motion.
Every slab meeting this level or contributing an endpoint across
it lies in the individual buffer whenever it can be partial:
its length is $O(w)=o(V)$ and the center displacement is at most
$3D=o(V)$. The exposure through $12V$ takes whole boundary
slabs, also when $J_Q$ is clipped at zero or one. Hence no
unexposed slab straddles this level. On a disjoint grouped slab
all its individual positions, both partial-choice endpoints and
its substituted midpoint lie on the same side. A transient
meeting the moving buffer has undergone full exposure there.
An old block entirely to one side expands to that same full or
empty set, and on the buffer use the actual individual expansion
at its outside prefix. Identified copies have a common position
and enter together. Thus, away from finitely many endpoints,
the first choice is literally $P(t')$ whatever the price order.
It may be replaced in the upper bound for $\min f$ by the better
of this set and the stored incumbent, saving exactly the integrand
of $I_{\rm mov}$. Average the three first-choice bounds to retain
one third of each credit on overlaps. In other systems the same
inequality holds with the moving domain restricted to their
literal expansions, possibly empty.

\paragraph{Costs of displacement.}
On a transient, integration of the individual increments against
the displacement to the midpoint gives absolute cost at most
$I_++P\sum v_{s'}A_{s'}^\circ$ in total, since the measured
individual prefixes have values at least $U$ and the end terms
are bounded by the endpoint excesses. To pass to another order
first sort across slabs, then inside transients. The displacement
gap within a transient is twice the mixed gap, and all sorting
gains are nonnegative. The additional cost is therefore
$P(B+B_{\rm sl}+\ell(q,\pi))$. On nonimproving grouped slabs the
sign norm estimate used at zero scale and the internal variation
bound of Lemma~\ref{lem:p2-centers} give total error, including
the envelope and the identity below, at most
\[
 P(\theta+k^{-0.0003s}+k^{-\gamma})\sum v_{s'}A_{s'}^\circ
       \le P k^{-2\epsilon}\Theta.
\]
This display uses the original lists. On installed pieces
replace $A_{s'}^\circ$ by $P A'_c$ in the sign and displacement
charges. Even without the small coefficient the sum of
$Pv_\sigma A'_c$ is power-small relative to $\Theta$ by the
installation count in (I). For the old quotient keep the
original list throughout.
Here and below the cost of first sorting to the reference contexts
is added only once, up to logarithms. The transient contribution
uses coefficient $O(\theta+k^{-\gamma})$ and its $I_+$ part can
be absorbed.

We detail the quotient estimate on improvements. Before freezing
the incumbent query $P$ independent fair unions of atoms and their
complements per slab. Independently sample slabs at rate $1/k$
for the entire quotient chain and the union of negative increments.
The expected cost is $Pn/k$ since the sum of slab populations at
a depth is at most $n$. For a reference quotient vector $y'$ on the
slab and a queried union $A'$ its price is at least
$U-f(P_{s',-})-L_{s'}$ by applying feasibility to the complement
and the symmetric cut inequality. Applying this at both ends gives
$|\sum_i \sigma_i y_i'|\le A_{s'}+2L_{s'}$ for the fair signs.
The second moment is $\|y'\|_2^2$ and the fourth is
$3\|y'\|_2^4-2\sum_i(y_i')^4$. Cauchy--Schwarz on the part above
a quarter of the second moment gives probability at least $3/16$
of seeing half the norm. Thus $\|y'\|_2\le2(A_{s'}+2L_{s'})$
simultaneously except on the virtual tail. Missing the first $Pk$
negative-set values in fixed table order costs at most
$(1-1/k)^{Pk}$. Outside these exceptions the negative set itself
gives $\|y'\|_1\le A_{s'}+2L_{s'}$, and everywhere the bound is
$P\sqrt k A_{s'}^\circ$. Testing the positive difference of two
orders bounds their norm difference by $2L_{s'}$. Therefore all
atom-constant errors of size $O(v_{s'})$ on improvements cost at most
\[
 Pk^{1+0.00001s-C}(k^{a_0}+k^{1.5})\Theta=o(\Theta)
\]
by the birth improvement tail and the reservation per node.

\paragraph{The identity and the signed comparison.}
A hat repeats an atom vector on its labels. Average the two
choices, subtract $b^\pi X$ and use $g^\pi z=T_\pi$. This gives
$\Delta_\pi+(I+I_++I_{\rm mov})/6+\kappa T_\pi/2$
bounded by the common pairing $b^\pi(c^{\rm sub}+\widehat u-X)$ plus the
assembly and displacement errors just bounded. Add $k^{-\gamma}$
times the exact equality
\[
 \Gamma+\Delta_\pi=\ell(q,\pi)+b^\pi(c^{\rm sub}+\widehat u-X)
                     +b^\pi(\widehat q-c^{\rm sub}-\widehat u).
\]
It follows by cancellation and $f(X)=\min f$. Both occurrences use
the identical prescription, including every selected minimizing
order and tie. The remaining shift and rounding cost is
$O(k^{-\gamma}(P\xi+\zeta/d_*))T_\pi=o(\kappa T_\pi)$ by the
envelope and floor estimates. The midpoint part was included above.

To specify precisely the use of the price estimates, off improvements
split the common pairing into
\[
 g^\pi(p^G_{\rm rep}-X_{\rm rep})
 +b^\pi\mathcal R(p^G-X)+b^\pi\mathcal R(c^{\rm orig}-p^G).
\]
The last term is the internal variation already charged. On an
improvement with midpoint $m$ restore the representative term
before changing partitions. For the representative map $r(i)$,
\[
 \begin{aligned}
 b^\pi(c^{\rm sub}+\widehat u-X)
 &=\sum_C g_C^\pi(m+u_C-X_{i_C})
                -\sum_i b_i^\pi(X_i-X_{r(i)})\\
 &=g^\pi(p^G_{\rm rep}-X_{\rm rep})-b^\pi\mathcal R X
                +\sum_Cg_C^\pi(m-c^{\rm orig}_{i_C}).
 \end{aligned}
\]
Here the sums are local to the slab. Differences of lifts or
predictors with the same total on each current atom annihilate
both atom-constant terms and contribute exactly $-g'X$ for
difference $g'$. At a change of partition first return to the
reference contexts by the sorting bound above. Charge the last
sum on the original partition by the $O(v_{s'})$ improvement
estimate above. For installed pieces use the packet
certificate on improvements. In transporting the representation
through a split keep the parent's representative on every child,
so its constant term cancels against the parent totals. On
changing to child representatives the change of the midpoint
error costs at most $v_{s'}$ times the absolute child totals.
For packet certificates use the padded bound $Pk^{Q_r-C}\Theta$
per slot of Lemma~\ref{lem:p2-passage}, whose summed power
$N_c+Q_r-C$ is negative there. The change in representative
means stays in the signed comparison.
Use Lemma~\ref{lem:p2-passage} on the entire signed change with its
two residuals, including intermediate partitions. This costs
$o(1)(1+\Lambda)$ in normalized expectation. In particular no
selected representative term is charged to an independent cheap
reading. On other contexts the exchange is paired with
$\mathcal R(p^G-X)$, paying the extra $\mathcal R p^G$ on
improvements by cross-slab sorting and the internal balanced
merges above.

Use the reference and exchange draws of
Lemma~\ref{lem:p2-two-samplers} on these centered terms. The former
uses $v_{s'}A_{s'}^\circ/\Theta$ and the latter the actual incident
mass at the two contexts. Condition on the selected nested
grids and use fresh randomness for the readings. Reversing
the second path cancels the common terminal order, so the
signed swaps telescope to the full exchange. If $H=0$, every
cell has zero mass and the exchange vanishes. On positive
support the proposal, path, pass, cell and endpoint factors
cancel against the prescribed scalar, leaving
$\alpha_i m_{uv}/\Theta$ in magnitude per retained end of
a cell of mass $m_{uv}$. Thus both weighted expectations give
the activated pairings before the reserved coin errors.
Subtract the bounded predictor on the same selected events.
Lemma~\ref{lem:p2-exchange} bounds the
centered internal remainder, using the retained first moment of
$W$, and Lemma~\ref{lem:p2-ranks} pays the earlier misses and
terminal prescriptions. The original positive differences and
the corresponding predictor subtractions are exactly the terms
reserved in $\mathcal E_{\rm miss}$. The preceding motion estimate
for the cheap representative draws is independent of (II).
The exclusion debit is at most $Pk^{x+2t}\Gamma/n$ in addition
to the power-small gap fractions of Lemma~\ref{lem:p2-ranks}.
Since $k^{-\gamma+\epsilon}$,
$k^{-\gamma}(P\xi+\zeta/d_*)/\kappa$ and $Pk^{x+2t+\gamma}/n$
all vanish by powers, the errors leave at least a quarter of the
transport coefficient and a fixed fraction of the gap and prefix
coefficients. Average activations, use the order loss estimate
in the proof of (I), divide by the common scale and take retained
expectations. Dropping $k^{-\gamma}\Delta_\pi$ proves (II).
\end{proof}

\subsection{Four-range grouped recovery}
\label{sec:p2-grouped}

We next give the score used on a grouped slab and the experiment
which converts many high scores into a lower bound on slack. These
are separate operations. The score uses the birth data and readings
of the slab. The experiment can use the posterior at each of its
round starts. In this subsection use birth units
$d_{ij}=d^0_{ij}=n\mu_0[X_i\ne X_j]$, $p_i^0=n\mu_0[X_i]$ and
$nv\asymp k^b$. Identify ordinary duplicates and work on the
original atoms, with their fixed original outside prefixes. Set
\[
 F=1+0.000033s-b,\quad m_0=1/3+0.01192s,\quad
 g=1/3+0.011s,\quad f_0=1/3+0.012s.
\]
Thus $A_{s'}^\circ\le Pk^F\Theta$ with room for the band rounding.
In a count test let $m$ be the required count exponent, $j$ the
path thinning exponent and $q$ the allowance for improvements.
Here $q$ is a number, distinct from the position vector in (II).
The upper cap used on the last range is
\[
 B_0=\begin{cases}
 \max(x,b+0.5+0.000032s)&\text{original score},\\
 \max(b+0.5+0.000032s,x+\min(0,b+0.5+0.00001s-q))
                                      &\text{replay score}.
 \end{cases}
\]

\begin{lemma}[Grouped recovery]\label{lem:p2-grouped}
Use the full incoming list with unthinned path work at most
$Pk^{C-1+j+5t}$, $m-j\ge m_0$, and incoming count power at most
$m+0.00010s$ in the first three ranges. In the fourth range use
the entrance counts below. The scores cost at most $Pk^{a_0}$
per member and $Pk^{C-1+5t}$ on the thinned path. Suppose that,
after negligible removals, at least $k^m/P$ eligible nonimproving
members in expectation reach a recorded threshold $R_0$ with
$R_0/\Theta\gtrsim k^T$ on the retained event. Require $T$ to
exceed the applicable lower bound by a fixed positive power,
\[
\begin{array}{ll}
 m_0\le m\le 2/3-0.005s&F+b+5/3+0.005s,\\
 2/3-0.005s<m\le1-0.014s&F+b+4/3+0.015s,\\
 1-0.014s<m\le1+0.00002s&F+b+1+0.010s+0.0002s,\\
 m>1+0.00002s&F+B_0+0.00002s.
\end{array}
\]
Then
\[
          \Lambda+o(1)(1+\Lambda)\ge k^{m+T-C-g}/P.
\]
On a miss use the recorded order of least score. If the score is
at most $R'$ in scale units, the signed score contribution at
allowance $q$ is at most $Pk^{q+0.000001s-C}R'$ in addition to
the endpoint and width charges specified in the proof.
\end{lemma}

\begin{proof}
\textbf{Projection, auxiliary candidates and pricing.}
Write $Z$ for deleted labels, $Y$ for a free set and $f_Y(T)$ for
the slab minor with free labels $Y$ and deleted labels $T$. Put
$m_Y=\min_{T\subseteq Z} f_Y(T)$. On the free labels use the greedy
increments of $m_Y$ in the specified order. On $Z$ add the two
greedy vectors of
\[
 S\longmapsto\min_{T\subseteq S} f_\emptyset(T),
 \qquad S\longmapsto\min_{T\supseteq S} f_{\rm all}(T)
\]
in a fixed order. The first is nonpositive and the second
nonnegative. All three functions are submodular by union and
intersection of optimizers. At fixed $Y$, uncross $S$ with an
optimizer of $m_Y$ to bound $f_Y(S)-m_Y$ below by the sum of
the two restricted minima at $Y$ minus $2m_Y$. The subset
penalty can only decrease on removing free labels and the
superset penalty on adding them, by the same uncrossing. The
two displayed greedy vectors therefore satisfy the required
inequality after adding the free increments. At the full set
the totals telescope. This proves base feasibility.

For use in a lift do the same operation inside each atom with
the same deletions and the same restricted order. Separating
the first half of a list of atoms from the second increases
the first half's coordinates and decreases the second half's.
For a marginal, intersect the optimizing sets for the smaller
context and unite them for the larger context. This respects
the free prefix constraints and either type of deleted-set
constraint. Hence the marginal comparison follows from
submodularity for each of the three vectors. The sum of the
increases is at most the symmetric width of the split, by
testing the first half and its complement. Recursing by halves
costs $PL_{s'}$ in norm by the disjoint-width argument in (II).
It also proves monotonicity for changes of exterior prefix.

Read both end minima and bisect the chain of projected prefixes.
Least optimizers are nested by uncrossing, so each intervening
solve is on the difference of its two bounding optimizers.
At a depth the differences are disjoint. Including the two
sign chains of Lemma~\ref{lem:p2-sign-solve}, the cost is
$P(k+|Z|^{a_0})$. Include every projected prefix optimizer and
the negative set of the full atom totals in the auxiliary candidates
at the actual outside prefix. At rate $k^{-j}$ take an independent
path sample for these candidates and lower the incumbent. A member
with a candidate below the resulting incumbent is an auxiliary
exception. Missing the lowest $Pk^j$ candidates in fixed table
order has probability at most $\exp(-P)$, and at $j=0$ there
are no exceptions. Keep the full list before this test. Send
exceptions to the terminal rule in Lemma~\ref{lem:p2-replay}.

When the candidates pass, the two end minima bound the deleted
norm by $PA_{s'}^\circ$, and the negative set and complementary
cut bound the sum of absolute atom totals by the same quantity.
Subtract each free total at one free vertex in that atom, omitting
empty atoms. The sum of the absolute free totals is at most the
sum of the absolute original totals plus the deleted norm.
Denote the balanced free vector by $g'$. Where the score has a
dummy one can instead place the balancing entry there. For a
grounded sorting field $y$ of span at most $U_b$, integration of
the projected prefixes gives
\[
             g'y\ge -P A_{s'}^\circ U_b.
\]
Indeed each prefix minimum is at least the incumbent less the
outside value, and the grounding and balancing cost at most the
preceding total bound times $U_b$. Use a common slab origin
before grounding within atoms. On nonimprovements the same
estimates hold without the sample.

For later use let $H$ denote the direct sum of the original
atom minors minus their reference sign bases on a nonimprovement.
It is nonnegative and zero at both ends of each atom. Minimize
over deleted labels to obtain $H_{\rm free}$. This projection has
the same properties and is at most $H(X)$ on the actual free bits.
On every free set it dominates the sum of $g'$ there less a
nonnegative error per atom summing to $PA_{s'}^\circ$. To see this,
apply feasibility before projection to every completion, subtract
the sign base, and charge the deleted norm, the free totals and
the separations into atoms just bounded. If $R_*$ is the iteration
score and $R_*\ge R_0>0$, multiply this lower certificate by
$R_0/R_*$, using nonnegativity. Its coefficients now have polynomial
size in units of $R_0$ by the full test and the birth floor.
Minimization with Hamming penalty larger than their maximum absolute
entry preserves the certificate, since a changed coordinate can
reduce the linear form by at most that entry. Thus a gain
\[
 g'(p^1+v'-y)\ge k^{-a}R_*/2
\]
at mixed means $p^1$ and displacement $v'$ yields regularized
extension at least $k^{-a}R_0/4$ provided
$PA_{s'}^\circ U_b=o(k^{-a}R_0)$. Integrate separately over
each atom's span, using the prefix bound at $y$. This explains
the direction of the floor tests.

\paragraph{The uniform experiment.}
Choose one of the $M'\le Pn\rho^5/k=Pk^{C-1+5t}$ original slots uniformly, padding
absent slots by null outcomes. Evaluate the entire path on that
member, including its score and auxiliary predicates. On reaching
the threshold solve for its minimum and read the reference sign
chains. Success includes nonimprovement against the specified
incumbent. Let $\pi_0$ be its ordinary probability. In the
applications the removed improving, exceptional and rejected counts
are $o(k^m)$ by powers, so $\pi_0\ge k^m/(PM')$ and the probability
of needing the solve is $O(\pi_0)$. In particular $D=o(\pi_0)$.
The path charge divided by $\pi_0$ in information units is
\[
 \frac{k}{n}\frac{Pk^{C-1+j+5t}}{M'\pi_0}\le Pk^{j-m+5t}.
\]
The initial full reading adds $Pk^{-d_0}$. No selection is made
from the high members after seeing the table.

For the first two ranges set $A=1+0.00002s-m$. For the third
use the maximum of this and $0.0002s$, and for the last use $A=0$.
On success start at most $\lceil k^{A+0.5+0.00010s}\rceil$ rounds
and stop at $\lceil k^{A+0.00010s}\rceil$ oversized rounds.
With cheap work power $w_c'$ per round and one full solve on an
oversized round the two additional information powers, after
division by $\pi_0$, are
\begin{equation}\label{closing:rounds}
 A+0.5+0.00010s+w_c'-(C-1),\qquad A+0.00010s-d_0.
\end{equation}
These estimates hold for stopped prefixes and for the simulated
continuation defined below. The ordinary charge from the live
start to a prefix is denoted by $J$. It includes the one-transition
row tangent deficits, the signed records and the restricted
records specified below. A round uses the law at its start on
the frozen flag, also for observations made later in that round.
Use the same public rule off the flag and a null continuation
on branches of zero conditional mass.

\paragraph{Distance recovery.}
Temporarily use probability units. At dyadic radius $u$ set
$s'=\lceil\sqrt{\log_2(n+2)}\rceil$, $L_0'=2^{5s'}$,
$L_0=4L_0'$, and define at the current ordinary law
\[
 t_{il}^{\pm}=u+d^\mu_{il}\pm(p_i^\mu-p_l^\mu)/2,\qquad
 \Phi_i=\log\sum_l(t_{il}^+t_{il}^-)^{-s'}.
\]
Normalize the summands to a row $W_i$. Its self term bounds the
range of $\Phi_i$ by $\log(n+2)$. With primes for the final
ordinary law, subtracting the tangent gives exactly
\[
 \DKL(W_i\Vert W_i')+
 s'\sum_l W_i(l)\sum_\pm
   \left(t_{il}^{\prime\pm}/t_{il}^\pm-1-
                    \log(t_{il}^{\prime\pm}/t_{il}^\pm)\right).
\]
This follows by expanding the log of the two normalizers. Include
these convex functions with the sign for charging their increases
in Lemma~\ref{lem:p2-potentials}. The tangent has unchanged
expectation. Let $J_i$ sum these deficits over radii at label $i$,
so $\sum_iJ_i\le J$.

For birth probability $d'=d_{ij}/n>0$ take the first dyadic
$u\ge d'/L_0'$ (within the registered range by identification).
Suppose the final ordinary distance is below $d'/L_0$.
Set $L'=2^{s'+1}$, $\alpha'=1/(100(1+L'))$ and
$\tau=2^{-16s'}(\alpha')^2$. If both deficits are below $\tau$,
the mass where either ratio differs from one by more than
$\alpha'$ is at most $18\tau/(s'(\alpha')^2)$ under each starting
row since $x-1-\log x\ge(\sqrt x-1)^2$. Under its final row this
mass is at most $56\cdot2^{-16s'}$, using
$Q(E)\le2P(E)+2\DKL(P\Vert Q)$.
At final proximity corresponding $t$ entries differ by at most
$3u/2$ and are at least $u$. The final weights thus compare
within $2^{8s'}$ after normalization. The first puts at least
half its mass within $L'u$ by its self term, since the far mass
is at most $(n+2)(2/L')^{2s'}$. There is a common neighbor
in that ball good for both signs of both rows. Averaging signs
gives both starting distances to it at most $2(2+L')u$.
This contradicts the starting distance at least $0.9d'$.
Each contraction therefore pays $\tau=n^{-o(1)}$ at an endpoint.
On disjoint pairs there are at most $LJ$ contractions.

At the first dyadic above the starting distance use the same
argument with the near ball at the start and tolerance
$\alpha'$ multiplied by $r\le1$. Subtracting signs gives
contrast change at most $8r\alpha'(1+L')u$ on one leg and
$8r\alpha'(2+L')u$ on the other. Choose $r$ comparable to the
relative change capped at one, small enough to contradict that
change. Thus on disjoint pairs the sum of squared relative
contrast changes capped at one is at most $LJ$. For expansion,
average the four final-to-start ratios on the initial near ball
under the first starting row. By the row comparison and
$x\le2(x-1-\log x)+2$ their integral is at most
$O(2^{8s'}(1+J_i+J_j))$. Take a neighbor at most twice this
bound, average signs and use the final triangle inequality.
Conditioning on a flag of mass at least half costs a factor two.
In birth units this gives
\begin{equation}\label{closing:expansion}
                   d^1_{ij}\le L(1+J_i+J_j)d_{ij}.
\end{equation}
The estimate permits the tiny ordinary mixture used below.
Contrast control alone would miss a symmetric contraction.

\paragraph{Stopped records.}
Before insertion stop if the posterior flag mass is below $1/2$,
if $J$ exceeds the specified ordinary cutoff, or if the conditional
probability on $G$ of a bad simulated terminal exceeds $1/5$.
Simulate in the prior with just the first two stops and the round
and oversized caps. A terminal is bad if either of the first two
tests fails there. The first two stops cost $o(\pi_0)$ by Markov
at first crossing, the flag bound and \eqref{closing:rounds} with the cutoffs verified
below. For the third use the posterior probability martingale of
the bad terminal under this simulation, coupling to its continuation
when the third stop fires. Its cost is at most five times the
retained terminal failure mass. Keep empty observations after a stop.

Fix the parameters for all four ranges before starting the
experiment. Off the first exceptional set $S$ specified in
each range the distance tests below give retained disagreement
at least the birth probability divided by $P L_0$ on good
starts (enlarge the subpower divisor if needed). Thus one
can first fix an inverse-polynomial probability floor $\omega_0$
below half this bound on distinct birth labels, by the
identification floor. Choose the penalty $N$ in score units
as below using $\omega_0$. Then choose an inverse-polynomial
$\varepsilon_m>0$ so small that $n k N\varepsilon_m$ is below
the required transfer error, including all polynomial repetitions.
In every range use
\[
 Q_1=(1-\varepsilon_m)Q_G+\varepsilon_m\mu,\quad
 p_i^1=n Q_1[X_i],\qquad d^1_{ij}=n Q_1[X_i\ne X_j],
\]
where $Q_G$ is the retained round-start law and $\mu$ is the
ordinary live law before the experiment. Fix the signed-record
depth next, beyond the inverse-polynomial floor supplied by
$\varepsilon_m\mu$ on distinct labels, then the numerical
precision below all these tolerances. Zero birth classes have
already been identified. The floor used to choose $N$ thus
does not depend on the mixture.

At probability radius $u$ the initial record consists of signed
differences on birth pairs through $\min(1,100L_0u)$ in the drawn
slab. Use dyadics down to an inverse polynomial below all distances
needed after mixing. The ordinary information in this record is
at most $Lu\E J$ by permanent registration. If $Y$ is the full
transcript after the draw, the chain rule bounds the information
on $G$ times flag mass by ordinary information plus the information
between the record and $G$ given $Y$. For the latter let $A'$ be a
nonzero record and $B'$ rejection. At each posterior it costs at most
\[
 P\{\Prb(A'\cap B'\mid Y)+\Prb(A'\mid Y)\Prb(B'\mid Y)\}
            +n^{-B_{\rm tail}}.
\]
Indeed couple the two indicators to their product law. The mismatch
probability is at most twice the displayed sum of probabilities,
and the binary entropy of a mismatch costs at most a logarithmic
factor plus the chosen tail. On $A'$ the remaining information is
at most its mass times the conditional binary entropy of rejection.
On the zero record there is no further information. The first
term averages to at most $LnuD/M'$ by taking one disagreeing edge
per disjoint slab on each rejected table. Initially
$\Prb(A')\le Lku$ by a spanning forest. The ordinary square-root
inequality gives $\Prb(A'\mid Y)\le Lu(k+J)$.
Thus the normalized cost after division by $u\pi_0$ is at most
\begin{equation}\label{closing:rejection}
             L(k^{x+10t-m}+kD/\pi_0+\E J/\pi_0).
\end{equation}

Before each continuing round add edges of current retained length
at most $u$ between distinct record components until all such
pairs are connected. Store their signed differences latently.
Each insertion costs $Pu$ in conditional entropy. At a good
simulated terminal mark endpoints of a maximal matching of the
ordinary contractions just analyzed. Among remaining vertices mark
endpoints of a maximal matching of retained contractions below
$d'/(2L_0)$. Each needs rejected mass at least $d'/(2L_0)$.
Their expected count divided by $\pi_0$ is at most
$LnD/(M'\pi_0)$, by binning birth distances, maximizing the
disagreement matching on each table before taking the posterior
expectation and summing the disjoint slabs. Given an insertion,
with retained probability at least $1-1/5-1/10$ the simulated
terminal is good and that edge has length at most $10u$, by the
conditional disagreement martingale. On this terminal two unmarked
ends already belong to one initial component. All unmarked neighbors
of any marked vertex on these short edges belong to one initial
component too, since their mutual retained distance is at most
$20u$ and their birth distance at most $40L_0u$. After contracting
initial components the edges form a forest. Each marked label
accounts for at most one edge to an unmarked neighbor component,
and the forest among marked components has fewer edges than marked
labels. Thus at most twice the marked count suffices. Summing the
conditional lower probabilities proves the insertion bound without
looking ahead when inserting.

Telescope conditional entropy of the added entries given the
initial record, adding each insertion entropy once. By \eqref{closing:rejection} the
sum over started rounds of normalized squared Hellinger changes
on all required short records, divided in expectation by $\pi_0$,
is at most $Lk^{A+0.00002s}$. Here
$kD/\pi_0\le Pk^{x+15t-m}$ and $x+15t-m<A-0.00001s$.
At each round start freeze the list of \emph{all} pairs of
retained distance at most $u$ for each radius. The record used
for transfer is their signed differences, recovered by summing
along paths of the initial and inserted edges at that radius.
These lists are nested in $u$ even though the forests need
not be. A pair of mixed distance at most $nu$ is included by
radius $2u$. Projection of each frozen list at both ends of
the observation costs at most the respective full record
divergence,
and squared Hellinger distance is bounded by relative entropy.
Use the strong cutoff $k^{-0.5-0.00002s}$ on ordinary rounds
of the search and the weak cutoff $k^{-0.00002s}$ on oversized
ones. The expected bad counts divided by $\pi_0$ are at most
$Lk^{A+0.5+0.00004s}$ and $Lk^{A+0.00004s}$, respectively.
These follow by summing over all rounds before restricting to
triggers. At a uniform round index the first bound loses a
vanishing fraction. The second does the same at a uniform trigger
index if the cap is reached on a constant fraction of successes.

\paragraph{Good round starts.}
Return to birth units. In the first two ranges take ordinary
cutoff $k^o$ with $o$ specified below. In all four ranges
transport the common ordinary mixture component unchanged.
Removing it in a bounded reading costs at most
$O(nkN\varepsilon_m)$ by total variation. On good pairs the
retained probabilities before mixing already exceed $\omega_0$.

At slopes $k^{-z}$ through $z=0.5$ cover ordinary violations by
endpoints of maximal matchings. The initial watches and the tangent
estimate give at most $Lk^{o+0.00001s+2z}$ endpoints.
For rejection, at the first distance comparison mark also the
ordinary contractions. At each level charge a rejected mass
$k^{-z}d_{ij}/n$ per disjoint violation as in the terminal
matching estimate. The expected count divided by $\pi_0$ is
at most $Lk^{x+10t-m+z}$. Since $x+10t-m<A-0.00001s$,
Markov at $k^{A+z}$ suffices. These rejection bounds hold
simultaneously at round starts, including a start chosen by
a later trigger. Indeed for each drawn slab and distance bin
use the conditional expectation of the maximum number of
disjoint differing pairs on a rejected world. This nonnegative
martingale dominates the rejected sum on any current matching.
Stop at its first excess, then use the same initial expectation
and sum the bins. Use the rejection indicator itself for flag
mass. In the intermediate, short and last ranges discard flag
deficits above $k^{-1/2}$ at relative cost
$Pk^{1/2}D/\pi_0\le Pk^{x+15t-1/2-m}=o(1)$.
In the low range put $z_f=(1-A)/2$ and discard only above
$k^{-z_f}$. This costs $Pk^{x+15t-1-m+z_f}=o(1)$ since
$z_f\le m/2$ and $m\ge m_0$. For the normalization term
on an edge, the ordinary contrast is bounded by its ordinary
disagreement. Thus by the expansion estimate the extra
endpoint weights are at most $Lk^{-z_f}(1+J_i)$ in the low
range. Their constant parts have squared sum at most
$Lk^{1-2z_f}=Lk^A$ and the remaining parts fit the linear
deficit weights.
Take unions through every level, spacing at most $0.000001s$,
starting at $0.00001s$. The initial set $S$ has size at most
$Lk^{A+0.00002s}$ and $d^1\ge d/L$ off it. Indeed the ordinary
distance there is at least $d/L_0$ and the rejected fraction is
$o(1/L_0)$. Beyond the initial set the mean changes have slope
at most $Lk^{-z}$ off the level-$z$ set, apart from the
separately paid low-range normalization term.

Pay the preceding slope to each endpoint on first entry, and
$k^{-1/2}$ to every remaining vertex. These weights cover every
pair by considering its first covered endpoint. For relative
sizes larger than the initial subpower bound add $LJ_i$ at every
vertex by \eqref{closing:expansion}. Ordinary weights before this addition have squared
sum at most $Lk^{o+0.00002s}$, retained weights have sum at most
$Lk^{A+0.00001s}$ apart from the final uniform weight. The latter
has squared sum at most one. The linear deficits have sum $Lk^o$.
As $2o<A$, this proves
\begin{equation}\label{closing:mixed}
 E_{2,d}(p^1-p^0)^2\le Lk^{A+0.00002s},\qquad
 d^1\le Lk^o d.
\end{equation}
Use constants per atom to ground the means at the birth
representatives. None of the zero-ended extensions changes.

\paragraph{Turning a field into a reading.}
We give the common procedure now, including its two penalty sizes.
Work in units of $R_0$. Choose a polynomial $N$ so large that
$N/(4k)$ exceeds every normalized certificate norm, the cut
penalty $M^{12}$ below, and every inverse good-pair floor times
$k^{10}$. Use the mixture fixed next in the order above.
Regularize the projected
residual by taking the minimum over a second set and charging $N$
per changed good label and $N/(4k)$ per changed label of the
original exceptional set $S$. Deleted labels are free. Denote
the resulting minimum by $H_0$ and its extension by $F_0$. Before
making restricted queries check the stated size bound for the
union of these two sets and the good-pair floor off the union.
Use a null round on failure, also in the simulation. These
tests use the start law and the available deletion list. They
pass on the good starts counted below, and no null round can
contribute an oversized trigger. The function $H_0$ is nonnegative
with zero ends and submodular by uncrossing on the two copies,
since the coordinate disagreement penalty is submodular. Its
values dominate the regularization with the smaller penalty
everywhere. Its greedy entries have absolute value at most $N$
by changing one coordinate.

Suppose a desired displacement has the following description.
The free labels are assigned to increasing levels $z>0$.
On the suffix starting at $z$ its differences are bounded by
$Lk^{-z}d^1_{ij}$ plus the additional moment terms below.
Split the class into packets $A'$ of size at most
$m_z=\lceil k^{2z-0.000002s}\rceil$. With $\mu_1$ the mixed
law form a column vector $U(X)$ by concatenating
$(2X_i-1)_{i\in A'}/\sqrt{m_z}$, $(2X_i-1)_{\rm all}/\sqrt k$
and the additional unit columns, dividing by the sum of the block
norm bounds. Put $V=n\mu_1[XU\T]$ and
$D'_{ij}=\|V_i-V_j\|_2$. Then $D'\le d^1$, and
$D'_{ij}\gtrsim d^1_{ij}/\sqrt k$ everywhere and
$\gtrsim d^1_{ij}/\sqrt{m_z}$ when $i\in A'$, by testing
column $i$. Choose $\lambda=L'\sqrt{m_z}k^{-z}$ with a sufficiently
large subpower $L'$ absorbing the slope constants. It is power-small
on the levels used below. The additional coefficients will be
$o(\lambda)$. For the prescribed displacement $v'$ take within
each atom
\[
 v^-_j=\max_{i\in A'}(v'_i-\lambda D'_{ij}),\qquad
 v^+_j=\min_{i\in A'}(v'_i+\lambda D'_{ij}).
\]
Use zero on an empty intersection. These bound $v'$ from below
and above on the suffix and agree with it on the packet. Starting
at the last class take the maximum of its lower fields in each
atom. Process earlier classes by taking the maximum with their
lower fields and then the minimum with their upper fields. Skip
empty classes in that atom. This preserves every later value
and installs the current class exactly.

For each class form two binary trees on the packets, aggregating
lower fields by maximum and upper fields by minimum. On an atom
use only the packets meeting it. A node value is $F_0$ at $p^1$
plus the indicated displacement in its argument. The sum of root
values dominates $F_0(p^1+v')$ and a parent value is at most the
sum of its children's values. Indeed at each threshold use union
and intersection and drop the other nonnegative value. If a child
is absent in one atom the other gives equality there. Read the
roots and descend by largest value per descendant leaf. The
selected leaf pays at least $F_0(p^1+v')$ divided by the number
of leaves. Only logarithmically many orders per class are needed.
All search fields have displacement slope $o(1)$ in $d^1$ by
the cone formulas and stability under maxima and minima. In the
single-matrix case below use the given field directly.

For each required order fix the good coordinates of each prefix
and minimize over the exceptional and deleted labels, charging
the smaller penalties on the former. The least optimizers nest
because both the forced prefix and the set of negative penalty
coefficients increase. Compute the chain by the bisection above.
If all values are below $N$, these are exact values of $H_0$,
since any other change costs at least $N$. If a value reaches
$N$, stop the round at this first occurrence. Dropping the
smaller penalties leaves minimum at least $3N/4$ with just the
good coordinates fixed. Both the good rows forced in and good
columns forced out are nonempty by zero endpoints. Bisect rows,
then columns, retaining the larger constrained minimum. Unions
of optimizers for the two row halves and intersections for the
column halves show that the parent minimum is at most the sum
of the child minima. Thus the final ordered pair certifies at
least $3N/(16k^2)$ by $P$ full solves. The sorting displacement
has slope at most $0.1$ in $d^1$, so the probability of the
indicated orientation is at least $0.45d^1_{ij}/n$ by subtracting
the two means. The good-pair floor and the weak record cutoff
leave at least $0.1d^1_{ij}/n$ in the final retained posterior
by the square-root inequality. This pays more than the target
by the choice of $N$.

Here are details for a selected matrix and field $w$ with
$\Lip_{D'}w\le\lambda$. All arguments for choosing the field are
on the fixed table before fresh Gaussian draws. Put $L_1=100\log(2n)$,
take a standard Gaussian $Z'$ and let $M(t')$ be the $0.95$
quantile of $F_0(p^1+t'VZ')$. For every base $b'$,
$b'p^1+t'\|b'V\|_2\le M(t')$ by the scalar normal tail.
The supremum over greedy bases of
$t'b'VZ'/(M(t')-b'p^1)$ with positive denominator is
one-Lipschitz and exceeds one with probability at most $0.05$.
Zero denominators have zero variance. The rotation and
exponential moment argument of Lemma~\ref{lem:p2-align} therefore
bounds $F_0(p^1+2t'VZ'/L_1)$ by $M(t')$ outside a
superpolynomially small tail. The polynomial norm bound pays
this tail in expectation.

For any unit $D'$-Lipschitz field $w'$ the expectation at
$p^1+t'VZ'/L_1$ dominates that at $p^1+t'w'Z_1/L_1$ for a
scalar normal $Z_1$. Indeed smooth the extension by convolution
with a compactly supported smooth probability density. Its
mixed second derivatives are nonpositive by the lattice inequality,
and its Hessian has zero row sums on each atom by invariance
under translation. Interpolate the two independent noises with
coefficients $\sqrt t,\sqrt{1-t}$. Gaussian integration by parts
gives derivative equal to a positive factor times the sum over
pairs of the negative mixed derivatives times
$(D'_{ij})^2-(w'_i-w'_j)^2$. This is nonnegative. Let the smoothing
radius tend to zero using the bounded gradients. Conditional on
a scalar normal exceeding a suitable number in $(0,1)$ its mean
is one, by continuity, with probability greater than $1/7$.
Jensen and nonnegativity, also using the unconditioned mean,
therefore give for $\lambda\le t'/L_1$
\[
 F_0(p^1+w),\quad b'p^1+\frac{t'}{P_1 L_1\sqrt k}
                  \mathcal W_{d^1}(b')
           \ \le\ 7(M(t')+n^{-B_{\rm tail}}),
\]
where $P_1$ is the constant loss of the full sign block.
For the second bound take a maximizing transport field divided
by $P_1\sqrt k$.

Use $t_i=L_1^{i-r-2}$ for $0\le i\le r$, with $r$ a sufficiently
large constant depending on $s$ and the polynomial bounds. Unless
the target is below $14n^{-B_{\rm tail}}$, the quantiles have
polynomial range and some adjacent pair has ratio at most
$k^{0.00001s}$. Read a greedy chain at each $p^1+t_i VZ'$,
$i<r$, with fresh draws. Discard draws with some normalized row
projection above $L_1$ in absolute value, of negligible probability.
At the indicated index with probability at least $0.04$ the value
$Y=b'(p^1+t_i VZ')$ reaches $M(t_i)$ and the value at twice
the displacement is at most $M(t_{i+1})$. Since the latter is
at least $2Y-b'p^1$, the preceding inequalities imply
\[
 Y\ge F_0(p^1+w)/14,\qquad
 t_i\mathcal W_{d^1}(b')/\sqrt k\le P k^{0.00001s}Y.
\]

To transfer this reading, on nested signed records redistribute
the initial weight $1+t_i\max(-L_1,\min(L_1,U\T Z'))$.
The unclipped moment is $p^1+t_iVZ'$ after multiplication by
$n$, and clipping changes it by a negligible amount by Gaussian
tails and Markov. Start with the same total mass on the posterior.
At each refinement assign target child masses clipped at four
times their posterior probabilities, then fill or remove up to
the assigned parent total respecting the capacities. The absolute
error increases by at most twice the clipped excess. Each deficient
cell has posterior mass less than half its original mass and its
excess is at most $24$ times the squared difference of square
roots. Summing the geometric series through the first radius
covering a pair gives contrast error $O(d^1_{ij}J_*)$ in birth
units for maximum squared Hellinger change per unit probability
radius $J_*$. Thus, with $Q_*$ the final retained posterior,
\[
 Y\le 4n Q_*[H(X)/R_0]+O(J_*)\mathcal W_{d^1}(b')+
                                     n^{-B_{\rm tail}}.
\]
Here use base feasibility on all consistent tables, the actual
unregularized residual as majorant, and take the mixture error
smaller than the last tolerance. The strong cutoff absorbs the
transport error since $0.00001s<0.00002s$. Round the grounded
field coordinates and projections on an inverse-polynomial mesh
after choosing the mixture. The norm bound makes the resulting
value error negligible. Draws and order comparisons can use
rounded normal quantiles with tails truncated at $L_1$, discarding
near coincidences within a finer mesh by the scalar density bound
and the mixture floor. The search and all trials are one observation.
The fixed-table alternative is success or an oversized prefix,
so no conditioning on the absence of a trigger is used.

If the oversized cap is attained on a constant fraction of good
successes, average the payments at successive trigger times,
counting missing triggers as zero. Otherwise a constant fraction
of the round count is started in expectation. Average at a uniform
round end, removing the negligible fraction of bad starts, strong
cutoff failures and oversized rounds. In both cases use the tower
property at the indicated stops. Thus a displacement of gain
$k^{-a}R_0/P$ using at most $Pk^{c'}$ leaves pays
$k^{-a-c'}R_0/(Pn)$ per success. The division by $n$ converts
birth lengths to probabilities. The recorded threshold ratios
are held fixed to the stated precision through the experiment,
so the same assertion holds after normalization. Multiplying by
$M'\pi_0$ and summing residuals over the disjoint original slabs
gives the claimed pressure whenever $a+c'<g$. On refined survivors
use the alternative reference of Lemma~\ref{lem:p2-passage},
substituting the original sign lift on \emph{all} nonimprovements
against the test incumbent with the same outside sets. Every
selected sum of nonnegative residuals is bounded by that slack
pointwise. The signed change of the entire reference costs
$o(1)(1+\Lambda)$ in expectation. This justifies the original
floor $F$ even for a selected refined subset.

\paragraph{Low range.}
For $m_0\le m\le2/3-0.005s$ use the fixed-coordinate procedure
of Lemmas~\ref{lem:p2-cuts-lp} and~\ref{lem:p2-cuts-depth}.
Use full birth distances and dummy cap $k^{b+1+0.00002s}$
in the score. Relative to the slab midpoint take a box of radius
$U_b=k^{b+4/3+0.001s}$, density proportional to
$\exp(-k^{0.004s}B_d(z-p^0)^2/2)$ and
$T_c=\lceil k^{A+0.012s}\rceil$ cuts. In both squared norms
of Lemma~\ref{lem:e2-quad} include the representative squares
divided by the squared cap to make the Gaussian nonsingular.
Use the immutable coordinates, one representative per current
block, and keep the full list of normals $g''$. After each
reading minimize the transport norm of a vector with the original
atom totals and all set sums bounded by the maximum read sums
on the corresponding sets. Stop at zero. Cut at the deep point,
test the remaining cube also after the last cut, and merge an
intra-atom pair of gap everywhere at most $M^{-3}$ only when
every separating current union has maximum read sum greater than
$M$ times the current score. Stop at the first failure. Here
$M=k^{B_M}$, $B_M\ge10B_1$, with $B_1>100$ large enough for the
floors and precision bounds of Section~\ref{sec:cuts}. Keep the
final optimizer as modular shift in every sign restriction, adding
it back on completion. At the reference this gives the optimizer
itself by base feasibility. The union of least prefixes and the
negative totals are auxiliary candidates.

The separate score work has power $1+A+0.012s\le5/3+0.00010s<a_0$,
and the joint power is $2+0.01212s<C-1$. Put
$o=\max(0.001s,A-1/3-0.0117s)$. The cheap chain has
$w_c'=\max(1,a_0(A+0.00003s))$ by \eqref{closing:mixed}. In \eqref{closing:rounds} the first
power is below $A-0.38$ since
\[
 0.5+0.00010s+\max(1,(5/3+s)(2/3-0.01187s))-(C-1)<-0.38.
\]
The second is below $A-1/3-0.0117s$. Also $2o<A$,
$1+0.00001s+o<4/3+0.001s$ and
$1/3+0.00502s\le A\le2/3-0.01190s$. Thus \eqref{closing:mixed} puts the
grounded comparator within a quarter of the box. On a high
member take $\eta=k^{-1/3-0.003s}$. The floor guarantees
$PA_{s'}^\circ U_b=o(\eta R_0)$ since $0.001+0.003<0.005$.

We find one field for the smaller uniform penalty, before any
fresh Gaussian readings. Any set splitting a final block has
value greater than $MR_0$ at its first splitting merge, since the
score only decreases. Subtracting the sign base costs
$PA_{s'}^\circ$ and changing a coordinate costs at least
$M^{12}R_0$. Thus its regularized residual is at least $MR_0/2$
in original value units. If two block members have mixed distance
at least $k^{-6B_1}$ use $k^{-2}$ times distance to one of them,
with sign widening their gap, zero in other atoms. Integration
over this gap already gives $\eta R_0/200$. Its endpoint norm
is at most $k^{-3/2}$.

Otherwise enlarge $S$ for the projection alone by adjoining every
outside label within $k^{-2B_1}$ of an original bad label.
At most one per bad label is possible by the good-pair lower bound.
Every nonsingleton block lies inside the enlargement. Write the
original noise as $N_1 Z'$ with
$B_d(N_1u)=k^{-0.002s}\|u\|_2$. Project orthogonally in standard
coordinates to make the noise zero on the enlarged set. In every
dyadic bin of bad-good distances in each atom take a maximal matching
and impose zero also on its good partners. Write $V_1=N_1\Pi$
for this projection. Its codimension is at most $Lk^{A+0.00002s}$.
For $\|u\|_2\le1$,
\[
                    E_{2,d^1}(V_1u)\le Lk^{-0.002s}.
\]
Use birth weights times $L$ on good pairs. If a mixed edge has
nonzero good end, its bad end was matched in that bin to a zero
good partner. The distance to this partner from the good end is
at most three times the edge length. Charge the partner weight
to the bad end, disjointly in each bin. Bad-bad differences vanish.

In each atom collapse the union of intervals between mixed means
in the same block, subtracting its length below each argument.
The total length removed is at most $k^{1-6B_1}$. Call the
contracted center $z_0$. For every
$z'=z_0+100\log(2n)V_1u$, $\|u\|_2\le1$, invert the map only
at good labels, using the least preimage on a flat. Keep bad
labels at their original means. The additional displacement is
at most twice the removed length on pairs of distance at least
$k^{-2B_1}$. Hence the inverse point $p^1+v'$ has
$E_{2,d^1}(v')\le k^{-0.001s}$. Contraction cannot increase the
zero-ended nonnegative extension by threshold integration.

Search the recorded linear inequalities
\[
                  g''z'\le\eta R_0/80+M^{-10}\|g''\|_1
\]
on this deterministic ball. Normalize nonzero normals in one-norm
and use a finite net fine enough for error $M^{-11}\|g''\|_1$,
retaining this error as outward slack. A violation gives the
desired inverse field of value at least $\eta R_0/200$. Indeed
on block unions the read sums are feasible, the sign contribution
costs $PA_{s'}^\circ U_b$, and if the regularized value were
smaller the total length of altered thresholds would be at most
$M^{-12}$, costing at most $2M^{-12}\|g''\|_1$.

If no violation is found, the linear bounds themselves give the
mass conclusion of Theorem~\ref{thm:p2-cuts-mass}. To verify this
use, scalar tails give them simultaneously for $z_0+V_1Z'$
with probability at least $0.98$. The box holds with room by
\eqref{closing:expansion}, the birth diameter $Pk^{b+1+0.00001s}$ and the Gaussian
row bound. Separate the convex hull of the reads from the open
score ball to get a dual field $w$ paying at least the final
score $R$ on each read. Translation by $-\eta w$ leaves slack
at least $\eta R/2+M^{-5}\|g''\|_1/2$ by the deep-point prefix
inequality. Thus the cube survives. On a failed merge its
witness $S'$ allows the further shift
$\eta\1_{S'}/(4M)$ since $g''(S')\le MR$ for every read.
This separates the proposed pair by more than $M^{-3}$, a
contradiction. Restore noise $M^{-20}$ in the removed standard
directions, reducing it by another polynomial if needed. This
costs $O(\log k)$ per removed dimension by the Gaussian density
ratio. The squared translated mean in standard coordinates is
bounded using \eqref{closing:mixed}, the collapse length and the unit dual slope
of $w$. The total relative entropy is at most
\[
 D'\le Lk^{0.004s}(k^{A+0.00002s}+1+k^{1/3-0.006s})=o(T_c).
\]
Here the last power is $k\eta^2$. The mass lower bound
$\exp(-2D'-2)$ contradicts $0.92^{T_c}$. This proves the search
claim including early stops.

Normalize the endpoint weights of $v'$ to Euclidean norm one.
Use their products with $2X_i-1$ as a single column block,
adjoining the full sign block. The two endpoint columns give
row distance at least $(w_i+w_j)d^1_{ij}/(2\|w\|_2)$ before
concatenation for original weights $w$. Zero displacement needs
only the full block. Thus the field fits the single-matrix test
without a packet loss. Use the original $S$ for the smaller
penalties, with cost $P(k+|S|^{a_0})$. The loss
$1/3+0.003s$ is strictly below $g$. On a miss the score itself
bounds the signed pairing by transport duality with the full
birth metric, as quantified below.

\paragraph{Candidate laws and their two moment transfers.}
We describe the additional score used in the next three ranges.
From birth keep two independent families of restricted ordinary
records, with inclusion rates $\pi\asymp k^{-\beta}$ for
$\beta=1/3+0.003s$ and $\beta=1/4+0.0005s$, respectively.
Include each label independently. On the induced population run
the permanent signed graph construction at every radius and average
the entropy potential over the restrictions with multiplier $1/\pi$.
The graph insertion bound is linear up to logarithms in the realized
population, whose expectation is $n\pi$, so this preserves the
budget. Expire at first crossing of scaled average divergence
$k^{0.00010s}$ times the radius. The stopped bound follows by
linearity. The average is a public calculation and needs no sample
of a restriction from the unknown table.

A candidate is a law $\nu$ of the slab bits with an extra bit $U'$,
and a dyadic $K_0\ge1$. Require disagreement at most
$PK_0d_{ij}/n$. At every probability radius $u$ require mean
squared Hellinger change from birth of the restricted signed
differences through birth radius $u$, ignoring $U'$, at most
$P\pi u k^{0.0002s}K_0$. Test both signs of every unit birth
Lipschitz field $\phi$ satisfying on the free pairs
\begin{equation}\label{closing:candidate}
 |\phi_i-\phi_j|\le
 n|\nu[(X_i-X_j)U']|/K_0+
 n|\mu_0[X_i-X_j]|+k^{-2}d_{ij}.
\end{equation}
Use the further cap and dummy constraints when specified. With
no dummy ground separately on each nonempty free atom. Use a
polynomial upper cutoff on $K_0$ large enough to make the tests
vacuous at the radius floor. Round probabilities to multiples of
$2^{-n^2}$ preserving sum and zeros by distributing the rounding
remainder among positive entries. The total error even on all bit
patterns is negligible compared with the additive arm. Use outward
factor-two slack for the tests and rational bounds on square roots.
Enumerating the resulting laws and vertices thus uses fixed
polynomial-bit coefficients. All choices depend on the readings
only through homogeneous comparisons.

We prove the transfer for a winning candidate. On the round's
ordinary law $\nu'$ the restricted Hellinger allowance against
birth is $P\pi u(k^{0.00010s}+J)$ by permanence and the squared
triangle inequality. Apply the following argument twice, from
$\nu$ with weight $U'$ and from $\mu_0$ with weight one, both to
$\nu'$. For a restriction $S'$ write $J_{S'}$ for the maximum
squared Hellinger change per radius between the two laws on
these nested records. Then $\E_{S'}J_{S'}\le P\pi K$ where
$K=k^{0.0002s}K_0+k^{0.00010s}+J$ in the first transfer and
$K_0=1$ in the second. The clipped redistribution above gives
a function $F_{S'}$ bounded by four on the target bits, with
moment error at most $P(d_{ij}/n)J_{S'}$ on each included pair.
For a matching of $\lceil k^{E}\rceil$ pairs with $E>2\beta$,
the number included is at most twice its mean outside an
exponentially small tail by independence. Multiply by $J_{S'}$
before taking expectation, using its polynomial maximum on the
tail. Divide by the mean matching count. Thus the graph of
pairs with $\E[J_{S'}\mid i,j\in S']>P\pi K$ has matching
number below $k^E$ for a sufficiently large logarithmic factor.
Remove endpoints of a maximal such matching for each transfer.

Change $\nu'$ to the mixed retained law \emph{before} expanding
the inclusion coefficients. Conditional on including $i,j$,
$F_{S'}$ is still bounded by four. This costs at most four times
the rejected disagreement plus the normalization and mixture
errors, hence at most $Lk^{-z}d_{ij}$ in birth units off the
level-$z$ exceptional sets, with the preceding mesh tolerance.
No inverse inclusion probability multiplies rejection.

At each fixed target bit outcome expand $F_{S'}$ in products of
$(\1_{i\in S'}-\pi)/\sqrt{\pi(1-\pi)}$, and denote coefficients
by $f_I$. The conditional mean given both inclusions consists
of $f_\emptyset$, the two singleton coefficients times
$\sqrt{(1-\pi)/\pi}$, and $f_{\{i,j\}}(1-\pi)/\pi$.
By Parseval the constant and singleton block has bounded norm,
so its moment coefficient costs $Pk^{\beta/2}$. For pairs put
$a_i^2=\sum_{j\ne i}|f_{\{i,j\}}|^2$. Then
$\sum_i a_i^2\le32$ and $a_i^2\le64\pi$. Indeed integrating
against the standardized bit of $i$ gives $\sqrt{\pi(1-\pi)}$
times a difference of two bounded conditional means, and Bessel's
inequality on the other bits gives the second estimate.

Independently color each level class with $\lceil k^c\rceil$
colors, where $c$ is given in the respective range. At each
outcome the sum of $a_i^2$ in any one color is at most
$P\max(k^{-c},\pi)\log^2(2n)$ except with superpolynomially
small probability. Divide by $64\pi$ and use
$\E e^Y\le1+(e-1)\E Y$ for $0\le Y\le1$ on the independent
summands. The same bound controls color sizes by
$P(1+|\text{class}|k^{-c})$. Integrate over the target law
before fixing the coloring, summing the exceptions for both
transfers and all classes. One choice therefore works with
negligible exceptional mass. Split oversized colors into packets
of the specified maximum size. Append to each packet matrix
only its incident pair coefficients, normalized by
$P\max(k^{-c/2},\sqrt\pi)\log(2n)$ and zeroed on exceptional
outcomes. This is a unit block. The needed pair always has a
packet endpoint, so the moment coefficient is at most
$Pk^{\max(\beta-c/2,\beta/2)}$. The singleton coefficient has
to fit independently. In particular at precision $a$ the first
two terms of \eqref{closing:candidate} times $k^{-a}$ are controlled by these appended
row distances times
$Pk^{-a+\max(\beta-c/2,\beta/2)}$, with an additive error
\[
 Pk^{-a-\beta}(k^{0.0002s}+k^{0.00010s}+J)d_{ij}
             +Lk^{-a-z}d_{ij}
\]
up to the mesh loss. Here we divided the first transfer by $K_0$.
These estimates include the two signs in \eqref{closing:candidate}, by the triangle
inequality. Only the indicated packet endpoint comparisons enter
the cone construction.

\paragraph{Intermediate range.}
Let $2/3-0.005s<m\le1-0.014s$. Set
\[
 \begin{gathered}
 t_1=A+0.003s,\quad T_1=\lceil k^{t_1}\rceil,\quad o=0.002s,\\
 \alpha=1/3+0.001s,\quad z_*=1/3+0.002s,\quad
 \beta=1/3+0.003s.
 \end{gathered}
\]
We have $0.01402s\le A<1/3+0.00502s$,
$2o<A$ and $a_0t_1<1$. With $w_c'=1$ both powers in \eqref{closing:rounds}
are below $o$, by substitution of the upper end for $A$.

Maintain jointly a predictor $u$ on all labels and two nonnegative
witness vectors $w',w''$. Ground $u$ at one birth representative
per atom. Impose
\[
 \begin{gathered}
 \Lip_d u\le k^{0.010s},\qquad E_{2,d}(u)\le k^{A/2+0.001s},\\
 |u_i-u_j|\le(w_i'+w_i''+w_j'+w_j'')d_{ij},\qquad
 w_i'\ge n^{-10},\\
 \|w'\|_1\le k^{A+0.0004s},\qquad
 \|w''\|_2\le k^{o/2+0.001s}.
 \end{gathered}
\]
This is a convex domain. The comparator $u_*=p^1-p^0$ belongs
to it by \eqref{closing:expansion}--\eqref{closing:mixed}, assigning the retained weights and large
linear deficits to the first witness and ordinary and final
uniform weights to the second. Add the first floor also to the
comparator. The second norm has room for the mesh and $L$,
and $o<0.010s$ gives the Lipschitz constraint.

Start with zero predictor, constant first witness $n^{-10}$
and zero second witness. Use the order $p^0+u$ projected over
the permanent deletions. On the balanced free vector $g'$ take
$R_*$ to be the maximum pairing over \eqref{closing:candidate} without a dummy and
over the symmetric intersection
\[
                  \Lip_d\phi\le k^\alpha,\qquad
                  E_{2,d}(\phi)\le k^\beta.
\]
Use rational outer approximations to Euclidean balls within
factor two, by a rational net of supporting directions.
At zero score $g'=0$ by the positive floor on distinct labels.
Stop and use that iteration. Include an undeleted birth iteration
for polynomial control and take the minimum score over all
readings with its actual prescription.

For $R_*>0$ write $g'/R_*=h'+s'$ as divergences of flows on
free pairs with heavy total cost at most $Pk^{-\alpha}$ and
smooth incident cost norm at most $Pk^{-\beta}$. Cost on a
directed edge is its nonnegative mass times $d_{ij}$. Indeed
dualizing the pair inequalities gives divergence $g'/R_*$
and pairing with each witness weight times its incident cost.
Maximizing in the weight ball gives its Euclidean norm. The
Lipschitz constraints instead give total cost. The polar of
the intersection is the convex hull of the two polars by
separation, proving the assertion. The smooth functional on the
whole population thus has $B_d$ dual norm at most $Pk^{-\beta}$.
Accumulate heavy incident costs and permanently delete a vertex
as soon as its sum reaches $k^{-\alpha}$. Even including overshoot,
every cumulative cost is at most $Pk^{-\alpha}$ and at most
$PT_1$ vertices can be so deleted.

\paragraph{Projection and witness deletion.}
Put $\eta_1=k^{A/2+0.001s+\beta}/\sqrt{T_1}$ and
$\gamma_w=k^{-\alpha+0.0004s}$. For two triples with predictors
$u,v$ and witnesses $(a',a'')$, $(b',b'')$ use the divergence
\[
 \frac{B_d(u-v)^2}{2\eta_1}
 +\gamma_w\sum_i(a_i'\log(a_i'/b_i')-a_i'+b_i')
 +\gamma_w k^{0.0013s}\|a''-b''\|_2^2.
\]
After each operation minimize this expression in its first
argument over the joint domain, taking the unprojected point
as second argument. Subtracting the divergences before and after
projection leaves the projection cost plus the inner product
of the objective gradient at the minimum with the comparator
minus the minimum. The latter is nonnegative by convexity.
For a smooth reading subtract $\eta_1$ times the vector representing
$s'$ in the quadratic inner product from $u$, leaving witnesses
unchanged before projection. The divergence decrease is at least
$s'(u-u_*)-\eta_1\|s'\|_{B_d,*}^2/2$ by expansion.

Before reading, whenever a present vertex has witness sum above
$k^{-0.0013s}$, halve the larger entry, respect its floor, delete
the vertex permanently and project again. At a first-witness
halving the decrease is $\gamma_w(b/2-a\log2)$ for old entry
$b$ and comparator entry $a$. At a second-witness halving it
is at least $\gamma_w k^{0.0013s}(b^2/4-a^2)$ by completing
the square. Each comparator entry is charged only once. Stop
at $T_1$ readings or at $T_1$ witness deletions, even between
readings. With $N_d$ witness deletions, telescoping over the
completed prefix gives
\begin{align*}
 \sum s'(u-u_*)+\Omega(N_d k^{-\alpha-0.0009s})
 &\le P\left(k^{A/2+0.001s-\beta}\sqrt{T_1}
               +k^{A+0.0004s}\gamma_w\right)\\
 &=o(T_1 k^{-z_*}).
\end{align*}
The first term includes the initial quadratic distance by
Lemma~\ref{lem:e2-quad}. The initial entropy costs at most a
logarithm times the first witness sum, and the second costs
$\gamma_w k^{0.0053s}$ with $0.0053s<A$. After division by
$T_1$ the displayed powers are $-\beta-0.0005s$ and
$-\beta-0.0002s$. The heavy pairing with the predictor costs
$Pk^{-\alpha-0.0013s}$ per step. Its comparator cost divided
by $T_1$ is at most
\[
 Pk^{-\alpha}
    (k^{A+0.0004s}/T_1+k^{o/2+0.001s}/\sqrt{T_1})
                      =o(k^{-z_*})
\]
by the cumulative maximum, total incidence and Cauchy--Schwarz.
Use feasible meshes for projection by mixing toward the zero
predictor with both witnesses $n^{-5}$ and rounding within the
resulting slack. The quadratic form and entropy Hessian have
inverse-polynomial lower eigenvalue bounds on grounded coordinates.
Thus objective precision can give any required inverse-polynomial
point precision. Compare rounded normalized flows by multiplying
through by $R_*$ and allow negligible error in their divergences.
All accumulated errors can be made smaller than the displayed
strict margins.

\paragraph{Counting the slopes of winning fields.}
Set $l_0=\min(\alpha,z_*-A/2)$ rounded down on mesh $0.000001s$.
For a weighted winner truncate its weights at $k^\alpha$, since
one such weight covers an incident edge. At successive $l$ from
$l_0$ to $\alpha$ in steps at most $0.000001s$ retain the values
on weights at most $k^l$ and extend by minimum cones of slope
$2k^l$ in birth distance. Use zero on empty restrictions and the
original field at the last level. The bottom has squared weight
sum $O(k^{2\beta})$ by paying $2k^{l_0}$ on omitted vertices.
Each subsequent difference has slope $O(k^l)$ and is supported
on the preceding omitted set of size at most $Pk^{r_l}$, where
\[
             r_l=2\beta-2l+0.000002s,\qquad
             g_l=t_1-r_l-0.0002s.
\]
Delete permanently at $\lceil T_1 k^{-g_l}\rceil$ appearances in
this support. Here $g_l\ge0.000798s-0.000002s>0.0006s$ and
$r_l+g_l=t_1-0.0002s$, so these deletions also number at most
$PT_1$. On a candidate win use one field of slope power zero.

On each summand restrict to free labels outside $S$ and extend
in $d^1$ with slope $Lk^l$ at least ten times the required slope.
Choose the value closest to zero between the maximum lower cone
and minimum upper cone, zero for no constraints. This is a
Lipschitz extension since it is a maximum and minimum of such
functions. Evaluate it even at deleted vertices. For a difference
let $S'_l$ contain the original support in $S$ and every nonzero
extension in $S$. At any fixed vertex, nonzero extension requires
a forcing witness. Bin witnesses by distance from that vertex,
keeping zero separately. The last witness in a bin was free on
all earlier such occurrences by permanence. It was within three
times the then forcing distance of the then witness, hence had
nonzero value too by the tenfold slope slack. At zero distance
the values agree. There are polynomially bounded positive
distances by the mixture. Thus the frequency is at most
$LT_1k^{-g_l}$ at every vertex and
$\sum |S'_l|\le LT_1 k^{A+0.00002s-g_l}$. Use zero displacement
on iterations with some $|S'_l|>k^{r_l}$. These are $o(T_1)$
since $A+0.00002s-g_l<r_l-0.002s$. Each forfeits at most one
normalized unit of displacement before scaling.

For each endpoint $j$ and each incident birth-distance bin fix
a vertex $h$ there minimizing $J_h$. Mark $j$ when its extended
value $V'(j)$ or any of these $V'(h)$ is nonzero. The same
frequency bound holds. If $j$ is unmarked, for $i$ in that bin
\[
 |V'(i)-V'(j)|\le Lk^l d^1_{ih}
                    \le Lk^l(1+J_i)d_{ij}
\]
by \eqref{closing:expansion}, $J_h\le J_i$ and the triangle inequality. If both
endpoints are marked use \eqref{closing:expansion} directly. If neither is marked the
extended difference is zero. A nonzero error requires at least
one end in $S'_l$. Thus the error has feasible endpoint weights
$Lk^l(\1_{S'_l}(i)+J_i\1_{i\ {\rm marked}})$, using the
unmarked-end estimate in either orientation. On the bottom
and candidate use all of $S$ and the unmarked deficit sum
without a frequency saving.

Before scaling, cumulative heavy error is at most
$L(k^{A+0.00002s}+k^{o+0.0001s})=o(T_1)$ by the per-vertex
cumulative bound. Average smooth error is bounded by $Lk^{-\beta}$
times the sum of powers
\[
 l_0+(A+0.00002s)/2,\quad l+(A+0.00002s-g_l)/2,\quad
 l_0+o+0.0001s,\quad l+o+0.0001s-g_l.
\]
Indeed use Cauchy--Schwarz for the average square root of support
size, and the one-norm for marked deficits before averaging.
At $l_0$ and up to $0.000003s$ rounding these powers are bounded
respectively by
\[
 z_*+0.00001s,\quad z_*-0.000389s,\quad
 z_*-A/2+0.0021s,\quad \alpha+0.0021s-0.000798s.
\]
The second is constant in $l$ and the fourth decreases, since
$g_l$ increases at twice the rate of $l$. Each is below
$z_*+0.0006s<\beta$. Sum the extended fields and scale by
$k^{-z_*}$ to obtain $v'$. If all $T_1$ readings complete,
their normalized gains sum to at least
$(1-o(1))T_1k^{-z_*}$ by the regret and error estimates.
If witness deletion stops the prefix, the extra credit
$\Omega(T_1 k^{-\alpha-0.0009s})$ alone dominates all losses
and $T_1k^{-z_*}$. Thus some completed iteration gives
$g'(p^1+v'-p^0-u)\ge k^{-z_*}R_*/2$. Choose it using the
recorded normalized vectors and round-start law. Its scaled slope
is at most $Lk^{\alpha-z_*}$ in $d^1$. The birth diameter and
predictor slope permit $U_b=k^{b+1+0.011s}$, also for the
perturbed point by \eqref{closing:mixed}. The required floor follows from
$1+0.011s+z_*=4/3+0.013s$.

Place each difference support and $S'_l$ at level $z_*-l$,
so that summand vanishes on the subsequent suffix. Put $S$ at
$z_*-l_0$ and use $z_*-\log_k w_i$ for the remaining bottom
weights, capped at $0.5-0.001s$. Use the earliest applicable
level, rounding down within $0.000001s$. For a candidate put
$S$ and the transfer exceptions at $z_*$ and use $z_*+z$ for
entry to the rejected sets at level $z$, with the same cap.
Take exception power $E=2\beta+0.0002s$, color power $c=0.0025s$
and packet allowance $0.0035s$. The coefficient powers
$\beta-0.00125s$ and $\beta/2$ are below $z_*$ by more than
$0.000001s$. The additive precision $z_*+\beta-o$ exceeds the
cap. The maximum class power less twice its level is at most
\[
 \max\{2\beta-2z_*, A+0.00002s-2z_*+2l_0,E-2z_*,
       o+0.00001s-2z_*,1-2(0.5-0.001s)\}+0.00001s<c.
\]
This leaves the required packet slack and
$z_*+0.0035s<g$. A packet absolute sum costs the square root
of its size times its Euclidean bound by Cauchy--Schwarz.
All deleted and first exceptional labels together number at
most $PT_1$, so each projected iteration and cheap reading costs
$Pk$ by $a_0t_1<1$. The score power is $1+t_1<a_0$ and after
incoming multiplicity it is $2+0.00312s<C-1$.

\paragraph{Short range and graded supports.}
For $1-0.014s<m\le1+0.00002s$ put
\[
\begin{gathered}
 a=1/6-0.0015s,\quad \beta=1/4+0.0005s,\quad
 E=1/2+0.0012s,\quad c=1/6+0.006s,\\
 d_y=5/12-0.0019s,\quad M_s=1+0.010s,\quad
 A=\max(0.0002s,1+0.00002s-m),\\
 v_0=0.006s,\qquad l=\max(0.00612s,A+0.000005s).
\end{gathered}
\]
Use ordinary cutoff $k^{0.000005s}$. The two costs in \eqref{closing:rounds}
are at most $0.01402s+0.5+0.00010s+1+0.000001s-(C-1)$
and $0.01412s-d_0$, both negative. Take the unions of the
matching covers on mesh $0.0000001s$ through $d_y$, starting
at $0.000002s$. Denote these nested sets by $S_z$. The ordinary
and rejection contributions have sizes at most
$Lk^{0.00011s+2z}$ and $Lk^{A+0.000001s+z}$ respectively.
Indeed the first follows from the squared threshold bound,
and the second from the rejected matching estimate since
$x+10t-m<A-0.00001s$. At the first level keep the stronger
$Lk^{A+z}$ bound from the simultaneous test above, since a
first entry there pays one. At later levels the preceding
threshold loses at most $0.0000001s$ in the exponent.
Off $S_z$ the ordinary distance lower
bound holds and the mean difference has slope $Lk^{-z}$.
Include the endpoints violating the distance lower bound from
the first level onward. For the two penalties set $S=S_{v_0}$
at the round start, removing deleted labels from $S$. Thus
off $S$ among free labels the ordinary lower bound and the
rejection test give the required retained good-pair floor.
Later exceptional sets only determine packets and transfer
levels. They add no low-penalty solves.

Use a list of nonnegative integer vectors in units of
$k^{-v_0}$, with scaled sum at most $k^l$. Round the unit to a
dyadic within a factor two. A suitable vector assigns to each
first entry through $v_0$ the preceding threshold rounded up,
with unit charge at the first level. Add rounded linear deficits
of size at least one in \eqref{closing:expansion}. This fits since the two sums of
size times preceding threshold have powers at most
$0.000111s+v_0,A+0.000002s$, and the deficit sum has power
$0.000005s$. The list has logarithm at most $Pk^{l+v_0}$,
by specifying the recipient of each unit. The vector is used
only in the proof of pressure.

Score an undeleted iteration separately. While the list is
nonempty average the remaining vectors uniformly, calling the
mean $\mu'$. Delete for this iteration just those vertices with
$\mu'_i\ge k^{-a-0.0002s}$, at most $k^{l+a+0.0002s}$ of them.
Read projected increments in birth order, with the dummy
balancing each free atom. On each atom put
$D'_{ij}=\min(d_{ij},k^{b+M_s})$ and give every dummy edge
length $k^{b+M_s}$. At mesh $0.0000005s$ from $-0.0001s$
to $r_{\max}=1/4-0.0006s$ compute
\[
 W_r=\max_\phi g'\phi,\qquad R_*=\max_r k^{-r}W_r,
\]
where $\phi$ is unit Lipschitz in $D'$, zero at dummies and
supported on at most $\lceil k^{E+2r}\rceil$ free labels in
total. Allow all labels at $r_{\max}$. Include the full candidate
test \eqref{closing:candidate} with the same cap and dummies in the maximum at weight
one. Stop on zero. Use the minimum of all iteration scores.

Holding $g'$ and deletions fixed, for each remaining vector form
\[
 H(w)=\max_{\psi}\{g'\psi:
       |\psi_i-\psi_j|\le(w_i+w_j)D'_{ij}\},
\]
giving each dummy weight and value zero. Enumerate supports and
vertices before comparing objectives. With dyadic lengths and
weights, tight difference constraints along rooted paths give
coordinates on one common polynomial-bit grid. Thus even sums
over the list and division by its size use polynomial-bit
coefficients. Remove every $w$ with $H(w)\le4\E H(w)$.
Nonnegativity and Markov remove at least half, and all if the
mean vanishes.

To bound this mean average the maximizing fields to get $\bar\psi$.
It satisfies the difference constraints with weights $\mu'$.
For $y$ from $a+0.0002s$ through $d_y$ in steps at most
$0.000001s$, extend its restriction to $\mu'_i\le k^{-y}$,
including dummies, by the minimum cones of slope $2k^{-y}$ in
$D'$. At the start this gives $\bar\psi$. Consecutive differences
have slope at most $4k^{-y}$ and support at most
$k^{l+y+0.000001s}$ by the sum bound. Couple each difference to
\[
 r=\left\lceil\max\left(-0.0001s,
               (l+y+0.000001s-E)/2\right)\right\rceil_{0.0000005s},
\]
where the subscript denotes rounding up to the indicated mesh.
Use the full level if this exceeds $r_{\max}$. The objective of
the difference in absolute value is at most $4k^{-y+r}R_*$.
Before rounding, $y-r$ is increasing on both arms. At the first
$y$ the constant arm applies since $l\le0.014025s$, and the
rounding loss is at most $0.0000005s$. At the final extension
$d_y-r_{\max}=a+0.0002s$. Thus telescoping gives
\[
             \E H(w)=g'\bar\psi\le Pk^{-a-0.00019s}R_*.
\]

Use the iteration which removes the witnessing vector. With
winning potential $\phi$ prescribe, off $S_{v_0}$, the displacement
\[
           p^0-p^1+k^{-a-r}\phi,
\]
centering the mean difference at an atom representative. Use
$r=0$ for a candidate. Its slope in $d^1$ is at most $Lk^{-v_0}$
since $a+r>v_0$. Extend by minimum cones of this slope, zero for
an empty restriction, and clamp the displacement at absolute
value $Pk^{b+M_s-a+0.00015s}$. The prescribed values survive.
Here is the span estimate in probability units. Use the original
atom, even on selecting a refined leaf. Its merging witnesses
have lengths at most $k^{0.5+0.0000001s}v$ and its squared
paths have budget at most $k^{1+0.0000001s}v^2$ by
Lemmas~\ref{lem:p2-birth-res} and~\ref{lem:p2-passage}.
Keep the entire node for paths leaving the atom. Refinement
restricts the endpoint pairs and does not erase these records.
For $Z_i=X_i-X_{j(i)}$ relative to the original representative,
take successive differences $D_z$ of ordinary conditional
expectations on nested signed records through $k^zv$, starting
from zero at the first projection, with mesh at most $0.00001s$.
Stop at $z=0.5+0.00001s$ rounded up in radius. The last
record determines $Z_i$ by the merging tree, so there is no
tail. Each difference is bounded by two. Its second moment
is at most $Pk^{1+0.000011s-z}v$: at zero use the split
watch, and thereafter take two independent copies given the
preceding record. Short edges cancel and the other lengths
sum to at most the squared budget divided by the preceding
radius. Ordinary comparability bounds the expected number
of differing long edges by this sum up to a constant.
The squared difference is at most twice its absolute value,
and projection decreases the residual second moment.
The linear estimate in Lemma~\ref{lem:p2-exchange} bounds
$|(Q-\mu)D_z|$ by
$P\sqrt{k^zvJ\,\mu[D_z^2]}+Pk^zvJ$. Summing gives
\[
 |(Q-\mu)Z_i|\le
 P v\big(k^{0.5+0.00003s}\sqrt J+k^{0.5+0.00001s}J\big)
\]
for the round-start ordinary posterior $Q$. Indeed the cross
term uses the square root of the second moment times
$Pk^zvJ$ under the radical, and the linear terms sum only
through the last radius.

The absolute watches bound the starting span by
$Pk^{0.5+0.00001s}v$ on original atoms, also by the
whole-atom bound $Pk^{i_c}v$ on an installed row.
With $z_G=Q(G)\ge1/2$, subtract the starting mean $\mu Z_i$
before dividing by $z_G$. The extra normalization term is
$(1-z_G)\mu Z_i/z_G$, bounded by twice that initial span.
The rejected numerator is bounded by the probability of a
differing merging edge on $G^c$. One such edge per disjoint
slab gives at most $Pnk^{0.5+0.00001s}v$ witnesses per world.
Taking the maximum before averaging and dividing by $M'\pi_0$
gives $Pk^{0.5+0.00001s+x+10t-m}v$ as an initial expectation
bound relative to success. For the drawn slab take the
ordinary conditional probability of rejection and a split
on any merging edge jointly. Stop this nonnegative martingale
at its first excess over $k^{0.000001s}$ times that bound.
The crossing probability is $o(\pi_0)$, so the enlarged bound
holds simultaneously at all retained starts, including one
selected by a later trigger. With $J\le k^{0.000005s}$ the cross, linear
and normalization powers after removing $v$ are at most
$0.5+0.0000325s,0.5+0.000015s,0.5+0.00001s$.
These and the rejected power are below $M_s-a+0.00015s$.
Multiplication by $n$ restores the common $k^b$ factor.

The error from this prescription on all free vertices is feasible
for the constraints of $H(w)$ up to $Lk^{0.00001s}$. On a
capped edge or dummy edge touching a bad label divide the clamp
and the prescribed span by the cap and use $w_i\ge k^{-v_0}/2$
there. On a shorter edge take the first entry of either end.
The mean change costs the preceding threshold, or at first
entry the linear bound \eqref{closing:expansion}. The extension costs
$Lk^{-v_0}(1+J_i+J_j)d_{ij}$ and the potential costs
$k^{-a-r}d_{ij}$. The charges in the vector cover their sum.
Hence the leading pairing $k^{-a}R_*$ loses $o(k^{-a}R_*)$.
Use the resulting point without further clipping. Sorting and
subtraction fit $F+b+M_s+0.0002s$ since the displacement power
plus $a$ saves $0.00005s$ and the birth sorting span itself
costs only $Pk^b$. The full level controls the certificate norm
by $W_{r_{\max}}\le k^{r_{\max}}R_*$.

Put deletions and $S_{v_0}$ at $v_0$, later entries at their
preceding levels and the rest at $d_y$. Advance support labels
to $a+r$ if earlier. For a candidate advance both transfer
exception sets to $a$. On later suffixes the supported field
vanishes, or the candidate admits the two moment transfers.
Here $E>2\beta$, $\beta-c/2=1/6-0.0025s<a$, $\beta/2<a$
and $a+\beta-d_y=0.0009s$ covers the additive errors.
The largest class power less twice its level is at most
\[
 \max\{0.00012s,E-2a,l+a+0.0002s-2v_0,
              A+0.000004s-v_0,1-2d_y\}+0.00001s<c.
\]
The packet allowance is $1/6+0.007s$, including the square
root for the absolute sum, and $a+1/6+0.007s<g$.
Since $|S_{v_0}|$ is at most
$L(k^{0.00011s+2v_0}+k^{A+0.000001s+v_0})$ and both powers
are strictly below $l+a+0.0002s$, adjoining the deletions
still costs $Pk^{l+a+0.0002s}$ labels. Thus
$a_0(l+a+0.0002s)<1$, restricted solves cost $Pk$
and halving costs power $1+l+v_0<a_0$. Adding the incoming
power gives at most
\[
 1+0.00010s+\max(1+0.00002s+0.01212s,
                        1+0.000205s+0.006s)<C-1.
\]

\paragraph{The remaining range.}
For $m>1+0.00002s$ use only the undeleted candidate iteration
with dummy and cap $k^{B_0}$. The $k^{-2}d$ arm of \eqref{closing:candidate} and
the dummy edges still permit testing a polynomially small
multiple of every coordinate vector. Use $0.5+0.00010s$ rounds
in exponent, oversized cap $0.00010s$, ordinary stop at
$k^{-0.000006s}$ and retained allowance $k^{0.00002s}$.
The extra powers in \eqref{closing:rounds} with $w_c'=1+0.000001s$ are below
$-0.000006s$, as are $j-m+5t$ and $-d_0$. At $z=0.000002s$
the first set is empty outside a vanishing fraction. Indeed
the birth singleton count divided by the success count has
power $1+0.000004s-m+0.000004s<0$, the rejected contribution
has power $x+10t-m+0.000002s<0$, and the ordinary change
costs $Lk^{-0.000006s+2z}=o(1)$. Thereafter the ordinary
counts $Lk^{0.00011s+2z}$ suffice since $x+10t-m<0$.
On these good starts take $S=\emptyset$, with no deletions.
The retained distance test at this first level supplies
$\omega_0$. Use the same levels through $d_y$ and transfer
exceptions at
$a$. Now the final point is precisely the birth point plus
$k^{-a}\phi$ up to atom constants. Its span
$P(k^b+k^{B_0-a})$ gives the fourth floor. The packet and
coefficient inequalities just proved still hold.

This score costs $Pk$ per member. With $h$ the original count
power and $u=h-j$, the thinned count power is at most
$u+0.000002s$ through $H_s-1$ of Lemma~\ref{lem:p2-ranks}.
At unconditional entrance $j=1$ and the last position band
extends to $C-1+5t$. Pass all at the birth ceiling and use
the actual $Pn\rho^5/k$ bound until a tested tail or a smaller
size bound applies. Multiplying by $Pk$ and thinning by $k^{-1}$
costs $Pk^{C-1+5t}$. Once $u\le C-2-0.000002s$ the tested
bound gives $1+u+0.000002s\le C-1$. Replay has
$q+f_0\le h+0.000002s$ and inherits the same domain.
Restoring $k^j$ gives the asserted unthinned cost.

\paragraph{Signed use of a recorded order.}
For clarity we detail the conversion on improving selections.
Read the selected order in the combined probe of
Lemma~\ref{lem:p2-exchange}. Let $Q$ be its ordinary posterior
and $J'$ its ordinary information charge. The selection is
recorded before pairing, so in birth units the field is
$nQ[\1_G(X-\mu_0 X)]$. The allowance and probe budget give
$\E\sum_{\rm selected}(1+J')\le P(k^q+k^{j+5t})$.
Here the improving count alone is at most $Pk^q$. The extra
$5t$ is charged to information and fits inside $0.000001s$
in the signed divisor.
For short edges use the whole joint mass, bounded by ordinary
mass. Its slope is $P(1+J')$ by the square-root estimate and
the birth watches. With $U'=\1_G$ the law $Q$ and dyadic
$K_0$ just above $1+J'$ satisfy the restricted records by
the squared triangle inequality. Thus division by $P(1+J')$
suffices for \eqref{closing:candidate} and the ordinary Lipschitz constraint.

Center at atom representatives. For dummy and cap constraints
add to this divisor twice the maximum oscillation divided by
the cap. The ordinary oscillation is at most
$Pk^{b+0.5+0.00003s}(1+J')$ by the truncated record
calculation above, since $\sqrt{J'}\le1+J'$ with no cutoff.
The joint field uses the unnormalized mass, so the subtracted
birth contrast on rejection costs at most its initial span.
For the rejected part take the maximum
before averaging. In each distance bin the event of a differing
pair in a selected slab is bounded by the number of disjoint
differing pairs on the table. The split count of
Lemma~\ref{lem:p2-ranks} and the pointwise selection tail give
summed rejected oscillation at most
$Pk^{x+10t+\min(q,b+0.5+0.00001s)}$, using $nD=k^{x+10t}$. In the last range
\[
            x+\min(q,b+0.5+0.00001s)\le q+B_0.
\]
The earlier dummy caps dominate the ordinary span and $k^x$
in the short range. For the low range use the full birth
slope to the representative and the birth diameter. In the
intermediate range there is no dummy. Thus the summed divisor
is at most $Pk^{q+0.000001s}$ including the $10t$ loss.
The enlarged original cap gives this conclusion at every
smaller allowance as well.

For the low score use the minimizing vector of the recorded
relaxation, which is feasible on the read constraints. The
transport pairing uses its norm, and the lift uses its set
inequalities as in Lemma~\ref{lem:p2-cuts-lp}. For projected
orders the deleted coordinates, free totals and subtracted
predictor cost $PA_{s'}^\circ$ in norm. Pair them with the
preceding span estimates. The birth term of the sorted order
has the favorable sign up to $PA_{s'}^\circ k^b$ by prefix
integration. For a perturbed sorting order subtract its
perturbation too, by the weighted test after grounding.
The predictor has feasible slope and incident weights after
division by a constant, since its slope is at most
$k^{0.010s}$ and its squared weight sum is bounded by the
two witness budgets. On the predictor's retained mean term
use the internal variation bound of Lemma~\ref{lem:p2-exchange}.
Consequently the additional powers before division by $n$ are
\[
 F+q+b+0.5+0.00003s+5t,\qquad F+x+b+0.5+0.00001s+10t.
\]
They multiply the trimmed endpoint and width quantities.
All changes of outside context are priced separately in (II).
Dividing the score term by $n$ proves the asserted miss bound.
\end{proof}

\subsection{Original positive ranks and the preliminary pass}
\label{sec:p2-prelim-pass}

We spell out the incoming invariant of Lemma~\ref{lem:p2-ranks}.
Set $\delta=0.000002s$. Carry the last effective count and
improvement powers $(r_{\rm in},p_{\rm last})$, initially
$(C-1+5t,a_0)$, with $p_{\rm last}\le r_{\rm in}-f_0$.
An initial miss uses these birth bounds on the next eligible
domain. On an effective hit transition at $h'$ freeze the
predicate and use
\[
 p_{\rm out}=h'-f_0,\qquad
 \text{outgoing solve rate at least } k^{-p_{\rm out}}.
\]
Round membership $k^{-j'}$ and further thinning
$k^{j'-p_{\rm out}}$ up to dyadics and clip at one.
Here $h'\ge f_0+j'$ and the product is within a factor four
of the target. Use fresh coins. For a fixed table order the
improving hits by increasing minimum. Missing the first
$\lceil Pk^{p_{\rm out}}\rceil$ costs at most $\exp(-P)$,
and hitting one leaves at most this many strict improvements.
Store $(h',h'-f_0)$. The expected solves cost $Pk^{f_0}$
in count, or $Pk^{f_0+\delta}$ even on a list of power
$h'+\delta$. Both fit by $f_0+a_0=C-1-0.00027s$.

A primary hit at cost $c<c_*$ enters at
$H_s-c_*+c>2+0.000038s+c$. An initial secondary hit starts
at $H_s$. A secondary hit steps down by at most $0.000001s$,
and a conditional miss increases $E,j$ equally, preserving
the target and both bounds on the restricted list. At $E=1$
the positive entrance is this same $H_s-1+j$. At unconditional
entrance pass all at $C-1+5t$ with $j=1$. On positive descent
finish first when $r_{\rm in}\le f_0+j$, taking all as final
hits with solve power $j$. Otherwise pass all without change
if $r_{\rm in}\le h$. Next apply the ordinary short-domain rule
of Lemma~\ref{lem:p2-ranks} or, on a trained short sample, use
the entire frozen incoming predicate, including unexamined
members. Whenever such a size bound lowers the carried power
apply the outgoing solve on the whole resulting hit predicate.
A sequence of unchanged steps first crosses the carried count
by at most the last step. Thus at every effective positive test
\[
 r_{\rm in}\le h+\delta,\qquad
 p_{\rm last}\le r_{\rm in}-f_0\le h-f_0+\delta=:p.
\]
This gives $Pk^p$ actual improvements before training and on
the miss list before replay, without using solves on the new
hits. At $h=f_0+j$ the input still uses $p=j+\delta$.
Only the outgoing final hits use $p_{\rm out}=j$. After
either finish use $p=j$ for the remaining improvements,
at most $Pk^j$ and none at $j=0$.
Use $\delta_0=0.997s$, $C=3+0.01527s+\delta_0$ and put
\[
\begin{gathered}
 q_0=1.5+0.009s,\quad p_0=5/3-0.011s,\quad
 r=1/6-0.020s,\quad H=4/3+0.020s+\delta_0,\\
 K=11/6-0.016s,\qquad f_1=1/3+0.01196s.
\end{gathered}
\]
The purpose of the preliminary pass is to pay for sorting even
when an ordinary score is zero.

\begin{lemma}[Original positive ranks]\label{lem:p2-prelim-pass}
For $h>2+0.0008s$ the original score admits threshold exponent
$C+0.01-h$ with a power saving in the signed estimate. Below
or at this division one may use exponent $20$. At a live check
with $\Lambda\le k^\ell$, the ordinary grouped list can start
replay with allowance at most $q_0$, or with allowance $p\le p_0$
and saving $r$ on the trimmed endpoint and width terms when
$p>q_0$. Members removed by the preliminary score cost at most
$Pk^{p_0+H+\ell-C}$ in the signed score estimate.
\end{lemma}

\begin{proof}
\textbf{The score at high counts.}
Use the actual greedy vector $r_s$ in birth order in the fixed
reference atom contexts, including on improvements. Read the
negative set of the atom totals and lower the starting incumbent
locally by this candidate. Recompute the endpoint and width bound
$A_*$ with that lower value. The negative total is bounded by
the first endpoint excess plus the intervening widths, and the
positive total by the second endpoint excess plus those widths,
by adding the complement. Thus matching the totals with norm at
most $2A_*$ is feasible. Include this candidate in the auxiliary
sample and test it for exceptions. The score in birth units is
\[
 \min_w n\mathcal A(r_s-w),\qquad
 \mathcal A(v')=M_{d^0/n}(v')+k^{-0.010s}\mu_0|v'X|,
\]
where $w$ matches every atom total and $\|w\|_1\le2A_*$.
Use the same polyhedral approximation as the predictor of
Lemma~\ref{lem:p2-exchange}. Enumerate the signs in the moment
and the dual vertices of the resulting program. This uses $Pk$
queries. On nonimprovements the sign base $c_s$ is feasible.
On an improving miss the candidate exception test gives
$A_s^\circ\ge A_*$, so the actual predictor $w_b$ has discrepancy
at most a constant times the score.

Combine the predictor subtraction with the lift before applying
duality. The vector $r_s-w_b$ has zero atom totals. Center at
$p^0$ within each atom. The unfavorable part of $-r_sp^0$
costs $Pk^b A_s^\circ$ by integrating the sorted prefixes
against the auxiliary lower bound, including the undeleted
prefixes in the test. For $w_b$ use its norm and the initial
span. In the remaining pairing the summed expected
$E_{2,d^0}$ norm of the fields $nQ[\1_G(X-\mu_0 X)]$ is
at most $Lk^p$. Indeed the path information term $Pk^{j+5t}$
fits since $j\le1$ and $p>1.62$. Use the birth watches up to the probe
and at each relative threshold $k^{-z}$ through $z=1/2$ take
maximal matching endpoints for the probe change. There are at
most $Lk^{2z}(1+J')$ by the tangent bound. Paying the previous
threshold at first entry, the final threshold elsewhere and
the linear deficits above constant order gives norm
$L(1+J')$. For rejection let $M_s'$ be the maximum over disjoint
pairs of the sum of rejected disagreement divided by birth
disagreement. Its summed expectation is at most $LnD$ by the
matching count in each bin and the tower property. At relative
threshold $v'$ at most $M_s'/v'$ disjoint violations occur.
Thus even the one-norm of the extra weights is at most $PM_s'$.
Subtracting the birth mean on rejected outcomes adds at most
$P\sqrt k(n\rho^5/k)D$ in expectation. All these charges fit since
$p>2+0.0008s-f_0>1.62$. With $e=C+0.01-h$ we have
$p+e=C+0.01-f_0+0.000002s<C$, proving the signed saving
including the threshold rounding.

For the converse test let $R$ be the measured threshold and
draw uniformly on the padded path domain of size $M'$. When
the required count is present the success probability is at
least $k^h/(10M')$ after the count exclusions of
Lemma~\ref{lem:p2-ranks}. In particular the refinement and
exposure bounds are negligible since $h+b>2+0.00003s$.
On success read the sign base. The nonnegative atom residual
dominates $(r_s-c_s)X$, with $(r_s-c_s)p^0\ge0$ by the greedy
order. Scale this inequality toward zero to make its augmented
norm in birth units equal to the target $R$ up to the fixed
approximation factor. The positive distance floor then bounds
the coefficients polynomially in units of $R$, so Hamming
regularization above that bound preserves the inequality.
The ordinary information powers per success are at most $j-h+5t=-u+5t$
and $-d_0$ for the path and the solve. The two matrices of
Lemma~\ref{lem:p2-exchange} test respectively the incident norm
and the absolute moment, shifting the center back to birth.
The cutoff losses there vanish since both powers are at most
$-d_0$ here. At the selected reading charge the matching failures
by $LnD/k^h=o(1)$ even with its small cutoff loss, using the
posterior tower also after the Gaussian trials. Thus the
calibration of Lemma~\ref{lem:p2-align} pays $R/(Pn)$ per
success. There is no sorting error in this test. Multiplication
by the domain size gives $k^hR/(Pn)$ in the averaged comparison,
with the threshold ratio kept in its recorded band. In particular
$h+e-C=0.01$ exceeds the rank offsets.

\paragraph{Ordinary ranks.}
Here $p\le5/3-0.011198s\le p_0$. At the original test take
the minimum of the applicable undeleted, moving and grouped
scores, the last with $m=h$ and the enlarged original cap.
Keep the minimizing prescription on misses in both comparisons.
At a zero training score the two index-update miss sets are
empty. Retain the actual minimizing order, ties and deleted
coordinates. Zero is a rank nonhit against every nonnegative
strict threshold, except under a pass-all rule.
Training grid tests use their own grid scores. Saved moving
policies require only earlier readings on a fresh evaluation.
For pressure separate the exposed contribution by
Lemma~\ref{lem:p2-sampling}, Theorems~\ref{thm:p2-laplace-learning}
and~\ref{thm:p2-trained-tuples}, and Lemma~\ref{lem:p2-last-tuples}
on their respective $u$ intervals. On the remaining grouped
members the original incoming bound is $Pk^{h+0.000002s}$
and $h-j\ge f_0>m_0$. Lemma~\ref{lem:p2-grouped} applies.
Indeed a high minimum passes every applicable lower test,
and all original floors are below $10$. At least one of the
classes carries a logarithmic fraction of the count. Use the
grid lower test on a training branch. This proves the original
pressure estimate at exponent $20$. For the initial upper
estimate the full birth slope suffices on exposed orders.
Together with the grouped signed estimate this costs
$Pk^{p+20+0.000001s-C}$, allowing also the two sorting terms
at their unreduced powers.

\paragraph{Preparing the list.}
Start directly at $p$ if $p\le q_0$. Otherwise take a fresh
auxiliary path sample at rate $k^{-j}$ first, update the
incumbent and finish the live checks. Use the older incumbent
in local lowering and the updated one for exceptions. Keep this
sample across retries. Write
$B_{\rm trim}=B_{\rm sl}+k^{-\epsilon}T_{\rm end}$ with the
measured coefficients of the scale. Endpoint excesses increase
weakly as the incumbent decreases. Trimming at fixed ranks
preserves this monotonicity, and the width term is unchanged.
The reservation inequalities of Lemma~\ref{lem:p2-birth-res}
use only these terms for the sorting and subtraction bounds,
so $B_{\rm trim}\le P\Theta$ can replace $\Theta$ there and
in the associated floors. Keep a switch per original rank and
induction level, initially unset. At zero scale use the zero
convention. For $p>q_0$ before the switch is set recompute
$B_{\rm trim}/\Theta$ at every positive-scale use, even for
a saved prefix, a zero original score or a score below cutoff.
Permit the $p$ start only on the strict small side $<k^{-r}$.
Use a downward dyadic boundary within a factor two, so the
complement retains the lower bound up to a constant. Suspend
this start otherwise. The current saving applies to every
sorting, subtraction and floor term, since
\[
 1+0.00006s+p_0+0.5+0.00004s-r<C,\qquad p_0-r=q_0.
\]

On the other branch use the actual measurement at first need
and define the virtual mark predicate on the remaining grouped list
by top score at least $B_{\rm trim}k^{H+\ell}$. Compute its ordinary
expected count on prior rows immediately before sampling. If it exceeds $k^K$, discard in
the lower estimate only the refinements, current improvements
and auxiliary exceptions, with powers $1.5+0.001s,p_0,j<K$.
The top experiment applies with $K$ replacing $h$, since
$j-K+5t\le1-K+5t<-d_0$ and $x+10t<K$. The retained lower threshold
is $k^{H+\ell-r}\Theta$ up to constants. This gives
\[
 \Lambda+o(1)(1+\Lambda)\ge k^{K+H+\ell-r-C}/P,\qquad
 K+H-r-C=0.00873s,
\]
contrary to the induction premise. Thus independently sample
original positions before testing membership at rate $k^{-q_0}$
(up to dyadic rounding), evaluate the frozen predecessors first and
then the mark predicate on sampled positions, and solve only sampled
marks up to the cap $\lceil k^{f_1}\rceil$. We have
$K-q_0=1/3-0.025s<f_1<f_0$ and $j\le1<q_0$.
On overflow discard the attempt including its threshold, keep
the readings, restore the live checks and retest the current
ratio before trying again. Only completion freezes the predicate.
The joint tails proved below give $Pk^{q_0+f_0}$ members and
$Pk^{q_0}$ improvements against the lowered incumbent.

On the first completed large pass set the switch permanently
for this rank and level in the epoch. Keep the top order,
threshold, incumbent and marked predicate of that completion.
Use only its $q_0$ chain on marks thereafter, even if the
ratio falls. The $p$ chain is never used again there. On unmarked
improvements use the frozen top order. Its predictor subtraction
is bounded by the top calculation at allowance $p_0$, since
$B_{\rm trim}$ at freezing is at most the current $P\Theta$.
The comparison on a refined member changes outside contexts
only by the passage charge. The resulting signed score power
is $p_0+H+\ell-C=\ell-0.00627s$. This proves the lemma.
\end{proof}

\subsection{Replay and the end of the descent}
\label{sec:p2-replay}

We work at one live check. A level of the induction is a bound
on the averaged slack. Inside a level the sampling loop decreases
an allowance for the number of improvements. The thinning exponent
$j$ of the original rank stays fixed.

\begin{lemma}[Banded replay]\label{lem:p2-replay}
At a live no-gain check with $\Lambda\le k^\ell$,
$0.000001s\le\ell\le22$, the replay tasks either admit the
next bounded sampling operation or, on completion, give
\[
          \mathcal E_{\rm miss}
             \le Pk^{\ell-0.000004s}+o(1)(1+\Lambda)
\]
in (II), with power savings in the little-oh. All tasks use the
original path budget up to logarithmic factors.
\end{lemma}

\begin{proof}
First apply the current sorting decision of
Lemma~\ref{lem:p2-prelim-pass}. In particular a required large
pass precedes any shortcut based on the original threshold.
Index each replay chain by original rank, level, start ($p$
or $q_0$), original ratio band and step. The two starts share
only the original data and the completed preparation before
the switch test. Give them separate auxiliary samples, incumbent
snapshots, predicates, terminal tasks and retry counters.
Use the public ratio of the original threshold $R$ to $\Theta$.
For zero threshold there is no positive score charge. Below
$k^{C-p-0.00002s}$ the original score costs at most
$Pk^{-0.000019s}$, also on a marked sublist with smaller
allowance. These cases skip only score replay. The top order
on the frozen unmarked complement, or the currently valid
saving on the unswitched list, still pays the sorting debits.
Cover the rest through $Pk^{20}$ by $[\lambda,2\lambda)$
and start with the permitted allowance $q$.
Before priority restrictions keep the entire local list. Its
size, number of current improvements and unthinned path work
are at most
\[
          Pk^{q+f_0},\qquad Pk^q,\qquad Pk^{C-1+j+5t}.
\]
These are the original pruning bounds or the completed preliminary
bounds. In the original case $p+f_0=h+\delta$ and the
pre-pass bound is inherited on misses. Previous eligibility
tests remain frozen. If $q>j$ put
\[
 m=q+m_0,\quad T=C+\ell-q-0.000005s,\qquad
 q'=\max(j,q-0.000015s).
\]
Define the fresh grouped score on the full virtual list before
thinning marks, using the restored cap. Evaluate its predicates
only on the sampled paths. Take the minimum with the original
score. Sample the auxiliary candidates afresh at rate $k^{-j}$,
lower the incumbent, and send exceptions to the terminal branch.
Freeze the comparison data and updated incumbent for the pressure
test. Mark if the minimum reaches $Rk^T/\lambda$, rounding the
multiplier upward within a factor two. On unmarked improvements
use the minimizing order with identical ties in both lifts.
The new score is at most the old one even off the band and needs
no entry in $\Theta$. On the band it is at most $5k^T\Theta$
including ratio oscillation. Thus its contribution is at most
\[
            5Pk^{q+T+0.000001s-C}=5Pk^{\ell-0.000004s}.
\]
The two sorting powers fit by $q\le q_0$ or the rechecked
saving $r$. In the first use $q-r\le q_0$ on the small
branch, and in the second even
$1+0.000033s+x+0.5+0.00001s+15t<C$.

Here $q+f_0=m+0.00008s$. To check the lower tests, upper bounds
on $q$ plus the floor after removing $1+0.000033s$ are, in order,
\[
\begin{array}{l}
 2/3-0.005s-m_0+5/3+0.005s,\\
 1-0.014s-m_0+4/3+0.015s,\\
 1+0.00002s-m_0+1+0.010s+0.0002s,\\
 0.00002s+\max(q_0+0.5+0.000032s,x+0.5+0.00001s).
\end{array}
\]
For the last row subtract $b$ from the cap and use
$q+\min(0,b+0.5+0.00001s-q)\le b+0.5+0.00001s$,
and $q-r\le q_0$ on the small-ratio branch. Restoring the
common term gives strictly less than $C-0.000005s$ in each
case. If the expected ordinary remaining mark count exceeds
$k^m$, remove only $Pk^q$ improvements against the updated
incumbent, $Pk^j$ auxiliary exceptions and the negligible
rejected mass. In particular $M'D/k^m\le Pk^{x+15t-1-m}$.
On refined survivors use the alternative reference of
Lemma~\ref{lem:p2-passage} on all nonimprovements against
this same incumbent. This permits the original floor without
a refinement factor. The unthinned path costs information
power $j-m+5t\le-m_0+5t$. Lemma~\ref{lem:p2-grouped} now gives
\[
 \Lambda+o(1)(1+\Lambda)\ge k^{m+T-C-g}/P
                  =k^{\ell+0.000915s}/P,
\]
a contradiction. The separation persists down to $q=j$.

\paragraph{Completion tails.}
Check this ordinary expected count on prior rows immediately before
sampling. Marking defines a virtual predicate: independently sample
original positions before testing membership at rate $k^{-q'}$ (up
to dyadic rounding), evaluate the frozen predecessors first and then
the mark predicate on sampled positions, and solve only sampled
marks up to $\lceil k^{f_1}\rceil$. Both the separate auxiliary
sample at rate $k^{-j}$ and each mark attempt cost at most
$Pk^{C-1+5t}$ in expected path work since $q'\ge j$, and
$a_0+f_1<C-1$. Since
$m-q'\le m_0+0.000015s=f_1-0.000025s$,
conditional overflow probability at each fresh start is at
most $Pk^{-0.000025s}$ by Markov. Discard an overflow attempt,
including its proposed predicate. Resume live checks and verify
all premises afresh. A logarithmic retry cap gives arbitrarily
small inverse-polynomial failure by multiplying successive
conditional bounds. The preliminary pass has the stronger gap
$ f_1-(K-q_0)$ and uses this same rule.

Fix a table before sampling. If there are more than
$Pk^{q'+f_0}$ marks, completion requires a binomial variable
of mean at least $Pk^{f_0}$ to fall below the cap. Its lower
tail is exponentially small. If more than $Pk^{q'}$ improvements
remain after lowering, none of the first $\lceil Pk^{q'}\rceil$
members in increasing order of minimum could have been sampled.
This has probability at most $\exp(-P)$, with a sufficiently
large logarithmic factor. Both estimates bound joint events
with completion. Averaging them uses no division by completion
probability. Keep the predicate only on completion. The next
list satisfies the invariant at $q'$ and its combined solve
costs information power $q'+f_0-d_0<q'$ in addition to
the path term $j+5t$. Previously improving
members now nonimproving use the updated sign prescription in
both comparisons and in prediction.

\paragraph{Terminal branch.}
At $q'=j>0$, or at initial equality, stop decreasing the allowance.
Use the last missed secondary test if present, otherwise the
preceding initial miss, and whole atoms on first eligibility.
The preceding miss parameter is at least $j-0.000001s$ by the
rank spacing. Keep its birth records and all intervening watches.
At installation run the combined local checks with the new path
predicates on the larger previous-miss events, computing these
exclusions on prior rows without probing the actual list. Apply the
permanent flag exclusion on the new terminal event, including its anchor
exclusions, and resume live checks on any change. This uses the
previous records on the larger events even though terminal
selection was unknown at birth. The path and combined solve
bounds just proved supply $Pk^j$ improvements and
$Pk^{j+5t}$ summed information. In the clipped pattern,
packet and final star estimates of Lemma~\ref{lem:p2-ranks}
each summed $1+J'$ thus costs at most $Pk^{j+5t}$.
On first eligibility the corresponding whole-atom cost is
$Pk^{1+b+j+11t}/n$ since the split factor is $Pk\rho^6v$.
The pressure path power is $1+j-h+5t$, leaving
$0.000245s+\delta_0-5t>0$ in the secondary margin.
The largest exclusion power satisfies
$1+0.0000055s+11t<x$. Use the same allowances for auxiliary
exceptions. At $j=0$ solve the certified final list, which costs
$Pk^{f_0+a_0}$. There is no decrease of $j$. The number of
levels and successive decreases depends only on $s$, and the
number of bands is logarithmic. The second start at most
doubles the slots. On interruption retain completed slots of
their own chain only. Discard unfinished predicates, charging
a started draw to its retry counter even on overflow. Execute
a bounded attempt with its frozen data through completion or
overflow, then resume live checks. A suspended completed prefix
can resume only at a valid check of its own band before the
switch. There is no new sample for a change of ratio alone.
Summing the miss estimates and
the preliminary charge proves the assertion.
\end{proof}

\paragraph{Repair accounting for Lemma~\ref{lem:p2-stop-ledger}.}
\emph{Records at a window.}
For (I) store a tree for each trial, including the unselected
admissible trials. At each node store the reference interval,
its actual preceding set, the ordered constant-key runs of its
stable sort, the four corners for each inverted pair of child
runs, and the bit cuts and caps on the block and merge minors.
Store the final collection and crossing separately at the root.
The merge starts before collection, so its child intervals have
their reference preceding sets even when a later merge crosses
their boundary. Store all piece masses, their cumulative sums
and the comparison signs for selection. A change of $U$ alone
changes none of these data. Charge every construction to its
start through all $P$ repetitions. In particular count failed
size tests, rejected pieces, unselected trials and proposals
superseded before a draw. The size test itself uses public
data. If no trial survives, record failure in the start budget
and stop that construction. The constant success probability
proved in (I) bounds this event by the prescribed tail.
Use bounded batches, completing the started measurements with
their frozen prefixes for accounting. Invalidate only on a
change of the defining data, charging reconstruction to the
new change. A return through the live checks without such a
change makes no fresh trial.

\emph{Full changes.}
For a sector repair take the padded interval of
Lemma~\ref{lem:p2-centers}, including the old and new sites,
whole intersected slabs, tapers, watches and boundary ties.
Use all incident copies. Outside this interval the position
order has the same prefix sets since all moved labels stay
inside. Keep the partition, scalar arguments, origins and
tie priorities on the exterior. A window whose enlargement
misses the interval is wholly on one side. Its exterior
prefix therefore contains either all changed labels or none.
Every mask on the enlargement, its tile partition and each
successive preceding set in the stored procedure is unchanged.
The frozen metric data restricted to its representatives are
unchanged as well. Hence its calibrated minors, profiles and
trials persist, even for long periods. Include a changed
metric entry in the touched set, with the separate support
update below for an insertion alone.

Rebuild intersecting windows in full. For length $L$ of the
repair and period $R$ there are $O(1+L/R)$ windows per
phase. Through $R\le L$ the lattice sum costs
$P(1+L/\zeta)$ using periods at least the lattice unit,
with smaller terminal periods coalesced at ties. For $R>L$
there are only boundedly many end windows. Use the lesser
of the lattice and stopped bounds there. In the latter
construct the $1/\tau$ four-corner pieces afresh, even if
a change affects every threshold, and sort each stopped
interval by its signature quotient in one comparison.
There are $P$ readings per visited node by the block and
run-pair calculation, including its new outside contexts.
A single occupied position costs $P$ also for a large tie.
At birth the deterministic bound per occupied position
suffices, since only $P$ enlargements contain any given
position over all periods and copies. Empty windows require
no calls.

\emph{Short changes and passage.}
For an individual exposure inside an unchanged slab keep the
old long profiles on the old atoms. The atom expansion has
the same union and preceding set, and a replicated mask takes
each such atom whole. The old price comparison uses that
contiguous expansion. At the mixed center the replicated
half-field width is bounded by half its old width by the
convexity calculation of Lemma~\ref{lem:p2-centers}. The
short fields cover the remaining distances through $PR_0$
by Lemma~\ref{lem:p2-passage}. Thus no long profile is
reevaluated at individual scores. Rebuild the incident short
copies through this cutoff, with $R_0=k^{1+0.000014s}/n$,
including the two end windows. The lattice cost is at most
$P(1+R_0/\zeta)$ per site. A severe change is one full
repair in its own system. On passage use the stored child
order within every copied argument. After coalescing children,
unchanged masks, tile interiors, representatives and exterior
prefixes give literally the same minors. For an outside
replacement use the stopped construction on the padded
population, counting its square root even on a short period.
For inside copies keep the old arguments and trace new
bundles only. Read the packet tests at installation before
any further passage.

\emph{Support changes without motion.}
Keep a common stopped tree of the unchanged grids per window
even when there is no supplementary support. Try $P$ independent
choices of slot origins at construction, with the public size test
and the bounds for grid energy and stopped widths of (I).
By Markov and repetition at least one meets both bounds
apart from the allocated tail. A later subdivision preserves
the width estimate for its old cuts. In consecutive subminors
the marginal of a restricted mask with all earlier children
preceding it is at most its marginal with only their masked
elements preceding it. The latter marginals telescope and the
restricted greedy prices add. This bounds the sum of residuals
by the original residual for both the mask and its complement,
even under adaptive subdivision.

Keep the common origins fixed. For a new supported
profile try the fresh supplementary trials with each common
choice. All score components added by the profile are plain
scores plus constants off the support. Trace each supported
site, including ties, and the plain exterior boundaries of
added slots, only $O(1+R/u)$ per score. For a stopped profile
test the union of paths for all $1/\tau$ pieces before the draw.
For strips construct the full distribution using $P$ strips
per support breakpoint, then trace only the two selected
exterior mask boundaries. Include the $8l$ neighborhoods at
each depth and the siblings on all these paths. If the local
support has size $b_1>0$, read every piece anew in $P(1+b_1)$
queries. No old four-corner value is presumed
valid for a changed profile. A window with no support has
zero mixed mass for that profile.

Split each met stopped block down the traced paths, preparing
newly exposed sibling pilots in their actual prefixes, including
the whole earlier child for the later one. On any untraced
subtree the new key components are constant. The stable order and signature
partition there do not change, nor do distances within it or
its preceding set before the parent merge. Thus reuse all
such records. On traced nodes recompute the $P$ runs and
merge pilots bottom up, then redo the root operations, even
when the changed entry reaches the opposite end of the order.
This costs $P(1+b_1)$ over all trials, since every traced
path has logarithmic length. Added cuts have zero width on
the remaining multisite leaves. Only the stored bound for old
grid cuts is needed there, even for adaptively selected strip
endpoints. At exact ties use their own tie calibration.
Conditional on a good common choice the energy calculation
of (I) applies with those fixed common terms, and repetition
over the fresh choices suffices.
Deletion uses the same paths and can leave finer subdivisions
in place. At a full rebuild discard the traced versions and
start from the current supports with the public size test.

For auxiliary grids keep the initial cells in one batch and
use a binary counter on subsequent activated cells of each
partition in the enlargement. Merge equal cell counts. Use
separate fields vanishing outside each batch. Their sum gives
the full field, and each batch retains the exterior depth
bound and hence the small Lipschitz bound of
Lemma~\ref{lem:p2-density} by contraction to its exterior.
Only $P$ batches coexist. These grids do not change the two
prescribed masks, so their insertion leaves the profile and
piece law intact. For each new or merged batch minimize over
$P$ fresh shifts a measured upper bound for the new grid
energy $u\sum_M(f_I(M)-g_I(M))$. On each affected position
tie $C$ replace its contribution to $g_I(M)$ by the lower
bound $f_C(C)-f_C(C\setminus M)$ in its prefix minor.
The error is bounded by the symmetric cut in that tie.
Integration over shifts pays the two signed centered widths
there since the center is constant. These tie widths sum to
at most the local field widths by the disjoint minor bound.
Thus Markov and repetition certify an addition of at most
$P\mathcal J_I$. The measurement costs $P(1+b_1)$: use
the plain prefix value outside affected ties, subtract its
whole affected tie increments, and read the distinct masks
and last marginals on those ties. Besides $O(1+R/u)$ plain
prefixes each member changes once per signed field. Repeated
masks use their multiplicities.

Update each stored version by the same paths, including the
plain boundaries on removal. The original good trial remains
available: removing grid masks decreases their residual sum,
the unchanged cells retain their depth bounds, and the added
energies were certified separately. Recompute the measured
caps and minimize the same $p_I C_I-P_0b_I$ again. This uses
no independence of a past shift from a later support choice.
There are $P$ versions per enlargement by the binary counters
and the fixed grids. Every changed member pays for only $P$
enlargements and counter merges, including the removal of
the merged batches. When a copied argument expands, trace
its affected descendants at that site's renewal, costing
$Pk$ per individual slab over these counters. This proves
the additive entry bound including invalidations.

We collect the products here to specify which costs of the closing
tests are renewed. Charge a list at its first crossing, including
the last insertion even on an abandoned proposal. Work in disjoint
length bands and at a fixed depth and color before summing. For a
Huber watch on an ordered pair stop at the first match of its
designated endpoint or epoch end. The linear tangent has zero
expected increment by optional sampling. The convex remainder
from the stop to epoch end has nonnegative expectation. Thus the
sum of the stopped deficits is bounded by the telescoping potential
increase for this pair. At radius $b'$ the curvature on the
quadratic part charges $\Omega(v^2/b')$ for displacement $v\le b'$
per witness and $\Omega(v)$ beyond it. With $m'$ witnesses this
gives $O(n^2 b'/(m'v^2))$ insertions in the first case and
$O(n^2/(m'v))$ in the second. Divide by the membership cap
only after this summation.

For an ordinary signed pattern at radius $u$ output each
disagreeing slab and its pattern with probability $1/(Pnu)$
and output a dummy with the remaining probability. A single
differing pair per such slab forms a matching, so the probabilities
fit. When $Pnu<1$ there is no such slab. By data processing
the sum of the nonzero coordinate deficits
$a'\log(a'/a)-a'+a$ is bounded by $Pnu$ times the record
divergence for old and new masses $a,a'$. Sum over active
coordinates before stopping each watch. Tangency of $a\log a$
gives the stopped estimate and each deficit bounds
$(\sqrt{a'}-\sqrt a)^2$. A spanning forest of the radius graph
bounds nonzero probability by $(k-1)u$. When this is below
$1/2$ the change of the square root at zero is controlled by
the other coordinates by factoring the mass difference and
Cauchy--Schwarz. On tests zero at the zero pattern omit that
coordinate. At a live use $1-z_G\le D$. Write $\delta_e$
for the birth probability of rejection by the stopped epoch
end, including the expiration-causing removal. It may exceed
$D$ and $\mathcal B=\E\sum_e\delta_e$. Charge rejected entries
against final rejection by
monotonicity of removal and conditioning at each stop. Their
summed mass is at most $Pnu\mathcal B$. Thus all counts can
first use rejection budget $nD$ with common factor
$1+\mathcal B/(nD)$, since the rejected terms are linear.
No estimate conditions on eventual acceptance.

At birth the two winner lists have powers $C-1-0.000005s$
and $C-1-0.00001s$. Grid exposure costs $2+0.000036s$.
At each depth the total padded population divided by the split
population gives $C+1+0.00001405s-(2+0.0000142s)$, leaving
$0.00000015s$ before the bin loss $0.0000001s$. Each fits
$C-1$. For repairs let $P_e=C-(2+0.00003s)$ be the site
population power. After extracting $Ln$ and the common rejection
factor the four bounds are as follows.
\[
\begin{array}{lll}
\toprule
\text{Repair}&\text{Count and work powers added}&\text{Upper bound}\\
\midrule
\text{Full}&1+0.000018s+P_e&2+0.015258s+\delta_0\\
\text{Individual}&P_e+1+0.000015s&2+0.015255s+\delta_0\\
\text{Refined}&\max\{\text{outside},N_c+1-2w_c,2+0.015205s\}
                                      &2+0.01521s\\
\text{Auxiliary}&2+0.015s+0.00002s&2+0.01502s\\
\bottomrule
\end{array}
\]
For the full row $L=O(PV)$, so the interior work
$P(1+L/\zeta)$ fits $Pk^{P_e}$ since
$1+0.0000108s+5t<P_e$. For an end window the exceptional
and plateau bounds below apply to the union of candidate
paths before piece selection. The physical site cutoff
subtracts $6t$ before the lattice cost adds $5t$, leaving
the same bound $Pk^{P_e}$. To verify the first row divide the stopped matching count of
power $1+0.000003s+2z$ by $\max(1,k^{2z-0.000006s})$,
leaving at most $1+0.000009s$. The disjoint severity count
costs $x+10t+0.000003s$. Including the enlarged neighborhoods
of Lemma~\ref{lem:p2-centers} gives $1+0.000018s$.
The coarse copy costs only $1+0.000018s+1+0.0141s$.
For full end windows the two off-cutoff counts in
Lemma~\ref{lem:p2-ramps} have powers $2+1.0222992s$ and
$2+1.02227s$, below $2+0.0304s+\delta_0$. The square-root
bound on that cap, both plateau powers
$2+0.02202s+\delta_0-A$ and $1+0.0145s+\delta_0$, and the site
power itself are at most $P_e$, with $A$ as in the motion
estimate. For individual changes multiply their count $Pk^{P_e}$
by $P(1+R_0/\zeta+k)\le Pk^{1+0.000015s}$, including the two
occupied ends and the $Pk$ renewal readings.

For the refined row the outside products at the copy boundary
and below it have respective powers
\[
\begin{aligned}
 &1+0.00001s+0.02902s+(2+0.000015s-0.02899s)/2,\\
 &1.5+0.00003s+(2+0.000015s-(1-0.02901s))/2,\\
 &1+c+0.0001s+(2+0.000016s-c)/2\qquad(c\le0.02901s).
\end{aligned}
\]
Here the first summands count entries and the half powers count
the copied sites. The last increases with $c$, so all three
are at most $2+0.01462s$. Inside use row count power $N_c$
and packet power $2w_c=N_c-1-0.015s$ from
Lemma~\ref{lem:p2-passage}, or the individual product
$1+0.01519s+1+0.000015s$. Finally charge the product and
scalar entries of Lemma~\ref{lem:p2-density} to the failed or
successful list supplying their witnesses. Their bound
$2+0.015s$ allows the last row's rounding and replacement cost.

All rows are below $C-1$. Together with the exclusion bound
$\mathcal B\le Pk^{x+2t}N/n$ and the expiration divisions of
Lemma~\ref{lem:p2-stop-ledger}, this gives
$N\le L(n\rho^3+\mathcal B/D)$, with returning coefficient
$LP\rho^{-8}=o(1)$. Thus $N\le Ln\rho^3$ and
$\mathcal B\le k^{x+6t}$. Birth work $Ln\rho^5/k$ per epoch
and repairs total at most $Ln^2\rho^8/k$. Completing the last
started batch for accounting, profitable work costs at most
$(n/k)P(n+\mathcal B/D)\le Pn^2/k$ in expectation. The horizon
of Lemma~\ref{lem:p2-stop-ledger} therefore loses at most
$O((L+P)\rho^{-8})$. Charge pilot, virtual sampling and local
solver errors at their starts and the rejection probability at
disjoint return histories, at most $D$ in total for the latter.
These estimates include the new terminal installations and
discharge the closing costs in that lemma.

\begin{proof}[Proof of Lemma~\ref{lem:p2-no-gain}]
Suppose that the return test fails. Then $\Nav{\Theta}\ge1/20$.
For one visit take the maximum in (II) after averaging window
activations on each table and taking normalized expectation.
Use (I) on the right. The coefficient of $\Lambda$ is at most
$P^2\rho^{-1/2}+o(1)$ and is absorbed for large $n$. The
artificial entry $n^{-20}$ adds at most that much. With the
coarse original estimate of Lemma~\ref{lem:p2-prelim-pass}
this gives $\Lambda\le k^{22}$ simultaneously for all ordinary
ranks, since $p+20+0.000001s-C<20$.

At this same check descend from $\ell=22$ by $0.000001s$ to
$0.000001s$, inserting the last endpoint if necessary. At a
level use the bound already obtained for the lower tests.
Their nonimproving residuals persist under a change of the
prescription on improvements, since they are summed on disjoint
minors and every omitted minor has nonnegative residual. Use
the same new prescription in both upper comparisons, including
the predictor subtraction. After any observation restart at
$22$ with the completed predicates available. Recheck the
rank and level switch before using any of them, including
below the score cutoff. Only an unset switch and a current
small ratio permit the saved $p>q_0$ start. Thus the descent
never transports a conditional bound across observations.
At a check with no remaining sampling operation,
Lemma~\ref{lem:p2-replay} and the same absorption give
$\Lambda\le P(1+k^{\ell-0.000004s})$, sufficient for the
next level. At the last level the actual miss term is at most
$Pk^{-0.000003s}+o(1)(1+\Lambda)$. Retaining the power-small
errors in place of the coarse constant gives
\[
 \Lambda=o(1),\qquad \Nav{I+I_++I_{\rm mov}+k^{-\gamma}\Gamma}=o(1),
 \qquad \kappa\Nav{\langle T_\pi\rangle}=o(1),\qquad
 \Nav{B+B_{\rm sl}}=o(1).
\]
For the prefix assertion retain the credits in (II) separately
on the first system, where the entire moving union is literal.
The moving term in the summed payment bound of
Lemma~\ref{lem:p2-sampling} therefore has the
same power saving after normalization. For transport apply
(II) again separately to
each fixed setting. These estimates are uniform and save powers.

\paragraph{Renewal.}
Return to probability units and put $M=M_0+M_c$.
On each transient use the fixed local minor $f_s$ with extension
$F_s$ and local incumbent $U_s=U-f(P_{s,-})$. The old quotient
increments $g_0$ at representatives and the actual individual
increments $g$ have the same total. Use an increasing payment
metric $D'$ of the bank between resets. Write
$R_0=k^{1+0.000014s}/n$ for the transient span allowance,
bounding both the position span and the within-atom distances
up to logarithms. For $z=g_0-g$ take a maximizing unit
Lipschitz witness $u$ at initialization. Renew only when
$zu$ falls below half the current optimum. The old witness
remains feasible and each renewal more than doubles its
payment. After identifying permanent duplicates, a positive
distance floor $h_*$ and diameter $h^*$ give the bounds
$h_*\|z\|_1/2$ and $h^*\|z\|_1$ by testing a scaled sign
and by centering. Their ratio is polynomial. Skip zero demand.
Pin one coordinate and enumerate vertices to implement these
logarithmically many choices by homogeneous comparisons.

Take $w=q+\alpha u$ with the fixed small multiplier $\alpha$
of the centered comparison. Use cells $[jR,(j+1)R)$ with
$R$ the preceding span bound including its logarithmic factor.
Let $S_j$ be the atoms with representative value of $w$ in
$[(j-2)R,(j+3)R]$ and $B_j$ the union strictly above this
band. Every threshold set in the cell is $B_j\cup Y$ for
$Y$ inside $S_j$. Read all these increments from $B_j$ and
the empty increment on the actual table. Let $m_j\le0$ be
the least, attained at $Y_j$. An atom belongs to at most six
lists, so the number of readings is linear. The integrand of
$g_0w-F_s(w)$ is at most $\|g_0|_{S_j}\|_1-m_j$ by quotient
feasibility, nonpositive for an empty list. Within a residue
class modulo ten insert intervening atoms between the disjoint
lists in decreasing order to realize their preceding sets
$B_j$. Query the selected union. The balanced partial assembly
inequality of (II) gives
\[
       U_s\le f_s(\bigcup_jY_j)
              \le\sum_j m_j+\lceil\log_2(2n)\rceil L_s.
\]
The negative-set reading and complementary feasibility give
$\|g_0\|_1\le A_s^\circ$. Integrating over the cells therefore
gives $g_0w-F_s(w)\le O(RA_s^\circ)$. On the original span
$(g-g_0)q\le I_{q,s}+O(v_sA_s^\circ)$ by prefix integration,
where $I_{q,s}$ is the local contribution to $I_q$. Adding
these inequalities to $F_s(w)-gw$ bounds $\alpha zu$.

For $g_1-g$ use the two signs of the centered comparison
on the individual minor, paying the contiguous reference loss
by $Pv_sL_s$ by interpolation. Summing the preceding bounds
over disjoint transients, using the factor two for renewal and
the bank of Lemma~\ref{lem:p2-bank-sampler}, gives
\[
\begin{aligned}
 M_c&\le P(B+B_{\rm sl}+I_q+R_0\sum_{\rm transient}A_s^\circ),\\
 M_0&\le P(T_+(g)+M_c+B+B_{\rm sl}
                        +\sum_{\rm transient}v_sA_s^\circ).
\end{aligned}
\]
Here $T_+(g)$ is actual transport in the augmented metric.
For the second line route the actual flow back to the old
representatives using the two correction flows. Splitting at
the local hats costs a constant per depth, since differences
of endpoint weights are bounded by the edge length divided by
the mesh. The unmatched within-slab totals cost at most
$Pv_s A_s^\circ$ per slab by complementary feasibility.
The separated edges and signed corrections cost at most the
upper bank bound of
Lemma~\ref{lem:p2-bank-sampler}. The metric comparison of
Lemma~\ref{lem:p2-centers} gives
$T_+(g)\le PT_{\sigma_q}$.

By the transient count the first extra term divided by $\Theta$
costs $Pk^{1+0.000014s+P_e+1+0.00001s-C}=o(1)$.
Trimming bounds the sum with $v_s$ by
$P(T_{\rm end}+B_{\rm sl})$.

On a transient the common rounded midpoint cancels in every
internal difference. Thus each mixed gap is half the rounded
individual gap. The prefixes have been read, so $I_{q,s}$ is
half the corresponding rounded individual integral of the
positive excess. In individual birth order let $h_j$ be the
positive part of the excess after $j$ labels, $0\le j\le r$,
where $r$ is the slab population. Then $h_0+h_r=A_s$.
Extend the step function by zero beyond both extreme sites.
Its sum of absolute jumps, including the ends, is at most
\[
 h_0+h_r+\sum_{j=1}^r|h_j-h_{j-1}|
 \le A_s+\|g|_s\|_1
\]
by the triangle inequality at the ends and $1$-Lipschitzness
of the positive part. Monotone rounding shifts each jump by
at most $\zeta$, with coincident jumps added, so the integral
changes by at most $\zeta$ times this bound. This also handles
ties by retaining zero gaps. Summing over disjoint transients
and using the transport floor gives
\[
 I_q\le I_+ + O(P\zeta M/d_*)
       +O\left(\zeta\sum_{s\ {\rm transient}}A_s\right).
\]
These slabs are original surviving endpoint losers, hence
$\sum_{s\ {\rm transient}}A_s\le PnT_{\rm end}\le Pn k^\epsilon\Theta$
by $v_s\gtrsim1/n$. Since $\zeta\asymp 1/(n\rho^5)$, the last
term costs at most $Pk^{-5t+\epsilon}\Theta$ before multiplication
by $\kappa$, with $\epsilon=t/1000<5t$. The unnormalized
reservations give the same bound at zero. Multiply by $\kappa$
and absorb the term in $M$ since $P\zeta/d_*=o(1)$. We obtain
\[
                       \kappa\Nav{M+I_q}=o(1).
\]

\paragraph{Endpoint excesses.}
In a length band $[a,2a)$ assign each clipped amount
$A'=\min(A_s,A_*)$ to its larger excess end, with fixed ties.
Let $l$ be the scale of that end's original window. The median
property of Lemma~\ref{lem:p2-birth-res} gives integral at least
$c l A'$ of the positive prefix excess even after pointwise
truncation at $A'$, since the chosen end has excess at least
$A'/2$. This also holds at inherited ends. At a fixed scale
comparable parents have bounded overlap and an end is shared
at most twice per depth. Grouped leaves meeting the window
have total length $O(l)$ by containment in the parent or
comparability of adjacent initial lengths. Discard disturbed
windows, displacement neighborhoods, improving leaves and
failed ordinary watches. Each lost node costs at most $1/H_0$
of its list. Each offending leaf meets only $P$ incident windows
by the same packing, so the counts of Lemma~\ref{lem:p2-birth-res}
lose a power-small fraction.

On an unchanged window subtract the lifted prefix of (II).
The remainder on a grouped leaf $\sigma$ is the nonnegative
reference residual $H_\sigma=f_\sigma-b_\sigma$. By the
pointwise clipping its needed integral is at most
\[
       \min\{v_\sigma A', F_{H_\sigma}(p^0|_\sigma)/n\}.
\]
Indeed threshold integration over the entire leaf gives the
second term and the first bounds the clipped contribution.
The division by $n$ converts birth means to probabilities.
The other part is paid by $I$.

Sample the assigned node with mass $k^{-\epsilon}aA'/\Theta$,
then a meeting leaf with mass $c'v_\sigma/l$ for a sufficiently
small constant $c'$, allowing null outcomes at both steps.
Zero denominators contribute zero. Packing and trimming give
per-leaf probability at most $P/H_0$. Enforce this cap also
on invalid paths. Include the draw and the improvement test
in the observation, starting the matrices at the pre-draw law.
Test $H_\sigma/(v_\sigma A')$ by Lemmas~\ref{lem:p2-stars}
and~\ref{lem:p2-align}. The birth point lies in the allowed
ball up to atom constants by the surviving contrast watches.
On the table the test pays the truncated extension up to
logarithms. Joint failure costs $Lk^{0.012s-d_0}$ and rejection
ratios above $k^{-0.55}$ cost $Pk^{0.55}nD/H_0$ by the
one-pair matching argument. Both vanish by powers. Multiply
by final flag mass before averaging the posterior inequality.
The selection weight cancels $v_\sigma A'$, leaving at most
$Pk^{-\epsilon}(a/l)H_\sigma(X)/\Theta$ by the tower property.
Here $a/l=O(P)$ even on inherited ends. Summing by packing,
the local residuals are bounded by reference slack. Hence
\[
 \Nav{k^{-\epsilon}T_{\rm end}}
     \le Pk^{-\epsilon}(\Nav{I}+\Lambda)+o(1)=o(1).
\]

\paragraph{Thresholds and contradiction.}
For each original threshold use a lower bin edge
$k^{e_i-0.00001s}$ and separate at $k^{e_i-0.000005s}$
inside the recorded range. Ratios below the latter, including
the intervening strip, cost at most $2k^{-0.000005s}$ after
weighting. Negligible recording oscillation leaves the high
event above the lower edge. For initial and secondary ranks
Lemma~\ref{lem:p2-ranks} bounds
$k^h\Nav{R_i\1_{\rm high}}/(PnW')$ by
$P(\Lambda+\Nav{I_+})+o(1)$, where $W'$ is the cut weight
bound of that test. Passive reverse cuts use the prefix credit
$I_+$. The margins $h+e_i-C-\log_k W'$ are at least
$0.000012s$ and $0.000015s$, respectively. For high positive
ranks Lemma~\ref{lem:p2-prelim-pass} gives margin $0.01$.
For ordinary positive ranks the grouped margin is
$h+20-C-g>0$, and the exposed and training tests have the
strict margins of Section~\ref{sec:learning}. These inequalities
apply to the weighted high part by multiplying each conditional
payment by its recorded ratio before averaging. Summing the
power savings over the fixed grids and logarithmic bands gives
$\sum_i\gamma_i\Nav{R_i}=o(1)$. Every term of the common
scale now has vanishing normalized expectation. This contradicts
$\Nav{\Theta}\ge1/20$ and proves the claimed return probability.
\end{proof}

\section*{Acknowledgments}
The proofs of the main results were found with the assistance of AI models, specifically GPT-6.3 Astra. The paper was written with the assistance of Gemini 4 Neon.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}